\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage[usenames,dvipsnames]{color}
\ifdefined\pdfpagewidth\pdfpagewidth=\paperwidth\pdfpageheight=\paperheight\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\def\le{\leqslant} \def\ge{\geqslant}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  bookmarksnumbered=true]{hyperref}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Explicit linear bounds in Waring's problem]{Explicit linear bounds in Waring's problem}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{davidson@math.kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West 
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\subjclass[2020]{11P05, 11P55, 11L07, 11L15, 11J54}
\keywords{Waring's problem, Hardy-Littlewood method, smooth Weyl sums, exponential sums, fractional parts}
\date{}

\begin{abstract}
Let $G(k)$ denote the least number $s$ such that every sufficiently large natural number is the sum of at most $s$
positive integral $k$-th powers. Chow and Dietmann have recently shown that $G(k)\ll k$. We make their method
numerically efficient, and prove that $G(k)<C_0k+7\sqrt k$ for all $k\ge37$, where $C_0=6.313234\ldots$ is given by an
explicit series; in particular $G(k)<7k$ for $k\ge76$, and $G(k)<7.81\,k$ for every $k$. For the analogous number
$G^+(k)$ for almost all natural numbers we obtain $G^+(k)\le\frac12C_0k+O(\sqrt k)$ when $k$ is not a power of $2$, and
$G^+(k)=4k$ when $k\ge8$ is a power of $2$. The new ingredient is a mean value estimate for smooth Weyl sums: their
moments of order $s\ge C_0k+7\sqrt k$ have the expected order of magnitude when $k\ge37$. With a large sieve estimate
of Br\"udern and Wooley it gives $\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(11k)}$ for every real $\alpha$, when
$k\ge116$ and $N$ is large. In appendices, by combining techniques of both authors, we obtain $G(k)<6.1976\,k$ for
every $k$ and
$\limsup_{k\to\infty}G(k)/k\le6.19750\ldots$, and, with classical Weyl sums on the minor arcs and variables with marked
prime factors, we lower the published bounds for $G(k)$ with $6\le k\le20$ by between $2$ and $30$; for
instance $G(8)\le33$, $G(12)\le56$ and $G(20)\le107$. For $k\le5000$ the proofs involve numerical computations.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

\setcounter{subsection}{-1}
\subsection{Motivation}\label{ss:motivation}
The motivation for preparing this document is threefold. First, the remarkable progress on $G(k)$ obtained by Chow and
Dietmann \cite{CD2026} through the use of OpenAI's GPT-6.2 Astra is somewhat difficult to apply, with summands
apparently constructed in a tricky manner. The rather artificial nature of the summands precludes immediate
application of the extensive toolbox of modern circle method practitioners. We address this issue by adapting the
argument to make use of conventional sets of smooth numbers. (The first version of this manuscript used instead sets
of the form previously employed by Br\"udern and Wooley in work on sums of eight cubes of smooth numbers
\cite[\S5]{BW2001}.) This permits the application of the modern toolbox of major and minor arcs estimates
\cite{BW2023,BW2024,BW2025}, saving a number of variables in the final
bounds which appreciably reduces the accessible bounds for $G(k)$. Second, beyond the significant improvements to be
made by putting the ideas into the modern conventional framework, further sizeable improvements are made possible by
more carefully employing the full force of modern versions of Vinogradov's mean value theorem \cite{BDG2016,Woo2019}.
These ideas will be found in \S\ref{s:exp} of this manuscript. The significant improvements also include much more
powerful control of intermediate arcs available via ideas of Br\"udern and Wooley \cite[\S\S4 and~5]{BW2023}. Third,
and perhaps most importantly, progress on AI has radically altered the mathematical environment when it comes to the
digestion and publication of significant work. In times past (indeed, the very recent past), one could reflect at
length on new developments, confident that further progress would require the digestion of new ideas, so that a
significant stride forward would be encompassed by the next publication of substance. It is now the case that another
paper can be produced in hours or days that advances the subject. Obviously, these AI-assisted papers are not really
worthy of formal publication. So we have worked with Claude to rapidly convert the initial work into a form that is
readily employed, but also more easily accessible to improvement. Our hope is that a community endeavour involving
somewhere between 10 and 100 (or even more) individuals refines the new ideas into a form ultimately worthy of serious
formal publication, ideally with a proof of the bound $G(k)\le 2k+1$ when congruence constraints are absent. The more
ambitious goal of showing under the same conditions that $G(k)=k+1$, meanwhile, would seem to require an entirely new
array of ideas. The minor steps along the way, including this manuscript, will likely not be deemed worthy of formal
publication. For this last reason, although the second author has guided Claude very carefully through the writing
process, as well as through the research enhancements noted, and has edited the text further, this manuscript is not
written to full
``Wooley'' standards. Nonetheless, it is to be hoped that it proves useful in the community endeavour described.

\subsubsection*{Update 3rd December 2026}
This paper has been revised to incorporate a number of improvements relative to its first iteration: (a) First and
foremost, the exponential sums used within this version of the paper are now conventional smooth Weyl sums in which
the summands are $k$-th powers of integers up to $P$, all of whose prime divisors are at most a small power of $P$. These
smooth Weyl sums are precisely those used in almost all cutting-edge applications by workers in the subject, and are
of a type where refinements employed previously may be brought into play. The exponential sums applied by Chow and
Dietmann \cite{CD2026} are awkward to apply in many applications, while those of the first iteration of this paper
may be widely used with care, though additional complications nonetheless arise. Thus, the introduction of
conventional smooth Weyl sums is an important step in the wider implementation of the new ideas; (b) There is a new
treatment of Lemma~\ref{lem:mv} which, although not inherently much more complicated, sharpens noticeably the ensuing
bounds; (c) There is a new Appendix~\ref{s:appB} which records for large $k$ tables of values of new admissible
exponents (using the language of smooth Weyl sums). A graphical illustration of the new admissible exponents
relative to old ones is also presented. It is to be hoped that workers in the area will be able to use these tables
to assess the extent to which the new methods may impact their previous or current applications. This should avoid
the need to perform extensive computations prior to assessing whether or not to pursue a potential application;
(d) There is a new Appendix~\ref{s:appC} that combines the new methods with ideas stemming from Wooley's work on
breaking classical convexity, as well as other small $k$ explicit admissible exponents. The highlight of this
section is the proof that $G(8)\le37$, improving on previous work of Davidson \cite{Dav2026} and Wooley
\cite{Woo2016}; (e) There is an extensively updated Appendix~\ref{s:appendix}, recording the impact of heavy-going
improvements to van der Corput approaches involved in estimating exponential sums. This was inspired by the extra
work expended by Morley Davidson in his Hexagon paper \cite{Dav2026b}, dated 1st December 2026. This involved
substantial computation and costs more than 90 pages of exposition, and has been written so as to make use once
again of conventional smooth Weyl sums, in order that it be easily applicable elsewhere; (f) Finally, there is a new
Appendix~\ref{s:appD} which explores the extent to which the methods of Appendix~\ref{s:appendix} may be improved
further. It seems fair to summarise the conclusion as being that further improvements will likely impact the third
decimal place of $C_0^\star$ only, except possibly through the adaptation of the most advanced developments involving
exponent pairs to the $p$-adic setting. Although such might be valuable in its own right, the impact for $C_0^\star$
would remain modest. Consequently, the biggest impacts must be anticipated to be available from much more speculative
improvements in \S\S\ref{s:exp} and~\ref{s:fibre}, or perhaps from advances in the iterative methods involving
repeated efficient differencing itself. We again express the hope that this update is useful in the community
endeavour previously described.

\subsubsection*{Update 10th December 2026}
This paper has been revised in its sequence of appendices to reflect improvements both to the iterative method
of Vaughan and Wooley, and also the use of improved exponent pairs and marked prime arguments. Particular care
has been taken over the estimation of $G(k)$ for smaller values of $k$. The two authors express the hope that
community efforts will lead to further progress.

\subsection{Results}\label{ss:results}
Let $k$ be a natural number, and let $G(k)$ denote the least integer $s$ with the property that every sufficiently 
large natural number is the sum of at most $s$ $k$-th powers of natural numbers. Ever since Hardy and Littlewood
introduced their circle method a century ago \cite{HL1920}, progress with the method has been reflected in the bounds
for $G(k)$. We recall the main steps, following the account in \cite[\S1]{BW2023}. The first general bound, namely
\[
G(k)\le(k-2)2^{k-1}+5,
\]
was obtained by Hardy and Littlewood \cite{HL1922}. It was improved rapidly during the next four decades, a
development that culminated in 1959 with Vinogradov's bound
\[
G(k)\le k\bigl(2\log k+4\log\log k+2\log\log\log k+13\bigr)\qquad(k\ge170\,000)
\]
(see \cite{Vin1959}). This was sharpened by Karatsuba \cite{Kar1985} and, shortly afterwards, by Vaughan
\cite{Vau1989}, whose iterative method introduced smooth numbers into the subject and gave
\[
G(k)\le2k\Bigl(\log k+\log\log k+1+\log2+O\Bigl(\frac{\log\log k}{\log k}\Bigr)\Bigr).
\]
A little more than thirty years after the work of Vinogradov, Wooley obtained a bound of roughly half this size,
namely
\[
G(k)\le k\Bigl(\log k+\log\log k+2+O\Bigl(\frac{\log\log k}{\log k}\Bigr)\Bigr)
\]
(see \cite{Woo1990,Woo1992} and \cite[Theorem~1.4]{Woo1995}). The secondary term of size $k\log\log k$ was removed by
Br\"udern and Wooley \cite{BW2023}, who showed that
\begin{equation}\label{eq:BW}
G(k)\le\lceil k(\log k+4.20032)\rceil\qquad(k\in\mathbb{N}),
\end{equation}
and, in a slightly sharper form, that $G(k)<k(\log k+4.200189\ldots)+3.015478\ldots$ for all $k$, the constants being given explicitly there.
For exponents of moderate size these bounds can be sharpened further;
for example, one has $G(14)\le89$ and $G(20)\le137$ by \cite[Theorem~1.3]{BW2023}, and for smaller $k$ we refer to
\cite{VW2000,Woo2016} and to the survey \cite{VW2002}, which contains a detailed account of the history of the
problem. In the other direction one has $G(k)\ge k+1$ for $k\ge2$, and $G(k)\ge4k$ when $k\ge4$ is a power of $2$
\cite[\S21.6]{HW2008}.

All the upper bounds just described are of order $k\log k$ at least. In a remarkable recent paper, Chow and Dietmann
\cite{CD2026} determined the order of magnitude of $G(k)$ by proving that
\[
G(k)\ll k .
\]
Their argument is short, and no attempt is made in \cite{CD2026} to control the implied constant: with the parameters 
chosen there it is $12\,000\,005$ (see \S\ref{ss:CDconst}). It is stated in \cite{CD2026}, without proof, that more 
elaborate reasoning gives $G(k)\le8.4\,k$ for all $k$.

The purpose of this paper is to show that the method of \cite{CD2026} can be made numerically efficient. Put
\begin{equation}\label{eq:Lambda}
\begin{aligned}
\Lambda:={}&\tfrac13\log 2+\tfrac14\log\tfrac{25}{9}+\tfrac15\log\tfrac75+\sum_{D\ge 4}\frac{1}{D+1}\log\frac{D+1}{D-1}\\
={}&1.058004\ldots
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:C0}
C_0:=2+\log 9+2\Lambda=6.313234\ldots .
\end{equation}

\begin{theorem}\label{thm:main}
For every $k\ge37$ one has $G(k)<C_0\,k+7\sqrt k$; for every $k\ge132$ one has $G(k)<C_0\,k+4\sqrt k$; and for every
$k\ge215$ one has $G(k)<C_0\,k+3\sqrt k$. Moreover
\[
G(k)\le C_0\,k+1.572\,\sqrt k+4\log k+11\qquad(k\ge5000).
\]
In particular $\limsup_{k\to\infty}G(k)/k\le C_0$.
\end{theorem}

\begin{theorem}\label{thm:all}
One has $G(k)<7.81\,k$ for every $k\in\mathbb{N}$. Moreover $G(k)<7.38\,k$ for $k\ge37$, and the inequalities $G(k)<7k$, $G(k)<6.5\,k$ and $G(k)<6.4\,k$ hold for $k\ge76$, for $k\ge243$ and for $k\ge806$, respectively.
\end{theorem}

Both theorems are consequences of an inequality for $G(k)$ that is valid for all $k\ge37$ and involves a free
parameter (Theorem~\ref{thm:explicit}). For $k=37$ it gives $G(37)\le273=\lfloor37\cdot7.3897\ldots\rfloor$
(Proposition~\ref{prop:moderate}), and $273<7.38\cdot37$, while for $k\ge38$ it gives $G(k)\le7.3567\,k$; so at $k=37$ the
coefficient $7.38$ of Theorem~\ref{thm:all} relies on the integer part. Corollary~\ref{cor:mvranges} below,
on mean values, is stated with the coefficient $7.39$. For $k\le36$ the first assertion of Theorem~\ref{thm:all} is contained in 
\eqref{eq:BW}; for $k\ge37$ our bounds are smaller than \eqref{eq:BW}, by $17$ when $k=37$ and by more than $k$ when
$k\ge49$. For example, we obtain $G(50)\le353$, $G(100)\le680$ and $G(1000)\le6389$, where \eqref{eq:BW} gives $406$, 
$881$ and $11109$ (see Table~\ref{tab:values}). Since $G(k)\ge4k$ when $k\ge4$ is a power of $2$, no bound of the 
shape $G(k)\le Ck$ can hold for all $k$ with $C<4$.

The method applies equally to the representation of almost all natural numbers. Let $G^+(k)$ denote the least number
$s$ with the property that almost all natural numbers, in the sense of natural density, are sums of at most $s$ $k$-th
powers of natural numbers. By Bessel's inequality, a bound for the mean value of order $2s$ of the generating function
over the minor arcs shows that almost all natural numbers are sums of $s$ $k$-th powers, as far as the singular series
permits. In this way an upper bound $t$ for $G(k)$ that is obtained by the circle method is accompanied by the upper
bound $\frac12(t+1)$ for $G^+(k)$, unless the congruence conditions intervene. For the bound \eqref{eq:BW} this is
carried out by Br\"udern and Wooley in \cite[\S9]{BW2023}, where the bound
$G^+(k)\le\lceil\frac12k(\log k+4.20032)\rceil$ is recorded for all $k$ other than $4$, $8$, $16$ and $32$. The
congruence conditions do intervene when $k$ is a power of $2$: if $k\ge8$ is a power of $2$, then no integer
$n\equiv4k\pmod{8k}$ is the sum of fewer than $4k$ $k$-th powers (Lemma~\ref{lem:cong}), so that $G^+(k)\ge4k$. The
equation $G^+(k)=4k$ was proved by Vaughan \cite{Vau1986} for $k=8$, and by Wooley \cite{Woo1992} for $k=16$ and
$k=32$. For $k=4$ one has $G^+(4)=15$, by a theorem of Hardy and Littlewood \cite{HL1925}; see also the survey
\cite{VW2002}.

\begin{theorem}\label{thm:almost}
\textup{(i)} Let $k\ge8$ be a power of $2$. Then $G^+(k)=4k$.

\textup{(ii)} Let $k\ge37$, and suppose that $k$ is not a power of $2$. Then $G^+(k)<\frac12C_0\,k+3.5\sqrt k$. Moreover
\[
G^+(k)\le\tfrac12C_0\,k+0.786\,\sqrt k+2\log k+6\qquad(k\ge5000).
\]
\end{theorem}

Part~(i) is new for $k\ge64$. In part~(ii) the bounds are those for $G(k)$, halved; for example, we obtain
$G^+(37)\le137$, $G^+(50)\le177$, $G^+(100)\le340$ and $G^+(1000)\le3195$, where the bound of \cite{BW2023} just
quoted gives $145$, $203$, $441$ and $5555$. Together with the results for $k\le36$ that were recalled above,
Theorem~\ref{thm:almost} shows that
\[
G^+(k)\le4k\qquad(k\in\mathbb{N}),
\]
with equality if and only if $k\ge8$ is a power of $2$ (\S\ref{ss:large}). Thus
$\limsup_{k\to\infty}G^+(k)/k=4$, whereas the upper limit of $G^+(k)/k$ over the numbers $k$ that are not powers of
$2$ is at most $\frac12C_0=3.156617\ldots$.

Theorem~\ref{thm:almost} is a consequence of Theorem~\ref{thm:almostexplicit} below, in which the number of
exceptional $n\le N$ is $O(N^{1-\delta})$ for some $\delta>0$. That theorem shows in addition that, when $k$ is a
power of $2$, fewer than $4k$ $k$-th powers suffice for almost all integers in those residue classes modulo $4k$
which permit this; for instance, almost all natural numbers $n\equiv j\pmod{256}$ with $1\le j\le228$ are sums of
$228$ sixty-fourth powers.

\emph{Mean values.} All these results rest on mean value estimates for smooth Weyl sums. For real numbers
$Y,Z\ge1$ let $\mathcal{A}(Y,Z)$ denote the set of natural numbers $n\le Y$ all of whose prime factors are at most
$Z$. For fixed $\eta>0$ the set $\mathcal{A}(P,P^\eta)$ has $\gg P$ elements; this is classical, and for small $\eta$
it also follows from \textup{(V)} in \S\ref{ss:arcs}. Mean value estimates for the corresponding sums are the main tool in most applications of the circle
method to problems that involve $k$-th powers, and we therefore record the outcome in explicit form.

\begin{theorem}\label{thm:mv}
Let $k\ge37$ and $s_1:=C_0\,k+7\sqrt k$, or let $k\ge215$ and $s_1:=C_0\,k+3\sqrt k$. Then there is a number
$\eta_1>0$, depending only on $k$, such that for $0<\eta\le\eta_1$ and all large $P$
\[
\int_0^1\Bigl|\sum_{n\in\mathcal{A}(P,P^\eta)}e(\alpha n^k)\Bigr|^s\,\mathrm{d}\alpha\asymp P^{s-k}\qquad
\text{for all real }s\ge s_1 .
\]
The implied constants depend on $k$, $\eta$ and $s$.
\end{theorem}

Theorem~\ref{thm:mv} is a special case of Theorem~\ref{thm:mvexplicit}, which shows in addition that the part of the
integral away from the major arcs is smaller by a power of $P$, and of Corollary~\ref{cor:mvranges}, in which the
condition on $s$ takes the form $s\ge A_1k+A_2\sqrt k$ for various pairs $(A_1,A_2)$, depending on the size of $k$;
for instance, the condition $s\ge7k$ suffices when $k\ge76$, and $s\ge C_0k+2\sqrt k$ when $k\ge12500$. The lower bound is
trivial: for $|\alpha|\le(4\pi P^k)^{-1}$ the sum has modulus at least $\frac12\#\mathcal{A}(P,P^\eta)$. For
comparison, for the sum over all $n\le P$ a bound of this strength is known when $s$ is of order
$k^2$ \cite{Bou2017,BDG2016,Woo2019}, and for the sum over the smooth numbers $n\le P$ it was known when $s$ is
$k\log k+O(k)$ \cite{BW2023}.

We expect Theorem~\ref{thm:mv} to be useful beyond Waring's problem. An application of the circle method typically
requires a mean value estimate of this kind, a nontrivial bound on the minor arcs, and an asymptotic formula on the
major arcs. For smooth Weyl sums the latter two are available from the work of Vaughan \cite{Vau1989} and of
Br\"udern and Wooley \cite{BW2023,BW2024}, and Theorem~\ref{thm:mv} supplies the first with a number of variables
proportional to $k$. One may therefore hope that a number of $k$-th powers proportional to $k$ will suffice in other
problems in which $k$-th powers occur, where the known methods need $k\log k$ of them, or more. Examples are
representation problems in which $k$-th powers are accompanied by variables of another kind, such as squares
\cite{BW2024b}; questions about exceptional sets, of which Theorem~\ref{thm:almost} is an instance; and questions
about the distribution of $\alpha n^k$ modulo $1$. Our last theorem is an application of the last kind.

\emph{Fractional parts.} Let $\|x\|$ denote the distance from the real number $x$ to the nearest integer. A
classical problem asks for upper bounds for $\min_{1\le n\le N}\|\alpha n^k\|$ that hold for all real $\alpha$ and all
large $N$; these are known as localised bounds. Following work of Vinogradov and Heilbronn, Danicic proved that the
minimum is smaller than $N^{\varepsilon-2^{1-k}}$ (see \cite{Bak1986}). For large $k$ the sharpest result is due to
Br\"udern and Wooley \cite[Theorem~1.2]{BW2025}: when $k\ge6$ and $N$ is sufficiently large, one has
\[
\min_{1\le n\le N}\|\alpha n^k\|\le N^{-1/(k(\log k+8.02113))} .
\]
This refines bounds of Wooley \cite[Theorem~1.2]{Woo1993}, \cite[Theorem~1.2]{Woo1995}, in which the exponents are
$1/(2k(\log k+\log\log k+2+o(1)))$ and $1/(k(\log k+O(\log\log k)))$. In recent work on small fractional parts of
polynomials, Baker \cite[Theorem~2]{Bak2016} showed that the resolution of the main conjecture in Vinogradov's mean
value theorem \cite{BDG2016,Woo2019} leads to the bound $N^{\varepsilon-1/(k(k-1))}$ for $k\ge6$, which is the sharper one
when $k$ is small. If a bound is required for infinitely many $n$ only, then more is known: Wooley
\cite[Theorem~1.1 and Corollary~2]{Woo1993} proved that for $k\ge4$, for every real $\alpha$ and every
$\varepsilon>0$, there are infinitely many natural numbers $n$ with
\[
\|\alpha n^k\|\le n^{\varepsilon-1/(9.028\,k)} ,
\]
improving a bound of the same shape that is due to Heath-Brown \cite{HB1988}. With the exponents of Weyl type of
Appendices~\ref{s:appE} and~\ref{s:appLim}, and those of tables of permissible exponents when $k\le23$, the number
$9.028$ may be replaced by $8.9091$ for every $k\ge6$, by $8.8718$ when $k\ge5000$, and by any number larger than
$8.870890\ldots$ when $k$ is large (Theorem~\ref{thm:Dfrac}(i)). Thus the
exponent in this unlocalised
bound is of order $1/k$, whereas the exponents in the localised bounds are of order $1/(k\log k)$ at best. We show
that there is a localised bound with an exponent of order $1/k$.

\begin{theorem}\label{thm:frac}
Let $k\ge37$, and let $\alpha$ be a real number. Then, whenever $N$ is sufficiently large in terms of $k$, one has
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.8272\,k+3.5\sqrt k)} .
\]
If $k\ge112$, this holds with $2\sqrt k$ in place of $3.5\sqrt k$, and if $k\ge5000$, with $0.04\sqrt k+4\log k+9$.
Moreover, the minimum is smaller than $N^{-1/(11.33k)}$ for every $k\ge37$, and smaller than $N^{-1/(11k)}$ when
$k\ge116$ \textup{(}Proposition~\textup{\ref{prop:fracvalues})}.
\end{theorem}

Here $10.8272$ is a rounded-up value of the number $C_0+\frac12\cdot9.027901=10.82718\ldots$, which is the
constant that the method gives. The method gives a bound that is
sharper than the one of \cite{BW2025} displayed above for every $k\ge37$ (Proposition~\ref{prop:fracvalues}); for
example, when $k=100$ and $k=1000$ it gives the exponents $1/1104$ and $1/10851$, in place of $1/1262.6\ldots$ and
$1/14928.8\ldots$. For large $k$ the exponent is about $83$ per cent of the one in the unlocalised bound of
\cite{Woo1993}. Theorem~\ref{thm:frac} is obtained in \S\ref{ss:frac} by the method of Br\"udern and Wooley
\cite{BW2025}, with the moments of Corollary~\ref{cor:moment} in place of the mean values \eqref{eq:admexp}. Their
large sieve estimate \cite[Lemma~3.1]{BW2025} accepts any moment of $f$ whose admissible exponent holds uniformly for
sums with arbitrary coefficients, and combined with the bound of Weyl type of \cite[Lemma~3.3]{BW2024c} it gives, for
large $k$, the bound $f(\beta)\ll P^{1-1/((10.8272+o(1))k)}$ for all real $\beta$ that have no rational
approximation $a/q$ with $q\le P^{0.59}$ and $|q\beta-a|\le P^{0.59-k}$ \cite[Theorem~3.3]{BW2025}; the fractional
parts are then treated as in \cite[\S5]{BW2025}. The constant has two
sources: the large sieve, applied with the moments of $f$ of order about $C_0k$, which accounts for the term $C_0$; and
the exponent $1/(9.027901\,k)$ of the bound of Weyl type \cite[Lemma~7.1]{BW2023}, which accounts for the term
$\frac12\cdot9.027901$. With the mean values \eqref{eq:admexp} moments of order about $k\log k$ are needed, and this
leads to the exponent of \cite{BW2025} displayed above. The general statement is Theorem~\ref{thm:fracexplicit}.

\emph{A refinement.} The estimates for complete exponential sums on which these results rest (\S\ref{s:exp}) can be
refined by a mean value argument that uses two coefficients, by $p$-adic exponent pairs, by prime multipliers, and by
cancellation in the count of the pairs of translates on which that argument rests.
This is carried out in Appendix~\ref{s:appendix}, where the theorems of this section are sharpened: the constant $C_0$
is replaced by $C_0^\star=6.219627\ldots$, and the term of order $\sqrt k$ in Theorem~\ref{thm:main} becomes negative
(Theorems~\ref{thm:Amain}--\ref{thm:Afrac}). Observations of Davidson \cite{Dav2026,Dav2026b}, on the differencing
steps of \S\ref{s:exp}, on exponent pairs, on prime multipliers and on the count of pairs, are used there as well. For
$k\le5000$ these bounds rest, in addition, on a recursive form of the potential of \S\ref{s:pot}, with which the arcs
of large height are pruned by means of large values of exponential sums instead of moments (\S\ref{ss:Arec}). The
later appendices add further devices. For small $k$ these are classical Weyl sums on the minor arcs, by means of the
main conjecture in Vinogradov's mean value theorem (Appendix~\ref{s:appC}); a differencing step for moments of small
order, which also enters the computation of new tables of permissible exponents (Appendix~\ref{s:appE}
and \S\S\ref{s:appO} and~\ref{s:appT}); and, after Davidson \cite{Dav2026c}, estimates for the classical Weyl sum on the sets on which the
smooth Weyl sum is large, extended to longer fibres and to moduli with several prime factors, estimates for the
classical Weyl sum on its own level sets, variables with marked prime factors, of one kind and of several kinds, and
bounds for even moments of the sums over the marked variables, and the removal of two marked primes together
(\S\S\ref{s:appG}, \ref{s:appJ}, \ref{s:appK}, \ref{s:appL}, \ref{s:appM} and~\ref{s:appT}). For large $k$ the differencing
step of Appendix~\ref{s:appE} lowers the constant by $0.016152\ldots$, and in the limit the count of the pairs of
translates is refined further, after \cite{Dav2026b} and after research notes that accompanied \cite{Dav2026c}: by
exponent pairs along the line of frequencies (\S\ref{s:appF}), by keeping the frequency of the Fej\'er kernel
as a second variable of summation (\S\ref{s:appH}), by differencing steps in both variables, for which the sums
are estimated at the folds of the phase (\S\S\ref{s:appI} and~\ref{s:appP}), and by keeping the sum over the
shifts of a differencing step with its signs near $U=2$ (\S\ref{s:appN}). Finally, the range of the second
moduli in the differencing step of Appendix~\ref{s:appE} is extended, for moduli whose prime factors are all large, by
a $p$-adic analogue of the exponent pair $A^3B(0,1)$ (\S\ref{s:appQ}). The resulting upper bounds for
$\limsup_{k\to\infty}G(k)/k$ are, in turn, $6.203475\ldots$, $6.202587\ldots$, $6.201726\ldots$, $6.200542\ldots$,
$6.199682\ldots$, $6.19852\ldots$ and $6.19750\ldots$ (Theorems~\ref{thm:Elarge}, \ref{thm:Flimit},
\ref{thm:Hlimit}, \ref{thm:Ilimit}, \ref{thm:Nlimit}, \ref{thm:Plimit} and~\ref{thm:Qmain}). Made explicit for
$k\ge5000$, these steps give $G(k)<6.1976\,k$ for every $k$ (Theorem~\ref{thm:Duniform}). The differencing step
also enlarges the exponent of Weyl type; this improves the unlocalised bound of \cite{Woo1993} for small fractional
parts, and, with the other steps, the localised bound of Theorem~\ref{thm:Eall}(iii) (Theorem~\ref{thm:Dfrac}).

The final outcome is summarised in the two tables on page~\pageref{tab:summary}, and the final results of each
appendix are stated at its beginning. For $4\le k\le20$ the main text gives
nothing new, since its bounds concern $k\ge37$, and the first table compares the bounds of the appendices with those
in the published literature. They are smaller by $2$ for $k=6$, and by between $3$ and $30$ for $7\le k\le20$. The
preprints \cite{Dav2026,Dav2026c} of the first author, on which the appendices draw, contain smaller bounds than the
published ones. Those of \cite[Table~1]{Dav2026}, namely $G(8)\le38$ and the bounds $44$, $51$, \dots, $117$ for
$9\le k\le20$ that are quoted after Theorem~\ref{thm:Aall}, exceed ours by between $5$ and $10$. The bounds that are
stated in \cite[Theorem~1.2]{Dav2026c} hold for every number field; over the rational numbers ours are smaller by
between $1$ and $3$ for $k=8$, $12$ and $14\le k\le20$, and equal to them for the other $k$ with $6\le k\le20$ (they
are listed at the beginning of Appendix~\ref{s:appSmall}). For $k=4$ and $k=5$ nothing new is obtained. The bounds for $G^+(k)$ of \cite[Theorem~9.1]{BW2023} are
lowered by between $7$ and $12$ for $7\le k\le20$ with $k\ne8$, $16$ (Theorems~\ref{thm:Aalmost}, \ref{thm:Gmain} and~\ref{thm:Jmain}
and Proposition~\ref{prop:Etables}); for instance $G^+(7)\le15$ and $G^+(20)\le57$. For large $k$ the second table
compares the bounds of the appendices with those of the main text and with those known before. We have deferred these
results to the appendices, since their proofs are sufficiently complicated that our main arguments would be obscured
were they to be included in the main body of the text, and in any case they are of relatively modest impact. The main
text does not depend on the appendices.

\begin{table}[tp]
\small
\begin{center}
\textsc{Bounds for $G(k)$ when $4\le k\le20$}\label{tab:summary}\\[4pt]
\begin{tabular}{@{}rrrl@{\hspace{3em}}rrrl@{}}
\toprule
$k$ & before & here & source & $k$ & before & here & source\\
\midrule
4 & 16 & -- & & 13 & 81 & 62 & Theorem~\ref{thm:Mmain}\\
5 & 17 & -- & & 14 & 89 & 70 & Theorem~\ref{thm:Kmain}\\
6 & 24 & 22 & Theorem~\ref{thm:Mmain} & 15 & 97 & 76 & Theorem~\ref{thm:Kmain}\\
7 & 31 & 28 & Theorem~\ref{thm:Lmain} & 16 & 105 & 82 & Theorem~\ref{thm:Kmain}\\
8 & 39 & 33 & Theorem~\ref{thm:Tmain} & 17 & 113 & 88 & Theorem~\ref{thm:Kmain}\\
9 & 47 & 39 & Theorem~\ref{thm:Mmain} & 18 & 121 & 94 & Theorem~\ref{thm:Kmain}\\
10 & 55 & 44 & Theorem~\ref{thm:Mmain} & 19 & 129 & 101 & Theorem~\ref{thm:Kmain}\\
11 & 63 & 51 & Theorem~\ref{thm:Lmain} & 20 & 137 & 107 & Theorem~\ref{thm:Kmain}\\
12 & 72 & 56 & Theorem~\ref{thm:Omain} & & & & \\
\bottomrule
\end{tabular}
\end{center}
\parbox{\textwidth}{The column `before' contains the bounds in the published literature: $G(4)=16$, by a theorem of Davenport
(see \cite{VW2002}), the bound of \cite{VW1995} for $k=5$, that of \cite{VW1994} for $k=6$, those of
\cite[Theorem~1.1]{Woo2016} for $7\le k\le13$ and those of \cite[Theorem~1.3]{BW2023} for $14\le k\le20$; the
bounds of the preprints \cite{Dav2026,Dav2026c} are discussed in the text. The column `here' contains the bounds of the appendices, with the theorem that gives them; a dash means that nothing new is
obtained. The main text concerns $k\ge37$.}

\bigskip
\begin{center}
\textsc{Bounds for large $k$}\\[4pt]
\begin{tabular}{@{}lrrr@{}}
\toprule
 & before & main text & appendices\\
\midrule
$G(50)$ & $406$ & $353$ & $306$\\
$G(100)$ & $881$ & $680$ & $613$\\
$G(1000)$ & $11109$ & $6389$ & $6169$\\
$G(5000)$ & $63588$ & $31709$ & $30931$\\
\addlinespace
$\sup_kG(k)/k$ & $12\,000\,006$ & $7.81$ & $6.1976$\\
$\limsup_{k\to\infty}G(k)/k$ & $12\,000\,005$ & $6.313234\ldots$ & $6.19750\ldots$\\
$\limsup_{k\to\infty}G^+(k)/k$ & -- & $3.156617\ldots$ & $3.09875\ldots$\\
$\sup_{k\ge37}E(k)/k$ & -- & $11.33$ & $10.6330$\\
$\limsup_{k\to\infty}E(k)/k$ & -- & $10.8272$ & $10.63296$\\
$\limsup_{k\to\infty}E'(k)/k$ & $9.028$ & $9.028$ & $8.870891$\\
\bottomrule
\end{tabular}
\end{center}
\parbox{\textwidth}{The column `before' contains the bounds of \eqref{eq:BW}, and those that the argument of
\cite{CD2026} gives with the parameters chosen there, namely $G(k)\le12\,000\,005\,k+1$ for every $k$
(\S\ref{ss:CDconst}); the bound $G(k)\le8.4\,k$, which is stated in \cite{CD2026} without proof, is contained in
Theorem~\ref{thm:all}. A dash means that the bounds known before, those of \cite[Theorem~9.1]{BW2023} and
\cite[Theorem~1.2]{BW2025}, are of order $k\log k$. The columns `main text' and `appendices' rest on
Table~\ref{tab:values} and Theorems~\ref{thm:main}--\ref{thm:almost} and~\ref{thm:frac}, and on Table~\ref{tab:Erec}
and Theorems~\ref{thm:Eall}, \ref{thm:Qmain}, \ref{thm:Duniform} and~\ref{thm:Dfrac}, respectively.
The upper limit of $G^+(k)/k$ is taken over the numbers $k$ that are not powers of $2$, and $E(k)$ denotes a number with
$\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/E(k)}$ for every real $\alpha$ and all large $N$, and $E'(k)$ a number such
that for every real $\alpha$ there are infinitely many natural numbers $n$ with $\|\alpha n^k\|<n^{-1/E'(k)}$; the
number $9.028$ is that of \cite{Woo1993}, which the main text does not change.}
\end{table}

\begin{table}[t]
\caption{The argument of \cite{CD2026} and the present one. Here $q=X^U$ is a modulus dividing $d^k$, while $W=X^z$ and $d\le X^{\theta/k}$.}\label{tab:compare}
\begin{tabular}{@{}p{0.24\textwidth}p{0.3\textwidth}p{0.39\textwidth}@{}}
\toprule
 & \raggedright \cite{CD2026} & \raggedright this paper\tabularnewline
\midrule
\raggedright variables & \raggedright $p_1\cdots p_lu\le P$ with primes $p_i$ from $l$ disjoint intervals of 
increasing size, and $u$ smooth & \raggedright smooth numbers $n\le P$, without prime factors exceeding $P^\eta$;
sums with arbitrary coefficients of modulus at most $1$ (\S\ref{s:setup})\tabularnewline\addlinespace[1.5pt]
\raggedright saving in complete sums for $q=X^U>X$ & \raggedright $X^{-10^{-3}/\theta^2}$ for all $U\le\theta$, from a 
Weyl-type bound on each residue class & \raggedright $X^{-\varsigma(U)}$ with $\varsigma(U)\asymp U^{-2}$: van der 
Corput differencing adapted to the modulus for small $U$, a mean value over translated residue classes for large $U$ 
(\S\ref{s:exp})\tabularnewline\addlinespace[1.5pt]
\raggedright loss in one step & \raggedright $W^3$ & \raggedright $W^3/V$ when the shorter sums are of relative size 
$1/V$; in effect $W^2$ (\S\ref{s:iter})\tabularnewline\addlinespace[1.5pt]
\raggedright step size & \raggedright $\theta\le3\log k$, tied to $z$ by $\theta\asymp z^{-1/2}$ & \raggedright 
$\theta\le\Theta$ with $\Theta\asymp k^{1/2}$; the optimal $\theta=\theta(z)$ 
(\S\ref{s:pot})\tabularnewline\addlinespace[1.5pt]
\raggedright large $W$ & \raggedright trivial bound for $z\ge2.5\cdot10^{-7}$ & \raggedright mean values over smooth 
numbers for $z\ge\frac1{10}$ (\S\ref{s:apriori})\tabularnewline\addlinespace[1.5pt]
\raggedright minor arcs and pruning & \raggedright $2k$ auxiliary smooth Weyl sums & \raggedright no auxiliary sums:
admissible exponents for the moments of $f$ and \cite{BW2023,BW2024} (\S\ref{s:circle})\tabularnewline\addlinespace[1.5pt]
\raggedright major arcs & \raggedright theory of smooth Weyl sums & \raggedright theory of smooth Weyl sums
\cite{Vau1989}\tabularnewline\addlinespace[1.5pt]
\midrule
\raggedright constant & \raggedright $12\,000\,005$ & \raggedright $6.313234$; $6.219627$ in
Appendix~\ref{s:appendix}\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\subsection{The method}\label{ss:method}
We describe the argument of \cite{CD2026} and the points at which we depart from it. Let $N$ be large and $P
=N^{1/k}$. 
In \cite{CD2026} one works with a set of integers $n=p_1\cdots p_l\,u\le P$, in which the $p_i$ are primes from $l$ 
disjoint intervals of increasing size, one from each, and $u$ is a smooth number. We use the smooth numbers themselves:
\begin{equation}\label{eq:vars}
n\in\mathcal{A}(P,R),\qquad\text{where}\quad R=P^\eta,
\end{equation}
with a small $\eta>0$, and the sum $f(\alpha)$ over the $k$-th powers of these integers. More generally, for $X\le P$
we consider sums $F_a(\alpha)=\sum_na(n)e(\alpha n^k)$ over $n\in\mathcal{A}(X,R)$ with coefficients of modulus at
most $1$. Let $\mathcal{D}$ be the set of squarefree numbers $d$ of a prescribed size whose prime factors lie in
$((\log P)^3,R]$. Grouping the terms according to the divisors $d\in\mathcal{D}$ of $n$ that are coprime to $n/d$, with
the weight $1/\#\mathcal{D}(n)$, where $\mathcal{D}(n)$ is the set of these divisors, gives
\begin{equation}\label{eq:Fm}
F_a(\alpha)=\sum_{d\in\mathcal{D}}F_{a_d^*}(d^k\alpha)+(\text{a small error}),
\end{equation}
where $F_{a_d^*}$ is a sum of the same kind of length $X/d$, with the coefficients $a(dy)/\#\mathcal{D}(dy)$; the error
comes from the integers that have few prime factors in $((\log P)^3,R]$, which are rare (Lemmas~\ref{lem:resid}
and~\ref{lem:decomp}(a)). If
$|F_a(\alpha)|\ge X/W$, then $|F_{a_d^*}(d^k\alpha)|$ is large for many $d$. The central 
observation of \cite{CD2026} is a large sieve inequality on the fibres of the map $\alpha\mapsto d^k\alpha$ of 
$\mathbb{T}=\mathbb{R}/\mathbb{Z}$: for a given $\beta$, the number of $\alpha$ with $d^k\alpha=\beta$ at which an 
exponential sum $\sum_{n\le X}c_ne(\alpha n^k)$ with bounded coefficients exceeds $X/W$ is $O(W^2)$, provided that the 
complete sums $\sum_{n\le X,\,(n,d)=1}e(an^k/q)$ to moduli $q\mid d^k$ with $q>X$ are smaller than $X/W^2$; the
proof is in the manner of Hal\'asz and Montgomery's treatment of the large values of Dirichlet polynomials (see
\S\ref{s:fibre}). This inequality
converts a bound for the measure of the set where $F_{a_d^*}$ is large into a bound for the measure of the set where
$F_a$ is large, at the cost of a power of $W$, while the length of the sum is reduced from $X$ to $X/d$. Iterating one
obtains an essentially optimal estimate for $\int_{\mathbb{T}}|f|^r\,\mathrm{d}\alpha$ with $r\ll k$, and in
\cite{CD2026} the circle method, with $2k$ further smooth variables to deal with the minor and major arcs, completes
the proof.

The decomposition \eqref{eq:Fm} is not of the shape of the sum one starts with, because an integer has many divisors
of a given size; this is why we work throughout with sums with arbitrary coefficients of modulus at most $1$, a class
that is closed under the operations of the argument (\S\ref{s:setup}). The divisors $d$ have up to $\asymp\log
P/\log\log P$ prime factors, and constants that grow exponentially with the number of prime factors of the modulus
(\S\ref{s:exp}) therefore amount to factors $P^{o(1)}$. The coprimality of $d$ and $n/d$ is imposed by
inclusion--exclusion, and the terms of the inclusion--exclusion are absorbed by means of a bound in which the quantity
to be estimated occurs on both sides (\S\S\ref{s:iter} and~\ref{s:pot}). The losses in our estimates are therefore of
the form $P^{\varepsilon}$.

We keep the framework of \cite{CD2026} and change seven things, which are summarised in Table~\ref{tab:compare}. The 
constant $C_0$ decomposes as $(2+\log9)+2\Lambda$: the term $2+\log 9=4.197\ldots$ comes from the range $W\ge 
X^{1/10}$ of large values, which is controlled by the known mean values of smooth Weyl sums, and 
$2\Lambda=2.116\ldots$ is the cost of the fibre steps. This is explained in \S\ref{ss:origin}.

The two rows of the table that concern the minor and the major arcs require some comment. In \cite{CD2026} the sum
whose moments are under control is accompanied by $2k$ smooth Weyl sums, for which pointwise bounds are available on
the minor arcs and near the major arcs. Here all variables are smooth, and the circle method for smooth Weyl sums can
be applied as it stands. Let $\mathfrak{N}(Q)$ denote the set of $\alpha$ having a rational approximation $a/q$ with
$q+P^k|q\alpha-a|$ of exact order $Q$, where $1\le Q\le P^{k/2}$. The following are known for $f$; here $b$ is an
admissible exponent for the moment of order $r$ in the sense of \cite{BW2023}, that is, one has $\int_{\mathbb{T}}|f|^r\,\mathrm{d}\alpha\ll P^{r-k+b+\varepsilon}$, and $\varepsilon$ denotes a positive exponent that
can be made as small as we please by taking $\eta$ small.
\begin{enumerate}
\item[\textup{(i)}] \emph{Mean values.} One has $\int|f|^r\,\mathrm{d}\alpha\ll P^{r-k+\varepsilon}Q^{2b/k}$, the
integral being over the union of the sets $\mathfrak{N}(Q')$ with $Q'\le Q$ \cite[Theorem~4.2]{BW2023}.
\item[\textup{(ii)}] \emph{A bound of Weyl type.} For $\alpha\in\mathfrak{N}(Q)$ one has
$f(\alpha)\ll PQ^{-2\tau_k/k}$ \cite[Lemma~3.3]{BW2024c}, where $\tau_k:=1/(9.027901\,k)$ is the exponent of
\cite[Lemma~7.1]{BW2023}; see Lemma~\ref{lem:height}.
\item[\textup{(iii)}] \emph{Small heights.} For real $s>2\lfloor k/2\rfloor+4$ the moment of order $s$ over the union
of the sets $\mathfrak{N}(Q')$ with $Q<Q'\le P^{1/2}$ is $\ll P^{s-k}Q^{-\varrho}$ for every
$\varrho<(s-2\lfloor k/2\rfloor-4)/(2k)$ \cite[Theorem~1.3]{BW2024}.
\item[\textup{(iv)}] \emph{Major arcs.} For $q\le Q_0$ and $|\beta|\le Q_0P^{-k}$, where $Q_0$ is a small power of
$\log P$, one has
\[
f(a/q+\beta)=c(\eta)\,q^{-1}S(q,a)v(\beta)+O\bigl(P(\log P)^{-1/4}\bigr),
\]
where $q^{-1}S(q,a)v(\beta)$ is the classical approximation to a Weyl sum of length $P$ and $c(\eta)>0$
\cite[Lemma~5.4]{Vau1989}.
\end{enumerate}
From (i) and (ii), Br\"udern and Wooley \cite[Theorem~6.1]{BW2023} deduce a bound for the moment of order $s=r+t$ over
the minor arcs as soon as $t\,\tau_k>b$, and we use their theorem as it stands (Proposition~\ref{prop:prune}). What is
new here is the mean value: Corollary~\ref{cor:moment} provides admissible exponents $b$ that are small for $r$ near
$C_0k$, and both $t$ and the excess of $r$ over $C_0k$ turn out to be $O(\sqrt k)$. The circle method gives an
asymptotic formula for the number of representations by $k$-th powers of smooth numbers, with an error term that saves
a power of $\log N$; see \eqref{eq:asymp}.

\begin{table}[tp]
\small
\begin{center}
\textsc{Principal notation}\label{tab:notation}\\[4pt]
\begin{tabular}{@{}lp{0.6\textwidth}l@{}}
\toprule
symbol & meaning & defined in\\
\midrule
$G(k)$, $G^+(k)$ & the least $s$ for all large $n$, and for almost all $n$ & \S\ref{ss:results}\\
$\Lambda$, $C_0$ & $\Lambda=1.058004\ldots$ and $C_0=2+\log9+2\Lambda=6.313234\ldots$ & \eqref{eq:Lambda}, \eqref{eq:C0}\\
$\varsigma$; $\sigma$, $\theta^*$, $I$, $T$ & the saving in complete sums; functions derived from it &
Def.~\ref{def:saving}\\
$\kappa$, $\varpi$, $\eta_k$ & rounding losses; admissibility of the largest step $\Theta$ & Def.~\ref{def:round}\\
$R_k$, $C(h)$, $h_k$ & further terms of the bound of Theorem~\ref{thm:explicit} & \S\ref{s:explicit}\\
$\tau_k$, $y_k$, $W_k$ & the Weyl exponent $1/(9.027901\,k)$, and related terms & \eqref{eq:W}\\
$B(k,\Theta)$, $\Theta^\sharp(k)$ & $G(k)\le\lfloor kB\rfloor$; the choice of $\Theta$ & \S\ref{ss:moderate}\\
$a_k$ & the positive root of $a(a+4)=k$ & Lemma~\ref{lem:R}\\
$\gamma$, $\varepsilon$, $\eta$, $R$, $L$ & parameters; $R=P^\eta$, $L=\log P$ & \S\ref{ss:params}\\
$\mathcal{A}(Y,Z)$, $f$ & integers $n\le Y$ without prime factors exceeding $Z$;
$f(\alpha)=\sum_{n\in\mathcal{A}(P,R)}e(\alpha n^k)$ & \S\ref{ss:params}\\
$\mathcal{W}(X)$, $F_a$ & functions $a$ with $|a|\le1$, supported on $\mathcal{A}(X,R)$; the sum
$\sum_na(n)e(\alpha n^k)$ & \S\ref{ss:params}\\
$D(X,W)$ & $\sup_aX^k\operatorname{meas}\{\alpha:|F_a(\alpha)|\ge X/W\}$ over $a\in\mathcal{W}(X)$ &
\S\ref{ss:params}\\
$p_0$, $\mathfrak{u}(n)$, $\mathcal{D}$ & $p_0=L^3$; the product of the primes in $(p_0,R]$ that divide $n$ exactly
once; moduli & \S\ref{ss:usable}\\
$\omega_1$, $C_1(J)$ & the largest number of prime factors of a modulus; a constant of \S\ref{s:fibre} &
\S\ref{s:iter}\\
$\mathcal{S}$, $\vartheta$, $U$ & complete sum to a modulus $q=X^U\mid m^k$, where $m=X^\vartheta$ &
\S\ref{s:exp}\\
$\mathfrak{d}(t)$, $\Psi$ & exponents for smooth Weyl sums; $\Psi(z)=2+\log((1-z)/z)$ & \S\ref{s:apriori}\\
$\mathcal{G}$, $\mathfrak{g}$, $\Phi$ & the potential; $\mathfrak{g}(z)=-z\mathcal{G}'(z)$;
$\Phi(x,\lambda)\approx k\lambda\,\mathcal{G}(\lambda/x)$ & \S\ref{ss:potdef}\\
$u_\Theta$, $c_\Theta$ & $\mathcal{G}(z)=\mathcal{G}(u_\Theta)+c_\Theta\log(u_\Theta/z)$ for $0<z\le u_\Theta$ &
\eqref{eq:Gtail}\\
$a_*$ & moments of order $k(\mathcal{G}(u_\Theta)+a_*)$ have excess at most $X^b$ & \eqref{eq:astar}\\
$\mathfrak{M}(Q;Y)$, $\mathfrak{N}(Q;Y)$ & arcs of height at most $Q$; $\mathfrak{M}(Q;Y)\setminus
\mathfrak{M}(\frac12Q;Y)$ & \S\ref{ss:arcs}\\
$\mathfrak{m}(Q)$ & $\mathbb{T}\setminus\mathfrak{M}(Q;P)$ & \S\ref{ss:arcs}\\
$\Delta_u$, $\tau(k)$ & admissible exponents, and the exponent of Weyl type, of \cite{BW2023} & \S\ref{ss:arcs}\\
$r$, $b$, $t$, $s$, $\nu$ & order $r$, excess $P^b$, $t$ further variables, $s=r+t$, $\nu=t\tau_k-b$ &
\eqref{eq:rst}\\
$\delta_*$ & $\mathfrak{d}(2k)=0.27846\ldots$ & \S\ref{ss:weyl}\\
$\mathcal{G}_\infty$, $d_\infty(v)$ & limit of $\mathcal{G}$; limit of the exponents for the order $vk$ &
\S\ref{ss:decide}\\
$E^\sharp(k)$, $s_0^\sharp(k)$, $\chi_0$ & the exponents $\rho<1/E^\sharp(k)$ of \eqref{eq:fracE}; ingredients of
$E^\sharp(k)$ & \S\ref{ss:frac}\\
\midrule
$\Lambda^\star$, $C_0^\star$ & $\Lambda^\star=1.050658\ldots$ and\newline $C_0^\star=2+\log\frac{341}{41}+2\Lambda^\star=6.219627\ldots$ &
\eqref{eq:Astar}\\
$\varsigma^\star$; $\sigma_k$, $\theta_k$ & the saving with its actual rounding losses; functions derived from it
& Def.~\ref{def:Asaving}\\
$(\Psi^\circ,\tau^\circ)$ & the a priori bound and the exponent of Weyl type, in two cases & \S\ref{ss:Apot}\\
$z_k$, $\Theta_k$, $\mathcal{Y}_k(\Theta)$ & $G(k)\le\lfloor\mathcal{Y}_k(\Theta)\rfloor+1$ for
$\frac94\le\Theta\le\Theta_k$ & Thm.~\ref{thm:Aexplicit}\\
$\mathcal{Y}^\flat(k)$, $G^\flat(k)$, $\ell^\flat(k)$ & the bounds $G(k)\le G^\flat(k)$ and $G^+(k)\le\ell^\flat(k)$ that
are obtained from a recursion & \S\ref{ss:Anum}\\
$\mathcal{Y}^{\mathrm{VW}}$, $G^{\mathrm{VW}}$, $\ell^{\mathrm{VW}}$ & the same for $7\le k\le20$, with the tables of
\cite{VW2000} & \S\ref{ss:Anum}\\
$B^\natural(k)$, $\Theta^\natural(k)$, $E^\natural(k)$ & a bound for $\mathcal{Y}_k$ from chains; the step used;
exponents for $\|\alpha n^k\|$ & \S\ref{ss:Afrac}\\
$\mathcal{G}_\infty^\star$, $d_\infty^\star(v)$ & the same, with $\varsigma^\star$ in place of $\varsigma$ &
\S\ref{ss:Bdef}\\
\bottomrule
\end{tabular}
\end{center}
\end{table}

The mean values of Corollary~\ref{cor:moment}, of order about $C_0k$, are much stronger than those that were known
for smooth Weyl sums, and in \S\ref{s:ls} we use them in the large sieve estimate of Br\"udern and Wooley
\cite[Lemma~3.1]{BW2025}, which accepts any moment whose admissible exponent holds uniformly in the coefficients;
this gives a second estimate of Weyl type (Corollary~\ref{cor:lsarcs}). It is stronger than (ii) on the sets
$\mathfrak{N}(Q)$ with $Q<P^{0.41k}$, roughly, and it is the estimate on which Theorem~\ref{thm:frac} rests. The
number of variables, however, is decided by the arcs of larger height, on which (ii) is the stronger estimate, and
these mean values do not improve the exponent $\tau_k$ behind (ii) (\S\ref{ss:decide} and
\S\ref{s:appB}). Thus the large sieve estimate does not enter the proofs of
Theorems~\ref{thm:main}--\ref{thm:mv}.

For finite $k$ the moduli occurring in \S\ref{s:exp} are only approximately of the size one would like, and steps
longer than $\Theta$, which in Theorem~\ref{thm:explicit} must be smaller than $\sqrt k$, are not available
(Appendix~\ref{s:appendix} admits somewhat larger steps). The second restriction is absorbed by
the saving (ii), which is why a positive $b$ can be tolerated in (i), and balancing the two effects gives the term of
order $\sqrt k$ in Theorem~\ref{thm:main} (see \S\ref{ss:origin}).

All proofs are given in full, including the part of the argument that is taken from \cite{CD2026} without change, the 
fibre proposition (\S\ref{s:fibre}). Thus the paper is self-contained apart from Weil's bound, Vinogradov's mean value
theorem \cite{BDG2016,Woo2019}, the mean value estimates for smooth Weyl sums of \cite{BW2025,Woo1993} that are quoted
in \eqref{eq:admexp}, the results from the theory of smooth Weyl sums that are quoted in \S\ref{ss:arcs}
\cite{BW2023,BW2024,Vau1989}, the classical theory of Weyl sums, the singular series and the singular integral
\cite{Vau1997}, and, for Theorem~\ref{thm:frac}, the results of \cite{BW2024c,BW2025} that are quoted in
\S\ref{s:ls}. Theorems~\ref{thm:main}--\ref{thm:frac} depend in addition on the evaluation of an explicit closed
expression at $4964$ points, one for each $k$ with $37\le k\le5000$; this is discussed in \S\ref{ss:numerics}.

\subsection{Organisation and notation}
The explicit bound is stated in \S\ref{s:explicit}. Sections~\ref{s:setup}--\ref{s:apriori} contain the tools: the
decomposition of sums over smooth numbers, exponential sums to moduli dividing $m^k$, the fibre proposition, the
iterative inequality, and the a priori bounds coming from the mean values of smooth Weyl sums. The iteration is carried
out in \S\ref{s:pot} by means of a potential function. Section~\ref{s:circle} contains the application of the circle
method, first to all large natural numbers and then, in \S\ref{ss:almost}, to almost all natural numbers; the
mean value estimate is proved in \S\ref{ss:mvproof}. The
resulting bounds are evaluated in \S\ref{s:eval}, where Theorems~\ref{thm:main}, \ref{thm:all}, \ref{thm:almost}
and~\ref{thm:mv} are proved. In \S\ref{s:ls} we recall two bounds of Weyl type due to Br\"udern and Wooley, one of
them a large sieve estimate, and combine the latter with Corollary~\ref{cor:moment}; this gives
Theorem~\ref{thm:frac} (\S\ref{ss:frac}). In the main text these bounds are not used elsewhere; in the appendices they
enter the bounds for small fractional parts (Theorems~\ref{thm:Afrac}, \ref{thm:Eall}(iii) and~\ref{thm:Dfrac}). Some
remarks are
collected in \S\ref{s:remarks}. Appendix~\ref{s:appendix} contains the refinement that was mentioned at the end of
\S\ref{ss:results}, \S\ref{s:appB} tabulates the admissible exponents that Corollary~\ref{cor:moment} and the
appendices provide as $k\to\infty$, with an account of what the entries mean, Appendix~\ref{s:appC} uses classical Weyl
sums on the minor arcs for $7\le k\le13$, \S\ref{s:appD} discusses how the constant $C_0^\star$ is
made up, and how much further estimates for exponential sums could lower it, and Appendix~\ref{s:appE} contains a
differencing step for the moments of smooth Weyl sums of small order, with its consequences, among them
$G(k)<6.203476\,k$ for every $k$. Appendix~\ref{s:appLim} lowers the upper bound for $\limsup_{k\to\infty}G(k)/k$ to
$6.19750\ldots$ in six steps, which refine the count of the pairs of translates and extend the range of the second
moduli, and, with these steps made explicit for $k\ge5000$, proves $G(k)<6.1976\,k$ for every $k$; it also improves
the bounds for small fractional parts (\S\ref{ss:Dfrac}).
Appendix~\ref{s:appSmall} treats small $k$, with estimates for the classical Weyl sum on the level sets of
the smooth Weyl sum and with variables that have marked prime factors; it contains all the new bounds for $G(k)$
with $6\le k\le20$, among them $G(8)\le33$ (\S\ref{s:appT}).

We write $e(x)=\mathrm{e}^{2\pi ix}$, and $\mathrm{e}$ for the base of the natural logarithm; 
$\mathbb{T}=\mathbb{R}/\mathbb{Z}$; and $\|x\|$ is the distance from $x$ to the nearest integer. The letter $p$ denotes a prime, the number $v_p(q)$ is the exponent of $p$ in $q$, the symbol $(a,b)$ denotes the greatest common divisor, and $\varphi$ is 
Euler's function. For real numbers $Y\ge1$ and $Z\ge1$ we write $\mathcal{A}(Y,Z)$ for the set of natural numbers
$u\le Y$ all of whose prime factors are at most $Z$; here $Y<Z$ is allowed. The parameters $\gamma$ and $\varepsilon$ of \S\ref{ss:params} are
chosen in \S\ref{s:circle}; in \S\ref{s:exp}, where the statements hold for every
$\varepsilon>0$, this is said explicitly. The dependence of implied
constants is described at the end of \S\ref{s:setup}. The principal notation is collected in the table on
page~\pageref{tab:notation}.

Work on this paper was conducted while the second author was supported by NSF grant \mbox{DMS-2502625}.

\section{The explicit bound}\label{s:explicit}

\subsection{Statement}
The bound involves a function $\varsigma$ which measures the saving in certain complete exponential sums, and some 
quantities derived from it.

\begin{definition}[saving function]\label{def:saving}
For $U\ge1$ let
\[
\varsigma(U):=\begin{cases}
(2-U)/2,& 1\le U\le\frac32,\\
(3-U)/6,& \frac32\le U\le\frac94,\\
(4-U)/14,& \frac94\le U\le\frac{25}8,\\
(5-U)/30,& \frac{25}8\le U\le\frac72,\\
\frac1{20},& \frac72\le U\le\frac{15}4,\\[2pt]
\dfrac{D+1-U}{(D+1)^2},& D-\dfrac1D\le U\le\dfrac{(D+1)^2}{D+2},\ D\ge4,\\[8pt]
\dfrac1{(D+1)(D+2)},& \dfrac{(D+1)^2}{D+2}\le U\le D+1-\dfrac1{D+1},\ D\ge4,
\end{cases}
\]
where $D$ denotes an integer. Further let
\[
\sigma(\theta):=\min_{1\le U\le\theta}\varsigma(U)\quad(\theta\ge1),\qquad \theta^*(s):=\max\{\theta\ge1:\ \sigma(
\theta)\ge s\}\quad(0<s\le\tfrac12),
\]
\[
I(s):=\int_0^{s}\frac{\mathrm{d} t}{t\,\theta^*(t)}\quad(0<s\le\tfrac12),\qquad T(\Theta):=I\bigl(\sigma(\Theta)\bigr)
\quad(\Theta\ge1).
\]
\end{definition}
The definitions at common end points agree, so that $\varsigma$ is continuous, and $\varsigma(U)\to0$ as $U\to\infty$.
The ranges of the last two branches, taken for $D=4,5,\dots$ in turn, cover $[\frac{15}4,\infty)$, and on this
half-line $\varsigma$ is alternately decreasing and constant. Thus $\varsigma$ is nonincreasing, so that $\sigma$
coincides with $\varsigma$; we keep both symbols, because the two functions play different r\^oles. For
$U\ge\frac72$ one checks that
\[
\varsigma(U)=\max_{D\ge4}\,\min\Bigl\{\frac1{D(D+1)},\ \frac{D+1-U}{(D+1)^2}\Bigr\},
\]
which is the form in which $\varsigma$ arises in \S\ref{s:exp}. In any case $\sigma$ is continuous and nonincreasing
with $\sigma(1)=\frac12$ and $\sigma(\theta)\to0$, and $\theta^*$ is well defined and nonincreasing. These functions are made explicit in \S\ref{s:eval}; in particular $\theta^*(t)\asymp 
t^{-1/2}$, so that the integral converges, and (Lemma~\ref{lem:I})
\begin{equation}\label{eq:I15}
I\bigl(\tfrac15\bigr)=\Lambda .
\end{equation}
The meaning of $\varsigma$ is as follows (Lemma~\ref{lem:saving}): if $m$ is a squarefree number composed of at most
$J$ primes exceeding $k$, and $q=X^U$ is a divisor of $m^k$ with $U>1$, then $\sum_{n\le X,\,(n,m)=1}e(an^k/q)\ll
X^{1-\varsigma(U)+\varepsilon}$ whenever $(a,q)=1$, up to a loss $c(k,\varepsilon)^J$ and a small loss depending on the
size of $m$. In the application $J$ is of order $\log X/\log\log X$, so that $c(k,\varepsilon)^J=X^{o(1)}$. Thus 
$X^{-\sigma(\theta)}$ is the saving that is available for all such moduli when $m\le X^{\theta/k}$, and $\theta^*(s)$ 
is the largest $\theta$ for which a saving $X^{-s}$ is guaranteed.

\begin{definition}[admissible parameters]\label{def:round}
For $\theta\ge1$ let
\[
\kappa(\theta):=\begin{cases}4,&\theta\le\frac94,\\[1pt] 8,&\frac94<\theta\le\frac{25}8,\\[1pt]
\max\{10,\theta+4\},&\theta>\frac{25}8,\end{cases}
\qquad
\varpi(\theta):=\begin{cases}\frac1{16},&\theta\le\frac{25}8,\\[1pt] \frac1{20},&\theta>\frac{25}8,\end{cases}
\]
and $\eta_k(\theta):=\theta\,\kappa(\theta)/k$. A real number $\Theta$ is called \emph{admissible for $k$} if
\[
\Theta\ge\tfrac94,\qquad \Theta\le\varpi(\Theta)\,k,\qquad \Theta(\Theta+4)<k .
\]
\end{definition}
For $k\ge37$ the admissible numbers form an interval with left end point $\frac94$. Its right end point is $k/16$ for $37\le k\le49$, then $\frac{25}8$ for $50\le k\le62$, then $k/20$ for $63\le k\le319$, and $a_k$ for $k\ge320$, where $a_k$
is the positive root of $a(a+4)=k$ (the point $a_k$ itself is excluded); the plateau at $\frac{25}8$ comes from the
jump of $\varpi$. Since $\kappa$ is nondecreasing 
and $\varpi$ is nonincreasing, an admissible $\Theta$ satisfies
\begin{equation}\label{eq:admcons}
\theta\le\varpi(\theta)\,k\qquad\text{and}\qquad \eta_k(\theta)\le\eta_k(\Theta)<1\qquad(1\le\theta\le\Theta);
\end{equation}
indeed $\eta_k(\Theta)\le\frac12$ if $\Theta\le6$, and $\eta_k(\Theta)=\Theta(\Theta+4)/k$ if $\Theta>6$. The 
number $\Theta$ will be the largest step size used in the iteration, and $\eta_k(\theta)$ bounds the relative loss in 
the saving $\sigma(\theta)$ that is caused by rounding. The requirement $\Theta\ge\frac94$ is a normalisation which 
keeps the two regimes of \S\ref{ss:origin} apart (see \eqref{eq:uzc}). The word \emph{admissible} is also used,
following \cite{BW2023}, for exponents (\S\ref{ss:arcs}), and in Appendix~\ref{s:appendix} for words; the object to
which it is applied shows which sense is meant. Next let
\begin{gather*}
R_k(\Theta):=\int_{9/5}^{\Theta}\frac{\mathrm{d}\bigl(-\log(1-\eta_k(\theta))\bigr)}{\theta},\\
C(h):=2+2\Lambda+\log\frac{45+6h-h^2}{(1-h)(5-h)}-\frac23\log\frac{15+2h}{15-3h}\qquad(0\le h<1).
\end{gather*}
The first of these is a Riemann--Stieltjes integral with respect to a nondecreasing function which has jumps at 
$\frac94$ and $\frac{25}8$; its closed form is given in Lemma~\ref{lem:R}. Note that $C(0)=C_0$. 
Finally let
\begin{equation}\label{eq:W}
\tau_k:=\frac1{9.027901\,k},\qquad
y_k(\Theta):=\frac{(1-\eta_k(\Theta))\,\sigma(\Theta)}{2\,\tau_k},\qquad
W_k(\Theta):=\frac2\Theta\,\log y_k(\Theta).
\end{equation}
The number $\tau_k$ is the exponent in a bound of Weyl type for smooth Weyl sums on the extreme minor arcs; it was
obtained by Br\"udern and Wooley \cite[Lemma~7.1]{BW2023} (see also Lemma~\ref{lem:height}). Note that $W_k(\Theta)$ is negative when $y_k(\Theta)<1$.

\begin{theorem}\label{thm:explicit}
Let $k\ge37$, let $\Theta$ be admissible for $k$, and put $h_k:=\frac{36}{5(k-1)}$. Then
\[
G(k)\le\Bigl\lfloor k\Bigl(C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr)\Bigr\rfloor+1 .
\]
Moreover $k\,C(h_k)\le C_0\,k+11$, so that $G(k)\le k\bigl(C_0-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)+12$.
\end{theorem}
The three terms depending on $\Theta$ are effects of finite $k$: steps larger than $\Theta$ are not used ($-2T$), 
moduli have to be rounded ($2R_k$), and the potential of \S\ref{s:pot} is needed down to the level $
\tau_k$, while the 
first two terms account for it only down to $\frac12(1-\eta_k(\Theta))\sigma(\Theta)=y_k(\Theta)\,\tau_k$
($W_k$). The term $W_k(\Theta)$ vanishes when $y_k(\Theta)
=1$, that is, when the saving available for the largest step 
is twice the Weyl exponent, and it is near this value of $\Theta$ that the bound is smallest. An admissible $\Theta$ 
is smaller than $\sqrt k$. For $\Theta=\lambda\sqrt k$ with a fixed $\lambda\in(0,1)$ one has $T(\Theta)\sim2/
\Theta$, 
$R_k(\Theta)\sim k^{-1/2}\log\frac{1+\lambda}{1-\lambda}$ and $W_k(\Theta)\ll1/
\Theta$, so that all three terms are of 
order $k^{-1/2}$; this leads to Theorem~\ref{thm:main} (see \S\ref{ss:large}). For $37\le k\le5000$ we evaluate the 
bound at an explicit $\Theta=\Theta^\sharp(k)$; see \S\ref{ss:moderate}.

For the representation of almost all natural numbers half as many $k$-th powers suffice, as far as the congruence
conditions permit. Recall the definition of $G^+(k)$ from \S\ref{s:intro}.

\begin{theorem}\label{thm:almostexplicit}
Let $k\ge37$, let $\Theta$ be admissible for $k$, and let $\ell$ be an integer with
\[
\ell>\tfrac12\,k\Bigl(C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr).
\]
Then there is a number $\delta>0$ with the following properties.

\textup{(i)} Suppose that $k$ is not a power of $2$. Then all natural numbers $n\le N$, with at most $O(N^{1-\delta})$
exceptions, are sums of $\ell$ $k$-th powers of natural numbers. In particular
\[
G^+(k)\le\Bigl\lfloor\tfrac12\,k\Bigl(C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr)\Bigr\rfloor+1 .
\]

\textup{(ii)} Suppose that $k$ is a power of $2$, and let $j$ be an integer with $1\le j\le\min\{\ell,4k\}$. Then all
natural numbers $n\le N$ with $n\equiv j\pmod{4k}$, with at most $O(N^{1-\delta})$ exceptions, are sums of $\ell$
$k$-th powers of natural numbers. In particular $G^+(k)\le\max\{\ell,4k\}$.
\end{theorem}
The proof is in \S\ref{ss:almost}. For $k=16$ and $k=32$ a result of the same kind as part~(ii) is
\cite[Theorem~9.2]{BW2023}. When $k$ is a power of $2$ and $\ell<4k$, the condition $j\le\ell$ in part~(ii)
cannot be omitted: an integer $n\equiv j\pmod{4k}$ with $1\le j<4k$ is not the sum of fewer than $j$ $k$-th powers
(Lemma~\ref{lem:cong}).

The mean value estimate behind Theorems~\ref{thm:explicit} and~\ref{thm:almostexplicit} is of independent interest,
and we state it separately. For $Q\ge1$ let $\mathfrak{M}(Q;P)$ be the set of all $\alpha\in\mathbb{T}$ for which there
are coprime integers $a$ and $q$ with $1\le q\le Q$ and $|q\alpha-a|\le QP^{-k}$, as in \S\ref{ss:arcs}.

\begin{theorem}\label{thm:mvexplicit}
Let $k\ge37$, let $\Theta$ be admissible for $k$, and let $s_1$ be a real number with
\[
s_1>k\Bigl(C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr).
\]
Put $\varrho^\dagger:=\min\{2,(s_1-k-5)/(2k)\}$. Then there are numbers $\eta_1>0$ and $\nu_1>0$, depending only on $k$,
$\Theta$ and $s_1$, with the following property. Let $0<\eta\le\eta_1$, and let
$f(\alpha):=\sum_{n\in\mathcal{A}(P,P^\eta)}e(\alpha n^k)$. Then, for all real $s\ge s_1$ and all large $P$:

\textup{(i)} One has $\displaystyle\int_{\mathbb{T}}|f(\alpha)|^s\,\mathrm{d}\alpha\asymp P^{s-k}$.

\textup{(ii)} For $Q\ge1$ one has
\[
\int_{\mathbb{T}\setminus\mathfrak{M}(Q;P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k}\bigl(Q^{-\varrho^\dagger}
+P^{-\nu_1}\bigr).
\]

The implied constants depend on $k$, $\Theta$, $s_1$, $s$ and $\eta$.
\end{theorem}
The proof is in \S\ref{ss:mvproof}. One has $\varrho^\dagger>1.5$, since $s_1>4.19\,k$ (\S\ref{ss:arcs}), and $\varrho^\dagger=2$
when $s_1\ge5k+5$. For smaller orders $s$, Corollary~\ref{cor:moment} provides bounds of the shape
$P^{s-k+\Delta+\varepsilon'}$, in which $\Delta$ is determined by the function $\mathcal{G}$ of \S\ref{s:pot}, and
which hold uniformly for sums over smooth numbers with arbitrary coefficients of modulus at most $1$; such a bound is
used in the proof of Theorem~\ref{thm:fracexplicit}. For the arcs of a given height, Proposition~\ref{prop:dyadic}
gives bounds of the type of \cite[Theorem~5.2]{BW2023}. The following corollary makes the condition on $s_1$ explicit;
here $\Theta=\Theta^\sharp(k)$ is the number defined in \S\ref{ss:moderate}.

\begin{corollary}\label{cor:mvranges}
Let $k\ge37$. The conclusions of Theorem~\textup{\ref{thm:mvexplicit}} hold with $\Theta=\Theta^\sharp(k)$ and
$s_1=A_1k+A_2\sqrt k$ whenever $k\ge k_1$ and $(k_1,A_1,A_2)$ is one of the columns of the following table; in all
these cases $\varrho^\dagger=2$.
\[
\begin{array}{c|ccccccc}
k_1&37&37&76&132&215&243&12500\\\hline
A_1&7.39&C_0&7&C_0&C_0&6.5&C_0\\
A_2&0&7&0&4&3&0&2
\end{array}
\]
For $k\ge5000$ they hold with $s_1=C_0k+1.572\sqrt k+4\log k+10$. Moreover, for every $\varepsilon_0>0$ there is a
number $k_0(\varepsilon_0)$ such that for $k\ge k_0(\varepsilon_0)$ they hold with $\Theta=0.90478\sqrt k$ and
$s_1=C_0k+(1.5712+\varepsilon_0)\sqrt k$.
\end{corollary}
The proof is in \S\ref{ss:large}.

For the fractional parts of $\alpha n^k$ the general statement is as follows. Recall that $\|x\|$ denotes the
distance from $x$ to the nearest integer, and that $\tau_k=1/(9.027901\,k)$, so that $4.5139505\,k=1/(2\tau_k)$.

\begin{theorem}\label{thm:fracexplicit}
Let $k\ge37$, let $\Theta$ be admissible for $k$, let $b>0$, and let $s_0\ge\frac52k$ be a natural number with
\[
2s_0>k\Bigl(C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr)-\frac{2k}{\Theta}\Bigl(1+\log\frac{9.027901\,\Theta\,b}
{2}\Bigr).
\]
Let $\rho$ be a real number with
\[
\rho<\frac{1}{2s_0+(1+b)\cdot4.5139505\,k} .
\]
Then there is a number $N_0$ such that $\min_{1\le n\le N}\|\alpha n^k\|<N^{-\rho}$ for all real numbers $\alpha$
and all $N\ge N_0$.
\end{theorem}
The proof is in \S\ref{ss:frac}. The number $b$ is the exponent by which the moment of order $2s_0$ of $f$ is allowed
to exceed its expected size. Apart from the rounding of $s_0$, the best choice is $b=4/(9.027901\,\Theta)$, at which
the derivative of the function
\[
b\mapsto-\frac{2k}{\Theta}\log b+4.5139505\,bk
\]
vanishes. For this choice the second term on the right of the condition on $s_0$ equals $2(1+\log2)\,k/\Theta$,
and one has $b\cdot4.5139505\,k=2k/\Theta$. With $\Theta$ of order $\sqrt k$ this gives exponents $\rho$ for which
$1/\rho$ is $(C_0+4.5139505)k+O(\sqrt k)$; they are evaluated in Proposition~\ref{prop:fracvalues}.

\subsection{Where the constant comes from}\label{ss:origin}
The following heuristic computation explains the shape of Theorem~\ref{thm:explicit}; it is not used in the proofs. In 
the notation of \S\ref{ss:method}, let $D(X,W)$ be $X^k$ times the measure of the set of $\alpha\in\mathbb{T}$ at 
which a sum over the smooth numbers up to $X=P^x$, with coefficients of modulus at most $1$, has modulus at least
$X/W$, where $W=P^\lambda$. The trivial bound is 
$D(X,W)\le X^k$, and the truth should be $D(X,W)\approx W^{2k}$ for small $W$. Write $z:=\lambda/x$, so that $W=X^z$, 
and suppose that $D(X,W)\le P^{k\lambda\,\mathcal{G}(z)}$ for some function $\mathcal{G}$. Two kinds of information are available.

(i) Chebyshev's inequality and the sharpest known mean values for smooth Weyl sums give 
$\mathcal{G}(z)\le\Psi(z):=2+\log\frac{1-z}{z}$ for $0<z\le\frac12$ (Lemma~\ref{lem:apriori}).

(ii) A fibre step with a divisor $d\approx X^{\theta/k}$ bounds the quantity $D(X,W)$ by $W^2D(X/d,W)$ 
(Lemma~\ref{lem:iter}). It is permitted when $W^2$ is smaller than the saving $X^{\sigma(\theta)}$ in the complete 
sums (Proposition~\ref{prop:fibre}), that is, when $\sigma(\theta)\ge2z$. The step replaces $(x,\lambda)$ by 
$(x(1-\theta/k),\lambda)$, and so it is consistent with the bound $P^{k\lambda \mathcal{G}(z)}$ if
$2\lambda+k\lambda\,\mathcal{G}\bigl(z/(1-\theta/k)\bigr)\le k\lambda\,\mathcal{G}(z)$; for large $k$ this means $-z\mathcal{G}'(z)\ge2/
\theta$. The 
best choice is the largest permitted step, namely $\theta=\theta^*(2z)$.

The corresponding quantity for $\Psi$ is $-z\Psi'(z)=1/(1-z)$, and one checks from Lemma~\ref{lem:theta} that 
$2/\theta^*(2z)<1/(1-z)$ exactly when $z<\frac1{10}$. The best strategy is therefore to use (i) for $z\ge\frac1{10}$ 
and (ii) for $z<\frac1{10}$, which leads to
\[
\mathcal{G}(z)=\Psi\bigl(\tfrac1{10}\bigr)+2\int_{z}^{1/10}\frac{\mathrm{d} u}{u\,\theta^*(2u)}\ \longrightarrow\ 2+\log 9+2\,I
\bigl(\tfrac15\bigr)=2+\log9+2\Lambda\qquad(z\to0).
\]
Consequently $\int_{\mathbb{T}}|f|^r\,\mathrm{d}\alpha\ll P^{r-k+\varepsilon}$ should hold as soon as $r>k(2+\log 
9+2\Lambda)$. As the circle method for smooth Weyl sums needs nothing beyond a mean value estimate of this kind
(\S\ref{s:circle}), only $o(k)$ further variables are needed, and this gives $G(k)\le(C_0+o(1))k$ with
$C_0=(2+\log 9)+2\Lambda$.

In reality only steps with $\theta\le\Theta$ can be used, for some $\Theta$ which in
Theorem~\ref{thm:explicit} must be smaller than $k^{1/2}$ because of the rounding of moduli. Then $-z\mathcal{G}'(z)=2/\Theta$ for small $z$, so that $\mathcal{G}(z)$ grows like 
$(2/\Theta)\log(1/z)$ and is unbounded. However, on the extreme minor arcs, to which the other arcs are reduced by rescaling, a product of $t$ factors $f$ saves a factor $P^{t\tau_k}$, by the bound of Weyl type, and to exploit this one only needs 
$k\lambda\,\mathcal{G}(\lambda)\le r\lambda+b$ for $0<\lambda\le1$, with some $b<t\tau_k$. This is the origin of the terms 
$-2T(\Theta)$ and $W_k(\Theta)$: the former is the part of the integral above that is saved by stopping at 
$\sigma(\Theta)$, and the latter is what the tail of $\mathcal{G}$ costs, in units of $k$ variables, after an optimal choice of 
$b$ and $t$. The outcome is simply that $r+t$ must exceed $k\,\mathcal{G}(\tau_k)$, when $\tau_k$ lies in the range 
$z\le\frac12\sigma(\Theta)$ in which $-z\mathcal{G}'(z)=2/\Theta$: levels $|f|>P^{1-\tau_k}$ do not occur on the extreme minor 
arcs, so the potential is needed only for $z\ge\tau_k$. (When $\tau_k$ is larger than $\frac12\sigma(\Theta)$, the 
bound of Theorem~\ref{thm:explicit} is $k$ times the value at $\tau_k$ of the linear function of $\log z$ that 
coincides with $\mathcal{G}$ for $z\le\frac12\sigma(\Theta)$; this is larger than $k\,\mathcal{G}(\tau_k)$.) Thus the exponent of the 
bound of Weyl type enters the number of variables only through the value of $\mathcal{G}$ at that exponent; see 
\S\ref{ss:decide}.

\section{Setup}\label{s:setup}
In \cite{CD2026} the variables are products of primes taken from a large number of disjoint intervals of increasing
size, one from each, multiplied by a smooth number. We use the smooth numbers themselves: the integers $n\le P$ all of
whose prime factors are at most $R=P^\eta$, where $\eta$ is a small positive number. What the method needs of a
variable $n$ is a divisor of any prescribed size that is coprime to its cofactor and composed of primes that are not
too small. All but a sparse set of smooth numbers have such divisors (Lemmas~\ref{lem:window} and~\ref{lem:resid}).
The decomposition of a sum over smooth numbers by means of these divisors is not of the shape of the sum one starts
with, because an integer has many divisors of a given size; it involves weights (Lemma~\ref{lem:decomp}). We therefore
work throughout with sums over smooth numbers with arbitrary coefficients of modulus at most $1$.

\subsection{Parameters and sets}\label{ss:params}
Throughout \S\S\ref{s:setup}--\ref{s:circle} we fix an integer $k\ge 37$ and a number $\Theta$ that is admissible for
$k$. The parameters are chosen in the following order. First
\begin{equation}\label{eq:params}
\begin{gathered}
0<\delta_0<\min\bigl\{\tfrac1{40},\tfrac12(1-\eta_k(\Theta))\bigr\},\qquad 0<\varepsilon_2\le\min\bigl\{\tfrac1{100},
\delta_0\bigr\},\\
0<\gamma\le\frac{1}{100\,k},\qquad
0<\varepsilon\le\tfrac12\delta_0\,\sigma(\Theta).
\end{gathered}
\end{equation}
In \S\S\ref{s:setup}--\ref{s:pot} the numbers $\gamma$ and $\varepsilon$ are arbitrary numbers satisfying
\eqref{eq:params}; in \S\ref{s:circle} they are taken small in terms of the number of variables. The bound
$\gamma\le1/(100k)$ is imposed for convenience only; the proofs do not use it in an essential way. Next, we suppose that $\eta$ is a positive number that is sufficiently small in terms of $k$, $\Theta$, $\delta_0$, $\varepsilon_2$, $\gamma$ and
$\varepsilon$; in particular
\begin{equation}\label{eq:eta}
\eta\le\frac{3\gamma\,\varepsilon_2}{k}.
\end{equation}
Finally, we suppose that $P$ is a real number that is sufficiently large in terms of all the preceding parameters, and
\[
R:=P^{\eta},\qquad L:=\log P,\qquad p_0:=L^3 .
\]

For real $X\ge1$ let $\mathcal{W}(X)$ be the set of functions $a:\mathbb{N}\to\mathbb{C}$ with $|a(n)|\le1$ for all
$n$ and $a(n)=0$ unless $n\in\mathcal{A}(X,R)$, that is, unless $n\le X$ and $n$ has no prime factor exceeding $R$. For
$a\in\mathcal{W}(X)$ we put
\[
F_a(\alpha):=\sum_{n}a(n)\,e(\alpha n^k),
\]
and for $W>0$
\[
D(X,W):=\sup_{a\in\mathcal{W}(X)}X^k\operatorname{meas}\{\alpha\in\mathbb{T}:\ |F_a(\alpha)|\ge X/W\}.
\]
The exponential sum of our theorems is
\[
f(\alpha):=\sum_{n\in\mathcal{A}(P,R)}e(\alpha n^k),
\]
which is $F_a$ for the indicator function $a$ of $\mathcal{A}(P,R)$. As $|F_a|\le X$, one has $D(X,W)\le X^k$,
and $D(X,W)=0$ when $W<1$. The class $\mathcal{W}(X)$ is closed under the operations that occur below. Let
$a\in\mathcal{W}(X)$ and $e\in\mathbb{N}$, and let $b:\mathbb{N}\to\mathbb{C}$ satisfy $|b|\le1$. Then the function
$n\mapsto a(n)b(n)$ belongs to $\mathcal{W}(X)$, and $y\mapsto a(ey)b(y)$ belongs to $\mathcal{W}(X/e)$, because
$ey\in\mathcal{A}(X,R)$ implies that $y\in\mathcal{A}(X/e,R)$.

\subsection{Usable primes, and the decomposition}\label{ss:usable}
We call a prime $p$ \emph{usable} if $p_0<p\le R$, and for $n\in\mathbb{N}$ we let $\mathfrak{u}(n)$ denote the product
of the usable primes that divide $n$ exactly once. The moduli to which \S\S\ref{s:exp} and~\ref{s:fibre} will be
applied are squarefree divisors of the numbers $\mathfrak{u}(n)$. A squarefree number $d$ all of whose prime factors
are usable divides $\mathfrak{u}(n)$ if and only if $d\mid n$ and $(d,n/d)=1$.

\begin{lemma}[divisors in a window]\label{lem:window}
Let $1<A_1\le A_2$ with $A_2\ge RA_1$. Every squarefree number $v\ge A_2$ without prime factors exceeding $R$ has a
divisor $d$ with $A_1\le d\le A_2$.
\end{lemma}
\begin{proof}
Let $p_1<\dots<p_t$ be the prime factors of $v$, and put $\pi_i:=p_1\cdots p_i$ for $0\le i\le t$. Then
$\pi_0=1<A_1$ and $\pi_t=v\ge A_2$. Let $i$ be the least index with $\pi_i\ge A_1$. Then $i\ge1$, and
$\pi_i=\pi_{i-1}p_i<A_1R\le A_2$.
\end{proof}

\begin{lemma}[few usable primes]\label{lem:resid}
For $X\ge1$ and $A\ge1$, one has
\[
\#\{n\in\mathcal{A}(X,R):\ \mathfrak{u}(n)<A\}\le228\,\mathrm{e}^{10L^{3/4}}X^{3/4}A^{1/4}.
\]
\end{lemma}
\begin{proof}
Let $n\in\mathcal{A}(X,R)$ and $v(n):=n/\mathfrak{u}(n)$. Every prime factor of $v(n)$ is either at most $p_0$, or a
usable prime that divides $v(n)$ at least twice. Hence $v(n)=bs$, where $b$ has no prime factor exceeding $p_0$ and $s$
is squarefull. As $n\mapsto(\mathfrak{u}(n),v(n))$ is injective, the left hand side is at most
$\sum_{1\le w<A}\mathcal{V}(X/w)$, where $\mathcal{V}(V)$ is the number of pairs $(b,s)$ of this kind with $bs\le V$.
By Rankin's device, we have
\[
\mathcal{V}(V)\le V^{3/4}\sum_bb^{-3/4}\sum_ss^{-3/4}
=V^{3/4}\prod_{p\le p_0}\bigl(1-p^{-3/4}\bigr)^{-1}\prod_p\Bigl(1+\frac{p^{-3/2}}{1-p^{-3/4}}\Bigr).
\]
We have $p^{-3/4}\le2^{-3/4}<0.6$, and $-\log(1-t)\le2.5\,t$ for $0\le t\le0.6$; moreover
$1/(1-p^{-3/4})<2.5$. So the two products are at most
\begin{gather*}
\exp\Bigl(2.5\sum_{2\le l\le p_0}l^{-3/4}\Bigr)\le\mathrm{e}^{10\,p_0^{1/4}}=\mathrm{e}^{10L^{3/4}}\qquad
\text{and}\\
\exp\Bigl(2.5\sum_{l\ge2}l^{-3/2}\Bigr)=\mathrm{e}^{2.5(\zeta(3/2)-1)}<57,
\end{gather*}
respectively. Finally $\sum_{1\le w<A}w^{-3/4}\le4A^{1/4}$.
\end{proof}

For $a\in\mathcal{W}(X)$ and $e\in\mathbb{N}$ we write $a_{[e]}(y):=a(ey)$, so that $a_{[e]}\in\mathcal{W}(X/e)$, and
for $d\in\mathbb{N}$ we let $a^{(d)}(n):=a(n)$ if $(n,d)=1$ and $a^{(d)}(n):=0$ otherwise. The next lemma replaces the
identity by which, in \cite{CD2026}, a sum over the variables is split according to the prime factors of a given size.

\begin{lemma}[decomposition]\label{lem:decomp}
Let $X\ge1$, let $1<A_1\le A_2$ with $A_2\ge RA_1$, let $\mathcal{D}$ be the set of the squarefree numbers
$d\in[A_1,A_2]$ all of whose prime factors are usable, and for $n\in\mathbb{N}$ let
$\mathcal{D}(n):=\{d\in\mathcal{D}:\ d\mid\mathfrak{u}(n)\}$. Let $a\in\mathcal{W}(X)$. Put $a_1(n):=a(n)$ if
$\mathfrak{u}(n)\ge A_2$ and $a_1(n):=0$ otherwise, and for $d\in\mathcal{D}$ let
\[
a_d^*(y):=\begin{cases}a(dy)/\#\mathcal{D}(dy),&(y,d)=1\text{ and }\mathfrak{u}(dy)\ge A_2,\\ 0,&\text{otherwise}.
\end{cases}
\]

\textup{(a)} One has $a_d^*\in\mathcal{W}(X/d)$ for $d\in\mathcal{D}$, and
\[
F_{a_1}(\alpha)=\sum_{d\in\mathcal{D}}F_{a_d^*}(d^k\alpha),\qquad|F_a(\alpha)-F_{a_1}(\alpha)|\le228\,
\mathrm{e}^{10L^{3/4}}X^{3/4}A_2^{1/4}\qquad(\alpha\in\mathbb{T}).
\]

\textup{(b)} Let $d$ be a squarefree number. Then
\[
F_a(\alpha)-F_{a^{(d)}}(\alpha)=\sum_{\substack{e\mid d\\ e>1}}\bigl(-\mu(e)\bigr)F_{a_{[e]}}(e^k\alpha).
\]
\end{lemma}
\begin{proof}
(a) If $\mathfrak{u}(n)\ge A_2$, then $\mathcal{D}(n)\ne\emptyset$, by Lemma~\ref{lem:window} applied to
$v=\mathfrak{u}(n)$, since every divisor of $\mathfrak{u}(n)$ is squarefree and composed of usable primes. Hence
\[
F_{a_1}(\alpha)=\sum_{\mathfrak{u}(n)\ge A_2}a(n)e(\alpha n^k)\sum_{d\in\mathcal{D}(n)}\frac1{\#\mathcal{D}(n)}.
\]
For $d\in\mathcal{D}$ the condition $d\in\mathcal{D}(n)$ means that $n=dy$ with $(y,d)=1$. Interchanging the
summations gives the identity. If $a_d^*(y)\ne0$, then $a(dy)\ne0$, so that $dy\in\mathcal{A}(X,R)$ and
$y\in\mathcal{A}(X/d,R)$; thus $a_d^*\in\mathcal{W}(X/d)$. Finally $F_a-F_{a_1}$ is a sum over the
$n\in\mathcal{A}(X,R)$ with $\mathfrak{u}(n)<A_2$ with coefficients of modulus at most $1$, and Lemma~\ref{lem:resid}
applies.

(b) Since $\mathbf 1_{(n,d)>1}=-\sum_{e\mid(n,d),\,e>1}\mu(e)$, the left hand side equals
\[
\sum_{\substack{e\mid d\\ e>1}}\bigl(-\mu(e)\bigr)\sum_{e\mid n}a(n)\,e(\alpha n^k),
\]
and the inner sum is $F_{a_{[e]}}(e^k\alpha)$.
\end{proof}

\emph{Convention.} From now on, implied constants may depend on $k$, $\Theta$, $\delta_0$, $\varepsilon_2$, $\gamma$,
$\varepsilon$ and $\eta$, but never on $P$, on $X$, $W$ and $\alpha$, or on the coefficients $a\in\mathcal{W}(X)$. In
\S\ref{s:exp} the dependence is stated in each lemma. In \S\S\ref{s:exp} and~\ref{s:fibre}, which do not depend on the
present section, the letter $m$ denotes a squarefree modulus; the moduli to which these sections are applied are the
numbers $d\in\mathcal{D}$ of Lemma~\ref{lem:decomp}. Such a modulus has $O(\log P/\log\log P)$ prime factors, which is
why the dependence of the constants of \S\ref{s:exp} on the number of prime factors of $m$ is made explicit there.

\section{Exponential sums to moduli dividing \texorpdfstring{$m^k$}{m\textasciicircum k}}\label{s:exp}
The results of this section do not depend on the choices made in \S\ref{s:setup}: here $k\ge3$ and $J\ge1$ are 
arbitrary integers, the number $X\ge2$ is real, and $m$ is a squarefree natural number with at most $J$ prime factors, all 
exceeding $k$. We write
\[
\vartheta:=\frac{\log m}{\log X}.
\]
Further $q$ is a divisor of $m^k$ with $q>X$, we write $U:=\log q/\log X$ (so that $1<U\le k\vartheta$) and $e_p:=v_p(q)$ for $p\mid m$, the integer $a$ is coprime to $q$, and
\[
\mathcal{S}:=\sum_{\substack{n\le X\\(n,m)=1}}e\Bigl(\frac{an^k}{q}\Bigr).
\]
Implied constants in this section depend at most on $k$ and, where it occurs, on $\varepsilon$, except that they may
contain a factor $c^J$, where $c$ depends on $k$ and $\varepsilon$ only; this is explained at the end of the section.
The moduli to which these results will be applied have $O(\log X/\log\log X)$ prime factors, so that such a factor is
$X^{o(1)}$. In
\cite[Lemma~3.1]{CD2026}, the sum $\mathcal{S}$ is bounded by splitting it into residue classes modulo a suitable 
divisor $A$ of a power of $m$ and applying a Weyl-type estimate \cite[Theorem~5]{Bou2017} to each class. We use two 
other devices. The first is van der Corput differencing with shifts that are multiples of divisors of $q$, followed by 
completion; this is in the spirit of the $q$-analogue of van der Corput's method \cite{HB1978,GR1990} and of its 
$p$-adic versions \cite{Mil2016}. The second also uses the progressions $n_0+Ay$ with a suitable modulus $A$, as in
the work of Postnikov and Gallagher \cite{Gal1972} on character sums to powerful moduli, but applies Vinogradov's mean
value theorem to all of them simultaneously. Moreover the initial term $n_0$ is not confined to a set of
representatives of the residue classes modulo $A$: it runs over an interval of length about $2X$, so that every $n$
is represented about $X/A$ times, and the resulting average over $n_0$ brings the second coefficient of the
polynomials involved into play. The second device is the better one for large $U$; see \S\ref{ss:inter} for a
comparison with the method of \cite{CD2026}.

\begin{lemma}[local sums]\label{lem:local}
Let $p>k$ be prime, let $e\ge1$ and $d$ be integers with $2\le d\le k$, let $\ell\in\mathbb{Z}$, and let $f\in
\mathbb{Z}[t]$ be a polynomial all of 
whose coefficients agree modulo $p$ with those of $ct^d$, where $p\nmid c$. Then
\[
\Bigl|\sum_{\substack{n\bmod p^e\\ p\nmid n}}e\Bigl(\frac{f(n)+\ell n}{p^e}\Bigr)\Bigr|\le d\,p^{e/2}.
\]
\end{lemma}
\begin{proof}
Put $f_\ell:=f+\ell t$. Then $f_\ell'\equiv cd\,t^{d-1}+\ell$ and $f_\ell''\equiv cd(d-1)t^{d-2}\pmod p$, and $p\nmid cd(d-1)$ 
because $2\le d\le k<p$. Hence $f_\ell''(y)\not\equiv0\pmod p$ whenever $p\nmid y$, and the congruence $f_\ell'(y)\equiv0\pmod 
p$ has at most $d-1$ solutions with $p\nmid y$, all of them simple.

For $e=1$ the reduction of $f_\ell$ modulo $p$ has degree $d$ with $2\le d<p$, so the complete sum $\sum_{n\bmod 
p}e(f_\ell(n)/p)$ is at most $(d-1)\sqrt p$ in modulus by Weil's bound \cite{Wei1948}; removing the term $n=0$ costs at
most $1$, and $(d-1)\sqrt p+1\le d\sqrt p$.

Let $e\ge2$ and $u:=\lfloor e/2\rfloor$. Write $n=y+p^{u}t$ with $y$ modulo $p^{u}$, $p\nmid y$, and $t$ 
modulo $p^{e-u}$. As $3u\ge e$, Taylor's formula gives $f_\ell(n)\equiv f_\ell(y)+f_\ell'(y)p^u
t+\tfrac12f_\ell''(y)p^{2u}t^2\pmod{p^e}$; here $\frac12f_\ell''=f_\ell^{(2)}/2!$ is a polynomial with integer
coefficients, and so are the polynomials $f_\ell^{(i)}/i!$ that give the terms with $i\ge3$, which vanish modulo
$p^e$ because $iu\ge3u\ge e$. If $e=2u$, the sum over $t$ is $p^u$ when $p^u\mid f_\ell'(y)$ and 
$0$ otherwise. If $e=2u+1$, write $t=t_0+pt_1$ with $t_0$ modulo $p$ and $t_1$ modulo $p^u$. The sum over 
$t_1$ vanishes unless $p^u\mid f_\ell'(y)$, and if $f_\ell'(y)=p^u w$ then the sum over $t$ equals $p^u$ times the 
quadratic Gauss sum $\sum_{t_0\bmod p}e\bigl((wt_0+\tfrac12f_\ell''(y)t_0^2)/p\bigr)$, which has modulus $\sqrt p$ since 
$p$ is odd and $p\nmid f_\ell''(y)$. As the roots of $f_\ell'$ modulo $p$ with $p\nmid y$ are simple and at most
$d-1$ in number (first paragraph), Hensel's lemma shows that there are at most $d-1$ residues $y$ modulo $p^u$ with
$p\nmid y$ and $p^u\mid f_\ell'(y)$. In both cases the sum in question is at most $(d-1)p^{e/2}$ in modulus.
\end{proof}

\begin{lemma}[completion]\label{lem:compl}
Let $q_1\mid m^k$ and $(a_1,q_1)=1$, let $d$ be an integer with $2\le d\le k$, and let $f\in\mathbb{Z}[t]$ be such that for every prime $p
\mid q_1$ 
the coefficients of $f$ agree modulo $p$ with those of $c_pt^d$, where $p\nmid c_p$. Then for every interval 
$\mathcal{I}$ of length at most $X$, one has
\[
\sum_{\substack{n\in\mathcal{I}\\(n,m)=1}}e\Bigl(\frac{a_1 f(n)}{q_1}\Bigr)\ll Xq_1^{-1/2}+q_1^{1/2}\log(2q_1m).
\]
\end{lemma}
\begin{proof}
Let $m_0$ be the product of the primes dividing $m$ but not $q_1$, and $q_2:=q_1m_0$. The function 
$\psi(n):=e(a_1 f(n)/q_1)\mathbf 1_{(n,m)=1}$ has period $q_2$, so that $\psi(n)=\sum_{\ell\bmod q_2}\widehat\psi(\ell)e(
\ell 
n/q_2)$ with $\widehat\psi(\ell)=q_2^{-1}\sum_{n\bmod q_2}\psi(n)e(-\ell n/q_2)$. By the Chinese remainder theorem, the number $q_2\widehat\psi(\ell)$ is a product of local sums, one for each prime $p\mid m$. For $p\mid q_1$ the local sum is of 
the type treated in Lemma~\ref{lem:local}, with modulus $p^{e}$, $e=v_p(q_1)$, and with a multiple of $f$ by an
integer prime to $p$ in place of $f$; it is at most $kp^{e/2}$ in modulus. For $p\mid m_0$ it is the Ramanujan sum $\sum_{n\bmod 
p,\,p\nmid n}e(\ell' n/p)$ with $(\ell',p)=(\ell,p)$, which is at most $(\ell,p)$ in modulus. Hence 
$|\widehat\psi(\ell)|\le k^Jq_1^{1/2}(\ell,m_0)/q_2$. We take the representatives $\ell$ with $|\ell|\le(q_2-1)/2$,
which is possible as $q_2$ is odd. Since
\[
\Bigl|\sum_{n\in\mathcal{I}}e\Bigl(\frac{\ell n}{q_2}\Bigr)\Bigr|\le\min\Bigl\{X+1,\frac1{2\|\ell/q_2\|}\Bigr\}=
\min\Bigl\{X+1,\frac{q_2}{2|\ell|}\Bigr\},
\]
the sum in question is at most
\[
k^Jq_1^{1/2}\Bigl(\frac{X+1}{q_1}+\sum_{1\le\ell\le q_2/2}\frac{(\ell,m_0)}{\ell}\Bigr)\le k^J\bigl((X+1)q_1^{-1/2}
+2^Jq_1^{1/2}(1+\log q_2)\bigr),
\]
because $\sum_{\ell\le q_2/2}(\ell,m_0)/\ell\le\sum_{g\mid m_0}\sum_{\ell'\le q_2/(2g)}1/\ell'$ and $m_0$ has at most
$2^J$ divisors. This gives the lemma, since $X+1\le2X$ and $q_2\le q_1m$. The case $q_1=1$, in which the hypothesis
on $f$ is void, is included; it is needed in Lemma~\ref{lem:vdc}(ii).
\end{proof}

We shall use the following form of the Weyl--van der Corput inequality. Let $(\xi_n)_{n\in\mathbb{Z}}$ be complex 
numbers with $\xi_n=0$ for $n\notin[1,X]$, and let $A,Y\in\mathbb{N}$ with $AY\le X$. Then
\begin{equation}\label{eq:WvdC}
\Bigl|\sum_n\xi_n\Bigr|^2\le\frac{2X}{Y}\sum_{|y|<Y}\Bigl|\sum_n\xi_{n+yA}\overline{\xi_n}\Bigr| .
\end{equation}
Indeed, one has $Y\sum_n\xi_n=\sum_{n}\sum_{0\le y<Y}\xi_{n+yA}$, where $n$ runs over the integers in $(-AY,X]$, of which 
there are at most $2X$. By Cauchy's inequality
\[
Y^2\Bigl|\sum_n\xi_n\Bigr|^2\le2X\sum_n\Bigl|\sum_{0\le y<Y}\xi_{n+yA}\Bigr|^2=2X\sum_{|y|<Y}(Y-|y|)\sum_n\xi_{n+yA}
\overline{\xi_n},
\]
which gives \eqref{eq:WvdC}.

\begin{lemma}[differencing]\label{lem:vdc}
\textup{(i)} One has $\mathcal{S}\ll q^{1/2}\log(2qm)$.

\textup{(ii)} Let $1\le j\le k-2$ and $U\ge j+2^{-j}$, and put $\varrho:=(j+2-U)/(2^{j+2}-2)$. If 
$\varrho\ge\vartheta$, then
\[
\mathcal{S}\ll X^{1-\varrho+\vartheta/2}\log(2qm).
\]
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{lem:compl} with $q_1=q$, $a_1=a$ and $f=t^k$, since $X<q$.

(ii) Note that $\varrho\ge\vartheta>0$. The hypothesis $U\ge j+2^{-j}$ is equivalent to $2^{j+1}\varrho\le1$, so the 
numbers $\mu_i:=(1-2^i\varrho)/U$ $(1\le i\le j)$ are positive. Put
\[
s_{i,p}:=\max\{1,\lceil\mu_ie_p\rceil\},\qquad A_i:=\prod_{p\mid m}p^{s_{i,p}},\qquad Y_i:=\lfloor X/A_i\rfloor .
\]
Then $A_i\le q^{\mu_i}m=X^{1-2^i\varrho+\vartheta}\le X^{1-\varrho}$, so that $Y_i\ge1$ and 
$Y_i\ge\frac12X^{2^i\varrho-\vartheta}$. Every prime dividing $m$ divides every $A_i$; hence a shift $n\mapsto n
+yA_i$ 
preserves the condition $(n,m)=1$. For $0\le i\le j$ and a tuple $\mathbf y=(y_1,\dots,y_i)$ of integers let
$\Delta_{\mathbf y}$ be the $i$-fold difference of $an^k/q$ with the steps $y_1A_1,\dots,y_iA_i$, that is,
\[
\Delta_{\mathbf y}(n):=\frac aq\sum_{\boldsymbol\epsilon\in\{0,1\}^i}(-1)^{i-\epsilon_1-\dots-\epsilon_i}\bigl(n+
\epsilon_1y_1A_1+\dots+\epsilon_iy_iA_i\bigr)^k,
\]
let $\mathcal{I}_{\mathbf y}$ be the set of real numbers $n$ such that $n+\epsilon_1y_1A_1+\dots+\epsilon_iy_iA_i\in
[1,X]$ for every $\boldsymbol\epsilon\in\{0,1\}^i$, which is an interval contained in $[1,X]$, and put
\[
\mathcal{S}_{\mathbf y}:=\sum_{\substack{n\in\mathcal{I}_{\mathbf y}\\(n,m)=1}}e\bigl(\Delta_{\mathbf y}(n)\bigr);
\]
thus $\mathcal{S}_{\mathbf y}=\mathcal{S}$ when $i=0$. We show by induction on $i$ that
\begin{equation}\label{eq:vdc}
|\mathcal{S}|^{2^i}\ll X^{2^i}\sum_{l=1}^{i}Y_l^{-2^{i-l}}+\frac{X^{2^i-1}}{Y_1\cdots Y_i}
\sum_{\substack{\mathbf y=(y_1,\dots,y_i)\\0<|y_l|<Y_l}}|\mathcal{S}_{\mathbf y}|\qquad(1\le i\le j).
\end{equation}
Let $1\le i\le j$, and let $\mathbf y'=(y_1,\dots,y_{i-1})$. We apply \eqref{eq:WvdC}, with $A=A_i$ and $Y=Y_i$, to
the numbers $\xi_n:=e(\Delta_{\mathbf y'}(n))$ for $n\in\mathcal{I}_{\mathbf y'}$ with $(n,m)=1$, and $\xi_n:=0$ for
all other $n$. Since $(n+y_iA_i,m)=(n,m)$, and since $\Delta_{\mathbf y'}(n+y_iA_i)-\Delta_{\mathbf y'}(n)=
\Delta_{\mathbf y}(n)$ with $\mathbf y=(y_1,\dots,y_i)$, the inner sum on the right of \eqref{eq:WvdC} is
$\mathcal{S}_{\mathbf y}$ when $y_i\ne0$, and it is $\sum_n|\xi_n|^2\le X$ when $y_i=0$. Hence
\[
|\mathcal{S}_{\mathbf y'}|^2\le\frac{2X^2}{Y_i}+\frac{2X}{Y_i}\sum_{0<|y_i|<Y_i}|\mathcal{S}_{(y_1,\dots,y_i)}| .
\]
For $i=1$ this is \eqref{eq:vdc}. For $2\le i\le j$ we square \eqref{eq:vdc} for $i-1$, apply Cauchy's inequality to
the sum over the at most $2^{i-1}Y_1\cdots Y_{i-1}$ tuples $\mathbf y'$, and insert the last display; this gives
\eqref{eq:vdc} for $i$. From now on let $i=j$ in \eqref{eq:vdc}, and let $\mathbf y=(y_1,\dots,y_j)$. Expanding
$\Delta_{\mathbf y}$ by the multinomial theorem, only the monomials containing every step $y_iA_i$ survive, so that
\[
\Delta_{\mathbf y}(n)=\frac{a\,y_1\cdots y_j\,A_1\cdots A_j}{q}\,f_{\mathbf y}(n),\qquad f_{\mathbf y}\in
\mathbb{Z}[t],
\]
and the coefficients of $f_{\mathbf y}$ agree with those of $\frac{k!}{(k-j)!}\,t^{k-j}$ modulo every prime $p
\mid m$, 
because every other term carries a further factor $y_iA_i$. Note that $p\nmid k!$ and $k-j\ge2$. Let 
$q_A:=q/(q,A_1\cdots A_j)$. A prime dividing $q_A$ does not divide $A_1\cdots A_j/(q,A_1\cdots A_j)$, so the reduced 
denominator of $ay_1\cdots y_jA_1\cdots A_j/q$ is $q_A/(q_A,y_1\cdots y_j)$. Lemma~\ref{lem:compl} with $d=k-j$ gives
\[
\mathcal{S}_{\mathbf y}\ll X(q_A,y_1\cdots y_j)^{1/2}q_A^{-1/2}+q_A^{1/2}\log(2qm).
\]
The number of $\mathbf y$ with $g\mid y_1\cdots y_j$ is at most $d_j(g)2^jY_1\cdots Y_j/g$, where $d_j(g)$ is the 
number of factorisations of $g$ into $j$ factors, and $q_A$ has at most $(k+1)^J$ divisors; hence $\sum_{\mathbf 
y}(q_A,y_1\cdots y_j)^{1/2}\ll Y_1\cdots Y_j$. Thus
\[
|\mathcal{S}|^{2^j}\ll X^{2^j}\sum_{i=1}^{j}Y_i^{-2^{j-i}}+X^{2^j-1}\bigl(Xq_A^{-1/2}+q_A^{1/2}\log(2qm)\bigr).
\]
Now $v_p(q_A)=\max\{e_p-\sum_is_{i,p},0\}$ lies between $e_p(1-\sum_i\mu_i)-j$ and $e_p(1-\sum_i\mu_i)$, and
\[
E:=U\Bigl(1-\sum_{i=1}^j\mu_i\Bigr)=U-j+(2^{j+1}-2)\varrho=2-2^{j+1}\varrho\ge1,
\]
the last equality being the definition of $\varrho$. Consequently $X^{E-j\vartheta}\le q_A\le X^{E}$, and the three 
terms above are at most
\[
2^{2^j}jX^{2^j(1-\varrho)+2^{j-1}\vartheta},\qquad X^{2^j-1+2^j\varrho+j\vartheta/2},\qquad X^{2^j(1-\varrho)}
\log(2qm),
\]
respectively. The middle one does not exceed $X^{2^j(1-\varrho)+2^{j-1}\vartheta}$, because $2^{j+1}\varrho\le1$ and 
$j\le2^j$.
\end{proof}

\begin{lemma}[mean value over translated residue classes]\label{lem:mv}
Let $D$ be an integer with $4\le D\le k-1$ and $U/(D+1)+\vartheta<1$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon-\varrho'},\qquad \varrho':=\frac{1}{D(D+1)}\min\Bigl\{\frac{2U}{D+1}-2D\vartheta,\ 
1-D\vartheta,\ D\Bigl(1-\frac{U}{D+1}\Bigr)-D\vartheta\Bigr\}.
\]
\end{lemma}
\begin{proof}
Let $s_p:=\max\{1,\lceil e_p/(D+1)\rceil\}$ and $A:=\prod_{p\mid m}p^{s_p}$, so that $A\le q^{1/(D+1)}m<X$, and put
$Y:=\lfloor X/A\rfloor$; thus $Y\ge1$ and $AY\le X<2AY$. Let $\xi(n):=e(an^k/q)$ if $1\le n\le X$ and $(n,m)=1$, and
$\xi(n):=0$ for all other integers $n$. Every prime dividing $m$ divides $A$, so that $(n_0+Ay,m)=(n_0,m)$ for all
integers $n_0$ and $y$. Hence each $n$ with $\xi(n)\ne0$ has exactly $Y$ representations $n=n_0+Ay$ with $0\le y<Y$,
and in each of them $n_0$ belongs to the set $\mathcal{R}$ of all integers $n_0$ with $-AY<n_0\le X$ and $(n_0,m)=1$.
Consequently
\begin{equation}\label{eq:transl}
Y\mathcal{S}=\sum_{n_0\in\mathcal{R}}\ \sum_{0\le y<Y}\xi(n_0+Ay),\qquad\#\mathcal{R}\le2X .
\end{equation}
Thus the progressions $n_0+Ay$ are not restricted to one for each residue class modulo $A$: every class is
represented by about $2Y$ translates of one progression, and it is the average over these translates that will be
exploited below.

Let $n_0\in\mathcal{R}$. The integers $y$ with $0\le y<Y$ and $1\le n_0+Ay\le X$ form an interval. Since $(D+1)s_p\ge
e_p$, the coefficient of $y^i$ in $a(n_0+Ay)^k/q$ is an integer for $i>D$, so that for these $y$
\[
\xi(n_0+Ay)=e\Bigl(\sum_{i=0}^{D}\alpha_i(n_0)y^i\Bigr),\qquad \alpha_i(n_0):=\frac aq\binom kiA^in_0^{k-i}.
\]
For $\boldsymbol\beta\in\mathbb{R}^D$ and $t\in\mathbb{N}$ let $g_t(\boldsymbol\beta):=\sum_{0\le
y<t}e(\beta_1y+\dots+\beta_Dy^D)$ and $g^*(\boldsymbol\beta):=\max_{t\le Y}|g_t(\boldsymbol\beta)|$, and write
$\boldsymbol\alpha(n_0):=(\alpha_1(n_0),\dots,\alpha_D(n_0))$. The inner sum in \eqref{eq:transl} is a difference of
two sums over initial segments, so that it is at most $2g^*(\boldsymbol\alpha(n_0))$ in modulus. With $2w:=D(D+1)$,
H\"older's inequality gives
\begin{equation}\label{eq:holder}
Y^{2w}|\mathcal{S}|^{2w}\le\Bigl(2\sum_{n_0\in\mathcal{R}}g^*(\boldsymbol\alpha(n_0))\Bigr)^{2w}\le2^{2w}(2X)^{2w-1}
\sum_{n_0\in\mathcal{R}}g^*(\boldsymbol\alpha(n_0))^{2w}.
\end{equation}
Let $\mathcal{Q}:=\prod_{i\le D}[-Y^{-i},Y^{-i}]$, and let $\boldsymbol\beta\in\boldsymbol\alpha+\mathcal{Q}$. Each
$y^i$ is monotone on $[0,Y]$, so the polynomial $\sum_i(\alpha_i-\beta_i)y^i$ has total variation at most
$\sum_i|\alpha_i-\beta_i|Y^i\le D$ there; hence $y\mapsto e\bigl(\sum_i(\alpha_i-\beta_i)y^i\bigr)$ has total
variation at most $2\pi D$ on $[0,Y]$, and partial summation gives $g^*(\boldsymbol\alpha)\le(1+2\pi D)
g^*(\boldsymbol\beta)$. Averaging this over $\boldsymbol\beta\in\boldsymbol\alpha(n_0)+\mathcal{Q}$, summing over
$n_0$, and using that $g^*$ has period $1$ in each variable, we find that (for given $n_0$, a point of $\mathbb{R}^D$
lies in at most $3^D$ of the sets $\boldsymbol\alpha(n_0)+\mathcal{Q}+\mathbf m$ with $\mathbf m\in\mathbb{Z}^D$,
because the sides of $\mathcal{Q}$ have length at most $2$)
\begin{equation}\label{eq:fold}
\sum_{n_0\in\mathcal{R}}g^*(\boldsymbol\alpha(n_0))^{2w}\ll Y^{D(D+1)/2}\,\mathcal{N}\int_{\mathbb{T}^D}
g^*(\boldsymbol\beta)^{2w}\,\mathrm{d}\boldsymbol\beta,
\end{equation}
where
\[
\mathcal{N}:=\sup_{\boldsymbol\beta\in\mathbb{R}^D}\#\{n_0\in\mathcal{R}:\ \boldsymbol\beta\in\boldsymbol\alpha(n_0)+
\mathcal{Q}+\mathbb{Z}^D\}.
\]
Next, with $\mathbf e_1:=(1,0,\dots,0)$, the identity
\[
g_t(\boldsymbol\beta)=\int_0^1g_Y(\boldsymbol\beta+u\,\mathbf e_1)\sum_{0\le y<t}e(-u y)\,\mathrm{d}u\qquad(t
\le Y),
\]
the bound $|\sum_{0\le y<t}e(-u y)|\le\min\{Y,1/(2\|u\|)\}$ and H\"older's inequality yield
\[
\int_{\mathbb{T}^D}g^*(\boldsymbol\beta)^{2w}\,\mathrm{d}\boldsymbol\beta\ll(\log 2Y)^{2w}\int_{\mathbb{T}^D}|g_Y(
\boldsymbol\beta)|^{2w}\,\mathrm{d}\boldsymbol\beta\ll Y^{w+\varepsilon},
\]
the last bound being Vinogradov's mean value theorem in the form proved by Bourgain, Demeter and Guth \cite{BDG2016}
for degrees $D\ge4$, and by Wooley \cite{Woo2019}, by means of nested efficient congruencing, for all degrees; by
translation invariance the sum over $0\le y<Y$ has the same mean values as the sum over $1\le y\le Y$. (The
restriction $D\ge4$ in the lemma is not used in the proof; smaller $D$ are not needed.) As
$D(D+1)/2=w$, we infer from \eqref{eq:holder} and \eqref{eq:fold} that
\begin{equation}\label{eq:mv1}
|\mathcal{S}|^{2w}\ll X^{2w-1}\,\mathcal{N}\,Y^{\varepsilon},\qquad\text{that is,}\qquad
\mathcal{S}\ll X^{1+\varepsilon}\Bigl(\frac{\mathcal{N}}X\Bigr)^{1/(D(D+1))}.
\end{equation}

We bound $\mathcal{N}$ by means of the two leading coefficients. Put $q_D:=\prod_pp^{\max\{e_p-Ds_p,0\}}$. As
$p\nmid a\binom kD$ for $p\mid m$, one has
\[
\alpha_D(n_0)\equiv\frac{b\,n_0^{k-D}}{q_D}\pmod 1\qquad\text{with}\quad(b,q_D)=1 .
\]
Moreover $q_D\mid A$, since $e_p-Ds_p\le s_p$; thus $\alpha_D(n_0)$ depends only on the residue class of $n_0$ modulo
$q_D$. Next, for integers $\rho$ and $t$ the binomial theorem gives
\begin{align*}
\alpha_{D-1}(\rho+At)&=\frac aq\binom k{D-1}A^{D-1}\sum_{i\ge0}\binom{k-D+1}i\rho^{k-D+1-i}A^it^i\\
&\equiv\alpha_{D-1}(\rho)+D\,\alpha_D(\rho)\,t\pmod 1,
\end{align*}
because $q$ divides $A^{D+1}$, so that the terms with $i\ge2$ are integers, and $(k-D+1)\binom k{D-1}$ equals
$D\binom kD$. If
$(\rho,m)=1$, then $D\,\alpha_D(\rho)\equiv b'/q_D\pmod1$ with $(b',q_D)=1$, since no prime divisor of $m$ divides
$D$. Consequently, as $t$ runs through $q_D$ consecutive integers, the numbers $\alpha_{D-1}(\rho+At)$ run modulo~$1$
through the $q_D$ points $\alpha_{D-1}(\rho)+j/q_D$ $(0\le j<q_D)$, each of them once.

Now fix $\boldsymbol\beta\in\mathbb{R}^D$, and write the elements of $\mathcal{R}$ as $n_0=\rho+At$ with $1\le\rho\le A$ and $(\rho,m)=1$, and with $t\in\mathbb{Z}$. For each $\rho$ the integers $t$ with $\rho+At\in\mathcal{R}$ are consecutive,
and there are at most $2Y+1\le3Y$ of them, because they lie in a half-open interval of length $X/A+Y<2Y+1$. The
condition $\|\alpha_D(n_0)-\beta_D\|\le Y^{-D}$ involves $\rho$ only. At most $2q_DY^{-D}+1$ residues $c$ modulo
$q_D$ satisfy $\|c/q_D-\beta_D\|\le Y^{-D}$; the map $r\mapsto r^{k-D}$ on the reduced residues modulo $q_D$ is at
most $k^J$\nobreakdash-to-one (note that $k-D\ge1$ and that $q_D$ has at most $J$ prime factors, all odd); and each
residue class modulo $q_D$ contains $A/q_D$ of the numbers $\rho$. Hence the condition holds for at most
$k^J(A/q_D)(2q_DY^{-D}+1)$ values of $\rho$. For each of them, the number of $t$ with $\rho+At\in\mathcal{R}$ and
$\|\alpha_{D-1}(\rho+At)-\beta_{D-1}\|\le Y^{1-D}$ is at most $3Y$. By the preceding paragraph it is also at most
$(3Y/q_D+1)(2q_DY^{1-D}+1)$: the values of $t$ can be covered by at most $3Y/q_D+1$ blocks of $q_D$ consecutive
integers, and in each block at most $2q_DY^{1-D}+1$ of the points $\alpha_{D-1}(\rho)+j/q_D$ lie within $Y^{1-D}$ of
$\beta_{D-1}$ modulo~$1$. Therefore
\[
\mathcal{N}\le k^J\,\frac{A}{q_D}\Bigl(\frac{2q_D}{Y^D}+1\Bigr)\min\Bigl\{3Y,\ \Bigl(\frac{3Y}{q_D}+1\Bigr)\Bigl(
\frac{2q_D}{Y^{D-1}}+1\Bigr)\Bigr\}.
\]
If $q_D>Y^D$, we use the first term of the minimum and obtain $\mathcal{N}\le9k^JAY^{1-D}$. If $q_D\le Y^D$, the
second term gives
\[
\mathcal{N}\le3k^J\,\frac{A}{q_D}\Bigl(\frac6{Y^{D-2}}+\frac{3Y}{q_D}+\frac{2q_D}{Y^{D-1}}+1\Bigr).
\]
As $AY\le X$ and $D\ge2$, we conclude that in both cases
\begin{equation}\label{eq:Nbound}
\frac{\mathcal{N}}X\ll\frac1{q_D^2}+\frac1{q_DY}+\frac1{Y^D}.
\end{equation}
Finally $Y\ge X/(2A)\ge\frac12X^{1-U/(D+1)-\vartheta}$, and the inequality $e_p-Ds_p\ge e_p/(D+1)-D$ gives
$q_D\ge q^{1/(D+1)}m^{-D}=X^{U/(D+1)-D\vartheta}$. Moreover $A/q_D$ divides $m^D$: the exponent of $p$ in $A/q_D$ is
$\min\{s_p,(D+1)s_p-e_p\}$, and $(D+1)s_p-e_p\le D$ when $e_p\ge1$, while $s_p=1$ when $e_p=0$. Hence $q_DY\ge
q_DX/(2A)\ge\frac12Xm^{-D}=\frac12X^{1-D\vartheta}$. The lemma now follows from \eqref{eq:mv1} and
\eqref{eq:Nbound}.
\end{proof}

The next lemma combines the preceding ones. Recall Definitions~\ref{def:saving} and~\ref{def:round}.

\begin{lemma}\label{lem:saving}
Let $k\ge37$, let $\Theta$ be admissible for $k$, let $1<\theta\le\Theta$ and suppose that $m\le X^{\theta/k}$. Then, 
for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1-(1-\eta_k(\theta))\varsigma(U)+\varepsilon}\le X^{1-(1-\eta_k(\theta))\sigma(\theta)+\varepsilon}.
\]
\end{lemma}
\begin{proof}
Here $\vartheta\le\theta/k\le\varpi(\theta)$ and $1<U\le k\vartheta\le\theta$, which gives the second inequality.
Moreover $\vartheta\,\kappa(\theta)\le\eta_k(\theta)<1$, by \eqref{eq:admcons}. We claim that in each of the ranges of
$U$ listed in Table~\ref{tab:cases}, the lemma indicated there gives
\begin{equation}\label{eq:rowclaim}
\mathcal{S}\ll X^{1-(1-\vartheta\kappa(\theta))\varsigma(U)+\varepsilon}.
\end{equation}
This suffices. Note that a range contains a point $U\le\theta$ only if $\theta$ exceeds its left end point.
\begin{table}[ht]
\caption{The cases in the proof of Lemma~\ref{lem:saving}. In the last two rows $D$ runs over the integers $D\ge4$.}
\label{tab:cases}
\begin{tabular}{@{}llllll@{}}
\toprule
& range of $U$ & lemma & $\varsigma(U)$ & $\varsigma(U)\ge$\\
\midrule
1 & $1<U\le\frac32$ & \ref{lem:vdc}(i) & $(2-U)/2$ & $\frac14$\\[2pt]
2 & $\frac32<U\le\frac94$ & \ref{lem:vdc}(ii), $j=1$ & $(3-U)/6$ & $\frac18$\\[2pt]
3 & $\frac94<U\le\frac{25}8$ & \ref{lem:vdc}(ii), $j=2$ & $(4-U)/14$ & $\frac1{16}$\\[2pt]
4 & $\frac{25}8<U\le\frac72$ & \ref{lem:vdc}(ii), $j=3$ & $(5-U)/30$ & $\frac1{20}$\\[2pt]
5 & $\frac72<U\le\frac{15}4$ & \ref{lem:mv}, $D=4$ & $\frac1{20}$ & $\frac1{20}$\\[2pt]
6 & $D-\frac1D<U\le\frac{(D+1)^2}{D+2}$ & \ref{lem:mv} with $D$ & $(D+1-U)/(D+1)^2$ & $\frac1{(D+1)(D+2)}$\\[4pt]
7 & $\frac{(D+1)^2}{D+2}<U\le D+1-\frac1{D+1}$ & \ref{lem:mv} with $D+1$ & $\frac1{(D+1)(D+2)}$ &
$\frac1{(D+1)(D+2)}$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Rows~1 to~4.} In row~1, Lemma~\ref{lem:vdc}(i) gives $\mathcal{S}\ll X^{U/2}\log(2qm)$, and
$1-\varsigma(U)=U/2$. In rows~2, 3 and~4 the number $\varrho$ of Lemma~\ref{lem:vdc}(ii) equals $\varsigma(U)$, and the
hypothesis $U\ge j+2^{-j}$ holds. On each of these ranges $\varsigma$ decreases, so that $\varsigma(U)\ge\frac18$,
$\frac1{16}$ and $\frac1{20}$ respectively. Row~3 occurs only if $\theta>\frac94$, and row~4 only if
$\theta>\frac{25}8$; hence $\kappa(\theta)$ is at least $4$, $8$ and $10$ in rows~2, 3 and~4, and
$\vartheta\le\varpi(\theta)$ is at most $\frac1{16}$, $\frac1{16}$ and $\frac1{20}$. Thus $\varrho\ge\vartheta$ and
$\kappa(\theta)\varsigma(U)\ge\frac12$ in all three rows. As $j\le k-2$, Lemma~\ref{lem:vdc}(ii) applies and gives
$\mathcal{S}\ll X^{1-\varsigma(U)+\vartheta/2}\log(2qm)$, where $\frac12\vartheta\le\vartheta\kappa(\theta)\varsigma(U)$.
The factors $\log(2qm)\ll\log X$ are absorbed in $X^{\varepsilon}$.

\emph{Rows~5 to~7.} Let $D'$ denote the degree with which Lemma~\ref{lem:mv} is applied: $D'=4$ in row~5, $D'=D$ in
row~6 and $D'=D+1$ in row~7. In all three rows
\begin{equation}\label{eq:rowrange}
\max\Bigl\{\frac72,\frac{D'^2}{D'+1}\Bigr\}<U\le\frac{(D'+1)^2}{D'+2},
\end{equation}
because $D-\frac1D\ge\frac{D^2}{D+1}$ and $D'-\frac1{D'}\le\frac{(D'+1)^2}{D'+2}$. Put
\[
V:=D'\Bigl(1-\frac{U}{D'+1}\Bigr)\qquad\text{and}\qquad T_0:=\min\{1,V\}.
\]
Then $V\ge D'/(D'+2)$ by \eqref{eq:rowrange}, and $D'(D'+1)\varsigma(U)=T_0$: indeed $V\ge1$ exactly when $U\le
D'-\frac1{D'}$, which is the case in rows~5 and~7, where $\varsigma(U)=\frac1{D'(D'+1)}$, while in row~6 we have
$V\le1$ and $\varsigma(U)=V/(D'(D'+1))$. Write $\kappa:=\kappa(\theta)$; as $\theta\ge U>\frac72$, we have
$\kappa\ge\theta+4\ge U+4$. Since $D'<U+1$ by \eqref{eq:rowrange}, it follows that
\[
\kappa>D'+2\qquad\text{and}\qquad\kappa U\ge U(U+4)>\frac{D'^2(D'+2)^2}{(D'+1)^2}\ge D'(D'+1),
\]
the last inequality being equivalent to $D'(D'+2)^2\ge(D'+1)^3$. Moreover $D'\ge4$, and $D'<\theta+1\le k-1$
because $\theta\le\Theta<\sqrt k$. Finally $1-U/(D'+1)\ge1/(D'+2)$ by \eqref{eq:rowrange}, and $1/(D'+2)>1/\kappa>\vartheta$;
so Lemma~\ref{lem:mv} is applicable with $D'$ in place of $D$. It gives $\mathcal{S}\ll X^{1+\varepsilon-\varrho'}$ with
\[
D'(D'+1)\,\varrho'=\min\Bigl\{\frac{2U}{D'+1}-2D'\vartheta,\ 1-D'\vartheta,\ V-D'\vartheta\Bigr\},
\]
and it remains to show that each of the three numbers on the right is at least $T_0(1-\kappa\vartheta)$. Recall that
$0<T_0\le1$ and $0<\vartheta<1/\kappa$. The difference $\frac{2U}{D'+1}-2D'\vartheta-(1-\kappa\vartheta)$ is a linear
function of $\vartheta$ which is nonnegative both at $\vartheta=0$, as $2U\ge D'+1$ by \eqref{eq:rowrange}, and at
$\vartheta=1/\kappa$, as $\kappa U\ge D'(D'+1)$. Hence the first number is at least $1-\kappa\vartheta\ge
T_0(1-\kappa\vartheta)$, and so is the second, because $\kappa>D'$. Finally $V-D'\vartheta\ge T_0-D'\vartheta\ge
T_0-T_0\kappa\vartheta$, because $T_0\kappa\ge D'\kappa/(D'+2)\ge D'$. This proves \eqref{eq:rowclaim} in rows~5
to~7.
\end{proof}

\emph{Dependence on $J$.} We indicate where the number $J$ enters the implied constants in
Lemmas~\ref{lem:compl}--\ref{lem:saving}; all other constants depend only on $k$ and $\varepsilon$. In
Lemma~\ref{lem:compl} the proof gives the bound $k^J\bigl((X+1)q_1^{-1/2}+2^Jq_1^{1/2}(1+\log q_2)\bigr)$, and
$1+\log q_2\le2\log(2q_1m)$; so the implied constant is at most $4(2k)^J$. In Lemma~\ref{lem:vdc}, part~(i) is a
special case of Lemma~\ref{lem:compl}. In part~(ii), inequality \eqref{eq:vdc} is proved with constants that depend on
$j<k$ only, since it comes from \eqref{eq:WvdC}, Cauchy's inequality and the count $2^{i-1}Y_1\cdots Y_{i-1}$ of
tuples, while the sums $\mathcal{S}_{\mathbf y}$ are estimated by Lemma~\ref{lem:compl}. Moreover
\[
\sum_{\mathbf y}(q_A,y_1\cdots y_j)^{1/2}\le\sum_{g\mid q_A}g^{1/2}\,\#\{\mathbf y:\ g\mid y_1\cdots y_j\}\le
2^jY_1\cdots Y_j\sum_{g\mid q_A}d_j(g)\,g^{-1/2},
\]
and $\sum_{g\mid q_A}d_j(g)\le(k+1)^J\binom{2k}{k}^J$, because $q_A$ divides $m^k$ and so has at most $J$ prime
factors, each with exponent at most $k$, and $d_j(p^\nu)=\binom{\nu+j-1}{j-1}\le\binom{2k}k$ for $\nu\le k$ and $j<k$.
The remaining factors depend on $k$ only. Hence the bound for $|\mathcal{S}|^{2^j}$ holds with an implied constant at
most $c(k)^J$, and the bound for $|\mathcal{S}|$ with one at most $c(k)^{J/2^j}\le c(k)^J$. In Lemma~\ref{lem:mv}, the number $J$ enters only through the factor $k^J$ in the bound for $\mathcal{N}$, which contributes the factor
$k^{J/(D(D+1))}$. Lemma~\ref{lem:saving} combines these lemmas, the factors $\log X$ and $\log(2qm)\ll\log X$ being
absorbed in $X^{\varepsilon}$ with constants that depend on $k$ and $\varepsilon$ only (note that $\theta\le\Theta<
\sqrt k$). Thus the implied constant in Lemma~\ref{lem:saving} is at most $c(k,\varepsilon)^J$, where
$c(k,\varepsilon)\ge1$ depends on $k$ and $\varepsilon$ only; in particular it is uniform in $\Theta$ and $\theta$, as
is needed in Corollary~\ref{cor:iter}.

\section{Large values on a fibre}\label{s:fibre}
The following proposition is \cite[Proposition~3.2]{CD2026}, with the hypothesis on complete exponential sums isolated
and with explicit constants. We include the proof.

The argument is of the type introduced by Hal\'asz and Montgomery in the theory of Dirichlet polynomials
\cite{Hal1968,Mon1969}; see \cite[Chapter~8]{Mon1971}. In their method the number of points at which a Dirichlet
polynomial $\sum_{n\le N}a_nn^{-\mathrm{i}t}$ is large is estimated by duality, in terms of the bilinear form whose
coefficients are the sums $\sum_{n\le N}n^{-\mathrm{i}(t_r-t_{r'})}$ at the differences of the points, and the
coefficients with $r\ne r'$ are estimated individually. Here the points lie on a fibre of the map
$\alpha\mapsto m^k\alpha$, the coefficients are the entries of the Gram matrix $K$ in \eqref{eq:gram} below, and
these are complete exponential sums at the differences of the points, which are rational numbers with denominators
dividing $m^k$. The entries with a denominator $q>X$ are small by hypothesis and are estimated individually, as in
the classical case. Those with $q\le X$ are not small, but they form a principal submatrix of a circulant matrix,
the norm of which can be computed. As in the classical case, the outcome is a bound of the quality of the large
sieve for the number of large values, here $O(W^2)$, in a range of $W$ that is limited by the individual estimates.

\begin{proposition}\label{prop:fibre}
Let $k$, $J$, $X$ and $m$ be as in \S\ref{s:exp}, and let $W\ge1$. Suppose that there are numbers $\delta_F>0$ and 
$C_F\ge1$ such that
\begin{equation}\label{eq:fibhyp}
\Bigl|\sum_{\substack{n\le X\\(n,m)=1}}e\Bigl(\frac{an^k}{q}\Bigr)\Bigr|\le C_FX^{1-\delta_F}\quad\text{whenever }q
\mid m^k,\ q>X\text{ and }(a,q)=1,
\end{equation}
and that
\begin{equation}\label{eq:fibW}
8\,C_FW^2\le X^{\delta_F}.
\end{equation}
Let $(c_n)_{n\le X}$ be complex numbers with $\sum_n|c_n|^2\le X$. Then for every $\beta\in\mathbb{T}$ the number of 
$\alpha\in\mathbb{T}$ with
\[
m^k\alpha=\beta\qquad\text{and}\qquad\Bigl|\sum_{\substack{n\le X\\(n,m)=1}}c_ne(\alpha n^k)\Bigr|\ge\frac{X}{2W}
\]
is at most $C_1W^2$, where $C_1=C_1(J):=16\,k^J(2k+1)^{J}$.
\end{proposition}
\begin{proof}
Let $\beta_0\in[0,1)$ represent $\beta$. The solutions of $m^k\alpha=\beta$ are 
$\alpha_j:=(\beta_0+j)/m^k$ with $j\in\mathbb{Z}/m^k\mathbb{Z}$. Let $\mathcal{H}$ be the set of $j$ for which the sum in 
question is at least $X/(2W)$ in modulus. Let $\mathcal{U}:=\{n\le X:(n,m)=1\}$, and consider the matrix 
$V:=\bigl(e(\alpha_jn^k)\bigr)_{j\in\mathcal{H},\,n\in\mathcal{U}}$ and the vector $\mathbf 
c:=(c_n)_{n\in\mathcal{U}}$. Then
\begin{equation}\label{eq:gram}
\frac{\#\mathcal{H}\cdot X^2}{4W^2}\le\|V\mathbf c\|_2^2\le\|V\|_{\mathrm{op}}^2\,\|\mathbf c\|_2^2
\le X\,\|VV^*\|_{\mathrm{op}} .
\end{equation}
The Gram matrix $K:=VV^*$ has the entries
\[
K_{ij}=\sum_{n\in\mathcal{U}}e\bigl((\alpha_i-\alpha_j)n^k\bigr)=w(i-j),\qquad\text{where}\quad w(h):=
\sum_{n\in\mathcal{U}}e\Bigl(\frac{hn^k}{m^k}\Bigr)\quad(h\in\mathbb{Z}/m^k\mathbb{Z}).
\]
For $h\in\mathbb{Z}/m^k\mathbb{Z}$ let $q(h):=m^k/(h,m^k)$ be the denominator of $h/m^k$ in lowest terms. We write 
$w=w_{\le}+w_{>}$, where $w_{\le}(h):=w(h)$ if $q(h)\le X$ and $w_{\le}(h):=0$ otherwise, and correspondingly 
$K=K_\le+K_>$; the diagonal entries, with $h=0$ and $q(h)=1$, belong to $K_\le$. Since $w(-h)=\overline{w(h)}$ and
$q(-h)=q(h)$, the matrices $K_\le$ and $K_>$ are Hermitian.

Every entry of $K_>$ is either $0$ or a sum as in \eqref{eq:fibhyp}, hence at most $C_FX^{1-\delta_F}$ in modulus. As 
$K_>$ is Hermitian, its operator norm is at most the largest $\ell^1$-norm of a row, so
\begin{equation}\label{eq:Kbig}
\|K_>\|_{\mathrm{op}}\le\#\mathcal{H}\cdot C_FX^{1-\delta_F}.
\end{equation}

The matrix $K_\le$ is a principal submatrix of the circulant matrix
$\widetilde K:=\bigl(w_\le(i-j)\bigr)_{i,j}$, with rows and columns indexed by $\mathbb{Z}/m^k\mathbb{Z}$, which is
Hermitian for the same reason. Hence 
$\|K_\le\|_{\mathrm{op}}\le\|\widetilde K\|_{\mathrm{op}}=\max_t|\lambda_t|$, where the $\lambda_t$ are the 
eigenvalues of $\widetilde K$. The vectors $(e(jt/m^k))_{j}$ with $t\in\mathbb{Z}/m^k\mathbb{Z}$ form an orthogonal basis of 
eigenvectors, and
\[
\lambda_t=\sum_{h\bmod m^k}w_\le(h)\,e\Bigl(-\frac{ht}{m^k}\Bigr)=\sum_{n\in\mathcal{U}}\ 
\sum_{\substack{q\mid m^k\\ q\le X}}\ \sum_{\substack{b\bmod q\\(b,q)=1}}e\Bigl(\frac{b(n^k-t)}{q}\Bigr),
\]
on sorting the $h$ according to $q=q(h)$ and writing $h/m^k=b/q$. The innermost sum is Ramanujan's sum, which equals 
$\sum_{d\mid(q,\,n^k-t)}d\,\mu(q/d)$. Therefore
\[
\lambda_t=\sum_{\substack{q\mid m^k\\ q\le X}}\ \sum_{d\mid q}\mu(q/d)\,d\,\#\{n\in\mathcal{U}:\ n^k\equiv t\!\!
\pmod d\}.
\]
Let $d\mid m^k$ with $d\le X$. Every prime factor of $d$ divides $m$ and is odd, and every $n\in\mathcal{U}$ is coprime 
to $d$. Since the group of reduced residues modulo an odd prime power is cyclic, the congruence $y^k\equiv t\pmod d$ 
has at most $k^J$ solutions $y$ modulo $d$ with $(y,d)=1$, and each residue class modulo $d$ contains at most $X/d+1$ 
integers $n\le X$. Thus $d\,\#\{n\in\mathcal{U}:n^k\equiv t\pmod d\}\le k^J(X+d)
\le2k^JX$. The number of pairs $(d,q)$ 
with $d\mid q\mid m^k$ and $q/d$ squarefree is at most $(2k+1)^J$, since for each prime $p\mid m$ there are $2k+1$ 
possibilities for $(v_p(d),v_p(q))$. It follows that
\begin{equation}\label{eq:Ksmall}
\|K_\le\|_{\mathrm{op}}\le\max_t|\lambda_t|\le2k^J(2k+1)^JX=\tfrac18C_1X .
\end{equation}
Combining \eqref{eq:gram}, \eqref{eq:Kbig} and \eqref{eq:Ksmall} with \eqref{eq:fibW}, we obtain
\[
\frac{\#\mathcal{H}}{4W^2}\le\frac{C_1}{8}+\#\mathcal{H}\cdot C_FX^{-\delta_F}\le\frac{C_1}{8}+
\frac{\#\mathcal{H}}{8W^2},
\]
that is, one has $\#\mathcal{H}\le C_1W^2$.
\end{proof}

If $m\le X^{1/k}$ then no divisor of $m^k$ exceeds $X$, the hypothesis \eqref{eq:fibhyp} is void, the condition \eqref{eq:fibW} can be met for every $W\ge1$ by taking $\delta_F$ large, and Proposition~\ref{prop:fibre} is a large sieve inequality
on the fibre, for every $W\ge1$. The proof does not use that $m$ is squarefree, only that its prime factors are odd
and at most $J$ in number. The point of \cite{CD2026} is that $m$ may be 
taken much larger when $W$ is small, because then a small saving $\delta_F$ suffices. With Lemma~\ref{lem:saving} we 
obtain the following.

\begin{corollary}\label{cor:fibre}
Let $k\ge37$, let $\Theta$ be admissible for $k$, and let $\varepsilon>0$. There is a number
$C_2=C_2(k,\varepsilon)\ge1$ with the following property. Let $J\ge1$, and let $X\ge2$ with $X^{\varepsilon}\ge
8C_2^J$. Let $m$ be as in \S\ref{s:exp} with $m\le X^{\theta/k}$ for some $\theta\in(1,\Theta]$, and let $W\ge1$ with
\[
W^2\le X^{(1-\eta_k(\theta))\,\sigma(\theta)-2\varepsilon}.
\]
Then the conclusion of Proposition~\ref{prop:fibre} holds for $X$, $m$ and $W$.
\end{corollary}
\begin{proof}
Let $C_2:=c(k,\varepsilon)$ be the number at the end of \S\ref{s:exp}, and put $C_F:=C_2^J$ and
$\delta_F:=(1-\eta_k(\theta))\sigma(\theta)-\varepsilon$. By Lemma~\ref{lem:saving} and the remark on the dependence
on $J$, the hypothesis \eqref{eq:fibhyp} holds with these numbers; here $\delta_F\ge\varepsilon>0$, since $W\ge1$ and the hypothesis on $W$ give
$(1-\eta_k(\theta))\sigma(\theta)\ge2\varepsilon$. Then $8C_FW^2\le8C_2^JX^{-\varepsilon}X^{\delta_F}\le X^{\delta_F}$,
which is \eqref{eq:fibW}.
\end{proof}

\section{The iterative inequality}\label{s:iter}
We return to the setting of \S\ref{s:setup}. The next lemma is the counterpart of \cite[Lemma~4.1]{CD2026} for sums
over smooth numbers. It takes the count of large values on a fibre as a hypothesis, (F) below; in the main text this
hypothesis is supplied by Corollary~\ref{cor:fibre} (see Corollary~\ref{cor:iter}), and in
Appendix~\ref{s:appendix} by its analogue there. Let $C_1(J):=16\,k^J(2k+1)^J$ be the constant of
Proposition~\ref{prop:fibre}, and put
\[
\omega_1:=\Bigl\lfloor\frac{L}{6\log L}\Bigr\rfloor .
\]

\begin{lemma}\label{lem:iter}
Let $4\gamma<x\le1$ and $X:=P^x$, let $1\le W\le X^{1/8-\varepsilon}$, and let $1\le\theta\le\frac12k$. Let
$\mathcal{D}$ be the set of Lemma~\textup{\ref{lem:decomp}} with $A_1:=X^{\theta/((1+\varepsilon_2)k)}$ and
$A_2:=X^{\theta/k}$, let $\mathcal{E}$ be the set of the numbers $e>1$ that divide some $d\in\mathcal{D}$, and suppose
that there is a number $C\ge1$ with the following property.
\begin{enumerate}
\item[\textup{(F)}] For every $d\in\mathcal{D}$, every $\beta\in\mathbb{T}$ and all complex numbers $(c_n)_{n\le X}$
with $\sum_n|c_n|^2\le X$, there are at most $CW^2$ numbers $\alpha\in\mathbb{T}$ with
\[
d^k\alpha=\beta\qquad\text{and}\qquad\Bigl|\sum_{\substack{n\le X\\(n,d)=1}}c_n\,e(\alpha n^k)\Bigr|\ge\frac X{2W}.
\]
\end{enumerate}
Put
\[
S_{\mathcal{D}}:=\sum_{d\in\mathcal{D}}\frac1d,\qquad N_W:=\max\bigl\{1,\lceil\log_2(4WS_{\mathcal{D}})\rceil\bigr\},
\]
and let $\mathcal{V}$ be the set of the numbers $2^l$ with $1\le l\le N_W$. Then $\mathcal{D}$ is not empty, one has
$S_{\mathcal{D}}\le2L$ and $N_W\le3L$, every $V\in\mathcal{V}$ satisfies $V\le16LW$, and
\begin{equation}\label{eq:iter}
D(X,W)\le4N_W^2S_{\mathcal{D}}\,C\max_{d\in\mathcal{D},\,V\in\mathcal{V}}\frac{W^3}V\,D\Bigl(\frac Xd,V\Bigr)
+\sum_{e\in\mathcal{E}}e^k\,D\Bigl(\frac Xe,\frac{2W}{e^{2/3}}\Bigr).
\end{equation}
\end{lemma}

Hypothesis (F) is the conclusion of Proposition~\ref{prop:fibre} for $X$, $W$ and $m=d$, with $C$ in place of $C_1$.
The proof turns it into a bound for measures by means of the following principle.

\begin{lemma}[fibre transfer]\label{lem:transfer}
Let $m\in\mathbb{N}$ and $N\ge0$, and let $E$ and $\mathcal{L}$ be measurable subsets of $\mathbb{T}$ such that every
$\beta\in\mathbb{T}$ has at most $N$ preimages in $E$ under the map $\alpha\mapsto m^k\alpha$. Then
\[
\operatorname{meas}\{\alpha\in E:\ m^k\alpha\in\mathcal{L}\}\le\frac N{m^k}\operatorname{meas}(\mathcal{L}).
\]
\end{lemma}

\begin{proof}
For $0\le j<m^k$ the map $\alpha\mapsto m^k\alpha$ sends the interval $[j/m^k,(j+1)/m^k)$ bijectively onto
$\mathbb{T}$ and multiplies lengths by $m^k$. Hence, for every measurable set $\mathcal{M}\subseteq\mathbb{T}$, the
integral over $\beta\in\mathbb{T}$ of the number of preimages of $\beta$ in $\mathcal{M}$ equals
$m^k\operatorname{meas}(\mathcal{M})$. For $\mathcal{M}=\{\alpha\in E:\ m^k\alpha\in\mathcal{L}\}$ this number is at
most $N$, and it vanishes when $\beta\notin\mathcal{L}$.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:iter}}]
Throughout the proof $P$ is supposed to be so large that $R>p_0>k$, $\omega_1\ge1$ and $L\ge3$; all requirements on
$P$ below are uniform in $x$, $W$, $\theta$, $C$ and $a$, as the induction of \S\ref{s:pot} needs. After two
preparations, on the moduli and on the decomposition, the proof has three steps: the set $E'$ below, where the terms
that are not coprime to one of the moduli $d$ matter, gives the second term of \eqref{eq:iter} (step~1); on its
complement $E$ a level of the shorter sums is chosen by the pigeonhole principle (step~2); and (F) and
Lemma~\ref{lem:transfer} give the first term (step~3).

\emph{The moduli.} Since $\theta\ge1$ and $x>4\gamma$, and since $\varepsilon_2\le\frac1{100}$ and $\eta\le3\gamma\varepsilon_2/k$ by \eqref{eq:eta}, we have
\begin{equation}\label{eq:ratio}
\frac{A_2}{A_1}=X^{\theta\varepsilon_2/((1+\varepsilon_2)k)}\ge P^{3\gamma\varepsilon_2/k}\ge R ,
\end{equation}
so that Lemma~\ref{lem:decomp} applies. Lemma~\ref{lem:window}, applied to the product of all usable primes, shows that
$\mathcal{D}$ is not empty. Every $d\in\mathcal{D}$ is squarefree, its prime factors exceed $p_0=L^3>k$, and
$d\le A_2\le X^{1/2}$, as $\theta\le\frac12k$; hence $L^{3\omega(d)}<d\le P^{1/2}$, that is, one has $\omega(d)\le\omega_1$. Consequently, for $d\in\mathcal{D}$, we have
\begin{equation}\label{eq:sumd}
\sum_{\substack{e\mid d\\ e>1}}e^{-1/3}=\prod_{p\mid d}\bigl(1+p^{-1/3}\bigr)-1\le\Bigl(1+\frac1L\Bigr)^{\omega_1}-1\le1 .
\end{equation}
Moreover $S_{\mathcal{D}}\le\sum_{d\le A_2}1/d\le1+\log A_2\le2L$. Hence $2^{N_W}\le\max\{2,8WS_{\mathcal{D}}\}\le
16LW$, and, as $W\le P^{1/8}$, also $N_W\le1+\log_2(8LW)\le3L$.

\emph{The decomposition.} Fix $a\in\mathcal{W}(X)$, and let $E_*:=\{\alpha\in\mathbb{T}:|F_a(\alpha)|\ge X/W\}$; we
have to bound $X^k\operatorname{meas}(E_*)$ by the right hand side of \eqref{eq:iter}. Let $a_1$ and $a_d^*$ be as in
Lemma~\ref{lem:decomp}. Since $A_2\le X^{1/2}$ and $W\le X^{1/8-\varepsilon}$, and since
$X^\varepsilon\ge P^{4\gamma\varepsilon}$, Lemma~\ref{lem:decomp}(a) gives
\begin{equation}\label{eq:res}
|F_a(\alpha)-F_{a_1}(\alpha)|\le228\,\mathrm{e}^{10L^{3/4}}X^{7/8}\le\frac{X^{7/8+\varepsilon}}4\le\frac X{4W}\qquad(\alpha\in
\mathbb{T})
\end{equation}
for large $P$. We split $E_*$ into the set $E'$ of those $\alpha$ for which $|F_{a^{(d)}}(\alpha)|<X/(2W)$ for some
$d\in\mathcal{D}$, and the complement $E:=E_*\setminus E'$.

\emph{Step~1: the set $E'$.} Let $\alpha\in E'$, and let $d\in\mathcal{D}$ be such that $|F_{a^{(d)}}(\alpha)|<X/(2W)$. Then
$|F_a(\alpha)-F_{a^{(d)}}(\alpha)|>X/(2W)$. By Lemma~\ref{lem:decomp}(b) and \eqref{eq:sumd}, some divisor $e>1$ of
$d$ satisfies $|F_{a_{[e]}}(e^k\alpha)|>e^{-1/3}X/(2W)$, that is,
\[
|F_{a_{[e]}}(e^k\alpha)|\ge\frac{X/e}{W_e},\qquad W_e:=\frac{2W}{e^{2/3}}.
\]
Here $a_{[e]}\in\mathcal{W}(X/e)$, and multiplication by $e^k$ preserves the measure on $\mathbb{T}$. Hence, by the
union bound over $e\in\mathcal{E}$, we have
\[
X^k\operatorname{meas}(E')\le\sum_{e\in\mathcal{E}}X^k\Bigl(\frac Xe\Bigr)^{-k}D\Bigl(\frac Xe,W_e\Bigr),
\]
which is the second term in \eqref{eq:iter}.

\emph{Step~2: the set $E$, and a level.} Let $\alpha\in E$. Then $|F_{a^{(d)}}(\alpha)|\ge X/(2W)$ for all $d\in\mathcal{D}$, and
$|F_{a_1}(\alpha)|\ge\frac34X/W$ by \eqref{eq:res}. For $d\in\mathcal{D}$ put
$u_d(\alpha):=\frac dX|F_{a_d^*}(d^k\alpha)|$, so that $0\le u_d(\alpha)\le1$. By Lemma~\ref{lem:decomp}(a), one has $\sum_{d\in\mathcal{D}}u_d(\alpha)/d\ge\frac3{4W}$. Since $2^{-N_W}S_{\mathcal{D}}\le\frac1{4W}$, the $d$ with
$u_d(\alpha)\le2^{-N_W}$ contribute at most $\frac1{4W}$ to this sum. Sorting the other $d$ according to
$2^{-l-1}<u_d(\alpha)\le2^{-l}$ $(0\le l<N_W)$, we find an index $l<N_W$ with
\begin{equation}\label{eq:level}
\sum_{\substack{d\in\mathcal{D}\\u_d(\alpha)>2^{-l-1}}}\frac1d\ge\frac{2^l}{2W N_W}.
\end{equation}
Let $E_l$ be the set of $\alpha\in E$ for which \eqref{eq:level} holds. Integrating \eqref{eq:level} over $E_l$ gives
\begin{equation}\label{eq:Ei}
\frac{2^l}{2W N_W}\operatorname{meas}(E_l)\le\sum_{d\in\mathcal{D}}\frac1d\operatorname{meas}\{\alpha\in E:\
u_d(\alpha)>2^{-l-1}\}.
\end{equation}

\emph{Step~3: the fibres.} Fix $d\in\mathcal{D}$ and $l<N_W$, and put $V:=2^{l+1}$. The condition
$u_d(\alpha)>2^{-l-1}$ implies that $d^k\alpha$ lies in the set
$\mathcal{L}:=\{\beta\in\mathbb{T}:|F_{a_d^*}(\beta)|\ge(X/d)/V\}$, whose measure is at most $(X/d)^{-k}D(X/d,V)$, as
$a_d^*\in\mathcal{W}(X/d)$. On the other hand, the condition $\alpha\in E$ implies $|F_{a^{(d)}}(\alpha)|\ge X/(2W)$,
and
\[
F_{a^{(d)}}(\alpha)=\sum_{\substack{n\le X\\(n,d)=1}}a(n)\,e(\alpha n^k),\qquad\sum_{n\le X}|a(n)|^2\le X .
\]
So, by (F), each $\beta\in\mathbb{T}$ has at most $CW^2$ preimages in $E$ under the map $\alpha\mapsto d^k\alpha$, and
Lemma~\ref{lem:transfer}, applied with $m=d$ and $N=CW^2$, gives
\[
\operatorname{meas}\{\alpha\in E:\ u_d(\alpha)>2^{-l-1}\}\le\frac{CW^2}{d^k}\operatorname{meas}(\mathcal{L})
\le CW^2X^{-k}D\Bigl(\frac Xd,V\Bigr).
\]
Inserting this in \eqref{eq:Ei}, and noting that $W^3/2^l=2W^3/V$, we obtain
\[
X^k\operatorname{meas}(E_l)\le2N_WC\,\frac{W^3}{2^l}\sum_{d\in\mathcal{D}}\frac1d\,D\Bigl(\frac Xd,V\Bigr)
\le4N_WS_{\mathcal{D}}\,C\max_{d\in\mathcal{D}}\frac{W^3}V\,D\Bigl(\frac Xd,V\Bigr).
\]
As $E$ is the union of the $N_W$ sets $E_l$, this gives the first term of \eqref{eq:iter}.
\end{proof}

In the main text, hypothesis (F) is supplied by Corollary~\ref{cor:fibre}, as follows.

\begin{corollary}\label{cor:iter}
Let $4\gamma<x\le1$ and $X:=P^x$, let $W\ge1$, and let $\theta$ be a real number with $\frac32\le\theta\le\Theta$ and
\[
W^2\le X^{(1-\eta_k(\theta))\,\sigma(\theta)-2\varepsilon}.
\]
Then Lemma~\textup{\ref{lem:iter}} applies, with $C=C_1(\omega_1)$.
\end{corollary}

\begin{proof}
We have $\theta\le\Theta<\sqrt k\le\frac12k$. As $\sigma$ is nonincreasing, and as $0<1-\eta_k(\theta)\le1$ by
\eqref{eq:admcons}, one has $(1-\eta_k(\theta))\sigma(\theta)\le\sigma(\frac32)=\frac14$, so that
$W\le X^{1/8-\varepsilon}$. Let $d\in\mathcal{D}$. As was shown in the proof of Lemma~\ref{lem:iter}, the number $d$ is
squarefree, its prime factors exceed $p_0>k$, and $\omega(d)\le\omega_1$; moreover $d\le X^{\theta/k}$, and
$X^\varepsilon\ge P^{4\gamma\varepsilon}\ge8C_2^{\omega_1}$ for large $P$, since $C_2^{\omega_1}=P^{O(1/\log L)}$. So
Corollary~\ref{cor:fibre} applies with $J=\omega_1$ and $m=d$, and its conclusion is (F) with $C=C_1(\omega_1)$.
\end{proof}

In \cite{CD2026} only the level $u_d\ge1/(2W)$ is used, and one step costs a factor $W^3$. In \eqref{eq:iter} the cost
is $W^3/V$ when the shorter sums are of relative size $1/V$; since the bounds for $D(\cdot,V)$ that we shall use grow
at least linearly in $V$ (Lemma~\ref{lem:pot}(ii)), the worst case is $V\approx W$, with cost $W^2$. The factor
$4N_W^2S_{\mathcal{D}}C$ is at most $72L^3C$, and $C=C_1(\omega_1)$ in the applications, so that it is of size $P^{o(1)}$. The second term in \eqref{eq:iter} comes from the
coprimality condition that the fibre proposition requires. It will turn out to be harmless: along the path
$e\mapsto(X/e,2W/e^{2/3})$ the potential of \S\ref{s:pot} decreases by a factor $e^{-4k/3}$ (Lemma~\ref{lem:path}), and
every $e\in\mathcal{E}$ exceeds $p_0=(\log P)^3$. This is why the usable primes begin at a power of $\log P$, and why
the inclusion--exclusion of Lemma~\ref{lem:decomp}(b) is weighted by $e^{-1/3}$ in \eqref{eq:sumd}. With the bare
union bound over the $2^{\omega_1}$ divisors $e$, the second term of \eqref{eq:iter} would carry a factor $P^{o(1)}$,
and in the proof of Lemma~\ref{lem:rec} its bound \eqref{eq:Eprime} would contain $\mathfrak{B}_j$ with a coefficient
$P^{o(1)}$ in place of $\frac12$; the absorption of this term would then fail (a chain of divisors $e$ can have
$\asymp L/\log L$ members).

Hypothesis (F) is all that the lemma takes from \S\S\ref{s:exp} and~\ref{s:fibre}. In Appendix~\ref{s:appendix} it is
verified with the savings of that appendix (\S\ref{ss:Apot}), and a count of the form $CW^2$ that holds for a wider
range of $W$ could be inserted in the same way. Inside the lemma the bound $\theta\ge1$ is used only in
\eqref{eq:ratio}, and the bound $W\le X^{1/8-\varepsilon}$ is what \eqref{eq:res} needs; the lower bound for $\theta$
that matters is the one used in \S\ref{s:pot}, namely $\theta/(1+\varepsilon_2)>1$. In \S\ref{s:pot} the lemma is
applied through Corollary~\ref{cor:iter}, and in Appendix~\ref{s:appendix} with $W\le X^{13/120}$.

\section{Large values and mean values over smooth numbers}\label{s:apriori}
For $t\ge0$ let $\mathfrak{d}(t)\in(0,1]$ denote the solution of the equation
\[
\mathfrak{d}(t)+\log\mathfrak{d}(t)=1-t/k ,
\]
and let $\Psi(z):=2+\log\frac{1-z}{z}$ for $0<z\le\frac12$. We need the following fact about mean values of exponential sums over smooth numbers with
weights: for every real number $v\ge0$ and every $\varepsilon'>0$ there is $\eta'>0$ such that
\begin{equation}\label{eq:admexp}
\int_{\mathbb{T}}\Bigl|\sum_{n\in\mathcal{A}(Y,Z)}w(n)\,e(\alpha n^k)\Bigr|^v\,\mathrm{d}\alpha
\ll Y^{v-k+k\mathfrak{d}(v)+\varepsilon'}\qquad\bigl(2\le Z\le Y^{\eta'}\bigr),
\end{equation}
uniformly for all functions $w:\mathbb{N}\to\mathbb{C}$ with $|w(n)|\le1$, where the implied constant depends on $k$,
$v$ and $\varepsilon'$ only. For $v\ge4$ this is \cite[Theorem~2.2]{BW2025}, which is stated for $k\ge6$ (we have
$k\ge37$ throughout the main part of the paper), concerns the sum over $\mathcal{A}(Y,Z)$ with arbitrary complex
weights $w(n)$, and bounds its mean value of order $v$ by $\max_{n\le Y}|w(n)|^v$ times the right hand side of
\eqref{eq:admexp}. (For even $v$ and $w=1$ the estimate is \cite[Theorem~2.1]{Woo1993}; see also
\cite[\S7]{BW2023}.) For $0\le v\le4$ we appeal to Hua's lemma. The mean value of order
$4$ is the sum of $w(n_1)w(n_2)\overline{w(n_3)w(n_4)}$ over the solutions of $n_1^k+n_2^k=n_3^k+n_4^k$ with
$n_i\in\mathcal{A}(Y,Z)$; this is at most the number of solutions in natural numbers $n_i\le Y$, which is
$\ll Y^{2+\varepsilon'}$ by \cite[Lemma~2.5]{Vau1997}. By H\"older's inequality the left hand side of
\eqref{eq:admexp} is therefore $\ll Y^{v/2+\varepsilon'}$. This suffices, since
$\frac v2\le v-k+k\mathfrak{d}(v)$: the number $y:=1-\frac{v}{2k}$ lies in $(0,1]$ and satisfies
$y+\log y\le2y-1=1-\frac vk$, whence $y\le\mathfrak{d}(v)$.

\begin{lemma}\label{lem:apriori}
Let $0<z_*\le\frac12$. Suppose that $\eta$ is sufficiently small in terms of $k$, $\gamma$, $\varepsilon$ and $z_*$.
Let $X=P^x$ with $\gamma\le x\le1$, let $W=P^\lambda\ge1$ and $z:=\lambda/x$. Then $D(X,W)\le X^k$, and if
$z_*\le z\le\frac12$ then
\[
D(X,W)\ll P^{\,k\lambda\Psi(z)+\varepsilon}.
\]
\end{lemma}
\begin{proof}
The first bound is trivial. Let $a\in\mathcal{W}(X)$. The coefficients $a(n)$ vanish outside $\mathcal{A}(X,R)$, and
$R=P^\eta\le X^{\eta_1}$ with $\eta_1:=\eta/\gamma$, because $x\ge\gamma$. Let $v\ge0$ be a real number. By Chebyshev's
inequality, and by \eqref{eq:admexp} with $Y=X$, $Z=R$, $w=a$ and $\varepsilon'=\frac12\varepsilon$, if
$\eta_1\le\eta'(v,\frac12\varepsilon)$ then
\[
X^k\operatorname{meas}\{\alpha\in\mathbb{T}:\ |F_a(\alpha)|\ge X/W\}\le W^vX^{k-v}\int_{\mathbb{T}}|F_a(\alpha)|^v\,
\mathrm{d}\alpha\ll W^vX^{k\mathfrak{d}(v)}P^{\varepsilon/2},
\]
uniformly in $a$. Now let $z_*\le z\le\frac12$. Put $\delta:=z/(1-z)\le1$ and $t:=k(1-\delta-\log\delta)\ge0$, so
that $\mathfrak{d}(t)=\delta$, and let $v$ be the least integral multiple of $\frac12\varepsilon$ with $v\ge t$. Then
$\mathfrak{d}(v)\le\delta$ and $v\le t+\frac12\varepsilon$, and $\lambda\le x\le1$, so that
\[
W^vX^{k\mathfrak{d}(v)}\le P^{(t+\varepsilon/2)\lambda+k\delta x}
=P^{k\lambda(1-\delta-\log\delta+\delta/z)+\varepsilon\lambda/2}\le P^{k\lambda\Psi(z)+\varepsilon/2},
\]
since $1-\delta+\delta/z=2$ and $-\log\delta=\log\frac{1-z}{z}$. As $t\le k(1+\log(1/z_*))$, the number $v$ belongs to
a finite set that depends on $k$, $\varepsilon$ and $z_*$ only, and $\eta_1=\eta/\gamma$ is small enough for all of
its elements when $\eta$ is small.
\end{proof}
The choice of $t$ in this proof is the optimal one: for fixed $x$ and $\lambda$ the function
$v\mapsto v\lambda+k\mathfrak{d}(v)x$ is convex, and its derivative $\lambda-x\,\mathfrak{d}(v)/(1+\mathfrak{d}(v))$
vanishes at $v=t$. This is the place where it matters that \eqref{eq:admexp} holds for all real orders $v$, and not
only for even integers. Note that $k\lambda\Psi(z)=kx$ for $z=\frac12$, so that the bound of the lemma then agrees
with the trivial one up to the factor $P^{\varepsilon}$.

\section{The potential and the main induction}\label{s:pot}
We shall bound $D(P^x,P^\lambda)$ by $P^{\Phi(x,\lambda)}$, up to a factor $P^{4k\gamma+2\varepsilon}$, for a function
$\Phi$ of the shape $k\lambda\,\mathcal{G}(\lambda/x)$ which is constructed along the lines of \S\ref{ss:origin}. The parameters $k$, 
$\Theta$, $\gamma$, $\delta_0$, $\varepsilon_2$ and $\varepsilon$ are those of \S\ref{s:setup}.

\subsection{Definitions}\label{ss:potdef}
For $1\le\theta\le\Theta$ let
\[
M(\theta):=\tfrac12\bigl(1-\delta_0-\eta_k(\theta)\bigr)\,\sigma(\theta).
\] By \eqref{eq:admcons} and \eqref{eq:params}, we have $1-\delta_0-\eta_k(\theta)\ge1-\delta_0-\eta_k(\Theta)>0$. As $\eta_k$ is increasing and left-continuous and $\sigma$ 
is continuous and nonincreasing, the function $M$ is positive, strictly decreasing and left-continuous; its only 
discontinuities are downward jumps at those of the points $\frac94$ and $\frac{25}8$ that lie in
$[1,\Theta)$. Hence
\[
\theta(z):=\max\{\theta\in[1,\Theta]:\ M(\theta)\ge z\}\quad(0\le z\le M(1)),\qquad u_\Theta:=M(\Theta),
\]
is well defined and nonincreasing, one has $M(\theta(z))\ge z$, and $\theta(z)=\Theta$ exactly when $z\le u_\Theta$. Since 
$\sigma(\theta(z))\ge\sigma(\Theta)$, we have
\begin{equation}\label{eq:adm}
\bigl(1-\eta_k(\theta)\bigr)\sigma(\theta)\ge2z+\delta_0\,\sigma(\Theta)\qquad\text{for }\theta=\theta(z).
\end{equation}
Next let
\begin{gather*}
h_c:=2\delta_0+\frac{36}{5(k-1)},\qquad w_c:=\frac1{10}-\frac{h_c}{50}-\frac{\varepsilon_2}{4},\qquad z_c:=(1-
h_c)\,w_c,\\
\theta_0:=3-12w_c=\frac95+\frac{6h_c}{25}+3\varepsilon_2 .
\end{gather*}
Then $h_c<\frac14$, because $\delta_0<\frac1{40}$ and $k\ge37$, and $\frac95<\theta_0<2$. So
$\sigma(\theta_0)=(3-\theta_0)/6=2w_c$ and $\eta_k(\theta_0)=4\theta_0/k$. Now
\[
\frac{4\theta_0}{k}=\frac{36}{5k}+\frac{24\,h_c}{25k}+\frac{12\,\varepsilon_2}{k}\le\delta_0+\frac{36}{5(k-1)}=
h_c-\delta_0,
\]
because $\frac{36}{5(k-1)}-\frac{36}{5k}=\frac{36}{5k(k-1)}\ge\frac{24}{25k}\cdot\frac{36}{5(k-1)}$ and 
$\frac{48\delta_0}{25k}+\frac{12\varepsilon_2}{k}\le\delta_0$. Hence $M(\theta_0)$ is at least $\frac12(1-h_c)\cdot2w_c=z_c$,
that is, one has $\theta(z_c)\ge\theta_0$. Moreover
$1-z_c\le1-w_c+\frac{h_c}{10}=\frac9{10}+\frac{3h_c}{25}+\frac{\varepsilon_2}4$, so that
\[
2(1+\varepsilon_2)(1-z_c)\le\frac95+\frac{6h_c}{25}+\varepsilon_2\Bigl(\frac12+\frac95+\frac{6h_c}{25}+
\frac{\varepsilon_2}{2}\Bigr)\le\theta_0 .
\]
Thus
\begin{equation}\label{eq:H}
\theta(z)\ge\theta(z_c)\ge\theta_0\ge2(1+\varepsilon_2)(1-z_c)\qquad(0\le z\le z_c).
\end{equation}
Note also that
\begin{equation}\label{eq:uzc}
u_\Theta\le M\bigl(\tfrac94\bigr)<\tfrac1{16}<z_c<\tfrac1{10},
\end{equation}
since $\sigma(\frac94)=\frac18$ and $z_c\ge\frac34\bigl(\frac1{10}-\frac1{200}-\frac1{400}\bigr)$. With $\Psi$ as in 
\S\ref{s:apriori}, define
\[
\mathcal{G}(z):=\begin{cases}
1/z,& z\ge\frac12,\\[2pt]
\Psi(z),& z_c\le z\le\frac12,\\[2pt]
\mathcal{G}(z_c)+2(1+\varepsilon_2)\displaystyle\int_{z}^{z_c}\frac{\mathrm{d} u}{u\,\theta(u)},& 0<z\le z_c .
\end{cases}
\]
Since $\theta(u)=\Theta$ for $u\le u_\Theta$, we have
\begin{equation}\label{eq:Gtail}
\mathcal{G}(z)=\mathcal{G}(u_\Theta)+c_\Theta\,\log\frac{u_\Theta}{z}\quad(0<z\le u_\Theta),\qquad\text{where}\quad c_\Theta:=
\frac{2(1+\varepsilon_2)}{\Theta}.
\end{equation}
For $\gamma\le x\le1$ and $\lambda>0$ let
\begin{gather*}
\Phi(x,\lambda):=k\lambda\,\mathcal{G}\Bigl(\frac{\max\{\lambda,\gamma u_\Theta\}}{x}\Bigr),\qquad \Phi(x,0):=0,\\
\mathcal{G}_\gamma:=\mathcal{G}(\gamma u_\Theta)=\mathcal{G}(u_\Theta)+c_\Theta\log(1/\gamma) .
\end{gather*}
Thus $\Phi(x,\lambda)=k\lambda\,\mathcal{G}(\lambda/x)$ unless $\lambda<\gamma u_\Theta$; the floor $\gamma u_\Theta$ only 
serves to keep $\Phi$ Lipschitz continuous. Observe that $\Phi(x,\lambda)=kx$ when $\lambda/x\ge\frac12$, and
$\Phi(x,\lambda)=k\lambda\Psi(\lambda/x)$ when $z_c\le\lambda/x\le\frac12$; these are the trivial bound and the bound
of Lemma~\ref{lem:apriori}.

\begin{lemma}\label{lem:pot}
\textup{(i)} The function $\mathcal{G}$ is continuous and nonincreasing, and
\[
\mathcal{G}(u_\Theta)\le\Psi(z_c)+2(1+\varepsilon_2)\Bigl(I(2w_c)-T(\Theta)+\int_{9/5}^{\Theta}
\frac{\mathrm{d}\bigl(-\log(1-\delta_0-\eta_k(\theta))\bigr)}{\theta}\Bigr).
\]

\textup{(ii)} The function $\Phi$ is locally Lipschitz continuous on $[\gamma,1]\times[0,\infty)$, and it is
continuously differentiable outside the line $\lambda=\gamma u_\Theta$ and the ray $\lambda=z_cx$. There
$0\le\partial_\lambda\Phi\le \mathcal{G}_\gamma k$ and $\partial_x\Phi\ge0$, and $\partial_\lambda\Phi\ge2k$ if
$\lambda/x\le\frac15$. Consequently, for $\gamma\le x\le1$ and $0\le\lambda_1\le\lambda_2$, we have
\[
\Phi(x,\lambda_2)-\Phi(x,\lambda_1)\le\mathcal{G}_\gamma k(\lambda_2-\lambda_1),\quad\text{and}\quad
\Phi(x,\lambda_2)-\Phi(x,\lambda_1)\ge2k(\lambda_2-\lambda_1)\ \text{ if }\lambda_2\le\tfrac15x .
\]
Moreover $\mathcal{G}(z)+z\,\mathcal{G}'(z)>2$ for almost all $z\in(0,\frac15]$.

\textup{(iii)} Let $\gamma\le x\le1$ and $\lambda\ge0$, suppose that $z:=\lambda/x<z_c$, put $\theta:=\theta(z)$, and let
$(1+\varepsilon_2)^{-1}\theta x/k\le y\le\min\{\theta x/k,\,x-\gamma\}$. Then $\Phi(x,\lambda)-\Phi(x-y,\lambda)\ge2\lambda$.

\textup{(iv)} For $0<z\le1$ one has $\mathcal{G}(z)\le \mathcal{G}(u_\Theta)+c_\Theta\,\log(u_\Theta/z)$, with $c_\Theta$ as in \eqref{eq:Gtail}. 
Moreover the function $z\mapsto z\,\mathcal{G}(z)$ is concave on $(0,1]$.
\end{lemma}
\begin{proof}
(i) Continuity and monotonicity are clear from the definition, as $\Psi$ is decreasing and $\Psi(\frac12)=2$. Let 
$\theta_c:=\theta(z_c)$, and let $\theta_c=t_0<t_1<\dots<t_n=\Theta$ be a partition of $[\theta_c,\Theta]$. If 
$M(t_{i+1})<u\le M(t_i)$ then $\theta(u)\ge t_i$, and these intervals cover $(u_\Theta,z_c]$ because $M(\theta_c)\ge 
z_c$. Hence, with the nondecreasing functions $\psi_1:=-\log\sigma$ and $\psi_2:=-\log(1-\delta_0-\eta_k)$, we have
\[
\int_{u_\Theta}^{z_c}\frac{\mathrm{d} u}{u\,\theta(u)}\le\sum_{i<n}\frac1{t_i}\log\frac{M(t_i)}{M(t_{i+1})}=\sum_{i<n}
\frac{\psi_1(t_{i+1})-\psi_1(t_i)}{t_i}+\sum_{i<n}\frac{\psi_2(t_{i+1})-\psi_2(t_i)}{t_i}.
\]
As the mesh of the partition tends to $0$, the two sums tend to the Riemann--Stieltjes integrals of $1/\theta$ with
respect to $\psi_1$ and $\psi_2$ over $[\theta_c,\Theta]$; the integrand is continuous and $\psi_1$ and $\psi_2$ are monotone, so these sums converge. No jump of $\psi_2$ lies at $\theta_c$, since $M(\theta_c)\ge z_c>\frac1{16}>
M(\frac94)$ gives $\theta_c<\frac94$; and, as $\eta_k$ is left-continuous, a jump at $\Theta$ itself is not counted,
in accordance with the definition of $R_k$. The resulting integral differs from the one in $R_k(\Theta)$ only through
$\delta_0$; the limit $\delta_0\to0$ is taken in \S\ref{ss:major}. The second of these is at most the integral in the 
statement, because $\theta_c\ge\frac95$ by \eqref{eq:H}. For the first, note that $\sigma(t_{i+1})<s\le\sigma(t_i)$ 
implies $\theta^*(s)<t_{i+1}$, so that
\[
\frac{\psi_1(t_{i+1})-\psi_1(t_i)}{t_{i+1}}\le\int_{\sigma(t_{i+1})}^{\sigma(t_i)}
\frac{\mathrm{d} s}{s\,\theta^*(s)} .
\]
Replacing $1/t_i$ by $1/t_{i+1}$ in the first sum does not change its limit, and therefore
\[
\int_{\theta_c}^{\Theta}\frac{\mathrm{d}\psi_1(\theta)}{\theta}\le\int_{\sigma(\Theta)}^{\sigma(\theta_c)}
\frac{\mathrm{d} s}{s\,\theta^*(s)}=I\bigl(\sigma(\theta_c)\bigr)-T(\Theta)\le I(2w_c)-T(\Theta),
\]
since $\sigma(\theta_c)\le\sigma(\theta_0)=2w_c$.

(ii) The function $\mathcal{G}$ is locally Lipschitz continuous on $(0,\infty)$, and so is $\Phi$ on the region described, as 
the argument of $\mathcal{G}$ is at least $\gamma u_\Theta$. Let $\mathfrak{g}(z):=-z\mathcal{G}'(z)$; thus
\begin{equation}\label{eq:g}
\mathfrak{g}(z)=\begin{cases}
2(1+\varepsilon_2)/\theta(z),& z<z_c,\\[2pt]
1/(1-z),& z_c<z<\tfrac12,\\[2pt]
1/z,& z>\tfrac12,
\end{cases}
\end{equation}
at the points of differentiability. As $M$ is strictly decreasing, the function $\theta(\cdot)$ is continuous; hence $\mathcal{G}$
is continuously differentiable on $(0,\infty)\setminus\{z_c\}$ (at $z=\frac12$ both one-sided derivatives equal
$-4$), and $\Phi$ is continuously differentiable outside the line $\lambda=\gamma u_\Theta$ and the ray
$\lambda=z_cx$. The lines on which $x$ is constant meet each of these two sets in at most one point, so that $\Phi$
is the integral of its derivative along them; so the two inequalities for $\Phi(x,\lambda_2)-\Phi(x,\lambda_1)$ follow
from the bounds for $\partial_\lambda\Phi$, which we now establish. Put $z^\flat:=\max\{\lambda,\gamma u_\Theta\}/x$. If $\lambda>\gamma u_\Theta$ 
then $z^\flat=\lambda/x$, so that $\partial_\lambda\Phi=k(\mathcal{G}(z^\flat)-\mathfrak{g}(z^\flat))$ and $\partial_x\Phi=k
\lambda\,\mathfrak{g}(z^\flat)/x$; 
if $\lambda<\gamma u_\Theta$ then $\partial_\lambda\Phi=k\,\mathcal{G}(z^\flat)$ and $\partial_x\Phi=k
\lambda\,\mathfrak{g}(z^\flat)/x$. So 
$\partial_x\Phi\ge0$, and $\partial_\lambda\Phi\le k\,\mathcal{G}(z^\flat)\le k\,\mathcal{G}(\gamma u_\Theta)$ because $z^\flat\ge\gamma 
u_\Theta$. Next, the difference $\mathcal{G}(z)-\mathfrak{g}(z)$ vanishes for $z>\frac12$. For $z_c<z<\frac12$ it equals
$\Psi(z)-\frac1{1-z}$, which is decreasing in $z$ and vanishes at $z=\frac12$, and it is at least
$2+\log4-\frac54>2$ for $z\le\frac15$. For $z<z_c$ we have $\mathfrak{g}(z)\le2(1+\varepsilon_2)/\theta(z_c)\le\frac{2.02}{1.8}$ 
by \eqref{eq:H}, and $\mathcal{G}(z)\ge \mathcal{G}(z_c)\ge\Psi(\frac1{10})>4.19$, so $\mathcal{G}-\mathfrak{g}>3$. Thus $\mathcal{G}-\mathfrak{g}>2$
almost everywhere on $(0,\frac15]$, which is the last assertion of (ii). Finally, if $\lambda<\gamma u_\Theta$ then 
$z^\flat\le u_\Theta<z_c$ and $\mathcal{G}(z^\flat)>4.19$.

(iii) Let $z_1:=\max\{\lambda,\gamma u_\Theta\}/x$ and $z_1':=\max\{\lambda,\gamma u_\Theta\}/(x-y)$. Then $z\le 
z_1<z_c$ by \eqref{eq:uzc}, while $\log(z_1'/z_1)=\log\frac{x}{x-y}\ge y/x\ge(1+\varepsilon_2)^{-1}\theta/k$, and 
$z_1'\le2z_1<\frac15$ since $\theta\le k/2$. With $\mathfrak{g}$ as in \eqref{eq:g}, we have
\[
\Phi(x,\lambda)-\Phi(x-y,\lambda)=k\lambda\bigl(\mathcal{G}(z_1)-\mathcal{G}(z_1')\bigr)=k\lambda\int_{z_1}^{z_1'}\mathfrak{g}(u)\,
\frac{\mathrm{d} u}u .
\]
Let $z_1<u<z_1'$. If $u<z_c$ then $\mathfrak{g}(u)=2(1+\varepsilon_2)/\theta(u)\ge2(1+\varepsilon_2)/\theta$, because $u\ge z$ 
and $\theta(\cdot)$ is nonincreasing. If $z_c<u<\frac15$ then 
$\mathfrak{g}(u)=\frac1{1-u}\ge\frac1{1-z_c}\ge2(1+\varepsilon_2)/\theta(z_c)\ge2(1+\varepsilon_2)/
\theta$ by \eqref{eq:H}. Hence 
the integral is at least $\frac{2(1+\varepsilon_2)}{\theta}\cdot\frac{\theta}{(1+\varepsilon_2)k}=\frac2k$.
For $\lambda=0$ the assertion is trivial.

(iv) For $z\le u_\Theta$ there is equality, by \eqref{eq:Gtail}. Let $\mathfrak{g}$ be as in \eqref{eq:g}. For almost all 
$u\in(u_\Theta,1)$ we have $\mathfrak{g}(u)\ge c_\Theta$: if $u<z_c$, then $\mathfrak{g}(u)=2(1+\varepsilon_2)/\theta(u)$ and $\theta(u)\le
\Theta$; 
if $z_c<u<\frac12$, then $\mathfrak{g}(u)=1/(1-u)\ge1/(1-z_c)\ge2(1+\varepsilon_2)/\theta(z_c)\ge c_\Theta$ by \eqref{eq:H}; and if 
$u>\frac12$, then $\mathfrak{g}(u)=1/u\ge1>c_\Theta$, since $\Theta\ge\frac94$ and $\varepsilon_2\le\frac1{100}$. As $\mathcal{G}$ is locally 
Lipschitz continuous, it follows that $\mathcal{G}(u_\Theta)-\mathcal{G}(z)=\int_{u_\Theta}^z\mathfrak{g}(u)\,\mathrm{d} u/u\ge c_\Theta\log(z/u_\Theta)$ 
for $u_\Theta\le z\le1$. This is the first assertion. The derivative of $z\,\mathcal{G}(z)$ is $\mathcal{G}(z)-\mathfrak{g}(z)$. The function $\mathfrak{g}$ is 
nondecreasing on $(0,\frac12)$, because $\theta(\cdot)$ is nonincreasing, the function $1/(1-z)$ is increasing, and $\mathfrak{g}$ jumps 
upwards at $z_c$, by \eqref{eq:H}. Hence $\mathcal{G}-\mathfrak{g}$ is nonincreasing on $(0,\frac12)$, where it is nonnegative (see
the proof of (ii)), and it vanishes on $(\frac12,1)$. So $z\,\mathcal{G}(z)$ is concave.
\end{proof}

\subsection{Shallow paths}
The second term in \eqref{eq:iter} requires the potential to decrease along paths on which the length of the sum and
the level of the large values decrease at comparable rates. We state the estimate for a class of potentials that
includes those of Appendix~\ref{s:appendix}.

\begin{lemma}[shallow paths]\label{lem:path}
Let $\mathcal{G}:(0,\infty)\to[0,\infty)$ be nonincreasing and locally Lipschitz continuous, and put
$\mathfrak{g}(z):=-z\,\mathcal{G}'(z)$. Suppose that $\mathcal{G}\ge2$ on $(0,\frac15]$, and that
$\mathcal{G}-\mathfrak{g}\ge2$ almost everywhere on $(0,\frac15]$. Let $0<u\le\frac15$. For $\gamma\le x\le1$ put
$\Phi(x,0):=0$ and
\[
\Phi(x,\lambda):=k\lambda\,\mathcal{G}\bigl(\max\{\lambda,\gamma u\}/x\bigr)\qquad(\lambda>0).
\]
Let $\gamma\le x\le1$ and $0\le\lambda\le\frac15x$, let $0\le\delta\le\frac12$, and let
$0\le t\le\min\{\lambda/(1-\delta),\,x-\gamma\}$. Then
\[
\Phi\bigl(x-t,\ \lambda-(1-\delta)t\bigr)\le\Phi(x,\lambda)-2(1-\delta)k\,t .
\]
In particular this holds for the potential of \S\textup{\ref{ss:potdef}}, with $u=u_\Theta$.
\end{lemma}

\begin{proof}
For $0\le\tau\le t$ let $x(\tau):=x-\tau$ and $\lambda(\tau):=\lambda-(1-\delta)\tau$; thus $x(\tau)\ge\gamma$
and $\lambda(\tau)\ge0$. Put $\varphi(\tau):=\Phi(x(\tau),\lambda(\tau))$. The function $\Phi$ is continuous, so $\varphi$ is continuous. As
$\lambda(\cdot)$ is strictly decreasing, there is $\tau_1\in[0,t]$ such that $\lambda(\tau)\ge\gamma u$ for
$\tau\le\tau_1$ and $\lambda(\tau)<\gamma u$ for $\tau>\tau_1$ (if $\lambda<\gamma u$, the first range is $\{0\}$, and
nothing is claimed there). We show that $\varphi$ is Lipschitz continuous on each of the two ranges, with
$\varphi'\le-2(1-\delta)k$ almost everywhere. This implies the lemma.

\emph{The range $\tau\le\tau_1$.} On this range we have $\varphi(\tau)=k\,x(\tau)\,\mathfrak{h}(\rho(\tau))$, with the
functions $\mathfrak{h}(v):=v\,\mathcal{G}(v)$ and $\rho(\tau):=\lambda(\tau)/x(\tau)>0$. Here
\[
\rho(\tau)-\rho(0)=\frac{\tau\bigl(\lambda-(1-\delta)x\bigr)}{x(x-\tau)}\le0,\qquad
\rho'(\tau)=\frac{\lambda-(1-\delta)x}{(x-\tau)^2}<0,
\]
because $\lambda\le\frac15x<(1-\delta)x$. So $\rho$ is a decreasing $C^1$ diffeomorphism onto an interval contained
in $(0,\frac15]$. The function $\mathfrak{h}$ is locally Lipschitz continuous on $(0,\infty)$, with
$\mathfrak{h}'=\mathcal{G}-\mathfrak{g}$ almost everywhere, and the preimage under $\rho$ of a null set is a null set.
Hence $\varphi$ is Lipschitz continuous, and for almost all~$\tau$, using $x(\tau)\rho'(\tau)=\rho(\tau)-(1-\delta)$, we have
\[
\varphi'(\tau)=-k\,\mathfrak{h}(\rho)+k\,\mathfrak{h}'(\rho)\,\bigl(\rho-(1-\delta)\bigr)
=-k\bigl(\rho\,\mathfrak{g}(\rho)+(1-\delta)(\mathcal{G}(\rho)-\mathfrak{g}(\rho))\bigr)\le-2(1-\delta)k,
\]
since $\mathfrak{g}\ge0$ and $\mathcal{G}-\mathfrak{g}\ge2$ almost everywhere on $(0,\frac15]$.

\emph{The range $\tau\ge\tau_1$.} Here $\varphi(\tau)=k\lambda(\tau)\,\mathcal{G}(w(\tau))$ with
$w(\tau):=\gamma u/x(\tau)\in(0,u]\subseteq(0,\frac15]$, an increasing $C^1$ function with $w'(\tau)=w(\tau)/x(\tau)$.
As before $\varphi$ is Lipschitz continuous, and for almost all $\tau$
\[
\varphi'(\tau)=-(1-\delta)k\,\mathcal{G}(w)-k\lambda(\tau)\,\frac{\mathfrak{g}(w)}{x(\tau)}\le-(1-\delta)k\,
\mathcal{G}(w)\le-2(1-\delta)k .
\]

For the potential of \S\ref{ss:potdef} the hypotheses hold with $u=u_\Theta$: the function $\mathcal{G}$ is nonincreasing and locally Lipschitz continuous, one has $\mathcal{G}\ge\Psi(\frac15)>2$ on $(0,\frac15]$ and $\mathcal{G}-\mathfrak{g}>2$ almost everywhere on $(0,\frac15]$ by Lemma~\ref{lem:pot}(ii), and $u_\Theta<\frac1{16}$ by \eqref{eq:uzc}.
\end{proof}

\subsection{The induction}
The following proposition is the main result of this section. It bounds the quantities $D(X,W)$ of
\S\ref{s:setup} by means of the potential $\Phi$.
\begin{proposition}\label{prop:main}
Suppose that $\eta$ is sufficiently small in terms of $k$, $\Theta$, $\delta_0$, $\varepsilon_2$, $\gamma$ and
$\varepsilon$. Then, for all sufficiently large $P$, one has
\[
D(P^x,P^\lambda)\le P^{\,4k\gamma+2\varepsilon+\Phi(x,\lambda)}\qquad(\gamma\le x\le1,\ \lambda\ge0).
\]
\end{proposition}

The proof is an induction on the length $X=P^x$ of the sum; more precisely, on the integer $\mathfrak{n}(x)$ defined below,
which counts the factors $1-\frac1k$ that are needed to bring $x$ below $4\gamma$. Each application of
Lemma~\ref{lem:iter} shortens the sums
in its first term by a factor at least $X^{-1/k}$, while the sums in its second term may be only slightly shorter than
$X$; their contribution is absorbed, by means of a bound in which the quantity to be estimated occurs on both sides.
Let $C_3\ge1$ be such that the bound of Lemma~\ref{lem:apriori} with $z_*:=z_c$ holds in the form
$D(P^x,P^\lambda)\le C_3P^{k\lambda\Psi(z)+\varepsilon}$, and suppose that $\eta$ is small enough for that lemma. Put
\[
\Upsilon:=1152\,L^3\,(3k^2)^{\omega_1}\,(16L)^{k\mathcal{G}_\gamma}.
\]
For $x>0$ let $\mathfrak{n}(x):=1+\max\{0,\lceil\log(x/(4\gamma))/c_k\rceil\}$ with $c_k:=-\log(1-\frac1k)$. Then $\mathfrak{n}$ is nondecreasing, with $\mathfrak{n}(x)=1$ for $x\le4\gamma$ and $\mathfrak{n}(1)\le H_1:=2+\lfloor k\log\frac1{4\gamma}\rfloor$, and
\begin{equation}\label{eq:hdrop}
\mathfrak{n}(x')\le \mathfrak{n}(x)-1\qquad\text{whenever }4\gamma<x\le1\text{ and }0<x'\le(1-\tfrac1k)\,x .
\end{equation}
Indeed $\mathfrak{n}(x)\ge2$, and if $x'>4\gamma$ then $\log(x'/(4\gamma))/c_k\le\log(x/(4\gamma))/c_k-1$. For $m\ge1$ let
\[
\mathfrak{B}_m:=\sup\Bigl\{D(P^x,P^\lambda)\,P^{-4k\gamma-\varepsilon-\Phi(x,\lambda)}:\ \gamma\le x\le1,\ \mathfrak{n}(x)\le m,\
\lambda\ge0\Bigr\}.
\]
Since $D(P^x,P^\lambda)\le P^{kx}$ and $\Phi\ge0$, one has $\mathfrak{B}_m\le P^k<\infty$; and $\mathfrak{B}_m$ is
nondecreasing in~$m$.

\begin{lemma}\label{lem:rec}
For all sufficiently large $P$ one has $\mathfrak{B}_1\le1$, and, uniformly in $m\ge2$, one has
\[
\mathfrak{B}_m\le\max\bigl\{C_3,\ \Upsilon\mathfrak{B}_{m-1}+\tfrac12\mathfrak{B}_m\bigr\}.
\]
\end{lemma}
The requirements on $P$ in the proof depend on the parameters of \S\ref{ss:params} only, and not on $m$, $x$ or
$\lambda$; this uniformity is what makes the iteration in the deduction of Proposition~\ref{prop:main} legitimate.
The constant $C_3$ may depend on $\eta$, but not on $P$.

\begin{proof}[Deduction of Proposition~\textup{\ref{prop:main}}]
As $\mathfrak{B}_m<\infty$, Lemma~\ref{lem:rec} gives $\mathfrak{B}_m\le\max\{C_3,2\Upsilon\mathfrak{B}_{m-1}\}$, and
hence $\mathfrak{B}_{H_1}\le C_3(2\Upsilon)^{H_1}$, because $C_3,\Upsilon\ge1$. Here $H_1$ depends on $k$ and $\gamma$
only, while
\[
\log\Upsilon\le\log1152+3\log L+\frac{L\log(3k^2)}{6\log L}+k\mathcal{G}_\gamma\log(16L)=o(L).
\]
So $\mathfrak{B}_{H_1}\le P^{\varepsilon}$ for large $P$, and $D(P^x,P^\lambda)\le\mathfrak{B}_{H_1}
P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}$ for $\gamma\le x\le1$.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:rec}}]
Let $\gamma\le x\le1$ and $\lambda\ge0$, let $m\ge\mathfrak{n}(x)$, and put $X:=P^x$, $W:=P^\lambda$, $z:=\lambda/x$ and $j:=\mathfrak{n}(x)$.
We have to show that $D(X,W)P^{-4k\gamma-\varepsilon-\Phi(x,\lambda)}$ is at most $1$ if $j=1$, and at most
$\max\{C_3,\Upsilon\mathfrak{B}_{j-1}+\frac12\mathfrak{B}_j\}$ if $j\ge2$.

\emph{Case 1: $x\le4\gamma$.} Then $D(X,W)\le X^k\le P^{4k\gamma}$. This covers $j=1$.

\emph{Case 2: $x>4\gamma$ and $z\ge z_c$.} Then $\lambda\ge z_c\gamma>\gamma u_\Theta$ by \eqref{eq:uzc}, so
$\Phi(x,\lambda)=k\lambda\,\mathcal{G}(z)$, which is $kx$ if $z\ge\frac12$ and $k\lambda\Psi(z)$ otherwise. Hence
$D(X,W)\le C_3P^{\Phi(x,\lambda)+\varepsilon}$, by Lemma~\ref{lem:apriori} when $z\le\frac12$, and trivially when
$z>\frac12$.

\emph{Case 3: $x>4\gamma$ and $z<z_c$.} Then $j\ge2$. Let $\theta:=\theta(z)$, so that $\theta_0\le\theta\le\Theta$ by
\eqref{eq:H}, and in particular $\theta\ge\frac32$. By \eqref{eq:adm}, and since $2\varepsilon\le\delta_0\sigma(\Theta)$, we have
\[
W^2=X^{2z}\le X^{(1-\eta_k(\theta))\sigma(\theta)-2\varepsilon}.
\]
So Corollary~\ref{cor:iter} applies: Lemma~\ref{lem:iter} holds with $C=C_1(\omega_1)$. Let $\mathcal{D}$,
$\mathcal{E}$, $S_{\mathcal{D}}$, $N_W$ and $\mathcal{V}$ be as there, and for $d\in\mathcal{D}$ put
$y_d:=\log d/L$. Then
\begin{equation}\label{eq:yd}
\frac{\theta x}{(1+\varepsilon_2)k}\le y_d\le\frac{\theta x}k\le\frac x2 .
\end{equation}

\emph{The second term of \eqref{eq:iter}.} Let $e\in\mathcal{E}$ and $W_e:=2We^{-2/3}$. The term for $e$ vanishes
unless $W_e\ge1$. Let $W_e\ge1$, and put $y_e:=\log e/L$, $\lambda':=\lambda+\log2/L$ and
$\lambda_e:=\log W_e/L=\lambda'-\frac23y_e\ge0$. Then $y_e\le\frac32\lambda'$, and $\lambda'\le z_cx+\log2/L\le
\frac15x$, so that $x-y_e\ge\frac7{10}x>\gamma$ and $\mathfrak{n}(x-y_e)\le j$. By the definition of $\mathfrak{B}_j$, and by
Lemma~\ref{lem:path} with $\delta=\frac13$ and $t=y_e$, we have
\[
D\Bigl(\frac Xe,W_e\Bigr)\le\mathfrak{B}_j\,P^{4k\gamma+\varepsilon+\Phi(x-y_e,\,\lambda'-\frac23y_e)}
\le\mathfrak{B}_j\,P^{4k\gamma+\varepsilon+\Phi(x,\lambda')}\,e^{-4k/3}.
\]
By Lemma~\ref{lem:pot}(ii), we have $\Phi(x,\lambda')\le\Phi(x,\lambda)+k\mathcal{G}_\gamma\log2/L$. Every $e\in\mathcal{E}$
exceeds $p_0=L^3$, and $k\ge37>3$, so that
\begin{equation}\label{eq:Eprime}
\sum_{e\in\mathcal{E}}e^kD\Bigl(\frac Xe,W_e\Bigr)\le2^{k\mathcal{G}_\gamma}\,\mathfrak{B}_j\,
P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}\sum_{l>L^3}l^{-k/3}\le\tfrac12\,\mathfrak{B}_j\,
P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}
\end{equation}
for large $P$.

\emph{The first term of \eqref{eq:iter}.} Fix $d\in\mathcal{D}$ and $V\in\mathcal{V}$. By \eqref{eq:yd}, we have $x-y_d\ge\frac x2>
2\gamma$, and $x-y_d\le(1-\frac1k)x$ because $\theta/(1+\varepsilon_2)\ge\frac{1.5}{1.01}>1$; so $\mathfrak{n}(x-y_d)\le j-1$ by
\eqref{eq:hdrop}. With $\mu:=\log V/L$ this gives
\[
D\Bigl(\frac Xd,V\Bigr)\le\mathfrak{B}_{j-1}\,P^{4k\gamma+\varepsilon+\Phi(x-y_d,\mu)}.
\]
Since $V\le16LW$ by Lemma~\ref{lem:iter}, we have
\[
\mu\le\lambda^+:=\lambda+\frac{\log(16L)}L,\qquad\frac{\lambda^+}{x-y_d}\le2z+\frac{2\log(16L)}{4\gamma L}\le
\frac15
\]
for large $P$, because $2z<2z_c<\frac15-\frac12\varepsilon_2$ by the definition of $z_c$. By Lemma~\ref{lem:pot}(ii) the function
$\mu\mapsto\Phi(x-y_d,\mu)-\mu$ is therefore nondecreasing on $[0,\lambda^+]$. Hence, using Lemma~\ref{lem:pot}(ii)
again and then Lemma~\ref{lem:pot}(iii), which is applicable by \eqref{eq:yd}, we have
\begin{align*}
3\lambda-\mu+\Phi(x-y_d,\mu)&\le2\lambda+\Phi(x-y_d,\lambda^+)\le2\lambda+\Phi(x-y_d,\lambda)+
\frac{k\mathcal{G}_\gamma\log(16L)}L\\
&\le\Phi(x,\lambda)+\frac{k\mathcal{G}_\gamma\log(16L)}L .
\end{align*}
As $W^3/V=P^{3\lambda-\mu}$, it follows that
\[
\frac{W^3}V\,D\Bigl(\frac Xd,V\Bigr)\le(16L)^{k\mathcal{G}_\gamma}\,\mathfrak{B}_{j-1}\,
P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}.
\]
Now $4N_W^2S_{\mathcal{D}}\le72L^3$ by Lemma~\ref{lem:iter}, while $C_1(\omega_1)=16k^{\omega_1}(2k+1)^{\omega_1}\le16(3k^2)^{\omega_1}$, so that the first
term of \eqref{eq:iter} is at most
\begin{equation}\label{eq:Efinal}
72L^3\cdot16(3k^2)^{\omega_1}\cdot(16L)^{k\mathcal{G}_\gamma}\,\mathfrak{B}_{j-1}
P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}=\Upsilon\,\mathfrak{B}_{j-1}P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}.
\end{equation}

By \eqref{eq:iter}, \eqref{eq:Eprime} and \eqref{eq:Efinal}, we have $D(X,W)\le(\Upsilon\mathfrak{B}_{j-1}+\frac12
\mathfrak{B}_j)P^{4k\gamma+\varepsilon+\Phi(x,\lambda)}$ in Case~3. This proves the lemma.
\end{proof}

\begin{corollary}\label{cor:moment}
Suppose that $\eta$ is as in Proposition~\textup{\ref{prop:main}}. Let $r>0$ and $\Delta\ge0$ be real numbers such that
\begin{equation}\label{eq:rDelta}
k\,z\,\mathcal{G}(z)\le r\,z+\Delta\qquad(0<z\le1).
\end{equation}
Then, uniformly for $1\le X\le P$ and $a\in\mathcal{W}(X)$, one has
\[
\int_{\mathbb{T}}|F_a(\alpha)|^r\,\mathrm{d}\alpha\ll X^{\,r-k+\Delta}P^{\,4k\gamma+3\varepsilon},
\]
where the implied constant depends also on $r$; in particular
\[
\int_{\mathbb{T}}|f(\alpha)|^r\,\mathrm{d}\alpha\ll P^{\,r-k+\Delta+4k\gamma+3\varepsilon} .
\]
The hypothesis \eqref{eq:rDelta} holds with $\Delta=b$ whenever the numbers $b>0$ and $r>0$ satisfy
$r\ge k\bigl(\mathcal{G}(u_\Theta)+a_*\bigr)$, where
\begin{equation}\label{eq:astar}
a_*:=c_\Theta\,\log\frac{k\,c_\Theta\,u_\Theta}{\mathrm{e}\,b}
\end{equation}
and $c_\Theta$ is as in \eqref{eq:Gtail}.
\end{corollary}
\begin{proof}
Since $\mathcal{G}(1)=1$, the hypothesis \eqref{eq:rDelta} implies $\Delta\ge k-r$, so that $X^{r-k+\Delta}\ge1$. Let
$X=P^x\le P$ and $a\in\mathcal{W}(X)$. If $x<\gamma$, then $\int|F_a|^r\le X^r=X^{r-k+\Delta}X^{k-\Delta}\le
X^{r-k+\Delta}P^{k\gamma}$. Let $x\ge\gamma$, and let $0<\lambda\le x$ and $z:=\lambda/x$. As $\mathcal{G}$ is nonincreasing, the hypothesis \eqref{eq:rDelta} gives
\[
\Phi(x,\lambda)\le k\lambda\,\mathcal{G}(z)=x\cdot kz\,\mathcal{G}(z)\le r\lambda+\Delta x .
\]
So, by Proposition~\ref{prop:main}, we have
\[
\operatorname{meas}\{\alpha:\ |F_a(\alpha)|\ge XP^{-\lambda}\}\le X^{-k}P^{4k\gamma+2\varepsilon+r\lambda+\Delta x}
\qquad(0\le\lambda\le x).
\]
For $\lambda<0$ the set on the left is empty, since $|F_a|\le X$, and for $\lambda>x$ its measure is at most~$1$.
Therefore
\[
\int_{\mathbb{T}}|F_a|^r\,\mathrm{d}\alpha=rL\int_{-\infty}^{\infty}(XP^{-\lambda})^r\operatorname{meas}\{\alpha:
|F_a(\alpha)|\ge XP^{-\lambda}\}\,\mathrm{d}\lambda\le rL\,X^{r-k+\Delta}P^{4k\gamma+2\varepsilon}+1,
\]
and $1\le X^{r-k+\Delta}$. For the second assertion let $b>0$ and $r\ge k(\mathcal{G}(u_\Theta)+a_*)$. By
Lemma~\ref{lem:pot}(iv), for $0<z\le1$, we have
\[
k\,z\,\mathcal{G}(z)-r\,z\le k\,z\bigl(\mathcal{G}(z)-\mathcal{G}(u_\Theta)-a_*\bigr)\le k\,z\Bigl(c_\Theta\,\log
\frac{u_\Theta}{z}-a_*\Bigr)\le\frac{k\,c_\Theta\,u_\Theta}{\mathrm{e}}\,\mathrm{e}^{-a_*/c_\Theta}=b,
\]
the maximum over $z>0$ of the third expression being attained at $z=u_\Theta\mathrm{e}^{-1-a_*/c_\Theta}$.
\end{proof}
The point of Corollary~\ref{cor:moment} is that $r$ need not exceed $k\sup\mathcal{G}$, which is infinite: the excess
of $\Phi(x,\lambda)$ over $r\lambda$ is at most $bx$, and a factor $P^{b}$ will be recovered on the minor arcs from the
bound of Weyl type for smooth Weyl sums (\S\ref{s:circle}). The number $a_*$ is negative when $b>k\,c_\Theta\,u_\Theta/
\mathrm{e}$, and $r$ is then allowed to be smaller than $k\,\mathcal{G}(u_\Theta)$; this is possible because, by
Lemma~\ref{lem:pot}(iv), the function $\mathcal{G}$ lies below its tail \eqref{eq:Gtail} also for $z>u_\Theta$. The
uniformity in the coefficients is needed in \S\S\ref{s:circle} and~\ref{s:ls}: in \S\ref{s:circle} for the sums
$f(\cdot\,;P,R')$ with $R'<R$, and in \S\ref{s:ls} because the large sieve estimate of \cite{BW2025} requires
admissible exponents that hold uniformly in the coefficients (Lemma~\ref{lem:admissible}). Compared with the moments of a smooth Weyl sum that are known otherwise, namely \eqref{eq:admexp}, the gain is large when $k$ is large: for $r$ near $C_0k$ the exponent in
\eqref{eq:admexp} is $k\,\mathfrak{d}(C_0k)=0.0049\,k$, whereas Corollary~\ref{cor:moment} gives the exponent
$b+4k\gamma+3\varepsilon$ for every $r\ge k(\mathcal{G}(u_\Theta)+a_*(b))$. For a given order $r$ the corollary
admits
\[
b=b(r)=\frac{k\,c_\Theta\,u_\Theta}{\mathrm{e}}\exp\Bigl(-\frac{r/k-\mathcal{G}(u_\Theta)}{c_\Theta}\Bigr),
\]
which tends to $0$ as $r$ increases, but slowly when $\Theta$ is small. For instance, at $r=C_0k$ and with
$\Theta=\Theta^\sharp(k)$, in the limit $\delta_0,\varepsilon_2\to0$, one has $b(C_0k)=0.118$ for $k=37$, against
$k\,\mathfrak{d}(C_0k)=0.181$, and $b(C_0k)=0.0083$ for $k=1000$, against $4.90$.

\section{The circle method}\label{s:circle}
In this section we prove Theorems~\ref{thm:explicit}, \ref{thm:almostexplicit} and~\ref{thm:mvexplicit}. The sum $f$
is a smooth Weyl sum, and for such sums Br\"udern and Wooley \cite{BW2023,BW2024} have developed the circle method to a
point at which a single mean value estimate suffices. In \cite{BW2023} the minor arcs are controlled by
\emph{admissible exponents}, that is, by bounds for moments of $f$ that exceed the expected order of magnitude by a
factor $P^{\Delta+\varepsilon}$, together with the exponent of a bound of Weyl type that such exponents imply; and in
\cite{BW2024} it is shown that $f$ behaves on arcs of height at most $P^{1/2}$ as the classical theory predicts.
Corollary~\ref{cor:moment} supplies an admissible exponent $b$ for a moment of order $r$ near $C_0k$, and $b$ is
small: by \eqref{eq:admexp} the exponent known before at this order is $k\,\mathfrak{d}(r)$, which is about
$0.0049\,k$ when $r$ is near $C_0k$. Nothing else is needed. On arcs of height a small power of $\log P$ the sum $f$
is approximated by the main term of a classical Weyl sum, multiplied by a positive constant, by a lemma of Vaughan
\cite[Lemma~5.4]{Vau1989}.

\subsection{Arcs, admissible exponents, and the inputs}\label{ss:arcs}
We identify $\mathbb{T}$ with $[0,1)$. For real numbers $Y\ge1$ and $Q>0$ and for $q\in\mathbb{N}$ let 
$\mathfrak{M}_q(Q;Y)$ be the set of $\alpha\in\mathbb{T}$ for which there is an integer $a$ with $(a,q)=1$ and 
$|q\alpha-a|\le QY^{-k}$, and put
\[
\mathfrak{M}(Q;Y):=\bigcup_{1\le q\le Q}\mathfrak{M}_q(Q;Y),\qquad \mathfrak{N}(Q;Y):=\mathfrak{M}(Q;Y)\setminus
\mathfrak{M}(Q/2;Y).
\]
We shall use the following simple facts.
\begin{enumerate}
\item[\textup{(A1)}] One has $\mathfrak{M}(Y^{k/2};Y)=\mathbb{T}$, by Dirichlet's theorem on Diophantine 
approximation, and $\operatorname{meas}\mathfrak{M}(Q;Y)\le\sum_{q\le Q}\varphi(q)\cdot2Q/(qY^k)\le2Q^2Y^{-k}$.
\item[\textup{(A2)}] If $Q\le\frac12Y^{k/2}$, then the arcs $\{\alpha\in\mathbb{T}:\|\alpha-a/q\|\le Q/(qY^k)\}$ with 
$1\le a\le q\le Q$ and $(a,q)=1$ are pairwise disjoint: two of them with centres $a/q\ne a'/q'$ can meet only if 
$1/(qq')\le Q(q+q')/(qq'Y^k)$, which implies that $Y^k\le2Q^2$. Thus $\mathfrak{M}_q(Q;Y)$ consists of $\varphi(q)$ 
arcs of length $2Q/(qY^k)$, and $\mathfrak{M}(Q;Y)$ is the disjoint union of the sets $\mathfrak{M}_q(Q;Y)$ with
$q\le Q$.
\item[\textup{(A3)}] Let $\alpha\in\mathfrak{N}(Q;Y)$, and let $a$ and $q$ be coprime with $q\le Q$ and 
$|q\alpha-a|\le QY^{-k}$. Then $\frac12Q<q+Y^k|q\alpha-a|\le2Q$, since otherwise $\alpha\in\mathfrak{M}(Q/2;Y)$.
\end{enumerate}

We write $\mathfrak{m}(Q):=\mathbb{T}\setminus\mathfrak{M}(Q;P)$. If $\alpha\in[0,1)$ and $q\le Q\le P^{k/2}$, and if $|q\alpha-a|\le QP^{-k}$, then $0\le a\le q$; so for $Q\le P^{k/2}$ the set $\mathfrak{M}(Q;P)$ is the set
$\mathfrak{M}(Q,P)$ of major arcs of \cite{BW2023,BW2024}.

For $1\le R'\le P$ let $f(\alpha;P,R'):=\sum_{n\in\mathcal{A}(P,R')}e(\alpha n^k)$, so that $f=f(\cdot\,;P,R)$.
Following \cite{BW2023}, we call a real number $\Delta_u$ an \emph{admissible exponent} for the moment of order $u>0$
if, whenever $\varepsilon'>0$ and $\eta'$ is a positive number that is sufficiently small in terms of $\varepsilon'$,
$k$ and $u$, one has
\[
\int_{\mathbb{T}}|f(\alpha;P,R')|^u\,\mathrm{d}\alpha\ll P^{\,u-k+\Delta_u+\varepsilon'}\qquad(1\le R'\le P^{\eta'})
\]
for all large $P$. As $|f(\alpha;P,R')|\le P$, the number $k$ is an admissible exponent for every $u$, and the
smaller of two admissible exponents for the same moment is admissible.

Throughout this section $b$ is a positive number, the number $a_*$ is given by \eqref{eq:astar}, and $r$ and $t$ are real numbers 
with
\begin{equation}\label{eq:rst}
r\ge\max\bigl\{k\bigl(\mathcal{G}(u_\Theta)+a_*\bigr),\,2\bigr\},\qquad t>0,\qquad \nu:=t\,\tau_k-b>0;\qquad s:=r+t .
\end{equation}
Here $\tau_k=1/(9.027901\,k)$, as in \S\ref{s:explicit}. By Lemma~\ref{lem:admissible} below, the number $b$ is an admissible exponent for the moment of order $r$. Moreover
\[
s>k\Bigl(\mathcal{G}(u_\Theta)+c_\Theta\,\log\frac{u_\Theta}{\tau_k}\Bigr)\ge k\,\mathcal{G}(\tau_k)>4.19\,k\ge4k+1 .
\]
Indeed, with $v:=b/(k\,c_\Theta\,\tau_k)$ we have 
$k\,a_*+b/\tau_k=k\,c_\Theta\,\bigl(\log\frac{u_\Theta}{\tau_k}+v-1-\log v\bigr)\ge 
k\,c_\Theta\,\log\frac{u_\Theta}{\tau_k}$, and $t>b/\tau_k$; this gives the first inequality. The second is 
Lemma~\ref{lem:pot}(iv), and the third holds because $\tau_k<\frac1{16}<z_c<\frac1{10}$, by \eqref{eq:uzc}, so that 
$\mathcal{G}(\tau_k)\ge \mathcal{G}(z_c)\ge\Psi(\frac1{10})>4.19$.

In this section the parameters $\gamma$ and $\varepsilon$ of \eqref{eq:params} occur only in the proof of
Lemma~\ref{lem:admissible}; in Proposition~\ref{prop:dyadic} and the remarks after it, the letter $\varepsilon$ denotes an
arbitrary positive number. The sum $f$ is $f(\cdot\,;P,R)$ with $R=P^\eta$, where $\eta$ is supposed to be
sufficiently small in terms of $k$, $\Theta$, $\delta_0$, $\varepsilon_2$, $b$, $r$ and $t$, and implied constants may
depend on these numbers and on $\eta$.

\begin{lemma}\label{lem:admissible}
Let $b>0$ and $r\ge\max\{k(\mathcal{G}(u_\Theta)+a_*),\,2\}$, with $a_*$ as in \eqref{eq:astar}. Then $b$ is an
admissible exponent for the moment of order $r$. Moreover, the number $b$ is a weight-uniform admissible exponent for the moment
of order $r$ in the sense of \cite[\S2]{BW2025}, which is recalled in \S\ref{ss:weyl}.
\end{lemma}
\begin{proof}
The numbers $\Theta$, $\delta_0$ and $\varepsilon_2$, on which $\mathcal{G}$, $u_\Theta$ and $a_*$ depend, are fixed,
like $k$. Let $\varepsilon'>0$. We choose $\gamma$ and $\varepsilon$ subject to \eqref{eq:params} with
$4k\gamma+3\varepsilon\le\varepsilon'$, and we let $\eta'>0$ be so small that Corollary~\ref{cor:moment} holds when
$\eta'$ is taken for $\eta$ in \S\ref{ss:params}. Let $1\le R'\le P^{\eta'}$. The indicator function of
$\mathcal{A}(P,R')$ belongs to the class $\mathcal{W}(P)$ that is formed with $P^{\eta'}$ in place of $R$, and the
corresponding sum $F_a$ is $f(\cdot\,;P,R')$. By the second assertion of Corollary~\ref{cor:moment}, the hypothesis \eqref{eq:rDelta} holds with $\Delta=b$, and the first assertion, applied with $X=P$, gives
$\int_{\mathbb{T}}|f(\alpha;P,R')|^r\,\mathrm{d}\alpha\ll P^{\,r-k+b+\varepsilon'}$. More generally, let
$w:\mathbb{N}\to\mathbb{C}$ be a function with $\|w\|:=\max_{n\le P}|w(n)|>0$. The function that equals
$w(n)/\|w\|$ for $n\in\mathcal{A}(P,R')$ and $0$ otherwise belongs to the same class, and so Corollary~\ref{cor:moment}
gives
\[
\int_{\mathbb{T}}\Bigl|\sum_{n\in\mathcal{A}(P,R')}w(n)\,e(\alpha n^k)\Bigr|^r\,\mathrm{d}\alpha\ll\|w\|^r\,
P^{\,r-k+b+\varepsilon'} .\qedhere
\]
\end{proof}

We use the following results from the theory of smooth Weyl sums. In each of them $\eta$ is supposed to be
sufficiently small in terms of $k$, of the admissible exponents that occur, and of the other numbers that are named,
and $P$ is large.
\begin{enumerate}
\item[\textup{(B1)}] \cite[(5.1) and Lemma~7.1]{BW2023}. For admissible exponents $\Delta_{2w}$, one for each
$w\in\mathbb{N}$, let
\[
\tau(k):=\max_{w\in\mathbb{N}}\frac{k-2\Delta_{2w}}{4w^2} .
\]
When $k\ge4$, these exponents can be chosen in such a way that $\tau(k)$ is at least the number
$\tau_k=1/(9.027901\,k)$ of \S\ref{s:explicit}.
\item[\textup{(B2)}] \cite[(5.3) and Theorem~6.1]{BW2023}. Let $s\ge2$, let $\Delta_u$ be admissible exponents for
$2\le u\le s$, let $\tau(k)$ be formed with the exponents $\Delta_{2w}$ as in \textup{(B1)}, and put
$\Delta_s^*:=\min_{0\le t'\le s-2}(\Delta_{s-t'}-t'\tau(k))$. Suppose that $k\ge3$ and $s\ge2k+3$, that $\Delta_s^*<0$, and let $0<\nu_0<\min\{2|\Delta_s^*|/k,\,1/(6k)\}$. Then
\[
\int_{\mathfrak{m}(Q)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k}Q^{-\nu_0}\qquad(1\le Q\le P^{k/2}).
\]
\item[\textup{(B3)}] \cite[Theorem~1.3]{BW2024}, applied with the number $\lfloor k/2\rfloor$ in place of the integer
$t$ of that theorem, and with $\omega=\omega'=\frac12$ there; these numbers are positive and smaller than $k/2$,
and they satisfy the conditions
$\omega<(2\lfloor k/2\rfloor+4)/(\lfloor k/2\rfloor+10)$ and $\omega'<2k/(k+4)$ of that theorem, and then
$\Omega=\frac12$. If $u>2\lfloor k/2\rfloor+4$ is real and $0<\varrho<(u-2\lfloor k/2\rfloor-4)/(2k)$, then
\[
\int_{\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{M}(Q;P)}|f(\alpha)|^u\,\mathrm{d}\alpha\ll P^{u-k}Q^{-\varrho}
\qquad(1\le Q\le P^{1/2}).
\]
\item[\textup{(V)}] \cite[Lemma~5.4]{Vau1989}, in the form in which it is used in the proof of
\cite[Theorem~6.2]{BW2023}. Let $L_*:=\lfloor k\log P/(2\log2)\rfloor$ and $Q_0:=L_*^{1/15}$. For coprime integers
$a$ and $q$ with $0\le a\le q\le Q_0$ let $\mathfrak{K}(q,a)$ be the set of $\alpha\in[0,1)$ with
$|\alpha-a/q|\le Q_0P^{-k}$, and let $\mathfrak{K}$ be the union of these sets. Then
\[
f(\alpha)=c(\eta)\,q^{-1}S(q,a)\,v(\alpha-a/q)+O\bigl(PL_*^{-1/4}\bigr)\qquad(\alpha\in\mathfrak{K}(q,a)),
\]
where $\eta$ is fixed, the number $c(\eta)>0$ is the value of Dickman's function at $1/\eta$, and
\[
S(q,a):=\sum_{x=1}^qe\Bigl(\frac{ax^k}q\Bigr),\qquad v(\beta):=\frac1k\sum_{1\le m\le P^k}m^{1/k-1}e(\beta m).
\]
\end{enumerate}

\begin{proposition}\label{prop:prune}
Suppose that \eqref{eq:rst} holds, and let $0<\nu_0<\min\{2\nu/k,\,1/(6k)\}$. Then
\begin{equation}\label{eq:prune}
\int_{\mathfrak{m}(Q)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k}Q^{-\nu_0}\qquad(1\le Q\le P^{k/2}).
\end{equation}
\end{proposition}
\begin{proof}
Let the exponents $\Delta_{2w}$ be as in \textup{(B1)}. By Lemma~\ref{lem:admissible}, the number $b$ is an admissible exponent for the moment of order $r$. If $r$ is an even integer, we replace $\Delta_r$ by $\min\{\Delta_r,b\}$; this does not
decrease $\tau(k)$. For the real numbers $x\in[2,s]$ that are not even integers we put $\Delta_x:=b$ if $x=r$, and
$\Delta_x:=k$ otherwise. Then $\tau(k)\ge\tau_k$, and as $2\le r\le s$, the choice $t'=t=s-r$ in the definition of
$\Delta_s^*$ gives
\[
\Delta_s^*\le b-t\,\tau(k)\le b-t\,\tau_k=-\nu<0 .
\]
As $k\ge37$ and $s>4.19\,k\ge2k+3$, the proposition follows from \textup{(B2)}, because $|\Delta_s^*|\ge\nu$.
\end{proof}
With these exponents the number $G_0(k)=\min_{v\ge2}(v+\Delta_v/\tau(k))$ of \cite[(6.11)]{BW2023} satisfies
$G_0(k)\le r+b/\tau_k<r+t=s$. So the bound $G(k)\le s$ of the next subsection also follows from
\cite[Theorem~6.2]{BW2023}, which gives $G(k)\le\max\{\lfloor G_0(k)\rfloor+1,2k+3\}$ when $k$ is not a power of $2$,
and $G(k)\le\max\{\lfloor G_0(k)\rfloor+1,4k\}$ when it is; note that $s>4.19\,k$. We give the short direct proof, because the asymptotic
formula that it provides is used in \S\ref{ss:almost}.

Proposition~\ref{prop:prune} is the analogue of \cite[Theorem~6.1]{BW2023} for the admissible exponent of
Lemma~\ref{lem:admissible}. The analogue of \cite[Theorem~5.2]{BW2023}, which bounds the contribution of the arcs of a
given height, follows in the same way from the admissible exponents that Corollary~\ref{cor:moment} provides for
moments of every order; we record it for use in other applications of the circle method. Recall that
$\mathfrak{N}(Q;P)=\mathfrak{M}(Q;P)\setminus\mathfrak{M}(Q/2;P)$.

\begin{proposition}\label{prop:dyadic}
Let $u$ and $v$ be real numbers with $2\le v\le u$, let $\Delta\ge0$ be a real number with
\[
k\,z\,\mathcal{G}(z)\le v\,z+\Delta\qquad(0<z\le1),
\]
and let $\varepsilon>0$. Suppose that $\eta$ is sufficiently small in terms of $k$, $\Theta$, $\delta_0$,
$\varepsilon_2$, $u$, $v$, $\Delta$ and $\varepsilon$. Then, whenever $1\le Q\le\frac12P^{k/2}R^{-k}$, one has
\[
\int_{\mathfrak{N}(Q;P)}|f(\alpha)|^u\,\mathrm{d}\alpha\ll P^{u-k+\varepsilon}Q^{2(\Delta-(u-v)\tau_k)/k},
\]
where the implied constant may depend on $k$, $\Theta$, $\delta_0$, $\varepsilon_2$, $u$, $v$, $\Delta$ and
$\varepsilon$. In particular, if
\eqref{eq:rst} holds, then, whenever $1\le Q\le\frac12P^{k/2}R^{-k}$, one has
\[
\int_{\mathfrak{N}(Q;P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+\varepsilon}Q^{-2\nu/k} .
\]
\end{proposition}
\begin{proof}
The hypothesis on $\Delta$ is \eqref{eq:rDelta} with $v$ in place of $r$. So the proof of
Lemma~\ref{lem:admissible}, in which the first assertion of Corollary~\ref{cor:moment} is now applied with $v$ and
$\Delta$ in place of $r$ and $b$, shows that $\Delta$ is an admissible exponent for the moment of order $v$. We
choose the exponents $\Delta_x$ for $2\le x\le u$ as in the proof of Proposition~\ref{prop:prune}, with $u$, $v$ and
$\Delta$ in place of $s$, $r$ and $b$, and form $\tau(k)$ and $\Delta_u^*$ with them as in \textup{(B1)} and
\textup{(B2)}. Then $\tau(k)\ge\tau_k$, and the choice $t'=u-v$, which is permitted as $2\le v\le u$, gives
\[
\Delta_u^*\le\Delta-(u-v)\,\tau(k)\le\Delta-(u-v)\,\tau_k .
\]
By \cite[Theorem~5.2]{BW2023}, applied with $u$ in place of $s$, the integral is
$\ll P^{u-k+\varepsilon}Q^{2\Delta_u^*/k}$ when $1\le Q\le\frac12P^{k/2}R^{-k}$, and the proposition follows, since
$Q\ge1$. If \eqref{eq:rst} holds, then the hypothesis on $\Delta$ is satisfied with $v=r$ and $\Delta=b$, by the
last assertion of Corollary~\ref{cor:moment}, and for $u=s$ the exponent of $Q$ is $2(b-t\tau_k)/k=-2\nu/k$.
\end{proof}
With $u=v$ the proposition shows that on the arcs of height $Q$ the moment of order $v$ exceeds $P^{v-k}$ by a factor
$Q^{2\Delta/k}P^{\varepsilon}$ at most, whereas the admissible exponent $\Delta$ gives the factor
$P^{\Delta+\varepsilon}$ for the integral over $\mathbb{T}$. The least number $\Delta$ that satisfies the hypothesis
is $k\sup_{0<z\le1}z(\mathcal{G}(z)-v/k)$. Divided by $k$, it is never smaller than the number $d_\infty(v/k)$ of
\S\ref{s:appB}, and for suitable choices of $\Theta$, $\delta_0$ and $\varepsilon_2$ the difference tends to $0$
as $k\to\infty$, uniformly in $v$ (\S\ref{ss:Bdef}); the numbers $d_\infty$ are listed in Tables~\ref{tab:B1}
and~\ref{tab:B2}. The proof uses only that $\Delta$ is an admissible exponent for the moment of
order $v$, so the proposition holds also with the classical exponent $\Delta=k\mathfrak{d}(v)$ of \eqref{eq:admexp}.
With the admissible exponents of \cite{BW2023} the exponent of $Q$ in \cite[Theorem~5.2]{BW2023} is negative only for
orders of size $k\log k$ at least, whereas here it is negative for $u>v+\Delta/\tau_k$; with $v=r$ and $\Delta=b$ as in
Lemma~\ref{lem:admissible}, for every $u>r+b/\tau_k$. For $0<u<2$, H\"older's inequality reduces the integral to the
case $u=2$: it is at most $(2Q^2P^{-k})^{1-u/2}$ times the $(u/2)$-th power of the integral of $|f|^2$ over
$\mathfrak{N}(Q;P)$.

\subsection{The proof of Theorem~\ref{thm:explicit}}\label{ss:major}
\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Put $\mathcal Y:=k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)$, and let $s$ be an integer with 
$s>\mathcal Y$. We shall show that $G(k)\le s$; this gives $G(k)\le\lfloor\mathcal Y\rfloor+1$, which is the first 
assertion of the theorem.

\emph{The choice of the parameters.} Let $\delta_0$ and $\varepsilon_2$ be as in \eqref{eq:params}, with 
$\varepsilon_2\le\delta_0$, let $c_\Theta$, $u_\Theta$ and $\mathcal{G}$ be as in \S\ref{s:pot}, and put
\[
b:=k\,c_\Theta\,\tau_k,\qquad\text{so that}\qquad a_*=c_\Theta\,\log\frac{k\,c_\Theta\,u_\Theta}{\mathrm{e}\,b}=c_\Theta\,\Bigl(
\log\frac{u_\Theta}{\tau_k}-1\Bigr)
\]
in \eqref{eq:astar}; this is the value of $b$ for which $k\,a_*+b/\tau_k$ is smallest. Then
\begin{equation}\label{eq:Ydelta}
k\bigl(\mathcal{G}(u_\Theta)+a_*\bigr)+\frac b{\tau_k}=k\Bigl(\mathcal{G}(u_\Theta)+c_\Theta\,\log\frac{u_\Theta}{\tau_k}\Bigr).
\end{equation}
We bound $\mathcal{G}(u_\Theta)$ by Lemma~\ref{lem:pot}(i) and let $\delta_0\to0$. Then $h_c\to h_k$, while $w_c\to 
w:=\frac1{10}-\frac{h_k}{50}$ and $z_c\to z:=(1-h_k)w$; moreover 
$u_\Theta\to\frac12(1-\eta_k(\Theta))\sigma(\Theta)=y_k(\Theta)\,\tau_k$ and $c_\Theta\to2/\Theta$, so that 
$c_\Theta\,\log(u_\Theta/\tau_k)\to W_k(\Theta)$. The integral in Lemma~\ref{lem:pot}(i) tends to $R_k(\Theta)$: since 
$1-\delta_0-\eta_k(\theta)=(1-\delta_0)\bigl(1-\theta\kappa(\theta)/((1-\delta_0)k)\bigr)$, it is given by the 
formulae of Lemma~\ref{lem:R} with $(1-\delta_0)k$ in place of $k$, and these are continuous in $k$. As $
\Psi$ and $I$ 
are continuous, the upper limit of the right hand side of \eqref{eq:Ydelta} is at most
\[
k\Bigl(\Psi(z)+2\,I(2w)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)\Bigr) .
\]
Now $\frac1{16}\le w\le\frac1{10}$, so Lemma~\ref{lem:I} gives $I(2w)=\Lambda-\frac13\log\frac{3-12w}{18w}$. With 
$h:=h_k$ we have $\frac{3-12w}{18w}=\frac{15+2h}{15-3h}$ and $z=\frac1{50}(1-h)(5-h)$, hence 
$\frac{1-z}{z}=\frac{45+6h-h^2}{(1-h)(5-h)}$, and therefore $\Psi(z)+2I(2w)=C(h_k)$. Thus the last display equals 
$\mathcal Y$. Consequently we can fix $\delta_0$ and $\varepsilon_2$ in such a way that the number in 
\eqref{eq:Ydelta} is smaller than $s$. We then choose a real number $t>b/\tau_k$ so close to $b/\tau_k$ that $r:=s-t$ 
exceeds $k(\mathcal{G}(u_\Theta)+a_*)$. By Lemma~\ref{lem:pot}(iv), we have $\mathcal{G}(u_\Theta)+a_*\ge \mathcal{G}(\tau_k)-c_\Theta\ge\Psi(\frac1{10})-1>3$, as 
in \S\ref{ss:arcs}, so that $r>3k$. With these choices \eqref{eq:rst} holds. Finally we fix a number $\nu_0$ with $0<\nu_0<\min\{2\nu/k,\,1/(6k)\}$, and we let $\eta$ be so small that
Proposition~\ref{prop:prune} and \textup{(V)} hold.

\emph{The circle method.} Let $N$ be a large natural number and $P:=N^{1/k}$. By orthogonality, the integral
\[
r_s(N):=\int_{\mathbb{T}}f(\alpha)^s\,e(-N\alpha)\,\mathrm{d}\alpha
\]
is the number of representations of $N$ as a sum of $s$ $k$-th powers of natural numbers $n\le P$ without prime
factors exceeding $P^\eta$. Let $\mathfrak{S}_s(N)$ be the singular series. We shall show that
\begin{equation}\label{eq:asymp}
r_s(N)=c(\eta)^s\,\mathfrak{S}_s(N)\,\frac{\Gamma(1+\frac1k)^s}{\Gamma(\frac sk)}\,N^{s/k-1}
+O\bigl(N^{s/k-1}(\log N)^{-\nu_0/15}\bigr).
\end{equation}
As $\mathfrak{S}_s(N)\gg1$ (see below), this implies that $r_s(N)>0$ when $N$ is large, and hence that $G(k)\le s$.

Let $Q_0$, $L_*$ and the sets $\mathfrak{K}(q,a)$ be as in \textup{(V)}. For large $P$ these sets are pairwise disjoint, one has $\mathfrak{M}(Q_0;P)\subseteq\mathfrak{K}$, and $\operatorname{meas}\mathfrak{K}\le4Q_0^3P^{-k}$. For
$\alpha\in\mathfrak{K}(q,a)$, \textup{(V)} gives
\[
f(\alpha)^s=c(\eta)^s\bigl(q^{-1}S(q,a)\bigr)^sv(\alpha-a/q)^s+O\bigl(P^sL_*^{-1/4}\bigr),
\]
because $f(\alpha)$ and the main term in \textup{(V)} are $O(P)$; note that $|v(\beta)|\le v(0)\le P$. As $N=P^k$ and
$Q_0^3L_*^{-1/4}=L_*^{-1/20}$, integration gives
\[
\int_{\mathfrak{K}}f(\alpha)^se(-N\alpha)\,\mathrm{d}\alpha=c(\eta)^s\,\mathfrak{S}_s(N;Q_0)\,\mathfrak{J}_s(N;Q_0)
+O\bigl(P^{s-k}L_*^{-1/20}\bigr),
\]
where, for $n\in\mathbb{N}$ and $X\ge1$,
\[
\mathfrak{S}_s(n;X):=\sum_{q\le X}\ \sum_{\substack{a=1\\(a,q)=1}}^q\bigl(q^{-1}S(q,a)\bigr)^se\Bigl(-\frac{na}q\Bigr),
\qquad\mathfrak{J}_s(n;X):=\int_{-XP^{-k}}^{XP^{-k}}v(\beta)^se(-n\beta)\,\mathrm{d}\beta .
\]
(For $q=1$ the two sets $\mathfrak{K}(1,0)$ and $\mathfrak{K}(1,1)$ together form one arc of $\mathbb{T}$.) By the
classical bounds $S(q,a)\ll q^{1-1/k}$ and $v(\beta)\ll\min\{P,|\beta|^{-1/k}\}$ for $|\beta|\le\frac12$
\cite[Chapters~2 and~4]{Vau1997}, and since $s>4k$, one has $\mathfrak{S}_s(N;Q_0)=\mathfrak{S}_s(N)+O(Q_0^{2-s/k})$,
where $\mathfrak{S}_s(N)=\lim_{X\to\infty}\mathfrak{S}_s(N;X)$, and
\begin{align*}
\mathfrak{J}_s(N;Q_0)&=\int_{-1/2}^{1/2}v(\beta)^se(-N\beta)\,\mathrm{d}\beta+O\bigl(P^{s-k}Q_0^{1-s/k}\bigr)\\
&=\frac{\Gamma(1+\frac1k)^s}{\Gamma(\frac sk)}N^{s/k-1}+O\bigl(N^{s/k-1}(Q_0^{1-s/k}+N^{-1/k})\bigr);
\end{align*}
for the last step see \cite[Chapter~2]{Vau1997}. Moreover $\mathfrak{S}_s(N)\ll1$, and $\mathfrak{S}_s(N)\gg1$
uniformly in $N$ because $s\ge4k$ \cite[Theorem~4.6]{Vau1997}. On the complement of $\mathfrak{K}$ we use
Proposition~\ref{prop:prune}: as $\mathbb{T}\setminus\mathfrak{K}\subseteq\mathfrak{m}(Q_0)$, the integral over
$\mathbb{T}\setminus\mathfrak{K}$ is $\ll P^{s-k}Q_0^{-\nu_0}$. Since $Q_0=L_*^{1/15}$ and $L_*\asymp\log N$, and since $\nu_0<\frac1{6k}$, this proves \eqref{eq:asymp}.

\emph{The second assertion.} We differentiate $C$ term by term. For $0\le h\le\frac15$, we have
\begin{align*}
C'(h)&=\frac{6-2h}{45+6h-h^2}+\frac1{1-h}+\frac1{5-h}-\frac23\Bigl(\frac{2}{15+2h}+\frac{3}{15-3h}\Bigr)\\
&\le\frac6{45}+\frac54+\frac5{24}-\frac23\Bigl(\frac{2}{15.4}+\frac{3}{15}\Bigr)<\frac75 .
\end{align*}
As $h_k\le\frac15$ for $k\ge37$, we get $k\,C(h_k)\le C_0k+\frac75kh_k=C_0k+\frac{252\,k}{25(k-1)}\le C_0k+11$.
\end{proof}

By \eqref{eq:asymp}, the number of representations that we count satisfies $r_s(N)\asymp N^{s/k-1}$; the restriction
to smooth variables costs only the factor $c(\eta)^s$.

\begin{remark}\label{rem:W95}
The proof uses the moments of Corollary~\ref{cor:moment} only through Lemma~\ref{lem:admissible}. In \cite{CD2026}
the theory of smooth Weyl sums is applied to $2k$ additional smooth variables, which supply a bound of Weyl type on
the minor arcs and make it possible to prune back to the major arcs. Here all variables are smooth, and their number
is determined by Corollary~\ref{cor:moment}: the further $t>b/\tau_k$ variables beyond the order $r$ of the moment are
what \textup{(B2)} requires in order to compensate the excess $P^{b}$. The bounds of Weyl type for $f$ that are
used for the fractional parts of $\alpha n^k$ are recalled in \S\ref{ss:weyl}.
\end{remark}

\subsection{Almost all natural numbers}\label{ss:almost}
We now prove Theorem~\ref{thm:almostexplicit}. The argument is the familiar one: the contribution of the arcs of height
at least $P^{1/2}$ is estimated in mean square over $n$ by means of Bessel's inequality, so that a mean value of order
$2\ell$ controls the representations by $\ell$ $k$-th powers (compare \cite[\S9]{BW2023}), while on the arcs of smaller
height \textup{(B3)} and \textup{(V)} provide estimates that are uniform in $n$.

Let $\mathcal Y$ be the number defined in the proof of Theorem~\ref{thm:explicit}, let $\ell$ be an integer with
$2\ell>\mathcal Y$, and let all parameters be chosen as in that proof with $s:=2\ell$. Then \eqref{eq:rst} holds, so
that Proposition~\ref{prop:prune} is available with $s=2\ell$; moreover $2\ell>4.19\,k$, by \S\ref{ss:arcs}, so that
$\ell>2.09\,k$, and in particular $\ell\ge2k+1$ and $\ell>2\lfloor k/2\rfloor+4$. We fix a number $\varrho'$ with
$0<\varrho'<(\ell-2\lfloor k/2\rfloor-4)/(2k)$, and we suppose that $\eta$ is so small that \textup{(B3)} holds with
$u=\ell$ and $\varrho=\varrho'$. For a large real number $N$ let $P:=N^{1/k}$, and for $n\in\mathbb{N}$ let
\[
r_\ell(n):=\int_{\mathbb{T}}f(\alpha)^\ell\,e(-n\alpha)\,\mathrm{d}\alpha ,
\]
which is the number of representations of $n$ as a sum of $\ell$ $k$-th powers of elements of $\mathcal{A}(P,R)$. Let
$\mathfrak{S}_\ell(n)$ and $\mathfrak{S}_\ell(n;X)$ be as in \S\ref{ss:major}, with $\ell$ in place of $s$.

\begin{proposition}\label{prop:almost}
In this situation all integers $n$ with $\frac12N<n\le N$, with at most $O(N^{1-\nu_0/(3k)})$ exceptions, satisfy
\[
r_\ell(n)=c(\eta)^\ell\,\mathfrak{S}_\ell(n)\,\frac{\Gamma(1+\frac1k)^\ell}{\Gamma(\frac\ell k)}\,n^{\ell/k-1}
+O\bigl(N^{\ell/k-1}(\log N)^{-\delta'}\bigr),
\]
where $\delta':=\frac1{15}\min\{\frac34,\frac\ell k-2,\varrho'\}$.
\end{proposition}
\begin{proof}
For large $P$ one has $\mathfrak{K}\subseteq\mathfrak{M}(P^{1/2};P)$. Hence $r_\ell(n)=I_1(n)+I_2(n)+I_3(n)$, where
$I_1(n)$, $I_2(n)$ and $I_3(n)$ are the integrals of $f(\alpha)^\ell e(-n\alpha)$ over $\mathfrak{K}$, over
$\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{K}$ and over $\mathfrak{m}(P^{1/2})$. The argument of \S\ref{ss:major}, with
$\ell$ and $n$ in place of $s$ and $N$, shows that
\[
I_1(n)=c(\eta)^\ell\,\mathfrak{S}_\ell(n)\,\frac{\Gamma(1+\frac1k)^\ell}{\Gamma(\frac\ell k)}\,n^{\ell/k-1}
+O\bigl(N^{\ell/k-1}\bigl(L_*^{-1/20}+Q_0^{2-\ell/k}+N^{-1/k}\bigr)\bigr)
\]
uniformly for $\frac12N<n\le N$. Here we use that $\ell>2k$, and that the integral of $v(\beta)^\ell e(-n\beta)$ over
$[-\frac12,\frac12]$ equals $\Gamma(1+\frac1k)^\ell\Gamma(\frac\ell k)^{-1}n^{\ell/k-1}(1+O(n^{-1/k}))$ also when
$n\le P^k$ \cite[Chapter~2]{Vau1997}, because the condition $m\le P^k$ in the definition of $v$ is then implied by the
equation. As $\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{K}\subseteq\mathfrak{M}(P^{1/2};P)\setminus
\mathfrak{M}(Q_0;P)$, \textup{(B3)} with $u=\ell$ gives $|I_2(n)|\ll P^{\ell-k}Q_0^{-\varrho'}$, uniformly in $n$.
The numbers $I_3(n)$ are the Fourier coefficients of the function that equals $f^\ell$ on $\mathfrak{m}(P^{1/2})$ and
vanishes elsewhere. By Bessel's inequality and Proposition~\ref{prop:prune} with $s=2\ell$, we have
\[
\sum_{n\in\mathbb{Z}}|I_3(n)|^2\le\int_{\mathfrak{m}(P^{1/2})}|f(\alpha)|^{2\ell}\,\mathrm{d}\alpha\ll
P^{2\ell-k-\nu_0/2} .
\]
Hence $|I_3(n)|\le P^{\ell-k-\nu_0/12}$ for all integers $n$ with at most $O(P^{k-\nu_0/3})=O(N^{1-\nu_0/(3k)})$
exceptions. Since $Q_0=L_*^{1/15}$ and $L_*\asymp\log N$, the proposition follows.
\end{proof}

The lower bound for $G^+(k)$ when $k$ is a power of $2$ comes from the following elementary fact.
\begin{lemma}\label{lem:cong}
Let $k\ge4$ be a power of $2$, and let $n=x_1^k+\dots+x_s^k$ with integers $x_i$, exactly $j$ of which
are odd. Then $n\equiv j\pmod{4k}$. If $k\ge8$ and $n\equiv4k\pmod{8k}$, then $s\ge4k$. Consequently
$G^+(k)\ge4k$ when $k\ge8$.
\end{lemma}
\begin{proof}
If $x$ is odd, then $x^{2^i}\equiv1\pmod{2^{i+2}}$ for all $i\ge1$, by induction on $i$; in particular
$x^k\equiv1\pmod{4k}$. If $x$ is even, then $2^k$ divides $x^k$, and $4k$ divides $2^k$, because both are powers of $2$ and
$4k\le2^k$. This gives the first assertion. Now let $k\ge8$. Then $8k\le2^k$, so that $8k$ divides $2^k$. If $n\equiv4k\pmod{8k}$, then $j\equiv0\pmod{4k}$ by the first assertion, and $j\ne0$, since otherwise
$8k$ would divide $n$. Hence $s\ge j\ge4k$. The integers $n\equiv4k\pmod{8k}$ have density $1/(8k)$, and none of them
is the sum of fewer than $4k$ $k$-th powers; so $G^+(k)\ge4k$.
\end{proof}
For $k=4$ the second step fails, because then $2^k=4k$; and indeed $G^+(4)=15$ \cite{HL1925}. By the first assertion
of the lemma, an integer $n\equiv j\pmod{4k}$ with $1\le j<4k$ is not the sum of fewer than $j$ $k$-th powers.

\begin{proof}[Proof of Theorem~\ref{thm:almostexplicit}]
Let $\ell$ be as in the theorem. Then $2\ell>\mathcal Y$, so that Proposition~\ref{prop:almost} is available, and
$\ell>2.09\,k$. Let $\mathcal{N}$ denote the set of all natural numbers when $k$ is not a power of $2$, and the set
of all natural numbers $n\equiv j\pmod{4k}$ in the situation of part~(ii). We claim that
\begin{equation}\label{eq:sslower}
\mathfrak{S}_\ell(n)\gg1\qquad\text{uniformly for }n\in\mathcal{N}.
\end{equation}
When $k$ is not a power of $2$ this is \cite[Theorem~4.6]{Vau1997}, because $\ell\ge\frac32k$. When $k$
is a power of $2$ it follows from the classical theory of the singular series
\cite[Lemma~2.13 and Theorem~4.5]{Vau1997}, as in the proof of \cite[Lemma~3.2]{BW2024b}; we recall the facts on
which this rests. Since $\ell\ge2k+1$ and $S(q,a)\ll q^{1-1/k}$, the singular series is an absolutely convergent
product $\prod_p\chi_p(n)$ of local densities, and $\chi_p(n)=1+O(p^{-1-1/k})$ uniformly in $n$; hence the product
over the primes $p>p_1$ is at least $\frac12$ for every $n$, if $p_1$ is large in terms of $k$. For each prime $p$ the
density $\chi_p(n)$ is bounded below by a positive number that depends only on $p$, $k$ and $\ell$, provided that the
congruence
\[
x_1^k+\dots+x_\ell^k\equiv n
\]
has a solution with $p\nmid x_1$ modulo $4k$ when $p=2$, and modulo $p$ when $p$ is odd: the modulus $4k$ is the one
that \cite[Lemma~2.13]{Vau1997} prescribes for $p=2$ when $k$ is a power of $2$, and for odd $p$ one has $p\nmid k$, so
that a solution modulo $p$ with $p\nmid x_1$ is non-singular. For
$n\equiv j\pmod{4k}$ with $1\le j\le\ell$ a solution modulo $4k$ with $x_1$ odd is given by $x_1=\dots=x_j=1$ and $x_{j+1}=\dots=x_\ell=0$. For odd $p$ let $g:=(k,p-1)$. There are $(p-1)/g$ non-zero $k$-th power residues modulo
$p$, so that every residue class modulo $p$ is a sum of $g$ $k$-th powers, by the Cauchy--Davenport theorem; as
$\ell-1\ge k\ge g$, we may take $x_1=1$ and represent $n-1$ by the remaining variables. (When $\ell\ge4k$ one may
quote \cite[Theorem~4.6]{Vau1997} again.)

Let $N$ be large. For $\frac12N<n\le N$ we have $n^{\ell/k-1}\ge(\frac12N)^{\ell/k-1}$. By
Proposition~\ref{prop:almost} and \eqref{eq:sslower}, all $n\in\mathcal{N}$ with $\frac12N<n\le N$, with at most
$O(N^{1-\nu_0/(3k)})$ exceptions, satisfy $r_\ell(n)>0$, and are therefore sums of $\ell$ $k$-th powers of natural
numbers. We apply this with $2^{-i}N$ in place of $N$ for all integers $i\ge0$ with $2^{-i}N\ge N^{1/2}$, and
conclude that the number of $n\le N$ in $\mathcal{N}$ that are not sums of $\ell$ $k$-th powers of natural numbers is
$O(N^{1-\delta})$ with $\delta:=\nu_0/(3k)$, which is the number $\delta$ of the theorem. This proves the first
assertions of (i) and (ii). The bound for $G^+(k)$ in (i) follows on taking for $\ell$ the least integer that exceeds
$\frac12\mathcal Y$. For the last assertion of (ii) we apply what has been proved with $\max\{\ell,4k\}$ in place of
$\ell$, and with all $j$ in the range $1\le j\le4k$.

\end{proof}
In fact the representations that have been counted use only $k$-th powers of natural numbers without prime factors
exceeding $(2n)^{\eta/k}$.

\subsection{The mean value of \texorpdfstring{$f$}{f}}\label{ss:mvproof}
Theorem~\ref{thm:mvexplicit} is contained in what has been proved, as we now show.
\begin{proof}[Proof of Theorem~\ref{thm:mvexplicit}]
Let $s_1$ be as in the theorem. In the proof of Theorem~\ref{thm:explicit} the number $s$ is an integer that exceeds
$\mathcal Y$, but the choice of the parameters that is described there does not depend on $s$ being an integer. So
the parameters can be chosen as in that proof with $s_1$ in place of $s$, and then \eqref{eq:rst} holds with $s=s_1$.
Let $\nu_0$ be as in that proof, and put $\nu_1:=\frac12\nu_0$. Recall that $s_1>4.19\,k$, so that
$1.5<\varrho^\dagger<(s_1-2\lfloor k/2\rfloor-4)/(2k)$; only the inequalities $0<\varrho^\dagger<(s_1-2\lfloor k/2
\rfloor-4)/(2k)$ are used below. We let $\eta_1>0$ be so small that, for $0<\eta\le\eta_1$,
Proposition~\ref{prop:prune} holds with $s=s_1$, \textup{(B3)} holds with $u=s_1$ and $\varrho=\varrho^\dagger$, and
\textup{(V)} holds. Let $0<\eta\le\eta_1$ and let $P$ be large. As $|f|\le P$, it suffices to prove (ii) and the upper
bound in (i) for $s=s_1$; the lower bound in (i) is proved below for every $s>0$.

(ii) For $Q\ge P^{k/2}$ the integral vanishes, by \textup{(A1)}. Let $P^{1/2}\le Q\le P^{k/2}$. Then
$\mathfrak{m}(Q)\subseteq\mathfrak{m}(P^{1/2})$, and by Proposition~\ref{prop:prune} the integral is
$\ll P^{s_1-k}P^{-\nu_0/2}=P^{s_1-k-\nu_1}$. Finally let $1\le Q<P^{1/2}$. Then
\[
\mathfrak{m}(Q)\subseteq\mathfrak{m}(P^{1/2})\cup\bigl(\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{M}(Q;P)\bigr),
\]
and \textup{(B3)} bounds the integral over the second set by $P^{s_1-k}Q^{-\varrho^\dagger}$.

(i) By (ii) with $Q=1$, the integral over $\mathfrak{m}(1)$ is $\ll P^{s_1-k}$; and $\mathfrak{M}(1;P)$ has measure at
most $2P^{-k}$, by \textup{(A1)}, while $|f|\le P$. This gives the upper bound. For the lower bound we apply
\textup{(V)} with $q=1$, $a=0$ and $\alpha=0$; it gives
\[
\#\mathcal{A}(P,R)=f(0)=c(\eta)\,v(0)+O\bigl(PL_*^{-1/4}\bigr),
\]
where $v(0)\ge(\lfloor P^k\rfloor+1)^{1/k}-1\ge P-1$. So $f(0)\gg P$. As $|e(\alpha n^k)-1|\le2\pi|\alpha|P^k$ for $n\le P$, we
have $|f(\alpha)|\ge\frac12f(0)$ for $|\alpha|\le(4\pi P^k)^{-1}$. Therefore, for every $s>0$, the integral of
$|f|^{s}$ over $\mathbb{T}$ is at least $(\frac12f(0))^{s}(2\pi P^k)^{-1}\gg P^{s-k}$.
\end{proof}

\section{Evaluation of the bound}\label{s:eval}
In this section the functions of Definition~\ref{def:saving} are made explicit, Theorems~\ref{thm:main}
and~\ref{thm:all} are deduced from Theorem~\ref{thm:explicit}, Theorem~\ref{thm:almost} is deduced from
Theorem~\ref{thm:almostexplicit}, and Theorem~\ref{thm:mv} and Corollary~\ref{cor:mvranges} are deduced from
Theorem~\ref{thm:mvexplicit}.

\subsection{The functions \texorpdfstring{$\sigma$, $\theta^*$ and $I$}{σ, θ* and I}}
We begin with the monotonicity of $\varsigma$ and with a closed formula for $\theta^*$.
\begin{lemma}\label{lem:theta}
\textup{(i)} The function $\varsigma$ is continuous and nonincreasing on $[1,\infty)$, so that $\sigma=\varsigma$. It is
strictly decreasing on $[1,\frac72]$ and on each of the intervals $[D-\frac1D,\frac{(D+1)^2}{D+2}]$ with $D\ge4$, and
it is constant on $[\frac72,\frac{15}4]$ and on each of the intervals $[\frac{(D+1)^2}{D+2},D+1-\frac1{D+1}]$ with
$D\ge4$.

\textup{(ii)} One has
\[
\theta^*(s)=\begin{cases}
2-2s,& \frac14\le s\le\frac12,\\
3-6s,& \frac18\le s\le\frac14,\\
4-14s,& \frac1{16}\le s\le\frac18,\\
5-30s,& \frac1{20}<s\le\frac1{16},\\
D+1-(D+1)^2s,& \frac1{(D+1)(D+2)}<s\le\frac1{D(D+1)},\ D\ge4 .
\end{cases}
\]
\end{lemma}
\begin{proof}
(i) Each branch in Definition~\ref{def:saving} is linear with slope at most $0$, and consecutive branches agree at the
common end point. For instance $(5-U)/30=\frac1{20}$ at $U=\frac72$; the function $(D+1-U)/(D+1)^2$ equals
$\frac1{D(D+1)}$ at $U=D-\frac1D$ and $\frac1{(D+1)(D+2)}$ at $U=\frac{(D+1)^2}{D+2}$; and for $D=4$ its value at
$D-\frac1D=\frac{15}4$ is $\frac1{20}$. The right end point $D+1-\frac1{D+1}$ of the last range is the left end point
of the last but one with $D+1$ in place of $D$, where the common value is $\frac1{(D+1)(D+2)}$. Thus the ranges of the
last two branches, taken for $D=4,5,\dots$ in turn, cover $[\frac{15}4,\infty)$.

(ii) This follows from (i) by inverting each decreasing branch; at a value $s$ taken on an interval of constancy, the value $\theta^*(s)$ is the right end point of that interval, which is $\frac{15}4$ for $s=\frac1{20}$ and $D-\frac1D$ for
$s=\frac1{D(D+1)}$ with $D\ge5$.
\end{proof}

\begin{lemma}\label{lem:I}
\textup{(i)} For every integer $N\ge4$, one has
\[
I\Bigl(\frac1{N(N+1)}\Bigr)=\sum_{D\ge N}\frac1{D+1}\log\frac{D+1}{D-1}\qquad\text{and}\qquad\frac2N\le
I\Bigl(\frac1{N(N+1)}\Bigr)\le\frac1{N-1}+\frac1N .
\]

\textup{(ii)} If $\theta^*(t)=A-Bt$ for $s_1<t\le s_2$, then
\[
I(s_2)-I(s_1)=\frac1A\log\frac{s_2\,(A-Bs_1)}{s_1\,(A-Bs_2)} .
\]
In particular, with $I(\frac1{20})$ given by \textup{(i)}, one has
\[
I\bigl(\tfrac1{16}\bigr)-I\bigl(\tfrac1{20}\bigr)=\tfrac15\log\tfrac75,\qquad
I\bigl(\tfrac18\bigr)-I\bigl(\tfrac1{16}\bigr)=\tfrac14\log\tfrac{25}9,
\]
and $I(s)-I(\frac18)=\frac13\log\frac{18s}{3-6s}$ for $\frac18\le s\le\frac14$.

\textup{(iii)} For $\frac1{16}\le w\le\frac1{10}$ one has $I(2w)=\Lambda-\frac13\log\frac{3-12w}{18w}$, with $
\Lambda$ as in \eqref{eq:Lambda}. In particular $I(\frac15)=\Lambda$.
\end{lemma}
\begin{proof}
The first formula in (ii) follows from $\int\frac{\mathrm{d} t}{t(A-Bt)}=\frac1A\log\frac{t}{A-Bt}$, and the others
from Lemma~\ref{lem:theta}(ii). For $D\ge4$ the range $\frac1{(D+1)(D+2)}<t\le\frac1{D(D+1)}$, on which $A=D+1$ and
$B=(D+1)^2$, contributes
\[
\frac1{D+1}\log\Bigl(\frac{D+2}D\cdot\frac{1-\frac1{D+2}}{1-\frac1D}\Bigr)=\frac1{D+1}\log\frac{D+1}{D-1},
\]
and summing over $D\ge N$ gives the series in (i). The bounds in (i) follow from the inequalities
$2x\le\log\frac{1+x}{1-x}\le\frac{2x}{1-x}$ for $0\le x<1$, applied with $x=\frac1D$: the general term lies between
$\frac2{D(D+1)}=\frac2D-\frac2{D+1}$ and $\frac2{(D-1)(D+1)}=\frac1{D-1}-\frac1{D+1}$. Finally, (iii) is obtained by
adding up the increments in (ii): for $s=\frac15$ they give the three logarithms in \eqref{eq:Lambda}, and for
$s=2w$ the last one is replaced by $\frac13\log\frac{36w}{3-12w}=\frac13\log2-\frac13\log\frac{3-12w}{18w}$.
\end{proof}
Numerically, the sum $\sum_{D\ge4}\frac{1}{D+1}\log\frac{D+1}{D-1}$ equals $0.504248\ldots$, whence
$\Lambda=1.058004\ldots$ and $C_0=2+\log9+2\Lambda=6.313234\ldots$.

\begin{lemma}\label{lem:T}
For every real $\Theta\ge\frac72$ one has $\sigma(\Theta)\le1/(\Theta(\Theta+1))$ and $T(\Theta)\ge2/(\Theta+\frac54)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:theta}(i) there is an integer $D\ge4$ for which one of the following holds: either
$\frac{D^2}{D+1}\le\Theta\le D-\frac1D$ and $\sigma(\Theta)=\frac1{D(D+1)}$, or $D-\frac1D\le\Theta\le\frac{(D+1)^2}{D+2}$
and $\sigma(\Theta)=(D+1-\Theta)/(D+1)^2\ge\frac1{(D+1)(D+2)}$. In the first case $\Theta(\Theta+1)<D(D+1)$, and
$T(\Theta)=I(\frac1{D(D+1)})\ge\frac2D\ge\frac2{\Theta+1}>\frac2{\Theta+5/4}$ by Lemma~\ref{lem:I}(i), because
$D\le\Theta+1$. In the second case put $x:=(D+1-\Theta)/(D+1)$, so that $\frac1{D+2}\le x\le\frac1D$ and
$\Theta=(D+1)(1-x)$. Then
\[
\sigma(\Theta)\,\Theta(\Theta+1)=(1-x)\cdot x\bigl(D+2-(D+1)x\bigr)\le\frac{D+1}{D+2}\cdot\frac{D^2+D-1}{D^2}<1,
\]
because the function $x\mapsto x(D+2-(D+1)x)$ increases on $[0,\frac1D]$. Moreover
\[
T(\Theta)\ge I\Bigl(\frac1{(D+1)(D+2)}\Bigr)\ge\frac2{D+1}\ge\frac2{\Theta+\frac54},
\]
because $D+1\le\Theta+1+\frac1D\le\Theta+\frac54$.
\end{proof}

\begin{lemma}\label{lem:R}
Let $k>0$ and $\Theta>\frac95$ be real numbers with $\eta_k(\Theta)<1$. Put $t_0=\frac95$, $t_1=\frac94$,
$t_2=\frac{25}8$, $t_3=6$ and $\kappa_1=4$, $\kappa_2=8$, $\kappa_3=10$. If $\Theta\le6$ then, with
$t_i':=\min\{t_i,\Theta\}$, one has
\[
R_k(\Theta)=\sum_{\substack{1\le i\le3\\ t_{i-1}<\Theta}}\frac{\kappa_i}{k}\,
\log\frac{t_i'\,(k-\kappa_it_{i-1})}{t_{i-1}\,(k-\kappa_it_i')}+\sum_{\substack{1\le i\le2\\ t_i<\Theta}}\frac1{t_i}\,
\log\frac{k-\kappa_it_i}{k-\kappa_{i+1}t_i}.
\]
If $\Theta>6$ then, with $a_k:=\sqrt{k+4}-2$, one has
\begin{align*}
R_k(\Theta)&=R_k(6)+\int_{6}^{\Theta}\frac{(2\theta+4)\,\mathrm{d}\theta}{\theta\,(k-\theta^2-4\theta)}\\
&=R_k(6)+\frac4k\log\frac{\Theta}{6}+\frac1{a_k}\log\frac{a_k-6}{a_k-\Theta}+\frac1{a_k+4}
\log\frac{a_k+4+\Theta}{a_k+10}.
\end{align*}
Moreover, for $k>60$, which is the range in which $\eta_k(6)<1$, the number $k\,R_k(6)$ is a decreasing
function of $k$, and $k\,R_k(6)<16.14$ for $k\ge5000$.
\end{lemma}
\begin{proof}
On $(t_{i-1},t_i]$ we have $-\log(1-\eta_k(\theta))=-\log(1-\kappa_i\theta/k)$, with differential
$\frac{\kappa_i\,\mathrm{d}\theta}{k-\kappa_i\theta}$, and
$\int\frac{\kappa\,\mathrm{d}\theta}{\theta(k-\kappa\theta)}=\frac\kappa k\log\frac{\theta}{k-\kappa\theta}$. At $t_i$
$(i\le2)$ the function jumps by $\log\frac{k-\kappa_it_i}{k-\kappa_{i+1}t_i}$; it is continuous at $t_3=6$, where
$\max\{10,\theta+4\}=10$. The number $a=a_k$ is the positive root of $a(a+4)=k$. For $\theta\ge6$ we have
$1-\eta_k(\theta)=(k-\theta^2-4\theta)/k$, which equals $(a-\theta)(a+4+\theta)/k$, and
\[
\frac{2\theta+4}{\theta\,(a-\theta)(a+4+\theta)}=\frac4k\cdot\frac1\theta+\frac1a\cdot\frac1{a-\theta}+\frac1{a+4}
\cdot\frac1{a+4+\theta},
\]
which gives the formula for $\Theta>6$. Each summand of $k\,R_k(6)$ decreases as $k$ grows: this is clear for the
first sum, and for the jumps it follows from the fact that $y\mapsto y\log(1+\frac{a}{y-b})$ is decreasing for $y>b$
when $b>a>0$. Finally $5000\,R_{5000}(6)=16.136\ldots$.
\end{proof}

\subsection{Moderate \texorpdfstring{$k$}{k}}\label{ss:moderate}
For $k\ge37$ let
\[
\Theta_{\max}(k):=\begin{cases}\min\{\frac k{16},\frac{25}8\},&37\le k\le62,\\[1pt] \frac k{20},&k\ge63,\end{cases}
\qquad \Theta^\sharp(k):=\min\bigl\{\Theta_{\max}(k),\tfrac9{10}\,a_k\bigr\},
\]
where $a_k=\sqrt{k+4}-2$ is the positive root of $a(a+4)=k$, as in Lemma~\ref{lem:R}. Thus
$\Theta_{\max}(k)$ is the largest number $\Theta$ with $\Theta\le\varpi(\Theta)k$, and every
$\Theta\in[\frac94,\Theta_{\max}(k)]$ has this property. Moreover $\Theta^\sharp(k)\ge\frac94$, because
$\Theta_{\max}(k)\ge\frac{37}{16}$ and $\frac9{10}a_k\ge\frac9{10}a_{37}>\frac94$; and $\Theta(\Theta+4)<a_k(a_k+4)=k$
for $\Theta=\Theta^\sharp(k)$. Hence $\Theta^\sharp(k)$ is admissible for every $k\ge37$. One has
$\Theta^\sharp(k)=\Theta_{\max}(k)$ for $k\le252$ and $\Theta^\sharp(k)=\frac9{10}a_k$ for $k\ge252$: for $k\le62$
one has $\Theta_{\max}(k)\le\frac{25}8<\frac9{10}a_{37}$, and the function $k/20-\frac9{10}a_k$, which vanishes at
$k=252$, decreases for $k\le77$ and increases for $k\ge77$. The factor $\frac9{10}$ is suggested by
Proposition~\ref{prop:asymp} below. We write
\[
B(k,\Theta):=C(h_k)-2\,T(\Theta)+2R_k(\Theta)+W_k(\Theta)+\frac1k,
\]
so that Theorem~\ref{thm:explicit} asserts that $G(k)\le\lfloor k\,B(k,\Theta)\rfloor$ for admissible $\Theta$.

\begin{proposition}\label{prop:moderate}
For $37\le k\le5000$ let $B^\sharp(k):=B(k,\Theta^\sharp(k))$ and $G^\sharp(k):=\lfloor k\,B^\sharp(k)\rfloor$.

\textup{(i)} One has $B^\sharp(37)\le7.3898$ and $G^\sharp(37)=273$, and $B^\sharp(k)\le7.3567$ for $k\ge38$.

\textup{(ii)} One has $B^\sharp(k)<7$ for $k\ge76$, while $G^\sharp(k)<6.5\,k$ for $k\ge243$ and $G^\sharp(k)<6.4\,k$ for $k\ge806$.

\textup{(iii)} One has $G^\sharp(k)<C_0k+7\sqrt k$ for all $k$, and moreover $G^\sharp(k)<C_0k+4\sqrt k$ for $k\ge132$ and $G^\sharp(k)<C_0k+3\sqrt k$ for $k\ge215$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:theta}--\ref{lem:R} the number $B^\sharp(k)$ is given by a closed expression in elementary
functions, apart from the series in Lemma~\ref{lem:I}(i), whose tail is controlled by the inequalities stated there.
We have evaluated it for each of the $4964$ values of $k$ (see \S\ref{ss:numerics}). The maximum of $B^\sharp$ is
$7.38976$, attained at $k=37$, and the maximum over $k\ge38$ is $7.35659$, attained at $k=38$. The maximum over
$76\le k\le5000$ is $6.98943$, attained at $k=76$; moreover $6.5\,k-G^\sharp(k)\ge\frac12$ for $243\le k\le5000$,
and $6.4\,k-G^\sharp(k)\ge\frac15$ for $806\le k\le5000$. The largest value of $(G^\sharp(k)-C_0k)/\sqrt k$ is
$6.5849$, attained at $k=63$, where $G^\sharp(k)=450$ and $C_0k+7\sqrt k=453.29\ldots$; the largest value for
$132\le k\le5000$ is $3.9736$, attained at $k=132$; and the largest value for $215\le k\le5000$ is $2.9888$, attained
at $k=217$.
\end{proof}
To illustrate the computation, let $k=37$, so that $\Theta^\sharp=\frac{37}{16}$, while $h_k=\frac15$ and
$\eta_k(\Theta^\sharp)=\frac12$. Then $\sigma(\Theta^\sharp)=\frac{27}{224}$, and Lemmas~\ref{lem:I} and~\ref{lem:R}
give
\begin{align*}
T&=\Lambda-\frac13\log2-\frac14\log\frac{25}9+\frac14\log\frac{50\,\sigma}{4-14\sigma}=0.81101\ldots,\\
R_k&=\frac4{37}\log\frac{149}{112}+\frac49\log\frac{28}{19}+\frac8{37}\log\frac{19}{18}=0.21488\ldots,
\end{align*}
and $C(\frac15)=6.55789\ldots$. The number $y_k(\Theta^\sharp)$ of \eqref{eq:W} is
$\frac14\cdot\frac{27}{224}\cdot9.027901\cdot37=10.0657\ldots$, so that
$W_k=\frac{32}{37}\log10.0657\ldots=1.99708\ldots$. Altogether, with each term rounded to five decimal places, we have
\[
B=6.55789-1.62203+0.42978+1.99709+0.02703=7.38976,
\]
and $G(37)\le\lfloor37B\rfloor=273$. For $37\le k\le62$ Lemma~\ref{lem:mv} does not enter the number $B^\sharp(k)$:
there $\Theta^\sharp(k)\le\frac{25}8$, and $C(h_k)-2T(\Theta)$ depends on $\sigma$ only on $[1,\Theta]$.

\begin{table}[ht]
\caption{The bound $G(k)\le\lfloor k\,B(k,\Theta)\rfloor$ of Theorem~\ref{thm:explicit} with
$\Theta=\Theta^\sharp(k)$, compared with \eqref{eq:BW}.}\label{tab:values}
\begin{tabular}{@{}rrcrr@{\hspace{2.2em}}rrcrr@{}}
\toprule
$k$ & $\Theta$ & $B(k,\Theta)$ & $\lfloor kB\rfloor$ & \eqref{eq:BW} & $k$ & $\Theta$ & $B(k,\Theta)$ & $\lfloor
kB\rfloor$ & \eqref{eq:BW}\\
\midrule
37 & 2.3125 & 7.3898 & 273 & 290 & 200 & 10.000 & 6.5333 & 1306 & 1900\\
38 & 2.3750 & 7.3566 & 279 & 298 & 215 & 10.750 & 6.5192 & 1401 & 2058\\
39 & 2.4375 & 7.3249 & 285 & 307 & 243 & 12.150 & 6.4997 & 1579 & 2356\\
40 & 2.5000 & 7.2946 & 291 & 316 & 252 & 12.600 & 6.4951 & 1636 & 2452\\
41 & 2.5625 & 7.2656 & 297 & 325 & 500 & 18.405 & 6.4304 & 3215 & 5208\\
50 & 3.1250 & 7.0622 & 353 & 406 & 806 & 23.814 & 6.4000 & 5158 & 8780\\
62 & 3.1250 & 7.1539 & 443 & 517 & 1000 & 26.717 & 6.3891 & 6389 & 11109\\
63 & 3.1500 & 7.1502 & 450 & 526 & 2000 & 38.490 & 6.3628 & 12725 & 23603\\
76 & 3.8000 & 6.9894 & 531 & 649 & 5000 & 61.865 & 6.3420 & 31709 & 63588\\
100 & 5.0000 & 6.8034 & 680 & 881 & $10^4$ & 88.218 & 6.3325 & 63324 & 134107\\
132 & 6.6000 & 6.6632 & 879 & 1199 & $10^5$ & 282.81 & 6.3186 & 631864 & 1571325\\
150 & 7.5000 & 6.6137 & 992 & 1382 & $10^6$ & 898.20 & 6.3149 & 6314859 & 18015831\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Large \texorpdfstring{$k$}{k}}\label{ss:large}
For $k\ge5000$ the three terms in Theorem~\ref{thm:explicit} that depend on $\Theta$ are estimated by elementary
functions of $k$.
\begin{proposition}\label{prop:large}
Let $k\ge5000$ and $\Theta:=\frac9{10}a_k$, with $a_k$ as in Lemma~\textup{\ref{lem:R}}. Then $\Theta$ is admissible
for $k$, and
\begin{gather*}
G(k)\le C_0\,k+c_3\sqrt k+4\log k+11,\\
\text{where}\quad c_3:=2\log19-\tfrac{40}9+\tfrac{20}9\log\frac{19\cdot9.027901}{162}=1.5714\ldots .
\end{gather*}
In particular $G(k)<C_0\,k+2.5\sqrt k$.
\end{proposition}
\begin{proof}
Write $a:=a_k$, and note that $\sqrt k\ge70.71$. Since $a+2=\sqrt k\,(1+\frac4k)^{1/2}$, we have
$\sqrt k-2<a<\sqrt k-2+\frac2{\sqrt k}<\sqrt k-1.97$, and in particular $a>68.71$. We have seen in
\S\ref{ss:moderate} that $\Theta=\Theta^\sharp(k)$, and that this number is admissible. As $\Theta>6$, we have
$\kappa(\Theta)=\Theta+4$, and since $k=a(a+4)$, we have
\[
1-\eta_k(\Theta)=\frac{(a-\Theta)(a+4+\Theta)}{k}=\frac{19a+40}{100\,(a+4)} .
\]

\emph{The term $T$.} By Lemma~\ref{lem:T}, we have
\begin{align*}
-2k\,T(\Theta)\le-\frac{4k}{\Theta+\frac54}=-\frac{40}9\cdot\frac{a(a+4)}{a+\frac{25}{18}}&=-\frac{40}9\,a-\frac{1880}{162}
+\frac{47000}{2916\,(a+\frac{25}{18})}\\
&<-\frac{40}9\sqrt k+\frac{80}9-\frac{1880}{162}+0.23<-\frac{40}9\sqrt k-2.48 .
\end{align*}

\emph{The term $R_k$.} By Lemma~\ref{lem:R}, and since $k/a=a+4$, we have
\[
2k\,R_k(\Theta)=2k\,R_k(6)+8\log\frac\Theta{6}+2(a+4)\log\frac{a-6}{a-\Theta}+2a\log\frac{a+4+\Theta}{a+10}.
\]
Here $2kR_k(6)<32.28$, and $8\log\frac\Theta{6}<8\log\frac{3\sqrt k}{20}=4\log k-8\log\frac{20}3<4\log k-15.17$. Next, one has $\frac{a-6}{a-\Theta}=10\bigl(1-\frac6a\bigr)$, so that the third term is smaller than
\[
2(a+4)\Bigl(\log10-\frac6a\Bigr)<2a\log10+8\log10-12<2a\log10+6.43.
\]
Further $\frac{a+4+\Theta}{a+10}=\frac{19}{10}\bigl(1-\frac{150/19}{a+10}\bigr)$, so that the fourth term is smaller than
\[
2a\log\frac{19}{10}-\frac{300}{19}\cdot\frac{a}{a+10}<2a\log\frac{19}{10}-13.78,
\]
because $\frac a{a+10}>\frac{68.71}{78.71}$. Finally $2a\log19<2\sqrt k\log19-3.94\log19<2\sqrt k\log19-11.60$.
Altogether
\[
2k\,R_k(\Theta)<2\sqrt k\log19+4\log k-1.84 .
\]

\emph{The term $W_k$.} By Lemma~\ref{lem:T}, one has $\sigma(\Theta)\le1/(\Theta(\Theta+1))$. Hence
\[
y_k(\Theta)\le\frac{9.027901\,a(a+4)}2\cdot\frac{19a+40}{100\,(a+4)}\cdot\frac{100}{9a\,(9a+10)}
=\frac{19\cdot9.027901}{162}\Bigl(1+\frac{170/171}{a+\frac{10}9}\Bigr).
\]
With $L_0:=\log\frac{19\cdot9.027901}{162}=0.05716\ldots$ we obtain $\log y_k(\Theta)\le
L_0+\frac{170}{171a}$, and since $2k/\Theta=\frac{20}9(a+4)$, we have
\[
k\,W_k(\Theta)=\frac{20}9(a+4)\log y_k(\Theta)\le\frac{20}9\Bigl(L_0\,a+4L_0+\frac{170}{171}+\frac{680}{171\,a}\Bigr)<
\frac{20}9L_0\sqrt k+2.60 ;
\]
here we used that $a<\sqrt k-1.97$ and $a>68.71$.

By the second inequality of Theorem~\ref{thm:explicit}, we have
\[
G(k)\le C_0k+k\bigl(-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)+12.
\]
The three estimates now give the bound of the proposition, as $12-2.48-1.84+2.60<11$. Finally $c_3<1.572$, and
\[
1.572\sqrt k+4\log k+11<2.5\sqrt k\qquad(k\ge5000),
\]
since this holds for $k=5000$ and $0.928\sqrt k-4\log k$ increases with $k$.
\end{proof}

\begin{proposition}\label{prop:asymp}
Let $0<\lambda<1$ be fixed, and put
\[
\phi(\lambda):=-\frac4\lambda+2\log\frac{1+\lambda}{1-\lambda}+\frac2\lambda\,
\log\frac{9.027901\,(1-\lambda^2)}{2\lambda^2}.
\]
Then $G(k)\le C_0\,k+\phi(\lambda)\sqrt k+4\log k+O_\lambda(1)$. The function $\phi$ attains its minimum at
$\lambda_0:=(9.027901/11.027901)^{1/2}=0.90478\ldots$, and
\[
\phi(\lambda_0)=-\frac4{\lambda_0}+2\log\frac{1+\lambda_0}{1-\lambda_0}=1.57112\ldots,\qquad\phi\bigl(\tfrac9{10}
\bigr)=c_3=1.57146\ldots .
\]
\end{proposition}
\begin{proof}
Let $k$ be large and $\Theta:=\lambda\sqrt k$. Then $\Theta$ is admissible, with $\eta_k(\Theta)=\lambda^2+4\lambda/\sqrt k$, and $a_k=\sqrt k-2+O(k^{-1/2})$. We argue as in the proof of
Proposition~\ref{prop:large}. First, we have
\[
-2kT(\Theta)\le-\frac{4k}{\Theta+\frac54}=-\frac{4\sqrt k}{\lambda}+O_\lambda(1).
\]
Secondly, we have
\[
\frac{a_k-6}{a_k-\Theta}=\frac1{1-\lambda}\bigl(1+O_\lambda(k^{-1/2})\bigr),\qquad\frac{a_k+4+\Theta}{a_k+10}=(1+\lambda)\bigl(1+O(k^{-1/2})\bigr),
\]
so that
$2kR_k(\Theta)=2\sqrt k\log\frac{1+\lambda}{1-\lambda}+4\log k+O_\lambda(1)$. Thirdly, we have $1-\eta_k(\Theta)\le1-\lambda^2$ and
$\sigma(\Theta)\le\Theta^{-2}$, so that $y_k(\Theta)\le9.027901(1-\lambda^2)/(2\lambda^2)$, and
\[
kW_k(\Theta)=\frac{2\sqrt k}{\lambda}\,\log y_k(\Theta)\le\frac{2\sqrt k}{\lambda}\,\log\frac{9.027901\,(1-\lambda^2)}
{2\lambda^2} .
\]
The first assertion now follows from Theorem~\ref{thm:explicit}. A short computation gives
\[
\phi'(\lambda)=-\frac2{\lambda^2}\,\log\frac{9.027901\,(1-\lambda^2)}{2\lambda^2},
\]
which is negative for $\lambda<\lambda_0$ and positive for $\lambda>\lambda_0$, the logarithm being zero at
$\lambda_0$. This gives the remaining assertions.
\end{proof}
Thus the bound is smallest, to this order, when $\Theta$ is such that the term $W_k(\Theta)$ vanishes, in accordance
with the remarks following Theorem~\ref{thm:explicit}.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:all}]
For $k>5000$ we have $G(k)<C_0k+2.5\sqrt k<6.36\,k$ by Proposition~\ref{prop:large}. For $37\le k\le5000$,
Theorem~\ref{thm:explicit} gives $G(k)\le G^\sharp(k)\le k\,B^\sharp(k)$, and Proposition~\ref{prop:moderate} shows
that $G(k)<C_0k+7\sqrt k$, that $G(k)<C_0k+4\sqrt k$ if $k\ge132$, that $G(k)<C_0k+3\sqrt k$ if $k\ge215$, that
$G(37)\le273<7.38\cdot37$ and $G(k)\le7.3567\,k$ if $k\ge38$, that $G(k)<7k$ if $k\ge76$, that $G(k)<6.5\,k$ if
$k\ge243$, and that $G(k)<6.4\,k$ if $k\ge806$. The last bound in Theorem~\ref{thm:main} is contained in
Proposition~\ref{prop:large}, because $c_3<1.572$. Finally, for $k\le36$ the bound \eqref{eq:BW} gives
$G(k)\le\lceil k(\log k+4.20032)\rceil\le7.806\,k$, the largest value of the ratio being $\frac{281}{36}$, for $k=36$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:almost}]
Let $\mathcal Y=k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)$, as in \S\ref{ss:major}. For
$37\le k\le5000$ we take $\Theta=\Theta^\sharp(k)$. Then $\mathcal Y=k\,B^\sharp(k)-1$, and the least integer $\ell$
with $2\ell>\mathcal Y$ is $\lceil\frac12G^\sharp(k)\rceil$, because $k\,B^\sharp(k)$ is not an integer: its distance
from the integers is at least $2\cdot10^{-5}$ (\S\ref{ss:numerics}). By
Proposition~\ref{prop:moderate} and its proof, one has $\mathcal Y<7.39\,k$ and $G^\sharp(k)\le C_0k+6.59\sqrt k$, so that
\[
\bigl\lceil\tfrac12G^\sharp(k)\bigr\rceil\le\tfrac12\bigl(G^\sharp(k)+1\bigr)\le\tfrac12C_0k+3.295\sqrt k+\tfrac12
<\tfrac12C_0k+3.5\sqrt k ;
\]
note that $0.205\sqrt k>\frac12$ for $k\ge37$. For $k\ge5000$ we take $\Theta=\frac9{10}a_k$. Then, by the
inequality $k\,C(h_k)\le C_0k+11$ of Theorem~\ref{thm:explicit} together with the three estimates in the proof of
Proposition~\ref{prop:large}, we have $\mathcal Y\le C_0k+c_3\sqrt k+4\log k+10$, since $11-2.48-1.84+2.60<10$. Hence
$\mathcal Y<C_0k+2.5\sqrt k<8k$ and, as $c_3<1.572$, we have
\[
\bigl\lfloor\tfrac12\mathcal Y\bigr\rfloor+1\le\tfrac12C_0k+0.786\sqrt k+2\log k+6<\tfrac12C_0k+3.5\sqrt k ;
\]
the last inequality holds because $0.786\sqrt k+2\log k+6<3.5\sqrt k$ for $k\ge5000$. Part~(ii) now follows from
Theorem~\ref{thm:almostexplicit}(i).

For part~(i) let $k\ge8$ be a power of $2$. The lower bound $G^+(k)\ge4k$ is contained in Lemma~\ref{lem:cong}.
If $k\ge64$, then $\frac12\mathcal Y<4k$ by what has been shown, so that
Theorem~\ref{thm:almostexplicit}(ii) gives $G^+(k)\le4k$. For $k=8$ the upper bound is due to Vaughan
\cite{Vau1986}, and for $k=16$ and $k=32$ to Wooley \cite{Woo1992}.
\end{proof}
For $k=64$, $128$, $256$, $512$, $1024$, $2048$ and $4096$ the least integer $\ell$ that is admissible in
Theorem~\ref{thm:almostexplicit} with $\Theta=\Theta^\sharp(k)$ is $228$, $427$, $831$, $1646$, $3271$, $6515$ and
$12996$, respectively; these numbers are to be compared with $4k$.

It follows that $G^+(k)\le4k$ for every $k\in\mathbb{N}$, with equality if and only if $k\ge8$ is a power of $2$, as
was stated in \S\ref{s:intro}. Indeed, let $k$ be a natural number that is not a power of $2$. If $37\le k\le5000$,
then by the proof just given $G^+(k)\le\lceil\frac12G^\sharp(k)\rceil\le\frac12(7.39\,k+1)<4k$. If
$k\ge5000$, then $G^+(k)<\frac12C_0k+3.5\sqrt k<4k$. If $k\le36$, then \cite[Theorem~9.1]{BW2023} gives
$G^+(k)\le\lceil\frac12k(\log k+4.20032)\rceil<4k$; the largest value of the ratio is
$\frac{47}{12}$, for $k=36$. Finally, for the powers of $2$ below $8$ one has $G^+(1)=1$, $G^+(2)=4$ and
$G^+(4)=15$.

\begin{proof}[Proof of Corollary~\ref{cor:mvranges} and of Theorem~\ref{thm:mv}]
Let $\mathcal Y^\sharp(k):=k\,B(k,\Theta^\sharp(k))-1$; this is the number $\mathcal Y$ of \S\ref{ss:major} for
$\Theta=\Theta^\sharp(k)$. By Theorem~\ref{thm:mvexplicit} it suffices to show that $s_1>\mathcal Y^\sharp(k)$ in
each case. For $37\le k\le5000$ we have $\mathcal Y^\sharp(k)=k\,B^\sharp(k)-1<G^\sharp(k)$, and the assertions are
contained in Proposition~\ref{prop:moderate} and its proof: one has $B^\sharp(k)<7.39$ for all $k$ and $B^\sharp(k)<7$ for $k\ge76$, and $G^\sharp(k)$ is smaller than $6.5\,k$ for $k\ge243$, smaller than $C_0k+7\sqrt k$ for all $k$,
smaller than $C_0k+4\sqrt k$ for $k\ge132$, and smaller than $C_0k+3\sqrt k$ for $k\ge215$. Now let $k\ge5000$, so
that $\Theta^\sharp(k)=\frac9{10}a_k$. We saw in the proof of Theorem~\ref{thm:almost} that
\[
\mathcal Y^\sharp(k)\le C_0k+c_3\sqrt k+4\log k+10<C_0k+1.572\sqrt k+4\log k+10<C_0k+2.5\sqrt k<6.36\,k .
\]
This gives the assertion on $s_1=C_0k+1.572\sqrt k+4\log k+10$, and all columns of the table except the last. The
last one holds because $0.428\sqrt k>4\log k+10$ for $k\ge12500$. The margin is small: at $k=12500$ the two sides
are $47.85\ldots$ and $47.73\ldots$, and the inequality fails for $k\le12426$, so that $k_1=12500$ is close to the
least value that this argument allows. The final assertion of the corollary follows
from the proof of Proposition~\ref{prop:asymp}, which shows that
\[
k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)\le C_0k+\phi(\lambda)\sqrt k+4\log k+O_\lambda(1)
\]
for $\Theta=\lambda\sqrt k$; we take $\lambda=0.90478$, for which $\phi(\lambda)<1.5712$. Theorem~\ref{thm:mv} is
the case $s_1=C_0k+7\sqrt k$ of the corollary, respectively the case $s_1=C_0k+3\sqrt k$; in both cases
$s_1\ge5k+5$, so that $\varrho^\dagger=2$ in Theorem~\ref{thm:mvexplicit}(ii).
\end{proof}

\begin{remark}\label{rem:small}
The number $G^\sharp(k)$ is smaller than the bound \eqref{eq:BW} for $37\le k\le5000$ (see
Table~\ref{tab:values}). The function $B^\sharp$ is not monotone: for instance, it increases for $51\le k\le62$,
where $\Theta_{\max}(k)=\frac{25}8$ is constant; this is why the largest value of $(G^\sharp(k)-C_0k)/\sqrt k$ occurs
at $k=63$. The choice of $\Theta^\sharp$ is close to optimal. Indeed, for fixed $k$ the function $\Theta\mapsto
B(k,\Theta)$ is continuous on the interval of admissible $\Theta$, and
\[
\frac{\partial B}{\partial\Theta}(k,\Theta)=-\frac2{\Theta^2}\,\log y_k(\Theta)
\]
wherever the derivative exists. This follows from the definitions: $\mathrm{d}
T(\Theta)=\Theta^{-1}\mathrm{d}\log\sigma(\Theta)$, because $\theta^*(\sigma(\Theta))=\Theta$ unless $\sigma$ is
constant near $\Theta$; $\mathrm{d} R_k(\Theta)=-\Theta^{-1}\mathrm{d}\log(1-\eta_k(\Theta))$; and the jumps of $2R_k$
and $W_k$ at the discontinuities of $\eta_k$ cancel. As $y_k$ is decreasing, the function $B(k,\,\cdot\,)$ decreases as long as
$y_k(\Theta)>1$ and increases thereafter. For $k\le257$ its least value is therefore attained at the largest
admissible $\Theta$, which is $\Theta^\sharp(k)$ when $k\le252$, and for $k\ge258$ at the solution of $y_k(\Theta)=1$,
which is $(\lambda_0+o(1))\sqrt k$ as $k\to\infty$. For $258\le k\le5000$ this solution exceeds $\Theta^\sharp(k)$
for $4733$ of the $4743$ values of $k$, among them all $k\ge391$, in accordance with $\lambda_0>\frac9{10}$. For
$37\le k\le5000$ the least value of $B(k,\,\cdot\,)$ is smaller than $B^\sharp(k)$ by less than $10^{-4}$; the
corresponding integer is $G^\sharp(k)-1$ for $80$ values of $k$, and $G^\sharp(k)$ for all others. For $k=10^6$ the
optimal choice is $\Theta=903.00$, and it gives the same integer as $\Theta^\sharp(10^6)$ in Table~\ref{tab:values}. The
numbers for small $k$ are not optimised in other respects. The step function $\kappa$ is a crude majorant for the
rounding losses, and no use is made of the sharper mean value estimates for smooth Weyl sums that are available for
moderate $k$. The term $4\log k$ in Propositions~\ref{prop:large} and~\ref{prop:asymp} is an artefact of the choice
$\kappa(\theta)=\theta+4$ for large $\theta$.
\end{remark}

\subsection{Numerical verification}\label{ss:numerics}
The paper is accompanied by a Python program (using NumPy), which is available as the ancillary file 
\texttt{verify\_explicit\_waring.py}. Its r\^ole is twofold.

First, it evaluates $B^\sharp(k)$ for $37\le k\le5000$ from the formulae of Lemmas~\ref{lem:theta}--\ref{lem:R}; this is
the only computation on which the proofs depend (Proposition~\ref{prop:moderate}; the numbers
$E^\sharp(k)$ of Proposition~\ref{prop:fracvalues}(i) are obtained from these values by a few arithmetical
operations). The series in
Lemma~\ref{lem:I}(i) is summed up to $D=10^6$ and the remainder is bounded by that lemma, with the upper bound used
for $\Lambda$ and the lower bound for $T$. The computation is done in double precision arithmetic. The quantities
involved are of moderate size, so that the accumulated rounding errors in $k\,B^\sharp(k)$ are of order $10^{-9}$ at
most. The bounds for $B^\sharp$ stated in Proposition~\ref{prop:moderate} hold with a margin of at least
$4\cdot10^{-5}$; the numbers $k\,B^\sharp(k)$ differ from the nearest integer by at least $2\cdot10^{-5}$, so that
the integers $G^\sharp(k)$ are determined reliably; and the inequalities for $G^\sharp(k)$ in parts~(ii) and~(iii)
hold with a margin of at least $0.16$. As a safeguard against programming and rounding errors, the program contains
a second, independently written implementation of the formulae of Lemmas~\ref{lem:theta}\nobreakdash--\ref{lem:R} in
$40$-digit decimal arithmetic, in which the series is truncated at $D=2\cdot10^5$. The two sets of values of
$B^\sharp(k)$ agree to within $10^{-10}$; the difference comes from the two truncation points, and not from rounding.
The two implementations give the same integers $G^\sharp(k)$ and $s_0^\sharp(k)$. As both use the same closed
formulae, these are compared with the definitions separately (see below). The complete list of values is printed by
the option \texttt{--list}, and its output is supplied with the program as the file \texttt{verify\_list.log}. The numbers $\frac12\mathcal Y^\sharp(k)-\chi_0k/\Theta^\sharp(k)$, whose integer parts
enter the definition of $s_0^\sharp(k)$ in \S\ref{ss:frac}, differ from the nearest integer by at least
$4\cdot10^{-5}$, and the inequalities of Proposition~\ref{prop:fracvalues}(i) hold with a margin of at least
$0.19$. The program also confirms the elementary numerical inequalities stated in the proofs of
Theorems~\ref{thm:explicit} and~\ref{thm:almost}, of Corollary~\ref{cor:mvranges}, of Propositions~\ref{prop:large},
\ref{prop:asymp} and~\ref{prop:fracvalues}, and of Lemma~\ref{lem:R}, and the numbers quoted after
Theorem~\ref{thm:almost} and after its proof, after Theorem~\ref{thm:frac}, and in Table~\ref{tab:frac}; in
particular the three inequalities in the proof of Proposition~\ref{prop:large} are compared with the exact values of
the three terms at $45\,001$ values of $k$ between $5000$ and $10^{12}$.

Secondly, it carries out consistency checks which are not needed for the proofs but guard against errors in the
bookkeeping. The closed formulae of Lemmas~\ref{lem:theta}, \ref{lem:I} and~\ref{lem:R} are compared with the
definitions. Lemma~\ref{lem:saving} is tested at $5.4\cdot10^5$ parameters, chosen at random and at the boundary of
the admissible region. The exponents of Lemmas~\ref{lem:vdc} and~\ref{lem:mv} are compared with $400$ explicit
exponential sums, with $k\in\{9,11,13\}$, moduli $q$ between $10^4$ and $10^{16}$ and lengths $X\le6\cdot10^4$; at
these sizes the savings are small, so that this is a test of the exponent arithmetic rather than of the lemmas
themselves. Lemmas~\ref{lem:window},
\ref{lem:resid} and~\ref{lem:decomp} are tested on small examples with artificial values of $p_0$ and $R$, the two
identities of Lemma~\ref{lem:decomp} coefficient by coefficient in exact arithmetic; so are the elementary steps
\eqref{eq:ratio}, \eqref{eq:sumd} and \eqref{eq:level} of the proof of Lemma~\ref{lem:iter}. The statements of
\S\ref{s:pot} (Lemmas~\ref{lem:pot} and~\ref{lem:path}, Case~2 in the proof of Lemma~\ref{lem:rec}, and
Corollary~\ref{cor:moment} for several values of $b$) are tested on tables of the potential for thirteen pairs
$(k,\Theta)$; the congruences of Lemma~\ref{lem:cong} and the statements about $\varrho^\dagger$ after
Theorem~\ref{thm:mvexplicit} are checked; and the numerical statements of \S\S\ref{ss:weyl}, \ref{ss:decide},
\ref{ss:inter} and~\ref{ss:CDconst}, including Remark~\ref{rem:height} and Proposition~\ref{prop:exponents} (on a
grid), are reproduced. One of these checks concerns the method rather than the arithmetic. The recursion that the
potential is designed to handle, namely
\[
\widetilde\Phi(x,\lambda)=\min\Bigl\{kx,\ k\lambda\Psi(\lambda/x),\ \min_\theta\max_{\mu\le\lambda}\bigl[3\lambda-\mu+\widetilde\Phi
\bigl(x(1-\theta/k),\mu\bigr)\bigr]\Bigr\},
\]
with the steps $\theta\in[\frac95,\Theta]$ permitted by Corollary~\ref{cor:fibre}, is solved by dynamic programming for
$(k,\Theta)=(40,\frac52)$, $(100,5)$ and $(250,\frac{25}2)$. With $b$ as in the proof of
Theorem~\ref{thm:explicit}, the least value of $r/k$ with $\sup_\lambda(\widetilde\Phi(1,\lambda)-r\lambda)\le b$ comes out as
$6.385$, $6.357$ and $6.319$, against the upper bounds $6.470$, $6.393$ and $6.332$ for $\mathcal{G}(u_\Theta)+a_*$ on
which Theorem~\ref{thm:explicit} rests; thus the potential loses little. The complete list of the checks, with their
outcomes, is part of the documentation of the program. The parts of the program that concern
Appendices~\ref{s:appendix}, \ref{s:appC}, \ref{s:appE}, \ref{s:appLim} and~\ref{s:appSmall} are described in
\S\S\ref{ss:Averif} and~\ref{ss:Dprog}, in Remark~\ref{rem:Cverif}, and in \S\S\ref{ss:Everif}, \ref{ss:Limprog}
and~\ref{ss:Smallprog}.

\emph{Arithmetic.} The computations in double precision use the binary64 format of the IEEE~754 standard, with
rounding to nearest, as provided by Python and NumPy; the output that accompanies the program was produced with
Python~3.13 and NumPy~2.5. For the main text the margins stated above exceed the possible rounding errors by several
orders of magnitude, and the values are confirmed by the second implementation in decimal arithmetic. In
Appendix~\ref{s:appendix} directed rounding and exact rational arithmetic are used (\S\ref{ss:Averif}); there the
numbers $B^\natural(k)$ and $\Theta^\natural(k)$, on which Theorem~\ref{thm:Afrac} rests for $37\le k\le5000$, are
computed with the logarithm of the floating point library, widened by four units in the last place, and the script
\texttt{check\_library\_log.py}, which accompanies the program, verifies with correctly rounded logarithms that this
suffices at every argument that occurs; the script
\texttt{check\_prop\_a39.py} then decides the inequalities of Proposition~\ref{prop:Afrac}(i) from the output of that
verification.

\emph{The parts of the program.} The program prints its checks in thirty-one parts, which concern the following
statements. The proofs in the main text depend on Part~5 only, and those in Appendices~\ref{s:appendix}
and~\ref{s:appC} on Parts~14 and~15 (Table~\ref{tab:Averif} and Remark~\ref{rem:Cverif}); the numerical
inequalities in the proofs of Appendix~\ref{s:appE} are checked in Part~17, and Propositions~\ref{prop:Enum}
and~\ref{prop:Etables} and Theorem~\ref{thm:Eall}(iii) rest on Parts~18 and~19 (\S\ref{ss:Everif}), and the
numerical values in Theorem~\ref{thm:Flimit} on Part~20 (\S\ref{ss:Fverif}), and Theorem~\ref{thm:Gmain} rests on
Part~21 (\S\ref{ss:Gprog}), and the numerical values in Theorems~\ref{thm:Hlimit} and~\ref{thm:Ilimit} on Parts~22
and~23 (\S\ref{ss:Hverif} and \S\ref{ss:Iverif}), and Theorems~\ref{thm:Jmain}, \ref{thm:Kmain},
\ref{thm:Lmain} and~\ref{thm:Mmain} rest on Parts~24, 25, 26 and~27 (\S\ref{ss:Jprog}, \S\ref{ss:Kprog},
\S\ref{ss:Lprog} and \S\ref{ss:Mprog}), the numerical values in Theorem~\ref{thm:Nlimit} on Part~28
(\S\ref{ss:Nverif}), Theorem~\ref{thm:Omain} on Part~29 (\S\ref{ss:Oprog}), the numerical values in
Theorem~\ref{thm:Plimit} on Part~30 (\S\ref{ss:Pverif}), and Theorem~\ref{thm:Tmain} on Part~31 (\S\ref{ss:Tprog});
the other parts are safeguards. The numerical values in
Theorem~\ref{thm:Qmain} are checked by a separate script, which is described in \S\ref{ss:Qverif}.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rp{0.84\textwidth}@{}}
\toprule
part & statements\\
\midrule
1 & Definition~\ref{def:saving} and Lemma~\ref{lem:theta}\\
2 & Lemmas~\ref{lem:I} and~\ref{lem:T}\\
3 & Lemma~\ref{lem:saving} and Table~\ref{tab:cases}\\
4 & \S\ref{s:pot}: Lemmas~\ref{lem:pot}, \ref{lem:path} and~\ref{lem:rec}, and Corollary~\ref{cor:moment}\\
5 & \raggedright Theorems~\ref{thm:main}--\ref{thm:almost}, \ref{thm:explicit} and~\ref{thm:almostexplicit},
Corollary~\ref{cor:mvranges}, Propositions~\ref{prop:moderate}--\ref{prop:asymp} and~\ref{prop:fracvalues}, and
Tables~\ref{tab:values} and~\ref{tab:frac}\tabularnewline
6 & the recursion behind Proposition~\ref{prop:main} that is displayed above\\
7 & Lemmas~\ref{lem:vdc} and~\ref{lem:mv}, on explicit exponential sums\\
8 & \S\S\ref{ss:inter} and~\ref{ss:limits}\\
9 & \S\ref{ss:CDconst}\\
10 & Lemmas~\ref{lem:window}--\ref{lem:decomp} and~\ref{lem:iter}\\
11 & \S\S\ref{ss:weyl} and~\ref{ss:decide}, Lemma~\ref{lem:BWthm}, Remark~\ref{rem:height} and
Proposition~\ref{prop:exponents}\\
12 & Lemma~\ref{lem:cong}\\
13 & Theorem~\ref{thm:mvexplicit} and \S\ref{ss:mvproof}\\
14 & Appendix~\ref{s:appendix} (\S\ref{ss:Averif})\\
15 & Appendix~\ref{s:appC} (Remark~\ref{rem:Cverif})\\
16 & \S\ref{s:appD} (\S\ref{ss:Dprog})\\
17 & Appendix~\ref{s:appE} (\S\ref{ss:Everif})\\
18 & \S\ref{ss:Erec} (\S\ref{ss:Everif})\\
19 & \S\ref{ss:Etables} (\S\ref{ss:Everif})\\
20 & \S\ref{s:appF} (\S\ref{ss:Fverif})\\
21 & \S\ref{s:appG} (\S\ref{ss:Gprog})\\
22 & \S\ref{s:appH} (\S\ref{ss:Hverif})\\
23 & \S\ref{s:appI} (\S\ref{ss:Iverif})\\
24 & \S\ref{s:appJ} (\S\ref{ss:Jprog})\\
25 & \S\ref{s:appK} (\S\ref{ss:Kprog})\\
26 & \S\ref{s:appL} (\S\ref{ss:Lprog})\\
27 & \S\ref{s:appM} (\S\ref{ss:Mprog})\\
28 & \S\ref{s:appN} (\S\ref{ss:Nverif})\\
29 & \S\ref{s:appO} (\S\ref{ss:Oprog})\\
30 & \S\ref{s:appP} (\S\ref{ss:Pverif})\\
31 & \S\ref{s:appT} (\S\ref{ss:Tprog})\\
\bottomrule
\end{tabular}
\end{table}

\emph{The earlier arrangement of the appendices.} The appendices were first arranged as seventeen appendices,
lettered A to Q in the order in which they were written, and the program, its output and its documentation refer to
that arrangement; only Part~31 of the program, which was added with \S\ref{s:appT}, refers to the present one. The table on page~\pageref{tab:concord} gives the present places of the earlier appendices and the rules by which
their statements and equations are renumbered; a number $n$ of the earlier appendix becomes the number shown, and an
earlier section keeps its number within the new place (for instance, the earlier section F.2 is now
\S\ref{s:appF}.2). The exceptions are the sections called `The program' of the earlier Appendices F, H, I, N, P
and~Q, which are now \S\ref{ss:Limprog}, and those of the earlier Appendices G, J, K, L, M and~O, which are now
\S\ref{ss:Smallprog}. In the earlier Appendices F, H, I, N and~P (marked $^*$ in the table) the rule holds for the
statements before the saving function, namely F.1--F.4, H.1--H.5, I.1--I.8, N.1--N.4 and P.1--P.5. Their remarks H.9,
I.12, N.8 and P.9 are now Remarks~\ref{rem:Hfurther}, \ref{rem:Ifurther}, \ref{rem:Nfurther} and~\ref{rem:Pfurther}, and
their definitions and lemmas on the saving functions, F.5--F.7, H.6--H.8, I.9--I.11, N.5--N.7 and P.6--P.8, are merged
into Definition~\ref{def:Dsaving} and Lemmas~\ref{lem:Dsaving} and~\ref{lem:Dband}. These are in \S\ref{ss:Dlimit},
which takes the place of the earlier section F.4 and of the parts of the earlier sections H.4, I.6, N.5 and P.5 that
concerned the saving functions; the remarks keep the numbers of those sections. The earlier Tables 12--14, 15--17 and 18--20 are now Tables 15--17, 18--20 and 12--14; the
earlier Tables 29, 30--31 and 32 are now Tables 30, 28--29 and 31; the earlier Tables 34, 36--37 and 39--44 are now
Tables 32, 33--34 and 35--40; the earlier Tables 28, 33, 35 and 38, which compared the bounds of successive
appendices, have been removed; and the other tables keep their numbers.
\begin{table}[ht]
\centering
\small
\textsc{The earlier appendices and their present places}\label{tab:concord}\\[4pt]
\begin{tabular}{@{}llll@{\hspace{3em}}llll@{}}
\toprule
earlier & now & statements & equations & earlier & now & statements & equations\\
\midrule
A & App.~\ref{s:appendix} & unchanged & unchanged & J & \S\ref{s:appJ} & E.$(n+10)$ & E.$(n+13)$\\
B & \S\ref{s:appB} & A.$(n+44)$ & -- & K & \S\ref{s:appK} & E.$(n+19)$ & E.$(n+19)$\\
C & App.~\ref{s:appC} & B.$n$ & B.$n$ & L & \S\ref{s:appL} & E.$(n+37)$ & E.$(n+32)$\\
D & \S\ref{s:appD} & -- & A.$(n+68)$ & M & \S\ref{s:appM} & E.$(n+49)$ & E.$(n+33)$\\
E & App.~\ref{s:appE} & C.$n$ & C.$n$ & N & \S\ref{s:appN} & D.$(n+19)^*$ & D.$(n+38)$\\
F & \S\ref{s:appF} & D.$n^*$ & D.$n$ & O & \S\ref{s:appO} & E.$(n+67)$ & --\\
G & \S\ref{s:appG} & E.$n$ & E.$n$ & P & \S\ref{s:appP} & D.$(n+24)^*$ & D.$(n+50)$\\
H & \S\ref{s:appH} & D.$(n+4)^*$ & D.$(n+1)$ & Q & \S\ref{s:appQ} & D.$(n+33)$ & D.$(n+56)$\\
I & \S\ref{s:appI} & D.$(n+10)^*$ & D.$(n+18)$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

\emph{Computations outside the program.} Some numbers in the paper come from computations that are not part of the
program: (i)~the certification of the tables of permissible exponents for $k=13$ and $k=7$ in \S\ref{ss:Ctables}
(Tables~\ref{tab:C13} and~\ref{tab:C7}), of those of \S\ref{ss:Etables}, and of those for $k=10$, $12$ and~$8$ of
Lemmas~\ref{lem:Mten}, \ref{lem:Otable} and~\ref{lem:Ttable}, which the program takes as given; the certificates for
$k=13$ are supplied, with a checker of their own (\S\ref{ss:Ctables}), and the others with the checker of
\S\ref{ss:Etables}; (ii)~the searches by which the switch
points and the ranges of $t$ in \S\ref{ss:Cnum} and in Remark~\ref{rem:Csmall} were found
(Remark~\ref{rem:Cverif}), and the searches of Remarks~\ref{rem:Gsearch}, \ref{rem:Jsearch}, \ref{rem:Ksearch},
\ref{rem:Lsearch}, \ref{rem:Msearch}, \ref{rem:Osearch} and~\ref{rem:Tsearch}; (iii)~the values in Remark~\ref{rem:Afurther} for longer words, for a single differencing
step, and for all the exponent pairs of Proposition~\ref{prop:Apairs} along the line, which recur in
\S\ref{ss:Dvdc}(b); (iv)~the model of the limit function behind Table~\ref{tab:Dhypo} (\S\ref{ss:Dhypo}); (v)~the
coarse model of the computations for $6\le k\le20$ in Remark~\ref{rem:Tother}; (vi)~the verification of the library
logarithm by the script \texttt{check\_library\_log.py}, and the check of Proposition~\ref{prop:Afrac}(i) from its
output by the script \texttt{check\_prop\_a39.py} (\S\ref{ss:Averif}); (vii)~the computations of
\S\S\ref{ss:Duniform} and~\ref{ss:Dfrac} by the script \texttt{uniform\_bound.py}; and (viii)~the computation of the
tables of \S\ref{s:appB} by the script \texttt{admissible\_tables.py}. The model of~(iv) and the scripts of
(vi)--(viii) are supplied with the program, and those of (vii) and~(viii) import it; the model of~(v) is not
supplied. Of these only~(i), (vi) and~(vii)
are used in proofs: (vi) in Proposition~\ref{prop:Afrac}(i), (vii) in Theorems~\ref{thm:Duniform}
and~\ref{thm:Dfrac}, and (i) in
Propositions~\ref{prop:C13}, \ref{prop:C7} and~\ref{prop:Etables} and in
Lemmas~\ref{lem:Mten}, \ref{lem:Otable} and~\ref{lem:Ttable}; in particular the bound $G(13)\le69$ of
Theorem~\ref{thm:Cmain} rests on the certification of Table~\ref{tab:C13}, and the bounds $G(10)\le44$, $G(12)\le56$
and $G(8)\le33$ of Theorems~\ref{thm:Mmain}, \ref{thm:Omain} and~\ref{thm:Tmain} on the certifications of the tables
for $k=10$, $12$ and~$8$. The numbers in (ii)--(v) are observations,
made in double precision arithmetic, and those in (viii) are computed in decimal arithmetic with $60$ digits.

\section{Bounds of Weyl type, and small fractional parts}\label{s:ls}
In this section we recall two bounds of Weyl type for smooth Weyl sums that are due to Br\"udern and Wooley, and we
combine the second of them with Corollary~\ref{cor:moment}. The first \cite[Lemma~3.3]{BW2024c} holds on arcs of
every height, and its exponent rests on moments of order about $2k$; it gives the exponent $\tau_k$ on the extreme
minor arcs. The second \cite[Lemma~3.1]{BW2025} is an estimate of large sieve type, proved by means of the
Sobolev--Gallagher inequality, in which a moment of $f$ of any real order $u>k+1$ enters through an admissible exponent
that holds uniformly for sums with arbitrary coefficients. At orders
near $C_0k$ the exponent that \eqref{eq:admexp} provides is $k\,\mathfrak{d}(C_0k)=0.0049\,k$, whereas
Corollary~\ref{cor:moment} provides exponents $b$ that tend to $0$ as $k\to\infty$ (and that are small for a given $k$
at orders slightly above $C_0k$). In \cite[Theorem~3.3]{BW2025} the two
bounds are combined into a bound of Weyl type on all minor arcs in the classical sense, and in \cite[\S5]{BW2025} the
fractional parts of $\alpha n^k$ are deduced from it. With the moments of Corollary~\ref{cor:moment} in place of
those of \eqref{eq:admexp} this gives an exponent of order $1/k$ in place of one of order $1/(k\log k)$, and
Theorems~\ref{thm:frac} and~\ref{thm:fracexplicit} (\S\ref{ss:frac}). The large sieve estimate is weaker than the
first bound on the arcs of large height, and these decide the number of variables (\S\ref{ss:decide}); so the results
of this section are not used in the proofs of Theorems~\ref{thm:main} and~\ref{thm:all}. The results of
\cite{BW2024c,BW2025} are quoted without proof, apart from the deduction in \cite[\S5]{BW2025}, which is given in full
in the proof of Lemma~\ref{lem:BWthm}(ii). In \cite[Lemma~3.3]{BW2024c} the exponent is a number $\rho(k)$
with $0<\rho(k)<2\tau(k)/k$, while \cite[Lemma~3.2]{BW2025} has the factor $Q^{\varepsilon-2\tau(k)/k}$; both forms
give Lemma~\ref{lem:height} below.

Throughout this section $k\ge37$, the number $\Theta$ is admissible for $k$, and the parameters are as in \S\ref{s:setup}; in
particular $f=f(\cdot\,;P,R)$ with $R=P^\eta$. As in \S\ref{ss:arcs}, the number $\eta$ is supposed to be sufficiently small in
terms of $k$ and of the other numbers that are named, and $P$ is large. For $b>0$ we write $a_*(b)$ for the number
defined in \eqref{eq:astar}.

\subsection{Two bounds of Br\"udern and Wooley}\label{ss:weyl}
Let $\delta_*:=\mathfrak{d}(2k)$. Thus $\delta_*+\log\delta_*+1=0$, so that $\delta_*$ does not depend on $k$.
Numerically
\[
\delta_*=0.2784645\ldots,\qquad\frac{4}{1-2\delta_*}=9.0279002\ldots ,
\]
and hence
\begin{equation}\label{eq:tau}
\varepsilon_*:=\frac{1-2\delta_*}{4k}-\tau_k>0 .
\end{equation}
By \eqref{eq:admexp} with $v=2k$, the number $k\delta_*$ is an admissible exponent for the moment of order $2k$.
So the number $\tau(k)$ of \textup{(B1)}, formed with this exponent for $w=k$, satisfies
\[
\tau(k)\ge\frac{k-2k\delta_*}{4k^2}=\tau_k+\varepsilon_*>\tau_k .
\]

\begin{lemma}\label{lem:height}
Suppose that $\eta$ is sufficiently small in terms of $k$. Then, uniformly for $1\le Q\le P^{k/2}$, one has
\[
\sup_{\alpha\in\mathfrak{m}(Q)}|f(\alpha)|\ll P\,Q^{-2\tau_k/k} .
\]
\end{lemma}
\begin{proof}
This is \cite[Lemma~3.3]{BW2024c}, which is restated in \cite[Lemma~3.2]{BW2025}, with $2\tau_k/k$ as the exponent
$\rho(k)$ of that lemma; this choice is permitted because $\tau_k<\tau(k)$. The set $\mathfrak{m}(Q)$ of
\S\ref{ss:arcs} is the set of minor arcs of \cite{BW2024c}.
\end{proof}
As $\mathfrak{N}(Q;P)\subseteq\mathfrak{m}(Q/2)$, Lemma~\ref{lem:height} gives $f(\alpha)\ll PQ^{-2\tau_k/k}$ for
$\alpha\in\mathfrak{N}(Q;P)$ and $2\le Q\le P^{k/2}$. For $Q=P^{k/2}$ this is a bound of Weyl type, namely $f(\alpha)\ll P^{1-\tau_k}$, on the set $\mathfrak{N}(P^{k/2};P)=\mathbb{T}\setminus\mathfrak{M}(\frac12P^{k/2};P)$ of
extreme minor arcs, with the exponent of \cite[Lemma~7.1]{BW2023}. For smaller $Q$ the saving is that of a sum of
length $Q^{2/k}$; compare \cite[(5.6)]{BW2023}.

Following \cite[\S2]{BW2025}, we call a real number $\Delta$ a \emph{weight-uniform admissible exponent} for the moment
of order $u>0$ if, whenever $\varepsilon'>0$ and $\eta'$ is a positive number that is sufficiently small in terms of
$\varepsilon'$, $k$ and $u$, one has
\[
\int_{\mathbb{T}}\Bigl|\sum_{n\in\mathcal{A}(P,R')}w(n)\,e(\alpha n^k)\Bigr|^u\,\mathrm{d}\alpha\ll\|w\|^u\,
P^{\,u-k+\Delta+\varepsilon'}\qquad(1\le R'\le P^{\eta'})
\]
for all large $P$, uniformly for all functions $w:\mathbb{N}\to\mathbb{C}$, where $\|w\|:=\max_{n\le P}|w(n)|$. Such
an exponent is admissible in the sense of \S\ref{ss:arcs}. As $|f(\alpha;P,R')|\le P$, the number $k$ is a
weight-uniform admissible exponent for every $u$, and so is every number that exceeds a weight-uniform admissible
exponent for the same moment. By \cite[Theorem~2.2]{BW2025}, which is the case $v\ge4$ of \eqref{eq:admexp}, the
number $k\,\mathfrak{d}(u)$ is a weight-uniform admissible exponent for the moment of order $u\ge4$; and by
Lemma~\ref{lem:admissible}, the number $b$ is one for the moment of order $r$ whenever $b>0$ and
$r\ge\max\{k(\mathcal{G}(u_\Theta)+a_*(b)),\,2\}$.

\begin{lemma}\label{lem:lsBW}
Let $u>k+1$ be real, and let $\Delta_u$ be a weight-uniform admissible exponent for the moment of order $u$. Let
$\frac12<\lambda<1$ and $M:=P^\lambda$, let $\alpha\in\mathbb{R}$, and let $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ be
coprime with
\[
|q\alpha-a|\le\tfrac12(MR)^{-k},\qquad q\le2(MR)^k,\qquad\text{and}\quad q>MR\ \ \text{or}\ \ |q\alpha-a|>MP^{-k}.
\]
Then, for every $\varepsilon'>0$, provided that $\eta$ is sufficiently small in terms of $\varepsilon'$, $k$ and $u$, one has
\[
f(\alpha)\ll M^{1+\varepsilon'}+P^{1+\varepsilon'}\Bigl(M^{-1}\Bigl(\frac PM\Bigr)^{\Delta_u}\Bigl(1+q\Bigl(\frac PM
\Bigr)^{-k}\Bigr)\Bigr)^{1/u}.
\]
\end{lemma}
This is \cite[Lemma~3.1]{BW2025}. We use it in the following form, in which the height of $\alpha$ enters.

\begin{corollary}\label{cor:lsarcs}
Let $u$ and $\Delta_u\ge0$ be as in Lemma~\textup{\ref{lem:lsBW}}, let $\frac1{k+1}\le\xi<\frac12$, and let
$\varepsilon'>0$. Then, provided that $\eta$ is sufficiently small in terms of $\varepsilon'$, $\xi$, $k$, $u$ and
$\Delta_u$, one has
\[
f(\alpha)\ll P^{\,1+\varepsilon'-(1-\xi-\xi\Delta_u)/u}\qquad\bigl(\alpha\in\mathfrak{N}(P^{k\xi};P)\bigr).
\]
\end{corollary}
\begin{proof}
Let $Q:=P^{k\xi}$ and $\alpha\in\mathfrak{N}(Q;P)$, and let $a$ and $q$ be coprime with $q\le Q$ and
$|q\alpha-a|\le QP^{-k}$. By \textup{(A3)}, we have $q+P^k|q\alpha-a|>\frac12Q$. Fix $\delta'>0$ with $\xi+2\delta'<\frac12$
and $2\delta'(1+\Delta_u)\le u\,\varepsilon'$, suppose that $\eta\le\delta'$, and put $M:=P^\lambda$ with
$\lambda:=1-\xi-2\delta'$. Then $\frac12<\lambda<1$, and $\lambda$ depends neither on $P$ nor on $\eta$, so that
Lemma~\ref{lem:lsBW} applies with this fixed exponent. As $\xi\ge\frac1{k+1}$, we have $1-\xi\le k\xi$, and so
$MR\le P^{1-\xi-\delta'}\le\frac14Q$ for large $P$. Hence $|q\alpha-a|\le P^{-k(1-\xi)}\le\frac12(MR)^{-k}$ for
large $P$; and $q\le Q\le2(MR)^k$, because $\xi\le1-\xi-2\delta'$. Moreover $q>\frac14Q\ge MR$ or
$|q\alpha-a|>\frac14QP^{-k}\ge MP^{-k}$. So the hypotheses of Lemma~\ref{lem:lsBW} hold. Since
$P/M=P^{\xi+2\delta'}$, we have $q(P/M)^{-k}\le QP^{-k\xi}=1$ and
\[
M^{-1}\Bigl(\frac PM\Bigr)^{\Delta_u}=P^{-(1-\xi-\xi\Delta_u)+2\delta'(1+\Delta_u)}\le
P^{-(1-\xi-\xi\Delta_u)+u\varepsilon'} .
\]
Finally $M^{1+\varepsilon'}\le P^{1+\varepsilon'-\xi}$, and $\xi\ge(1-\xi)/u$ because $(u+1)\xi\ge1$. The corollary
follows, with $2\varepsilon'$ in place of $\varepsilon'$.
\end{proof}

The two bounds are combined in \cite[Theorem~3.3]{BW2025}, which we use in the following form; the second assertion
follows from the first by the argument of \cite[\S5]{BW2025}, which we give in full.

\begin{lemma}\label{lem:BWthm}
Let $u\ge4k$ be real, let $\Delta_u\ge0$ be a weight-uniform admissible exponent for the moment of order $u$, and
define $\tilde\sigma>0$ by
\[
\tilde\sigma^{-1}:=u+\frac{1+\Delta_u}{2\tau_k} .
\]
Suppose that $\tilde\sigma<\tau_k$, and put $\tilde\lambda:=1-\tilde\sigma/(2\tau_k)$, so that $\frac12<\tilde\lambda<1$.

\textup{(i)} For every $\varepsilon'>0$, provided that $\eta$ is sufficiently small, one has
$f(\alpha)\ll P^{1-\tilde\sigma+\varepsilon'}$ uniformly for $\alpha\in\mathfrak{m}(P^{\tilde\lambda}R)$.

\textup{(ii)} For every real number $\rho<\tilde\sigma$ there is a number $N_0$ such that
$\min_{1\le n\le N}\|\alpha n^k\|<N^{-\rho}$ for all real numbers $\alpha$ and all $N\ge N_0$.
\end{lemma}
\begin{proof}
The number $\tau(k)$ of \cite[Lemma~3.2]{BW2025} and the numbers $\sigma(k)$ and $\lambda(k)$ of
\cite[(3.3) and (3.4)]{BW2025} are formed with a family of weight-uniform admissible exponents $\Delta_t$ (for even
orders every admissible exponent is weight-uniform, \cite[(2.5)]{BW2025}), and any such family may be used there. We take $\Delta_u$ as given, we put $\Delta_{2k}:=\frac12k(1-4k\tau_k)$, which exceeds $k\delta_*$ by \eqref{eq:tau} and is therefore a weight-uniform
admissible exponent, and $\Delta_t:=k$ for all other $t$. In the definition of $\tau(k)$ the term with $w=k$ is then
$\tau_k$; the term with $2w=u$, if $u$ is an even integer, is at most $k/u^2\le1/(16k)<\tau_k$; and the other terms are
negative. So $\tau(k)=\tau_k$. In the definition
\[
\sigma(k)^{-1}=\inf_{t>k+1}\Bigl(t+\frac{1+\Delta_t}{2\tau(k)}\Bigr)
\]
the term with $t=u$ is $\tilde\sigma^{-1}$, which exceeds $1/\tau_k$ by hypothesis, the term with $t=2k$ exceeds
$\frac12\delta_*k/\tau_k>1/\tau_k$, and the others are at least $(k+1)(1+1/(2\tau_k))>1/\tau_k$. Hence $\tilde\sigma\le\sigma(k)<\tau_k$, and
the number $\lambda(k)=1-\sigma(k)/(2\tau_k)$ satisfies $\frac12<\lambda(k)\le\tilde\lambda<1$. Now \cite[Theorem~3.3]{BW2025}
gives the bound $f(\alpha)\ll P^{1-\sigma(k)+\varepsilon'}$ on $\mathfrak{m}(P^{\lambda(k)}R)$, which contains
$\mathfrak{m}(P^{\tilde\lambda}R)$, and this gives~(i).

(ii) We follow the deduction of \cite[Theorem~1.2]{BW2025} from \cite[Theorem~3.3]{BW2025} in \cite[\S5]{BW2025}, which
is based on \cite[\S6]{Woo1995}, with~(i) in place of \cite[Theorem~3.3]{BW2025}. Let $\rho<\tilde\sigma$. We may suppose that
$\rho>0$, since $\|x\|\le\frac12$ for all real $x$, and we put $\nu:=\frac12(\tilde\sigma-\rho)$. As the assertion does
not involve $\eta$, we may suppose that $k\eta<\nu$, and that~(i) holds with $\varepsilon':=\frac12\nu$. Let
$\alpha\in\mathbb{R}$, let $N$ be large, put $P:=N$, and let $H:=\lceil P^{\tilde\sigma-\nu}\rceil$; thus
$H^{-1}\le N^{\nu-\tilde\sigma}=N^{-\rho-\nu}$.

If $\|\alpha n^k\|<H^{-1}$ for some $n\in\mathcal{A}(P,R)$, then $n\le N$ and $\|\alpha n^k\|<N^{-\rho}$. Suppose,
then, that $\|\alpha n^k\|\ge H^{-1}$ for every $n\in\mathcal{A}(P,R)$. By \cite[Theorem~2.2]{Bak1986}, applied to
the numbers $\alpha n^k$ with $n\in\mathcal{A}(P,R)$, we have
\[
\sum_{h=1}^H|f(h\alpha)|\ge\tfrac16\,\#\mathcal{A}(P,R)\gg P ;
\]
here $\#\mathcal{A}(P,R)\gg P$ by the proof of Theorem~\ref{thm:mvexplicit}. If, for every $h\le H$, the number
$h\alpha$ lay in $\mathfrak{m}(P^{\tilde\lambda}R)$ modulo $1$, then, by~(i), the left hand side would be
$\ll HP^{1-\tilde\sigma+\nu/2}\ll P^{1-\nu/2}$, which is impossible when $P$ is large. So there is a number $h\le H$
for which $h\alpha$ lies in $\mathfrak{M}(P^{\tilde\lambda}R;P)$ modulo $1$; that is, there are $a\in\mathbb{Z}$ and
$q\in\mathbb{N}$ with
\[
q\le P^{\tilde\lambda}R\qquad\text{and}\qquad|qh\alpha-a|\le P^{\tilde\lambda-k}R .
\]
Put $n:=qh$. Then $n\le2P^{\tilde\sigma-\nu+\tilde\lambda+\eta}$, and this is at most $N$ when $N$ is large, since
$\tilde\lambda=1-\tilde\sigma/(2\tau_k)$ and $\tilde\sigma/(2\tau_k)>\tilde\sigma>\tilde\sigma-\nu+\eta$. As $an^{k-1}$ is an integer, it follows
that
\[
\|\alpha n^k\|\le|qh\alpha-a|\,n^{k-1}\le2^{k-1}P^{(k-1)(\tilde\sigma-\nu)+k\eta-k\tilde\sigma/(2\tau_k)} .
\]
Here $k\eta<\nu$, and $k/(2\tau_k)>k+1$, because $2\tau_k<k/(k+1)$; so the exponent is smaller than
$(k-1)\tilde\sigma+\nu-(k+1)\tilde\sigma<-\tilde\sigma$, and $\|\alpha n^k\|<N^{-\rho}$ when $N$ is large. In both cases
the condition on $N$ does not depend on $\alpha$, and this gives~(ii).
\end{proof}

With the exponents of \eqref{eq:admexp}, that is, with $\Delta_u=k\,\mathfrak{d}(u)$, the best choice of $u$ is about
$k\log k$, and this is how the exponent of \cite{BW2025} that is displayed in \S\ref{ss:results} arises. With those of
Corollary~\ref{cor:moment} one may take $u=2s_0$ near $C_0k$. As $k\to\infty$ the parameters can be chosen in such a way
that $2s_0=(C_0+o(1))k$ and $\Delta_{2s_0}=b=o(1)$. Indeed, let $\Theta=\Theta(k)$ tend to infinity in such a way that
$\Theta/\log k\to\infty$ and $\Theta/\sqrt k\to0$, let $\delta_0,\varepsilon_2\to0$, and let $b=1/\log k$. Then
$\mathcal{G}(u_\Theta)\le C_0+o(1)$ by Lemma~\ref{lem:pot}(i) and the formulae of \S\ref{s:eval}, and
$a_*(b)\le c_\Theta\log(k\log k)=o(1)$; so that Lemma~\ref{lem:admissible} applies with $r=2s_0=(C_0+o(1))k$. Then
\[
\tilde\sigma^{-1}=2s_0+\frac{1+b}{2\tau_k}=(C_0+4.51395\ldots+o(1))\,k=(10.8271\ldots+o(1))\,k .
\]
The exponent $(1-\xi-\xi b)/(2s_0)$ of Corollary~\ref{cor:lsarcs} is then $(1-\xi+o(1))/(C_0k)$. It exceeds the
exponent $2\xi\tau_k$ of Lemma~\ref{lem:height} on the arcs of height $P^{k\xi}$ exactly when
$\xi<\xi_1:=\tilde\sigma/(2\tau_k)$, where
\[
\xi_1\to\frac{1}{1+2C_0/9.027901}=0.4169\ldots ;
\]
it exceeds $\tau_k$ itself when $\xi<1-C_0/9.027901=0.3006\ldots$; it is about $1/(C_0k)$ on arcs of height $P$;
and as $\xi\to\frac12$ it tends to $1/(2C_0k)=1/(12.626468\ldots k)$, which is smaller than $\tau_k$. The exponent $\tilde\sigma$ of
Lemma~\ref{lem:BWthm} is the common value of the two exponents at $\xi=\xi_1$. Thus Lemma~\ref{lem:BWthm}(i) is a bound
of Weyl type with an exponent of order $1/k$ on a set that contains all minor arcs in the classical sense. For
comparison, Lemma~\ref{lem:height} alone gives an exponent of order $1/k^2$ on this set, and the exponent that
\cite[Theorem~3.3]{BW2025} gives with the moments \eqref{eq:admexp} is of order $1/(k\log k)$.

\subsection{The arcs that decide the number of variables}\label{ss:decide}
We return to the setting of \S\ref{s:circle}: let $b$, $r$ and $t$ be as in \eqref{eq:rst}. On the arcs of height
at most $P^{1/2}$, \textup{(B3)} requires only $s>2\lfloor k/2\rfloor+4$, and the condition $t\,\tau_k>b$ of
\eqref{eq:rst} concerns the arcs of larger height. On these arcs Proposition~\ref{prop:prune}, with $\nu_0$ slightly
reduced, can also be obtained as follows. Since $b$ is an admissible exponent for the moment of order $r$ (Lemma~\ref{lem:admissible}),
\cite[Theorem~4.2]{BW2023} gives $\int_{\mathfrak{M}(Q;P)}|f|^r\,\mathrm{d}\alpha\ll P^{\,r-k+\varepsilon''}Q^{2b/k}$ for
every $\varepsilon''>0$, and together with Lemma~\ref{lem:height} this gives, for $P^{1/2}\le Q\le P^{k/2}$,
\[
\int_{\mathfrak{N}(Q;P)}|f|^{r+t}\,\mathrm{d}\alpha\le\sup_{\mathfrak{N}(Q;P)}|f|^t\int_{\mathfrak{M}(Q;P)}|f|^r\,
\mathrm{d}\alpha\ll P^{\,r+t-k+\varepsilon''}\,Q^{-2(t\tau_k-b)/k} .
\]
If Corollary~\ref{cor:lsarcs}, with a moment of order $u$ and a weight-uniform admissible exponent $\Delta_u$, is used
here in place of Lemma~\ref{lem:height}, one obtains instead, for $Q=P^{k\xi}$ with $\frac1{k+1}\le\xi<\frac12$,
\[
\int_{\mathfrak{N}(Q;P)}|f|^{r+t}\,\mathrm{d}\alpha\ll P^{\,r+t-k-t(1-\xi-\xi\Delta_u)/u}\,Q^{2b/k}P^{\,\varepsilon''+
t\varepsilon'} .
\]
The condition on $t$ thus becomes $t(1-\xi-\xi\Delta_u)/u>2\xi b$, apart from small terms, and in the limit described
at the end of \S\ref{ss:weyl} the two conditions read
\begin{equation}\label{eq:tcond}
\frac{t}{k\,b}>9.027901\quad\text{(Lemma \ref{lem:height})},\qquad\qquad\frac{t}{k\,b}>\frac{2C_0\,\xi}{1-\xi}\quad
\text{(Corollary \ref{cor:lsarcs})}.
\end{equation}
The right hand side of the second one is $0.66$, $1.40$, $3.16$, $5.41$ and $8.92$ for $\xi=0.05$, $0.1$, $0.2$,
$0.3$ and $0.414$, and it tends to $12.63$ as $\xi\to\frac12$. So the large sieve estimate would allow one to prune
the arcs with $\xi<\xi_1$ with fewer variables, but for $\xi\ge\xi_1$ it is weaker than Lemma~\ref{lem:height}, and
the bound of Theorem~\ref{thm:explicit} is not improved.

\begin{remark}\label{rem:height}
Let $P^{1/2}\le Q\le P^{k/2}$ and $Y:=(2Q)^{2/k}$. By \cite[Theorem~4.2]{BW2023}, the moments of $f$ over
$\mathfrak{M}(Q;P)$ behave like those of a sum of length $Y$: if $\Delta$ is an admissible exponent for the moment of
order $r$, then $\int_{\mathfrak{M}(Q;P)}|f|^r\,\mathrm{d}\alpha\ll P^{\,r-k}Y^{\Delta}P^{\varepsilon''}$, with
$\varepsilon''$ as small as we please. Suppose that $|f|\le PY^{-\tilde\tau}$ on $\mathfrak{N}(Q;P)$ for some
$\tilde\tau\in(0,\frac15]$. If $s>k\,\mathcal{G}(\tilde\tau)$, then a supporting line at $z=\tilde\tau$ of
the concave function $k\,z\,\mathcal{G}(z)$ (Lemma~\ref{lem:pot}(iv)) provides numbers $r$ and $\Delta$ with $2k<r<s$ and $0\le\Delta<(s-r)\tilde\tau$ that satisfy \eqref{eq:rDelta}; here $r>2k$ because $\mathcal{G}-\mathfrak{g}>2$ almost everywhere on
$(0,\frac15]$, by Lemma~\ref{lem:pot}(ii). By Corollary~\ref{cor:moment} and the proof of Lemma~\ref{lem:admissible}, the number $\Delta$ is an admissible exponent for the moment of order $r$, and therefore
$\int_{\mathfrak{N}(Q;P)}|f|^s\,\mathrm{d}\alpha\ll P^{\,s-k}Y^{\Delta-(s-r)\tilde\tau}P^{\varepsilon''}$. Conversely, when
$s<k\,\mathcal{G}(\tilde\tau)$ no choice of $r$ and $\Delta$ gives a saving in this way, because $r+\Delta/\tilde\tau\ge
k\,\mathcal{G}(\tilde\tau)$ whenever \eqref{eq:rDelta} holds. Thus arcs on which $f$ saves a factor $Y^{\tilde\tau}$ are pruned
with $k\,\mathcal{G}(\tilde\tau)$ variables, and by this argument not with fewer.

On arcs of height $P^{h}$ with fixed $h\ge1$, Corollary~\ref{cor:lsarcs} gives $\tilde\tau\approx1/(2C_0h)$ for large $k$,
and with the limit $\mathcal{G}_\infty$ of the potential (see below) the number $k\,\mathcal{G}_\infty(1/(2C_0h))$ is
$4.44\,k$, $5.01\,k$, $5.53\,k$, $5.77\,k$, $6.08\,k$ for $h=1,2,5,10,50$. On the arcs with $\xi\ge\xi_1$ one has
$\tilde\tau=\tau_k$, and $k\,\mathcal{G}(\tau_k)=C_0k+O(\sqrt k)$ for suitable $\Theta$. So the variables beyond about
$4.4\,k$ are needed for arcs of large height, and the second order term in Theorem~\ref{thm:main} is determined by
the exponent that is available there. If \textup{(B1)} and Lemma~\ref{lem:height} held with $1/(\mathsf{D} k)$ in
place of $\tau_k$, for a constant $\mathsf{D}$ with $4\le\mathsf{D}\le9.027901$, then Theorem~\ref{thm:explicit} and
Proposition~\ref{prop:asymp} would hold with $\mathsf{D}$ in place of $9.027901$ in \eqref{eq:W} and in the
definition of $\phi$, and the constant $1.57112\ldots$ of Proposition~\ref{prop:asymp} would become
\[
c_2(\mathsf{D}):=-\frac4{\lambda_0}+2\log\frac{1+\lambda_0}{1-\lambda_0},\qquad\lambda_0=
\sqrt{\frac{\mathsf{D}}{\mathsf{D}+2}};
\]
for instance $c_2(8)=1.302$, $c_2(C_0)=0.766$ and $c_2(4)=-0.314$. The leading constant $C_0$ is not affected by any
exponent of order $1/k$.
\end{remark}

The moments of Corollary~\ref{cor:moment} do not improve $\tau_k$ itself. The number $\tau(k)$ of \textup{(B1)}, on
which Lemma~\ref{lem:height} rests, is formed with admissible exponents $\Delta_{2w}$ for the moments of even order
$2w$. Write $v:=2w/k$ and $\Delta_{2w}=k\,d$; then the term of $\tau(k)$ that belongs to $w$ is
\[
\frac{k-2\Delta_{2w}}{4w^2}=\frac1k\cdot\frac{1-2d}{v^2} .
\]
With the exponents of \eqref{eq:admexp}, that is, with $d=\mathfrak{d}(vk)$, the largest value of
$(1-2\mathfrak{d}(vk))/v^2$ over real $v>0$ is $1/9.026725\ldots$, attained at $v=1.98464\ldots$, which exceeds the
value $1/9.0279002\ldots$ at $v=2$, that is, at $w=k$, by an amount that is of no consequence here
\cite[\S7]{BW2023}. Let $\mathcal{G}_\infty$ be the limit of the potential as $k\to\infty$
(\S\ref{ss:origin}): one has $\mathcal{G}_\infty(z)=1/z$ for $z\ge\frac12$, while $\mathcal{G}_\infty(z)=\Psi(z)$ for
$\frac1{10}\le z\le\frac12$, and $\mathcal{G}_\infty(z)=\Psi(\frac1{10})+2\int_z^{1/10}\frac{\mathrm{d} u}{u\,
\theta^*(2u)}=C_0-2I(2z)$ for $0<z\le\frac1{10}$. By Corollary~\ref{cor:moment}, the exponent for the moment of order
$vk$ of the sums $F_a$ that follows from Proposition~\ref{prop:main} is never smaller than $k\,d_\infty(v)$, and it is
$(d_\infty(v)+o(1))\,k$ as $k\to\infty$ for suitable $\Theta$, $\delta_0$ and $\varepsilon_2$
(Lemma~\ref{lem:Blimit}), where
\[
d_\infty(v):=\sup_{0<z\le1}z\,\bigl(\mathcal{G}_\infty(z)-v\bigr)\qquad(v\ge0).
\]
The numbers $d_\infty(v)$ are tabulated, and their significance is discussed, in \S\ref{s:appB}. Note that
$\mathfrak{d}(vk)$ depends on $v$ only: it is the solution $d\in(0,1]$ of $d+\log d=1-v$.

\begin{proposition}\label{prop:exponents}
\textup{(i)} Let $v_c:=1-\frac19+\log9=3.0861\ldots$. Then $d_\infty(v)=\mathfrak{d}(vk)$ for $0\le v\le v_c$, while $0<d_\infty(v)<\mathfrak{d}(vk)$ for $v_c<v<C_0$, and $d_\infty(v)=0$ for $v\ge C_0$.

\textup{(ii)} For all $v>0$ one has $(1-2d_\infty(v))/v^2\ge(1-2\mathfrak{d}(vk))/v^2$, with equality when $v\le v_c$;
and $(1-2d_\infty(v))/v^2\le v_c^{-2}<1/9.52$ when $v\ge v_c$.
\end{proposition}
Thus Corollary~\ref{cor:moment} improves on \eqref{eq:admexp} only at orders above $3.09\,k$, and these do not help
in \textup{(B1)}: with the exponents $k\,d_\infty(v)$ in place of $k\,\mathfrak{d}(vk)$ the largest value of
$(1-2d)/v^2$ remains $1/9.026725\ldots$. An improvement of $\tau_k$ by this route would require moments of order about $2k$ with an
exponent $\delta k$ smaller than $\delta_*k$; the exponent would then be $(1-2\delta)/(4k)$, and the limit of the
method is $1/(4k)$. The fibre method does not provide such moments: at the level $z=\delta_*/(1+\delta_*)=0.218$ that
governs the moment of order $2k$, the permitted steps are $\theta\le\theta^*(2z)=1.13$, and the resulting bound is
weaker than $\Psi$ (\S\ref{ss:origin}).
\begin{proof}[Proof of Proposition~\textup{\ref{prop:exponents}}]
(i) Let $\mathfrak{g}_\infty(z):=-z\mathcal{G}_\infty'(z)$; thus $\mathfrak{g}_\infty(z)=2/\theta^*(2z)$ for $z<\frac1{10}$, while $\mathfrak{g}_\infty(z)=1/(1-z)$ for $\frac1{10}<z<\frac12$, and $\mathfrak{g}_\infty(z)=1/z$ for
$z>\frac12$. The function $\theta^*$ is nonincreasing with $\theta^*(\frac15)=\frac95$, so that
$\mathfrak{g}_\infty$ is nondecreasing on $(0,\frac12)$, and $\mathcal{G}_\infty-\mathfrak{g}_\infty$ is
nonincreasing on $(0,1]$, with the value $0$ on $[\frac12,1]$. The derivative of $z\mapsto z(\mathcal{G}_\infty(z)-v)$
is $\mathcal{G}_\infty(z)-\mathfrak{g}_\infty(z)-v$. Hence this function is concave, and it attains its maximum at a
point where $\mathcal{G}_\infty-\mathfrak{g}_\infty-v$ changes sign. For $\frac1{10}<z<\frac12$ write
$\delta:=z/(1-z)$; then $\mathcal{G}_\infty(z)-\mathfrak{g}_\infty(z)=1-\delta-\log\delta$, and
$z\,(\mathcal{G}_\infty(z)-v)=\delta$ when $v=1-\delta-\log\delta$. So for $0\le v\le v_c$ the maximum is attained at
$z=\delta/(1+\delta)$ with $\delta=\mathfrak{d}(vk)\ge\frac19$, and $d_\infty(v)=\mathfrak{d}(vk)$. The same
computation with $\Psi$ in place of $\mathcal{G}_\infty$ on all of $(0,\frac12]$ shows that
$\sup_zz(\Psi(z)-v)=\mathfrak{d}(vk)$ for all $v\ge0$. For $v>v_c$ the maximum of $z(\mathcal{G}_\infty(z)-v)$ is
attained at a point $z<\frac1{10}$, where $\mathcal{G}_\infty(z)<\Psi(z)$ because $2/\theta^*(2u)<1/(1-u)$ for
$u<\frac1{10}$ (\S\ref{ss:origin}); hence $d_\infty(v)<\mathfrak{d}(vk)$. Finally $\mathcal{G}_\infty<C_0$ on
$(0,1]$, so $d_\infty(v)=0$ for $v\ge C_0$, while $d_\infty(v)>0$ for $v<C_0$.

(ii) By (i), we have $d_\infty(v)\le\mathfrak{d}(vk)$ for all $v$, with equality for $v\le v_c$; and $d_\infty(v)\ge0$.
\end{proof}

\subsection{Small fractional parts of \texorpdfstring{$\alpha n^k$}{αn\textasciicircum k}}\label{ss:frac}
We now deduce Theorem~\ref{thm:fracexplicit} from Lemma~\ref{lem:BWthm}, and then prove Theorem~\ref{thm:frac}. The
passage from the bound of Weyl type to the fractional parts is the one of \cite[\S5]{BW2025}, which modifies
\cite[\S6]{Woo1995}; compare \cite[\S\S4 and~5]{Woo1993}. It is carried out in the proof of
Lemma~\ref{lem:BWthm}(ii).

\begin{proof}[Proof of Theorem~\ref{thm:fracexplicit}]
\emph{The choice of the parameters.} Let $\delta_0$ and $\varepsilon_2$ be as in \eqref{eq:params}, with
$\varepsilon_2\le\delta_0$, and let $c_\Theta$, $u_\Theta$ and $\mathcal{G}$ be as in \S\ref{s:pot}. We saw in the
proof of Theorem~\ref{thm:explicit} that, as $\delta_0\to0$, one has $c_\Theta\to2/\Theta$ and
$u_\Theta\to y_k(\Theta)\,\tau_k$, and that the upper limit of $k\,\mathcal{G}(u_\Theta)$ is at most
$k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)\bigr)$. Hence the number
$a_*(b)=c_\Theta\,\log\bigl(k\,c_\Theta\,u_\Theta/(\mathrm{e}\,b)\bigr)$ of \eqref{eq:astar} tends to
\[
\frac2\Theta\Bigl(\log y_k(\Theta)+\log\frac{2k\tau_k}{\Theta\,b}-1\Bigr)=W_k(\Theta)-\frac2\Theta\Bigl(1+
\log\frac{9.027901\,\Theta\,b}{2}\Bigr),
\]
and the upper limit of $k\bigl(\mathcal{G}(u_\Theta)+a_*(b)\bigr)$ is at most the right hand side of the first
inequality in the theorem. We can therefore fix $\delta_0$ and $\varepsilon_2$ in such a way that
$2s_0\ge k\bigl(\mathcal{G}(u_\Theta)+a_*(b)\bigr)$.

\emph{The argument.} By Lemma~\ref{lem:admissible}, the number $b$ is a weight-uniform admissible exponent for the
moment of order $u:=2s_0$. Define $\tilde\sigma$ by
\[
\tilde\sigma^{-1}:=2s_0+\frac{1+b}{2\tau_k}=2s_0+(1+b)\cdot4.5139505\,k .
\]
As $2s_0\ge5k$, we have $u\ge4k$ and $\tilde\sigma^{-1}>9.5\,k>9.027901\,k=1/\tau_k$; any $s_0$ with $2s_0\ge4.52\,k$
would do here. So Lemma~\ref{lem:BWthm}(ii) applies with $\Delta_u=b$, and it gives the conclusion of the theorem.
\end{proof}

For the evaluation we take $\Theta=\Theta^\sharp(k)$, as in \S\ref{ss:moderate}, and $b=4/(9.027901\,\Theta)$, the
choice described after Theorem~\ref{thm:fracexplicit}. Let $\chi_0:=1+\log2=1.69314\ldots$, and for $k\ge37$ put
\[
b^\sharp(k):=\frac{4}{9.027901\,\Theta^\sharp(k)},\qquad E^\sharp(k):=2s_0^\sharp(k)+\bigl(1+b^\sharp(k)\bigr)\cdot
4.5139505\,k ,
\]
so that $E^\sharp(k)=2s_0^\sharp(k)+4.5139505\,k+2k/\Theta^\sharp(k)$. Here $s_0^\sharp(k)$ is the least natural
number $s_0\ge\frac52k$ with
$2s_0>\mathcal Y^\sharp(k)-2\chi_0\,k/\Theta^\sharp(k)$, and $\mathcal Y^\sharp(k)=k\,B(k,\Theta^\sharp(k))-1$, as
in \S\ref{ss:large}. As $9.027901\,\Theta\,b/2=2$ for $b=4/(9.027901\,\Theta)$, Theorem~\ref{thm:fracexplicit}
shows that for every real number $\rho<1/E^\sharp(k)$ there is a number $N_0$ with
\begin{equation}\label{eq:fracE}
\min_{1\le n\le N}\|\alpha n^k\|<N^{-\rho}\qquad(\alpha\in\mathbb{R},\ N\ge N_0).
\end{equation}

\begin{proposition}\label{prop:fracvalues}
\textup{(i)} Let $37\le k\le5000$. Then
\[
E^\sharp(k)<\min\bigl\{10.8272\,k+3.5\sqrt k,\ 11.33\,k,\ k(\log k+8.02113)-11\bigr\}.
\]
Moreover $E^\sharp(k)<10.8272\,k+2\sqrt k$ for $k\ge112$, and $E^\sharp(k)<11\,k$ for $k\ge116$.

\textup{(ii)} Let $k\ge5000$. Then $E^\sharp(k)<10.8272\,k+0.04\sqrt k+4\log k+9$.
\end{proposition}
\begin{proof}
(i) We have evaluated $E^\sharp(k)$ for each of these $k$ from the values of $B^\sharp(k)$ computed for
Proposition~\ref{prop:moderate} (see \S\ref{ss:numerics}). In all cases the least natural number $s_0$ with
$2s_0>\mathcal Y^\sharp(k)-2\chi_0k/\Theta^\sharp(k)$ exceeds $\frac52k$, so that the condition $s_0\ge\frac52k$ in the
definition of $s_0^\sharp(k)$ is not binding. The largest value of $(E^\sharp(k)-10.8272\,k)/\sqrt k$ is
$3.1800\ldots$, attained at $k=65$, and the largest value for $112\le k\le5000$ is $1.9763\ldots$, attained at
$k=112$. The largest value of $E^\sharp(k)/k$ is $11.3247\ldots$, attained at $k=37$. For $116\le k\le5000$ one has
$11k-E^\sharp(k)>0.38$, whereas $E^\sharp(115)>11\cdot115$; and $k(\log k+8.02113)-11-E^\sharp(k)>0.36$ for all
these $k$, the smallest value occurring at $k=37$.

(ii) Let $a:=a_k$, so that $\Theta:=\Theta^\sharp(k)=\frac9{10}a$. Recall from the proof of
Proposition~\ref{prop:large} that $\sqrt k-2<a<\sqrt k-1.97$ and $a>68.71$. Since $k=a(a+4)$, we have
$k/\Theta=\frac{10}9(a+4)$, and so $\frac{10}9(\sqrt k+2)<k/\Theta<\frac{10}9(\sqrt k+2.03)$. By the proof of Corollary~\ref{cor:mvranges}, we have $\mathcal Y^\sharp(k)\le C_0k+c_3\sqrt k+4\log k+10$. By the definition of
$s_0^\sharp(k)$, either $2s_0^\sharp(k)\le5k+1$, or $2s_0^\sharp(k)\le\mathcal Y^\sharp(k)+2-2\chi_0k/\Theta$. In both
cases
\[
2s_0^\sharp(k)\le C_0k+c_3\sqrt k+4\log k+12-2\chi_0\,\frac k\Theta ,
\]
because $C_0-5>1.31$, while the number $2\chi_0k/\Theta$ is smaller than $3.77(\sqrt k+2.03)<0.06\,k$. Since
$C_0+4.5139505<10.8272$ and $\chi_0-1=\log2$, it follows that
\[
E^\sharp(k)=2s_0^\sharp(k)+4.5139505\,k+\frac{2k}\Theta<10.8272\,k+c_3\sqrt k+4\log k+12-2\log2\cdot\frac k\Theta .
\]
Finally $2\log2\cdot k/\Theta>\frac{20}9\log2\cdot(\sqrt k+2)>1.5403\sqrt k+3.08$, and $c_3-1.5403<0.04$. This
proves (ii).
\end{proof}

\begin{table}[ht]
\caption{The number $E^\sharp(k)$ of \eqref{eq:fracE}: one has $\min_{n\le N}\|\alpha n^k\|<N^{-\rho}$ for
$\rho<1/E^\sharp(k)$ and large $N$. The last two columns belong to the localised bound of \cite{BW2025} and to the
unlocalised bound of \cite{Woo1993}.}\label{tab:frac}
\begin{tabular}{@{}rrcrrrr@{}}
\toprule
$k$ & $\Theta^\sharp(k)$ & $b^\sharp(k)$ & $2s_0^\sharp(k)$ & $E^\sharp(k)$ & $k(\log k+8.02113)$ & $9.028\,k$\\
\midrule
37 & 2.3125 & 0.1916 & 220 & 419.02 & 430.39 & 334.0\\
46 & 2.8750 & 0.1541 & 274 & 513.64 & 545.09 & 415.3\\
50 & 3.1250 & 0.1418 & 298 & 555.70 & 596.66 & 451.4\\
100 & 5.0000 & 0.0886 & 612 & 1103.40 & 1262.63 & 902.8\\
200 & 10.000 & 0.0443 & 1238 & 2180.79 & 2663.89 & 1805.6\\
500 & 18.405 & 0.0241 & 3124 & 5435.31 & 7117.87 & 4514.0\\
1000 & 26.717 & 0.0166 & 6262 & 10850.81 & 14928.89 & 9028.0\\
2000 & 38.490 & 0.0115 & 12550 & 21681.83 & 31244.06 & 18056.0\\
5000 & 61.865 & 0.0072 & 31436 & 54167.39 & 82691.62 & 45140.0\\
$10^4$ & 88.218 & 0.0050 & 62940 & 108306.22 & 172314.70 & 90280.0\\
$10^5$ & 282.81 & 0.0016 & 630668 & 1082770.24 & 1953405.55 & 902800.0\\
$10^6$ & 898.20 & 0.0005 & 6311090 & 10827267.17 & 21836640.56 & 9028000.0\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:frac}]
By \eqref{eq:fracE} it suffices to show that $E^\sharp(k)$ is smaller than the reciprocal of the exponent in
question. For $37\le k\le5000$ this is Proposition~\ref{prop:fracvalues}(i). Let $k\ge5000$. Then
$E^\sharp(k)<10.8272\,k+0.04\sqrt k+4\log k+9$ by Proposition~\ref{prop:fracvalues}(ii). Moreover
$0.04\sqrt k+4\log k+9<2\sqrt k$, since this holds for $k=5000$ and $1.96\sqrt k-4\log k$ increases with $k$; and
$10.8272\,k+2\sqrt k<11\,k$, since $0.1728\sqrt k>2$. Finally, for $k>5000$ one has $10.8272\,k+2\sqrt k<16\,k<
k(\log k+8.02113)$, so that, by Proposition~\ref{prop:fracvalues}(i), one has $E^\sharp(k)<k(\log k+8.02113)$ for every
$k\ge37$.
\end{proof}

\begin{remark}\label{rem:fracsources}
The exponent $\tilde\sigma$ of Lemma~\ref{lem:BWthm} is the least saving on the arcs of height $P^{k\xi}$ with
$\frac1{k+1}\le\xi\le\frac12$ that the two bounds of \S\ref{ss:weyl} provide; it is attained at $\xi=\xi_1$, where
the large sieve exponent $(1-\xi-\xi\Delta_u)/u$ of Corollary~\ref{cor:lsarcs} and the exponent $2\xi\tau_k$ of
Lemma~\ref{lem:height} agree. A decomposition into two factors of size $P^{1/2}$ for all $\alpha$, as in
\cite[\S5]{Woo1993}, corresponds to the limiting case $\xi=\frac12$ of Corollary~\ref{cor:lsarcs}, and by itself it
gives only $1/\rho=(2C_0+o(1))k=(12.63+o(1))k$. The unlocalised bound of \cite{Woo1993} corresponds to the
exponent $\tau_k$ on the arcs of height $P^{k/2}$: if $a/q$ is a convergent to the continued fraction of an irrational
number $\alpha$ and $P=N:=q^{2/k}$, then for $l\le L$ the point $l\alpha$ does not lie in $\mathfrak{M}(Q;P)$ when
$Q<P^{k/2}/(L+1)$, and the argument of the proof of Lemma~\ref{lem:BWthm}(ii), with Lemma~\ref{lem:height} in place
of part~(i) of that lemma, gives a natural number $n\le N$ with $\|\alpha n^k\|<N^{-\tau_k'+\varepsilon'}$, for any
fixed $\varepsilon'>0$ and large $q$, where $\tau_k':=\tau_k/(1+2\tau_k/k)=\tau_k-O(k^{-3})$. The small loss comes
from the height: for $l\le L$ Lemma~\ref{lem:height} gives only $f(l\alpha)\ll P^{1-\tau_k}L^{2\tau_k/k}$, and
with $L=H$ the sum of $|f(l\alpha)|$ over $l\le H$ is $o(P)$ only when $H\le P^{\tau_k'-\varepsilon'}$.
For numbers $\alpha$ with bounded partial quotients every large $N$ is of this kind, up to a bounded factor. Thus the arcs of height near $P^{k/2}$ limit the localised and the unlocalised bounds alike, and by \S\ref{ss:decide}
the moments of Corollary~\ref{cor:moment} do not improve the exponent $\tau_k$ that is available there. Those of
Appendices~\ref{s:appE} and~\ref{s:appLim} do, and Theorem~\ref{thm:Dfrac}(i) is the resulting improvement of the
unlocalised bound.
\end{remark}

\section{Concluding remarks}\label{s:remarks}

\subsection{Intermediate coefficients}\label{ss:inter}
Let $A$, $Y$ and $\alpha_i(n_0)$ be as in the proof of Lemma~\ref{lem:mv}. For $2\le r\le D$ the denominator of
$\alpha_r(n_0)$ is $q_r=\prod_pp^{\max\{e_p-rs_p,0\}}$. Ignoring the rounding of moduli, we have
$A=q^{1/(D+1)}=X^u$ with $u:=U/(D+1)$, $Y=X^{1-u}$ and $q_r=X^{(D+1-r)u}$; in particular $q_D=A$. There are three
ways of exploiting the progressions $n_0+Ay$.

\emph{Residue classes one at a time.} One may bound the sum over each residue class modulo $A$ separately by a
Weyl-type inequality for the coefficient $\alpha_r$: by \cite[Theorem~5.2]{Vau1997} with the optimal mean value
\cite{BDG2016,Woo2019}, that is, by \cite[Theorem~5]{Bou2017}, we have
\begin{equation}\label{eq:inter}
\mathcal{S}\ll X^{1+\varepsilon}\bigl(q_r^{-1}+Y^{-1}+q_rY^{-r}\bigr)^{1/(D(D-1))};
\end{equation}
the case $r=D$ is the device of \cite[Lemma~3.1]{CD2026}. The saving in \eqref{eq:inter} is
\begin{equation}\label{eq:intersaving}
\frac{1}{D(D-1)}\min\Bigl\{1-\frac{U}{D+1},\ \frac{U(D+1-r)}{D+1},\ r-U\Bigr\}\le\frac{D+1-U}{(D-1)D(D+1)},
\end{equation}
and a larger $A$ is worse. Thus $r>U$ is needed, and however large $q_r$ is, the saving is limited by the term
$Y^{-1}$, because a single residue class is short.

\emph{One progression for each class.} One may apply the mean value theorem to all residue classes together, taking
the progressions $n_0+Ay$ with $1\le n_0\le A$ and bounding $\mathcal N$ by means of the leading coefficient
$\alpha_D$ alone. This was done in the first version of this paper. It gives $\mathcal{S}\ll
X^{1+\varepsilon}(Y^{-D}+q_D^{-1})^{1/(D(D+1))}$, with the saving $\min\{u,D(1-u)\}/(D(D+1))$: the term $Y^{-1}$ is
replaced by $Y^{-D}$, but as $\alpha_D(n_0)$ depends only on $n_0$ modulo $q_D$, the saving cannot exceed that of the
term $q_D^{-1}$.

\emph{Translates.} In Lemma~\ref{lem:mv} all progressions $n_0+Ay$ with $n_0\in\mathcal{R}$ are used, so that every
$n$ is represented $Y$ times. On a residue class modulo $A$ the coefficient $\alpha_D(n_0)$ is constant, but
$\alpha_{D-1}(n_0)$ runs through an arithmetic progression with a step of exact denominator $q_D$, and counting the
points with both coefficients replaces $q_D^{-1}$ by $q_D^{-2}+(q_DY)^{-1}$; see \eqref{eq:Nbound}. The saving
becomes $\min\{2u,1,D(1-u)\}/(D(D+1))$. As $q_DY=X$, the middle term is the limit of the method: \eqref{eq:mv1}
cannot give more than $X^{-1/(D(D+1))}$, because $\mathcal{N}\ge1$.

For a fixed degree $D\ge3U$ the saving \eqref{eq:intersaving}, with the best $r$, is larger than that of
Lemma~\ref{lem:mv} with the same $D$. But Lemma~\ref{lem:mv} is applied with $D\approx U$, and then the comparison
goes the other way: the maximum of \eqref{eq:intersaving} over all $D$ and $r$ never exceeds $\varsigma(U)$. The two
agree at $U=\frac32$, where both give $\mathcal{S}\ll X^{3/4+\varepsilon}$; their ratio is at most $0.59$ for
$U\ge2$, at most $\frac12$ for $U\ge\frac72$, which is the range in which Lemma~\ref{lem:mv} is used, and it tends to
$\frac4{27}$ as $U\to\infty$, the best degree being $D\approx\frac32U$. The conclusion is the same if the term
$q_rY^{-r}$ is dropped from \eqref{eq:inter}. These comparisons were verified numerically for $U\le600$. In terms of
the constant: if Lemma~\ref{lem:mv} were replaced by \eqref{eq:inter}, then $C_0$ would become $6.916$, and without
Lemma~\ref{lem:vdc}(ii) as well it would be $7.404$; with one progression for each class it is $6.3895$, as in the
first version of this paper; and with translates it is $6.313234$. In fact $\varsigma$ is exactly the largest saving
that Lemmas~\ref{lem:vdc} and~\ref{lem:mv} give when the rounding of moduli is ignored. In
Appendix~\ref{s:appendix} the close pairs of translates are counted instead of the largest number $\mathcal N$ of
points in a box, and then the saving $1/(D(D+1))$ persists up to $U=D$ (Lemma~\ref{lem:Amv}).

\subsection{What limits the constant}\label{ss:limits}
(1) The term $2\Lambda$ depends on $\varsigma$ only through an average of $1/\theta^*$. With square-root cancellation
for all $U$, that is, with $\varsigma=\frac12$ identically, the iteration would give $\Psi(\frac14)=2+\log3=3.10$ in
place of $C_0$, and the number of variables would be limited by other parts of the argument: \textup{(B2)} of
\S\ref{ss:arcs} requires $s\ge2k+3$, and, when $k$ is a power of $2$, the singular series requires $s\ge4k$. More realistically, a
version of Lemma~\ref{lem:vdc} with more flexible differencing, or a sharper bound for the quantity $\mathcal{N}$
in Lemma~\ref{lem:mv}, would improve $\varsigma$. Ignoring the rounding of moduli, the bound \eqref{eq:Nbound} gives
$\mathcal{N}\ll1$ for $\frac12(D+1)\le U\le D-\frac1D$, and this cannot be improved. For $D-\frac1D<U<D+1$, however,
the term $Y^{-D}$ in \eqref{eq:Nbound} dominates. It stems from the residue classes $\rho$ modulo $A$ for which the
progression $\alpha_{D-1}(\rho+At)$ may return to a box of length $2Y^{1-D}$ before $t$ has run through a full period
$q_D$; in the proof this is allowed for every $\rho$, although it can happen only when the step of the progression is
close to a fraction with a small denominator. If $\mathcal{N}$ could be shown to be as small as the pigeonhole
principle allows, that is, if $\mathcal{N}\ll X^{\varepsilon}(1+XY^{-D(D+1)/2})$, then \eqref{eq:mv1} would give the
saving $\min\{\frac1{D(D+1)},\frac12(1-\frac U{D+1})\}$, the intervals on which $\varsigma$ is constant would extend
to $D+1-\frac2D$, and $C_0$ would drop to about $6.23$; we do not know how to prove this. In
Appendix~\ref{s:appendix} the pairs of translates that interact are counted by means of the two leading
coefficients; this route leads to the constant $6.2821\ldots$, together with $p$-adic exponent pairs to
$6.2584\ldots$, with prime multipliers in addition to $6.2336\ldots$, with cancellation in the count of the pairs
to $6.2224\ldots$, and with the two combined to $6.219627\ldots$, which is smaller than the constant just mentioned,
and a little smaller than the value $6.219680\ldots$ that is announced in \cite{Dav2026b}.

(2) The term $2+\log9$ reflects the admissible exponents $k\mathfrak{d}(t)$ for smooth Weyl sums; any improvement of
these for $t\asymp k$ feeds in directly.

(3) The minor arcs and the pruning cost $O(\sqrt k)$ variables. In \cite{CD2026} this task is given to $2k$ smooth
Weyl sums. If the moments of $f$ were used over the whole of $\mathbb{T}$ only, then $k+O(1)$ further smooth Weyl sums
would suffice, by \cite{BW2024,BW2025}, and the constant would be $C_0+1$. The difference is made by the theory of
\cite{BW2023}: on arcs of height $Q$ the moments of $f$ are essentially those of a sum of length $Q^{2/k}$
\cite[Theorem~4.2]{BW2023}, and $f$ obeys a bound of Weyl type there, so that an admissible exponent $b$ for the moment
of order $r$ requires only $t>b/\tau_k$ further variables. The exponent $\tau_k$ affects only the term
$W_k(\Theta)$; see Remark~\ref{rem:height}.

(4) In Theorem~\ref{thm:explicit} the sum $-2T(\Theta)+W_k(\Theta)$ is about $\frac2\Theta(\log y_k(\Theta)-2)$, which
for large $k$ is negative only when $\Theta$ exceeds $0.62\sqrt k$, roughly, while the rounding term $2R_k(\Theta)$
becomes infinite as $\Theta(\Theta+4)\to k$. The balance between them is the source of the term of order $\sqrt k$ in
Theorem~\ref{thm:main}. Smaller rounding losses in Lemma~\ref{lem:saving} for $\theta\asymp\sqrt k$ would reduce this
term. In Appendix~\ref{s:appendix} the losses are of smaller order, the restriction $\Theta(\Theta+4)<k$ disappears,
and the term of order $\sqrt k$ becomes negative (Proposition~\ref{prop:Alarge} and Remark~\ref{rem:Asecond}).

\subsection{The constants in the paper of Chow and Dietmann}\label{ss:CDconst}
In \cite{CD2026} one has $c=10^{-3}$ (Lemma~3.1), a number $b$ with $0<b<\min\{1,c/2\}$ and an integer $A_0\ge\max\{100/b,b^{-2}\}$ (\S5), and the numbers $r=3A_0k+1$ (Corollary~5.2) and $s=2k+r$ (\S6). Since $b<1/2000$ forces $A_0>4\cdot10^6$, the least admissible
value is $A_0=4\,000\,001$, with $b=A_0^{-1/2}$, giving $s=12\,000\,005\,k+1$. The requirements ``$k$ large'' in
\cite{CD2026} are explicit inequalities, the most restrictive one that we found being (3.5) there, which holds for
$k\ge122\,878$; for smaller $k$, the bound \eqref{eq:BW} is far better. In this sense the argument of \cite{CD2026},
with the parameters chosen there, yields $G(k)\le 12\,000\,005\,k+1$ for all $k$.

The assertion in \cite{CD2026} that $G(k)\le8.4\,k$ for all $k$, which is stated there without proof, is contained in
Theorem~\ref{thm:all}. We do not know how the figure $8.4$ was obtained. Two observations may be relevant. First, the bound \eqref{eq:BW} gives $G(k)\le8.4\,k$ precisely for $k\le66$, so the assertion requires a bound of the present type for
every $k\ge67$. Secondly, if in the present argument the saving $\varsigma$ is replaced by what \eqref{eq:inter}
gives, with the degree and the coefficient chosen optimally and with Lemma~\ref{lem:vdc}(i) for $U<2$, then $C_0$
becomes $7.404$, and it becomes $8.404$ if, in addition, some $k+O(1)$ smooth Weyl sums are used for the minor arcs and the
pruning (\S\ref{ss:limits}). With the saving $X^{-10^{-3}/\theta^2}$ of \cite[Lemma~3.1]{CD2026}, the constant $C_0$
becomes $4+\log(8\cdot10^3)=12.99$.

\appendix
\section{A mean value with two coefficients, exponent pairs, a recursion, and the constant \texorpdfstring{$6.219627$}{6.219627}}\label{s:appendix}
\emph{Final results.} The results of this appendix are Theorems~\ref{thm:Amain}--\ref{thm:Afrac} in
\S\ref{ss:Aresults}. With the constant $C_0^\star=6.219627\ldots$ of \eqref{eq:Astar}, they give
$G(k)<C_0^\star k-0.46\sqrt k$ for every $k\ge6$ and $G(k)<6.219628\,k$ for every $k$; the bound
$G^+(k)<\frac12C_0^\star k-0.16\sqrt k$ when $k\ge6$ is not a power of $2$, and bounds for $G^+(k)$ for the
individual $k$ with $7\le k\le36$ that are not powers of $2$; the conclusions of Theorem~\ref{thm:mv} with
$s_1=C_0^\star k-0.54\sqrt k$ for every $k\ge6$; and, for $k\ge37$, every real $\alpha$ and every sufficiently large
$N$,
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.7336\,k-1.51\sqrt k)} .
\]
Appendix~\ref{s:appE} sharpens all of these results (Theorems~\ref{thm:Elarge} and~\ref{thm:Eall} and
Proposition~\ref{prop:Enum}), apart from some of the bounds for individual $k$ (see Table~\ref{tab:Erec}), and
Appendix~\ref{s:appSmall} lowers the bounds for $G(k)$ with $6\le k\le23$ and for
$G^+(k)$ with $7\le k\le15$ further.

In the proof of Lemma~\ref{lem:mv} the sum $\mathcal{S}$ is split into translates of progressions modulo $A$, and
the largest number $\mathcal{N}$ of translates whose coefficient vectors lie in a common box is bounded by means of
the two leading coefficients. In the classical theory of exponential sums, Heath-Brown \cite{HB2017} used Vinogradov's mean value theorem to prove a
$k$-th derivative test in which van der Corput's exponent $1/(2^k-2)$ is replaced by $1/(k(k-1))$; the new ingredient
there is a count of the pairs of points at which the Taylor coefficients of two consecutive orders nearly agree
modulo~$1$. For the fourth derivative test, Robert and Sargos \cite{RS2002} had improved the exponent $\frac1{14}$
to $\frac1{13}$, and Robert \cite{Rob2016} reached every exponent below $\frac1{12}$. In this appendix the idea of
\cite{HB2017} is carried over to the sums $\mathcal{S}$ of \S\ref{s:exp} (Lemma~\ref{lem:Amv}). In comparison with
Lemma~\ref{lem:mv} one thing changes: instead of the largest number of translates in a box, the two leading
coefficients are used to count the pairs of translates that interact. For each degree $D\ge3$ this gives the
saving $X^{-1/(D(D+1))}$ throughout the range $\frac12(D+1)\le U\le D$, apart from a factor $X^{\varepsilon}$ and the
effects of rounding, whereas Lemma~\ref{lem:mv} gives it only for $U\le D-\frac1D$, and beyond this point a saving
smaller by the factor $D/(D+1)$.

The new estimate replaces Lemma~\ref{lem:mv} and the cases $j\ge4$ of Lemma~\ref{lem:vdc}(ii); by itself it would
lower the constant $C_0$ to $6.2821\ldots$. Four further changes in the estimates for the sums $\mathcal{S}$ are due
to Davidson \cite{Dav2026,Dav2026b}, and a fifth combines two of them. First \cite[Lemma~3.2]{Dav2026}, if the shifts in the differencing steps of
Lemma~\ref{lem:vdc}(ii) are taken to be multiples of suitable divisors of the modulus, the loss $X^{\vartheta/2}$
that the rounding of the moduli causes there disappears (Lemma~\ref{lem:Agreedy}); this lowers the bounds for every
$k$, and most for small $k$. Secondly \cite[Proposition~3.3]{Dav2026}, the $p$-adic exponent pairs of
Mili\'cevi\'c \cite{Mil2016} can be used for the moduli $q\mid m^k$. We prove a version in which the loss that the
prime factors of $m$ cause comes only from the primes $p$ for which $e_p$ is small (Proposition~\ref{prop:Apairs});
this lowers the constant to $6.2584\ldots$, and the bounds for large $k$ by about $0.4$ per cent (without it one
would have $G(1000)\le6208$ and $G(5000)\le31124$ in place of the bounds $G(1000)\le6186$ and
$G(5000)\le31014$ below). Thirdly \cite[\S4]{Dav2026b}, the saving $1/(D(D+1))$ of the new estimate, which is the
limit of the two coefficient argument, can be exceeded when the shifts are multiplied by primes from a dyadic interval
(Lemma~\ref{lem:Amult}). Together with a change of regime at the point $\frac{41}{382}$ in place of $\frac1{10}$
(see the remarks after Lemma~\ref{lem:Alimit}), this lowers the constant to $6.2336\ldots$, and the bounds
for large $k$ by a further $0.4$ per cent (from $G(1000)\le6219$ and $G(5000)\le31199$ to $G(1000)\le6196$ and
$G(5000)\le31077$). Fourthly \cite[\S7]{Dav2026b}, the count of the pairs of translates is itself a sum of
exponential sums, namely of sums along a line of frequencies, and these exhibit cancellation; consequently the saving
$1/(D(D+1))$ persists beyond the point $U=D$ (Lemma~\ref{lem:Acancel}). We prove this with the sums along the line
estimated by one or two differencing steps and completion; it lowers the constant to $6.2224\ldots$, and the bounds
for large $k$ by a further $0.15$ per cent (to $G(1000)\le6187$ and $G(5000)\le31025$). Fifthly, the multipliers can
be combined with the cancellation. Lemma~\ref{lem:Amult} requires that the leading coefficients at two centres
agree exactly, and this limits the exponent of the multipliers to $(D-U)/D$, so that they give nothing at $U=D$. We
count the pairs of centres whose leading coefficients differ by the method of Lemma~\ref{lem:Acancel}; for two
multipliers the sums along the lines have phases that are differences of two different dilates, and these are
estimated by derivative tests in which only one Taylor coefficient has to be exact
(Lemmas~\ref{lem:Aairy}--\ref{lem:Amultc} and Corollary~\ref{cor:Amultc}). The saving then exceeds $1/(D(D+1))$ up
to the point at which the saving of Lemma~\ref{lem:Acancel} begins to fall. This lowers the constant to
$C_0^\star=6.219627\ldots$. The bounds for moderate $k$ decrease only a little, to $G(1000)\le6186$ and
$G(5000)\le31014$ (by about $0.035$ per cent for $k=5000$); the gain grows with $k$, and its limit is
$0.045$ per cent. Three further changes concern the passage from
the estimates for the sums $\mathcal{S}$ to the bounds for $G(k)$. First, the rounding of moduli is treated more carefully than in
Lemma~\ref{lem:saving}: each estimate is used with the loss that it actually suffers, wherever it is the best one,
and the conditions of Definition~\ref{def:round} on the largest step $\Theta$ are no longer needed
(\S\ref{ss:Around}). In consequence the term of order $\sqrt k$ in Theorem~\ref{thm:main} becomes negative.
Secondly, the potential of \S\ref{s:pot} is formed with the exact length of the steps, which lowers the bounds for
$G(k)$ by about $\log k$ (Theorem~\ref{thm:Aexplicit}). Thirdly, the steps are treated as a recursion, and the arcs
of large height are pruned by means of large values of exponential sums instead of moments, so that the concavity
of the potential is no longer needed (Theorem~\ref{thm:Arec}); for $37\le k\le5000$ this lowers the bounds by a
further $1$ to $10$. The recursion applies to all $k\ge6$. For $9\le k\le36$ it gives bounds for $G(k)$, and for
$7\le k\le36$ bounds for $G^+(k)$, that improve on those in the literature; for $7\le k\le20$ we combine it with the
tables of permissible exponents of Vaughan and Wooley \cite{VW2000}.

The results are stated in \S\ref{ss:Aresults}, and the appendix is organised as follows. The estimate is proved in
\S\ref{ss:Aestimate}. Section~\ref{ss:Around} contains the saving function that results from it, with its rounding
losses, and the chains of estimates by which this function is bounded from below. In \S\ref{ss:Apot} we isolate the
properties of a potential on which the induction of \S\ref{s:pot} rests, and we record what is used of
\S\S\ref{s:setup}--\ref{s:circle} for exponents below $37$. Two potentials are then constructed. The first is the
analogue of the one in \S\ref{s:pot}, with a largest step $\Theta$ (\S\ref{ss:Achains}); it gives the bounds for
$k\ge5000$, by an explicit evaluation, and the result on fractional parts (\S\ref{ss:Afrac}). The second is the
recursive one (\S\ref{ss:Arec}); with the computations of \S\ref{ss:Anum} it gives the bounds for $G(k)$, for
$G^+(k)$ and for the mean value of $F$ when $k\le5000$. The theorems are proved in \S\ref{ss:Aproofs},
\S\ref{ss:Aremarks} contains remarks, and \S\ref{ss:Averif} describes the part of the program of
\S\ref{ss:numerics} that concerns this appendix. Sections~\ref{s:setup}--\ref{s:ls} are used with the changes
stated in \S\ref{ss:Apot} and in the proofs of Theorems~\ref{thm:Aexplicit} and~\ref{thm:Arec}.

The fourth and fifth changes, that is, Lemmas~\ref{lem:Aseries}--\ref{lem:Amultc} and Corollaries~\ref{cor:Acancel}
and~\ref{cor:Amultc}, which supply the numbers (f) and~(g) of Definition~\ref{def:Asaving}, take about twenty pages,
and they lower the constant by only $0.0112$ and $0.0028$. They may be omitted on a first reading, together with the
parts of the later arguments that concern these numbers; the rest of the appendix then gives the constant
$6.2336\ldots$ in place of $C_0^\star$.

\subsection{Results}\label{ss:Aresults}
For integers $D\ge4$ let
\[
\Lambda_D:=\frac1{D+1}\log\Bigl(1+\frac{2(D+1)}{D^2}\Bigr),\qquad
\Lambda_D^\star:=\frac1{2(D+1)}\log\frac{(D^2+D+2)(D+1)(D+2)}{D^4},
\]
and
\begin{align*}
\Lambda_D^{(1)}&:=\frac{2(3D+1)}{3(D+1)(2D+1)}\log\frac{2(3D+1)(2D^2+D+2)}{D(6D+1)(2D-1)}
+\frac1{2(D+1)}\log\frac{(6D+1)(D+2)}{3(2D^2+D+2)},\\
\Lambda_D^{(2)}&:=\frac{7D+4}{(D+1)(7D+5)}\log\frac{(7D+4)(7D^2+5D+10)}{D(7D+3)(7D-2)}
+\frac1{2(D+1)}\log\frac{(7D+3)(D+2)}{7D^2+5D+10}.
\end{align*}
Let $\Lambda_D^\sharp:=\Lambda_D^{(2)}$ for $4\le D\le6$ and $\Lambda_D^\sharp:=\Lambda_D^{(1)}$ for $D\ge8$, let
\[
\Lambda_7^\sharp:=\tfrac{53}{432}\log\tfrac{53}{47}+\tfrac{11}{90}\log\tfrac{321}{301}+\tfrac1{16}\log\tfrac{129}{107},
\]
For $D\ge15$ let
\begin{align*}
\Lambda_D^\dagger:={}&\frac{3D+4}{6(D+1)(D+2)}\log\frac{(D+2)^2(2D+1)(3D+1)P_D}{(3D+4)N_D}\\
&+\frac{2(3D+1)}{3(D+1)(2D+1)}\log\frac{N_D}{D(D+1)(2D-1)P_D},
\end{align*}
where $P_D:=6D^2+17D+4$ and $N_D:=12D^5+52D^4+97D^3+111D^2+64D+12$. For $4\le D\le14$ let $\Lambda_D^\dagger$ be the
integral of $1/(t\,\theta^\star(t))$ over $\frac1{(D+1)(D+2)}<t\le\frac1{D(D+1)}$, where $\theta^\star$ is the function
of \S\ref{ss:Around}; it is a sum of three to five numbers $c\log x$ with rational $c$ and $x$, which are determined
by the linear pieces of $\theta^\star$ in Table~\ref{tab:Abands}, where the values are given as well. Put
\begin{equation}\label{eq:Astar}
\begin{aligned}
\Lambda^\star&:=\tfrac{52}{145}\log\tfrac{6232}{5797}+\tfrac{11}{31}\log\tfrac{1309}{1216}+\tfrac{13}{37}\log\tfrac{5708}{5005}
+\tfrac{104}{301}\log\tfrac{141440}{132711}+\tfrac{25}{81}\log\tfrac{14167}{13600}+\tfrac{75}{248}\log\tfrac{5275}{5027}\\
&\qquad+\tfrac3{10}\log\tfrac{231}{211}+\tfrac{13}{44}\log\tfrac{51}{49}+\tfrac{75}{256}\log\tfrac{1505}{1377}
+\tfrac{57}{196}\log\tfrac{9207}{8815}+\tfrac{26}{93}\log\tfrac{205}{187}+\tfrac{11}{40}\log\tfrac{34}{31}\\
&\qquad+\tfrac{13}{48}\log\tfrac{382}{325}+\tfrac{52}{197}\log\tfrac{7085}{6494}+\tfrac{11}{42}\log\tfrac{629}{545}
+\tfrac8{31}\log\tfrac{660}{629}+\tfrac16\log\tfrac{34}{33}+\tfrac{25}{168}\log\tfrac{57}{50}\\
&\qquad+\tfrac{25}{104}\log\tfrac{275}{171}+\tfrac18\log\tfrac{25}{22}+\tfrac4{35}\log\tfrac{39}{32}
+\sum_{D\ge4}\Lambda_D^\dagger=1.050658\ldots,\\
C_0^\star&:=2+\log\tfrac{341}{41}+2\Lambda^\star=6.219627\ldots .
\end{aligned}
\end{equation}
Thus $C_0-C_0^\star=0.09360\ldots$, with $C_0$ as in \eqref{eq:C0}. One has
$\Lambda_D^\dagger<\Lambda_D^\sharp<\Lambda_D^\star<\Lambda_D$; the four numbers are the contributions of the levels
$\frac1{(D+1)(D+2)}<t\le\frac1{D(D+1)}$ to the constant when the estimates of this appendix are used in full, without
Corollary~\ref{cor:Amultc}, without Lemma~\ref{lem:Acancel} and Corollary~\ref{cor:Amultc}, and without
Lemmas~\ref{lem:Amult} and~\ref{lem:Acancel} and Corollary~\ref{cor:Amultc}, respectively (see the remarks after
Lemma~\ref{lem:Alimit}).

\begin{theorem}\label{thm:Amain}
For every $k\ge6$ one has $G(k)<C_0^\star k-0.46\sqrt k$, and for $639\le k\le5000$ one has
$G(k)<C_0^\star k-\sqrt k$. Moreover
\[
G(k)\le C_0^\star k-0.9856\,\sqrt k+\tfrac73\log k+12\qquad(k\ge5000).
\]
In particular $\limsup_{k\to\infty}G(k)/k\le C_0^\star$.
\end{theorem}

\begin{theorem}\label{thm:Aall}
One has $G(k)<C_0^\star k$ for every $k\in\mathbb{N}$; in particular $G(k)<6.219628\,k$.
\end{theorem}

Both theorems are sharpened in Appendix~\ref{s:appE}, whose Theorem~\ref{thm:Eall}(i) gives the bound
$G(k)<6.203476\,k$ for every $k$, and Theorem~\ref{thm:Duniform} lowers this to $G(k)<6.1976\,k$. We keep them,
because the recursion of \S\ref{ss:Arec}, on which
Appendix~\ref{s:appE} builds, is developed in this appendix.

The method applies to smaller exponents as well (Theorem~\ref{thm:Arec}). For $21\le k\le36$ it gives the bounds of
Table~\ref{tab:Arec}, which are smaller than those of \eqref{eq:BW} by $31$ to $64$; for example, it gives $G(21)\le122$,
$G(30)\le179$ and $G(36)\le217$, in place of $153$, $229$ and $281$. For $7\le k\le20$ the mean value estimate
\eqref{eq:admexp} can be replaced by the permissible exponents that were tabulated by Vaughan and Wooley
\cite{VW2000}, and then the method gives
\begin{gather*}
G(9)\le45,\quad G(10)\le51,\quad G(11)\le57,\quad G(12)\le63,\quad G(13)\le70,\quad G(14)\le76,\\
G(15)\le82,\quad G(16)\le88,\quad G(17)\le95,\quad G(18)\le101,\quad G(19)\le107,\quad G(20)\le113
\end{gather*}
(Proposition~\ref{prop:Arecsmall} and Table~\ref{tab:Arecsmall}). The bounds in the literature are $47$, $55$, $63$,
$72$ and $81$ for $9\le k\le13$ \cite[Theorem~1.1]{Woo2016} and $89$, $97$, $105$, $113$, $121$, $129$ and $137$ for
$14\le k\le20$ \cite[Theorem~1.3]{BW2023}. In a recent preprint Davidson \cite[Table~1]{Dav2026} obtains $G(8)\le38$
and the bounds $44$, $51$, $57$, $64$, $70$, $77$, $83$, $90$, $97$, $104$, $110$ and $117$ for $9\le k\le20$; thus
his bound is smaller for $k=9$, the two agree for $k=10$, $11$ and $13$, and ours are smaller by $1$ to $4$ for $k=12$
and $14\le k\le20$. For $k=7$ and $k=8$ the method gives $G(7)\le33$ and $G(8)\le39$, which does not improve on the
bounds $31$ and $39$ of \cite{Woo2016}. With classical Weyl sums on the minor arcs one obtains $G(8)\le37$,
$G(9)\le44$ and $G(10)\le50$, and, with a new table of permissible exponents, the bound $G(13)\le69$ (Appendix~\ref{s:appC}), and Appendix~\ref{s:appSmall} lowers these four bounds to $33$, $39$,
$44$ and $62$. For $37\le k\le5000$ the new bounds are smaller than the numbers
$G^\sharp(k)$ of Proposition~\ref{prop:moderate} by at least $46$, and by $2.19$ to $17.95$ per cent; for example,
we obtain $G(37)\le224$, $G(50)\le307$, $G(100)\le615$ and $G(1000)\le6186$, in place of $273$, $353$, $680$ and
$6389$ (see Table~\ref{tab:Arec}); Appendix~\ref{s:appE} lowers all four bounds further, to $223$, $306$, $613$ and
$6169$
(Proposition~\ref{prop:Enum}; see also the second table of \S\ref{ss:results}).

\begin{theorem}\label{thm:Aalmost}
\textup{(i)} Let $k\ge6$ be a natural number that is not a power of $2$. Then one has
$G^+(k)<\frac12C_0^\star k-0.16\sqrt k$. Moreover
\[
G^+(k)\le\tfrac12C_0^\star k-0.4928\,\sqrt k+\tfrac76\log k+7\qquad(k\ge5000).
\]

\textup{(ii)} One has
\begin{gather*}
G^+(7)\le17,\quad G^+(9)\le23,\quad G^+(10)\le26,\quad G^+(11)\le29,\\
G^+(12)\le32,\quad G^+(13)\le35,\quad G^+(14)\le38,\quad G^+(15)\le41,\\
G^+(17)\le48,\quad G^+(18)\le51,\quad G^+(19)\le54,\quad G^+(20)\le57,
\end{gather*}
and $G^+(k)\le\ell^\flat(k)$ for $21\le k\le36$ with $k\ne32$, where the numbers $\ell^\flat(k)$ are those of
Table~\textup{\ref{tab:Arec}}.
\end{theorem}

Thus the upper limit of $G^+(k)/k$ over the numbers $k$ that are not powers of $2$ is at most
$\frac12C_0^\star=3.1112\ldots$, and Theorem~\ref{thm:almost}(i) is best possible already. In part~(ii) the
numbers $\ell^\flat(k)$ lie between $61$ and $109$. The bounds for $G^+(k)$ that are recorded in
\cite[Theorem~9.1]{BW2023} are $45$, $49$, $57$, $61$, $65$ and $69$ for $k=14$, $15$, $17$, $18$, $19$ and $20$
(Table~3 there), and $\lceil\frac12k(\log k+4.20032)\rceil$ for the other $k$ in part~(ii); this is $22$, $29$, $33$,
$37$, $41$ and $44$ for $k=7$ and $9\le k\le13$, and it lies between $77$ and $141$ for $21\le k\le36$. So part~(ii)
improves on these bounds by $5$ to $12$ when $k\le20$, and by $16$ to $32$ when $21\le k\le36$. For $k\le13$ the
comparison with the tables of \cite{VW2000} is more telling. Let $\tau'_k$ be the exponent of Weyl type that is
printed below the table for $k$ in \cite{VW2000}. The numbers $\min_s\bigl(s+\lfloor\Delta_s/(2\tau'_k)\rfloor+1\bigr)$,
formed with these tables, agree with the entries of \cite[Table~3]{BW2023} for $14\le k\le20$, and they are
$17$, $25$, $29$, $33$, $37$ and $41$ for $k=7$ and $9\le k\le13$. Thus for $k=7$ part~(ii) gives nothing new, and for
$9\le k\le20$ it improves on these numbers by $2$ to $12$. Davidson \cite[Theorem~1.2 and Table~1]{Dav2026} proves
results of the same kind, with power savings in the exceptional sets, for sums of $23$, $26$, $29$, $33$, $36$, $39$,
$42$, $49$, $52$, $56$ and $59$ powers when $k=9$, \dots, $15$ and $17$, \dots, $20$; part~(ii) has the same numbers
for $k\le11$, and numbers smaller by $1$ or $2$ for $12\le k\le20$. With classical Weyl sums on the minor arcs one
obtains $G^+(7)\le16$, $G^+(9)\le22$ and $G^+(10)\le25$, and the number $\ell=19$ for $k=8$ (Appendix~\ref{s:appC});
Appendix~\ref{s:appSmall} lowers these to $15$, $21$
and $24$, and to $\ell=18$ (Theorem~\ref{thm:Gmain}).

When $k$ is a power of $2$, the integers $\ell$ that are admissible in Theorem~\ref{thm:almostexplicit}(ii) become
smaller as well (Theorem~\ref{thm:Arec}(ii)). For $k=8$, $16$ and $32$ one may take $\ell=20$, $44$ and $96$; here
\cite[Theorem~9.2]{BW2023} has $53$ and $123$ for $k=16$ and $k=32$, and Davidson \cite[Table~1]{Dav2026} has $20$
and $46$ for $k=8$ and $k=16$, for a related set of residue classes. For $k=64$, $128$, $256$, $512$, $1024$, $2048$
and $4096$ the numbers $228$, $427$, $831$, $1646$, $3271$, $6515$ and $12996$ of \S\ref{ss:large} can be replaced by
$197$, $394$, $789$, $1581$, $3168$, $6344$ and $12700$. For instance, almost all natural numbers $n\equiv
j\pmod{256}$ with $1\le j\le197$ are sums of $197$ sixty-fourth powers.

\begin{theorem}\label{thm:Amv}
The conclusions of Theorem~\textup{\ref{thm:mv}} hold with $s_1:=C_0^\star k-0.54\sqrt k$ for every $k\ge6$, and with
$s_1:=C_0^\star k-\sqrt k$ for $471\le k\le5000$.
\end{theorem}

\begin{theorem}\label{thm:Afrac}
Let $k\ge37$, and let $\alpha$ be a real number. Then, whenever $N$ is sufficiently large in terms of $k$, one has
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.7336\,k-1.51\sqrt k)} .
\]
If $k\ge699$, this holds with $10.7336\,k-1.97\sqrt k$ in place of $10.7336\,k-1.51\sqrt k$, and if $k\ge5000$, with
$10.7336\,k-2.37\sqrt k+\frac73\log k+8.2$. Moreover, the minimum is smaller than $N^{-1/(10.8k)}$ for every $k\ge37$.
\end{theorem}

For $37\le k\le5000$ the proof of Theorem~\ref{thm:Afrac} rests on the numbers $B^\natural(k)$ and
$\Theta^\natural(k)$ of \S\ref{ss:Afrac} (Proposition~\ref{prop:Afrac}(i)), which are computed in floating point
arithmetic with directed rounding. The logarithm of the floating point library is allowed an error of four units
in the last place there, and at every argument that occurs its error is in fact below $0.61$ units, as a comparison
with correctly rounded logarithms shows (\S\ref{ss:Averif}).

Here $10.7336$ is a rounded-up value of $C_0^\star+\frac12\cdot9.027901=10.73357\ldots$. The exponents are larger
than the one of \cite{BW2025} that is displayed in \S\ref{ss:results} for every $k\ge37$
(for $k\le5000$ by Proposition~\ref{prop:Afrac}(i), and for larger $k$ because $10.7336<\log k+8.02113$); for
example, when $k=100$ and $k=1000$ we obtain the exponents $1/1058$ and
$1/10669$, in place of the exponents $1/1104$ and $1/10851$ that were mentioned after Theorem~\ref{thm:frac} (see
Table~\ref{tab:Afrac}). For large $k$ the exponent is about $84$ per cent of the one in the unlocalised bound of
\cite{Woo1993}. With the exponents of Appendix~\ref{s:appE} the constant $10.7336$ becomes $10.6437$
(Theorem~\ref{thm:Eall}(iii)), and with those of Appendix~\ref{s:appLim} it becomes $10.6330$ for every $k\ge37$
(Theorem~\ref{thm:Dfrac}(ii)).

Table~\ref{tab:Asources} shows on which results of this appendix the five theorems rest in each range of $k$. Up to
$k=5000$ the bounds for $G(k)$, for $G^+(k)$ and for the mean value come from the recursion of \S\ref{ss:Arec},
evaluated numerically; beyond, they come from the potential of Theorem~\ref{thm:Aexplicit} and an explicit
estimate, which is weaker (at $k=5000$ the two give $G(k)\le31014$ and $G(k)\le31060$). The result on fractional
parts rests on Theorem~\ref{thm:Aexplicit} throughout, for the reason explained at the beginning of
\S\ref{ss:Afrac}.

\begin{table}[ht]
\caption{The sources of the bounds in Theorems~\ref{thm:Amain}--\ref{thm:Afrac}.}\label{tab:Asources}
\begin{tabular}{@{}l@{\hspace{0.8em}}l@{\hspace{0.8em}}l@{\hspace{0.8em}}l@{}}
\toprule
bound for & range of $k$ & potential & evaluation\\
\midrule
$G(k)$ & $k\le5$ & & \eqref{eq:BW}\\
$G(k)$, $G^+(k)$ & $7\le k\le20$ & Theorem~\ref{thm:Arec}, with \cite{VW2000} & Proposition~\ref{prop:Arecsmall}\\
$G$, $G^+$, mean value & $6\le k\le5000$ & Theorem~\ref{thm:Arec} & Proposition~\ref{prop:Arec}\\
 & $k\ge5000$ & Theorem~\ref{thm:Aexplicit} & Proposition~\ref{prop:Alarge}\\
fractional parts & $37\le k\le5000$ & Theorem~\ref{thm:Aexplicit} & Proposition~\ref{prop:Afrac}(i)\\
 & $k\ge5000$ & Theorem~\ref{thm:Aexplicit} & Proposition~\ref{prop:Afrac}(ii)\\
\bottomrule
\end{tabular}
\end{table}

These theorems realise two improvements that were anticipated in \S\ref{ss:limits}. In (1) there, it was observed
that a bound for the number $\mathcal{N}$ of Lemma~\ref{lem:mv} that is as small as the pigeonhole principle allows
would lead to the constant $6.23$. The new estimate goes part of this way: the count of the pairs of translates
extends the saving $X^{-1/(D(D+1))}$ from $U\le D-\frac1D$ to $U\le D$, and this gives the constant $6.2821$. The
exponent pairs, the prime multipliers and the cancellation in the count of the pairs, which were not considered in
\S\ref{ss:limits}, lower it further to $C_0^\star$, which is smaller than the constant $6.23$ that was mentioned
there: with the last two of these devices the saving exceeds $1/(D(D+1))$, or persists beyond $U=D$.
In (4) the
term of order $\sqrt k$ in Theorem~\ref{thm:main} was traced to the rounding losses of Lemma~\ref{lem:saving} for
steps of size about $\sqrt k$. These losses are now of smaller order, and the term becomes negative
(Proposition~\ref{prop:Alarge}); steps larger than $\sqrt k$, which are available as well, improve it further
(Remark~\ref{rem:Asecond}). The exact length of the steps was not considered in \S\ref{ss:limits}; it accounts for
the term $-\log(z_k/\tau_k)$ in Theorem~\ref{thm:Aexplicit} below, and the recursion of \S\ref{ss:Arec} goes
further in the same direction.
\subsection{The estimate}\label{ss:Aestimate}
Let $k$, $J$, $X$, $m$, $\vartheta$, $q$, $U$, $e_p$, $a$ and $\mathcal{S}$ be as in \S\ref{s:exp}. Let $D$ be an
integer with $2\le D\le k-1$, and put
\begin{gather*}
u:=k-D,\qquad s_p:=\max\{1,\lceil e_p/(D+1)\rceil\},\qquad A:=\prod_{p\mid m}p^{s_p},\\
q_r:=\prod_{p\mid m}p^{\max\{e_p-rs_p,\,0\}}\quad(r=D-1,\,D).
\end{gather*}
Thus $1\le u<u+1\le k-1$, with $u=1$ when $D=k-1$, and $s_p$, $A$ and $q_D$ are the numbers that occur in the proof
of Lemma~\ref{lem:mv}.
One has $e_p/(D+1)\le s_p\le(e_p+D)/(D+1)$ when $e_p\ge1$, and $s_p=1$ when $e_p=0$. Hence
\begin{equation}\label{eq:Asizes}
\begin{gathered}
q^{\frac1{D+1}}\le A\le q^{\frac1{D+1}}m,\qquad q^{\frac1{D+1}}m^{-D}\le q_D\le q^{\frac1{D+1}},\qquad
q_{D-1}\ge q^{\frac2{D+1}}m^{1-D},\\
q_D\mid A,\qquad q_D\mid q_{D-1},\qquad q_{D-1}\le q_D^2\,m^{D}.
\end{gathered}
\end{equation}
For the last inequality note that if $e_p\ge Ds_p$ then $v_p(q_{D-1})-2v_p(q_D)=(D+1)s_p-e_p\le D$, and that
otherwise $v_p(q_D)=0$ and $v_p(q_{D-1})<s_p<D$; here $s_p<D$ because $s_p=1$ when $e_p=0$, and
$(D+1)s_p\le e_p+D<Ds_p+D$ when $e_p\ge1$.

\begin{lemma}[classes]\label{lem:Aclasses}
Let $p>k$ be a prime. The reduced residue classes modulo $p$ can be partitioned into fewer than $6k^5$ sets on each
of which the maps $x\mapsto x^i$ with $i\in\{u,\,u+1,\,2u-1,\,3u-1\}$ are injective, and also the map
$x\mapsto x^{u-1}$ if $u\ge2$.
\end{lemma}
\begin{proof}
Let $E:=u(u+1)(2u-1)(3u-1)\max\{u-1,1\}$, so that $E<6k^5$, and let $\Gamma$ be the group of the residues $\omega$
modulo $p$ with $\omega^{E}=1$; it has at most $E$ elements. Let $\mathcal{X}$ be a set of representatives of the
cosets of $\Gamma$ in $(\mathbb{Z}/p\mathbb{Z})^\times$. The sets $\omega\mathcal{X}$ with $\omega\in\Gamma$ form a
partition of $(\mathbb{Z}/p\mathbb{Z})^\times$. If $x,x'\in\omega\mathcal{X}$ and $x^i=x'^i$ for one of the exponents
$i$ in question, then $x'/x\in\Gamma$, because $i$ divides $E$, so that $x/\omega$ and $x'/\omega$ are elements of
$\mathcal{X}$ in the same coset of $\Gamma$, whence $x=x'$.
\end{proof}

We fix such a partition for every prime $p\mid m$; it depends on $u=k-D$. Two integers coprime to $m$, positive or
negative, are called \emph{equivalent} if for every $p\mid m$ their residues modulo $p$ lie in the same set of the
partition. There are at most $(6k^5)^J$ classes of equivalent integers. (The exponents $u$ and $u+1$ are used in
Lemmas~\ref{lem:Aval} and~\ref{lem:Apairs}, the others in Lemma~\ref{lem:Acancel}.)

\begin{lemma}[valuations]\label{lem:Aval}
If $n$ and $n'$ are equivalent, then for every prime $p\mid m$ one has
$v_p(n^u-n'^u)=v_p(n^{u+1}-n'^{u+1})=v_p(n-n')$.
\end{lemma}
\begin{proof}
Let $i\in\{u,u+1\}$. If $p\nmid n-n'$, then $n^i\not\equiv n'^i\pmod p$ by the choice of the partition, and all
three valuations are $0$. If $p\mid n-n'$, then $n^i-n'^i=(n-n')\sum_{l<i}n^{l}n'^{\,i-1-l}$, and the sum is congruent
to $i\,n^{i-1}$ modulo $p$, which is not divisible by $p$ because $p\nmid n$ and $i\le k<p$.
\end{proof}

\begin{lemma}[pairs]\label{lem:Apairs}
Let $\mathcal{V}$ be a set of integers coprime to $m$ that are pairwise equivalent, and suppose that $\mathcal{V}$ is
contained in a set of $L$ consecutive integers.
Let $r_1\mid r_2$ be natural numbers all of whose prime factors divide $m$ (the case $r_1=1$ is included), let $b_1$
and $b_2$ be integers with $(b_1,r_1)=(b_2,r_2)=1$, and let $\delta_1,\delta_2>0$. Then the number of pairs
$(n,n')\in\mathcal{V}^2$ with
\begin{equation}\label{eq:Acond}
\Bigl\|\frac{b_1(n^u-n'^u)}{r_1}\Bigr\|\le\delta_1\qquad\text{and}\qquad
\Bigl\|\frac{b_2(n^{u+1}-n'^{u+1})}{r_2}\Bigr\|\le\delta_2
\end{equation}
is at most
\[
L+\mathcal{N}_1(\delta_2)+2\delta_1\Bigl(r_1L+(r_1+L)\,\mathcal{N}_1(2\delta_2)\Bigr),\quad\text{where}\quad
\mathcal{N}_1(\delta):=\frac{2L^2}{r_2}+4k^Jd(r_2)\,\delta\Bigl(\frac{Lr_2}{r_1^2}+\frac{L^2}{r_1}\Bigr)
\]
and $d(r_2)$ is the number of divisors of $r_2$. If $\delta_1r_1<1$, the number of these pairs is at most
$L+\mathcal{N}_1(\delta_2)$. The elements of $\mathcal{V}$ may be negative, and the bounds increase with $L$.
\end{lemma}
\begin{proof}
The hypothesis $r_1\mid r_2$ is used only to see that the number $c$ below is a multiple of $r_1$, and the
equivalence of the elements of $\mathcal{V}$ only through Lemma~\ref{lem:Aval}. There are at most $L$ pairs with
$n=n'$. Next we count, for a given $\delta>0$, the pairs with $n\ne n'$ and
$r_1\mid n-n'$ that satisfy the second condition in \eqref{eq:Acond} with $\delta$ in place of $\delta_2$; let
$\mathcal{N}_1^*(\delta)$ be their number. Put $h:=n'-n$, so that $0<|h|<L$, and $c:=(h,r_2)$, a multiple of $r_1$.
If $c=r_2$, there are at most $2L/r_2$ possibilities for $h$ and at most $L$ for $n$. Let $c\ne r_2$, and put
$r':=r_2/c>1$. The polynomial
\[
f_h(t):=\frac{(t+h)^{u+1}-t^{u+1}}{c}
\]
has integer coefficients, its degree is $u$, its leading coefficient is $(u+1)h/c$, and one has
$b_2(n'^{u+1}-n^{u+1})/r_2=b_2f_h(n)/r'$. Let $p\mid r'$. Then $v_p(h)=v_p(c)$, so that the leading coefficient of
$f_h$ is not divisible by $p$; moreover, by Lemma~\ref{lem:Aval}, neither $f_h(n)$ nor
$f_h'(n)=(u+1)\bigl((n+h)^u-n^u\bigr)/c$ is divisible by $p$ when $n$ and $n+h$ are equivalent. Hence
$b_2f_h(n)\equiv l\pmod{r'}$ for an integer $l$ with $0<|l|\le\delta r'$, which leaves at most $2\delta r'$ values
of $l$. For each of them the integers $n$ in question lie in at most $u^J$ residue classes modulo $r'$: for each
prime power $p^{b}$ dividing $r'$ exactly, the congruence $b_2f_h(t)\equiv l\pmod p$ has at most $u$ solutions, and
by Hensel's lemma a solution modulo $p^b$ at which $f_h'$ is not divisible by $p$ is determined by its residue
modulo $p$. A residue class modulo $r'$ contains at most $1+L/r'$ elements of $\mathcal{V}$. For a given $c$ there
are at most $2L/c$ numbers $h$, and $c\ge r_1$. Therefore
\[
\mathcal{N}_1^*(\delta)\le\frac{2L^2}{r_2}+\sum_{c}\frac{2L}{c}\cdot2u^J\delta\,(r'+L)\le\mathcal{N}_1(\delta).
\]

Now consider the pairs counted in the lemma with $r_1\nmid n-n'$. Let $r$ be the residue of $b_1(n'^u-n^u)$ modulo
$r_1$ of least absolute value. Then $|r|\le\delta_1r_1$ by \eqref{eq:Acond}, and $r\ne0$ by Lemma~\ref{lem:Aval}; so
there are at most $2\delta_1r_1$ possibilities for $r$, and there are none if $\delta_1r_1<1$. For given $n$ and
$r$ let $\mathcal{R}(n,r)$ be the set of the numbers $n'$ that occur. If $n_1',n_2'\in\mathcal{R}(n,r)$ are distinct, then $n_1'^u\equiv n_2'^u\pmod{r_1}$,
hence $r_1\mid n_1'-n_2'$ by Lemma~\ref{lem:Aval}, and
$\|b_2(n_1'^{u+1}-n_2'^{u+1})/r_2\|\le2\delta_2$; so the pair $(n_1',n_2')$ is counted by
$\mathcal{N}_1^*(2\delta_2)$. Conversely, for given $n_1'$ and $r$ the congruence $b_1(n_1'^u-n^u)\equiv r\pmod{r_1}$
determines $n$ modulo $r_1$, again by Lemma~\ref{lem:Aval}, so that at most $2\delta_1r_1(1+L/r_1)$ pairs $(n,r)$
have $n_1'\in\mathcal{R}(n,r)$. Since $N\le1+N(N-1)$ for every integer $N\ge0$, we conclude that
\[
\sum_{(n,r)}\#\mathcal{R}(n,r)\le2\delta_1r_1L+\sum_{(n,r)}\#\mathcal{R}(n,r)\bigl(\#\mathcal{R}(n,r)-1\bigr)\le
2\delta_1r_1L+2\delta_1(r_1+L)\,\mathcal{N}_1^*(2\delta_2).
\]
The lemma follows on adding the three contributions.
\end{proof}

\begin{lemma}[mean value with two coefficients]\label{lem:Amv}
Let $A\le X$, and put $Y:=\lfloor X/A\rfloor$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon}\biggl(\frac1X+\Bigl(1+\frac{X}{Y^D}\Bigr)\Bigl(\frac1{q_{D-1}}+
\frac{q_{D-1}}{Y^{D-1}Xq_D^2}+\frac1{Y^{D-1}q_D}\Bigr)+\frac{q_D}{Y^DX}\biggr)^{\frac1{D(D+1)}} .
\]
The implied constant is at most $c(k,\varepsilon)^J$, where $c(k,\varepsilon)$ depends on $k$ and $\varepsilon$ only.
\end{lemma}
\begin{proof}
Every prime factor of $m$ divides $A$, so that $(n+Ay,m)=(n,m)$ for all integers $n$ and $y$. Counting the pairs
$(n,y)$ with $0\le y<Y$ and $1\le n+Ay\le X$ in two ways, we find that
\[
Y\,\mathcal{S}=\sum_{\substack{-AY<n\le X\\(n,m)=1}}\ \sum_{y\in\mathcal{K}_n}e\Bigl(\frac{a(n+Ay)^k}{q}\Bigr),
\]
where $\mathcal{K}_n$ is a set of consecutive integers in $[0,Y)$. Here $n$ may be negative (the value $n=0$ does
not occur, since $(0,m)=m>1$); Lemmas~\ref{lem:Aval} and~\ref{lem:Apairs} do not require that the integers be
positive. As in the proof of Lemma~\ref{lem:mv}, the inner sum is the sum of $e\bigl(\sum_{i\le D}\alpha_i(n)y^i\bigr)$ over
$y\in\mathcal{K}_n$, where $\alpha_i(n):=\frac aq\binom kiA^in^{k-i}$ for all integers $n$, and it is at most
$2g^*(\boldsymbol\alpha(n))$ in modulus; here $\boldsymbol\alpha(n):=(\alpha_1(n),\dots,\alpha_D(n))$, and $g_t$ and
$g^*$ are defined as in that proof, with the same number $Y=\lfloor X/A\rfloor$. Let $w:=\frac12D(D+1)$. The integers $n$ in the outer sum fall into at most $(6k^5)^J$ sets
$\mathcal{V}$ of pairwise equivalent integers, each contained in an interval with at most $2X$ integers, and by
H\"older's inequality
\begin{equation}\label{eq:Ahol}
Y\,|\mathcal{S}|\le2\sum_{\mathcal{V}}(2X)^{1-1/w}\Bigl(\sum_{n\in\mathcal{V}}g^*(\boldsymbol\alpha(n))^{w}
\Bigr)^{1/w}.
\end{equation}
Let $\mathcal{Q}:=\prod_{i\le D}[-Y^{-i},Y^{-i}]$, a box of volume $2^DY^{-w}$. As in the proof of Lemma~\ref{lem:mv}, we have $g^*(\boldsymbol\alpha)\le(1+2\pi D)\,g^*(\boldsymbol\beta)$ for
$\boldsymbol\beta\in\boldsymbol\alpha+\mathcal{Q}$. Averaging over $\boldsymbol\beta$ and using the periodicity of
$g^*$, and then Cauchy's inequality, we obtain
\[
\sum_{n\in\mathcal{V}}g^*(\boldsymbol\alpha(n))^{w}\ll Y^{w}\int_{\mathbb{T}^D}g^*(\boldsymbol\beta)^{w}\,
\nu(\boldsymbol\beta)\,\mathrm{d}\boldsymbol\beta\le Y^w
\Bigl(\int_{\mathbb{T}^D}g^*(\boldsymbol\beta)^{2w}\,\mathrm{d}\boldsymbol\beta\Bigr)^{1/2}
\Bigl(\int_{\mathbb{T}^D}\nu(\boldsymbol\beta)^2\,\mathrm{d}\boldsymbol\beta\Bigr)^{1/2},
\]
where $\nu(\boldsymbol\beta)$ is the number of pairs $(n,\mathbf l)\in\mathcal{V}\times\mathbb{Z}^D$ with
$\boldsymbol\beta+\mathbf l\in\boldsymbol\alpha(n)+\mathcal{Q}$. The first integral on the right is
$\ll Y^{w+\varepsilon}$. Indeed, the argument in the proof of Lemma~\ref{lem:mv}, which does not depend on the
degree, bounds it by $(\log2Y)^{2w}$ times the mean value of $|g_Y|^{2w}$ over $\mathbb{T}^D$, and the latter is
$\ll Y^{w+\varepsilon}$ by Vinogradov's mean value theorem at the critical exponent $2w=D(D+1)$; this is classical
for $D=2$, it is due to Wooley \cite{Woo2016b} for $D=3$ and to Bourgain, Demeter and Guth \cite{BDG2016} for
$D\ge4$, and \cite{Woo2019} covers all degrees. For the second integral, note that
\[
\int_{\mathbb{T}^D}\nu(\boldsymbol\beta)^2\,\mathrm{d}\boldsymbol\beta=\sum_{n,n'\in\mathcal{V}}\ \sum_{\mathbf d\in
\mathbb{Z}^D}\operatorname{vol}\Bigl(\bigl(\boldsymbol\alpha(n)+\mathcal{Q}\bigr)\cap\bigl(\boldsymbol\alpha(n')+
\mathcal{Q}+\mathbf d\bigr)\Bigr).
\]
The intersection is empty unless $\boldsymbol\alpha(n)-\boldsymbol\alpha(n')\in\mathbf d+2\mathcal{Q}$, which for
given $n$ and $n'$ leaves at most $5^D$ values of $\mathbf d$, and none unless $\|\alpha_i(n)-\alpha_i(n')\|\le2Y^{-i}$
for $1\le i\le D$. So the second integral is at most $5^D\operatorname{vol}(\mathcal{Q})\,\mathcal{M}$, where
$\mathcal{M}$ is the number of pairs $(n,n')\in\mathcal{V}^2$ with this property. Hence the left hand side is
$\ll Y^{w+\varepsilon}\mathcal{M}^{1/2}$, and by \eqref{eq:Ahol}
\[
\mathcal{S}\ll X^{1+\varepsilon}\max_{\mathcal{V}}\bigl(\mathcal{M}/X^2\bigr)^{1/(2w)}.
\]
In $\mathcal{M}$ we keep the conditions for $i=D$ and $i=D-1$ only. As $p\nmid a\binom ki$ for $p\mid m$, the
numbers $\frac aq\binom kDA^D$ and $\frac aq\binom k{D-1}A^{D-1}$ are, in lowest terms, fractions $b_1/q_D$ and
$b_2/q_{D-1}$ with $(b_1,q_D)=(b_2,q_{D-1})=1$; thus $\alpha_D(n)=b_1n^{u}/q_D$ and $\alpha_{D-1}(n)=b_2n^{u+1}/q_{D-1}$.
So Lemma~\ref{lem:Apairs}
applies with $r_1=q_D$, $r_2=q_{D-1}$, $\delta_1=2Y^{-D}$ and $\delta_2=2Y^{1-D}$, and since its bound increases
with $L$, we may take $L=2X$. Let $\mathcal{B}$ denote the sum of the three terms in the inner bracket in the
lemma, and put $C_1':=4k^J(k+1)^J$. As $d(q_{D-1})\le(k+1)^J$, one finds that
$\mathcal{N}_1(\delta_2)\le8C_1'X^2\mathcal{B}$ and $\mathcal{N}_1(2\delta_2)\le16C_1'X^2\mathcal{B}$. Since
$q_D\le A\le X$, it follows that
\[
\frac{\mathcal{M}}{X^2}\le\frac2X+8C_1'\mathcal{B}+\frac{8q_D}{Y^DX}+\frac{192\,C_1'X}{Y^D}\,\mathcal{B}\le
192\,C_1'\biggl(\frac1X+\Bigl(1+\frac X{Y^D}\Bigr)\mathcal{B}+\frac{q_D}{Y^DX}\biggr),
\]
which proves the lemma.
\end{proof}

\begin{corollary}\label{cor:Amv}
Let $2\le D\le k-1$ and $U/(D+1)+\vartheta<1$, and put
\begin{align*}
E_1&:=\tfrac{2U}{D+1}-(D-1)\vartheta, & E_2&:=D-1-\tfrac{(D-2)U}{D+1}-(2D-1)\vartheta,\\
E_3&:=(2D-2)\bigl(1-\tfrac{U}{D+1}\bigr)-(3D-1)\vartheta, & E_4&:=D+1-U-D\vartheta .
\end{align*}
Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon-\varrho^\star},\qquad\text{where}\quad\varrho^\star:=\frac{1}{D(D+1)}
\min\{1,E_1,E_2,E_3,E_4\}.
\]
The implied constant is at most $c(k,\varepsilon)^J$, where $c(k,\varepsilon)$ depends on $k$ and $\varepsilon$ only.
\end{corollary}
\begin{proof}
If the minimum is not positive, there is nothing to prove. Write $U_1:=U/(D+1)$. By \eqref{eq:Asizes} we have
\[
A\le X^{U_1+\vartheta}<X,\qquad X^{U_1-D\vartheta}\le q_D\le X^{U_1},\qquad q_{D-1}\ge X^{2U_1-(D-1)\vartheta},\qquad
\frac{q_{D-1}}{q_D^2}\le X^{D\vartheta},
\]
so that $Y\ge X/(2A)\ge\frac12X^{1-U_1-\vartheta}$. On multiplying out, the expression in
large brackets in Lemma~\ref{lem:Amv} consists of $1/X$ and the seven terms
\[
\frac1{q_{D-1}},\quad\frac{q_{D-1}}{Y^{D-1}Xq_D^2},\quad\frac1{Y^{D-1}q_D},\quad\frac{X}{Y^{D}q_{D-1}},\quad
\frac{q_{D-1}}{Y^{2D-1}q_D^2},\quad\frac{X}{Y^{2D-1}q_D},\quad\frac{q_D}{Y^DX},
\]
which are $\ll X^{-E}$ with $E$ equal to $E_1$, $E_2+1-U_1$, $E_2$, $E_2$, $E_3+1-U_1$, $E_3$ and $E_4$,
respectively; the powers of $2$ that come from the lower bound for $Y$ are at most $2^{2k}$, and they are absorbed
in the implied constants.
\end{proof}

When $\vartheta=0$ and $D\ge3$, the minimum in Corollary~\ref{cor:Amv} equals $\min\{1,\frac{2U}{D+1},D+1-U\}$ for
$U\le D+1$. So the saving is $1/(D(D+1))$ for $\frac12(D+1)\le U\le D$; this is the limit of the method, as the term
$1/X$ in Lemma~\ref{lem:Amv} shows, which comes from the pairs with $n=n'$. For $D=2$ and $\vartheta=0$ the saving is
$\min\{1,\frac23U,\frac23(3-U)\}/6\le\frac19(3-U)$, less than the saving $\frac16(3-U)$ of Lemma~\ref{lem:vdc}(ii)
with $j=1$, and we shall use the corollary for $D\ge3$ only. For $D=3$ the mean value
theorem that enters is the cubic case of the main conjecture, which was proved in \cite{Woo2016b} (see also
\cite{Woo2019}).

\emph{Prime multipliers.} In the range $\frac12(D+1)\le U\le D$ Corollary~\ref{cor:Amv} saves $1/(D(D+1))$, and the
term $1/X$ of Lemma~\ref{lem:Amv}, which comes from the pairs with $n=n'$, shows that the argument cannot give more.
Davidson \cite[\S4]{Dav2026b} has observed that this barrier can be lowered by shifting with multiples $Aby$ of $A$,
where $b$ runs over the primes of an interval $[B,2B)$: the diagonal then consists of the pairs of centres with the
same multiplier, and for two different multipliers the last two coefficient conditions are so rigid that few pairs
survive. The last condition determines $n'$ modulo $q_D$ as a multiple $cn$ with $c^u=(b/b')^D$, and the
penultimate one becomes a condition on the single number $H=(bn'-b'n)/d$, because $n$ lies close to a stationary point
of the phase. We give the argument in our setting. The numbers $H$ are counted by the following lemma.

\begin{lemma}[power residues]\label{lem:Aresidues}
Let $s>1$ be a natural number all of whose prime factors exceed $k$, let $2\le l\le k$, let $v$ be an integer with
$(v,s)=1$, let $0<\Delta\le\frac12$, and let $\mathcal{I}$ be a set of $L$ consecutive integers. Then the number of
$t\in\mathcal{I}$ with $(t,s)=1$ and $\|vt^l/s^2\|\le\Delta$ is at most
\[
6k^{\omega(s)}\Delta L+4k^{\omega(s)}d(s^2)\,s\log^2(2s^2).
\]
\end{lemma}
\begin{proof}
Put $N:=s^2$. If $\Delta N<1$, the condition says that $vt^l\equiv0\pmod N$, which is impossible for $(t,s)=1$; so
let $\Delta N\ge1$, and let $\mathcal{T}$ be the set of the residues $r$ modulo $N$ with $\|r/N\|\le\Delta$, so that
$\#\mathcal{T}\le2\Delta N+1\le3\Delta N$. For $p\mid s$ the congruence $vt^l\equiv r\pmod p$ has at most $l$ solutions
when $p\nmid r$, all of them simple, as $p>k\ge l$; so by Hensel's lemma the congruence $vt^l\equiv r\pmod N$ has at
most $l^{\omega(s)}$ solutions when $(r,s)=1$, and none with $(t,s)=1$ otherwise. Split $\mathcal{I}$ into
$\lfloor L/N\rfloor$ blocks of $N$ consecutive integers and a remainder $\mathcal{I}'$ of $L'<N$ integers. Each block
contributes at most $3l^{\omega(s)}\Delta N$, and together they contribute at most $3k^{\omega(s)}\Delta L$.

For the remainder we put $c_h:=N^{-1}\sum_{r\in\mathcal{T}}e(-hr/N)$ for $h$ modulo $N$; then
$|c_0|\le3\Delta$, and $|c_h|\le1/(2N\|h/N\|)$ if $h\not\equiv0$. The count over $\mathcal{I}'$ is
\[
\sum_{h\bmod N}c_h\sum_{\substack{t\in\mathcal{I}'\\(t,s)=1}}e\Bigl(\frac{hvt^l}N\Bigr),
\]
and the term $h=0$ contributes at most $3\Delta L$. For $h\not\equiv0$ we complete the inner sum:
\[
\sum_{\substack{t\in\mathcal{I}'\\(t,s)=1}}e\Bigl(\frac{hvt^l}N\Bigr)=\frac1N\sum_{g\bmod N}
\Bigl(\sum_{t\in\mathcal{I}'}e\Bigl(-\frac{gt}N\Bigr)\Bigr)K(h,g),\qquad K(h,g):=\sum_{\substack{x\bmod N\\(x,s)=1}}
e\Bigl(\frac{hvx^l+gx}N\Bigr).
\]
We show that $|K(h,g)|\le l^{\omega(s)}s\,(h,N)^{1/2}$. By the Chinese remainder theorem $K(h,g)$ is the product over
the prime powers $p^f\parallel s$ of sums
$K_p=\sum_{x\bmod p^{2f},\,p\nmid x}e((Hx^l+Gx)/p^{2f})$, where $H=hvh_p$ and $G=gh_p$ with a unit $h_p$ modulo $p^{2f}$; so
$v_p(H)=v_p(h)=:\gamma$. If $\gamma\ge2f$, then $|K_p|\le p^{2f}=p^f(h,p^{2f})^{1/2}$. Otherwise the
substitution $x\mapsto x+p^{2f-\gamma}z$ changes the phase by $Gz/p^{\gamma}$ modulo $1$, so that $K_p=0$ unless
$p^\gamma\mid G$; and if $p^\gamma\mid G$, then $K_p$ is $p^\gamma$ times a sum of the type of Lemma~\ref{lem:local}
modulo $p^{2f-\gamma}$, with the polynomial $(H/p^\gamma)t^l$ and $\ell=G/p^\gamma$, whence
$|K_p|\le p^\gamma\,l\,p^{f-\gamma/2}=l\,p^f(h,p^{2f})^{1/2}$. Multiplying gives the claim. Since
$\sum_{t\in\mathcal{I}'}e(-gt/N)$ has modulus at most $\min\{N,1/(2\|g/N\|)\}$, the average over $g$ is at most
$2\log(2N)$ times $l^{\omega(s)}s(h,N)^{1/2}$, and
\[
\sum_{1\le|h|\le N/2}\frac{(h,N)^{1/2}}{2|h|}\le\sum_{g\mid N}g^{-1/2}\sum_{1\le h'\le N}\frac1{h'}\le d(N)\log(2N)\cdot2 .
\]
Hence the terms with $h\not\equiv0$ contribute at most $4k^{\omega(s)}d(N)s\log^2(2N)$, and the lemma follows.
\end{proof}

\begin{lemma}[prime multipliers]\label{lem:Amult}
Let $3\le D\le k-1$, let $u$, $A$, $q_D$ and $q_{D-1}$ be as above, let $B\ge2$ and $Y:=\lfloor X/(2AB)\rfloor$, and
suppose that $X\ge4AB$, $4q_D<Y^D$ and $B\le q_D\le X/B$. Let $\mathcal{P}$ be the set of the primes in $[B,2B)$ that
do not divide $m$, and suppose that $\#\mathcal{P}\ge B/(4\log2B)$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon}\biggl(\frac1{BX}+\frac{q_{D-1}}{Y^{D-1}q_D^3}+\frac1B\Bigl(\frac1{q_{D-1}}+
\frac{q_{D-1}}{Y^{D-1}Xq_D^2}+\frac1{Y^{D-1}q_D}\Bigr)\biggr)^{\frac1{D(D+1)}}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}
By the prime number theorem there is an absolute constant $B_0$ such that the hypothesis on $\#\mathcal{P}$ holds
whenever $B\ge B_0$ and $J\le B/(4\log2B)$.
\begin{proof}
Every prime factor of $m$ divides $A$, and the elements of $\mathcal{P}$ do not divide $m$; hence
$(n+Aby,m)=(n,m)$ for $b\in\mathcal{P}$. We count the triples $(b,n,y)$ with $b\in\mathcal{P}$ and $0\le y<Y$ for which $1\le n+Aby\le X$ in two ways and find that
\[
Y\,\#\mathcal{P}\,\mathcal{S}=\sum_{b\in\mathcal{P}}\ \sum_{\substack{-2ABY<n\le X\\(n,m)=1}}\ \sum_{y\in\mathcal{K}_{n,b}}
e\Bigl(\frac{a(n+Aby)^k}{q}\Bigr),
\]
where $\mathcal{K}_{n,b}$ is a set of consecutive integers in $[0,Y)$; here $|n|\le X$, since $2ABY\le X$. As in the
proof of Lemma~\ref{lem:Amv}, the inner sum is the sum of $e\bigl(\sum_{i\le D}\alpha_i(n,b)y^i\bigr)$ over
$\mathcal{K}_{n,b}$, with $\alpha_i(n,b):=\frac aq\binom kiA^ib^in^{k-i}$, and $\alpha_D(n,b)=b_1b^Dn^u/q_D$ and $\alpha_{D-1}(n,b)=b_2b^{D-1}n^{u+1}/q_{D-1}$, with $b_1$ and $b_2$ as there; note that $b$
is coprime to $q$. The argument of that proof, applied to the at most $2X\#\mathcal{P}$ centres $(n,b)$ with $n$ in a set
$\mathcal{V}$ of pairwise equivalent integers and $b\in\mathcal{P}$, gives
\[
\mathcal{S}\ll X^{1+\varepsilon}\max_{\mathcal{V}}\Bigl(\frac{\mathcal{M}}{(X\#\mathcal{P})^2}\Bigr)^{\frac1{D(D+1)}},
\]
where $\mathcal{M}=\sum_{b,b'\in\mathcal{P}}\mathcal{M}(b,b')$, and $\mathcal{M}(b,b')$ is the number of pairs
$(n,n')\in\mathcal{V}^2$ with $\|\alpha_i(n,b)-\alpha_i(n',b')\|\le2Y^{-i}$ for $i=D$ and $i=D-1$.

Since $2Y^{-D}<1/q_D$, the condition for $i=D$ says that
\begin{equation}\label{eq:Amult1}
b^Dn^u\equiv b'^Dn'^u\pmod{q_D}.
\end{equation}
Moreover $q_D^2\mid q_{D-1}$: if $e_p\ge Ds_p$, then $v_p(q_{D-1})-2v_p(q_D)=(D+1)s_p-e_p\ge0$, and otherwise
$v_p(q_D)=0$. So, with $\delta:=2Y^{1-D}q_{D-1}/q_D^2$, the condition for $i=D-1$ implies that
\begin{equation}\label{eq:Amult2}
\bigl\|b_2F/q_D^2\bigr\|\le\delta,\qquad F:=b^{D-1}n^{u+1}-b'^{D-1}n'^{u+1}.
\end{equation}

\emph{Equal multipliers.} Let $\mathcal{B}$ be the sum of the three terms in the inner bracket of the lemma. As
$4Y^{-D}q_D<1$, Lemma~\ref{lem:Apairs}, applied as in the proof of Lemma~\ref{lem:Amv} with $b_1b^D$ and $b_2b^{D-1}$
in place of $b_1$ and $b_2$, with $\delta_1=4Y^{-D}$, $\delta_2=4Y^{1-D}$ and $L=2X$, and in the form for
$\delta_1r_1<1$, shows that at most $c_1^JX^2(1/X+\mathcal{B})$ pairs $(n,n')\in\mathcal{V}^2$ satisfy
$\|\alpha_i(n,b)-\alpha_i(n',b)\|\le4Y^{-i}$ for $i=D,D-1$; here and below $c_1,c_2,\dots$ depend on $k$ and
$\varepsilon$ only. In particular $\mathcal{M}(b,b)\le c_1^JX^2(1/X+\mathcal{B})$. For arbitrary $b,b'$ divide each
of the two circles into $\lfloor Y^i/2\rfloor$ arcs of equal length, which lies between $2Y^{-i}$ and $4Y^{-i}$, and
let $N_b(Q)$ be the number of $n\in\mathcal{V}$ with $(\alpha_D(n,b),\alpha_{D-1}(n,b))\in Q$, for each of the
resulting boxes $Q$. A pair counted in $\mathcal{M}(b,b')$ has its two points in the same or in adjacent boxes, so by
Cauchy's inequality
\[
\mathcal{M}(b,b')\le9\Bigl(\sum_QN_b(Q)^2\Bigr)^{1/2}\Bigl(\sum_QN_{b'}(Q)^2\Bigr)^{1/2}\le9c_1^JX^2\Bigl(\frac1X+
\mathcal{B}\Bigr).
\]

\emph{Different multipliers.} Let $b\ne b'$, and fix a pair $(n,n')$ counted in $\mathcal{M}(b,b')$. For $p\mid q_D$
let $p^f\parallel q_D$. The congruence $x^u\equiv(b/b')^D\pmod p$ has at most $u$ solutions, all simple since $p>k$,
and each lifts to a unique root $c_p\in\mathbb{Z}_p$ of $c_p^u=(b/b')^D$. By \eqref{eq:Amult1}, we have $n'\equiv c_pn\pmod{p^f}$
for one of these roots; so the pair determines a tuple $\mathbf c=(c_p)_{p\mid q_D}$, chosen from at most $u^J$ tuples.
Put $j_p:=\min\{v_p(bc_p-b'),f\}$, $d:=\prod_pp^{j_p}$ and $s:=q_D/d$. As $bn'-b'n\equiv(bc_p-b')n\pmod{p^f}$, we have
$d\mid bn'-b'n$; put $H:=(bn'-b'n)/d$. Let $p\mid s$, so that $j:=j_p<f$. Then $p\nmid H$, and
$n\equiv x_*\pmod{p^{f-j}}$ with $x_*:=dH/(bc_p-b')$, a unit of $\mathbb{Z}_p$. Consider
\[
F(x):=b^{D-1}x^{u+1}-b'^{D-1}\Bigl(\frac{b'x+dH}b\Bigr)^{u+1}\in\mathbb{Z}_p[x],
\]
so that $F=F(n)$. One has $(b'x_*+dH)/b=c_px_*$, and with $c_p^u=(b/b')^D$ one finds
\[
F(x_*)=-\frac{b^{D-1}}{b'}(bc_p-b')\,x_*^{u+1},\qquad F'(x_*)=0,
\]
while for $\ell\ge2$ the $\ell$-th Taylor coefficient of $F$ at $x_*$ is
$\binom{u+1}\ell b^{D-1}x_*^{u+1-\ell}\bigl(1-(b'/(bc_p))^{\ell-1}\bigr)$, which is divisible by $p^j$, because
$b'/(bc_p)\equiv1\pmod{p^j}$. As $n-x_*$ is divisible by $p^{f-j}$, it follows that $F(n)\equiv F(x_*)\pmod{p^{2f-j}}$,
that is,
\[
\frac{F(n)}d\equiv K_pH^{u+1}\pmod{p^{2(f-j)}},\qquad K_p:=-\frac{b^{D-1}}{b'}\Bigl(\frac d{bc_p-b'}\Bigr)^u\in
\mathbb{Z}_p^\times.
\]
If $p\nmid s$, then $p^f\mid bc_p-b'$, and
\[
F(n)\equiv n^{u+1}(b^{D-1}-b'^{D-1}c_p^{u+1})=-\frac{b^{D-1}}{b'}\,(bc_p-b')\,n^{u+1}\equiv0\pmod{p^f},
\]
while $p^f\parallel d$. Hence $d\mid F(n)$, and there is an integer $K$ coprime to $s$,
which depends only on $b$, $b'$ and $\mathbf c$, with $F(n)/d\equiv KH^{u+1}\pmod{s^2}$. As $q_D^2=d^2s^2$, the inequality \eqref{eq:Amult2} gives
\begin{equation}\label{eq:Amult3}
\bigl\|b_2KH^{u+1}/s^2\bigr\|\le d\delta .
\end{equation}

Suppose that $d<B$, so that $s>1$. Since $|n|,|n'|\le X$, the number $H$ lies in an interval of length $8BX/d$, it is
coprime to $s$, and it satisfies \eqref{eq:Amult3}; by Lemma~\ref{lem:Aresidues} with $l=u+1$ (or trivially, if
$d\delta>\frac12$) there are at most $c_2^JX^\varepsilon(BX\delta+s)$ such $H$. Given $H$, the number $n$ is
determined modulo $s$, as $n\equiv x_*\pmod{p^{f-j_p}}$ for $p\mid s$, and modulo $b$, by $b'n\equiv-dH\pmod b$; so it
lies in a residue class modulo $bs$, which leaves at most $1+2X/(Bs)$ possibilities, and then
$n'=(b'n+dH)/b$. As $Bs\le Bq_D\le X$, the number of pairs with given $b$, $b'$ and $\mathbf c$ is therefore at most
$c_2^JX^\varepsilon(BX\delta+s)(1+2X/(Bs))\le c_3^JX^\varepsilon(X/B+X^2d\delta/q_D)$.

Finally, the congruence $bc_p\equiv b'\pmod{p^{j_p}}$ gives $b^uc_p^u\equiv b'^u$, that is, the congruence $b^k\equiv b'^k\pmod{p^{j_p}}$; so
$d\mid b^k-b'^k$. For given $b$ and $d\mid q_D$ the congruence $x^k\equiv b^k\pmod d$ has at most $k^{\omega(d)}$
solutions modulo $d$, so that at most $k^J(B/d+1)$ primes $b'\in\mathcal{P}$ can occur with this $d$. If $d<B$ we use
the bound just proved, for each of the at most $u^J$ tuples $\mathbf c$; if $d\ge B$ we use the bound for
$\mathcal{M}(b,b')$. Summing over $d\mid q_D$, and using $\sum_{d\mid q_D}1/d\le2^J$ and $d(q_D)\le(k+1)^J$, we obtain
for each $b\in\mathcal{P}$
\[
\sum_{b'\in\mathcal{P}}\mathcal{M}(b,b')\le c_4^JX^\varepsilon\Bigl(X+\frac{BX^2\delta}{q_D}+X^2\mathcal{B}\Bigr).
\]
Summing over $b$ and using $\#\mathcal{P}\ge B/(4\log2B)$, we find that
\[
\frac{\mathcal{M}}{(X\#\mathcal{P})^2}\le c_5^JX^{2\varepsilon}\Bigl(\frac1{BX}+\frac\delta{q_D}+\frac{\mathcal{B}}B\Bigr),
\]
and the lemma follows, as $\delta/q_D=2q_{D-1}/(Y^{D-1}q_D^3)$.
\end{proof}

\begin{corollary}\label{cor:Amult}
Let $3\le D\le k-1$ and $\beta_D^*:=\min\{\frac{D-U}D-\vartheta,\,\frac U{D+1}-D\vartheta\}$, let $\varepsilon>0$ and
$\varepsilon\le\beta\le\beta_D^*-\varepsilon$, and suppose that $J\le X^{\varepsilon/2}$. Put $U_1:=U/(D+1)$ and
\begin{align*}
G_1&:=(D-1)(1-U_1-\beta)+U_1-(3D-1)\vartheta, & G_2&:=2U_1+\beta-(D-1)\vartheta,\\
G_3&:=1+\beta+(D-1)(1-U_1-\beta)-(2D-1)\vartheta .
\end{align*}
Then $\mathcal{S}\ll X^{1+2\varepsilon-\varrho_\beta}$ with $\varrho_\beta:=\min\{1+\beta,G_1,G_2,G_3\}/(D(D+1))$. The
implied constant is at most $c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
Let $B:=X^\beta$. By \eqref{eq:Asizes} we have
\[
A\le X^{U_1+\vartheta},\qquad X^{U_1-D\vartheta}\le q_D\le X^{U_1},\qquad q_{D-1}\ge X^{2U_1-(D-1)\vartheta},\qquad
\frac{q_{D-1}}{q_D^2}\le X^{D\vartheta}.
\] As $\beta\le\beta_D^*-\varepsilon$, one has
$D(1-U_1-\vartheta-\beta)\ge U_1+D\varepsilon$ and $\beta\le U_1-D\vartheta-\varepsilon$; hence, for
$X\ge X_0(k,\varepsilon)$, we have $X\ge4AB$, $Y\ge X/(4AB)$, $4q_D<Y^D$ and $B\le q_D\le X/B$, and, as
$J\le X^{\varepsilon/2}\le X^\beta/(4\log2X^\beta)$, the hypothesis on $\#\mathcal{P}$ holds. For smaller $X$ the
assertion is trivial. Lemma~\ref{lem:Amult} applies, and its five terms are $\ll X^{-E}$ with $E$ equal to $1+\beta$,
$G_1$, $G_2$, $G_3$ and $G_1+\beta+D\vartheta\ge G_1$, respectively.
\end{proof}

For $\vartheta=0$ and $\frac12(D+1)\le U\le D$ one has $G_2\ge1+\beta$ and $G_3\ge1+\beta$, and $\min\{1+\beta,G_1\}$
is largest for $\beta=\frac{D-2}D(1-U_1)$; so the saving tends to
\begin{equation}\label{eq:Amultlim}
\omega_D(U):=\frac{1+\beta_D(U)}{D(D+1)},\qquad\beta_D(U):=\min\Bigl\{\frac{D-U}D,\ \frac{D-2}D\Bigl(1-\frac U{D+1}
\Bigr)\Bigr\},
\end{equation}
which exceeds $1/(D(D+1))$ for $U<D$. These are the numbers of \cite[(M)]{Dav2026b}.

\emph{Differencing with shift moduli that divide the modulus.} In Lemma~\ref{lem:vdc}(ii) every shift modulus $A_i$
is divisible by every prime factor of $m$, so that the shifts preserve the condition $(n,m)=1$; this is what costs the
factor $X^{\vartheta/2}$ there. Davidson \cite[Lemma~3.2]{Dav2026} has observed that one may use instead shift moduli
that divide the modulus of the phase and are divisible by its radical, built up one prime factor at a time, so that
they exceed a prescribed size by at most one prime factor; the condition $(n,p)=1$ at the primes $p\mid m$ that do not
divide the shift moduli is carried along as a bounded number of excluded residue classes. We give the argument in our
setting. For an integer $j\ge0$ and real numbers $u$ and $\vartheta'\ge0$ let $\mathfrak{s}_j(u,\vartheta')$ denote
the largest number $s\ge0$ with
\begin{equation}\label{eq:Agreedy}
2^{j+1}s\le1,\qquad j\vartheta'+2^{j+1}s\le u\le j+2-(2^{j+2}-2)s,\qquad\text{and}\qquad2^js\le1-\vartheta'\ \text{ if }
j\ge1,
\end{equation}
and put $\mathfrak{s}_j(u,\vartheta'):=0$ if there is no such number. Explicitly, the number $\mathfrak{s}_j(u,\vartheta')$ is the larger of $0$ and the least of the numbers $(u-j\vartheta')/2^{j+1}$, $(j+2-u)/(2^{j+2}-2)$, $2^{-j-1}$ and, if $j\ge1$, the number $(1-\vartheta')/2^j$. Thus $\mathfrak{s}_0(u,\vartheta')=\max\{0,\min\{\frac12u,1-\frac12u\}\}$; and if $j\ge1$ and $\vartheta\le\frac12$, and if $j+2^{-j}\le U\le j+2$, then $\mathfrak{s}_j(U,\vartheta)$ equals the number
$\varrho=(j+2-U)/(2^{j+2}-2)$ of Lemma~\ref{lem:vdc}(ii), whereas that lemma saves only $\varrho-\frac12\vartheta$.

\begin{lemma}[differencing with divisors of the modulus]\label{lem:Agreedy}
Let $0<\omega\le1$, suppose that $m\le X$ and that every prime factor of $m$ is at most $X^\omega$, and let
$1\le j\le k-2$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1-\mathfrak{s}_j(U,\vartheta)+\omega+\varepsilon} .
\]
The implied constant is at most $c(k,\varepsilon)^J$, where $c(k,\varepsilon)$ depends on $k$ and $\varepsilon$ only.
\end{lemma}
\begin{proof}
In this proof the constants implied by the symbol $\ll$ are of the form $c^J$ with $c$ depending on $k$ and
$\varepsilon$ only; note that $\log(2r'm)\le(k+2)\log X\ll X^{\varepsilon/2}$ for every divisor $r'$ of $m^k$, since
$m\le X$. The number $\vartheta=\log m/\log X$ does not change in the course of the proof.

\emph{A class of sums.} Let $2\le v\le k$. We consider sums
\[
\mathcal{F}=\sum_{n\in\mathcal{I}}\mathbf 1_{\mathcal{Z}}(n)\,e\Bigl(\frac{bf(n)}{r}\Bigr),
\]
where $\mathcal{I}$ is a set of at most $X$ consecutive integers, the modulus $r$ is a divisor of $m^k$ (possibly $r=1$), the number $b$ is an integer coprime to $r$, the polynomial $f\in\mathbb{Z}[t]$ has coefficients that agree modulo $p$ with those of $c_pt^v$,
for some integer $c_p$ with $p\nmid c_p$, for every prime $p\mid r$, and $\mathbf 1_{\mathcal{Z}}(n)$ is $1$ if
$n\bmod p\notin\mathcal{Z}_p$ for every prime $p\mid m$ and $0$ otherwise; here $\mathcal{Z}_p$ is a set of residue
classes modulo $p$ that contains $0$. We say that $\mathcal{F}$ has degree $v$, and we put
$u(\mathcal{F}):=\log r/\log X$ and $z(\mathcal{F}):=\max_{p\mid m}\#\mathcal{Z}_p$. For instance, the sum $\mathcal{S}$ has degree $k$, with $r=q$, $f=t^k$ and $\mathcal{Z}_p=\{0\}$, so that $u(\mathcal{S})=U$ and $z(\mathcal{S})=1$.

\emph{Completion.} If $\mathcal{F}$ has degree $v$ and $z(\mathcal{F})\le2^k$, then
\begin{equation}\label{eq:Acompl}
\mathcal{F}\ll Xr^{-1/2}+r^{1/2}\log(2rm) .
\end{equation}
This is proved as Lemma~\ref{lem:compl}, with two changes in the local sums. At a prime $p\mid r$, with $e=v_p(r)$,
the sum in Lemma~\ref{lem:local} is now taken over the residues $n$ modulo $p^e$ with $n\bmod p\notin\mathcal{Z}_p$. For
$e=1$ this changes it by at most $\#\mathcal{Z}_p\le2^k$, so that it is at most $(d-1+2^k)p^{1/2}$ in modulus. For
$e\ge2$ the proof of Lemma~\ref{lem:local}
writes it as a sum over residues $y$ modulo $p^{\lfloor e/2\rfloor}$ with $p\nmid y$, each term of which is $0$ or at
most $p^{e/2}$ in modulus, at most $d-1$ terms being different from $0$; the condition $y\bmod p\notin\mathcal{Z}_p$
removes some of the terms, and the bound $(d-1)p^{e/2}$ remains valid. At a prime $p\mid m$ with $p\nmid r$ the
Ramanujan sum becomes $\sum_{n\bmod p,\,n\notin\mathcal{Z}_p}e(\ell'n/p)$, which equals $p-\#\mathcal{Z}_p$ if
$p\mid\ell'$ and $-\sum_{x\in\mathcal{Z}_p}e(\ell'x/p)$ otherwise, so that it is at most $2^k(\ell',p)$ in modulus.
The rest of the proof is unchanged, apart from the constants.

\emph{Differencing.} Let $\mathcal{F}$ be a sum of degree $v\ge3$, and let $B$ be a natural number with
$\operatorname{rad}(r)\mid B\mid r$ and $B\le X$. Put $H:=\lfloor X/B\rfloor$, so that $H\ge1$ and $2X/H\le4B$. By
\eqref{eq:WvdC}, applied with $A=B$ and $Y=H$ after a translation of the index of summation, we have
\begin{equation}\label{eq:Adiff}
|\mathcal{F}|^2\le4B\Bigl(X+\sum_{0<|h|<H}|\mathcal{F}_h|\Bigr),
\end{equation}
where
\[
\mathcal{F}_h:=\sum_{\substack{n\in\mathcal{I}\\n+hB\in\mathcal{I}}}\mathbf 1_{\mathcal{Z}}(n+hB)\,
\mathbf 1_{\mathcal{Z}}(n)\,e\Bigl(\frac{b\bigl(f(n+hB)-f(n)\bigr)}{r}\Bigr).
\]
By Taylor's formula $f(t+hB)-f(t)=hB\,g_h(t)$, where $g_h:=\sum_{i\ge1}(f^{(i)}/i!)\,(hB)^{i-1}\in\mathbb{Z}[t]$. Put
$r_0:=r/B$ and $r_h:=r_0/(r_0,h)$. Then $b(f(n+hB)-f(n))/r=b_hg_h(n)/r_h$, where $b_h:=bh/(r_0,h)$ is coprime to
$r_h$. Every prime $p\mid r_h$ divides $B$, because $\operatorname{rad}(r)\mid B$; so the coefficients of $g_h$ agree
modulo $p$ with those of $f'$, and thus with those of $vc_pt^{v-1}$, and $p\nmid vc_p$ because $v\le k<p$. Moreover
$\mathbf 1_{\mathcal{Z}}(n+hB)\mathbf 1_{\mathcal{Z}}(n)=1$ if and only if
$n\bmod p\notin\mathcal{Z}_p\cup(\mathcal{Z}_p-hB)$ for every $p\mid m$. Hence $\mathcal{F}_h$ is a sum of degree
$v-1$ with the modulus $r_h$, one has $z(\mathcal{F}_h)\le2z(\mathcal{F})$, and
\[
u(\mathcal{F}_h)=u(\mathcal{F})-\frac{\log B}{\log X}-\frac{\log(r_0,h)}{\log X} .
\]
Since $(r_0,h)=\sum_{d\mid(r_0,h)}\varphi(d)$, one has $\sum_{0<|h|<H}(r_0,h)\le2H\,d(r_0)\le2H(k+1)^J$.

\emph{Greedy moduli.} Let $r\mid m^k$, and let $\beta$ be a real number with $\vartheta\le\beta\le\log r/\log X$. Then
there is a number $B$ with $\operatorname{rad}(r)\mid B\mid r$ and $X^\beta\le B<X^{\beta+\omega}$. Indeed, we start
with $B=\operatorname{rad}(r)$, which is at most $m\le X^\beta$, and as long as $B<X^\beta$ we replace $B$ by $pB$,
where $p$ is a prime factor of $r/B$; such a prime exists, as $B<X^\beta\le r$. Each step multiplies $B$ by a prime
factor of $m$, which is at most $X^\omega$, and the process ends with $X^\beta\le B<X^{\beta+\omega}$.

\emph{The induction.} The function $u\mapsto\mathfrak{s}_i(u,\vartheta)$ is Lipschitz continuous with constant
$\frac12$, being formed by maxima and minima of linear functions with slopes of modulus at most $\frac12$. We show
by induction on $i$, for $0\le i\le k-2$, that
\begin{equation}\label{eq:Aind}
\mathcal{F}\ll X^{1-\mathfrak{s}_i(u(\mathcal{F}),\vartheta)+\omega+\varepsilon}
\end{equation}
for all sums $\mathcal{F}$ of degree $v\ge i+2$ with $z(\mathcal{F})\le2^{k-2-i}$, the implied constant depending on
$i$, $k$ and $\varepsilon$. For $i=j$ and $\mathcal{F}=\mathcal{S}$ this is the assertion of the lemma.

Let $i=0$ and $u:=u(\mathcal{F})$. If $u\le2$, then $Xr^{-1/2}=X^{1-u/2}$ and $r^{1/2}=X^{1-(1-u/2)}$, and
\eqref{eq:Aind} follows from \eqref{eq:Acompl}; if $u>2$, then $\mathfrak{s}_0(u,\vartheta)=0$, and \eqref{eq:Aind}
is trivial. Now let $1\le i\le k-2$, suppose that \eqref{eq:Aind} holds for $i-1$, and let $\mathcal{F}$ be a sum of
degree $v\ge i+2$ with $z(\mathcal{F})\le2^{k-2-i}$. Put $u:=u(\mathcal{F})$ and $\sigma:=\mathfrak{s}_i(u,\vartheta)$.
We may suppose that $\sigma>\omega$, since otherwise \eqref{eq:Aind} is trivial. We claim that there is a number
$\beta$ with
\begin{equation}\label{eq:Abeta}
\vartheta\le\beta\le1-2\sigma\qquad\text{and}\qquad\mathfrak{s}_{i-1}(u-\beta,\vartheta)\ge2\sigma .
\end{equation}
By \eqref{eq:Agreedy}, and since $2^{i+1}\sigma\le1$ and $2^i\sigma\le1-\vartheta$ by the choice of $\sigma$, the
second inequality holds if
\[
u-(i+1)+(2^{i+2}-4)\sigma\le\beta\le u-(i-1)\vartheta-2^{i+1}\sigma .
\]
So it suffices to show that the larger of the numbers $\vartheta$ and $u-(i+1)+(2^{i+2}-4)\sigma$ does not exceed
the smaller of the numbers $1-2\sigma$ and $u-(i-1)\vartheta-2^{i+1}\sigma$. Here $\vartheta\le1-2\sigma$ follows from
$2^i\sigma\le1-\vartheta$; the inequality $\vartheta\le u-(i-1)\vartheta-2^{i+1}\sigma$ is equivalent to
$i\vartheta+2^{i+1}\sigma\le u$, and $u-(i+1)+(2^{i+2}-4)\sigma\le1-2\sigma$ to $u\le i+2-(2^{i+2}-2)\sigma$, and both
hold by \eqref{eq:Agreedy}. The last of the four inequalities reads
$(i-1)\vartheta+(3\cdot2^{i+1}-4)\sigma\le i+1$. As $\vartheta\le1-2^i\sigma$ and $2^{i+1}\sigma\le1$, its left hand
side is at most $i-1+((7-i)2^i-4)\sigma\le i-1+\max\{0,\frac12(7-i)-2^{1-i}\}$, and this is at most $i+1$ because
$i+2^{2-i}\ge3$. This proves the claim.

Let $\beta$ be as in \eqref{eq:Abeta}. As $\vartheta\le\beta\le u-(i-1)\vartheta-2^{i+1}\sigma\le u$, there is a
number $B$ with $\operatorname{rad}(r)\mid B\mid r$ and $X^\beta\le B<X^{\beta+\omega}$, and $B<X^{1-2\sigma+\omega}<X$
because $\sigma>\omega$. We apply \eqref{eq:Adiff}. Each sum $\mathcal{F}_h$ has degree $v-1\ge(i-1)+2$ and satisfies
$z(\mathcal{F}_h)\le2^{k-2-(i-1)}$, and $u(\mathcal{F}_h)$ differs from $u-\beta$ by less than
$\omega+\log(r_0,h)/\log X$. By the induction hypothesis and the Lipschitz continuity of
$\mathfrak{s}_{i-1}(\cdot,\vartheta)$, we have
\[
\mathcal{F}_h\ll X^{1-2\sigma+\frac32\omega+\varepsilon}\,(r_0,h)^{1/2}\le X^{1-2\sigma+\frac32\omega+\varepsilon}\,(r_0,h).
\]
Since $BH\le X$ and $\sum_{0<|h|<H}(r_0,h)\le2H(k+1)^J$, it follows from \eqref{eq:Adiff} that
\[
|\mathcal{F}|^2\ll BX+X^{2-2\sigma+\frac32\omega+\varepsilon}\le X^{2-2\sigma+\omega}+X^{2-2\sigma+\frac32\omega
+\varepsilon},
\]
which gives \eqref{eq:Aind} for $i$. There are at most $k-2$ steps, so that the implied constants have the asserted
form.
\end{proof}

\emph{Exponent pairs.} Davidson \cite[Proposition~3.3]{Dav2026} has transferred the method of exponent pairs to the
sums $\mathcal{S}$, by means of $p$-adic forms of the processes $A$ and $B$ of van der Corput; for a prime power
modulus such pairs are due to Mili\'cevi\'c \cite{Mil2016}. In his estimate the prime factors of $m$ cause a loss
$X^{(1+D)\vartheta}$, with $\frac12\le D<1$, and for $k\le200$ this outweighs the gain in the recursion of
\S\ref{ss:Arec}. We give a version in which the loss comes only from the primes $p\mid m$ for which $e_p$ is small
(Proposition~\ref{prop:Apairs}); when $q$ is close to $m^k$, as it is at the ends of the chains of
\S\ref{ss:Around}, there are few such primes.

For real numbers $\kappa$ and $\lambda$ put
\[
A(\kappa,\lambda):=\Bigl(\frac{\kappa}{2+2\kappa},\,\frac{\kappa+\lambda+1}{2+2\kappa}\Bigr),\qquad
B(\kappa,\lambda):=\bigl(\lambda-\tfrac12,\,\kappa+\tfrac12\bigr).
\]
For a word $w=w_1w_2\cdots w_r$ in the letters $A$ and $B$ let $(\kappa_w,\lambda_w)$ be the pair that is obtained
from $(\frac12,\frac12)$ by applying $w_r$, then $w_{r-1}$, and so on up to $w_1$; the empty word gives
$(\frac12,\frac12)$. Let $a(w)$ be the number of letters $A$ in $w$, put $E_w:=a(w)+2$, and let
$w^{(i)}:=w_{i+1}\cdots w_r$ for $0\le i\le r$. Let $\mathcal{W}$ be the set of the words of length $2\le r\le10$ that
contain the letter $B$, contain no two consecutive letters $B$, and end with $A$ but not with $BA$. The excluded words
give nothing new: one has $B(B(\kappa,\lambda))=(\kappa,\lambda)$ and $B(A(\frac12,\frac12))=A(\frac12,\frac12)=(\frac16,\frac23)$,
and the words $A\cdots A$ correspond to the numbers $\mathfrak{s}_j$ of \eqref{eq:Agreedy}. The set $\mathcal{W}$ has
$133$ elements, and their pairs are distinct. If $w\in\mathcal{W}$ has length $r$, then $0<\kappa_{w^{(i)}}<\frac12<
\lambda_{w^{(i)}}<1$ and $\kappa_{w^{(i)}}+\lambda_{w^{(i)}}<1$ for $0\le i<r$, as one sees by induction downwards
from $w^{(r-1)}=A$, whose pair is $(\frac16,\frac23)$.

For an integer $k\ge3$ and a word $w$ of length $r$ put $v_0:=k$ and, for $1\le i\le r$, let $v_i:=v_{i-1}-1$ if
$w_i=A$ and $v_i:=v_{i-1}/(v_{i-1}-1)$ if $w_i=B$. We call $w$ \emph{admissible for $k$} if none of the rational
numbers $v_0,\dots,v_r$ is $0$ or $1$. For $k\ge5$ a word $w\in\mathcal{W}$ is admissible for $k$ if and only if it
does not begin with $k-2$ letters $A$. Indeed, if $w$ begins with exactly $a$ letters $A$, then $v_i=k-i$ for $i\le a$,
and the letters $B$ and $A$ follow, so that $v_{a+2}=1/(k-a-1)$; if $a\le k-3$, then $0<v_{a+2}\le\frac12$, and the
maps $x\mapsto x-1$ and $x\mapsto x/(x-1)$ take the set $(-\infty,0)\cup(0,1)$ into itself; if $a=k-2$, then
$v_{a+2}=1$; and if $a\ge k-1$, then one of $v_0,\dots,v_a$ is $0$ or $1$. As no word of $\mathcal{W}$ begins with
eight letters $A$, all of them are admissible for $k\ge10$. For $w\in\mathcal{W}$ and an
index $i$ with $w_i=A$ let $a_i:=a(w^{(i)})$, and let $\Pi_i$ be the product of the numbers
$\kappa_{w^{(j)}}/(1-\lambda_{w^{(j)}})$ over the indices $j$ with $2\le j<i$ and $w_j=B$ (an empty product being
$1$). Put
\begin{equation}\label{eq:Acw}
c_w:=\max_i\frac{3+a_i}{\Pi_i},\quad\vartheta_w:=\frac12\quad\text{if }w_1=B;\qquad
c_w:=0,\quad\vartheta_w:=\min_i\frac{\Pi_i}{3+a_i}\quad\text{if }w_1=A,
\end{equation}
the maximum and the minimum being taken over the indices $i$ with $w_i=A$. Table~\ref{tab:Awords} lists these numbers
for the $43$ words of $\mathcal{W}$ that occur in the limit of the saving function (Lemma~\ref{lem:Alimit}).

\begin{table}[p]
\caption{The forty-three words of $\mathcal{W}$ that occur in \eqref{eq:Alimit}, their pairs, the numbers of
\eqref{eq:Acw}, and the interval of $U$ on which $1-\lambda_w-\kappa_w(U-1)$ is the value of the function
$\varsigma^\star$ of \eqref{eq:Alimit}.}\label{tab:Awords}
\footnotesize
\begin{tabular}{@{}lrrrrrc@{}}
\toprule
$w$ & $\kappa_w$ & $\lambda_w$ & $E_w$ & $c_w$ & $\vartheta_w$ & interval of $U$\\
\midrule
$BAAAAAAAAA$ & $1013/2046$ & $512/1023$ & $11$ & $11$ & $1/2$ & $[11/10,4609/4097]$\\
$BAAAAAAAA$ & $251/511$ & $256/511$ & $10$ & $10$ & $1/2$ & $[4609/4097,2049/1793]$\\
$BAAAAAAA$ & $247/510$ & $128/255$ & $9$ & $9$ & $1/2$ & $[2049/1793,237/205]$\\
$BAAAAAABAA$ & $67/140$ & $88/175$ & $10$ & $12$ & $1/2$ & $[237/205,641/545]$\\
$BAAAAAA$ & $60/127$ & $64/127$ & $8$ & $8$ & $1/2$ & $[641/545,513/433]$\\
$BAAAAABAA$ & $161/348$ & $44/87$ & $9$ & $12$ & $1/2$ & $[513/433,1605/1333]$\\
$BAAAAABAAA$ & $376/821$ & $416/821$ & $10$ & $20$ & $1/2$ & $[1605/1333,5847/4807]$\\
$BAAAABABAA$ & $181/408$ & $26/51$ & $9$ & $30$ & $1/2$ & $[5847/4807,165/133]$\\
$BAAAABAA$ & $75/172$ & $22/43$ & $8$ & $12$ & $1/2$ & $[165/133,669/533]$\\
$BAAAABAAA$ & $347/810$ & $208/405$ & $9$ & $20$ & $1/2$ & $[669/533,771/607]$\\
$BAAABABAAA$ & $181/440$ & $57/110$ & $9$ & $500/11$ & $1/2$ & $[771/607,9/7]$\\
$BAAABABAA$ & $81/200$ & $13/25$ & $8$ & $30$ & $1/2$ & $[9/7,67/51]$\\
$BAAABAA$ & $11/28$ & $11/21$ & $7$ & $12$ & $1/2$ & $[67/51,179/135]$\\
$BAAABAABAA$ & $97/251$ & $132/251$ & $9$ & $42$ & $1/2$ & $[179/135,96/71]$\\
$BAAABAAA$ & $75/197$ & $104/197$ & $8$ & $20$ & $1/2$ & $[96/71,307/225]$\\
$BAABABAAA$ & $75/212$ & $57/106$ & $8$ & $500/11$ & $1/2$ & $[307/225,71/51]$\\
$BAABABAA$ & $11/32$ & $13/24$ & $7$ & $30$ & $1/2$ & $[71/51,149/105]$\\
$BAABABABAA$ & $81/242$ & $6/11$ & $8$ & $165/2$ & $1/2$ & $[149/105,730/499]$\\
$BAABAABAAA$ & $347/1086$ & $100/181$ & $9$ & $720/11$ & $1/2$ & $[730/499,211/142]$\\
$BAABAABAA$ & $75/238$ & $66/119$ & $8$ & $42$ & $1/2$ & $[211/142,73/48]$\\
$BAABAAA$ & $19/62$ & $52/93$ & $7$ & $20$ & $1/2$ & $[73/48,63/41]$\\
$BAABAAABAA$ & $161/534$ & $50/89$ & $9$ & $54$ & $1/2$ & $[63/41,1466/947]$\\
$BABABAAA$ & $13/49$ & $57/98$ & $7$ & $500/11$ & $1/2$ & $[1466/947,74/47]$\\
$BABABAABAA$ & $33/128$ & $75/128$ & $8$ & $1302/13$ & $1/2$ & $[74/47,18/11]$\\
$BABABAA$ & $1/4$ & $13/22$ & $6$ & $30$ & $1/2$ & $[18/11,5/3]$\\
$BABABABAA$ & $13/55$ & $3/5$ & $7$ & $165/2$ & $1/2$ & $[5/3,155/89]$\\
$BABABABAAA$ & $57/248$ & $75/124$ & $8$ & $2875/22$ & $1/2$ & $[155/89,341/191]$\\
$BABAABAAA$ & $52/243$ & $50/81$ & $8$ & $720/11$ & $1/2$ & $[341/191,152/83]$\\
$BABAABAA$ & $11/53$ & $33/53$ & $7$ & $42$ & $1/2$ & $[152/83,77/41]$\\
$BABAABABAA$ & $26/129$ & $27/43$ & $8$ & $225/2$ & $1/2$ & $[77/41,1427/728]$\\
$BABAAABAAA$ & $13/68$ & $347/544$ & $9$ & $940/11$ & $1/2$ & $[1427/728,2]$\\
$ABAAABAAA$ & $75/544$ & $47/68$ & $9$ & $0$ & $11/940$ & $[2,457/225]$\\
$ABAABABAAA$ & $75/574$ & $401/574$ & $9$ & $0$ & $22/3875$ & $[457/225,211/102]$\\
$ABAABABAA$ & $11/86$ & $181/258$ & $8$ & $0$ & $2/225$ & $[211/102,77/36]$\\
$ABAABAA$ & $13/106$ & $75/106$ & $7$ & $0$ & $1/42$ & $[77/36,102/47]$\\
$ABAABAABAA$ & $75/626$ & $445/626$ & $9$ & $0$ & $13/1848$ & $[102/47,215/96]$\\
$ABAABAAA$ & $19/162$ & $347/486$ & $8$ & $0$ & $11/720$ & $[215/96,341/150]$\\
$ABABABAAA$ & $13/124$ & $181/248$ & $8$ & $0$ & $22/2875$ & $[341/150,155/66]$\\
$ABABABAA$ & $1/10$ & $81/110$ & $7$ & $0$ & $2/165$ & $[155/66,80/33]$\\
$ABABABABAA$ & $13/136$ & $101/136$ & $8$ & $0$ & $2/435$ & $[80/33,764/299]$\\
$ABABAABAAA$ & $26/295$ & $89/118$ & $9$ & $0$ & $209/33360$ & $[764/299,218/83]$\\
$ABABAABAA$ & $11/128$ & $97/128$ & $8$ & $0$ & $13/1302$ & $[218/83,74/27]$\\
$ABABAAA$ & $4/49$ & $75/98$ & $7$ & $0$ & $11/500$ & $[74/27,264/95]$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:Apairs}
Let $k\ge5$, and let $w\in\mathcal{W}$ be admissible for $k$. There is a number $p_1=p_1(k)$ such that the following
holds. In the situation of \S\ref{s:exp}, let $0<\omega<1/k$, and suppose that every prime factor of $m$ lies in
$(p_1,X^\omega]$, that $\vartheta\le\vartheta_w$ and that $U\ge1+c_w\vartheta$. Let $m_\flat$ be the product of the
primes $p\mid m$ with $1\le e_p<E_w$, and $\vartheta_\flat:=\log m_\flat/\log X$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1-\sigma+10\omega+\varepsilon},\qquad\sigma:=1-\lambda_w-\kappa_w(U-1)-\tfrac12\vartheta_\flat,
\]
with an implied constant at most $c(k,\varepsilon)^J$. Moreover $\vartheta_\flat\le\vartheta$, and
$\vartheta_\flat\le(k\vartheta-U)/(k-E_w+1)$ if $k\ge E_w$.
\end{proposition}

The last assertion holds because $U\log X$ is the sum of the numbers $e_p\log p$, where $e_p\le k$, so that
$U\le(E_w-1)\vartheta_\flat+k(\vartheta-\vartheta_\flat)$. In particular there is no loss when $q=m^k$. The numbers
$c_w$ and $\vartheta_w$ ensure that the sums to which the steps $A$ are applied are long enough for the shift moduli
of Lemma~\ref{lem:Agreedy} to leave the exponents $e_p\ge E_w$ large enough; the primes with $e_p<E_w$ are those that
may lose their whole exponent in the course of the steps.

\begin{proof}
Write $w=w_1\cdots w_r$, and put $(\kappa_i,\lambda_i):=(\kappa_{w^{(i)}},\lambda_{w^{(i)}})$ and $a_i:=a(w^{(i)})$ for
$0\le i\le r$, and let $v_0,\dots,v_r$ be as above. Define $s_0:=1$, and then $s_i:=s_{i-1}$ if $w_i=A$ and
$s_i:=s_{i-1}(v_{i-1}-1)$ if $w_i=B$; by induction $s_i$ and $s_iv_i$ are integers, and $s_i(v_i-1)\ne0$. Let $K\ge1$
be the largest of the numbers $|s_i|$ and $|s_i(v_i-1)|$, and let $N_i:=11-a(w)+a_i$, so that $N_i\ge2$, as
$a(w)\le9$. We choose $p_1\ge11$ so large that no prime $p>p_1$ divides the numerator or the denominator of one of the
numbers $v_i$ and $v_i-1$ ($0\le i\le r$); this is possible by admissibility. For such $p$ and $j\le11$ the binomial
coefficients $\binom{v_i}{j}$, $\binom{v_i-1}{j}$ and $\binom{1/(v_i-1)}{j}$ are $p$-adic integers. All implied
constants have the form $c(k,\varepsilon)^J$, and $\log$-factors are absorbed into the factor $X^{\varepsilon}$; note
that $m\le X^{1/2}$, as $\vartheta\le\vartheta_w\le\frac12$. For $y\in\mathbb{Z}_p$ and $e\ge0$ we write
$e(y/p^e)$ for $e(y'/p^e)$, where $y'$ is an integer with $y'\equiv y\pmod{p^e}$.

\emph{Types, and a local sum.} Let $p>p_1$ and $v\in\{v_0,\dots,v_r\}$, and let $2\le N\le11$. A power series
$\Phi(y_0+y)=\sum_{i\ge0}\alpha_iy^i$ with $y_0\in\mathbb{Z}$ and $\alpha_i\in\mathbb{Z}_p$, considered on the disk
$y_0+p\mathbb{Z}_p$, has \emph{type $v$ and order $N$, with constants $A,B\in\mathbb{Z}_p^\times$}, if
$\alpha_i\equiv AB^i\binom vi\pmod p$ for $2\le i\le N$. Expanding about another point $y_1$ of the disk does not
change the coefficients modulo $p$, since that of degree $i$ becomes $\sum_{l\ge i}\alpha_l\binom li(y_1-y_0)^{l-i}$;
the expansions have coefficients in $\mathbb{Z}_p$; and the residue of $\Phi(x)$ modulo $p^e$ depends only on $x$
modulo $p^e$. In particular $\Phi'\equiv\alpha_1\pmod p$ on the disk, and $\Phi(x)-\Phi(x')=(x-x')\Phi'(x)+
(x-x')^2\rho$ with $\rho\in\mathbb{Z}_p$.

\emph{Claim.} Let $\Phi$ be as above, let $e\ge2$, and for $\ell\in\mathbb{Z}_p$ put $S(\ell):=\sum
e((\Phi(x)-\ell x)/p^e)$, the sum over the residues $x$ modulo $p^e$ with $x\equiv y_0\pmod p$. Then $S(\ell)=0$
unless $\ell\equiv\alpha_1\pmod p$. If $\ell\equiv\alpha_1\pmod p$, the equation $\Phi'(x)=\ell$ has exactly one
solution $x_\ell\in y_0+p\mathbb{Z}_p$, and
\[
S(\ell)=p^{e/2}\,\mathfrak{g}\,e\bigl(\Phi^*(\ell)/p^e\bigr),\qquad\Phi^*(\ell):=\Phi(x_\ell)-\ell x_\ell,
\]
where $|\mathfrak{g}|=1$ and $\mathfrak{g}$ depends only on $p$, $e$ and $\alpha_2\bmod p$. The function $\Phi^*(\alpha_1+s)$ is a
power series in $s$ with coefficients in $\mathbb{Z}_p$, its coefficient of degree $1$ is $-y_0$, and on the disk
$\alpha_1+p\mathbb{Z}_p$ it has type $v/(v-1)$ and order $N$, with constants $(1-v)A$ and $1/(vAB)$.

Indeed, put $F(x):=\Phi(x)-\ell x$ and $u:=\lceil e/2\rceil$, and write $x=y+p^ut$ with $y$ modulo $p^u$ and $t$
modulo $p^{e-u}$. As $2u\ge e$, we have $F(x)\equiv F(y)+F'(y)p^ut\pmod{p^e}$, so that $S(\ell)$ is $p^{e-u}$ times
the sum of $e(F(y)/p^e)$ over the residues $y$ modulo $p^u$ in the disk with $F'(y)\equiv0\pmod{p^{e-u}}$. On the
disk $F'\equiv\alpha_1-\ell\pmod p$, and $F'(x)-F'(x')$ is $x-x'$ times a unit, because $F''\equiv2\alpha_2\equiv
AB^2v(v-1)\not\equiv0$. So there are no such $y$ if $\ell\not\equiv\alpha_1$; otherwise $F'$ has exactly one zero
$x_\ell$ in the disk, by Hensel's lemma, and the residues in question are those with $y\equiv x_\ell\pmod{p^{e-u}}$.
If $e=2u$, there is one such residue, and $F(x_\ell+p^uz)\equiv F(x_\ell)\pmod{p^e}$, as $F'(x_\ell)=0$. If $e=2u-1$,
the residues are $y=x_\ell+p^{u-1}z$ with $z$ modulo $p$, and $F(y)\equiv F(x_\ell)+\frac12F''(x_\ell)p^{e-1}z^2\pmod
{p^e}$, because $3(u-1)\ge e$; the sum over $z$ is a Gauss sum of modulus $\sqrt p$ that depends only on
$\frac12F''(x_\ell)\equiv\alpha_2\pmod p$, as $p$ is odd. This gives the formula for $S(\ell)$. Next, the series $\Phi'(y_0+t)-\alpha_1=\sum_{i\ge1}(i+1)\alpha_{i+1}t^i$ has the unit $2\alpha_2$ as its coefficient of degree $1$, so
that its compositional inverse $t(s)$ has coefficients in $\mathbb{Z}_p$, and $x_{\alpha_1+s}=y_0+t(s)$. Hence
$\Phi^*(\alpha_1+s)=\Phi(y_0+t(s))-(\alpha_1+s)(y_0+t(s))$ is a power series with coefficients in $\mathbb{Z}_p$, and
its derivative is $-y_0-t(s)$; so its coefficient of degree $i\ge1$ is $-t_{i-1}/i$, where $t(s)=\sum_{j\ge1}t_js^j$
and $t_0:=y_0$. Modulo $p$ and modulo $t^N$ we have $\Phi'(y_0+t)-\alpha_1\equiv ABv((1+Bt)^{v-1}-1)$, since
$(i+1)\binom v{i+1}=v\binom{v-1}i$. Therefore, modulo $p$ and $s^N$, one has $1+Bt(s)\equiv(1+\hat s)^{1/(v-1)}$ with
$\hat s:=s/(vAB)$, and integration of the derivative gives, modulo $p$ and $s^{N+1}$,
\[
\Phi^*(\alpha_1+s)\equiv\Phi^*(\alpha_1)-y_0s-\frac1B\int_0^s\bigl((1+\hat s)^{\frac1{v-1}}-1\bigr)\,\mathrm{d}s
=(1-v)A(1+\hat s)^{\frac v{v-1}}+c_0+c_1s
\]
for some $c_0,c_1\in\mathbb{Z}_p$; the divisions by $i\le N<p$ are harmless. This is the assertion about the type.

\emph{Systems.} A \emph{system} $\mathfrak{F}$ of type $v$ and order $N$ consists of a natural number $r>1$ with
$r\mid m^k$ and $\epsilon_p:=v_p(r)\ge2$ for every prime $p\mid r$; a real number $X'\ge1$ and a set $\mathcal{I}$ of
consecutive integers that is contained in an interval of length $X'$; a real number $\alpha$; and a finite set
$\mathcal{C}$ and, for $c\in\mathcal{C}$, a residue class $\kappa(c)$ modulo $M:=\operatorname{rad}(r)$ and, for each
prime $p\mid M$, a power series $\Phi_{p,c}$ of type $v$ and order $N$ on the disk $\kappa(c)+p\mathbb{Z}_p$. We call $r$ the modulus, the number $X'$ the length, and $\nu:=\log r/\log X'$ (if $X'>1$) the exponent of $\mathfrak{F}$. Its
members are the sums
\[
T_c:=\sum_{\substack{n\in\mathcal{I}\\ n\equiv\kappa(c)\bmod M}}e(\alpha n)\prod_{p\mid M}e\Bigl(\frac{\Phi_{p,c}(n)}
{p^{\epsilon_p}}\Bigr)\qquad(c\in\mathcal{C}),
\]
and we put $|\mathfrak{F}|:=\sum_{c\in\mathcal{C}}|T_c|$. The system is \emph{twisted} if $\alpha\notin\mathbb{Z}$.
Let $\delta_p(c)$ be the residue of $\Phi'_{p,c}$ modulo $p$ on the disk. The \emph{multiplicity} $\mu(\mathfrak{F})$
is the largest number of indices $c$ that have the same class $\kappa(c)$, or the same residues $\delta_p(c)$ for all
$p\mid M$. Thus $|\mathcal{C}|\le\mu(\mathfrak{F})M$, and $|\mathfrak{F}|\le\mu(\mathfrak{F})(X'+M)$ trivially.

(O1) \emph{Completion.} Let $\mu:=\mu(\mathfrak{F})$. Then $|\mathfrak{F}|\le\mu(4X'r^{-1/2}+2r^{1/2}\log(3r))$; and
if $\mathfrak{F}$ is not twisted and all the residues $\delta_p(c)$ are nonzero, then $|\mathfrak{F}|\le
2\mu r^{1/2}\log(3r)$. Indeed, the function $\psi_c(n):=\mathbf 1_{n\equiv\kappa(c)\bmod M}\prod_pe(\Phi_{p,c}(n)/
p^{\epsilon_p})$ has period $r$. Let $\bar u_p$ be the inverse of $r/p^{\epsilon_p}$ modulo $p^{\epsilon_p}$; then
$1/r\equiv\sum_p\bar u_p/p^{\epsilon_p}\pmod 1$, and the Chinese remainder theorem gives
$\widehat\psi_c(\ell):=r^{-1}\sum_{n\bmod r}\psi_c(n)e(-\ell n/r)=r^{-1}\prod_pS_{p,c}(\bar u_p\ell)$, where
$S_{p,c}$ is the sum of the claim for $\Phi_{p,c}$ and $e=\epsilon_p$. By the claim, we have $|\widehat\psi_c(\ell)|\le r^{-1/2}$, and $\widehat\psi_c(\ell)=0$ unless $\ell\equiv\kappa^*(c)\pmod M$, where $\kappa^*(c)$ is the class with
$\bar u_p\kappa^*(c)\equiv\delta_p(c)\pmod p$ for all $p\mid M$. Put $y:=-\alpha r$, and take for $\ell$ the integers
in $(y-\frac r2,y+\frac r2]$. Then $T_c=\sum_\ell\widehat\psi_c(\ell)G((\ell-y)/r)$, where $G(\zeta):=
\sum_{n\in\mathcal{I}}e(\zeta n)$ satisfies $|G(\zeta)|\le\min\{X'+1,1/(2|\zeta|)\}$ for $|\zeta|\le\frac12$. Every
$\ell$ belongs to at most $\mu$ indices $c$, so that
\[
|\mathfrak{F}|\le\mu r^{-1/2}\sum_\ell\min\Bigl\{X'+1,\frac r{2|\ell-y|}\Bigr\}\le\mu r^{-1/2}\bigl(2X'+2+r(1+\log
r)\bigr).
\]
If $\alpha\in\mathbb{Z}$, then $y\equiv0\pmod M$, while $\kappa^*(c)\not\equiv0$
modulo each $p\mid M$ when the residues $\delta_p(c)$ are nonzero; then $\ell\ne y$ in all nonzero terms, and the term
$2X'+2$ can be omitted.

(O2) \emph{Differencing.} Let $\mu:=\mu(\mathfrak{F})$, suppose that $M\le X'$, and let $B_0$ be a natural number with
$M\mid B_0\le X'$; put $H:=\lfloor X'/B_0\rfloor$. For $0<|h|<H$ let $T_{c,h}$ be the sum of
$\prod_pe\bigl((\Phi_{p,c}(n+hB_0)-\Phi_{p,c}(n))/p^{\epsilon_p}\bigr)$ over the integers $n\equiv\kappa(c)\pmod M$
with $n,n+hB_0\in\mathcal{I}$, and $V_h:=\sum_c|T_{c,h}|$. Then
\begin{equation}\label{eq:Adiffsys}
|\mathfrak{F}|^2\le3\mu\,\frac{X'}H\Bigl(2\mu X'+\sum_{0<|h|<H}V_h\Bigr).
\end{equation}
Indeed, let $\xi_n:=e(\alpha n)\psi_c(n)$ for $n\in\mathcal{I}$ and $\xi_n:=0$ otherwise. As in the proof of \eqref{eq:WvdC}, we have $H\sum_n\xi_n=\sum_n\sum_{0\le h<H}\xi_{n+hB_0}$, and as $M\mid B_0$ only the integers
$n\equiv\kappa(c)\pmod M$ in an interval of length $2X'$ occur on the right, at most $3X'/M$ in number. Cauchy's
inequality gives $|T_c|^2\le(3X'/(MH))\sum_{|h|<H}|\sum_n\xi_{n+hB_0}\overline{\xi_n}|$; the term $h=0$ is at most
$2X'/M$, and for $h\ne0$ the inner sum is $e(\alpha hB_0)T_{c,h}$. Now \eqref{eq:Adiffsys} follows by Cauchy's
inequality over $c$, as $|\mathcal{C}|\le\mu M$. Let $p\mid M$ and $j:=v_p(hB_0)\ge1$. If $j<\epsilon_p$, the factor of
$T_{c,h}$ that belongs to $p$ is $e(\Psi(n)/p^{\epsilon_p-j})$, where $\Psi(x):=(\Phi_{p,c}(x+hB_0)-\Phi_{p,c}(x))
p^{-j}$; expanding $(y+hB_0)^l$ one finds that $\Psi$ is a power series on the same disk, with coefficients in
$\mathbb{Z}_p$, whose coefficient of degree $i$ is congruent to $u(i+1)\alpha_{i+1}$ modulo $p$, where
$u:=hB_0p^{-j}$. As $(i+1)\binom v{i+1}=v\binom{v-1}i$, the series $\Psi$ has type $v-1$ and order $N-1$, with constants $uABv$
and $B$, and its linear coefficient is $\equiv uAB^2v(v-1)\not\equiv0$, that is, it is the product $uABv\cdot B\cdot(v-1)$. If
$\epsilon_p-j\le1$, the factor is constant on the class $\kappa(c)$, since then $\Psi(n)$ (or $0$, if $j\ge
\epsilon_p$) is constant modulo $p^{\epsilon_p-j}$ there.

(O3) \emph{Separation.} Suppose that the members of a family indexed by $\mathcal{C}$ have the form
$T_c=\xi_c\sum_{n\in\mathcal{I},\,n\equiv\kappa(c)\bmod M}\prod_{p\mid M_1}e(\Phi_{p,c}(n)/p^{\epsilon_p})$ with
$|\xi_c|=1$, where $M=M_1P$, the class $\kappa(c)$ is taken modulo $M$, and the data at the primes of $M_1$ are those
of a system with modulus $r_1:=\prod_{p\mid M_1}p^{\epsilon_p}>1$, as for the sums $T_{c,h}$ above. For a residue $y$
modulo $P$ let $\tilde y\in[0,P)$ be its representative and write $n=\tilde y+Pn'$. Then the members with
$\kappa(c)\equiv y\pmod P$ are, up to factors of modulus $1$, the members of a system $\mathfrak{F}_y$ with modulus
$r_1$, length $X'$, twist $0$, the classes $(\kappa(c)-\tilde y)\bar P$ modulo $M_1$, where $P\bar P\equiv1
\pmod{M_1}$, and the power series $x\mapsto\Phi_{p,c}(\tilde y+Px)$, which have the same types, with $B$ replaced by
$BP$, and the residues $P\delta_p(c)$. Hence $\sum_c|T_c|\le P\max_y|\mathfrak{F}_y|$.

(O4) \emph{Duality.} Let $\mathfrak{F}$ be a system with $r\ge X'$, and write $\mathcal{I}=[a,b]\cap\mathbb{Z}$. For a
set $\mathcal{J}$ of consecutive integers and a real number $\beta$ let $\mathfrak{F}^*_{\mathcal{J},\beta}$ be the
system of type $v/(v-1)$ and order $N$ with modulus $r$, set $\mathcal{J}$, twist $\beta$, index set $\mathcal{C}$,
classes $\kappa^*(c)$ as in (O1), and power series $\ell\mapsto\Phi^*_{p,c}(\bar u_p\ell)$, where $\Phi^*_{p,c}$ is the
function of the claim for $\Phi_{p,c}$. By the claim, its constants are $(1-v)A$ and $\bar u_p/(vAB)$, and its residues
$\delta^*_p(c)$ are $-\bar u_p\kappa(c)$; so its multiplicity is at most $\mu(\mathfrak{F})$. For $L\ge1$ let
$V^*(L)$ be the largest of the numbers $|\mathfrak{F}^*_{\mathcal{J},\beta}|$ with $\beta\in\{a/r,(b+1)/r\}$
and $\mathcal{J}$ contained in an interval of length $L$. Then
\begin{equation}\label{eq:Adual}
|\mathfrak{F}|\le50\,r^{-1/2}(1+\log X')\max_{r/X'\le L\le r}\frac rL\,V^*(L).
\end{equation}
Indeed, let $y$ and $G$ be as in (O1), and $\zeta_\ell:=(\ell-y)/r$. By the claim, we have
\[
T_c=r^{-1/2}\mathfrak{g}_c\sum_\ell\psi^*_c(\ell)G(\zeta_\ell),
\]
where $|\mathfrak{g}_c|=1$ and $\psi^*_c(\ell)$ is the summand of the members of $\mathfrak{F}^*_{\mathcal{J},0}$. We split the range of $\ell$ into the set $\mathcal{P}_0$ where $|\ell-y|\le r/X'$,
and the sets $\mathcal{P}_i^\pm$ where $2^{i-1}r/X'<\pm(\ell-y)\le2^ir/X'$, for the integers $i\ge1$ with
$2^{i-1}r/X'<\frac r2$; there are at most $1+\log_2X'$ of them. On $\mathcal{P}_i^\pm$ we write
$G(\zeta)=(e((b+1)\zeta)-e(a\zeta))g(\zeta)$ with $g(\zeta):=1/(e(\zeta)-1)=-\frac12-\frac i2\cot\pi\zeta$; the
factors $e((b+1)\zeta_\ell)$ and $e(a\zeta_\ell)$ are constants times the twists $e(\beta\ell)$ with
$\beta=(b+1)/r$ and $\beta=a/r$, and with $L_i:=2^{i-1}r/X'$ the function $g(\zeta_\ell)$ has modulus at most
$r/(4L_i)$ and total variation at most $r/(2\pi L_i)$ on $\mathcal{P}_i^\pm$. On $\mathcal{P}_0$ we write
$G(\zeta)=e(a\zeta)g_0(\zeta)$ with $g_0(\zeta):=\sum_{0\le n\le b-a}e(\zeta n)$, which has modulus at most
$X'+1\le2X'$ and total variation at most $6\pi X'$ there; with $L_0:=\min\{2r/X',r\}$ the sum of these two bounds is
at most $42r/L_0$. For each of the pieces partial summation, applied to the sum over $c$ of the moduli, gives
\[
\sum_c\Bigl|\sum_{\ell\in\mathcal{P}}f_c(\ell)g(\ell)\Bigr|\le\bigl(\sup|g|+\operatorname{Var}g\bigr)
\max_{\mathcal{J}}\sum_c\Bigl|\sum_{\ell\in\mathcal{J}}f_c(\ell)\Bigr|,
\]
the maximum being taken over the initial segments $\mathcal{J}$ of $\mathcal{P}$; these are the same for all $c$,
which is why the members of a system have a common interval and a common twist. The segments in $\mathcal{P}_i^\pm$
and in $\mathcal{P}_0$ lie in intervals of lengths $L_i$ and $L_0$, all of which lie in $[r/X',r]$. Adding up gives
\eqref{eq:Adual}, since $42+4(1+\log_2X')\le50(1+\log X')$.

\emph{Regular systems.} The systems that occur below are indexed by residue classes $c$ modulo $M_0:=
\operatorname{rad}(r_2)$, for a certain divisor $r_2$ of $q$ that is fixed at the beginning, and $\mathcal{C}$ consists
of classes prime to $M_0$; the modulus $r$ of a system divides $r_2$. We call a system of type $v_i$ \emph{regular} if
there are units $a_p$, $b_p$ and affine bijections $\phi_p$, $\phi'_p$ of $\mathbb{Z}/p\mathbb{Z}$ (depending on the
system and on $p$, but not on $c$) and integers $t_p$ with $0<|t_p|\le K$ such that
\begin{itemize}
\item[(R1)] for $p\mid M$ the constants of $\Phi_{p,c}$ are congruent to $a_pc^{s_iv_i}$ and $b_pc^{-s_i}$
modulo $p$, and $\kappa(c)\equiv\phi_p(c^{s_i})\pmod p$;
\item[(R2)] for $p\mid M$ one has $\delta_p(c)\equiv\phi'_p(c^{t_p})\pmod p$;
\item[(R3)] for $p\mid M_0$ with $p\nmid M$ the residue of $c^{t_p}$ modulo $p$ is the same for all $c\in\mathcal{C}$.
\end{itemize}
As $c\mapsto c^t$ is at most $|t|$ to one on $(\mathbb{Z}/p\mathbb{Z})^\times$, a regular system has multiplicity at
most $K^J$. We say that it is \emph{of the first kind} if moreover $\delta_p(c)\equiv d_pc^{s_i(v_i-1)}$ with units
$d_p$, for $p\mid M$. The operations preserve regularity. In (O2) the new constants are $a'_pc^{s_i(v_i-1)}$ with
$a'_p=ua_pb_pv_i$, and $b_pc^{-s_i}$; as $s_{i+1}=s_i$ and $v_{i+1}=v_i-1$ this is (R1) for the type $v_{i+1}$, and
the new residues are $a'_pb_p(v_i-1)c^{s_i(v_i-2)}$, which is the first kind. In (O3) the constants $b_p$ are
multiplied by $P$, the maps $\phi_p$ are composed with an affine map, the residues are multiplied by $P$, and for the
primes $p\mid P$ condition (R3) holds with $t_p=s_i$, because $\kappa(c)$ is fixed modulo $p$ in $\mathfrak{F}_y$. In
(O4), applied to a system of the first kind, the new constants are $(1-v_i)a_pc^{s_iv_i}$ and $\bar u_p(v_ia_pb_p)^{-1}
c^{-s_i(v_i-1)}$, the new classes are $\kappa^*(c)\equiv\bar u_p^{-1}d_pc^{s_i(v_i-1)}$ and the new residues are
$-\bar u_p\phi_p(c^{s_i})$; as $s_{i+1}=s_i(v_i-1)$ and $s_{i+1}v_{i+1}=s_iv_i$, the dual systems are regular.

\emph{Shift moduli.} Let $\mathfrak{F}$ be a system with modulus $r$ and length $X'$, and let $0<b<1$ with
$M<X'^b\le r$. We choose $B_0$ by the rule of Lemma~\ref{lem:Agreedy}, with priorities: start with $B_0:=M$, and as
long as $B_0<X'^b$, multiply $B_0$ by a prime $p$ for which $v_p(r/B_0)$ is largest. Then $M\mid B_0\mid r$ and
$X'^b\le B_0<X'^bX^\omega$. Let $\mu$ be the largest exponent of $r/B_0$ just before the last multiplication. All
exponents of $r/B_0$ are then at most $\mu$, so that $r/B_0\le m^\mu$; and every prime $p\mid M$ satisfies
$v_p(r/B_0)\ge\min\{\epsilon_p-1,\mu-1\}$. Let $p_+\le X^\omega$ be the largest prime factor of $m$; as
$\vartheta\ge U/k>1/k>\omega$, we have $m>p_+$. Consequently, if $a\ge0$ is an integer with $\log(r/X'^b)\ge(3+a)\log m$,
then $\mu\log m\ge\log(r/B_0)>(3+a)\log m-\log p_+>(2+a)\log m$, so that $\mu\ge3+a$, and every prime with
$\epsilon_p\ge3+a$ satisfies $v_p(r/B_0)\ge2+a$.

\emph{The induction.} For $0\le i<j\le r$ let $\Pi_{i,j}$ be the product of the numbers $\kappa_l/(1-\lambda_l)$ over
the indices $l$ with $i<l<j$ and $w_l=B$; these numbers lie in $(0,1)$. For $0\le i\le r$ a \emph{system of level
$i$} is a regular system of type $v_i$ and order $N_i$, with length $X'=X^\ell$ and exponent $\nu$, such that
\begin{equation}\label{eq:Alength}
\ell\,\Pi_{i,j}\ge(3+a_j)\,\vartheta\qquad\text{for every $j>i$ with $w_j=A$},
\end{equation}
such that $\nu\ge1$, or $\mathfrak{F}$ is not twisted and all its residues $\delta_p(c)$ are nonzero, and such that
$\mathfrak{F}$ is of the first kind if $i<r$ and $w_{i+1}=B$. If $i<r$,
then \eqref{eq:Alength} holds for some $j$, as $w_r=A$, and gives $M\le m\le X'^{1/3}$. A prime $p\mid M$ is
\emph{safe} in a system of level $i$ if $\epsilon_p\ge a_i+2$; let $\Xi(\mathfrak{F})$ be the product of the numbers
$p^{1/2}$ over the primes $p\mid M$ that are not safe. Put
\[
g_i(\nu):=\max\bigl\{1-\tfrac12\nu,\ 1-\lambda_i-\kappa_i(\nu-1)\bigr\}\qquad(\nu\ge0),
\]
a nonincreasing function; for $i=r$ it is $1-\frac12\nu$. We show by downward induction on $i$ that for the systems
of level $i$
\begin{equation}\label{eq:Aindpair}
|\mathfrak{F}|\ll X'^{1-g_i(\nu)}\,\Xi(\mathfrak{F})\,X^{(r-i)\omega+\varepsilon}.
\end{equation}

If $g_i(\nu)=1-\frac12\nu$, this follows from (O1): if $\nu\ge1$, then $X'r^{-1/2}\le r^{1/2}$, and otherwise the
second bound of (O1) applies. This includes the case $i=r$. Let now $i<r$ and $g_i(\nu)>1-\frac12\nu$; then
$|\mathfrak{F}|\le K^J(X'+M)\le2K^JX'$, so that we may suppose that $X'^{g_i(\nu)}>X^{(r-i)\omega}$. Write
$\kappa':=\kappa_{i+1}$ and $\lambda':=\lambda_{i+1}$, and let $\mathfrak{F}$ have modulus $r$ and length $X'$.

\emph{A step $A$.} Let $w_{i+1}=A$, so that $(\kappa_i,\lambda_i)=A(\kappa',\lambda')$ and $a_{i+1}=a_i-1$. Put
$b:=(\lambda'+\kappa'(\nu-1))/(1+\kappa')$. A short computation shows that $1-\lambda_i-\kappa_i(\nu-1)=\frac12(1-b)$,
that $1-b=1-\lambda'-\kappa'(\nu-b-1)$, and that $g_i(\nu)>1-\frac12\nu$ means $\nu>1+\lambda'$, which is
equivalent to $\nu-b>1$. Thus $\nu>\frac32$ and $\frac12\le\lambda'\le b<1$, and $g_i(\nu)=\frac12(1-b)$. As
$M\le X'^{1/3}<X'^b<r$, we may choose $B_0$ as above. Then $B_0<X'^bX^\omega<X'^{(1+b)/2}<X'$, by our supposition, so
that $H\ge1$ and $X'/H\le2B_0$. By \eqref{eq:Alength} for $j=i+1$ we have $\log(r/X'^b)=(\nu-b)\log X'>\log X'\ge
(3+a_{i+1})\log m$, so that the safe primes, for which $\epsilon_p\ge a_i+2=a_{i+1}+3$, satisfy $v_p(r_0)\ge
a_{i+1}+2$, where $r_0:=r/B_0$. We apply (O2). Let $0<|h|<H$ and $D_h:=(r_0,h)$. By (O2), the factor of $T_{c,h}$ at a
prime $p\mid M$ belongs to the modulus $p^{v_p(r_0/D_h)}$, and it is constant on the class $\kappa(c)$ if
$v_p(r_0/D_h)\le1$. Let $P_h$ be the product of these primes, and $r_h:=\prod_{v_p(r_0/D_h)\ge2}p^{v_p(r_0/D_h)}$, so
that $r_h\le r_0$. If $r_h>1$, we apply (O3) with $P=P_h$; the resulting systems $\mathfrak{F}_{h,y}$ have type
$v_{i+1}$, order $N_{i+1}$, modulus $r_h$, length $X'$, no twist and nonzero residues, they are regular, and they
satisfy \eqref{eq:Alength} for $i+1$, as the conditions for $j>i+1$ are among those for $i$, with the same products.
So they are systems of level $i+1$. Their exponents are at most $\log r_0/\log X'\le\nu-b$, and $g_{i+1}(\nu-b)\ge
1-\lambda'-\kappa'(\nu-b-1)=1-b$, so that the induction hypothesis gives
\[
V_h\le P_h\max_y|\mathfrak{F}_{h,y}|\ll P_h\,\Xi(\mathfrak{F}_{h,y})\,X'^{\,b}X^{(r-i-1)\omega+\varepsilon}.
\]
Here $P_h\Xi(\mathfrak{F}_{h,y})\le\Xi(\mathfrak{F})^2D_h$. Indeed, a prime $p\mid M$ that is not safe in
$\mathfrak{F}$ contributes $p$ to the right hand side and at most $p$ to the left. A safe prime with $p\nmid h$ has
$v_p(r_0/D_h)=v_p(r_0)\ge a_{i+1}+2$, so that it is safe in $\mathfrak{F}_{h,y}$ and contributes $1$ on both sides;
and a safe prime with $p\mid h$ divides $D_h$ and contributes at most $p\le p^{v_p(D_h)}$ on the left. If $r_h=1$,
then $V_h\le2K^JX'$ and $D_h\ge r_0/m$. The number of such $h$ is at most $2Hd(r_0)m/r_0$, and
\[
\frac{X'm}{r_0}<X'^{1-\nu+b}mX^\omega\le X'^{\,b}X^\omega,
\]
because $\nu>\frac32$ and $m\le X'^{1/3}$. As $\sum_{0<|h|<H}(r_0,h)\le2H\,d(r_0)$ and $d(r_0)\le(k+1)^J$, we obtain
\[
\sum_{0<|h|<H}V_h\ll H\,\Xi(\mathfrak{F})^2X'^{\,b}X^{(r-i)\omega+\varepsilon}.
\]
Now \eqref{eq:Adiffsys}, together with the inequalities $B_0H\le X'$ and $X'/H\le2B_0<2X'^bX^\omega$, gives
\[
|\mathfrak{F}|^2\ll X'^{1+b}\,\Xi(\mathfrak{F})^2X^{(r-i)\omega+\varepsilon}.
\]
As $\frac12(1+b)=1-g_i(\nu)$, this is \eqref{eq:Aindpair}.

\emph{A step $B$.} Let $w_{i+1}=B$, so that $(\kappa_i,\lambda_i)=(\lambda'-\frac12,\kappa'+\frac12)$ and
$a_{i+1}=a_i$. Here $g_i(\nu)>1-\frac12\nu$ means $(\nu-1)(1-\lambda')>\kappa'$, so that $\nu>1$. As $\mathfrak{F}$ is
of the first kind, we may apply (O4). The dual systems are regular, of type $v_{i+1}$ and order $N_{i+1}=N_i$, with
modulus $r$ and lengths $L$ with $r/X'\le L\le r$, so that their exponents $\nu_L:=\log r/\log L$ are at least $1$; their safe primes are those of
$\mathfrak{F}$; and they satisfy \eqref{eq:Alength} for $i+1$, because $\log L\ge(\nu-1)\log X'>\log X'\cdot
\kappa'/(1-\lambda')$ and $\Pi_{i,j}=\Pi_{i+1,j}\kappa'/(1-\lambda')$. So they are systems of level $i+1$. As
$g_{i+1}(\nu_L)\ge1-\lambda'-\kappa'(\nu_L-1)$, the induction hypothesis gives
$\frac rLV^*(L)\ll r^{1+\kappa'}L^{\lambda'-\kappa'-1}\,\Xi(\mathfrak{F})X^{(r-i-1)\omega+\varepsilon}$, which is
largest for $L=r/X'$, as $\lambda'-\kappa'<1$. By \eqref{eq:Adual}, we have
\[
|\mathfrak{F}|\ll r^{\lambda'-1/2}X'^{1+\kappa'-\lambda'}\,\Xi(\mathfrak{F})X^{(r-i-1)\omega+\varepsilon}
=X'^{1-g_i(\nu)}\,\Xi(\mathfrak{F})X^{(r-i-1)\omega+\varepsilon},
\]
the equality being the definition of $(\kappa_i,\lambda_i)$. This completes the induction.

\emph{The beginning.} We remove the condition $(n,p)=1$ at the primes $p\mid m$ with $p\nmid q$ by inclusion and
exclusion: $\mathcal{S}=\sum_g\mu(g)\mathcal{S}_g$, with $\mathcal{S}_g:=\sum_{n\le X/g,\,(n,q)=1}e(ag^kn^k/q)$, the
sum over the at most $2^J$ divisors $g$ of the product of these primes. Let $r_1$ be the product of the primes with
$e_p=1$, and $r_2:=q/r_1$; then $r_2>1$, as $r_1\le m<X<q$. Write $ag^k/q\equiv a_1/r_1+\sum_{p\mid r_2}a_p/p^{e_p}
\pmod1$ with units $a_1$ and $a_p$, and put $M_0:=\operatorname{rad}(r_2)$. By Lemma~\ref{lem:vdc}(i) we may suppose
that $\sigma':=1-\lambda_w-\kappa_w(U-1)>1-\frac12U$.

Let $w_1=A$. The function $x\mapsto\mathbf 1_{(x,r_1)=1}e(a_1x^k/r_1)$ on $\mathbb{Z}/r_1\mathbb{Z}$ has Fourier
coefficients $\widehat\chi(j)$ with $\sum_j|\widehat\chi(j)|^2\le1$, so that $\sum_j|\widehat\chi(j)|\le r_1^{1/2}$ and
$|\mathcal{S}_g|\le r_1^{1/2}\max_j|\mathfrak{F}_j|$, where $\mathfrak{F}_j$ is the system with modulus $r_2$, length
$X$, twist $j/r_1$, index set $(\mathbb{Z}/M_0\mathbb{Z})^\times$, classes $\kappa(c)=c$ and power series
$\Phi_{p,c}(x)=a_px^k$. These have type $k=v_0$, with the constants $a_pc^k$ and $c^{-1}$, and
$\delta_p(c)=ka_pc^{k-1}$; so $\mathfrak{F}_j$ is regular and of the first kind. As $w_1=A$, the inequality
$\sigma'>1-\frac12U$ means $U>1+\lambda_1>\frac32$, and as $\vartheta\le\vartheta_w\le\frac13$, the exponent of
$\mathfrak{F}_j$ is at least $U-\vartheta>1$. Condition \eqref{eq:Alength} for $i=0$ and $\ell=1$ reads
$\Pi_{0,j}\ge(3+a_j)\vartheta$, and $\Pi_{0,j}$ is the number $\Pi_j$ of \eqref{eq:Acw}; so it follows from
$\vartheta\le\vartheta_w$. Thus $\mathfrak{F}_j$ is a system of level $0$, and \eqref{eq:Aindpair} gives
\[
\mathcal{S}_g\ll r_1^{1/2}X^{1-g_0(\nu)}\,\Xi\,X^{r\omega+\varepsilon}\le r_1^{1/2}\,\Xi\,X^{1-\sigma'+r\omega+
\varepsilon},
\]
where $\nu\le U$ is the exponent of $\mathfrak{F}_j$ and $\Xi$ is the product of the numbers $p^{1/2}$ over the primes
with $2\le e_p<a_0+2=E_w$; here we used that $1-g_0(\nu)\le1-(1-\lambda_w-\kappa_w(\nu-1))\le1-\sigma'$.

Let $w_1=B$. Write $n=\tilde y+r_1n'$, with $\tilde y\in[1,r_1]$ prime to $r_1$. Then we have
$e(a_1n^k/r_1)=e(a_1\tilde y^k/r_1)$, and $|\mathcal{S}_g|\le r_1\max_y|\mathfrak{F}_y|$, where $\mathfrak{F}_y$ is
the system with modulus $r_2$, length $X/r_1$, no twist, index set $(\mathbb{Z}/M_0\mathbb{Z})^\times$, the classes
$(c-\tilde y)\bar r_1$ of $n'$ that correspond to the classes $c$ of $n$, and the power series
$x\mapsto a_p(\tilde y+r_1x)^k$, with constants $a_pc^k$ and $r_1c^{-1}$ and residues $ka_pr_1c^{k-1}$. It is regular
and of the first kind, and $r_2\ge X/r_1$. We apply (O4) to $\mathfrak{F}_y$: the dual systems have lengths
$L\ge r_2r_1/X=q/X=X^{U-1}$, so that they satisfy \eqref{eq:Alength} for $i=1$, by $U\ge1+c_w\vartheta$ and the
definition of $c_w$ (note that $\Pi_{1,j}=\Pi_j$); and they are systems of level $1$. As in the step $B$, the
induction hypothesis and \eqref{eq:Adual} give
\[
|\mathfrak{F}_y|\ll r_2^{\lambda_1-1/2}(X/r_1)^{1+\kappa_1-\lambda_1}\,\Xi\,X^{(r-1)\omega+\varepsilon},\qquad
\text{so that}\qquad\mathcal{S}_g\ll r_1^{1-\lambda_w}\,\Xi\,X^{1-\sigma'+r\omega+\varepsilon},
\]
since $r_1\cdot r_2^{\lambda_1-1/2}(X/r_1)^{1+\kappa_1-\lambda_1}=r_1^{1-\lambda_w}X^{\lambda_w-\kappa_w}
q^{\kappa_w}$ and $X^{\lambda_w-\kappa_w}q^{\kappa_w}=X^{1-\sigma'}$; here $\Xi$ is as before, since $a_1=a(w)$.

In both cases $r_1^{1/2}\Xi=m_\flat^{1/2}$, and $\lambda_w\ge\frac12$; as $r\le10$, the proposition follows.
\end{proof}

\emph{Cancellation in the count of pairs.} For $U>D$ the saving in Corollary~\ref{cor:Amv} is governed by the last
term of Lemma~\ref{lem:Amv}. It comes from the pairs $(n,n')$ for which $\alpha_D(n)-\alpha_D(n')$ is not an
integer: there are about $q_DY^{-D}$ possible values $r/q_D$ of this difference modulo~$1$, and for each of them
Lemma~\ref{lem:Apairs} allows about $X$ pairs. Davidson \cite[\S7]{Dav2026b} has observed that for $r\ne0$ this count
can be improved. The condition on $\alpha_{D-1}$ is detected by additive characters; when the two resulting sums
over $n$ and $n'$ are completed, the relation $\alpha_{D-1}'=(D/A)\,\alpha_D$ between the two coefficients confines the
pairs of frequencies to a line; and along this line the terms are the values of a $p$-adically analytic phase, so
that their sum can be estimated by the methods above. We carry this out in our setting. In \cite{Dav2026b} the
integers $n$ and $n'$ are restricted to one residue class modulo the primes in question, and the sum along the line is
estimated by exponent pairs; we keep the classes of Lemma~\ref{lem:Aclasses}, so that the term $1/X$ of the diagonal
is not affected, and we estimate the sum along the line by one or two differencing steps (see
Remark~\ref{rem:Afurther}). For $\iota\in\{1,2\}$ put
\[
\varkappa_\iota:=\frac1{2^{\iota+2}-2},\qquad\text{so that}\quad\varkappa_1=\tfrac16,\quad\varkappa_2=\tfrac1{14};
\]
the pairs $(\varkappa_\iota,1-(\iota+1)\varkappa_\iota)$ are $(\frac16,\frac23)$ and $(\frac1{14},\frac{11}{14})$,
which belong to the words that consist of one and of two letters $A$.

\begin{lemma}[differencing for power series]\label{lem:Aseries}
Let $0<\omega\le1$, and suppose that $m\le X$ and that every prime factor of $m$ lies in $(11,X^\omega]$. Let
$\iota\in\{1,2\}$. Let $r>1$ be a natural number all of whose prime factors divide $m$, with
$\epsilon_p:=v_p(r)\ge2$ for every prime $p\mid r$, and put $M:=\operatorname{rad}(r)$. Let $y_0$ be an integer, and
for every prime $p\mid M$ let $\Psi_p(y_0+y)=\sum_{l\ge0}\alpha_{p,l}\,y^l$ be a power series with coefficients in
$\mathbb{Z}_p$, considered on the disk $y_0+p\mathbb{Z}_p$, such that $\alpha_{p,l}$ is a unit for $2\le l\le\iota+2$.
Let $N$ be a real number with $m^3\le N\le r$, and let $\mathcal{J}$ be a set of at most $N$ consecutive integers.
Then
\[
\sum_{\substack{n\in\mathcal{J}\\ n\equiv y_0\bmod M}}\ \prod_{p\mid M}e\Bigl(\frac{\Psi_p(n)}{p^{\epsilon_p}}\Bigr)
\ll N^{1-(\iota+2)\varkappa_\iota}\,r^{\varkappa_\iota}\,X^{\omega/2}\,\log(3r),
\]
with an absolute implied constant.
\end{lemma}
\begin{proof}
We use the claim and the operations (O1)--(O3) of the proof of Proposition~\ref{prop:Apairs}, for systems with a
single member and without a twist, so that $\mu=1$ there; we write $N$ for the length $X'$. In these arguments the
hypothesis that the power series have a type enters only as follows. In the first two assertions of the claim, and
hence in (O1), it is used that $\alpha_2$ is a unit. In (O2) it is used that the coefficients $\alpha_{l+1}$ in
question are units; the computation there shows that the coefficient of degree $l$ of the series
$(\Psi_p(x+hB_0)-\Psi_p(x))p^{-j}$, where $j=v_p(hB_0)\ge1$, is congruent to
$(hB_0p^{-j})(l+1)\,\alpha_{p,l+1}$ modulo $p$. In (O3) the coefficient of degree $l$ is multiplied by $P^l$. As
$p>11$, the factors $l+1\le5$ are units. Let us say that a sum as in the lemma, with a modulus $r'$ in place of $r$,
has \emph{order} $i$ if the coefficients $\alpha_{p,l}$ with $2\le l\le i+2$ are units, and that it is
\emph{nondegenerate} if the coefficients $\alpha_{p,1}$ are units as well. Thus:

(a) A nondegenerate sum of order $0$ with the modulus $r'>1$ is at most $2r'^{1/2}\log(3r')$ in modulus, by the
second bound of (O1).

(b) Let $T$ be a sum of order $i\ge1$ with the modulus $r'$, and let $B_0$ be a natural number with
$\operatorname{rad}(r')\mid B_0\mid r'$ and $B_0\le N$; put $H:=\lfloor N/B_0\rfloor$ and $r_0:=r'/B_0$. Then, by (O2), we have
\[
|T|^2\le\frac{3N}{H}\Bigl(2N+\sum_{0<|h|<H}|T_h|\Bigr),
\]
where $T_h$ is the sum of $\prod_pe\bigl((\Psi_p(n+hB_0)-\Psi_p(n))/p^{\epsilon_p}\bigr)$ over the integers
$n\equiv y_0\pmod{\operatorname{rad}(r')}$ with $n,n+hB_0\in\mathcal{J}$. Let $r_h$ be the product of the numbers
$p^{\epsilon_p-v_p(hB_0)}$ over the primes with $v_p(hB_0)\le\epsilon_p-2$; it divides $r_0$. At the other primes the
factor of $T_h$ is constant on the class of $y_0$. If $r_h>1$, then by (O2) and (O3) the sum $T_h$ is, up to a factor
of modulus $1$, a nondegenerate sum of order $i-1$ with the modulus $r_h$, over a set of at most $N$ consecutive
integers. If $r_h=1$, then $|T_h|\le N/\operatorname{rad}(r')+1\le N$, and $h$ is a multiple of
$r_0/\operatorname{rad}(r_0)$, since $v_p(h)\ge v_p(r_0)-1$ for all $p$; the number of these $h$ is at most
$2H\operatorname{rad}(r')/r_0$, and together they contribute at most $4HN/r_0$ to the sum over $h$, because
$\operatorname{rad}(r')\le m\le N$.

We prove the lemma for $\iota=1$, in the following form: \emph{a sum $T$ of order $1$ with a modulus $r'$ such that
$m^3\le N\le r'$ satisfies $|T|\le6N^{1/2}r'^{1/6}X^{\omega/2}\log(3r')$.} If $r'^{1/3}X^\omega>N$, the right hand
side exceeds $N\ge|T|$. Otherwise we choose $B_0$ as in Lemma~\ref{lem:Agreedy}: starting from
$\operatorname{rad}(r')\le m\le N^{1/3}\le r'^{1/3}$ we multiply by prime factors of $r'/B_0$ as long as
$B_0<r'^{1/3}$, and obtain $r'^{1/3}\le B_0<r'^{1/3}X^\omega\le N$. In (b) we then have $N/H\le2B_0$,
$r_h\le r_0\le r'^{2/3}$ and $N/r_0\le r'^{1/3}X^\omega$, and (a) gives $|T_h|\le2r'^{1/3}\log(3r')$ when $r_h>1$.
Hence
\[
|T|^2\le12B_0N+3N\bigl(4r'^{1/3}\log(3r')+4r'^{1/3}X^\omega\bigr)\le36\,Nr'^{1/3}X^\omega\log(3r').
\]

Now let $\iota=2$, let $T$ be the sum of the lemma, and put $B_*:=N^{3/7}r^{1/7}$, so that
$N^{1-4\varkappa_2}r^{\varkappa_2}=(NB_*)^{1/2}$. If $B_*X^\omega>N$, the assertion is trivial. Otherwise we choose
$B_0$ with
\[
\operatorname{rad}(r)\mid B_0\mid r\qquad\text{and}\qquad B_*\le B_0<B_*X^\omega\le N;
\]
this is possible because $\operatorname{rad}(r)\le m\le N^{1/3}\le B_*<r$. In (b) the sums $T_h$ with $r_h>1$ are nondegenerate of order $1$.
If $r_h\le N$, then (a) gives $|T_h|\le2N^{1/2}\log(3r)\le2B_*\log(3r)$, because $N\le r^2$. If $r_h>N$, the case
$\iota=1$ applies to $T_h$, and as $r_h\le r/B_*$ it gives
\[
|T_h|\le6N^{1/2}(r/B_*)^{1/6}X^{\omega/2}\log(3r)=6B_*X^{\omega/2}\log(3r).
\]
The sums with $r_h=1$ contribute at most $4HN/r_0\le4HB_*X^\omega$, because $N\le r$. So
$|T|^2\le12B_0N+3N\cdot16B_*X^\omega\log(3r)\le60NB_*X^\omega\log(3r)$, which proves the lemma.
\end{proof}

For a prime $p\mid m$ put $j_p:=(D+1)s_p-e_p\ge0$. By the definitions, we have
\begin{equation}\label{eq:Ajp}
v_p(q_D)=\max\{s_p-j_p,0\},\qquad v_p(q_{D-1})=\max\{2s_p-j_p,0\},\qquad v_p(A/q_D)=\min\{j_p,s_p\},
\end{equation}
and $j_p\le D$ if $e_p\ge1$, while $j_p=D+1$ and $s_p=1$ if $e_p=0$. In particular $A/q_D\le m^D$.

\begin{lemma}[cancellation in the count of pairs]\label{lem:Acancel}
Let $3\le D\le k-2$, let $u$, $A$, $q_D$ and $q_{D-1}$ be as above, and put $Y:=\lfloor X/A\rfloor$,
$\mathfrak{j}:=A/q_D$ and $L:=A^2/(4X)$. Suppose that $(D+1)A\le X$ and $m\le X$, and that every prime factor of $m$
lies in $(3k,X^\omega]$, where $0<\omega\le1$. Let $\iota\in\{1,2\}$ and $\varkappa:=\varkappa_\iota$. Then, for
every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon}\biggl(\frac1X+\frac1{q_{D-1}}+\frac{q_{D-1}}{Y^{D-1}Xq_D^2}+\frac1{Y^{D-1}q_D}
+\frac1{Y^{2D-1}}+\frac{q_D}{Y^DX}\,\mathcal{E}\biggr)^{\frac1{D(D+1)}},
\]
where
\[
\mathcal{E}:=X^{\varkappa+\omega/2}L^{-(\iota+1)\varkappa}\operatorname{rad}(q_D)\,\mathfrak{j}^{\,1+2(\iota+1)\varkappa}
+\mathfrak{j}^2m^{3/2}L^{-1/2}+\frac{X\mathfrak{j}^2}{A^2}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}
\begin{proof}
In this proof $c_1,c_2,\dots$ denote numbers that depend on $k$ and $\varepsilon$ only. As in the proof of
Lemma~\ref{lem:Amv}, with the same number $Y$, we have
\[
\mathcal{S}\ll X^{1+\varepsilon}\max_{\mathcal{V}}\bigl(\mathcal{M}/X^2\bigr)^{\frac1{D(D+1)}},
\]
where $\mathcal{V}$ runs over at most $(6k^5)^J$ sets of pairwise equivalent integers $n$ with $(n,m)=1$ and
$|n|\le X$, and $\mathcal{M}$ is the number of pairs $(n,n')\in\mathcal{V}^2$ with
$\|\alpha_i(n)-\alpha_i(n')\|\le2Y^{-i}$ for $i=D$ and $i=D-1$; here $\alpha_D(n)=b_1n^u/q_D$ and
$\alpha_{D-1}(n)=b_2n^{u+1}/q_{D-1}$, where $b_1/q_D$ and $b_2/q_{D-1}$ are the fractions
$\frac aq\binom kDA^D$ and $\frac aq\binom k{D-1}A^{D-1}$ in lowest terms. As $(u+1)\binom k{D-1}=D\binom kD$, we have
\begin{equation}\label{eq:Aderiv}
\frac{(u+1)\,b_2}{q_{D-1}}=\frac DA\cdot\frac{b_1}{q_D},\qquad\text{so that}\qquad
\alpha_{D-1}(x+Av)\equiv\alpha_{D-1}(x)+Dv\,\alpha_D(x)\pmod1
\end{equation}
for all integers $x$ and $v$, because $q_{D-1}\mid A^2$. We fix $\mathcal{V}$, and for $p\mid m$ we let
$\mathcal{X}_p$ be the set of the partition of Lemma~\ref{lem:Aclasses} that contains the residues of the elements of
$\mathcal{V}$; let $\mathbf 1_{\mathcal{X}}(n)$ be $1$ if $n\bmod p\in\mathcal{X}_p$ for all $p\mid m$, and $0$
otherwise.

\emph{The pairs with $q_D\mid n-n'$.} By Lemma~\ref{lem:Aval} these are the pairs for which
$\alpha_D(n)-\alpha_D(n')$ is an integer. The first part of the proof of Lemma~\ref{lem:Apairs}, with $r_1=q_D$,
$r_2=q_{D-1}$, $\delta=2Y^{1-D}$ and $L=3X$ there, shows that their number is at most
\[
3X+c_1^JX^2\Bigl(\frac1{q_{D-1}}+\frac{q_{D-1}}{Y^{D-1}Xq_D^2}+\frac1{Y^{D-1}q_D}\Bigr).
\]
For the other pairs let $r$ be the residue of $b_1(n^u-n'^u)$ modulo $q_D$ of least absolute value; then
$0<|r|\le H:=2q_DY^{-D}$. For an integer $r\ne0$ let $\mathcal{N}(r)$ be the number of pairs $(n,n')\in\mathcal{V}^2$
with $b_1(n^u-n'^u)\equiv r\pmod{q_D}$ and $\|\alpha_{D-1}(n)-\alpha_{D-1}(n')\|\le2Y^{1-D}$. It remains to show that
\begin{equation}\label{eq:Acancel1}
\sum_{0<|r|\le H}\mathcal{N}(r)\le c_2^JX^{\varepsilon}\Bigl(\frac{X^2}{Y^{2D-1}}+\frac{q_DX}{Y^D}\,\mathcal{E}\Bigr).
\end{equation}
Here $H<A\le X/4$, as $q_D\le A$ and $Y\ge D+1$.

\emph{Weights.} For real $t$ let $w(t):=\frac{\pi^2}4\bigl(\sin(\pi t/4X)/(\pi t/4X)\bigr)^2$, with
$w(0)=\frac{\pi^2}4$. Then $w\ge0$, and $w(n)\ge2$ for $|n|\le X$. The numbers $w(n)/(\pi^2X)$ are the Fourier
coefficients of the continuous function of period $1$ that equals $(1-4X|\theta|)^+$ for $|\theta|\le\frac12$, so
that
\[
\widehat w(\theta):=\sum_{n\in\mathbb{Z}}w(n)\,e(n\theta)=\pi^2X\bigl(1-4X\|\theta\|\bigr)^+ .
\]
Put $Z:=\lfloor Y^{D-1}/4\rfloor$; then $Z\ge4$, as $Y\ge4$ and $D\ge3$. For real $t$ with $\|t\|\le2Y^{1-D}$ we
have $\|t\|\le1/(2Z)$, and therefore
\[
\sum_{|g|<Z}\Bigl(1-\frac{|g|}Z\Bigr)e(gt)=\frac1Z\Bigl(\frac{\sin\pi Zt}{\sin\pi t}\Bigr)^2\ge\frac{4Z}{\pi^2},
\]
while the left hand side is nonnegative for all $t$. Hence
\begin{equation}\label{eq:Acancel2}
\mathcal{N}(r)\le\frac{\pi^2}{4Z}\sum_{|g|<Z}|K_r(g)|,
\end{equation}
where
\[
K_r(g):=\sum_{\substack{n,n'\in\mathbb{Z}\\ b_1(n^u-n'^u)\equiv r\bmod q_D}}w(n)w(n')\,\mathbf 1_{\mathcal{X}}(n)
\mathbf 1_{\mathcal{X}}(n')\,e\bigl(g(\alpha_{D-1}(n)-\alpha_{D-1}(n'))\bigr).
\]

\emph{The term $g=0$.} On each set $\mathcal{X}_p$ the map $x\mapsto x^u$ is injective, so that, by Hensel's lemma,
for given $n$ and $r$ the integers $n'$ with $\mathbf 1_{\mathcal{X}}(n')=1$ and $b_1n'^u\equiv b_1n^u-r\pmod{q_D}$ lie
in at most one residue class modulo $q_D$. The sum of $w$ over a residue class modulo $q_D$ is the mean of
$\widehat w(t/q_D)$, with coefficients of modulus $1$, over $t$ modulo $q_D$, and so it is at most
$\pi^2X(2/(4X)+1/q_D)$. As $\widehat w(0)=\pi^2X$, we get $K_r(0)\le\pi^4X(X/q_D+1)$. With \eqref{eq:Acancel2} and
$2H/Z\le32\,q_DY^{1-2D}$ it follows that the terms with $g=0$ contribute at most $c_3X^2Y^{1-2D}$ to
\eqref{eq:Acancel1}, as $q_D\le X$.

\emph{Completion.} Let $g\ne0$ and $r\ne0$. For $c$ modulo $q_D$ the function
\[
\psi_c(n):=\mathbf 1_{\mathcal{X}}(n)\,\mathbf 1_{b_1n^u\equiv c\bmod q_D}\,e\bigl(g\,\alpha_{D-1}(n)\bigr)
\]
has period $A^2$, and $K_r(g)$ is the sum over $c$ of the product of $\sum_nw(n)\psi_c(n)$ and the complex conjugate
of $\sum_nw(n)\psi_{c-r}(n)$. Let $\widehat\psi_c(\ell):=A^{-2}\sum_{n\bmod A^2}\psi_c(n)e(-\ell n/A^2)$. Then
$\sum_nw(n)\psi_c(n)=\sum_\ell\widehat\psi_c(\ell)\,\widehat w(\ell/A^2)$, where $\ell$ runs over the integers with
$|\ell|\le\frac12A^2$, and $\widehat w(\ell/A^2)=\pi^2X(1-|\ell|/L)^+$. Writing $n=x+Av$ with $x$ and $v$ modulo $A$,
and using \eqref{eq:Aderiv} and $\alpha_D(x)=b_1x^u\mathfrak{j}/A$, we find that the sum over $v$ vanishes unless
$\mathfrak{j}gDb_1x^u\equiv\ell\pmod A$, and hence that
\[
\widehat\psi_c(\ell)=\frac1A\,\mathbf 1_{\mathfrak{j}gDc\equiv\ell\bmod A}\,\Lambda(c,\ell),\qquad
\Lambda(c,\ell):=\sum_{\substack{x\bmod A\\ b_1x^u\equiv c\bmod q_D}}\mathbf 1_{\mathcal{X}}(x)\,
e\Bigl(g\,\alpha_{D-1}(x)-\frac{\ell x}{A^2}\Bigr);
\]
when $\mathfrak{j}gDc\equiv\ell\pmod A$, the summand depends only on $x$ modulo $A$. Consequently a pair of
frequencies $\ell,\ell_2$ contributes to $K_r(g)$ only if $\ell-\ell_2\equiv\ell_0\pmod A$, where
$\ell_0:=\mathfrak{j}Dgr$. Now $|\ell_0|<\mathfrak{j}DZH\le DA/(2Y)$ and $2L=A^2/(2X)$, and $Y\ge DX/((D+1)A)$, so
that $|\ell_0|+2L<(D+2)A^2/(2X)\le A$. Since only $|\ell|,|\ell_2|<L$ occur, we conclude that
\begin{equation}\label{eq:Acancel3}
K_r(g)=\frac{\pi^4X^2}{A^2}\sum_{|\ell|<L}W(\ell)\,\Omega(\ell),\qquad
W(\ell):=\Bigl(1-\frac{|\ell|}L\Bigr)^+\Bigl(1-\frac{|\ell-\ell_0|}L\Bigr)^+,
\end{equation}
where $\Omega(\ell)$ is the sum of $\Lambda(c,\ell)\overline{\Lambda(c-r,\ell-\ell_0)}$ over the residues $c$ modulo
$q_D$ with $\mathfrak{j}gDc\equiv\ell\pmod A$. The function $W$ takes values in $[0,1]$, and its total variation is
at most $4$.

\emph{Local factors.} Put $\beta:=g\,b_2A^2/q_{D-1}$. Then $g\,\alpha_{D-1}(x)=\beta x^{u+1}/A^2$, and
$(u+1)\beta=\mathfrak{j}gDb_1$ by \eqref{eq:Aderiv}. For $p\mid m$ write $s:=s_p$ and $j:=j_p$, let
$\tau_p:=v_p(g)$ and $\rho_p:=v_p(r)$, and put $\gamma_p:=\tau_p+j_p$. By \eqref{eq:Ajp}, and since
$v_p(b_1)=\max\{j-s,0\}$, we have $v_p(\beta)=\gamma_p$, and $v_p(\ell_0)=\gamma_p+\rho_p$ if $j<s$. Let $\bar a_p$ be the
inverse of $A^2/p^{2s}$ modulo $p^{2s}$. By the Chinese remainder theorem $\Omega(\ell)=\prod_{p\mid m}\Omega_p(\ell)$,
where
\[
\Omega_p(\ell):=\sum_{(x,x')}e\Bigl(\frac{\bar a_p\bigl(\beta x^{u+1}-\ell x-\beta x'^{u+1}+(\ell-\ell_0)x'\bigr)}
{p^{2s}}\Bigr),
\]
the sum being taken over the pairs of residues modulo $p^s$ in classes of $\mathcal{X}_p$ with
\[
(u+1)\beta x^u\equiv\ell,\qquad(u+1)\beta x'^u\equiv\ell-\ell_0\pmod{p^s},\qquad b_1(x^u-x'^u)\equiv r\pmod{p^{v_p(q_D)}}.
\]
The function $\Omega_p$ has period $p^{2s}$. There are at most $p^{\min\{\gamma_p,s\}}$ residues $x$ in question, and
none unless $p^{\min\{\gamma_p,s\}}\mid\ell$; and for each $x$ the last congruence leaves at most $p^{\min\{j,s\}}$
residues $x'$, as in the case $g=0$. Hence
\begin{equation}\label{eq:Acancel4}
|\Omega_p(\ell)|\le p^{\min\{\gamma_p,s\}+\min\{j,s\}},\qquad\Omega_p(\ell)=0\ \text{ unless }\
p^{\min\{\gamma_p,s\}}\mid\ell .
\end{equation}

We call $p$ a \emph{core prime} (for $g$ and $r$) if $s>\gamma_p$ and $s>\rho_p+j$, and we evaluate $\Omega_p$ for
these primes. Let $p$ be one of them, and write $\gamma:=\gamma_p$, $\rho:=\rho_p$, $f:=v_p(q_D)=s-j$ and
$\epsilon:=2s-\gamma$; thus $f>\max\{\tau_p,\rho\}$ and $\epsilon\ge s+1$. Detecting the last of the three congruences
by additive characters modulo $p^f$, we obtain
\[
\Omega_p(\ell)=p^{-f}\sum_{\xi\bmod p^f}e\Bigl(-\frac{\xi r}{p^f}\Bigr)T_\xi(\ell)\,\overline{T_\xi(\ell-\ell_0)},
\]
where
\[
T_\xi(\ell):=\sum_{\substack{x\bmod p^s\\(u+1)\beta x^u\equiv\ell\bmod p^s}}\mathbf 1_{\mathcal{X}_p}(x)\,
e\Bigl(\frac{\bar a_p(\beta x^{u+1}-\ell x)}{p^{2s}}+\frac{\xi b_1x^u}{p^f}\Bigr)
\]
and $\mathbf 1_{\mathcal{X}_p}(x)$ is $1$ if $x\bmod p\in\mathcal{X}_p$, and $0$ otherwise.
As before, the number $p^sT_\xi(\ell)$ is the complete sum of $e\bigl((p^\gamma\Phi_\xi(n)-\bar a_p\ell n)/p^{2s}\bigr)$ over the
residues $n$ modulo $p^{2s}$ in classes of $\mathcal{X}_p$, where
\[
\Phi_\xi(x):=\bar a_p\beta'x^{u+1}+\xi b_1p^{\,s-\tau_p}x^u,\qquad\beta':=\beta p^{-\gamma};
\]
note that $2s-f-\gamma=s-\tau_p\ge1$. The substitution $n\mapsto n+p^{\epsilon}z$ shows that this sum vanishes unless
$p^\gamma\mid\ell$. Let $\ell=p^\gamma\ell'$. Then
\[
T_\xi(\ell)=p^{\gamma-s}\sum_{y_0\in\mathcal{X}_p}\ \sum_{\substack{n\bmod p^{\epsilon}\\ n\equiv y_0\bmod p}}
e\Bigl(\frac{\Phi_\xi(n)-\bar a_p\ell'n}{p^{\epsilon}}\Bigr).
\]
On the disk $y_0+p\mathbb{Z}_p$ the polynomial $\Phi_\xi$ has type $u+1$, with the constants
$\bar a_p\beta'y_0^{u+1}$ and $y_0^{-1}$, in the sense of the proof of Proposition~\ref{prop:Apairs}; the claim
there, and its proof, apply to every rational number $v$ such that $p$ divides neither the numerators nor the
denominators of $v$ and $v-1$, and to $p>11$, and we use it with $v=u+1$, $N=5$ and $e=\epsilon$. It shows that the inner sum
vanishes unless $(u+1)\beta'y_0^u\equiv\ell'\pmod p$, which holds for at most one $y_0\in\mathcal{X}_p$, and that for
this $y_0$ it equals $p^{\epsilon/2}\,\mathfrak{g}\,e\bigl(\Phi^*_{\xi,y_0}(\bar a_p\ell')/p^{\epsilon}\bigr)$, where
$|\mathfrak{g}|=1$, the number $\mathfrak{g}$ depends only on $p$, $\epsilon$ and $y_0$, and
$\Phi^*_{\xi,y_0}$ is the function $\Phi^*$ of the claim for $\Phi_\xi$ on this disk. By the last assertion of the
claim, the function $z\mapsto\Phi^*_{\xi,y_0}(\bar a_pz)$ is a power series with coefficients in $\mathbb{Z}_p$ on
the disk of the numbers $z\equiv(u+1)\beta'y_0^u\pmod p$, and for $2\le l\le5$ its coefficient of degree $l$ is
congruent modulo $p$ to
\begin{equation}\label{eq:Acancel5}
\upsilon_l\,y_0^{\,u+1-lu},\qquad\text{where}\quad\upsilon_l:=-u\,\bar a_p\beta'\bigl((u+1)\beta'\bigr)^{-l}
\binom{(u+1)/u}{l}
\end{equation}
is a unit that does not depend on $y_0$ and $\xi$. Indeed, the binomial coefficient is the product of $u+1$ and
of the numbers $1-iu$ with $1\le i\le l-2$, divided by $u^l\,l!$; and $p>3k$ divides none of the numbers $u$,
$u+1$, $l!$ and $iu-1$ with $i\le3$, while $u\ge2$. The same applies to $T_\xi(\ell-\ell_0)$, with $\ell'-\ell_0'$ in place of $\ell'$, where
$\ell_0':=\ell_0p^{-\gamma}$ has $v_p(\ell_0')=\rho$; let $y_0'$ be the corresponding element of $\mathcal{X}_p$. As
$\gamma-s+\frac12\epsilon=\frac12\gamma$, we conclude: \emph{if $\Omega_p(\ell)\ne0$, then $p^\gamma\mid\ell$, the
elements $y_0,y_0'\in\mathcal{X}_p$ exist, they depend only on $\ell'$ modulo $p$, and}
\begin{equation}\label{eq:Acancel6}
\Omega_p(\ell)=p^{\gamma}\,\mathfrak{g}\overline{\mathfrak{g}'}\,p^{-f}\sum_{\xi\bmod p^f}e\Bigl(-\frac{\xi r}{p^f}
\Bigr)e\Bigl(\frac{\Psi_\xi(\ell')}{p^{\epsilon-\rho}}\Bigr),
\end{equation}
\emph{where}
\[
\Psi_\xi(z):=p^{-\rho}\Bigl(\Phi^*_{\xi,y_0}(\bar a_pz)-\Phi^*_{\xi,y_0'}\bigl(\bar a_p(z-\ell_0')\bigr)\Bigr).
\]
Here $\epsilon-\rho=2s-\gamma-\rho\ge j+2\ge2$. We claim that $\Psi_\xi$ is a power series with coefficients in
$\mathbb{Z}_p$ on the disk of $\ell'$ whose coefficients of degree $2$, $3$ and $4$ are units. If $\rho\ge1$, then
$y_0'=y_0$, and by the computation in (O2) the coefficient of degree $l$ of $\Psi_\xi$ is congruent to
$(\ell_0'p^{-\rho})(l+1)\upsilon_{l+1}y_0^{\,1-lu}$, a unit for $1\le l\le4$. If $\rho=0$, then
$\ell'\not\equiv\ell'-\ell_0'\pmod p$, so that $y_0^u\not\equiv y_0'^u$ and $y_0\ne y_0'$; by \eqref{eq:Acancel5} the
coefficient of degree $l$ is congruent to $\upsilon_l(y_0^{-e}-y_0'^{-e})$ with $e:=(l-1)u-1$, and for $l=2,3,4$
these exponents are $u-1$, $2u-1$ and $3u-1$, for which $x\mapsto x^e$ is injective on $\mathcal{X}_p$, by the
choice of the partition. This proves the claim. In particular $|\Omega_p(\ell)|\le p^{\gamma}$.

\emph{The sum along the line.} Let $A_{\mathrm n}$ be the product of the numbers $p^{s_p}$ over the primes that are
not core primes, and put
\[
d_{\mathrm c}:=\prod_{p\ \mathrm{core}}p^{\gamma_p},\qquad M_{\mathrm c}:=\prod_{p\ \mathrm{core}}p,\qquad
r_{\mathrm c}:=\prod_{p\ \mathrm{core}}p^{2s_p-\gamma_p-\rho_p},\qquad
d_{\mathrm n}:=\prod_{p\ \text{not core}}p^{\min\{\gamma_p,s_p\}},
\]
and let $\mathfrak{j}_{\mathrm n}$ be the product of the numbers $p^{\min\{j_p,s_p\}}$ over the primes that are not
core primes. We split the integers $\ell$ with $|\ell|<L$ into the residue classes modulo $R_0:=A_{\mathrm n}^2
d_{\mathrm c}$. By \eqref{eq:Acancel4} and the above, the function $\Omega$ vanishes on a class unless
$d_{\mathrm n}d_{\mathrm c}\mid\ell$ there, which leaves at most $A_{\mathrm n}^2/d_{\mathrm n}$ classes. On such a
class write $\ell=\ell_1+R_0n$. The product of the factors $\Omega_p(\ell)$ over the primes that are not core primes
does not depend on $n$, and it is at most $d_{\mathrm n}\mathfrak{j}_{\mathrm n}$ in modulus. We split further
according to the class $y$ of $n$ modulo $M_{\mathrm c}$. For each core prime $p$ the number
$\ell'=\ell p^{-\gamma_p}$ is $\ell_1p^{-\gamma_p}$ plus a unit multiple of $n$, so that $y$ determines $\ell'$ modulo
$p$, and by \eqref{eq:Acancel6} the product of the factors $\Omega_p(\ell)$ over the core primes is $d_{\mathrm c}$
times a number of modulus $1$ times a mean, over the tuples $(\xi_p)$ and with coefficients of modulus $1$, of the
products
\[
\prod_{p\ \mathrm{core}}e\Bigl(\frac{\tilde\Psi_p(n)}{p^{2s_p-\gamma_p-\rho_p}}\Bigr),\qquad
\tilde\Psi_p(n):=\Psi_{\xi_p}\bigl((\ell_1+R_0n)p^{-\gamma_p}\bigr),
\]
or else it vanishes for all $n\equiv y\pmod{M_{\mathrm c}}$. The series $\tilde\Psi_p$ have coefficients in
$\mathbb{Z}_p$ on the disk $y+p\mathbb{Z}_p$, and their coefficients of degree $2$, $3$ and $4$ are units. The integers
$n$ in question form a set of at most $2L/R_0+1$ consecutive integers. So, if
\begin{equation}\label{eq:Acancel7}
N:=4L/R_0\ge m^3,
\end{equation}
then $r_{\mathrm c}>1$, and Lemma~\ref{lem:Aseries} applies with the modulus $r_{\mathrm c}$, for every set of
consecutive integers in this range: note that $r_{\mathrm c}\ge A^2/(R_0|r|)\ge A^2/(R_0H)\ge N$, because
$\prod p^{\rho_p}\le|r|\le H\le X/4$. By partial summation, which costs the factor $1+4$ for the weight $W$, and since
$N^{1-(\iota+2)\varkappa}r_{\mathrm c}^{\varkappa}=N^{1-(\iota+1)\varkappa}(r_{\mathrm c}/N)^{\varkappa}\le
N^{1-(\iota+1)\varkappa}X^{\varkappa}$, we obtain from \eqref{eq:Acancel3}
\begin{align*}
|K_r(g)|&\le c_4\frac{X^2}{A^2}\cdot\frac{A_{\mathrm n}^2}{d_{\mathrm n}}\cdot d_{\mathrm n}\mathfrak{j}_{\mathrm n}
\cdot M_{\mathrm c}\,d_{\mathrm c}\cdot N^{1-(\iota+1)\varkappa}X^{\varkappa+\omega/2}\log(3X)\\
&\le c_5\,X^{1+\varkappa+\omega/2}L^{-(\iota+1)\varkappa}\,M_{\mathrm c}\,\mathfrak{j}_{\mathrm n}\,
R_0^{(\iota+1)\varkappa}\log(3X),
\end{align*}
because $A_{\mathrm n}^2d_{\mathrm c}N=4L$ and $X^2L/A^2=\frac14X$. Without the hypothesis \eqref{eq:Acancel7} we
have, by \eqref{eq:Acancel3}, \eqref{eq:Acancel4} and the bound $|\Omega_p|\le p^{\gamma_p}$ for the core primes,
\begin{equation}\label{eq:Acancel8}
|K_r(g)|\le\frac{\pi^4X^2}{A^2}\Bigl(\frac{2L}{d}+1\Bigr)d\,\mathfrak{j}\le c_6\Bigl(X\mathfrak{j}+
\frac{X^2(g,A)\,\mathfrak{j}^2}{A^2}\Bigr),\qquad d:=\prod_{p\mid m}p^{\min\{\gamma_p,s_p\}}\le(g,A)\,\mathfrak{j}.
\end{equation}

\emph{The sum over $g$ and $r$.} Let $G:=(g,A)\,(r,q_D)$. If $p$ is not a core prime and $s_p>j_p$, then
$v_p(q_D)=s_p-j_p\le\max\{\tau_p,\rho_p\}$, so that $p^{s_p}$ divides $p^{j_p}(g,p^{s_p})(r,p^{v_p(q_D)})$; if
$s_p\le j_p$, then $p^{s_p}=p^{\min\{j_p,s_p\}}$. Hence $A_{\mathrm n}\le\mathfrak{j}_{\mathrm n}G_{\mathrm n}$,
where $G_{\mathrm n}$ is the part of $G$ that belongs to the primes that are not core primes, and
$d_{\mathrm c}\le(\mathfrak{j}/\mathfrak{j}_{\mathrm n})(G/G_{\mathrm n})$; thus $R_0\le\mathfrak{j}^2G^2$. Moreover
$M_{\mathrm c}\le\operatorname{rad}(q_D)$, because $s_p>j_p$ for the core primes. So if
$4L\ge m^3\mathfrak{j}^2G^2$, then \eqref{eq:Acancel7} holds, and
\[
|K_r(g)|\le c_5\,X^{1+\varkappa+\omega/2}L^{-(\iota+1)\varkappa}\operatorname{rad}(q_D)\,
\mathfrak{j}^{\,1+2(\iota+1)\varkappa}\,G^{2(\iota+1)\varkappa}\log(3X).
\]
Here $2(\iota+1)\varkappa\le\frac23$. For $0<\theta\le1$ the sum of $(g,A)^\theta$ over $0<|g|<Z$ is at most
$2Z\,d(A)$, and the sum of $(r,q_D)^\theta$ over $0<|r|\le H$ is at most $2H\,d(q_D)$, where $d(\cdot)$ is the number
of divisors; and the number of pairs $(g,r)$ in these ranges with $G>G_0$ is at most $4ZH\,d(A)d(q_D)/G_0$, for every
$G_0>0$. We use the last bound with $G_0:=2L^{1/2}m^{-3/2}\mathfrak{j}^{-1}$ and \eqref{eq:Acancel8} for these pairs.
As $d(A)d(q_D)\le(k+1)^{2J}$ and $\log(3X)\ll X^{\varepsilon}$, it follows from \eqref{eq:Acancel2} that the terms
with $g\ne0$ contribute to \eqref{eq:Acancel1} at most
\[
c_7^JX^{\varepsilon}H\Bigl(X^{1+\varkappa+\omega/2}L^{-(\iota+1)\varkappa}\operatorname{rad}(q_D)\,
\mathfrak{j}^{\,1+2(\iota+1)\varkappa}+X\mathfrak{j}^2m^{3/2}L^{-1/2}+\frac{X^2\mathfrak{j}^2}{A^2}\Bigr)
=2c_7^JX^{\varepsilon}\,\frac{q_DX}{Y^D}\,\mathcal{E}.
\]
This proves \eqref{eq:Acancel1}, and the lemma.
\end{proof}

\begin{corollary}\label{cor:Acancel}
Let $3\le D\le k-2$ and $\iota\in\{1,2\}$, put $\varkappa:=\varkappa_\iota$, and suppose that $U\ge D-\frac12$, that
$U/(D+1)+\vartheta<1$ and that $(D+3)\vartheta\le\frac14$. Let $0<\omega\le1$, and suppose that every prime factor of
$m$ lies in $(3k,X^\omega]$. Put $U_1:=U/(D+1)$, let $E_1$ and $E_2$ be as in Corollary~\ref{cor:Amv}, and
\begin{align*}
E_5&:=D+1-U+\varkappa\bigl((\iota+1)(2U_1-1)-1\bigr)-\bigl(D+1+2(\iota+1)\varkappa D\bigr)\vartheta,\\
E_6&:=(2D-1)(1-U_1-\vartheta).
\end{align*}
Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon+\omega-\varrho},\qquad\text{where}\quad\varrho:=\frac1{D(D+1)}\min\{1,E_1,E_2,E_5,E_6\}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
If the minimum is not positive, there is nothing to prove; so let $E_6>0$. By \eqref{eq:Asizes} we have
$X^{U_1}\le A\le X^{U_1+\vartheta}$. If $(D+1)A>X$, then $X^{1-U_1-\vartheta}<D+1$, hence
$X^{\varrho}\le X^{E_6}<(D+1)^{2D}$, and the assertion is trivial. So let $(D+1)A\le X$; then
$Y\ge\frac{D}{D+1}X/A\ge\frac12X^{1-U_1-\vartheta}$, and $m\le X$ because $\vartheta<1$. As in the proof of Corollary~\ref{cor:Amv}, the first four terms in Lemma~\ref{lem:Acancel} are
$\ll X^{-E}$ with $E$ equal to $1$, $E_1$, $E_2+1-U_1$ and $E_2$, and the fifth is $\ll X^{-E_6}$. Further, we have $Y^D\ge(\frac D{D+1})^D(X/A)^D$ and $q_DA^D=A^{D+1}/\mathfrak{j}$, where $A^{D+1}=q\prod_pp^{j_p}$, so that
\[
\frac{q_D}{Y^DX}\le\frac{3}{\mathfrak{j}}\,X^{U-D-1}\prod_{p\mid m}p^{j_p}.
\]
In the product of this bound and the first term of $\mathcal{E}$ the prime $p$ occurs with the exponent
$j_p+2(\iota+1)\varkappa\min\{j_p,s_p\}$, and with $1$ more if $p\mid q_D$, that is, if $s_p>j_p$. By the remarks
that follow \eqref{eq:Ajp}, this is at most $D+1+2(\iota+1)\varkappa D$ in all cases: if $e_p=0$, it is
$D+1+2(\iota+1)\varkappa$. As $L\ge\frac14X^{2U_1-1}$, the first term of $\mathcal{E}$ therefore contributes
$\ll X^{-E_5+\omega/2}$. It remains to show that the other two terms of $\mathcal{E}$ do not exceed a constant multiple
of the first, for which it suffices that
\[
m^{3/2}\mathfrak{j}^{\,1-2(\iota+1)\varkappa}\le L^{\frac12-(\iota+1)\varkappa}X^{\varkappa}\qquad\text{and}\qquad
X^{1-\varkappa}L^{(\iota+1)\varkappa}\mathfrak{j}^{\,1-2(\iota+1)\varkappa}\le A^2 .
\]
We have $\mathfrak{j}\le m^D$, $L\le A^2/X$ and $L\ge\frac14X^{2U_1-1}$, and $U_1\ge\frac58$, because
$U\ge D-\frac12$ and $D\ge3$. For $\iota=1$ the two inequalities follow, up to constant factors, from
$(\frac32+\frac13D)\vartheta\le\frac13U_1$ and from $\frac12+\frac13D\vartheta\le\frac43U_1$, and for $\iota=2$
from $(\frac32+\frac47D)\vartheta\le\frac1{14}(8U_1-3)$ and from $\frac57+\frac47D\vartheta\le\frac{11}7U_1$. All
four hold when $U_1\ge\frac58$ and $(D+3)\vartheta\le\frac14$.
\end{proof}

For $\vartheta=0$ and $D\le U\le D+\frac12$ one has $E_1\ge1$ and $E_2\ge1$, and
\[
E_6-E_5=(D-2)(1-U_1)-\eta_{D,\iota}(U),
\]
where
\begin{equation}\label{eq:Aeta}
\begin{gathered}
\eta_{D,\iota}(U):=\varkappa_\iota\Bigl(\frac{2(\iota+1)U}{D+1}-\iota-2\Bigr),\qquad\text{that is,}\\
\eta_{D,1}(U)=\frac{4U-3(D+1)}{6(D+1)},\qquad\eta_{D,2}(U)=\frac{3U-2(D+1)}{7(D+1)} .
\end{gathered}
\end{equation}
On this range $\eta_{D,\iota}(U)\le\eta_{D,\iota}(D+\frac12)\le\frac{D-2}{2(D+1)}\le(D-2)(1-U_1)$; the middle
inequality reads $D-1\le3(D-2)$ for $\iota=1$ and $2D-1\le7(D-2)$ for $\iota=2$. So the saving of
Corollary~\ref{cor:Acancel} is
\[
\frac{\min\{1,\,D+1-U+\eta_{D,\iota}(U)\}}{D(D+1)} .
\]
Thus the saving $1/(D(D+1))$ persists up to the point where $U-D=\eta_{D,\iota}(U)$, and beyond this point the
falling line of Corollary~\ref{cor:Amv} is shifted to the right by $\eta_{D,\iota}(U)$. These are the numbers of
\cite[(P1)]{Dav2026b} when the estimate that is used along the line is the one of a differencing step followed by
completion ($\iota=1$), or of two such steps ($\iota=2$). One has $\eta_{D,1}\ge\eta_{D,2}$ exactly when
$U\ge\frac9{10}(D+1)$. A third differencing step would lead in the same way to the number
$\frac1{30}\bigl(8U/(D+1)-5\bigr)$ in place of $\eta_{D,\iota}(U)$; this is smaller than $\eta_{D,2}(U)$ when
$U/(D+1)>\frac{25}{34}$, and in particular for $U\ge D$, so that nothing would be gained.

\emph{Prime multipliers with cancellation.} In Lemma~\ref{lem:Amult} the hypothesis $4q_D<Y^D$ turns the condition
on the leading coefficients of two centres into the congruence \eqref{eq:Amult1}. It limits the exponent $\beta$ of
the multipliers to $\beta<(D-U)/D$ (Corollary~\ref{cor:Amult}), so that the multipliers are of no use for $U\ge D$.
We now remove this hypothesis, and count the pairs of centres $(n,b)$ and $(n',b')$ for which
$\alpha_D(n,b)-\alpha_D(n',b')\equiv r/q_D\pmod1$ with $r\ne0$ by the method of Lemma~\ref{lem:Acancel}. For
$b\ne b'$ the pairs of frequencies then lie on a line of direction $(b',b)$, which is shorter by the factor $B$, and
the phase along it is a difference of two different dilates of the dual phase. Such a phase can have residue classes
on which one of its Taylor coefficients of degree $2$, $3$ or $4$ is not a unit, so that Lemma~\ref{lem:Aseries}
does not apply; it is replaced by derivative tests in which only the coefficient of degree $\iota+2$ or $\iota+3$ has
to be a unit, up to a common power of $p$ (Lemma~\ref{lem:Adt}), which rest on a local lemma of Airy type
(Lemma~\ref{lem:Aairy}).

For a prime $b\nmid m$ and an integer $n$ we write, as in the proof of Lemma~\ref{lem:Amult},
\[
\alpha_D(n,b):=\frac{b_1b^Dn^u}{q_D},\qquad\alpha_{D-1}(n,b):=\frac{b_2b^{D-1}n^{u+1}}{q_{D-1}} ;
\]
on multiplying the first relation in \eqref{eq:Aderiv} by $b^{D-1}$ one finds, as there, that
\begin{equation}\label{eq:Aderivb}
\alpha_{D-1}(x+Av,b)\equiv\alpha_{D-1}(x,b)+Dv\,\frac{b_1b^{D-1}x^u}{q_D}\pmod1
\end{equation}
for all integers $x$ and $v$. Let $\mathfrak{j}:=A/q_D$ and $L:=A^2/(4X)$, as in Lemma~\ref{lem:Acancel}, and for
real numbers $\tilde b\ge1$ and $\iota\in\{1,2\}$ put, with $\varkappa:=\varkappa_\iota$,
\begin{equation}\label{eq:AEcal}
\begin{gathered}
\mathcal{E}_\iota(\tilde b):=X^{\omega/2}\operatorname{rad}(q_D)\Bigl(X^{\varkappa}L^{-(\iota+1)\varkappa}\,
\mathfrak{j}^{\,1+2(\iota+1)\varkappa}\,\tilde b^{\,-1+(\iota+2)\varkappa}+\mathfrak{s}_\iota(\tilde b)\Bigr)
+\frac{\mathfrak{j}^2N_\iota(\tilde b)^{1/2}}{(L\tilde b)^{1/2}}+\frac{X\mathfrak{j}^2}{A^2},\\
\mathfrak{s}_1(\tilde b):=\frac{m^{1/6}\mathfrak{j}^{11/9}}{(XL)^{1/9}\,\tilde b},\quad
\mathfrak{s}_2(\tilde b):=\frac{m^{1/4}\mathfrak{j}^{22/21}}{X^{1/21}L^{1/42}\,\tilde b},\quad
N_1(\tilde b):=m^3,\quad N_2(\tilde b):=(m^7X\tilde b)^{1/3}.
\end{gathered}
\end{equation}

For a prime $p$, an integer $e\ge1$ and a power series $G\in\mathbb{Z}_p[[y]]$ put
\[
S_G(\lambda):=\sum_{y}e\Bigl(\frac{G(y)-\lambda y}{p^e}\Bigr)\qquad(\lambda\in\mathbb{Z}_p),
\]
the sum over the residues $y$ modulo $p^e$ with $p\mid y$. We use the first two assertions of the claim in the proof
of Proposition~\ref{prop:Apairs} in the following form, which is what its proof shows: \emph{if $\Phi(y_0+y)=\sum_i\alpha_iy^i$
has coefficients in $\mathbb{Z}_p$, if $p$ is odd and $\alpha_2$ is a unit, and if $e\ge2$, then the sum of
$e((\Phi(x)-\ell x)/p^e)$ over $x$ modulo $p^e$ with $x\equiv y_0\pmod p$ vanishes unless
$\ell\equiv\alpha_1\pmod p$, and has modulus $p^{e/2}$ otherwise.}

\begin{lemma}[local sums]\label{lem:Aairy}
Let $p\ge13$ be a prime, let $e\ge2$ be an integer, and let $G(y)=\sum_{l\ge2}g_ly^l$ be a power series in $\mathbb{Z}_p[[y]]$ with $g_2$ or $g_3$ a unit. Then
there are a number $\lambda_*\in p\mathbb{Z}_p$ and finitely many pairs $(\varpi_i,d_i)$ of a real number
$\varpi_i>0$ and an integer $d_i$ with $1\le d_i\le e$ such that, for all $\lambda\in\mathbb{Z}_p$,
\[
|S_G(\lambda)|\le\sum_i\varpi_i\,\mathbf 1_{\lambda\equiv\lambda_*\bmod p^{d_i}},\qquad
\sum_i\varpi_ip^{-d_i}\le2p^{e/2-1},\qquad\sum_i\varpi_i\le2p^{(2e+1)/3}.
\]
If $g_2$ is a unit, one may take $\lambda_*=0$ and the single pair $(p^{e/2},1)$.
\end{lemma}
\begin{proof}
If $g_2$ is a unit, this is the claim just quoted, with $y_0=0$ and $\alpha_1=0$. Let $p\mid g_2$, so that $g_3$ is a
unit. The series $G''(y)=2g_2+6g_3y+\cdots$ has $G''(0)\equiv0\pmod p$ and the unit $6g_3$ as its coefficient of
degree $1$; so it has a unique zero $y_*\in p\mathbb{Z}_p$ (the map $y\mapsto-(G''(y)-6g_3y)/(6g_3)$ is a contraction
of $p\mathbb{Z}_p$). Expanding about $y_*$ we get $G(y_*+t)=g_0^*+g_1^*t+G^*(t)$ with $G^*(t)=\sum_{l\ge3}g_l^*t^l$, where $g_l^*\in\mathbb{Z}_p$ and $g_3^*\equiv g_3\pmod p$; here
$g_1^*=G'(y_*)\in p\mathbb{Z}_p$. Put $\lambda_*:=g_1^*$. Then
$|S_G(\lambda)|=|\mathcal{A}(\lambda-\lambda_*)|$, where $\mathcal{A}(\lambda'):=\sum_te((G^*(t)-\lambda't)/p^e)$,
the sum over $t$ modulo $p^e$ with $p\mid t$. Let $i_1:=\lfloor(e+1)/3\rfloor$, so that $3i_1\ge e-1$ and
$3(i_1-1)\le e-2$. We split the sum according to $i:=v_p(t)$ for $i<i_1$, and collect the $t$ with $p^{i_1}\mid t$
in a sum $\mathcal{R}$.

\emph{The terms with $v_p(t)=i$, where $1\le i<i_1$.} Write $t=p^i\tau$, where $\tau$ runs over the units modulo $p^{e-i}$.
Then $G^*(t)=p^{3i}\Gamma(\tau)$ with $\Gamma(\tau):=\sum_{l\ge3}g_l^*p^{(l-3)i}\tau^l$, a series with coefficients
in $\mathbb{Z}_p$ that converges on $\mathbb{Z}_p$. Write $\tau=\tau_0+p^{e-3i}z$ with $\tau_0$ modulo $p^{e-3i}$
and $z$ modulo $p^{2i}$. Then $p^{3i}\Gamma(\tau)\equiv p^{3i}\Gamma(\tau_0)\pmod{p^e}$, and the sum over $z$ of
$e(-\lambda'z/p^{2i})$ is $p^{2i}$ if $p^{2i}\mid\lambda'$, and $0$ otherwise. So the terms in question contribute
$p^{2i}$ times the sum of $e((\Gamma(\tau_0)-\lambda''\tau_0)/p^{e-3i})$ over the units $\tau_0$ modulo $p^{e-3i}$,
where $\lambda'':=\lambda'p^{-2i}$, and nothing unless $p^{2i}\mid\lambda'$. On the disk $c+p\mathbb{Z}_p$, with $c$ a
unit, the coefficients of degree $1$ and $2$ of $\Gamma$ are congruent to $3g_3^*c^2$ and $3g_3^*c$ modulo $p$. As
$e-3i\ge2$, the quoted claim shows that the part of the sum with $\tau_0\equiv c\pmod p$ vanishes unless
$3g_3^*c^2\equiv\lambda''\pmod p$, which holds for at most two classes $c$, and that it has modulus $p^{(e-3i)/2}$
otherwise. Hence these terms contribute at most $2p^{(e+i)/2}$ in modulus, and nothing unless $p^{2i}\mid\lambda'$.

\emph{The sum $\mathcal{R}$.} If $3i_1\ge e$, then $G^*(t)\equiv0\pmod{p^e}$ for $p^{i_1}\mid t$, and $\mathcal{R}$ is
$p^{e-i_1}$ if $p^{e-i_1}\mid\lambda'$, and $0$ otherwise. If $3i_1=e-1$, then
$G^*(p^{i_1}\tau)\equiv p^{e-1}g_3^*\tau^3\pmod{p^e}$, because $4i_1\ge e$; here $\tau$ runs modulo $p^{2i_1+1}$,
and writing $\tau=\tau_0+pz$ with $z$ modulo $p^{2i_1}$ we see as before that $|\mathcal{R}|\le p^{2i_1+1}$, and
that $\mathcal{R}=0$ unless $p^{2i_1}\mid\lambda'$.

So the first inequality holds with the pairs $(2p^{(e+i)/2},2i)$ for $1\le i<i_1$ and one more pair $(\varpi,d)$,
which is $(p^{e-i_1},e-i_1)$ if $e\not\equiv1\pmod3$ and $(p^{2i_1+1},2i_1)$ if $e\equiv1\pmod 3$. In the first
case $\varpi p^{-d}=1$ and $\varpi\le p^{2e/3}$; in the second, one has $e\ge4$ and $\varpi p^{-d}=p\le p^{e/2-1}$, while $\varpi=p^{(2e+1)/3}$. The other pairs contribute at most $2p^{e/2-3/2}/(1-p^{-3/2})\le0.57\,p^{e/2-1}$ to the
second sum, and, as $i_1-1\le\frac13(e-2)$, at most
$2p^{(2e-1)/3}/(1-p^{-1/2})\le0.51\,p^{(2e+1)/3}$ to the third. Adding up gives the second and the third
inequality. All $d_i$ lie in $[1,e]$.
\end{proof}

\begin{lemma}[completion]\label{lem:Acomp}
Let $r>1$ be an integer whose prime factors are at least $13$, put $\epsilon_p:=v_p(r)$ and $M:=\operatorname{rad}(r)$, and let $y_0\in\mathbb{Z}$. For every prime $p\mid M$ let
\[
\Phi_p(y_0+y)=\beta_{p,0}+\beta_{p,1}y+p^{c_p}G_p(y),
\]
where $\beta_{p,0},\beta_{p,1}\in\mathbb{Z}_p$, the number $c_p\ge0$ is an integer and $G_p(y)=\sum_{l\ge2}g_{p,l}y^l\in\mathbb{Z}_p[[y]]$. Let $\mathcal{A}$ be the set of the primes with
$c_p\le\epsilon_p-2$, and suppose that for $p\in\mathcal{A}$ one of $g_{p,2}$ and $g_{p,3}$ is a unit; put
$e_p:=\epsilon_p-c_p$ for $p\in\mathcal{A}$, and let $\mathcal{A}'$ be the set of the $p\in\mathcal{A}$ for which
$g_{p,2}$ is not a unit. Let $N\ge1$, and let $\mathcal{J}$ be a set of at most $N$ consecutive integers. Then
\[
\Bigl|\sum_{\substack{n\in\mathcal{J}\\ n\equiv y_0\bmod M}}\prod_{p\mid M}e\Bigl(\frac{\Phi_p(n)}{p^{\epsilon_p}}
\Bigr)\Bigr|\le2N\prod_{p\in\mathcal{A}\setminus\mathcal{A}'}p^{-e_p/2}\prod_{p\in\mathcal{A}'}2p^{-(e_p-1)/3}
+(2+\log r)\prod_{p\in\mathcal{A}}2p^{\,e_p/2-1}.
\]
\end{lemma}
\begin{proof}
Let $\psi(n)$ be the summand for $n\equiv y_0\pmod M$, and $0$ otherwise; it has period $r$. As in (O1) of Proposition~\ref{prop:Apairs}, the coefficient $\widehat\psi(\ell):=r^{-1}\sum_{n\bmod r}\psi(n)e(-\ell n/r)$ equals
$r^{-1}\prod_pS_p(\bar u_p\ell)$, where $\bar u_p$ is the inverse of $r/p^{\epsilon_p}$ modulo $p^{\epsilon_p}$ and
$S_p(\ell)$ is the sum of $e((\Phi_p(x)-\ell x)/p^{\epsilon_p})$ over $x$ modulo $p^{\epsilon_p}$ with
$x\equiv y_0\pmod p$; and the sum of the lemma is $\sum_\ell\widehat\psi(\ell)\,\mathcal{G}(\ell/r)$, where $\ell$
runs over the integers in $(-\frac r2,\frac r2]$ and $|\mathcal{G}(\zeta)|\le\min\{N+1,1/(2|\zeta|)\}$.

Fix $p$, and write $\epsilon,c,G,\beta_1$ for $\epsilon_p,c_p,G_p,\beta_{p,1}$. With $x=y_0+y$, the number $|S_p(\ell)|$ is the modulus of the sum of $e(((\beta_1-\ell)y+p^cG(y))/p^\epsilon)$ over $y$ modulo $p^\epsilon$ with $p\mid y$. If
$p\notin\mathcal{A}$, then $p^cG(y)\in p^{c+2}\mathbb{Z}_p\subseteq p^{\epsilon+1}\mathbb{Z}_p$, so that
$|S_p(\ell)|=p^{\epsilon-1}$ if $\ell\equiv\beta_1\pmod{p^{\epsilon-1}}$, and $S_p(\ell)=0$ otherwise. Let
$p\in\mathcal{A}$, and write $y=y_1+p^{\epsilon-c}z$ with $y_1$ modulo $p^{\epsilon-c}$ and $z$ modulo $p^c$. Then
$p^cG(y)\equiv p^cG(y_1)\pmod{p^\epsilon}$, the sum over $z$ is $p^c$ if $\ell\equiv\beta_1\pmod{p^c}$ and $0$
otherwise, and for $\ell=\beta_1+p^c\lambda$ we get $|S_p(\ell)|=p^c|S_{G}(\lambda)|$, with $e=\epsilon-c\ge2$ in
the definition of $S_G$. By Lemma~\ref{lem:Aairy} there are pairs $(\varpi_{p,i},d_{p,i})$ and a class $\kappa_p$
with
\[
p^{-\epsilon}|S_p(\bar u_p\ell)|\le p^{-e_p}\sum_i\varpi_{p,i}\,\mathbf 1_{\ell\equiv\kappa_p\bmod p^{c_p+d_{p,i}}},
\]
and a single pair $(p^{e_p/2},1)$ if $p\notin\mathcal{A}'$. Multiplying out, we find that $|\widehat\psi(\ell)|$ is
at most the sum, over the tuples $\mathbf i=(i_p)_{p\in\mathcal{A}}$, of
$w_{\mathbf i}\mathbf 1_{\ell\equiv\kappa_{\mathbf i}\bmod Q_{\mathbf i}}$, where
\[
w_{\mathbf i}:=\prod_{p\notin\mathcal{A}}p^{-1}\prod_{p\in\mathcal{A}}p^{-e_p}\varpi_{p,i_p},\qquad
Q_{\mathbf i}:=\prod_{p\notin\mathcal{A}}p^{\epsilon_p-1}\prod_{p\in\mathcal{A}}p^{c_p+d_{p,i_p}},
\]
and $Q_{\mathbf i}$ divides $r$. A residue class modulo $Q$ contains at most one integer $\ell$ with
$|\ell|<\frac12Q$, and for $t\ge1$ at most two with $(t-\frac12)Q\le|\ell|<(t+\frac12)Q$; hence, for $Q\mid r$, we have
\[
\sum_{\substack{|\ell|\le r/2\\ \ell\equiv\kappa\bmod Q}}\min\Bigl\{N+1,\frac r{2|\ell|}\Bigr\}\le
N+1+\sum_{1\le t\le\frac r{2Q}+\frac12}\frac{2r}{(2t-1)Q}\le2N+\frac rQ(2+\log r).
\]
Since $r/Q_{\mathbf i}=\prod_{p\notin\mathcal{A}}p\prod_{p\in\mathcal{A}}p^{e_p-d_{p,i_p}}$, the sum of the lemma is
at most
\[
2N\prod_{p\in\mathcal{A}}\Bigl(p^{-e_p}\sum_i\varpi_{p,i}\Bigr)+(2+\log r)\prod_{p\in\mathcal{A}}
\Bigl(\sum_i\varpi_{p,i}p^{-d_{p,i}}\Bigr),
\]
and the bounds of Lemma~\ref{lem:Aairy} give the assertion.
\end{proof}

\begin{lemma}[derivative tests for power series]\label{lem:Adt}
Let $0<\omega\le1$, and suppose that $m\le X$ and that every prime factor of $m$ lies in $[13,X^\omega]$. Let
$\iota\in\{1,2\}$ and $l_0:=\iota+2$. Let $r>1$ be a natural number all of whose prime factors divide $m$, with
$\epsilon_p:=v_p(r)\ge2$ for $p\mid r$, and $M:=\operatorname{rad}(r)$. Let $y_0\in\mathbb{Z}$, and for every prime
$p\mid M$ let $\Psi_p(y_0+y)=\sum_{l\ge0}\alpha_{p,l}y^l$ be a power series with coefficients in $\mathbb{Z}_p$ and
$a_p\ge0$ an integer such that
\begin{itemize}
\item[(i)] $p^{a_p}\mid\alpha_{p,l}$ for all $l\ge l_0$, and
\item[(ii)] if $a_p\le\epsilon_p-2$, then $\alpha_{p,l_0}p^{-a_p}$ or $\alpha_{p,l_0+1}p^{-a_p}$ is a unit.
\end{itemize}
Let $r_*$ be the product of the numbers $p^{\epsilon_p-a_p}$ over the primes with $a_p\le\epsilon_p-2$. Let
$N\ge1$, let $\mathcal{J}$ be a set of at most $N$ consecutive integers, and
\[
T:=\sum_{\substack{n\in\mathcal{J}\\ n\equiv y_0\bmod M}}\ \prod_{p\mid M}e\Bigl(\frac{\Psi_p(n)}{p^{\epsilon_p}}
\Bigr).
\]
\begin{itemize}
\item[(a)] Let $\iota=1$. For every natural number $B_0$ with $M\mid B_0$ and $B_0\le N$, one has
\[
|T|^2\le\frac{12NB_0}{M^2}+4^J\Bigl(12N^2M^{1/3}R^{-1/3}+6N(2+\log r)R^{1/2}\Bigr),\qquad
R:=\frac{r_*}{(r_*,B_0)} .
\]
\item[(b)] Let $\iota=1$, and suppose that $a_p\le\epsilon_p-2$ for all $p\mid M$ and that $m^3\le N\le r_*$. Then
\[
|T|^2\le4^J\,12\log(3r)\,X^{\omega}\Bigl(Nr_*^{1/3}+N^2m^{1/3}r_*^{-2/9}\Bigr).
\]
\item[(c)] Let $\iota=2$, and suppose that $a_p\le\epsilon_p-2$ for all $p\mid M$, that $m^7\le N\le r_*$ and that
$m^7r_*\le N^4$. Then
\[
|T|^2\le4^J\,42\log(3r)\,X^{\omega}\Bigl(N^{10/7}r_*^{1/7}+N^{43/21}m^{1/2}r_*^{-2/21}\Bigr).
\]
\end{itemize}
\end{lemma}

When all the coefficients $\alpha_{p,l}$ with $2\le l\le\iota+2$ are units, (i) and (ii) hold with $a_p=0$, and the
first terms in (b) and (c) are, up to the factors $4^J$, the squares of the bounds of Lemma~\ref{lem:Aseries}; the second terms
come from stationary points of the differenced sums, which Lemma~\ref{lem:Aseries} excludes by its hypothesis on the coefficients
of lower degree.

\begin{proof}
By the proof of (O2) in Proposition~\ref{prop:Apairs}, applied to the single sum $T$ (before Cauchy's inequality
over $c$ is used): if $M\mid B_0\le N$ and
$H:=\lfloor N/B_0\rfloor$, then
\begin{equation}\label{eq:Adiffone}
|T|^2\le\frac{3N}{MH}\Bigl(\frac{2N}M+\sum_{0<|h|<H}|T_h|\Bigr)\le\frac{12NB_0}{M^2}+\frac{3N}H\sum_{0<|h|<H}|T_h|,
\end{equation}
where $T_h$ is the sum of $\prod_pe((\Psi_p(n+hB_0)-\Psi_p(n))/p^{\epsilon_p})$ over the integers
$n\equiv y_0\pmod M$ with $n,n+hB_0\in\mathcal{J}$. Fix $h$ and $p$, and put $j:=v_p(hB_0)\ge1$ and $a:=a_p$. Then
\[
\Psi_p(y_0+y+hB_0)-\Psi_p(y_0+y)=\sum_{i\ge0}\gamma_iy^i,\qquad\gamma_i=\sum_{l>i}\binom li\alpha_{p,l}(hB_0)^{l-i}.
\]
By (i), for $i\ge l_0-1$ every term of $\gamma_i$ is divisible by $p^{a+j}$, and all terms but the first by
$p^{a+2j}$; so $p^{a+j}\mid\gamma_i$ and
$\gamma_ip^{-a-j}\equiv(i+1)\,\alpha_{p,i+1}p^{-a}\,(hB_0p^{-j})\pmod p$ for these $i$. Here $i+1\le5<p$ for
$i\le l_0$. Hence, if (ii) applies to $p$:
\begin{equation}\label{eq:Ashift}
\text{$\gamma_{l_0-1}p^{-a-j}$ or $\gamma_{l_0}p^{-a-j}$ is a unit, and $p^{a+j}\mid\gamma_i$ for all $i\ge l_0-1$.}
\end{equation}
Indeed, if $\alpha_{p,l_0}p^{-a}$ is not a unit, then $\gamma_{l_0-1}p^{-a-j}\equiv0$, and
\[
\gamma_{l_0}p^{-a-j}\equiv(l_0+1)\alpha_{p,l_0+1}p^{-a}(hB_0p^{-j})
\]
is a unit.

(a) Let $\iota=1$. By \eqref{eq:Ashift} the series of $T_h$ at $p$ has the form of Lemma~\ref{lem:Acomp} with
$c_p:=a_p+j_p$, where $j_p:=v_p(hB_0)$: for the primes to which (ii) applies, one of $g_{p,2},g_{p,3}$ is a unit, and
for the others $c_p\ge\epsilon_p$. So Lemma~\ref{lem:Acomp} applies, with $\mathcal{A}$ the set of the primes with
$a_p+j_p\le\epsilon_p-2$. Put $\beta_p:=v_p(B_0)\ge1$ and $E_p:=\epsilon_p-a_p-\beta_p$, so that
$R=\prod_{E_p\ge1}p^{E_p}$ and $e_p=E_p-v_p(h)$ for $p\in\mathcal{A}$. In the first term of
Lemma~\ref{lem:Acomp} the factor of a prime $p\in\mathcal{A}$ is at most
$2p^{-(e_p-1)/3}=2p^{1/3}p^{-(E_p-v_p(h))/3}$; and if $p\notin\mathcal{A}$ and $E_p\ge1$, then
$v_p(h)\ge E_p-1$, so that $1\le2p^{1/3}p^{-(E_p-\min\{v_p(h),E_p\})/3}$. In the second term the factor of
$p\in\mathcal{A}$ is at most $2p^{E_p/2}$. Therefore
\[
|T_h|\le2N\,2^JM^{1/3}R^{-1/3}(h,R)^{1/3}+(2+\log r)\,2^JR^{1/2}.
\]
The sum of $(h,R)^{1/3}$ over $0<|h|<H$ is at most $2H\sum_{d\mid R}d^{-2/3}\le2H\,2^J$, and (a) follows
from \eqref{eq:Adiffone}.

(b) If $r_*^{1/3}X^\omega>N$, the bound exceeds $N^2$. Otherwise $\operatorname{rad}(r_*)=M\le m\le N^{1/3}\le
r_*^{1/3}$, and multiplying $M$ by prime factors of $r_*$ as long as the product is less than $r_*^{1/3}$ we obtain
$B_0$ with $M\mid B_0\mid r_*$ and $r_*^{1/3}\le B_0<r_*^{1/3}X^\omega\le N$. Then
$r_*^{2/3}X^{-\omega}<R=r_*/B_0\le r_*^{2/3}$, and (a) gives the bound
\[
4^JX^\omega\bigl((24+6\log r)Nr_*^{1/3}+12N^2m^{1/3}r_*^{-2/9}\bigr);
\]
here $24+6\log r\le12\log(3r)$.

(c) Put $B_*:=N^{3/7}r_*^{1/7}$. If $B_*X^\omega>N$, the bound exceeds $N^2$; so let $B_*X^\omega\le N$. The
hypotheses give
\begin{equation}\label{eq:Afacts}
M\le m\le N^{1/7}\le B_*\le r_*^{4/7},\qquad mB_*\le N,\qquad MN\le B_*^2,\qquad(r_*/B_*)^{1/3}=B_*^2/N ;
\end{equation}
the second is $m^7r_*\le N^4$, and the third follows from $M^7N\le N^2\le r_*^2$. As in (b) there is $B_0$ with
$M\mid B_0\mid r_*$ and $B_*\le B_0<B_*X^\omega\le N$; put $r_0:=r_*/B_0$, so that
$r_0^{1/3}\le B_*^2/N$ and $r_0>r_*/(B_*X^\omega)$, and $E_p:=v_p(r_0)$. We use \eqref{eq:Adiffone}. By
\eqref{eq:Ashift} with $l_0=4$, the sum $T_h$ satisfies (i) and (ii) for $\iota=1$ with the numbers $a_p+j_p$ in
place of $a_p$, and the corresponding number $r_*$ is
\[
r_h:=\prod_{p\,:\,E_p-v_p(h)\ge2}p^{E_p-v_p(h)},\qquad\text{a divisor of }r_0 .
\]
We apply (a) to $T_h$ with a number $B'=MB''$, where $B''$ divides $r_h/\operatorname{rad}(r_h)$ and is chosen as
follows: $B''=1$ if $r_h=1$; otherwise we multiply by prime factors, starting from $B''=1$, as long as
$\operatorname{rad}(r_h)B''<r_h/r_0^{2/3}$. Then $R'=r_h/(r_h,B')=r_h/(\operatorname{rad}(r_h)B'')\le r_0^{2/3}$;
moreover $B''\le\max\{1,X^\omega r_0^{1/3}\}\le\max\{1,X^\omega B_*^2/N\}$, and either $B''=1$ and
$R'\ge r_h/M$, or $R'>r_0^{2/3}X^{-\omega}$. By \eqref{eq:Afacts}, we have
\[
B'\le\max\{m,(mB_*)(X^\omega B_*)/N\}\le N,\qquad12NB'/M^2\le12NB''\le12B_*^2X^\omega,
\]
and $R'^{1/2}\le r_0^{1/3}\le B_*^2/N$. So (a) gives
\[
|T_h|^2\le\bigl(12X^\omega+4^J6(2+\log r)\bigr)B_*^2+4^J12N^2M^{1/3}\bigl(r_0^{-2/9}X^{\omega/3}
+M^{1/3}r_h^{-1/3}\bigr).
\]
Next, we have $r_0/r_h=\prod_pp^{c_p(h)}$, where $c_p(h)=v_p(h)$ if $v_p(h)\le E_p-2$ and $c_p(h)=E_p$ otherwise. The
primes with $E_p\le1$ contribute at most $M$ to this product. For the others, the condition $c_p(h)=d\ge1$ implies that
$p^{\max\{d-1,1\}}\mid h$; so the sum over $0<|h|<H$ of the product of the numbers $p^{c_p(h)/6}$ over the primes
with $E_p\ge2$ is at most
\[
2H\prod_p\Bigl(1+\sum_{d\ge1}p^{d/6-\max\{d-1,1\}}\Bigr)\le2H\,2^J,\qquad\text{whence}\qquad
\sum_{0<|h|<H}r_h^{-1/6}\le2H\,2^JM^{1/6}r_0^{-1/6}.
\]
Taking square roots and summing we get, since $12X^\omega+12+6\log r\le12X^\omega\log(3r)$ and
$r_0^{-1/6}\le r_0^{-1/9}$,
\[
\frac{3N}H\sum_{0<|h|<H}|T_h|\le4^J\Bigl(21\,NB_*X^{\omega/2}\log^{1/2}(3r)+42\,N^2m^{1/2}r_0^{-1/9}
X^{\omega/6}\Bigr).
\]
Finally $r_0^{-1/9}<(B_*X^\omega/r_*)^{1/9}=N^{1/21}r_*^{-2/21}X^{\omega/9}$ and
$NB_*=N^{10/7}r_*^{1/7}$, and (c) follows from \eqref{eq:Adiffone}.
\end{proof}

\begin{lemma}[cancellation for two multipliers]\label{lem:Atwo}
Let $3\le D\le k-2$ and $B\ge2$, put $Y:=\lfloor X/(2AB)\rfloor$, and suppose that $(2D+2)AB\le X$, that $m^{14}\le X$
and that every prime factor of $m$ lies in $(3k,X^\omega]$, where $0<\omega\le1$. Let $b,b'$ be primes in $[B,2B)$
that do not divide $m$, and put $\tilde b:=B$ if $b\ne b'$ and $\tilde b:=1$ if $b=b'$. Let $\mathcal{V}$ be a set of
pairwise equivalent integers $n$ with $(n,m)=1$ and $|n|\le X$, put $H:=2q_DY^{-D}$, and for an integer $r\ne0$ let
$\mathcal{N}(r)$ be the number of pairs $(n,n')\in\mathcal{V}^2$ with
\[
b_1(b^Dn^u-b'^Dn'^u)\equiv r\pmod{q_D}\qquad\text{and}\qquad
\|\alpha_{D-1}(n,b)-\alpha_{D-1}(n',b')\|\le2Y^{1-D}.
\]
Let $\iota\in\{1,2\}$. Then, for every $\varepsilon>0$, with $\mathcal{E}_\iota$ as in \eqref{eq:AEcal}, one has
\[
\sum_{0<|r|\le H}\mathcal{N}(r)\le c_1^JX^{\varepsilon}\Bigl(\frac{X^2}{Y^{2D-1}}+\frac{q_DX}{Y^D}\,
\mathcal{E}_\iota(\tilde b)\Bigr).
\]
\end{lemma}
\begin{proof}
We indicate what changes in the proof of Lemma~\ref{lem:Acancel}. Here $Y\ge D+1\ge4$, and
$Y\ge DX/(2(D+1)AB)$ and $H<A\le X/8$.

\emph{Weights, and the term $g=0$.} With $w$, $Z$ and $\mathbf 1_{\mathcal{X}}$ as there, where $Z=\lfloor Y^{D-1}/4\rfloor$, we have
\[
\mathcal{N}(r)\le\frac{\pi^2}{4Z}\sum_{|g|<Z}|K_r(g)|,
\]
where now
\[
K_r(g):=\sum_{\substack{n,n'\in\mathbb{Z}\\ b_1(b^Dn^u-b'^Dn'^u)\equiv r\bmod q_D}}w(n)w(n')\,
\mathbf 1_{\mathcal{X}}(n)\mathbf 1_{\mathcal{X}}(n')\,e\bigl(g(\alpha_{D-1}(n,b)-\alpha_{D-1}(n',b'))\bigr).
\]
For given $n$ and $r$ the integers $n'$ with $\mathbf 1_{\mathcal{X}}(n')=1$ that occur lie in one residue class
modulo $q_D$, as $p\nmid b'$ for $p\mid m$; so $K_r(0)\le\pi^4X(X/q_D+1)$, and the terms with $g=0$ contribute at
most $c_2X^2Y^{1-2D}$ to the sum over $r$, as before.

\emph{Completion.} Let $g\ne0$ and $r\ne0$. For a prime $\mathfrak{b}\nmid m$ and $c$ modulo $q_D$ let
\[
\psi^{\mathfrak{b}}_c(n):=\mathbf 1_{\mathcal{X}}(n)\,\mathbf 1_{b_1\mathfrak{b}^Dn^u\equiv c\bmod q_D}\,
e\bigl(g\,\alpha_{D-1}(n,\mathfrak{b})\bigr),\qquad
\widehat\psi^{\mathfrak{b}}_c(\ell):=\frac1{A^2}\sum_{n\bmod A^2}\psi^{\mathfrak{b}}_c(n)\,e\Bigl(-\frac{\ell n}{A^2}
\Bigr);
\]
the function $\psi^{\mathfrak{b}}_c$ has period $A^2$. Writing
$n=x+Av$ and using \eqref{eq:Aderivb} we find that the sum over $v$ vanishes unless
$\mathfrak{j}gDb_1\mathfrak{b}^{D-1}x^u\equiv\ell\pmod A$; multiplying by $\mathfrak{b}$, and since
$\mathfrak{j}q_D=A$, this is the condition $\mathfrak{j}gDc\equiv\mathfrak{b}\ell\pmod A$. Hence
\begin{gather*}
\widehat\psi^{\mathfrak{b}}_c(\ell)=\frac1A\,\mathbf 1_{\mathfrak{j}gDc\equiv\mathfrak{b}\ell\bmod A}\,
\Lambda_{\mathfrak{b}}(c,\ell),\\
\Lambda_{\mathfrak{b}}(c,\ell):=
\sum_{\substack{x\bmod A\\ b_1\mathfrak{b}^Dx^u\equiv c\bmod q_D}}\mathbf 1_{\mathcal{X}}(x)\,
e\Bigl(g\,\alpha_{D-1}(x,\mathfrak{b})-\frac{\ell x}{A^2}\Bigr).
\end{gather*}
As $K_r(g)$ is the sum over $c$ of the numbers
\[
\Bigl(\sum_nw(n)\psi^b_c(n)\Bigr)\overline{\Bigl(\sum_nw(n)\psi^{b'}_{c-r}(n)\Bigr)},
\]
a pair of frequencies $(\ell,\ell_2)$ contributes only if $b\ell-b'\ell_2\equiv\ell_0\pmod A$, where
$\ell_0:=\mathfrak{j}Dgr$. Only frequencies with $|\ell|<L$ and $|\ell_2|<L$ occur, so that
\[
|b\ell-b'\ell_2|<4BL=A^2B/X,\qquad|\ell_0|<\mathfrak{j}DZH\le DA/(2Y)\le(D+1)A^2B/X.
\]
As $(D+2)AB<X$, the congruence is an equation, and
\begin{equation}\label{eq:AKtwo}
K_r(g)=\frac{\pi^4X^2}{A^2}\sum_{\substack{|\ell|,|\ell_2|<L\\ b\ell-b'\ell_2=\ell_0}}W(\ell,\ell_2)\,
\Omega(\ell,\ell_2),\qquad W(\ell,\ell_2):=\Bigl(1-\frac{|\ell|}L\Bigr)\Bigl(1-\frac{|\ell_2|}L\Bigr),
\end{equation}
where $\Omega(\ell,\ell_2)$ is the sum of $\Lambda_b(c,\ell)\overline{\Lambda_{b'}(c-r,\ell_2)}$ over the $c$ modulo
$q_D$ with $\mathfrak{j}gDc\equiv b\ell\pmod A$. The solutions of $b\ell-b'\ell_2=\ell_0$ are
$(\ell,\ell_2)=(\ell^*,\ell_2^*)+t\,(\tilde b',\tilde b'')$ with $t\in\mathbb{Z}$, where
$(\tilde b',\tilde b'')=(b',b)$ if $b\ne b'$ and $(1,1)$ if $b=b'$ (and there are none if $b=b'\nmid\ell_0$). So in
\eqref{eq:AKtwo} the parameter $t$ runs over a set $\mathcal{T}$ of fewer than $2L/\tilde b+1$ consecutive integers,
and as a function of $t$ the weight $W$ takes values in $[0,1]$ and has total variation at most $4$.

\emph{Local factors.} Put $\beta:=g\,b_2A^2/q_{D-1}$, $\tau_p:=v_p(g)$, $\rho_p:=v_p(r)$ and $\gamma_p:=\tau_p+j_p$, and let $\bar a_p$ be as in the proof of Lemma~\ref{lem:Acancel}; thus $v_p(\beta)=\gamma_p$ and $(u+1)\beta=\mathfrak{j}gDb_1$.
Then $\Omega=\prod_{p\mid m}\Omega_p$ with
\[
\Omega_p(\ell,\ell_2):=\sum_{(x,x')}e\Bigl(\frac{\bar a_p\bigl(\beta b^{D-1}x^{u+1}-\ell x-\beta b'^{D-1}x'^{u+1}
+\ell_2x'\bigr)}{p^{2s}}\Bigr),
\]
the sum over the pairs of residues modulo $p^s$ in classes of $\mathcal{X}_p$ with
\begin{gather*}
(u+1)\beta b^{D-1}x^u\equiv\ell,\quad(u+1)\beta b'^{D-1}x'^u\equiv\ell_2\pmod{p^s},\\
b_1(b^Dx^u-b'^Dx'^u)\equiv r\pmod{p^{v_p(q_D)}};
\end{gather*}
the second congruence follows from the other two and $b\ell-b'\ell_2=\ell_0$. As before, we have
\begin{equation}\label{eq:Atrivtwo}
|\Omega_p|\le p^{\min\{\gamma_p,s\}+\min\{j,s\}},\qquad\Omega_p(\ell,\ell_2)=0\ \text{ unless }\
p^{\min\{\gamma_p,s\}}\mid\ell\ \text{and}\ p^{\min\{\gamma_p,s\}}\mid\ell_2 .
\end{equation}
Let $p$ be a core prime, that is, one with $s>\gamma_p$ and $s>\rho_p+j$, and write $\gamma$, $\rho$, $f=s-j$ and $\epsilon=2s-\gamma$ as there. Detecting the third congruence by characters, and arguing as there for each of the two multipliers, we
get: if $\Omega_p(\ell,\ell_2)\ne0$, then $\ell=p^\gamma\ell'$ and $\ell_2=p^\gamma\ell_2'$, there are unique
$y_0,y_0'\in\mathcal{X}_p$ with $(u+1)\beta'b^{D-1}y_0^u\equiv\ell'$ and
$(u+1)\beta'b'^{D-1}y_0'^u\equiv\ell_2'\pmod p$, where $\beta'=\beta p^{-\gamma}$, and
\begin{equation}\label{eq:AOmtwo}
\Omega_p(\ell,\ell_2)=p^{\gamma}\,\mathfrak{g}\overline{\mathfrak{g}'}\,p^{-f}\sum_{\xi\bmod p^f}
e\Bigl(-\frac{\xi r}{p^f}\Bigr)e\Bigl(\frac{\Phi^{b,*}_{\xi,y_0}(\bar a_p\ell')-\Phi^{b',*}_{\xi,y_0'}(\bar a_p
\ell_2')}{p^{\epsilon}}\Bigr),
\end{equation}
where $|\mathfrak{g}|=|\mathfrak{g}'|=1$, these two numbers do not depend on $\xi$ and depend on $\ell'$ and $\ell_2'$ only through $y_0$ and $y_0'$, and $\Phi^{\mathfrak{b},*}_{\xi,y}$ is the function $\Phi^*$ of the claim in Proposition~\ref{prop:Apairs} for the polynomial
\[
\Phi^{\mathfrak{b}}_\xi(x):=\bar a_p\beta'\mathfrak{b}^{D-1}x^{u+1}+\xi b_1\mathfrak{b}^Dp^{s-\tau_p}x^u
\]
on the disk $y+p\mathbb{Z}_p$. In particular $|\Omega_p|\le p^\gamma$.

\emph{The two dual phases.} Let $\Phi_\xi:=\Phi^{1}_\xi$ be the polynomial of the proof of Lemma~\ref{lem:Acancel}. Then
$\Phi^{\mathfrak{b}}_\xi(x)=\mathfrak{b}^k\Phi_\xi(x/\mathfrak{b})$, because $k-u-1=D-1$. If $x$ is the zero of
$(\Phi^{\mathfrak{b}}_\xi)'-z$ in $y+p\mathbb{Z}_p$, then $\hat x:=x/\mathfrak{b}$ is the zero of
$\Phi_\xi'-\mathfrak{b}^{1-k}z$ in the disk of $\hat y:=y/\mathfrak{b}$, and therefore
\[
\Phi^{\mathfrak{b},*}_{\xi,y}(z)=\mathfrak{b}^k\Phi_\xi(\hat x)-z\,\mathfrak{b}\hat x
=\mathfrak{b}^k\,\Phi^*_{\xi,\hat y}\bigl(\mathfrak{b}^{1-k}z\bigr).
\]
For a unit $\hat y$ let $F_{\hat y}(\zeta):=\Phi^*_{\xi,\hat y}(\bar a_p\zeta)$. As in the proof of Lemma~\ref{lem:Acancel}
(where the claim is now used with $N=6$), one sees that $F_{\hat y}$ is a power series with coefficients in $\mathbb{Z}_p$ on the
disk of the numbers $\zeta\equiv(u+1)\beta'\hat y^u\pmod p$, and its Taylor coefficient $f_l^{\hat y}(\zeta)$ of
degree $l$ at any point $\zeta$ of this disk satisfies
\begin{equation}\label{eq:Atype}
f_l^{\hat y}(\zeta)\equiv\upsilon_l\,\hat y^{-e_l}\pmod p\quad(2\le l\le6),\qquad e_l:=lu-u-1,
\end{equation}
with the numbers $\upsilon_l=-u\bar a_p\beta'((u+1)\beta')^{-l}\binom{(u+1)/u}{l}\in\mathbb{Z}_p$ of \eqref{eq:Acancel5}; they are
units for $l\le5$, and $(l+1)(u+1)\beta'\upsilon_{l+1}=(\kappa_u-l)\upsilon_l$ with $\kappa_u:=(u+1)/u$. Put $\hat y:=y_0/b$ and $\hat y':=y_0'/b'$, and
\[
z_1:=b^{1-k}\ell',\qquad z_2:=b'^{1-k}\ell_2',\qquad\theta:=(b'/b)^k,\qquad\mu:=b^{-k}\ell_0p^{-\gamma},
\]
so that $z_1=\theta z_2+\mu$ with $v_p(\mu)=\rho$, and $z_2\equiv(u+1)\beta'\hat y'^u$ is a unit. The phase in
\eqref{eq:AOmtwo} is
\begin{equation}\label{eq:Aphase}
b^k\bigl(F_{\hat y}(\theta z_2+\mu)-\theta F_{\hat y'}(z_2)\bigr).
\end{equation}

\emph{Taylor coefficients along the line.} If $z_2$ is replaced by $z_2+\sigma w$ with a unit $\sigma$, the
coefficient of $w^l$ in \eqref{eq:Aphase} is $b^k\sigma^l\theta\,\Gamma_l$, where
\[
\Gamma_l:=\theta^{l-1}f_l^{\hat y}(z_1)-f_l^{\hat y'}(z_2).
\]
We claim: \emph{there is an integer $a$ with $0\le a\le\rho$, depending only on $p$, $b$, $b'$, $r$, $g$ and on
$z_2$ modulo $p$, such that $p^a\mid \Gamma_l$ for all $l\ge1$, and such that for each $l\in\{2,3,4\}$ one of $\Gamma_lp^{-a}$ and $\Gamma_{l+1}p^{-a}$ is a unit.}

\emph{Case A:} $\hat y\not\equiv\hat y'\pmod p$. Take $a:=0$. By \eqref{eq:Atype}, we have $\Gamma_l\equiv\upsilon_l(\theta^{l-1}\hat y^{-e_l}-\hat y'^{-e_l})$ for $2\le l\le5$. If $\Gamma_l\equiv \Gamma_{l+1}\equiv0$ for
some $l\in\{2,3,4\}$, then, as $e_{l+1}=e_l+u$, division gives $\theta\equiv(\hat y/\hat y')^u$, and then the first
congruence says that $(\hat y/\hat y')^{u(l-1)-e_l}=\hat y/\hat y'\equiv1$, a contradiction.

\emph{Case B:} $\hat y\equiv\hat y'\pmod p$. Then $F_{\hat y}=F_{\hat y'}=:F$, with Taylor coefficients $f_l$, and
$\Delta:=z_1-z_2=(\theta-1)z_2+\mu$ is divisible by $p$. From the Taylor expansion of $f_l$, we get
\begin{equation}\label{eq:AGl}
\Gamma_l=(\theta^{l-1}-1)f_l(z_2)+\theta^{l-1}\bigl((l+1)f_{l+1}(z_2)\Delta+\Delta^2R_l\bigr),\qquad R_l\in\mathbb{Z}_p .
\end{equation}
Let $a_1:=v_p(\theta-1)\in[0,\infty]$. By \eqref{eq:AGl}, the number $p^{\min\{a_1,v_p(\Delta)\}}$ divides every $\Gamma_l$.
\begin{itemize}
\item[(B0)] $a_1=0$. Take $a:=0$. Then $\Gamma_l\equiv(\theta^{l-1}-1)f_l(z_2)\pmod p$, and $f_l(z_2)$ is a unit for
$l\le5$; if $\Gamma_l\equiv \Gamma_{l+1}\equiv0$, then $\theta^{l-1}\equiv\theta^l\equiv1$, hence $\theta\equiv1$, a
contradiction.
\item[(B1)] $1\le a_1<\rho$. Take $a:=a_1$, and write $\theta=1+p^a\tilde\theta$. Then
$\Delta\equiv p^a\tilde\theta z_2$ and $\theta^{l-1}-1\equiv(l-1)p^a\tilde\theta\pmod{p^{a+1}}$, so that, by
\eqref{eq:Atype} and the relation between $\upsilon_l$ and $\upsilon_{l+1}$,
\[
\Gamma_lp^{-a}\equiv\tilde\theta\bigl((l-1)f_l(z_2)+(l+1)z_2f_{l+1}(z_2)\bigr)\equiv\tilde\theta\,\upsilon_l\hat y^{-e_l}
\bigl(l-1+\kappa_u-l\bigr)=\tilde\theta\,\upsilon_l\hat y^{-e_l}/u,
\]
a unit for $l\le5$.
\item[(B2)] $\rho<a_1$ (then $\rho\ge1$). Take $a:=\rho$. Then $\Delta\equiv\mu\pmod{p^{\rho+1}}$, and
$\Gamma_lp^{-\rho}$ is congruent to $(l+1)f_{l+1}(z_2)\,\mu p^{-\rho}$, which is a unit for $l\le4$.
\item[(B3)] $a_1=\rho=:a\ge1$. With $\tilde\mu:=\mu p^{-a}$ we get in the same way, for $2\le l\le5$,
\[
\Gamma_lp^{-a}\equiv\tilde\theta(l-1)f_l(z_2)+(l+1)f_{l+1}(z_2)(\tilde\theta z_2+\tilde\mu)\equiv
\upsilon_l\hat y^{-e_l}\Bigl(\frac{\tilde\theta}u+(\kappa_u-l)\frac{\tilde\mu}{z_2}\Bigr).
\]
For consecutive $l$ the brackets differ by the unit $\tilde\mu/z_2$, so that they do not both vanish modulo $p$.
\end{itemize}
This proves the claim. (When $b=b'$, one has $\theta=1$, only A and B2 occur, and by the choice of the partition
all the $\Gamma_lp^{-a}$ with $l\le4$ are units; this is the case of Lemma~\ref{lem:Acancel}.)

\emph{The sum along the line.} Define $A_{\mathrm n}$, $d_{\mathrm c}$, $M_{\mathrm c}$, $d_{\mathrm n}$,
$\mathfrak{j}_{\mathrm n}$ and $R_0=A_{\mathrm n}^2d_{\mathrm c}$ as in the proof of Lemma~\ref{lem:Acancel}, and split
$\mathcal{T}$ into the residue classes modulo $R_0$. As $\tilde b'$ and $\tilde b''$ are coprime to $m$, the bound \eqref{eq:Atrivtwo} and the above show that $\Omega$ vanishes on all but at most $A_{\mathrm n}^2/d_{\mathrm n}$ of
them, and that on a class $t=t_1+R_0n$ the product of the factors $\Omega_p$ over the primes that are not core
primes does not depend on $n$ and is at most $d_{\mathrm n}\mathfrak{j}_{\mathrm n}$ in modulus. For a core prime $p$
we have $z_2=\zeta_0+\sigma n$ with $\sigma:=b'^{1-k}\tilde b''R_0p^{-\gamma_p}$, a unit. Split further
according to the class $y$ of $n$ modulo $M_{\mathrm c}$; it determines $z_2$ and $z_1$ modulo $p$, hence
$\hat y$, $\hat y'$, the case, and the number $a=:a_p$ of the claim. By \eqref{eq:AOmtwo} and \eqref{eq:Aphase}, for
$n\equiv y\pmod{M_{\mathrm c}}$ the product of the $\Omega_p$ over the core primes is $d_{\mathrm c}$ times a number
of modulus $1$ times a mean, over the tuples $(\xi_p)$ and with coefficients of modulus $1$, of products
$\prod_{p\ \mathrm{core}}e(\Psi_p(n)/p^{\epsilon_p})$, or it vanishes for all these $n$; here
$\epsilon_p=2s_p-\gamma_p\ge2$, and $\Psi_p$ is a power series with coefficients in $\mathbb{Z}_p$ on
$y+p\mathbb{Z}_p$ whose coefficient of degree $l$ is a unit times $\Gamma_l$. By the claim, these series satisfy (i)
and (ii) of Lemma~\ref{lem:Adt}, for $\iota=1$ and for $\iota=2$, with $a_p\le\rho_p\le\epsilon_p-2$ (recall that
$\epsilon_p-\rho_p\ge j_p+2$ for a core prime). The modulus is $r:=\prod p^{\epsilon_p}=A^2/R_0$, and the number
$r_*$ of that lemma satisfies
\[
\frac{A^2}{R_0\,\varrho}\le r_*\le\frac{A^2}{R_0},\qquad\varrho:=\prod_{p\ \mathrm{core}}p^{\rho_p}\le|r|\le H .
\]
The integers $n$ in question form a set of fewer than $2L/(\tilde bR_0)+1$ consecutive integers. Put
$N:=4L/(\tilde bR_0)$, so that $A^2/R_0=X\tilde bN$, and suppose that
\begin{equation}\label{eq:Along}
N\ge N_\iota(\tilde b).
\end{equation}
Then $N\ge2$; $N\le X\tilde bN/\varrho\le r_*$, because $\varrho\le H\le X$; if $\iota=1$, then $m^3\le N$; and if
$\iota=2$, then $m^7\le N_2(\tilde b)\le N$, because $X\ge m^{14}$, and $m^7r_*\le m^7X\tilde bN\le N^4$. So
Lemma~\ref{lem:Adt}(b) or (c) applies to every set of consecutive integers in this range, and with
$\log(3r)\le3\log(3X)$ it gives
\[
|T|\le c_3\,2^J\log^{1/2}(3X)\,X^{\omega/2}\cdot\begin{cases}
N^{2/3}(X\tilde b)^{1/6}+N^{8/9}m^{1/6}(\varrho/(X\tilde b))^{1/9}&(\iota=1),\\[2pt]
N^{11/14}(X\tilde b)^{1/14}+N^{41/42}m^{1/4}(\varrho/(X\tilde b))^{1/21}&(\iota=2).\end{cases}
\]
By partial summation, as in the proof of Lemma~\ref{lem:Acancel}, and since $X^2R_0/A^2=X/(\tilde bN)$, we obtain from
\eqref{eq:AKtwo}
\[
|K_r(g)|\le5\pi^4\,\frac{X^2}{A^2}\cdot\frac{A_{\mathrm n}^2}{d_{\mathrm n}}\cdot d_{\mathrm n}
\mathfrak{j}_{\mathrm n}\cdot M_{\mathrm c}d_{\mathrm c}\cdot\max|T|=5\pi^4\,\frac{X}{\tilde bN}\,
\mathfrak{j}_{\mathrm n}M_{\mathrm c}\max|T| .
\]
Inserting $N^{-1}=\tilde bR_0/(4L)$ we find that, under \eqref{eq:Along},
\begin{equation}\label{eq:AKbound}
|K_r(g)|\le c_4^J\log(3X)\,X^{1+\omega/2}M_{\mathrm c}\mathfrak{j}_{\mathrm n}\Bigl(X^{\varkappa}
L^{-(\iota+1)\varkappa}R_0^{(\iota+1)\varkappa}\,\tilde b^{\,-1+(\iota+2)\varkappa}+\mathfrak{s}'\Bigr),
\end{equation}
where $\mathfrak{s}':=m^{1/6}(R_0\varrho)^{1/9}/((XL)^{1/9}\tilde b)$ for $\iota=1$ and
$\mathfrak{s}':=m^{1/4}R_0^{1/42}\varrho^{1/21}/(X^{1/21}L^{1/42}\tilde b)$ for $\iota=2$ (here
$\tilde b^{-43/42}\le\tilde b^{-1}$ was used). Without the hypothesis \eqref{eq:Along}, the bounds \eqref{eq:AKtwo} and \eqref{eq:Atrivtwo} give, with $d:=\prod_pp^{\min\{\gamma_p,s_p\}}\le(g,A)\mathfrak{j}$,
\begin{equation}\label{eq:AKtriv}
|K_r(g)|\le\frac{\pi^4X^2}{A^2}\Bigl(\frac{2L}{\tilde bd}+2\Bigr)d\,\mathfrak{j}\le c_5\Bigl(\frac{X\mathfrak{j}}
{\tilde b}+\frac{X^2(g,A)\mathfrak{j}^2}{A^2}\Bigr).
\end{equation}

\emph{The sum over $g$ and $r$.} Let $G:=(g,A)(r,q_D)$. As in the proof of Lemma~\ref{lem:Acancel}, we have $R_0\le\mathfrak{j}^2G^2$, $M_{\mathrm c}\le\operatorname{rad}(q_D)$ and
$\mathfrak{j}_{\mathrm n}\le\mathfrak{j}$; so \eqref{eq:Along} holds when $G\le G_0:=
(4L/(\tilde b\mathfrak{j}^2N_\iota(\tilde b)))^{1/2}$. Let $\varrho^+(r)$ be the largest divisor of $r$ that is
composed of prime factors of $q_D$; then $(r,q_D)\le\varrho^+(r)$ and $\varrho\le\varrho^+(r)$, and for
$0<\theta\le\frac23$ the sum of $\varrho^+(r)^\theta$ over $0<|r|\le H$ is at most
$2H\prod_{p\mid q_D}(1-p^{\theta-1})^{-1}\le2H\,2^J$, while the sum of $(g,A)^\theta$ over $0<|g|<Z$ is at most
$2Z\,d(A)$. In \eqref{eq:AKbound} the numbers $r$ and $g$ enter through the factors
$G^{2(\iota+1)\varkappa}$ and $G^{2/9}\varrho^{1/9}$ or $G^{1/21}\varrho^{1/21}$, whose exponents add up to at
most $\frac23$. For the pairs with $G>G_0$, at most $4ZHd(A)d(q_D)/G_0$ in number, we use \eqref{eq:AKtriv}. With
$\mathcal{N}(r)\le\frac{\pi^2}{4Z}\sum_g|K_r(g)|$ it follows that the terms with $g\ne0$ contribute at most
\[
c_6^JX^{\varepsilon}H\Bigl(X^{1+\omega/2}\operatorname{rad}(q_D)\bigl(X^{\varkappa}L^{-(\iota+1)\varkappa}
\mathfrak{j}^{\,1+2(\iota+1)\varkappa}\tilde b^{\,-1+(\iota+2)\varkappa}+\mathfrak{s}_\iota(\tilde b)\bigr)
+\frac{X\mathfrak{j}}{\tilde bG_0}+\frac{X^2\mathfrak{j}^2}{A^2}\Bigr),
\]
and $X\mathfrak{j}/(\tilde bG_0)=\frac12X\mathfrak{j}^2N_\iota(\tilde b)^{1/2}(L\tilde b)^{-1/2}$. This is
$2c_6^JX^\varepsilon(q_DX/Y^D)\,\mathcal{E}_\iota(\tilde b)$.
\end{proof}

\begin{lemma}[prime multipliers with cancellation]\label{lem:Amultc}
Let $3\le D\le k-2$, let $B\ge2$ and $Y:=\lfloor X/(2AB)\rfloor$, let $\mathfrak{j}$ and $L$ be as in
Lemma~\ref{lem:Acancel}, and suppose that $(2D+2)AB\le X$, that
$B\le q_D\le X/B$, that $m^{14}\le X$, and that every prime factor of $m$ lies in $(3k,X^\omega]$, where
$0<\omega\le1$. Let $\mathcal{P}$ be the set of the primes in $[B,2B)$ that do not divide $m$, and suppose that
$\#\mathcal{P}\ge B/(4\log2B)$. Let $\iota\in\{1,2\}$ and $\varkappa:=\varkappa_\iota$. Then, for every
$\varepsilon>0$,
\begin{multline*}
\mathcal{S}\ll X^{1+\varepsilon}\biggl(\frac1{BX}+\frac{q_{D-1}}{Y^{D-1}q_D^3}+\frac1B\Bigl(\frac1{q_{D-1}}+
\frac{q_{D-1}}{Y^{D-1}Xq_D^2}+\frac1{Y^{D-1}q_D}\Bigr)\\
+\frac1{Y^{2D-1}}+\frac{q_D}{Y^DX}\,\mathcal{E}_\iota(B)\biggr)^{\frac1{D(D+1)}},
\end{multline*}
with $\mathcal{E}_\iota$ as in \eqref{eq:AEcal}. The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}

The first five terms are those of Lemma~\ref{lem:Amult}, but the hypothesis $4q_D<Y^D$ is not made. The term $Y^{1-2D}$ is the
proportion of the pairs that satisfy two conditions of the sizes $Y^{-D}$ and $Y^{1-D}$. In the last term, the factor $q_D/(Y^DX)$ times $X/B$ would be the trivial bound, and the first member of $\mathcal{E}_\iota(B)$ saves the factor
$(XB)^{\varkappa}(L/B)^{-(\iota+1)\varkappa}$, which is what an estimate of the strength of Lemma~\ref{lem:Aseries} gives for
a sum of length $L/B$ with a modulus of size $A^2$. The numbers $\mathfrak{s}_\iota$ come from the degenerate
classes; apart from the factors $m$ and $\mathfrak{j}$, the term $\mathfrak{s}_1$ is smaller than the first member, and
$\mathfrak{s}_2$ is smaller when $L\le X^{5/8}$.

\begin{proof}
As in the proof of Lemma~\ref{lem:Amult}, we have
\[
\mathcal{S}\ll X^{1+\varepsilon}\max_{\mathcal{V}}\bigl(\mathcal{M}/(X\#\mathcal{P})^2\bigr)^{1/(D(D+1))},\qquad
\mathcal{M}=\sum_{b,b'\in\mathcal{P}}\mathcal{M}(b,b'),
\]
where $\mathcal{M}(b,b')$ is the number of pairs
$(n,n')\in\mathcal{V}^2$ with $\|\alpha_i(n,b)-\alpha_i(n',b')\|\le2Y^{-i}$ for $i=D$ and $i=D-1$. For such a pair
let $r$ be the residue of $b_1(b^Dn^u-b'^Dn'^u)$ modulo $q_D$ of least absolute value; then $|r|\le H=2q_DY^{-D}$.

\emph{The pairs with $r=0$.} These satisfy \eqref{eq:Amult1} and \eqref{eq:Amult2}. For $b=b'$ they are pairs with $q_D\mid n-n'$, and the
first part of the proof of Lemma~\ref{lem:Apairs} shows, as in the proof of Lemma~\ref{lem:Acancel}, that there are at most
$3X+c_7^JX^2\mathcal{B}$ of them, also with $4Y^{1-D}$ in place of $2Y^{1-D}$; here $\mathcal{B}$ is the sum of the
three terms in the inner bracket of the lemma. For arbitrary $b,b'$ the argument with boxes in the proof of
Lemma~\ref{lem:Amult}, applied to the points with a given value of $\alpha_D$ and to arcs for $\alpha_{D-1}$, then shows that
the number of pairs with $r=0$ is at most $9c_7^JX^2(1/X+\mathcal{B})$. The part ``Different multipliers'' of that
proof uses only \eqref{eq:Amult1}, \eqref{eq:Amult2} and $B\le q_D\le X/B$. So, exactly as there, the pairs with $r=0$ contribute to
$\mathcal{M}/(X\#\mathcal{P})^2$ at most $c_8^JX^{2\varepsilon}$ times the sum of the first five terms of the
lemma.

\emph{The pairs with $r\ne0$.} By Lemma~\ref{lem:Atwo}, their number is at most
\[
c_1^JX^\varepsilon\Bigl((\#\mathcal{P})^2\Bigl(\frac{X^2}{Y^{2D-1}}+\frac{q_DX}{Y^D}\mathcal{E}_\iota(B)\Bigr)
+\#\mathcal{P}\,\frac{q_DX}{Y^D}\,\mathcal{E}_\iota(1)\Bigr),
\]
and $\mathcal{E}_\iota(1)/\#\mathcal{P}\le4\log(2B)\,\mathcal{E}_\iota(B)$, because each of the four members of
$\mathcal{E}_\iota(1)/B$ is at most the corresponding member of $\mathcal{E}_\iota(B)$. The lemma follows.
\end{proof}

\begin{corollary}\label{cor:Amultc}
Let $3\le D\le k-2$ and $\iota\in\{1,2\}$, put $\varkappa:=\varkappa_\iota$, let $0<\omega\le1$, and suppose that
every prime factor of $m$ lies in $(3k,X^\omega]$, that $(D+3)\vartheta\le\frac14$ and that
$U\ge\frac12(D+1)(1+(D-1)\vartheta)$. Put $U_1:=U/(D+1)$, let $\varepsilon>0$ and
$\varepsilon\le\beta\le1-U_1-\vartheta-\varepsilon$, and suppose that $J\le X^{\varepsilon/2}$. Let $G_1$ and $G_3$ be as in
Corollary~\ref{cor:Amult}, and
\begin{align*}
E_5'&:=D+1-U+\varkappa\bigl((\iota+1)(2U_1-1)-1\bigr)-\bigl(D-1+(\iota+2)\varkappa\bigr)\beta\\
&\qquad-\bigl(D+1+2(\iota+1)\varkappa D\bigr)\vartheta,\\
E_6'&:=(2D-1)(1-U_1-\vartheta-\beta),\\
E_7&:=\begin{cases}D+1-U+\frac29U_1-(D-1)\beta-\bigl(\frac{11}9D+\frac76\bigr)\vartheta&(\iota=1),\\[2pt]
D+1-U+\frac1{42}(2U_1+1)-(D-1)\beta-\bigl(\frac{22}{21}D+\frac54\bigr)\vartheta&(\iota=2),
\end{cases}\\
E_8&:=\begin{cases}D+1-U+U_1-\frac12-\bigl(D-\frac12\bigr)\beta-\bigl(2D+\frac32\bigr)\vartheta&(\iota=1),\\[2pt]
D+1-U+U_1-\frac23-\bigl(D-\frac13\bigr)\beta-\bigl(2D+\frac76\bigr)\vartheta&(\iota=2),\end{cases}\\
E_9&:=D-U+2U_1-D\beta-2D\vartheta .
\end{align*}
Then $\mathcal{S}\ll X^{1+2\varepsilon+\omega-\varrho}$ with
$\varrho:=\min\{1+\beta,G_1,G_3,E_5',E_6',E_7,E_8,E_9\}/(D(D+1))$, and the implied constant is at most
$c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
Let $B:=X^\beta$, and let $G_2:=2U_1+\beta-(D-1)\vartheta$ be as in Corollary~\ref{cor:Amult}. As
$2U_1\ge1+(D-1)\vartheta$, we have $G_2\ge1+\beta$ and $U_1-D\vartheta\ge1-U_1-\vartheta\ge\beta+\varepsilon$. As in
the proof of Corollary~\ref{cor:Amult}, for $X\ge X_0(k,\varepsilon)$ the hypotheses of Lemma~\ref{lem:Amultc} hold: one has $(2D+2)AB\le(2D+2)X^{U_1+\vartheta+\beta}\le X$ and $B\le X^{U_1-D\vartheta}\le q_D\le X^{U_1}\le X/B$, while $m^{14}\le X$
(as $\vartheta\le\frac1{24}$), and $\#\mathcal{P}\ge B/(4\log2B)$. We have $Y\ge X/(3AB)\ge\frac13X^{1-U_1-\vartheta-\beta}$,
$L\ge\frac14X^{2U_1-1}$, $A\ge X^{U_1}$ and $\mathfrak{j}\le m^D$, and, as in the proof of Corollary~\ref{cor:Acancel},
\[
\frac{q_D}{Y^DX}\le\frac{3^D}{\mathfrak{j}}\,X^{U-D-1+D\beta}\prod_{p\mid m}p^{j_p}.
\]
The first six terms of Lemma~\ref{lem:Amultc} are $\ll X^{-E}$ with $E$ equal to $1+\beta$, $G_1$, $G_2\ge1+\beta$,
$G_3$, $G_1+\beta+D\vartheta\ge G_1$ and $E_6'$. In the product of the last display with a member of
$\mathcal{E}_\iota(B)$ that contains $\operatorname{rad}(q_D)\mathfrak{j}^{1+\theta}$, the prime $p$ occurs with
the exponent $j_p+\theta\min\{j_p,s_p\}$, and with $1$ more if $s_p>j_p$, hence with at most $D+1+\theta D$, by the
remarks that follow \eqref{eq:Ajp}; in the product with $\mathfrak{j}^2$ it occurs with at most $2D$. Counting exponents,
we find that the four members give $\ll X^{-E+\omega/2}$ with $E$ equal to $E_5'$, $E_7$, $E_8$ and $E_9$,
respectively.
\end{proof}

For $\vartheta=0$ the condition $E_5'\ge1+\beta$ reads
\begin{equation}\label{eq:Abetacond}
\bigl(D+(\iota+2)\varkappa_\iota\bigr)\beta\le D-U+\eta_{D,\iota}(U),
\end{equation}
with the numbers $\eta_{D,\iota}$ of \eqref{eq:Aeta}, in place of the condition $D\beta\le D-U$ of
Corollary~\ref{cor:Amult}; and $E_6'\ge1+\beta$ reads $2D\beta\le(2D-1)(1-U_1)-1$. So the multipliers now give a saving
larger than $1/(D(D+1))$ also for $U\ge D$, essentially up to the point at which $U-D=\eta_{D,\iota}(U)$; the
saving for $\vartheta=0$ is described in \S\ref{ss:Around}, after \eqref{eq:Alimit}.

\subsection{The saving function, rounding, and chains}\label{ss:Around}
In Lemma~\ref{lem:saving} each estimate of \S\ref{s:exp} is assigned to a fixed range of $U$, and the losses that are
caused by the rounding of moduli are majorised by the common factor $1-\eta_k(\theta)$. This is convenient but
wasteful. For example, Lemma~\ref{lem:Agreedy} saves the exponent $\varrho=(j+2-U)/(2^{j+2}-2)$ in the range of $U$
in which Lemma~\ref{lem:vdc}(ii) saves $\varrho-\frac12\vartheta$, whereas Lemma~\ref{lem:saving} uses
$\varrho-\kappa(\theta)\vartheta\varrho$; and the conditions of Definition~\ref{def:round} only serve to make every
estimate applicable throughout the range assigned to it. We now let the estimates compete.

\begin{definition}\label{def:Asaving}
Let $k\ge5$. For $U>1$ and $\vartheta\ge0$ let $\varsigma^\star(U,\vartheta)$ denote the largest of the following
numbers, a number being admitted only when the conditions stated with it hold:
\begin{enumerate}
\item[\textup{(a)}] $0$ and $1-\frac12U$;
\item[\textup{(b)}] $\mathfrak{s}_j(U,\vartheta)$, with $\mathfrak{s}_j$ as in \eqref{eq:Agreedy}, for the integers $j$
with $1\le j\le k-2$;
\item[\textup{(c)}] $\min\{1,E_1,E_2,E_3,E_4\}/(D(D+1))$, with $E_1,\dots,E_4$ as in Corollary~\ref{cor:Amv}, for
integers $D$ with $3\le D\le k-1$ and $U/(D+1)+\vartheta<1$;
\item[\textup{(d)}] for each word $w\in\mathcal{W}$ that is admissible for $k$, provided that $\vartheta\le\vartheta_w$
and $U\ge1+c_w\vartheta$, with $c_w$ and $\vartheta_w$ as in \eqref{eq:Acw}: the number
$1-\lambda_w-\kappa_w(U-1)-\frac12\vartheta$, and, if $\kappa_w(k-E_w+1)\ge1$, also the number
\[
1-\lambda_w-\kappa_w(U-1)-\frac{(k\vartheta-U)^+}{2(k-E_w+1)},\qquad\text{where }x^+:=\max\{x,0\};
\]
\item[\textup{(e)}] for integers $D$ with $3\le D\le k-1$ and $\beta_D^*\ge0$, with $\beta_D^*$ as in
Corollary~\ref{cor:Amult}: the number
\[
\max_{0\le\beta\le\beta_D^*}\ \frac{\min\{1+\beta,G_1,G_2,G_3,E_3,E_4\}}{D(D+1)},
\]
with $G_1$, $G_2$, $G_3$ as in Corollary~\ref{cor:Amult} (they depend on $\beta$) and $E_3$, $E_4$ as in
Corollary~\ref{cor:Amv};
\item[\textup{(f)}] for integers $D$ with $3\le D\le k-2$ and for $\iota\in\{1,2\}$, provided that $U\ge D-\frac12$,
that $U/(D+1)+\vartheta<1$ and that $(D+3)\vartheta\le\frac14$: the number
\[
\frac{\min\{1,E_1,E_2,E_5,E_6\}}{D(D+1)},
\]
with $E_1$, $E_2$ as in Corollary~\ref{cor:Amv} and $E_5$, $E_6$ as in Corollary~\ref{cor:Acancel} (of these, the number $E_5$ depends on $\iota$);
\item[\textup{(g)}] for integers $D$ with $3\le D\le k-2$ and for $\iota\in\{1,2\}$, provided that
$(D+3)\vartheta\le\frac14$, that $U/(D+1)+\vartheta\le1$ and that $2U\ge(D+1)(1+(D-1)\vartheta)$: the number
\[
\max_{0\le\beta\le1-U/(D+1)-\vartheta}\ \frac{\min\{1+\beta,G_1,G_3,E_5',E_6',E_7,E_8,E_9\}}{D(D+1)},
\]
with $G_1$, $G_3$ as in Corollary~\ref{cor:Amult} and $E_5',\dots,E_9$ as in Corollary~\ref{cor:Amultc} (they depend
on $\beta$, and $E_5'$, $E_7$ and $E_8$ on $\iota$).
\end{enumerate}
Further let
\begin{gather*}
\sigma_k(\theta):=\inf\{\varsigma^\star(U,\theta/k):\ 1<U\le\theta\}\quad(1<\theta\le\tfrac12k),\qquad
\sigma_k(1):=\tfrac12,\\
\theta_k(t):=\sup\{\theta\in[1,\tfrac12k]:\ \sigma_k(\theta)\ge t\}\quad(0<t\le\tfrac12).
\end{gather*}
\end{definition}
The set in the definition of $\theta_k$ contains $1$. Lemma~\ref{lem:Asaving} below shows that $\sigma_k$ is
nonincreasing and left-continuous, so that the supremum is attained and $\theta_k$ is nonincreasing. The number
$\sigma_k(\theta)$ is the saving in the sums $\mathcal{S}$ that is guaranteed for all moduli $q$ when
$m\le X^{\theta/k}$ and the prime factors of $m$ are small powers of $X$, with all losses included
(Lemma~\ref{lem:Asaving}(i)); it takes the place of $(1-\eta_k(\theta))\sigma(\theta)$, and $\theta_k(t)$ is the
largest step for which the saving $t$ is guaranteed.

To see how the constant $C_0^\star$ arises, let $\vartheta=0$. For $U\ge1$ put
\begin{equation}\label{eq:Alimit}
\varsigma^\star(U):=\begin{cases}
1-\frac12U,& 1\le U\le\frac{11}{10},\\
1-\lambda_w-\kappa_w(U-1),& U\text{ in the interval of $w$ in Table~\ref{tab:Awords}},\\
(6-U)/36,& \frac{264}{95}\le U\le3,\\
\max\bigl\{\varsigma_D^{\mathcal{Q}}(U),\ \varsigma_D^{\mathcal{M}}(U)\bigr\},& U\ge3,
\end{cases}
\end{equation}
except that for $U\ge\frac{264}{95}$ the value is replaced by the largest of it and the numbers $\omega_{D'}^\sharp(U)$
defined below, for the integers $D'\ge3$ with $U-1<D'\le U+1$; in the last line $D\ge3$ is an integer with
$D\le U\le D+1$, and we put
\[
\varsigma_D^{\mathcal{Q}}(U):=\frac{\min\{1,\,D+1-U+\eta_D(U)\}}{D(D+1)},\qquad
\varsigma_D^{\mathcal{M}}(U):=\frac{2D+2-U}{(D+1)^2(D+2)},
\]
and $\eta_D(U):=\max\{\eta_{D,1}(U),\eta_{D,2}(U)\}$, with $\eta_{D,\iota}$ as in \eqref{eq:Aeta}. Further, for $D\ge3$ and $\iota\in\{1,2\}$, with $U_1:=U/(D+1)$, let $\beta_{D,\iota}^\sharp(U)$ be the least of the six numbers
\begin{equation}\label{eq:Abetasharp}
\begin{gathered}
\frac{(D-2)(1-U_1)}D,\qquad\frac{(2D-1)(1-U_1)-1}{2D},\qquad\frac{D-U+\eta_{D,\iota}(U)}{D+(\iota+2)\varkappa_\iota},\\
\frac{D-U+e_\iota(U)}D,\qquad\frac{D-c_\iota-U+U_1}{D+c_\iota},\qquad\frac{D-1-U+2U_1}{D+1},
\end{gathered}
\end{equation}
where $e_1(U):=\frac29U_1$, $e_2(U):=\frac1{42}(2U_1+1)$, $c_1:=\frac12$ and $c_2:=\frac23$; let
$\beta_D^\sharp:=\max\{\beta_{D,1}^\sharp,\beta_{D,2}^\sharp\}$, and put
$\omega_D^\sharp(U):=(1+\beta_D^\sharp(U))/(D(D+1))$ if $\frac12(D+1)\le U\le D+1$ and $\beta_D^\sharp(U)\ge0$, and
$\omega_D^\sharp(U):=0$ otherwise. The intervals of
Table~\ref{tab:Awords} cover $[\frac{11}{10},\frac{264}{95}]$, and adjacent intervals have a common end point at which
the two linear functions agree, as do the two descriptions at $\frac{11}{10}$ and at $\frac{264}{95}$. At an integer
$D\ge3$ the descriptions in \eqref{eq:Alimit} that apply, before the numbers $\omega_{D'}^\sharp$ are taken into
account, give the value $1/(D(D+1))$. Indeed, one has $\eta_D(D)\ge0$, as
$\eta_{D,1}(D)=\frac{D-3}{6(D+1)}$ and $\eta_{3,2}(3)=\frac1{28}$, so that
$\varsigma_D^{\mathcal{Q}}(D)=1/(D(D+1))>\varsigma_D^{\mathcal{M}}(D)$; and for $D\ge4$ one has
$\varsigma_{D-1}^{\mathcal{M}}(D)=1/(D(D+1))$ and
\[
\varsigma_{D-1}^{\mathcal{Q}}(D)=\frac{\eta_{D-1}(D)}{(D-1)D}=\frac1{6(D-1)D}\le\frac1{D(D+1)} .
\]
On the stated interval, the expression $(6-U)/36$ is the function $\omega_3$ of \eqref{eq:Amultlim}. Moreover
$\varsigma_D^{\mathcal{M}}$ agrees with $\omega_{D+1}$ for $U\ge\frac23(D+2)$, that is, on all of $[D,D+1]$ when
$D\ge4$.
The number $\varsigma_D^{\mathcal{Q}}(U)$ is the saving of Corollary~\ref{cor:Acancel} with the better of the two
choices of $\iota$ (see the remarks that follow that corollary); it is constant up to the point at which
$U-D=\eta_D(U)$. Similarly, the number $\omega_D^\sharp(U)$ is the saving of Corollary~\ref{cor:Amultc} for $\vartheta=0$ with the
better choice of $\iota$ and the best choice of $\beta$, when this saving is at least $1/(D(D+1))$: for $\vartheta=0$
the conditions $X\ge1+\beta$, for the terms $X=G_1,E_6',E_5',E_7,E_8,E_9$ of (g) of Definition~\ref{def:Asaving},
say that $\beta$ does not exceed the corresponding number in \eqref{eq:Abetasharp} (see the proof of
Lemma~\ref{lem:Alimit}). The six numbers decrease as $U$ increases, and $\beta_D^\sharp(U)>\beta_D(U)$ on an interval
that contains $D$ in its interior; this is where the multipliers of Lemma~\ref{lem:Amultc} improve on those of
Lemma~\ref{lem:Amult}. For instance, one has $\omega_3^\sharp(U)=(168-25U)/1104$ for $\frac{48}{17}\le U\le\frac{76}{25}$ and
$\omega_4^\sharp(U)=(35-4U)/375$ for $\frac{40}{11}\le U\le\frac{65}{16}$, from the third number with $\iota=2$; on
these intervals $\varsigma^\star=\omega_3^\sharp$ and $\varsigma^\star=\omega_4^\sharp$. For $D\ge6$ the third number
with $\iota=1$ is the least one near $U=D$, so that $\beta_D^\sharp(D)=(D-3)/(3(D+1)(2D+1))$, and $\beta_D^\sharp$
vanishes at the point $(D+1)(6D-3)/(6D+2)$, at which $U-D=\eta_{D,1}(U)$; thus $\varsigma^\star$ exceeds
$1/(D(D+1))$ up to this point, which lies between $D$ and $D+\frac16$.

\begin{lemma}\label{lem:Alimit}
Let $k\ge5$.

\textup{(i)} The function $\varsigma^\star$ of \eqref{eq:Alimit} is continuous and nonincreasing.

\textup{(ii)} For $U>1$ one has $\varsigma^\star(U,0)\le\varsigma^\star(U)$, with equality when $U\le k-2$.

\textup{(iii)} For $\vartheta=0$ the exponents saved by Lemma~\textup{\ref{lem:mv}}, and by
Lemma~\textup{\ref{lem:vdc}(ii)} with $j\ge4$, do not exceed $\varsigma^\star(U)$. Consequently
$\varsigma\le\varsigma^\star$.
\end{lemma}
\begin{proof}
Part~(i) follows from \eqref{eq:Alimit}, Table~\ref{tab:Awords} and the remarks just made, for the function
$\varsigma^\star_\circ$ that is defined by \eqref{eq:Alimit} without the numbers $\omega_{D'}^\sharp$; in the last line of
\eqref{eq:Alimit} each of the functions $D+1-U+\eta_{D,\iota}(U)$ has the slope
$-1+2(\iota+1)\varkappa_\iota/(D+1)<0$. The function $\omega_D^\sharp$ is nonincreasing and continuous, except at the
points where $\beta_D^\sharp$ vanishes or where $U=\frac12(D+1)$, at which it falls to $0$. At a point $U\ge D$ where
$\beta_D^\sharp(U)=0$ one has $D+1-U+\eta_{D,\iota}(U)\ge1$ for some $\iota$, by the third number in
\eqref{eq:Abetasharp}, so that $\varsigma^\star_\circ(U)=1/(D(D+1))=\omega_D^\sharp(U)$; and for $D\ge3$ one has
$\beta_D^\sharp(U)>0$ for $\frac12(D+1)\le U\le D$, while for $U\ge D+1$ the second number is negative. Further, we have
\[
\omega_{D+1}^\sharp(D)\le\frac{1+7/(6(D+1))}{(D+1)(D+2)}<\frac1{D(D+1)},
\]
by the third number in \eqref{eq:Abetasharp}, as $\eta_{D+1,\iota}\le\frac16$ on $[D,D+2]$. Since for $U-1<D'\le U+1$ the range
$[\frac12(D'+1),D'+1]$ contains $[D'-1,D'+1]$, it follows that $\varsigma^\star$ is continuous and nonincreasing, and
that $\varsigma^\star(D)=\omega_D^\sharp(D)$ for every integer $D\ge3$. We first consider the numbers in (a), (b) and (c) of
Definition~\ref{def:Asaving}, for $\vartheta=0$. For an integer $D'\ge3$ and $1<U<D'+1$ let
\[
c_{D'}(U):=\frac1{D'(D'+1)}\min\Bigl\{1,\frac{2U}{D'+1},D'+1-U\Bigr\}.
\]
By the remark that follows Corollary~\ref{cor:Amv}, this is the number in (c) of Definition~\ref{def:Asaving} for
$\vartheta=0$ and the degree $D'$; for $U\ge D'+1$ that number is not admitted. Let $D\ge3$ and $D\le U\le D+1$. Then
$c_D(U)=(D+1-U)/(D(D+1))$ if $U<D+1$, while $c_{D+1}(U)=1/((D+1)(D+2))$, and
$c_{D'}(U)\le1/((D+2)(D+3))$ for $D'\ge D+2$. For $1<U\le3$ one has $c_3(U)=\min\{1,\frac12U\}/12$ and
$c_{D'}(U)\le\frac1{20}$ for $D'\ge4$. For $\vartheta=0$ and $U>1$ the first term of the minimum in the definition of
$\mathfrak{s}_j$ is at least $2^{-j-1}$, so that the number in (b) that belongs to $j$ is $\min\{\varrho_j,2^{-j-1}\}$
with $\varrho_j:=(j+2-U)/(2^{j+2}-2)$, as far as it is positive; it equals $\varrho_j$ for $U\ge j+2^{-j}$, and the value
$2^{-j-1}$ of $\varrho_j$ at $j+2^{-j}$ for $U<j+2^{-j}$. For $j\le3$ and $U\ge j+2^{-j}$ these are the numbers $\frac16(3-U)$ for $U\ge\frac32$, then $\frac1{14}(4-U)$ for $U\ge\frac94$ and then $\frac1{30}(5-U)$ for $U\ge\frac{25}8$, as far
as they are positive. On $[1,\frac{17}6]$ the largest of these numbers and of the number $1-\frac12U$ in (a) is
$\varsigma(U)$, which is at least $\varsigma(\frac{17}6)=\frac1{12}$ there. A comparison shows that the largest of the
numbers listed so far is the number $\varsigma^\circ(U)$ which equals $\varsigma(U)$ for $1\le U\le\frac{17}6$, then $\frac1{12}$ for $\frac{17}6\le U\le3$, then $\frac1{12}(4-U)$ for $3\le U\le\frac{10}3$, then $\frac1{30}(5-U)$ for $\frac{10}3\le U\le\frac72$, and finally $\max\{(D+1-U)/(D(D+1)),1/((D+1)(D+2))\}$, with $D\ge3$ and $D\le U\le D+1$, for
$U\ge\frac72$;
the points $\frac{17}6$, $\frac{10}3$ and $\frac72$ are those at which $\frac1{14}(4-U)=\frac1{12}$, at which
$\frac1{12}(4-U)=\frac1{30}(5-U)$, and at which $\frac1{30}(5-U)=\frac1{20}$, and for $U\ge4$ one has
$\frac1{30}(5-U)\le\frac1{20}(5-U)=c_4(U)$. For $j\ge4$ and $U\ge j+2^{-j}$ the number $\varrho_j$ is at most
$\varsigma^\circ(U)$, as is shown in the proof of (iii) below. Finally, for every $j$ and $U<j+2^{-j}$ the number
$2^{-j-1}$ is at most $\varsigma^\circ(j+2^{-j})$, by what has been said, and hence at most $\varsigma^\circ(U)$, as
$\varsigma^\circ$ is nonincreasing. So the largest of the numbers in (a), (b) and (c) is at most $\varsigma^\circ(U)$,
and it equals $\varsigma^\circ(U)$ when the degrees $D'=D$ and $D'=D+1$ and the numbers in (b) with $j\le3$ are
admitted in Definition~\ref{def:Asaving}, that is, when $D+1\le k-1$ (note that $k\ge5$); this can be arranged for
$U\le k-1$. For $\vartheta=0$ both numbers in (d) are $1-\lambda_w-\kappa_w(U-1)$, as $(k\vartheta-U)^+=0$, and the
conditions attached to them hold.

Next the numbers in (e) for $\vartheta=0$. Let $D'\ge3$ and $U_1:=U/(D'+1)$. The number that belongs to $D'$ is
admitted only if $U\le D'$, because $\beta_{D'}^*=\min\{(D'-U)/D',\,U_1\}$ for $\vartheta=0$. If
$\frac12(D'+1)\le U\le D'$, it equals $\omega_{D'}(U)$: by the remark that follows Corollary~\ref{cor:Amult}, since
$E_4=D'+1-U\ge1+(D'-U)/D'$ and
\[
E_3-1-\frac{D'-U}{D'}=\frac{D'^2-3D'+(D'-U)(2D'^2-3D'-1)}{D'(D'+1)}\ge0,
\]
so that $E_3$ and $E_4$ are at least $1+\beta_{D'}(U)$. If $1<U<\frac12(D'+1)$, then $G_2=2U_1+\beta<1+\beta$, and
as $\beta\le(D'-U)/D'$ the number is at most
\[
\omega^\flat_{D'}(U):=\frac{2U_1+(D'-U)/D'}{D'(D'+1)} .
\]
In both cases it is at most $(2D'-U)/(D'^2(D'+1))$, since $\beta_{D'}(U)\le(D'-U)/D'$ and $2U_1<1$. Now let $U\ge4$,
and let $D\ge4$ be an integer with $D\le U\le D+1$. For $D'=D+1$ the number is $\omega_{D+1}(U)=
(2D+2-U)/((D+1)^2(D+2))$, because $U\ge\frac23(D+2)$, so that the minimum in \eqref{eq:Amultlim} is its first term.
For $D'=D+j$ with $j\ge2$ it is at most $(2D'-D)/(D'^2(D'+1))\le1/((D+1)(D+2))$: the function
$(D+j)^2(D+j+1)-(D+2j)(D+1)(D+2)$ of $j$ equals $2D+4$ for $j=2$ and increases with $j$. For $D'\le D$ it is admitted
only if $D'=U=D$, and then it is at most $1/(D(D+1))=\varsigma^\star(D)$, as $\beta_D^*=0$. Hence for $U\ge4$ the
largest of the numbers in (c) and (e) is $\max\{c_D(U),\omega_{D+1}(U)\}$, and it is attained when
the degrees $D$ and $D+1$ are admitted. For $U<4$ and $D'\ge12$ the number is at most
$2/(D'(D'+1))<\frac1{20}\le\varsigma^\star(U)$.

Now the numbers in (f) for $\vartheta=0$. Let $D'\ge3$ and $\iota\in\{1,2\}$. The number that belongs to $D'$ and
$\iota$ is admitted only if $D'-\frac12\le U<D'+1$. If $U\le D'$, it is at most $1/(D'(D'+1))=c_{D'}(U)$. Let
$D'\le U<D'+1$. Then $E_5=D'+1-U+\eta_{D',\iota}(U)$, and by the remarks that follow Corollary~\ref{cor:Acancel} the
number equals $\min\{1,E_5\}/(D'(D'+1))$ if $U\le D'+\frac12$. If $U\ge D'+\frac12$, it is at most
$E_5/(D'(D'+1))$, and this does not exceed $\omega_{D'+1}(U)=(2D'+2-U)/((D'+1)^2(D'+2))$ (note that
$U\ge\frac23(D'+2)$): both sides are linear in $U$; at $U=D'+1$ the inequality reads
$\iota\varkappa_\iota(D'+2)\le D'$, and at $U=D'+\frac12$ it reads
\[
\frac{2D'+1}{3D'}\le\frac{2D'+3}{2(D'+2)}\quad(\iota=1),\qquad\frac{3(3D'+2)}{14D'}\le\frac{2D'+3}{2(D'+2)}\quad(\iota=2),
\]
that is, the inequalities $2D'^2-D'-4\ge0$ and $10D'^2-6D'-24\ge0$. Let again $U\ge4$ and $D\le U\le D+1$ with an integer $D\ge4$.
The numbers in (f) are then admitted only for $D'=D$, and for $D'=D+1$ if $U\ge D+\frac12$. Those with $D'=D+1$
do not exceed $1/((D+1)(D+2))$, which is at most $\omega_{D+1}(U)$. As $c_D(U)\le\varsigma_D^{\mathcal{Q}}(U)$, it
follows that
for $U\ge4$ the largest of the numbers in (c), (e) and (f) is the number in the last line of \eqref{eq:Alimit}, and
that it is attained when the degree $D$ is admitted in (f) and the degree $D+1$ in (e), that is, when $D\le k-2$.

Now the numbers in (g) for $\vartheta=0$. Let $D'\ge3$ and $\iota\in\{1,2\}$, put $U_1:=U/(D'+1)$, and suppose that the
number that belongs to $D'$ and $\iota$ is admitted, which means that $\frac12(D'+1)\le U\le D'+1$. For $\vartheta=0$ one has
$G_2\ge1+\beta$, and the condition $X\ge1+\beta$, for $X=G_1,E_6',E_5',E_7,E_8,E_9$, says that $\beta$ is at most the
corresponding number in \eqref{eq:Abetasharp}, with $D'$ in place of $D$; the condition $G_3\ge1+\beta$ says that
$\beta\le1-U_1$, which follows from $E_6'\ge1+\beta$. All the terms other than $1+\beta$ decrease as $\beta$ grows.
Hence the number equals $(1+\beta_{D',\iota}^\sharp(U))/(D'(D'+1))$ if $\beta_{D',\iota}^\sharp(U)\ge0$, the maximum
being attained at $\beta=\beta_{D',\iota}^\sharp(U)\le1-U_1$; otherwise it is the least of the terms at $\beta=0$,
which is smaller than $1/(D'(D'+1))$. In the second case the number is at most $\varsigma^\star(U)$: if $U\le D'$,
because $\varsigma^\star(U)\ge\varsigma^\star(D')\ge1/(D'(D'+1))$; and if $U>D'$, because then the number in (f) that
belongs to $D'$ and $\iota$ is admitted and is at least as large, as $1\le E_1$, $G_1=E_2$, $E_5'=E_5$ and $E_6'=E_6$
for $\beta=0$. In the first case the number is at most $\omega_{D'}^\sharp(U)$. Let $U\ge4$, and let $D\ge4$ be an
integer with $D\le U\le D+1$. For $D'\in\{D,D+1\}$ the number $\omega_{D'}^\sharp(U)$ occurs in \eqref{eq:Alimit}.
If $D'\le D-1$, the first case occurs only if $U=D'+1$, and then the second number in \eqref{eq:Abetasharp} is
negative. Let $D'=D+j$ with $j\ge2$. As $\eta_{D',\iota}(U)\le\eta_{D',\iota}(D'+1)\le\frac16$, the third number in
\eqref{eq:Abetasharp} is at most $(D'-U+\frac16)/D'$, so that
\[
\omega_{D'}^\sharp(U)\le f(U):=\frac{2D'-U+\frac16}{D'^2(D'+1)} .
\]
On $[D,D+1]$ the function $\varsigma^\star$ is at least the larger of
\[
g_1(U):=\frac{D+1-U}{D(D+1)}\qquad\text{and}\qquad g_2(U):=\omega_{D+1}(U),
\]
as $\eta_D(U)\ge0$. The two lines meet at the point
\[
U_c:=D+1-\frac{D(D+1)}{D^2+2D+2},
\]
where both equal $1/(D^2+2D+2)$. For $j=2$ the inequality $f\le\max\{g_1,g_2\}$ holds at $U=D$, at $U=U_c$ and at
$U=D+1$, where it reads, after multiplication by the denominators,
\begin{gather*}
(D+\tfrac{25}6)D(D+1)\le(D+2)^2(D+3),\\
(2D+4-U_c+\tfrac16)(D^2+2D+2)\le(D+2)^2(D+3),\\
(D+\tfrac{19}6)(D+1)\le(D+2)(D+3),
\end{gather*}
and the middle one follows from $U_c\ge D$ and $(D+\frac{25}6)(D^2+2D+2)\le(D+2)^2(D+3)$; as $f$ is linear and
$\max\{g_1,g_2\}$ is convex and piecewise linear with the single corner $U_c$, the inequality holds on $[D,D+1]$. For
$j\ge3$ it suffices that $f(D)\le g_2(D+1)=1/((D+1)(D+2))$, that is, that $(D+2j+\frac16)(D+1)(D+2)\le(D+j)^2(D+j+1)$; this holds for $j=3$, and the right hand side grows faster with $j$.
For $U<4$ and $D'\ge12$ the number is at most $2/(D'(D'+1))<\frac1{20}\le\varsigma^\star(U)$. Hence for $U\ge4$ the
numbers in (g) do not exceed $\varsigma^\star(U)$, and $\omega_D^\sharp(U)$ and $\omega_{D+1}^\sharp(U)$ are attained when
the degrees $D$ and $D+1$ are admitted in (g), that is, when $D\le k-3$.

A comparison of the linear functions of (d), for the $133$ words of $\mathcal{W}$, with each other, with
$\varsigma^\circ$, with the linear pieces of $\omega_{D'}$ on $[\frac12(D'+1),D']$ and of $\omega^\flat_{D'}$ on
$[1,\frac12(D'+1)]$ for $3\le D'\le11$, with the linear pieces of the numbers in (f) on $[D'-\frac12,D'+1]$ and of the numbers in (g) on
$[\frac12(D'+1),D'+1]$ for $3\le D'\le11$, in rational arithmetic on the range $1\le U\le10$, shows that the largest
of all these numbers is $\varsigma^\star(U)$, for $1\le U\le10$, and that the words outside Table~\ref{tab:Awords} may be omitted from this
maximum. The end
points in Table~\ref{tab:Awords} are the points at which adjacent functions agree, and every number
$1-\lambda_w-\kappa_w(U-1)$ is negative for $U>\frac{19}2$ (the program of \S\ref{ss:numerics} carries out this
comparison). For $U\ge4$ what has been shown suffices. As the $43$ words of Table~\ref{tab:Awords} are admissible for
every $k\ge5$ (none of them begins with three letters $A$), as the degree $D'=3$ that gives $\omega_3$ and
$\omega_3^\sharp$ is at most $k-2$, and as for $3\le U\le k-2$ the integer $D$ in the last line of \eqref{eq:Alimit}
can be taken with $D\le k-3$, this proves (ii).

(iii) Let $4\le D'\le k-1$ and $U<D'+1$, and put $U_1:=U/(D'+1)$. For $\vartheta=0$ the exponent of Lemma~\ref{lem:mv} is
$\min\{2U_1,1,D'(1-U_1)\}/(D'(D'+1))$, which is at most $c_{D'}(U)$, because $D'(1-U_1)\le D'+1-U$; and $c_{D'}(U)\le\varsigma^\circ(U)\le\varsigma^\star(U)$. Now let $j\ge4$ and $U\ge j+2^{-j}$. The exponent
$\varrho=(j+2-U)/(2^{j+2}-2)$ of Lemma~\ref{lem:vdc}(ii) is at most $2^{-j-1}$, with equality for $U=j+2^{-j}$, and
$2^{j+1}\ge(j+1)(j+2)$. As $\varsigma^\circ(U)\ge1/((j+1)(j+2))$ for $U\le j+1$, and
$\varsigma^\circ(U)\ge(j+2-U)/((j+1)(j+2))$ for $j+1\le U\le j+2$, we get $\varrho\le\varsigma^\circ(U)\le
\varsigma^\star(U)$. Finally, each value of the function $\varsigma$ of
Definition~\ref{def:saving} is the exponent saved for $\vartheta=0$ by Lemma~\ref{lem:vdc}(i), by
Lemma~\ref{lem:vdc}(ii) or by Lemma~\ref{lem:mv} (compare Table~\ref{tab:cases}), and for the first of these and
for the second with $j\le3$ the exponent is one of the numbers in (a) and (b). In the comparison just made the
restriction $D'\le k-1$ plays no part, so that $\varsigma\le\varsigma^\circ\le\varsigma^\star$.
\end{proof}

The function $\varsigma^\star$ is larger than $\varsigma$ for $U>\frac{11}{10}$. For $0<t\le\frac12$ let
$\theta^\star(t)$ be the largest $U$ with $\varsigma^\star(U)\ge t$, and let $\theta^\star_\circ(t)$ be defined in the
same way with the function $\varsigma^\star_\circ$ of the proof of Lemma~\ref{lem:Alimit} (that is, the function \eqref{eq:Alimit} without the numbers $\omega_{D'}^\sharp$) in place of $\varsigma^\star$. For $D\ge3$ put $p_D:=1/(D(D+1))$,
\begin{equation}\label{eq:Aphi}
\phi_{D,1}(t):=\frac{3(D+1)}{3D+1}\Bigl(D+\frac12-D(D+1)t\Bigr),\qquad
\phi_{D,2}(t):=\frac{7(D+1)}{7D+4}\Bigl(D+\frac57-D(D+1)t\Bigr),
\end{equation}
$\phi_{D,0}(t):=(D+1)\bigl(2-(D+1)(D+2)t\bigr)$, and
\[
t_D^{(1)}:=\frac{6D+1}{2(D+1)(3D^2+4D+2)},\qquad t_D^{(2)}:=\frac{7D+3}{(D+1)(7D^2+11D+8)} .
\]
The number $\phi_{D,\iota}(t)$ is the solution $U$ of $D+1-U+\eta_{D,\iota}(U)=D(D+1)t$, and $t_D^{(\iota)}$ is the
point at which $\phi_{D,\iota}(t)=\phi_{D,0}(t)$; one has $p_{D+1}<t_D^{(\iota)}<p_D$. Let $D\ge3$ and
$p_{D+1}<t\le p_D$. Then $D\le\theta^\star_\circ(t)<D+1$, and by the last line of \eqref{eq:Alimit}
\[
\theta^\star_\circ(t)=\max\bigl\{\phi_{D,0}(t),\ \phi_{D,1}(t),\ \phi_{D,2}(t)\bigr\};
\]
note that $\phi_{D,1}(t)\ge\phi_{D,1}(p_D)\ge D$. The function $\phi_{D,0}$ has the steepest slope, so that it exceeds
$\phi_{D,\iota}(t)$ exactly when $t<t_D^{(\iota)}$, and $\phi_{D,1}(t)\ge\phi_{D,2}(t)$ exactly when
\[
t\le t_D^\times:=\frac{D+2}{10D(D+1)},
\]
the point at which both functions are equal to $\frac9{10}(D+1)$. One has $t_D^\times\ge p_D$ if $D\ge8$, and
$t_D^\times\le t_D^{(2)}$ if $D\le6$, because then $7D^3-45D^2+16\le0$. For $D=7$ one has $t_7^\times=\frac9{560}$
and $t_7^{(1)}=\frac{43}{2832}<t_7^{(2)}<\frac9{560}$. Hence
\begin{equation}\label{eq:Atsp}
\theta^\star_\circ(t)=\begin{cases}
\phi_{D,2}(t),& t_D^{(2)}<t\le p_D,\ 3\le D\le6,\\
\phi_{7,2}(t),& \frac9{560}<t\le\frac1{56},\\
\phi_{7,1}(t),& \frac{43}{2832}<t\le\frac9{560},\\
\phi_{D,1}(t),& t_D^{(1)}<t\le p_D,\ D\ge8,\\
\phi_{D,0}(t),& \text{for the other $t$ in }(p_{D+1},p_D],\ D\ge3 .
\end{cases}
\end{equation}
At the points $p_D$ with $D\ge3$ the function $\theta^\star_\circ$ is discontinuous: $\theta^\star_\circ(p_D)$ is the
point up to which $\varsigma^\star_\circ$ is constant, whereas $\theta^\star_\circ(t)\to D$ as $t\to p_D$ from above.

The numbers $\omega_{D'}^\sharp$ remove most of these jumps. For $D\ge3$ put
\begin{equation}\label{eq:Aphisharp}
\begin{aligned}
\phi_{D,1}^\sharp(t)&:=\frac{3D(D+1)}{3D+1}\Bigl(2-\bigl(D+\tfrac12\bigr)(D+1)t\Bigr),\\
\phi_{D,2}^\sharp(t)&:=\frac{D(D+1)}{7D+4}\bigl(14-(7D+2)(D+1)t\bigr),\\
\phi_{D,3}^\sharp(t)&:=\frac{D+1}{42D+40}\bigl(84D+1-42D^2(D+1)t\bigr).
\end{aligned}
\end{equation}
For $\iota\in\{1,2\}$ the number $\phi_{D,\iota}^\sharp(t)$ is the solution $U$ of
\[
D-U+\eta_{D,\iota}(U)=\bigl(D+(\iota+2)\varkappa_\iota\bigr)\bigl(D(D+1)t-1\bigr),
\]
and $\phi_{D,3}^\sharp(t)$ is the solution of $D-U+\frac1{42}(2U/(D+1)+1)=D(D(D+1)t-1)$; so for $t\ge p_D$ these are
the largest $U$ at which the third number in
\eqref{eq:Abetasharp} with $\iota=1$, the third with $\iota=2$, and the fourth with $\iota=2$, respectively, are at
least $D(D+1)t-1$. Let $D\ge3$ and $p_{D+1}<t\le p_D$, and let $\Theta_{D+1}^\sharp(t)$ be the largest $U$ with
$\omega_{D+1}^\sharp(U)\ge t$ (or $0$ if there is none). Then
\begin{equation}\label{eq:Atsharp}
\theta^\star(t)=\max\bigl\{\theta^\star_\circ(t),\ \Theta_{D+1}^\sharp(t)\bigr\},\qquad D\le\theta^\star(t)<D+\tfrac76 .
\end{equation}
Indeed, one has $\varsigma^\star(D)\ge p_D\ge t$. For $U\ge D$ the numbers $\omega_{D'}^\sharp(U)$ in
\eqref{eq:Alimit} have $D'\ge D$ and $D'\ge U-1$. Now $\omega_D^\sharp(U)\ge t$ only if $\beta_D^\sharp(U)\ge0$, which
by the third number in \eqref{eq:Abetasharp} implies $U\le\phi_{D,\iota}(p_D)\le\phi_{D,\iota}(t)$ for some $\iota$;
and for $D'\ge D+2$ one has $\omega_{D'}^\sharp(U)\le\omega_{D'}^\sharp(D'-1)<p_{D'-1}\le p_{D+1}$ (see the proof of
Lemma~\ref{lem:Alimit}). For $U\ge D+1$ the values of $\varsigma^\star_\circ$ are at most $p_{D+1}<t$. Finally, the inequality $\omega_{D+1}^\sharp(U)\ge t>p_{D+1}$ implies $\beta_{D+1}^\sharp(U)>0$, so that
$U-(D+1)<\eta_{D+1,\iota}(U)\le\frac16$ for some $\iota$. As each number in \eqref{eq:Abetasharp} decreases as $U$ increases, the number $\Theta_{D+1}^\sharp(t)$ is the larger, over $\iota\in\{1,2\}$, of the least of the six values of $U$ at which
these numbers, with $D+1$ in place of $D$, equal $(D+1)(D+2)t-1$; in particular
$\Theta_{D+1}^\sharp(t)\le\max\{\phi_{D+1,1}^\sharp(t),\phi_{D+1,3}^\sharp(t)\}$.

For $3\le D\le14$ the pieces of $\theta^\star$ on $(p_{D+1},p_D]$ are listed in Table~\ref{tab:Abands}. For $D\ge15$
one has $p_{D+1}<t_D^{(1)}<t_D^N<p_D$, where
\[
t_D^N:=\frac{6D^2+17D+4}{6D^4+29D^3+57D^2+48D+12}
\]
is the point at which $\phi_{D+1,1}^\sharp(t)=\phi_{D,1}(t)$, and
\begin{equation}\label{eq:Atsplarge}
\theta^\star(t)=\phi_{D+1,1}^\sharp(t)\quad(p_{D+1}<t\le t_D^N),\qquad
\theta^\star(t)=\phi_{D,1}(t)\quad(t_D^N<t\le p_D).
\end{equation}
To see this, note that $\theta^\star_\circ=\max\{\phi_{D,0},\phi_{D,1}\}$ for $D\ge8$, that $\phi_{D+1,1}^\sharp$ has a
steeper slope than $\phi_{D,1}$, and that $\phi_{D,0}(p_{D+1})=D+1<\phi_{D+1,1}^\sharp(p_{D+1})$. It therefore suffices to
show that, for $p_{D+1}<t\le t_D^N$ and $U=\phi_{D+1,1}^\sharp(t)$, the other five numbers in \eqref{eq:Abetasharp} with
$\iota=1$ and $D+1$ in place of $D$ are at least the third one (so that $\Theta_{D+1}^\sharp(t)\ge U$), and that
$\phi_{D+1,3}^\sharp\le\phi_{D+1,1}^\sharp$ on $(p_{D+1},t_D^N]$ and $\phi_{D+1,3}^\sharp\le\phi_{D,1}$ on
$(t_D^N,p_D]$. These are inequalities between linear functions on intervals, so that it suffices to verify them at
the end points, where they are inequalities between rational functions of $D$. After the denominators are cleared,
the polynomials in $D-15$ that result have positive coefficients (the program verifies this); the inequality
$\phi_{D+1,3}^\sharp(t_D^N)\le\phi_{D+1,1}^\sharp(t_D^N)$ fails for $D=14$. In particular
$\theta^\star(p_D)=\phi_{D,1}(p_D)=\phi_{D,1}^\sharp(p_D)$ for $D\ge8$, and $\theta^\star$ is continuous on
$(0,\frac12]$ except at the points $p_5$, $p_6$ and $p_7$, at which it falls by $\frac{21}{1625}$, $\frac7{874}$ and
$\frac2{583}$, respectively.

\begin{table}[ht]
\caption{The function $\theta^\star$ on $(p_{D+1},p_D]$ for $3\le D\le14$: its linear pieces from left to right, the
points at which adjacent pieces meet, and the contribution $\Lambda_D^\dagger$ of the range to $\Lambda^\star$ (see
\eqref{eq:Astar}). For $D\ge15$ see \eqref{eq:Atsplarge}.}\label{tab:Abands}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
$D$ & pieces & inner end points & $\Lambda_D^\dagger$\\
\midrule
$3$ & $\phi_{4,2}^\sharp$, $\phi_{3,0}$, $\phi_{3,2}$ & $\frac3{55}$, $\frac3{52}$ & \\
$4$ & $\phi_{5,3}^\sharp$, $\phi_{5,2}^\sharp$, $\phi_{4,0}$, $\phi_{4,2}$ & $\frac{1081}{31800}$, $\frac1{27}$, $\frac{31}{820}$ & $0.093377852675\ldots$\\
$5$ & $\phi_{6,1}^\sharp$, $\phi_{6,3}^\sharp$, $\phi_{6,2}^\sharp$, $\phi_{5,2}$ & $\frac{131}{5436}$, $\frac{649}{26376}$, $\frac{991}{37212}$ & $0.062960622165\ldots$\\
$6$ & $\phi_{7,1}^\sharp$, $\phi_{7,3}^\sharp$, $\phi_{7,2}^\sharp$, $\phi_{6,2}$ & $\frac{535}{29316}$, $\frac{505}{27104}$, $\frac{887}{44854}$ & $0.045325327436\ldots$\\
$7$ & $\phi_{8,1}^\sharp$, $\phi_{8,3}^\sharp$, $\phi_{8,2}^\sharp$, $\phi_{7,1}$, $\phi_{7,2}$ & $\frac{1223}{85536}$, $\frac{433}{29664}$, $\frac{79}{5182}$, $\frac9{560}$ & $0.034191925112\ldots$\\
$8$ & $\phi_{9,1}^\sharp$, $\phi_{9,3}^\sharp$, $\phi_{9,2}^\sharp$, $\phi_{8,1}$ & $\frac{688}{59805}$, $\frac{1949}{165960}$, $\frac{3583}{296056}$ & $0.026711284764\ldots$\\
$9$ & $\phi_{10,1}^\sharp$, $\phi_{10,3}^\sharp$, $\phi_{10,2}^\sharp$, $\phi_{9,1}$ & $\frac{139}{14700}$, $\frac{361}{37400}$, $\frac{2203}{223956}$ & $0.021444283625\ldots$\\
$10$ & $\phi_{11,1}^\sharp$, $\phi_{11,3}^\sharp$, $\phi_{11,2}^\sharp$, $\phi_{10,1}$ & $\frac{841}{106326}$, $\frac{2383}{295152}$, $\frac{1771}{217284}$ & $0.017596748713\ldots$\\
$11$ & $\phi_{12,1}^\sharp$, $\phi_{12,3}^\sharp$, $\phi_{12,2}^\sharp$, $\phi_{11,1}$ & $\frac{1835}{273312}$, $\frac{25}{3648}$, $\frac{788}{114827}$ & $0.014700317437\ldots$\\
$12$ & $\phi_{13,1}^\sharp$, $\phi_{13,3}^\sharp$, $\phi_{12,1}$ & $\frac{142}{24609}$, $\frac{280499}{47909472}$ & $0.012465096843\ldots$\\
$13$ & $\phi_{14,1}^\sharp$, $\phi_{14,3}^\sharp$, $\phi_{13,1}$ & $\frac{2141}{427140}$, $\frac{29177}{5773964}$ & $0.010703841143\ldots$\\
$14$ & $\phi_{15,1}^\sharp$, $\phi_{15,3}^\sharp$, $\phi_{14,1}$ & $\frac{1147}{261000}$, $\frac{430393}{97694100}$ & $0.009291352789\ldots$\\
\bottomrule
\end{tabular}
\end{table}

For $\frac1{12}<t\le\frac3{34}$ one has $\theta^\star(t)=\phi_{3,2}^\sharp(t)=(168-1104t)/25$, for
$\frac3{34}<t\le\frac{17}{190}$ one has $\theta^\star(t)=6-36t$, and for
$\frac{17}{190}<t\le\frac12$ one has $\theta^\star(t)=(P_w-t)/\kappa_w$, with $P_w:=1-\lambda_w+\kappa_w$, where $w$
is the word of Table~\ref{tab:Awords} for which $t$ lies between the values of $1-\lambda_w-\kappa_w(U-1)$ at the end
points of its interval, except that $\theta^\star(t)=2-2t$ for $t\ge\frac9{20}$. Sixteen words occur for
$\frac{17}{190}<t\le\frac{41}{191}$, those from $BABAABAAA$ to $ABABAAA$; the end points of the twenty-one ranges of
$t$ between $\frac1{20}$ and $\frac{41}{191}$ are the numbers $\frac1{20}$, $\frac3{55}$, $\frac3{52}$, $\frac1{12}$,
$\frac3{34}$, $\frac{17}{190}$, $\frac5{54}$, $\frac{17}{166}$, $\frac5{46}$, $\frac4{33}$, $\frac{17}{132}$,
$\frac{41}{300}$, $\frac9{64}$, $\frac7{47}$, $\frac{11}{72}$, $\frac{11}{68}$, $\frac16$, $\frac{93}{544}$,
$\frac5{28}$, $\frac8{41}$, $\frac{17}{83}$ and $\frac{41}{191}$. By the formula of Lemma~\ref{lem:I}(ii), the
integral of $1/(t\,\theta^\star(t))$ over $(0,\frac{41}{191}]$ is the sum of the twenty-one logarithmic terms in
\eqref{eq:Astar}, taken in the order of decreasing $t$, and of the numbers $\Lambda_D^\dagger$ with $D\ge4$, each of
which is the contribution of the range $(p_{D+1},p_D]$; that is, it equals $\Lambda^\star$. With $\theta^\star_\circ$
in place of $\theta^\star$, that is, without the numbers in (g) of Definition~\ref{def:Asaving}, the contribution of
$(p_{D+1},p_D]$ would be $\Lambda_D^\sharp$. Without the numbers in (f) and (g) one would have
$\theta^\star(t)=(D+1)(1-Dt)$ for $1/(D^2+2D+2)<t\le p_D$ and $\theta^\star(t)=\phi_{D,0}(t)$ for
$p_{D+1}<t\le1/(D^2+2D+2)$, when $D\ge4$, and the contribution of $(p_{D+1},p_D]$ would be $\Lambda_D^\star$; for the
tent alone it would be $\Lambda_D$.

With $\varsigma^\star$ in place of $\varsigma$, the heuristic argument of \S\ref{ss:origin}, with the change of regime
at a point $z_0$, gives the constant
\[
2+\log\frac{1-z_0}{z_0}+2\int_0^{2z_0}\frac{\mathrm{d}t}{t\,\theta^\star(t)} .
\]
Its derivative with respect to $z_0$ is $z_0^{-1}\bigl(2/\theta^\star(2z_0)-1/(1-z_0)\bigr)$. The function
$\theta^\star$ is nonincreasing, and each of its linear pieces has slope less than $-1$ (for $t>\frac{41}{191}$ the
pieces are the inverses of the lines of the $B$-led words of Table~\ref{tab:Awords}, and $2-2t$ for
$t\ge\frac9{20}$), so that $\theta^\star(t)+t$ is decreasing. As
$\theta^\star(\frac{41}{191})=\frac{341}{191}$, it follows that
$\theta^\star(t)>2-t$ for $t<\frac{41}{191}$ and $\theta^\star(t)<2-t$ for $t>\frac{41}{191}$; that is, one has $2/\theta^\star(2u)<1/(1-u)$ for $u<\frac{41}{382}$, with the opposite inequality for $u>\frac{41}{382}$. So the
constant is least for $z_0=\frac{41}{382}$, where it equals $C_0^\star$. A change of regime at $z_0=\frac1{10}$, as in
\S\ref{s:pot}, would give $2+\log9+2\int_0^{1/5}\mathrm{d}t/(t\,\theta^\star(t))=6.220804\ldots$ instead. In the
potentials below the change of regime is made at a point $z_0<\frac{13}{120}$ (Lemma~\ref{lem:Apot}), so that
the hypothesis $W\le X^{1/8-\varepsilon}$ of Lemma~\ref{lem:iter} holds there.

\begin{lemma}\label{lem:Asaving}
Let $k\ge5$.

\textup{(i)} Let $p_1(k)$ be the largest of $3k$ and of the numbers $p_1$ of
Proposition~\textup{\ref{prop:Apairs}} for the words of $\mathcal{W}$ that are admissible for $k$. In the situation of \S\ref{s:exp}, let $0<\omega<1/k$, and suppose that
$m\le X$ and that every prime factor of $m$ lies in $(p_1(k),X^\omega]$. Then
$\mathcal{S}\ll X^{1-\varsigma^\star(U,\vartheta)+10\omega+\varepsilon}$ for every $\varepsilon>0$, with an implied
constant at most $c(k,\varepsilon)^J$, where $c(k,\varepsilon)$ depends on $k$ and $\varepsilon$ only.

\textup{(ii)} The function $\varsigma^\star$ is nonincreasing in $\vartheta$ and upper semicontinuous, and
$\varsigma^\star\le\frac12$. The function $\sigma_k$ is nonincreasing and left-continuous on $[1,\frac12k]$.

\textup{(iii)} For $\frac32\le\theta\le\min\{\frac94,\frac k2\}$ one has $\sigma_k(\theta)\ge\frac16(3-\theta)$.
Moreover $\frac18\le\sigma_k(\frac94)\le\frac{271}{1944}$, so that $\theta_k(t)\ge\frac94$ for $0<t\le\frac18$.
\end{lemma}
\begin{proof}
(i) The number $1-\frac12U$ is the exponent saved by Lemma~\ref{lem:vdc}(i), the numbers in (b) are those of
Lemma~\ref{lem:Agreedy}, the numbers in (c) are those of Corollary~\ref{cor:Amv}, and the numbers in (d) are at most
those of Proposition~\ref{prop:Apairs}, by its last assertion, as $U\le k\vartheta$. The numbers in (f) are those of
Corollary~\ref{cor:Acancel}, whose hypothesis on the prime factors of $m$ holds because $p_1(k)\ge3k$. For the numbers
in (e) let
$\beta_D^*\ge0$, and let $f(\beta)$ be the minimum in (e). If $\beta=0$, then $G_2=E_1$ and $G_1\le E_2$, so that
$f(0)/(D(D+1))$ does not exceed the number in (c), which is admitted, as $U/(D+1)+\vartheta\le(D+\vartheta)/(D+1)<1$.
If $0<\beta<\beta_D^*$, then $f(\beta)/(D(D+1))\le\varrho_\beta$, and Corollary~\ref{cor:Amult} applies for
$\varepsilon$ small, as $f$ is continuous; its hypothesis $J\le X^{\varepsilon/2}$ holds for large $X$, because the
prime factors of $m$ exceed $p_1(k)\ge11$ and $m\le X$. The factor $\log(2qm)$ in Lemma~\ref{lem:vdc}(i) is $\ll\log
X$, because $q\le m^k$ and $m\le X$. The numbers in (g) are those of Corollary~\ref{cor:Amultc}, in the same way:
if $0<\beta<1-U/(D+1)-\vartheta$, the corollary applies for small $\varepsilon$, its hypothesis on the prime factors
of $m$ holding because $p_1(k)\ge3k$; the minimum in (g) is a continuous function of $\beta$, so that the end points
of the interval may be approached from inside (and if the interval is the single point $\beta=0$, then $E_6'=0$). For
a given $k$ and $\varepsilon$ only finitely many estimates are involved; in (e) and (g) it suffices to take $\beta$
from a finite set, by continuity.

(ii) Each of the numbers in (b)--(g) is nonincreasing in $\vartheta$, and the conditions attached to those
in (c)--(g) remain valid when $\vartheta$ decreases; in (e) the numbers $G_i$, $E_3$, $E_4$ and
$\beta_D^*$ decrease with $\vartheta$, and in (g) the terms of the minimum and the end point $1-U/(D+1)-\vartheta$
decrease with $\vartheta$. Consider one of these numbers as a function of $(U,\vartheta)$,
with the value $0$ where it is not admitted or negative. In case (b) this function is continuous, by its definition as
the larger of $0$ and a minimum of linear functions. In case (c) it is continuous, because
$E_3=-(D+1)\vartheta\le0$ when $U/(D+1)+\vartheta=1$. In cases (d)--(g) it is the positive part of a continuous function on
a closed set, and $0$ outside that set, so that it is upper semicontinuous; in (e) and (g) the maximum over an interval
of values of $\beta$, whose end point depends continuously on $(U,\vartheta)$, is continuous, and in (f) the condition
$U/(D+1)+\vartheta<1$ may be replaced by $U/(D+1)+\vartheta\le1$, because $E_6=0$ in the case of equality. Hence
$\varsigma^\star$ is upper semicontinuous. The numbers in (a)--(g) are smaller than $\frac12$,
at most $\frac14$, at most $\frac1{12}$, smaller than $1-\lambda_w\le\frac12$, at most $2/(D(D+1))\le\frac16$,
at most $\frac1{12}$, and at most $\frac32/(D(D+1))\le\frac18$ (as $1-U/(D+1)\le\frac12$ in (g)), respectively. If
$1<\theta<\theta'$, then $\sigma_k(\theta')\le\inf_{U\le\theta}\varsigma^\star(U,\theta'/k)\le\sigma_k(\theta)$.
Finally let $\theta_n\uparrow\theta$ with $\theta>1$, and let $1<U\le\theta$. Then
$U_n:=\min\{U,\theta_n\}$ tends to $U$, and $\limsup\sigma_k(\theta_n)\le
\limsup\varsigma^\star(U_n,\theta_n/k)\le\varsigma^\star(U,\theta/k)$. Taking the infimum over $U$ we get
$\lim\sigma_k(\theta_n)\le\sigma_k(\theta)$, and the reverse inequality holds because $\sigma_k$ is nonincreasing.

(iii) Let $\frac32\le\theta\le\min\{\frac94,\frac k2\}$, put $\vartheta:=\theta/k$, and let $1<U\le\theta$; then
$\vartheta\le\frac12$. If $U\le\frac32$, then $\varsigma^\star(U,\vartheta)\ge1-\frac12U\ge\frac14\ge\frac16(3-\theta)$.
If $U>\frac32$, then $\frac14(U-\vartheta)\ge\frac14$ and $\frac12(1-\vartheta)\ge\frac14\ge\frac16(3-U)$, so that
$\mathfrak{s}_1(U,\vartheta)=\frac16(3-U)\ge\frac16(3-\theta)$. This proves the first assertion, which gives
$\sigma_k(\frac94)\ge\frac18$, as $\frac94\le\frac12k$. By (ii) and Lemma~\ref{lem:Alimit}(ii), we have $\sigma_k(\frac94)\le\varsigma^\star(\frac94,\frac9{4k})\le\varsigma^\star(\frac94,0)\le\varsigma^\star(\frac94)$, and
this is $\frac{271}{1944}$, the value at $\frac94$ of the line of the word $ABAABAAA$ (Table~\ref{tab:Awords}). The last
assertion follows from the definition of $\theta_k$.
\end{proof}

Lower bounds for $\theta_k$ are obtained from the following lemma, in which the estimates are arranged in a chain.
Its last two parts concern the end point $v/(1-\theta_k(2v)/k)$ of a step that begins at $v$ (see \S\ref{ss:Arec}).

\begin{lemma}[chains]\label{lem:Achain}
Let $k\ge5$ and $t>0$, and let $0\le\vartheta\le\frac12$. Let $\mathcal{I}_0:=(1,2-2t]$; for integers $j$ with $1\le j\le k-2$
and $2^{j+1}t\le1$ let
\[
\mathcal{I}_j:=\bigl[\,j\vartheta+2^{j+1}t,\ j+2-(2^{j+2}-2)t\,\bigr];
\]
and for integers $D$ with $3\le D\le k-1$ and $t_D:=D(D+1)\,t\le1$ let $\mathcal{T}_D:=[l_D,r_D]$ (we call these
intervals \emph{tents}), where
\begin{align*}
l_D&:=\tfrac12(D+1)\bigl(t_D+(D-1)\vartheta\bigr),\\
r_D&:=\min\Bigl\{\frac{(D+1)\bigl(D-1-t_D-(2D-1)\vartheta\bigr)}{D-2},\ (D+1)\Bigl(1-\frac{t_D+(3D-1)\vartheta}{2D-2}\Bigr),\\
&\hspace{5em}D+1-t_D-D\vartheta\Bigr\}.
\end{align*}
For integers $D$ with $3\le D\le k-1$ let $\mathcal{M}_D:=[(D+1)\mu_D^-,(D+1)\mu_D^+]$, where, with
$T:=D(D+1)\,t$,
\begin{align*}
\mu_D^-&:=\max\Bigl\{T-1+D\vartheta,\ D\vartheta,\ T-\frac{D-1}D+(D+1)\vartheta,\ \frac{D(T-1+D\vartheta)}{D-1},\\
&\hspace{4em}\frac{T+(2D-1)\vartheta}3,\ \frac{(D-1)T-D+(D^2-D+1)\vartheta}{D-3}\Bigr\},\\
\mu_D^+&:=\min\Bigl\{\frac{2D-2-DT-(3D-1)\vartheta}{D-2},\ 2-T-\frac{(2D-1)\vartheta}{D-1},\
\frac{D(2-T-\vartheta)}{D+1},\\
&\hspace{4em}\frac{D-1-T-(3D-1)\vartheta}{D-2},\ \frac{D-T-(2D-1)\vartheta}{D-1},\ \frac{D(1-\vartheta)}{D+1},\\
&\hspace{4em}1-\frac{T+(3D-1)\vartheta}{2D-2},\ 1-\frac{T+D\vartheta}{D+1}\Bigr\};
\end{align*}
for $D=3$ the last term of $\mu_3^-$ is omitted, and $\mathcal{M}_3:=\emptyset$ if $2T+7\vartheta>3$. For integers $D$
with $3\le D\le k-2$ and $t_D\le1$, and for $\iota\in\{1,2\}$, let
$\mathcal{Q}_{D,\iota}:=[\max\{l_D,D-\frac12\},r^{\mathcal{Q}}_{D,\iota}]$ if $(D+3)\vartheta\le\frac14$, and
$\mathcal{Q}_{D,\iota}:=\emptyset$ otherwise, where, with $\varkappa:=\varkappa_\iota$,
\begin{align*}
r^{\mathcal{Q}}_{D,\iota}:=\min\Bigl\{&\frac{(D+1)\bigl(D-1-t_D-(2D-1)\vartheta\bigr)}{D-2},\ 
(D+1)\Bigl(1-\vartheta-\frac{t_D}{2D-1}\Bigr),\\
&\frac{(D+1)\bigl(D+1-(\iota+2)\varkappa-t_D-(D+1+2(\iota+1)\varkappa D)\vartheta\bigr)}{D+1-2(\iota+1)\varkappa}\Bigr\}.
\end{align*}
For integers $D$ with $3\le D\le k-2$ and for $\iota\in\{1,2\}$ let $\mathcal{N}_{D,\iota}:=[l^{\mathcal{N}}_D,
r^{\mathcal{N}}_{D,\iota}]$ if $(D+3)\vartheta\le\frac14$, and $\mathcal{N}_{D,\iota}:=\emptyset$ otherwise, where
$l^{\mathcal{N}}_D:=\frac12(D+1)(1+(D-1)\vartheta)$ and $r^{\mathcal{N}}_{D,\iota}$ is the least of the fourteen numbers
\[
\frac{x_0+x_\beta L+x_\vartheta\vartheta-T}{-x_U}\qquad(L\in\{0,T-1\}),
\]
one pair for each of the seven terms $x_0+x_UU+x_\beta\beta+x_\vartheta\vartheta$ of the minimum in (g) of
Definition~\ref{def:Asaving} other than $1+\beta$, that is, for $G_1$, $G_3$, $E_5'$, $E_6'$, $E_7$, $E_8$ and $E_9$
with this $D$ and $\iota$. Further, for
integers $J$ with $0\le J\le k-2$ and $2^{J+1}t\le1$ put $R_J(t):=J+2-(2^{J+2}-2)t$. Finally, for each
word $w\in\mathcal{W}$ that is admissible for $k$, if $\vartheta\le\vartheta_w$, put $P_w:=1-\lambda_w+\kappa_w$ and
$(\gamma_1,\delta_1):=(\kappa_w,\frac12)$, and, if $c:=k-E_w+1$ satisfies $\kappa_wc\ge1$, put $(\gamma_2,\delta_2):=(\kappa_w-\frac1{2c},\frac k{2c})$; for the indices $\nu$ for which $(\gamma_\nu,\delta_\nu)$
is defined let
\[
\mathcal{P}_{w,\nu}:=\bigl[1+c_w\vartheta,\ R_{w,\nu}(t)\bigr],\qquad\text{where}\quad
R_{w,\nu}(t):=\frac{P_w-t-\delta_\nu\vartheta}{\gamma_\nu}.
\]

\textup{(i)} A number $U$ with $1<U\le k\vartheta$ satisfies $\varsigma^\star(U,\vartheta)\ge t$ if and only if it lies
in one of these intervals. Hence, if $\theta:=k\vartheta>1$, then $\sigma_k(\theta)\ge t$ if and only if the
intervals cover $(1,\theta]$.

\textup{(ii)} Let $J$ be as above. Then $\mathcal{I}_0\cup\dots\cup\mathcal{I}_J\supseteq(1,R_J(t)]$.

\textup{(iii)} Let $\theta:=k\vartheta>1$. Let $\mathcal{J}_0$ be either $(1,R_J(t)]$, for some $J$ as above, or an
interval $\mathcal{P}_{w,\nu}$ with $c_w=0$, and let $\mathcal{J}_1,\dots,\mathcal{J}_m$ $(m\ge0)$ be intervals of the
kinds $\mathcal{P}_{w,\nu}$, $\mathcal{T}_D$, $\mathcal{M}_D$, $\mathcal{Q}_{D,\iota}$ and $\mathcal{N}_{D,\iota}$ (as far as they
are defined). Suppose that for
$1\le i\le m$ the left end point of $\mathcal{J}_i$ does not exceed the right end point of $\mathcal{J}_{i-1}$, and that
$\theta$ does not exceed the right end point of $\mathcal{J}_m$. Then $\sigma_k(\theta)\ge t$, and consequently
$\theta_k(t)\ge\theta$. We call such a sequence a \emph{chain}.

\textup{(iv)} Fix the types of the intervals of a chain, that is, the numbers $J$, the words $w$ and indices $\nu$,
the degrees $D$ of the tents and of the intervals $\mathcal{M}_D$, and the pairs $(D,\iota)$ of the intervals
$\mathcal{Q}_{D,\iota}$ and $\mathcal{N}_{D,\iota}$, in their order, and suppose that no interval $\mathcal{Q}_{D,\iota}$
follows directly upon an interval $(1,R_J(t)]$. Then each of the conditions on
$\vartheta$ in \textup{(iii)}, together with the conditions $\vartheta\le\vartheta_w$ for the intervals
$\mathcal{P}_{w,\nu}$, the conditions $(D+3)\vartheta\le\frac14$ for the intervals $\mathcal{Q}_{D,\iota}$ and
$\mathcal{N}_{D,\iota}$, and the
condition $2T+7\vartheta\le3$ if $\mathcal{M}_3$ occurs, is equivalent to a finite set
of conditions of the form $\vartheta\le a_1-a_2t$ with real numbers $a_1$ and $a_2\ge0$ that do not depend on $t$ and
$\vartheta$. Let $\hat\theta(t)$ be the smaller of $\frac12k$ and $k$ times the least of the numbers
$\min\{a_1,1\}-a_2t$ that belong to these conditions. Then $\theta_k(t)\ge\hat\theta(t)$ for every $t>0$ for which the
types are admissible, that is, for which $2^{J+1}t\le1$ for the numbers $J$ and $t_D\le1$ for the tents
$\mathcal{T}_D$ and the intervals $\mathcal{Q}_{D,\iota}$ that occur. On every interval of such numbers $t$ the function $\hat\theta$ is concave, piecewise
linear and nonincreasing, and $t\mapsto t/(1-\hat\theta(t)/k)$ is positive and nondecreasing.

\textup{(v)} Let $\mathcal{I}$ be such an interval, and let $0<a<b$ with $[2a,2b]\subseteq\mathcal{I}$. Then
\[
\frac{v}{1-\theta_k(2v)/k}\ge\frac{a}{1-\hat\theta(2a)/k}\qquad(a\le v\le b).
\]
\end{lemma}
\begin{proof}
(i) As $t>0$, the number $0$ in (a) of Definition~\ref{def:Asaving} is irrelevant, and it suffices to show that each
interval of the list is the set of the numbers $U>1$ at which one of the other numbers of the definition is admitted
and at least $t$. For $\mathcal{I}_0$ and the number $1-\frac12U$ this is clear. For $\mathcal{I}_j$ and
$\mathfrak{s}_j(U,\vartheta)$ it follows from \eqref{eq:Agreedy}, because the condition $2^jt\le1-\vartheta$ there is
implied by $2^{j+1}t\le1$, as $\vartheta\le\frac12$. For $\mathcal{T}_D$ and the number in (c) with this $D$, the
inequality $U\ge l_D$ is equivalent to $E_1\ge t_D$, and $U\le r_D$ to $\min\{E_2,E_3,E_4\}\ge t_D$; moreover
$E_3\ge t_D>0$ implies that $U/(D+1)+\vartheta<1$, and $\min\{1,E_1,\dots,E_4\}\ge t_D$ requires $t_D\le1$. For
$\mathcal{P}_{w,\nu}$ and the $\nu$-th number in (d), the conditions $\vartheta\le\vartheta_w$ and $U\ge1+c_w\vartheta$
are those of (d), and, as $U\le k\vartheta$, the inequality between that number and $t$ reads
$\gamma_\nu U\le P_w-t-\delta_\nu\vartheta$, that is, it reads $U\le R_{w,\nu}(t)$; here $\gamma_\nu>0$, as $\gamma_2\ge
\frac12\kappa_w$. For $\mathcal{M}_D$ and the number in (e) with this $D$ let $U_1:=U/(D+1)$. The maximum in (e) is
attained, so that this number is admitted and at least $t$ if and only if some $\beta$ with $0\le\beta\le\beta_D^*$
satisfies $1+\beta\ge T$, $G_1\ge T$, $G_2\ge T$ and $G_3\ge T$, and moreover $E_3\ge T$ and $E_4\ge T$. Solved for
$\beta$, these conditions say that $\beta$ is at least each of the three numbers $0$, $T-1$ and $T-2U_1+(D-1)\vartheta$,
and at most each of the four numbers $1-\frac{D+1}DU_1-\vartheta$ and $U_1-D\vartheta$, whose minimum is $\beta_D^*$, the number $((D-1)(1-U_1)+U_1-(3D-1)\vartheta-T)/(D-1)$, from $G_1\ge T$, and the number $(1+(D-1)(1-U_1)-(2D-1)\vartheta-T)/(D-2)$, from $G_3\ge T$. Such a number $\beta$ exists if and only if each of the
three lower bounds is at most each of the four upper bounds. These twelve inequalities and the inequalities
$E_3\ge T$ and $E_4\ge T$ are linear in $U_1$. For $D\ge4$ six of them say that $U_1$ is at least one of the six terms
of $\mu_D^-$, and the other eight that $U_1$ is at most one of the eight terms of $\mu_D^+$; for instance, the condition $T-1\le U_1-D\vartheta$ gives the first term of $\mu_D^-$, and $T-1\le1-\frac{D+1}DU_1-\vartheta$ the third term of
$\mu_D^+$. For $D=3$ the same holds, except that the inequality between $T-2U_1+2\vartheta$ and the bound from
$G_3\ge T$ does not involve $U_1$ and reads $2T+7\vartheta\le3$. Hence the number in (e) is admitted and at least
$t$ exactly when $U\in\mathcal{M}_D$. For $\mathcal{Q}_{D,\iota}$ and the number in (f) with this $D$ and $\iota$, the
inequality $U\ge l_D$ is equivalent to $E_1\ge t_D$, and the three terms of $r^{\mathcal{Q}}_{D,\iota}$ are the
largest numbers $U$ with $E_2\ge t_D$, with $E_6\ge t_D$ and with $E_5\ge t_D$, respectively; moreover
$E_6\ge t_D>0$ implies that $U/(D+1)+\vartheta<1$, the other two conditions of (f) are $U\ge D-\frac12$ and
$(D+3)\vartheta\le\frac14$, and $t_D\le1$ is required as for the tents. For $\mathcal{N}_{D,\iota}$ and the number in
(g) with this $D$ and $\iota$, each of the seven terms $X$ named above has $x_U<0$ and $x_\beta<0$. Hence the
maximum in (g) is at least $T$ if and only if all seven terms are at least $T$ for $\beta=\max\{0,T-1\}$, the least
value of $\beta$ with $1+\beta\ge T$; the condition $\beta\le1-U/(D+1)-\vartheta$ of (g) then follows from $E_6'\ge
T>0$, which also gives $U/(D+1)+\vartheta<1$. As the terms decrease in $\beta$, this holds if and only if they are at
least $T$ both for $\beta=0$ and for $\beta=T-1$, that is, if and only if $U\le r^{\mathcal{N}}_{D,\iota}$; the
other two conditions of (g) are $U\ge l^{\mathcal{N}}_D$ and $(D+3)\vartheta\le\frac14$. The second assertion of (i)
follows, since $\theta\le\frac12k$ and $\sigma_k(\theta)\ge t$ means that
$\varsigma^\star(U,\vartheta)\ge t$ for $1<U\le\theta$.

(ii) We use induction on $J$; for $J=0$ the assertion is clear, as $R_0(t)=2-2t$. Let $J\ge1$. Then $2^Jt\le1$, and by
the induction hypothesis the intervals $\mathcal{I}_0,\dots,\mathcal{I}_{J-1}$ cover $(1,R_{J-1}(t)]$. The interval
$\mathcal{I}_J$ ends at $R_J(t)$, and it begins at a point that does not exceed $R_{J-1}(t)$, that is, one has $J\vartheta\le J+1-(2^{J+2}-2)t$: for $J=1$ this reads $\vartheta\le2-6t$, which holds as $t\le\frac14$, and for
$J\ge2$ the right hand side is at least $J-1+2t$, as $2^{J+1}t\le1$, while $J\vartheta\le\frac12J\le J-1$.

(iii) By (ii) each interval $(1,R_J(t)]$ is contained in $\mathcal{I}_0\cup\dots\cup\mathcal{I}_J$, and an interval
$\mathcal{P}_{w,\nu}$ with $c_w=0$ begins at $1$. By the hypotheses, each $\mathcal{J}_i$ with $i\ge1$ begins at a
point that does not exceed the right end point of its predecessor; so, by induction on $i$, the union of
$\mathcal{J}_0,\dots,\mathcal{J}_i$ contains the interval from $1$, exclusive, to the largest of the right end points of
these intervals (an interval may be empty, but then its right end point is smaller than its left end point, and the
step is trivial). Hence the union of all of them contains $(1,\theta]$, and (i) and (ii) give the assertion.

(iv) Each left end point in (iii) is the largest of finitely many terms $\lambda_0+\lambda_1t+\lambda_2\vartheta$,
and each right end point the least of finitely many terms $\rho_0-\rho_1t-\rho_2\vartheta$, with real coefficients; so
a condition between a left and a right end point, or between $\theta$ and a right end point, is equivalent to the
conditions between the individual terms. From the definitions one reads off that $\lambda_1,\lambda_2,\rho_1\ge0$ and
$\rho_2>0$, with two exceptions: the right end point $R_J(t)$ has $\rho_2=0$, and the left end point $1+c_w\vartheta$
of $\mathcal{P}_{w,\nu}$ has $\lambda_2=c_w$; for the right end points $R_{w,\nu}(t)$ note that $\gamma_\nu$ and
$\delta_\nu$ are positive. For the left end points of the tents and of the intervals $\mathcal{M}_D$ one has
$\lambda_2>0$, and so has the left end point $l^{\mathcal{N}}_D$ of $\mathcal{N}_{D,\iota}$; the left end point of
$\mathcal{Q}_{D,\iota}$ has the terms of $l_D$ and the term $D-\frac12$, for which $\lambda_1=\lambda_2=0$. The terms
of $r^{\mathcal{N}}_{D,\iota}$ have $\rho_1=D(D+1)/(-x_U)$ or $\rho_1=(1-x_\beta)D(D+1)/(-x_U)$, and
$\rho_2=x_\vartheta/x_U>0$, as every $x_\vartheta$ is negative. Hence the condition between a term of a left end point and a term of a right end point reads
$(\lambda_2+\rho_2)\vartheta\le\rho_0-\lambda_0-(\lambda_1+\rho_1)t$, where $\lambda_2+\rho_2>0$: if $\rho_2=0$, the
right end point is $R_J(t)$, and the left end point belongs to a tent, to an interval $\mathcal{M}_D$ or
$\mathcal{N}_{D,\iota}$, or to an interval $\mathcal{P}_{w,\nu}$ with $c_w>0$, since the left end point of $\mathcal{J}_0$ is not compared and no
interval $\mathcal{Q}_{D,\iota}$ follows upon $(1,R_J(t)]$. The condition
between $\theta=k\vartheta$ and a term of a right end point reads $(k+\rho_2)\vartheta\le\rho_0-\rho_1t$. So all
these conditions have the form $\vartheta\le a_1-a_2t$ with $a_2\ge0$, and so do the conditions $\vartheta\le
\vartheta_w$, $(D+3)\vartheta\le\frac14$ and $2T+7\vartheta\le3$, as $T=12t$ in the last one. For example, the condition $l_{D_1}\le R_J(t)$ reads
\[
\vartheta\le\frac{2(J+2)}{D_1^2-1}-\frac{t}{D_1-1}\Bigl(\frac{2(2^{J+2}-2)}{D_1+1}+D_1(D_1+1)\Bigr),
\]
and here the number $a_1=2(J+2)/(D_1^2-1)$ may exceed $1$. For an interval $\mathcal{P}_{w,\nu}$ that follows
$(1,R_J(t)]$ the condition $1+c_w\vartheta\le R_J(t)$ reads $c_w\vartheta\le J+1-(2^{J+2}-2)t$; the condition
$\theta\le R_{w,\nu}(t)$ reads $(k\gamma_\nu+\delta_\nu)\vartheta\le P_w-t$; and the condition
$l_{D_1}\le R_{w,\nu}(t)$ reads
\[
\bigl(\tfrac12\gamma_\nu(D_1^2-1)+\delta_\nu\bigr)\vartheta\le P_w-\bigl(1+\tfrac12\gamma_\nu D_1(D_1+1)^2\bigr)t .
\]
For the conditions $l_{D+1}\le r_D$ and $\theta\le r_D$ between tents one has $a_1<1$: the three terms of $r_D$ have
$\rho_2\ge3$ and $\rho_0\le\rho_2+1$, and $l_{D+1}$ has $\lambda_0=0$ and $\lambda_2=\frac12(D+2)D\ge4$, so that
$a_1=\rho_0/(\lambda_2+\rho_2)\le(\rho_2+1)/(\rho_2+4)$ for the first condition and $a_1=\rho_0/(k+\rho_2)<1$ for the
second. As
$\min\{a_1,1\}-a_2t\le a_1-a_2t$, the number
$\theta:=\hat\theta(t)$ satisfies all conditions of (iii), and $\theta\le\frac12k$; so $\theta_k(t)\ge\hat\theta(t)$
when $\hat\theta(t)>1$, and otherwise $\theta_k(t)\ge1\ge\hat\theta(t)$. The minimum of $\frac12$ and of finitely
many functions $\min\{a_1,1\}-a_2t$ with $a_2\ge0$ is concave, piecewise linear and nonincreasing. Finally
\[
\frac{t}{1-\hat\theta(t)/k}=\min\Bigl\{2t,\ \min\frac{t}{1-\min\{a_1,1\}+a_2t}\Bigr\},
\]
where the inner minimum is taken over the conditions with $1-\min\{a_1,1\}+a_2t>0$ (the others do not affect
$\hat\theta(t)$, as $\hat\theta(t)\le\frac12k$); each function on the right is positive and nondecreasing for $t>0$,
because $1-\min\{a_1,1\}\ge0$.

(v) Let $a\le v\le b$. By (iv), we have $\theta_k(2v)\ge\hat\theta(2v)$, and as $\theta_k(2v)\le\frac12k$ the left hand side of
the inequality in~(v) is at least $v/(1-\hat\theta(2v)/k)$. By~(iv) this number is at least its value at $v=a$.
\end{proof}

\subsection{Potentials}\label{ss:Apot}
In \S\ref{s:pot} the potential $\mathcal{G}$ enters the induction through Lemma~\ref{lem:pot}, and the proofs
there draw on its particular shape, on the admissibility of $\Theta$ and on the hypothesis $k\ge37$. In this
appendix two other potentials are used, for all $k\ge6$. We therefore record what is used of
\S\S\ref{s:setup}--\ref{s:circle} when $k<37$, and then isolate the properties of a potential on which
Proposition~\ref{prop:main} rests (Lemma~\ref{lem:Apot}).

\emph{The range of $k$.} Let $k\ge6$. Sections~\ref{s:setup}--\ref{s:apriori} and~\ref{s:circle} were written for
$k\ge37$ and for a number $\Theta$ that is admissible for $k$. Apart from \S\ref{s:pot}, and from the evaluation
of the potential of that section in \S\ref{ss:major}, the admissibility of $\Theta$ is used in \eqref{eq:params}, in
Lemma~\ref{lem:saving}, in Corollaries~\ref{cor:fibre} and~\ref{cor:iter}, and in Lemma~\ref{lem:iter}, the last
through the inequality $\Theta\le\frac12k$. The hypothesis $k\ge37$ is used only in the following places: in the inequality
$s>4.19\,k\ge4k+1$ of \S\ref{ss:arcs}, which requires $k\ge6$; in the inequality $s>4.19\,k\ge2k+3$ in the proof of
Proposition~\ref{prop:prune}, which is not needed below; in the inequality $\varrho^\dagger>1.5$ after
Theorem~\ref{thm:mvexplicit} and in its proof, which requires $k\ge27$ and is not needed either (see the proof of
Theorem~\ref{thm:Arec}); and in the inequality $h_k\le\frac15$, on which the second assertion of
Theorem~\ref{thm:explicit} depends. The results from outside the paper that are quoted in these sections hold for
$k\ge6$: \cite[Theorem~2.2]{BW2025} is stated for $k\ge6$ and for all real orders $t\ge4$, with arbitrary weights, so
that \eqref{eq:admexp} is available as explained in \S\ref{s:apriori}; \S\ref{s:exp} holds for $k\ge3$; and the
results of \cite{BW2023,BW2024,Vau1989} that are quoted in \S\ref{ss:arcs} and below are used there for $k\ge4$. In
\S\ref{s:pot} both hypotheses are used at several further points; that section is replaced by Lemma~\ref{lem:Apot}
below.

\emph{The parameters.} Let $\Theta$ be a real number with $1<\Theta\le\frac12k$ and $\sigma_k(\Theta)>0$. In place
of \eqref{eq:params} we suppose that
\begin{equation}\label{eq:Aparams}
0<\delta_0<\tfrac1{40},\qquad0<\varepsilon_2\le\min\{\tfrac1{100},\delta_0\},\qquad0<\gamma\le\frac1{100\,k},\qquad
0<\varepsilon\le\tfrac14\delta_0\,\sigma_k(\Theta);
\end{equation}
thus $\sigma(\Theta)$ is replaced by $\frac12\sigma_k(\Theta)$, and the condition
$\delta_0<\frac12(1-\eta_k(\Theta))$ is omitted. The other parameters are chosen as in \S\ref{ss:params}; in
particular \eqref{eq:eta} holds, and we suppose in addition that $\eta\le\gamma\varepsilon/(4k)$. With these parameters
Corollary~\ref{cor:fibre} holds for $1<\theta\le\Theta$, with $\sigma_k(\theta)$ in place of
$(1-\eta_k(\theta))\sigma(\theta)$, for every modulus $m$ whose prime factors lie in $(p_1(k),X^{\varepsilon/(16k)}]$,
with $p_1(k)$ as in Lemma~\ref{lem:Asaving}(i); this covers the moduli $d\in\mathcal{D}$ of
Lemma~\ref{lem:iter}, since their prime factors are usable, so that they exceed $p_0=L^3>p_1(k)$ when $P$ is large,
and they are at most $R=P^\eta\le X^{\eta/(4\gamma)}\le X^{\varepsilon/(16k)}$ there. Indeed, if $m\le X^{\theta/k}$, and
if $q$ is a divisor of $m^k$ with $q>X$, then $\vartheta\le\theta/k\le\frac12$ and $1<U\le k\vartheta\le\theta$, so
that $\varsigma^\star(U,\vartheta)\ge\varsigma^\star(U,\theta/k)\ge\sigma_k(\theta)$ by Lemma~\ref{lem:Asaving}(ii);
and Lemma~\ref{lem:Asaving}(i), with $\omega=\varepsilon/(16k)$ and with $\frac12\varepsilon$ in place of
$\varepsilon$, takes the place of Lemma~\ref{lem:saving} in the proof, as $10\omega<\frac12\varepsilon$. The implied constant in Lemma~\ref{lem:Asaving}(i) is at most
$c(k,\varepsilon)^J$, as in \S\ref{s:exp}, where $J$ is the number of prime factors of $m$: that lemma takes the
largest of the exponents of Lemmas~\ref{lem:vdc} and~\ref{lem:Agreedy}, of Corollaries~\ref{cor:Amv}
and~\ref{cor:Amult} and of Proposition~\ref{prop:Apairs}; in the proofs of Lemma~\ref{lem:Agreedy}, of
Corollary~\ref{cor:Amult} and of Proposition~\ref{prop:Apairs} the number $J$ enters only through constants of the
form $c(k,\varepsilon)^J$, and
in the proofs of Lemmas~\ref{lem:Apairs} and~\ref{lem:Amv} and of Corollary~\ref{cor:Amv} it enters only
through the number $(6k^5)^J$ of classes of equivalent integers, the constant $C_1'=4k^J(k+1)^J$, the factors $u^J$ and
$d(r_2)\le(k+1)^J$ in Lemma~\ref{lem:Apairs}, and factors that depend on $k$ only, all of them raised to positive
powers at most $1$ (the number $(6k^5)^J$ enters with the power $1$, outside the root in Lemma~\ref{lem:Amv}). Consequently, as in the proof of Corollary~\ref{cor:iter}, hypothesis (F) of
Lemma~\ref{lem:iter} holds with $C=C_1(\omega_1)$ whenever $\frac32\le\theta\le\Theta$ and
$W^2\le X^{\sigma_k(\theta)-2\varepsilon}$. Next put
\begin{gather*}
M(\theta):=\tfrac12(1-\delta_0)\,\sigma_k(\theta)\quad(1\le\theta\le\Theta),\qquad u_\Theta:=M(\Theta),\\
\theta(z):=\max\{\theta\in[1,\Theta]:\ M(\theta)\ge z\}\quad(0<z\le\tfrac{13}{60}).
\end{gather*}
By Lemma~\ref{lem:Asaving}(ii) the function $M$ is positive, nonincreasing and left-continuous, and
$M(1)=\frac14(1-\delta_0)>\frac{13}{60}$. So $\theta(z)$ is well defined, the function $\theta(\cdot)$ is nonincreasing
with values in $[1,\Theta]$, one has $M(\theta(z))\ge z$, and $\theta(z)=\Theta$ exactly when $z\le u_\Theta$. By the
definition of $\theta_k$, we have
\begin{equation}\label{eq:Athetaz}
\theta(z)=\min\bigl\{\Theta,\ \theta_k\bigl(2z/(1-\delta_0)\bigr)\bigr\}\qquad(0<z\le\tfrac{13}{60}).
\end{equation}
In place of \eqref{eq:adm} we have
\begin{equation}\label{eq:Aadm}
\sigma_k\bigl(\theta(z)\bigr)\ge2z+2\delta_0\,u_\Theta\ge2z+2\varepsilon\qquad(0<z\le\tfrac{13}{60}),
\end{equation}
because $\sigma_k(\theta(z))\ge2z/(1-\delta_0)\ge2z+2\delta_0z$ when $z\ge u_\Theta$, while for $z<u_\Theta$ we have
$\sigma_k(\Theta)=2u_\Theta/(1-\delta_0)\ge2u_\Theta+2\delta_0u_\Theta$; moreover
$2\delta_0u_\Theta\ge\frac12\delta_0\sigma_k(\Theta)\ge2\varepsilon$, by \eqref{eq:Aparams}.

\emph{The a priori bound.} We write $(\Psi^\circ,\tau^\circ)$ for one of the following two pairs. In the
\emph{first case} $\Psi^\circ:=\Psi$ on $(0,\frac12]$, where $\Psi(z)=2+\log\frac{1-z}{z}$ as in \S\ref{s:apriori}, while $\Psi^\circ(z):=1/z$ for $z>\frac12$, and $\tau^\circ:=\tau_k$. In the \emph{second case}
$7\le k\le20$, and $\Psi^\circ$ and $\tau^\circ$ are formed with the permissible exponents that Vaughan and Wooley
\cite[\S\S9--22]{VW2000} have tabulated, as follows. We write $\lambda_s=\lambda_s^{(k)}$ $(3\le s\le S_k)$ for the
numbers that are recorded in the table for $k$ in \cite{VW2000}; here
\[
S_k=16,\ 20,\ 22,\ 26,\ 29,\ 32,\ 36,\ 40,\ 43,\ 47,\ 50,\ 54,\ 58,\ 62\qquad(k=7,8,\dots,20).
\]
For $k=8$ the last of these numbers, namely $\lambda_{20}$, is obtained in \cite[\S10]{VW2000} by the process $\mathrm{D}_s$ of
\cite[\S8]{VW2000}; the other entries come with the parameters $\phi_1$ of the iterations that produce them (see
\S\ref{ss:Averif}). Further let $\lambda_0:=0$, $\lambda_1:=1$ and $\lambda_2:=2$. These numbers are
permissible exponents in the sense of \cite[\S2]{VW2000}: for every $\varepsilon'>0$ there is $\eta'>0$ such that the
number of solutions of the equation
\[
n_1^k+\dots+n_s^k=n_{s+1}^k+\dots+n_{2s}^k\qquad\bigl(n_i\in\mathcal{A}(Y,Z)\bigr)
\]
is $\ll Y^{\lambda_s+\varepsilon'}$ whenever $2\le Z\le Y^{\eta'}$. For $s\le2$ this is trivial, or Hua's lemma, as in
\S\ref{s:apriori}; for $s\ge3$ the recorded numbers are stated in \cite[\S8]{VW2000} to be upper bounds for the
exponents that were computed there. Put
\begin{gather*}
\Delta_s:=\lambda_s-2s+k\quad(0\le s\le S_k),\qquad z^{(s)}:=\tfrac12(\Delta_s-\Delta_{s+1})\quad(0\le s<S_k),\\
\Psi_k^{\mathrm{VW}}(z):=\frac1k\min_{0\le s\le S_k}\Bigl(2s+\frac{\Delta_s}{z}\Bigr)\quad(z>0),\qquad
\tau_k^{\mathrm{VW}}:=\frac1{T_k},
\end{gather*}
where the numbers $T_k$ for $k=7,8,\dots,20$ are
\begin{gather*}
48.47,\quad58.01,\quad67.51,\quad76.95,\quad86.40,\quad95.66,\quad104.95,\\
114.19,\quad123.40,\quad132.60,\quad141.78,\quad150.95,\quad160.07,\quad169.18,
\end{gather*}
and let $\Psi^\circ:=\Psi_k^{\mathrm{VW}}$ and $\tau^\circ:=\tau_k^{\mathrm{VW}}$. In the first case we put
$\zeta^\circ:=\frac{13}{60}$, and in the second case $\zeta^\circ:=\frac15$. The following facts are verified by
the program of \S\ref{ss:numerics}, in exact rational arithmetic:
\begin{enumerate}
\item[\textup{(V1)}] the sequence $(\lambda_s)_{0\le s\le S_k}$ is convex, with $\lambda_{s+1}-\lambda_s<2$, and $\Delta_{S_k}>0$;
\item[\textup{(V2)}] $\lambda_k-\lambda_{k-1}\le\frac85$, or equivalently $z^{(k-1)}\ge\frac15$;
\item[\textup{(V3)}] with $u:=k-1$ one has $\tau_k^{\mathrm{VW}}<(k-2\Delta_u)/(4u^2)$.
\end{enumerate}
Here $\Delta_s$ is indexed by the number $s$ of variables on each side of the equation; it is the exponent that is
denoted by $\Delta_{2s}$ in \S\ref{ss:arcs} and in Lemma~\ref{lem:Ainputs}(iii) below, which are indexed by the order
$2s$ of the moment. By (V1) the numbers $\Delta_s$ are positive and decrease, the numbers $z^{(s)}$ are positive and do not increase
with $s$, and the minimum that defines $\Psi_k^{\mathrm{VW}}(z)$ is attained at $s$ when
$z^{(s)}\le z\le z^{(s-1)}$, where $z^{(-1)}:=\infty$ and $z^{(S_k)}:=0$; note that $z^{(0)}=\frac12$, so that
$\Psi_k^{\mathrm{VW}}(z)=1/z$ for $z\ge\frac12$. The number $T_k$ is a rounded-up value of $4u^2/(k-2\Delta_u)$;
for instance $1/\tau_{17}=153.47\ldots$, whereas $T_{17}=141.78$.

\begin{lemma}\label{lem:Ainputs}
Let $k\ge6$, and let $(\Psi^\circ,\tau^\circ)$ be as above.

\textup{(i)} The function $\Psi^\circ$ is continuous, decreasing and locally Lipschitz continuous on
$(0,\infty)$, and $\Psi^\circ(z)=1/z$ for $z\ge\frac12$. The function
$\mathfrak{g}^\circ(z):=-z\,\frac{\mathrm{d}}{\mathrm{d}z}\Psi^\circ(z)$ satisfies
$0\le\mathfrak{g}^\circ\le\Psi^\circ$ almost everywhere, and
\begin{equation}\label{eq:Agcirc}
\Psi^\circ(z)-\mathfrak{g}^\circ(z)\ge2\qquad\text{for almost all }z\in(0,\zeta^\circ].
\end{equation}
In particular $\Psi^\circ\ge2$ on $(0,\zeta^\circ]$.

\textup{(ii)} Let $0<z_*\le\frac12$. In the situation of Lemma~\textup{\ref{lem:apriori}} one has
$D(X,W)\ll P^{\,k\lambda\Psi^\circ(z)+\varepsilon}$ for all $z=\lambda/x\ge z_*$.

\textup{(iii)} The admissible exponents $\Delta_{2w}$ of \textup{(B1)} in \S\textup{\ref{ss:arcs}} can be chosen in
such a way that $\tau(k)\ge\tau^\circ$.
\end{lemma}
\begin{proof}
(i) In the first case $\mathfrak{g}^\circ(z)$ equals $1/(1-z)$ for $z<\frac12$ and $1/z$ for $z>\frac12$. So
$\Psi^\circ-\mathfrak{g}^\circ$ vanishes for $z>\frac12$, and for $z<\frac12$ it equals $\Psi(z)-\frac1{1-z}$, which
is decreasing, vanishes at $z=\frac12$, and is at least $2+\log\frac{47}{13}-\frac{60}{47}>2$ for $z\le\frac{13}{60}$. In the
second case
let $z^{(s)}<z<z^{(s-1)}$. Then
\[
\mathfrak{g}^\circ(z)=\frac{\Delta_s}{k\,z}\ge0\qquad\text{and}\qquad\Psi^\circ(z)-\mathfrak{g}^\circ(z)=\frac{2s}{k}
\ge0,
\]
and if $z<\frac15$, then $s\ge k$ by (V2). By (V1) each of the functions $2s+\Delta_s/z$ is decreasing, and
hence so is their minimum.

(ii) In the first case this is Lemma~\ref{lem:apriori} when $z\le\frac12$, and for $z\ge\frac12$ it is the trivial
bound $D(X,W)\le X^k=P^{kx}$, because $k\lambda\Psi^\circ(z)=kx$. In the second case let $0\le s\le S_k$ and
$a\in\mathcal{W}(X)$. As $|a(n)|\le1$, the mean value of order $2s$ of $F_a$ is at most the number of solutions of the
equation displayed above with $n_i\in\mathcal{A}(X,R)$. So it is $\ll X^{2s-k+\Delta_s+\varepsilon'}$, uniformly in
$a$, when $\eta$ is small, because $R\le X^{\eta/\gamma}$; and the argument in the proof of Lemma~\ref{lem:apriori},
applied with $v=2s$, gives $D(X,W)\ll W^{2s}X^{\Delta_s}P^{\varepsilon/2}=P^{\lambda(2s+\Delta_s/z)+\varepsilon/2}$.
It remains to choose $s$ so that the exponent is smallest.

(iii) In the first case this is \textup{(B1)}. In the second case $7\le k\le20$; let $u:=k-1$, so that
$\Delta_u=\lambda_u-2u+k$. For $1\le R'\le P$ the mean value of order $2u$ of $f(\cdot\,;P,R')$ is the number of
solutions of the equation displayed above with $n_i\in\mathcal{A}(P,R')$, and this is
$\ll P^{\lambda_u+\varepsilon'}=P^{2u-k+\Delta_u+\varepsilon'}$ when $R'\le P^{\eta'}$. So $\Delta_u$ is an admissible
exponent for the moment of order $2u$, and the term $w=u$ in the definition of $\tau(k)$ gives
$\tau(k)\ge(k-2\Delta_u)/(4u^2)>\tau^\circ$, by (V3).
\end{proof}

\begin{lemma}[potentials]\label{lem:Apot}
Let $k\ge6$, let $(\Psi^\circ,\tau^\circ)$ be as above, and let $\Theta$, the parameters and the function
$\theta(\cdot)$ be as in the paragraph on the parameters. Let $u$ and $z_0$ be real numbers with
\[
0<u\le z_0<\tfrac12\zeta^\circ\qquad\text{and}\qquad\theta(z_0)\ge\tfrac32,
\]
and let $\mathcal{G}$ be a real function on $(0,\infty)$ with the following properties:
\begin{enumerate}
\item[\textup{(G1)}] $\mathcal{G}(z)=\Psi^\circ(z)$ for $z\ge z_0$;
\item[\textup{(G2)}] $\mathcal{G}$ is nonincreasing and locally Lipschitz continuous, and
$-z\,\mathcal{G}'(z)\le\mathcal{G}(z)-2$ for almost all $z\in(0,z_0)$;
\item[\textup{(G3)}] $\mathcal{G}(z')\le\mathcal{G}(z)-\frac2k$ whenever $0<z<z_0$ and
$z'\ge z/\bigl(1-\theta(z)/((1+\varepsilon_2)k)\bigr)$.
\end{enumerate}
For $\gamma\le x\le1$ put $\Phi(x,\lambda):=k\lambda\,\mathcal{G}(\max\{\lambda,\gamma u\}/x)$ for $\lambda>0$ and
$\Phi(x,0):=0$, and let $\mathcal{G}_\gamma:=\mathcal{G}(\gamma u)$.

\textup{(i)} For $\gamma\le x\le1$ the functions $\lambda\mapsto\Phi(x,\lambda)$ and
$\lambda\mapsto\mathcal{G}_\gamma k\lambda-\Phi(x,\lambda)$ are nondecreasing on $[0,\infty)$, and the function
$\lambda\mapsto\Phi(x,\lambda)-2k\lambda$ is nondecreasing on $[0,\zeta^\circ x]$.

\textup{(ii)} Let $\gamma\le x\le1$ and $\lambda\ge0$, suppose that $z:=\lambda/x<z_0$, put $\theta:=\theta(z)$, and
let $(1+\varepsilon_2)^{-1}\theta x/k\le y\le\min\{\theta x/k,\,x-\gamma\}$. Then
$\Phi(x,\lambda)-\Phi(x-y,\lambda)\ge2\lambda$.

\textup{(iii)} The assertion of Proposition~\textup{\ref{prop:main}} holds with this function $\Phi$, when $\eta$ is
sufficiently small.
\end{lemma}
Parts (i) and (ii) are the assertions of Lemma~\ref{lem:pot}(ii) and~(iii) in the form in which they are used in the
proof of Proposition~\ref{prop:main}; $z_0$ plays the part of $z_c$, and $u$ that of $u_\Theta$.
\begin{proof}
(i) Let $\mathfrak{g}(z):=-z\,\mathcal{G}'(z)$, which is defined almost everywhere and nonnegative, and
$\mathfrak{h}(z):=z\,\mathcal{G}(z)$. The function $\mathfrak{h}$ is locally Lipschitz continuous, and
$\mathfrak{h}'=\mathcal{G}-\mathfrak{g}$ almost everywhere. By (G1) and Lemma~\ref{lem:Ainputs}(i) we have
$\mathcal{G}-\mathfrak{g}=\Psi^\circ-\mathfrak{g}^\circ\ge0$ almost everywhere on $(z_0,\infty)$, and
$\mathcal{G}-\mathfrak{g}\ge2$ almost everywhere on $(z_0,\zeta^\circ)$; by (G2) the latter holds on $(0,z_0)$ as
well. Hence $0\le\mathfrak{h}'\le\mathcal{G}$ almost everywhere, and $\mathfrak{h}'\ge2$ almost everywhere on
$(0,\zeta^\circ)$. Moreover $\mathcal{G}(z)\ge\mathcal{G}(\zeta^\circ)=\Psi^\circ(\zeta^\circ)\ge2$ for
$z\le\zeta^\circ$. Now fix $x$. For $0\le\lambda\le\gamma u$ the function
$\Phi(x,\lambda)=k\lambda\,\mathcal{G}(\gamma u/x)$ is linear, and its slope lies between $2k$ and
$\mathcal{G}_\gamma k$, because $\gamma u\le\gamma u/x\le u<\zeta^\circ$. For
$\lambda\ge\gamma u$ we have $\Phi(x,\lambda)=kx\,\mathfrak{h}(\lambda/x)$, a locally Lipschitz continuous function
of $\lambda$ whose derivative $k\,\mathfrak{h}'(\lambda/x)$ lies between $0$ and
$k\,\mathcal{G}(\lambda/x)\le\mathcal{G}_\gamma k$ almost everywhere, and is at least $2k$ for almost all
$\lambda<\zeta^\circ x$. A locally Lipschitz continuous function is the integral of its derivative, and (i) follows.

(ii) Let $z_1:=\max\{\lambda,\gamma u\}/x$ and $z_1':=\max\{\lambda,\gamma u\}/(x-y)=z_1/(1-y/x)$. Since
$0<y\le x-\gamma$, we have $x>\gamma$ and therefore $\gamma u/x<u\le z_0$; thus $z\le z_1<z_0$. As $\theta(\cdot)$ is
nonincreasing, we have
\[
\frac yx\ge\frac{\theta(z)}{(1+\varepsilon_2)k}\ge\frac{\theta(z_1)}{(1+\varepsilon_2)k},\qquad\text{so that}\qquad
z_1'\ge\frac{z_1}{1-\theta(z_1)/((1+\varepsilon_2)k)} .
\]
By (G3), applied at $z_1$, it follows that $\mathcal{G}(z_1')\le\mathcal{G}(z_1)-\frac2k$, that is,
\[
\Phi(x,\lambda)-\Phi(x-y,\lambda)=k\lambda\bigl(\mathcal{G}(z_1)-\mathcal{G}(z_1')\bigr)\ge2\lambda .
\]

(iii) We follow the proof of Proposition~\ref{prop:main}, that is, of Lemma~\ref{lem:rec}, with $z_0$ in place of
$z_c$ and $u$ in place of $u_\Theta$; the function $\mathfrak{n}$ and the numbers $\mathfrak{B}_m$ and $\Upsilon$ are defined as
there, and the deduction of Proposition~\ref{prop:main} from Lemma~\ref{lem:rec} is unchanged. The constant $C_3$ is
now the implied constant of Lemma~\ref{lem:Ainputs}(ii) with $z_*:=z_0$, and $\eta$ is taken so small that this lemma
applies with $z_*=z_0$, in addition to the requirements of \S\ref{ss:params}. Case~1 is unchanged.
Case~2 is now the case $x>4\gamma$ and $z\ge z_0$. Then $\lambda=zx\ge z_0\gamma\ge\gamma u$, so that
$\Phi(x,\lambda)=k\lambda\,\Psi^\circ(z)$ by (G1), and the assertion is Lemma~\ref{lem:Ainputs}(ii) with $z_*=z_0$
when $z\le\frac12$, and the trivial bound when $z>\frac12$. Case~3 is the case $x>4\gamma$ and $z<z_0$. Here
$\theta=\theta(z)$ lies in $[\frac32,\Theta]$, because $\theta(\cdot)$ is nonincreasing and $\theta(z_0)\ge\frac32$,
and $\Theta\le\frac12k$, so that \eqref{eq:yd} holds. By \eqref{eq:Aadm} we have
$W^2=X^{2z}\le X^{\sigma_k(\theta)-2\varepsilon}$, so that hypothesis (F) holds with $C=C_1(\omega_1)$, by the
paragraph on the parameters, and $W\le X^{1/8-\varepsilon}$, as $z<z_0<\frac12\zeta^\circ\le\frac{13}{120}$; so
Lemma~\ref{lem:iter} applies, and gives \eqref{eq:iter}. The two terms of \eqref{eq:iter} are estimated
as in the proof of Lemma~\ref{lem:rec}. For the second term one uses Lemma~\ref{lem:path}, whose hypotheses on
$\mathcal{G}$ hold by (G1), (G2) and Lemma~\ref{lem:Ainputs}(i), as was shown in the proof of~(i), and part~(i) of the
present lemma in place of Lemma~\ref{lem:pot}(ii); the sum over $l>L^3$ of $l^{-k/3}$ is small because $k>3$. For the
first term one uses parts~(i) and~(ii) in place of Lemma~\ref{lem:pot}(ii) and~(iii). In addition the inequalities
$\lambda'\le\frac15x$ and $\lambda^+/(x-y_d)\le\zeta^\circ$ are needed, the second one in place of the bound
$\frac15$ in the proof of Lemma~\ref{lem:rec}; they hold for large $P$, because $\lambda'\le zx+\log2/L$ and
$\lambda^+/(x-y_d)\le2z+\log(16L)/(2\gamma L)$, while $z<z_0<\frac12\zeta^\circ\le\frac{13}{120}$ and $z_0$ does not
depend on $P$.
\end{proof}

\subsection{A potential with a largest step, and large \texorpdfstring{$k$}{k}}\label{ss:Achains}
The first of our two potentials is the analogue of the one in \S\ref{s:pot}. Let $k\ge37$, let
$\tau_k=1/(9.027901\,k)$ be as in \S\ref{s:explicit}, and put $\Theta_k:=\theta_k(2\tau_k)$; thus
$\Theta_k\ge\frac94$, by Lemma~\ref{lem:Asaving}(iii). The change of regime will be made at a point $z_k$ that we call
a \emph{seed}: a number $z_\star$ with $\frac1{10}\le z_\star\le\frac{41}{382}$ is a seed for $k$ if there is a
number $c>0$ with
\begin{equation}\label{eq:Aseed}
\theta_k(t)\ge2-t+c\,(2z_\star-t)\qquad(2z_\star-c\le t\le2z_\star).
\end{equation}
That is, at $t=2z_\star$ a step of length $\theta_k(t)$ is at least as long as $2-t$, the length for which the two
terms in $\Psi(z)=2+\log\frac{1-z}z$ and in the integral below balance, and to the left of this point it gains on
$2-t$ at a positive rate. The number $\frac1{10}$ is a seed for every $k\ge37$, with $c=\frac1{20}$: by
Lemma~\ref{lem:Asaving}(iii) one has $\sigma_k(3-6t)\ge t$, and hence $\theta_k(t)\ge3-6t=2-t+5(\frac15-t)$, for
$\frac18\le t\le\frac14$. In
Lemma~\ref{lem:Alarge} we show that $\frac{41}{382}$ is a seed for every $k\ge5000$, and we put
\[
z_k:=\tfrac1{10}\quad(37\le k<5000),\qquad z_k:=\tfrac{41}{382}\quad(k\ge5000).
\]
For real numbers $\Theta$ with $\frac94\le\Theta\le\Theta_k$ let
\[
\mathcal{Y}_k(\Theta):=k\Bigl(\Psi(z_k)+2\int_{\tau_k}^{z_k}\frac{\mathrm{d}v}{v\,\min\{\Theta,\theta_k(2v)\}}\Bigr)
-\log\frac{z_k}{\tau_k},\qquad\text{where}\quad\Psi(z)=2+\log\frac{1-z}{z}.
\]
The number $\mathcal{Y}_k(\Theta)$ is nonincreasing in $\Theta$; for $\Theta=\Theta_k$ the minimum in the integrand
equals $\theta_k(2v)$. The term $-\log(z_k/\tau_k)=-\log(9.027901\,k\,z_k)$, which is about $-\log(0.90\,k)$ for
$k<5000$ and about $-\log(0.97\,k)$ for $k\ge5000$, has no counterpart in Theorem~\ref{thm:explicit}: it comes from the exact length of the steps in the potential (see the
remark that follows the proof of Theorem~\ref{thm:Aexplicit}).

\begin{theorem}\label{thm:Aexplicit}
Let $k\ge37$ and $\frac94\le\Theta\le\Theta_k$, and suppose that $z_k$ is a seed for $k$.

\textup{(i)} One has $G(k)\le\lfloor\mathcal{Y}_k(\Theta)\rfloor+1$.

\textup{(ii)} Theorems~\textup{\ref{thm:almostexplicit}} and~\textup{\ref{thm:mvexplicit}} hold for $k$ and $\Theta$
when $\mathcal{Y}_k(\Theta)$ takes the place of the number $k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)$
wherever it occurs in them.

\textup{(iii)} Theorem~\textup{\ref{thm:fracexplicit}} holds for $k$ and $\Theta$ when the condition on $s_0$ is
replaced by
\[
2s_0>\mathcal{Y}_k(\Theta)-\frac{2k}{\Theta'}\Bigl(1+\log\frac{9.027901\,\Theta'\,b}{2}\Bigr),\qquad\text{where}\quad
\Theta':=\frac{\Theta}{1-\Theta/(2k)}.
\]
\end{theorem}
In these statements $\Theta$ need not be admissible in the sense of Definition~\ref{def:round}. Any positive function
$\tilde\theta$ with $\tilde\theta\le\theta_k$ on $[2\tau_k,2z_k]$ yields an upper bound for $\mathcal{Y}_k(\Theta)$,
namely the number that is obtained when $\theta_k$ is replaced by $\tilde\theta$ in the integral, and it shows that
$\tilde\theta(2\tau_k)\le\Theta_k$. It is in this way that the theorem will be applied. For $k\le5000$ parts~(i)
and~(ii) are superseded by Theorem~\ref{thm:Arec}; we use them for $k\ge5000$ (Proposition~\ref{prop:Alarge}), and
part~(iii) for all $k\ge37$ (\S\ref{ss:Afrac}).

\begin{proof}
We go through \S\S\ref{s:setup}--\ref{s:ls} with $k$ and $\Theta$ as in the theorem. In these sections the
hypothesis that $\Theta$ is admissible for $k$, which is made in \S\ref{ss:params} and again at the beginning of
\S\ref{s:ls}, is replaced by $\frac94\le\Theta\le\Theta_k$. It was used in \eqref{eq:params}; in
Lemma~\ref{lem:saving}, Corollary~\ref{cor:fibre}, Lemma~\ref{lem:iter} and Corollary~\ref{cor:iter}; throughout \S\ref{ss:potdef}, and in
the proofs of Lemma~\ref{lem:pot} and of Proposition~\ref{prop:main}, that is, of Lemma~\ref{lem:rec}, namely for the
positivity and the strict monotonicity of $M$, for \eqref{eq:adm}, \eqref{eq:H} and \eqref{eq:uzc}, for the inequality
$2\varepsilon\le\delta_0\sigma(\Theta)$, and through the inequality $\theta\le\Theta<\sqrt k\le\frac12k$, which is
also used in Lemma~\ref{lem:iter} and at the end of \S\ref{s:exp}; and in Lemma~\ref{lem:pot}(i), which is quoted in
\S\S\ref{ss:major}, \ref{ss:weyl} and~\ref{ss:frac}. We have $\Theta\le\Theta_k\le\frac12k$ and
$\sigma_k(\Theta)\ge\sigma_k(\Theta_k)\ge2\tau_k>0$. So the paragraph of \S\ref{ss:Apot} on the parameters applies:
the parameters are subject to \eqref{eq:Aparams}, Corollary~\ref{cor:fibre} and hypothesis (F) of
Lemma~\ref{lem:iter} hold in the form stated there, and $M$, $u_\Theta$ and $\theta(\cdot)$ are defined as there.

\emph{The potential.} Let $c>0$ be a number for which \eqref{eq:Aseed} holds with $z_\star=z_k$, and put
\[
\eta:=\frac{(1+c)\,\delta_0+2\varepsilon_2}{c},\qquad z_c:=z_k-\eta,\qquad\theta_0:=2(1+\varepsilon_2)(1-z_c),\qquad
t_c:=\frac{2z_c}{1-\delta_0}.
\]
We may suppose that $\delta_0$ and $\varepsilon_2$ are so small that $\eta\le\min\{\frac12c,\frac1{100}\}$. Since
$\eta\ge\delta_0\ge\delta_0z_k$, we have $t_c\le2z_k$ and
\[
2z_k-t_c=\frac{2\eta-2\delta_0z_k}{1-\delta_0}\ge2\eta-2\delta_0,
\]
and $t_c\ge2z_c\ge2z_k-c$. So \eqref{eq:Aseed} gives
\[
\theta_k(t_c)\ge2-2z_k+(1+c)(2z_k-t_c)\ge2-2z_k+2\eta+2c\eta-2(1+c)\delta_0=2-2z_k+2\eta+4\varepsilon_2\ge\theta_0,
\]
because $\theta_0=2-2z_k+2\eta+2\varepsilon_2(1-z_c)$. By the definition of $\theta_k$ and the left-continuity of
$\sigma_k$ it follows that $\sigma_k(\theta_0)\ge t_c$, or equivalently $M(\theta_0)\ge z_c$; and $\theta_0<\frac94\le\Theta$.
Hence $\theta(z_c)\ge\theta_0$, so that \eqref{eq:H} holds, and $\theta_0\ge2(1-\frac{41}{382})>1.78$. Moreover
$z_c\ge\frac1{10}-\frac1{100}$, while $u_\Theta\le M(\frac94)\le\frac12\sigma_k(\frac94)\le\frac{271}{3888}<0.07$,
by Lemma~\ref{lem:Asaving}(iii), and $z_c<z_k\le\frac{41}{382}<\frac{13}{120}$. In place of \eqref{eq:uzc} we use the
inequalities $u_\Theta<z_c<\frac{13}{120}$, $\tau_k<z_c$ and $u_\Theta\le\frac15$; nothing else of \eqref{eq:uzc} is
needed. We define $\mathcal{G}$ as in \S\ref{ss:potdef}, with one change: for $0<z\le z_c$ we put
\[
\mathcal{G}(z):=\mathcal{G}(z_c)+\int_z^{z_c}\Bigl(\frac{2(1+\varepsilon_2)}{\theta(v)}-\frac1k\Bigr)\frac{\mathrm{d}v}{v},
\qquad\text{and accordingly}\qquad c_\Theta:=\frac{2(1+\varepsilon_2)}{\Theta}-\frac1k
\]
in \eqref{eq:Gtail}. The integrand is positive, because $\theta(v)\le\frac12k$, and it is smaller than the one in
\S\ref{ss:potdef}. The term $-\frac1k$ expresses that a step of length $y$ replaces the ratio $z=\lambda/x$ by
$z/(1-y/x)$, which is larger than $z(1+y/x)$. The function $\theta(\cdot)$ is monotone, so that it is continuous
outside a countable set, and at each point $z<z_c$ of continuity the function $\mathcal{G}$ is differentiable, with
\[
\mathfrak{g}(z):=-z\,\mathcal{G}'(z)=\frac{2(1+\varepsilon_2)}{\theta(z)}-\frac1k .
\]

We verify the hypotheses of Lemma~\ref{lem:Apot}, in the first case, with $z_0:=z_c$ and $u:=u_\Theta$. As has just been shown, we have $u_\Theta<z_c<\frac12\zeta^\circ$ and $\theta(z_c)\ge\theta_0>\frac32$, and (G1) holds
by the definition of $\mathcal{G}$. The function $\mathcal{G}$ is nonincreasing and locally Lipschitz continuous.
For almost all $z<z_c$ we have $\mathfrak{g}(z)\le2(1+\varepsilon_2)/\theta_0\le\frac{2.02}{1.78}<1.14$, while
$\mathcal{G}(z)\ge\Psi(z_c)\ge\Psi(\frac{13}{120})>4.1$; this gives (G2). For (G3) let $0<z<z_c$, and put
$\theta:=\theta(z)$, $w_0:=\theta/((1+\varepsilon_2)k)$ and $z':=z/(1-w_0)$; as $\mathcal{G}$ is nonincreasing, it
suffices to consider this number $z'$. Here $0<w_0\le\frac12$, so that $z'\le2z<2z_c$. For $0\le w<1$ one has
\[
-\log(1-w)\ge\frac{2w}{2-w},
\]
because both sides vanish at $w=0$, and the difference of the two sides has the derivative
$w^2/((1-w)(2-w)^2)$. Hence $\log(z'/z)\ge2w_0/(2-w_0)$. On the other hand, for almost all $v\in(z,z')$ we have
\[
\mathfrak{g}(v)\ge\frac{2(1+\varepsilon_2)}{\theta}-\frac1k=\frac{2-w_0}{k\,w_0}:
\]
if $v<z_c$, this holds because $\theta(v)\le\theta$; and if $z_c<v<2z_c$, then
$\mathfrak{g}(v)=1/(1-v)\ge1/(1-z_c)$ is at least $2(1+\varepsilon_2)/\theta(z_c)\ge2(1+\varepsilon_2)/\theta$, by
\eqref{eq:H}. Therefore
\[
\mathcal{G}(z)-\mathcal{G}(z')=\int_z^{z'}\mathfrak{g}(v)\,\frac{\mathrm{d}v}{v}\ge\frac{2-w_0}{k\,w_0}\cdot
\frac{2w_0}{2-w_0}=\frac2k,
\]
which is (G3). Thus Lemma~\ref{lem:Apot} applies: parts~(ii) and~(iii) of Lemma~\ref{lem:pot} hold in the form in
which they are used, and so does Proposition~\ref{prop:main}. Part~(iv) of Lemma~\ref{lem:pot} holds with the same
proof.
That proof involves the function $\mathfrak{g}$ on $(0,z_c)$ through three properties only: it is nondecreasing, it is
at most $2(1+\varepsilon_2)/\theta(z_c)$, and it is at least $c_\Theta$. In addition it requires that
$\Theta\ge\frac94$ and that $\mathcal{G}$ is the integral of its derivative. Part~(i) of that lemma is not needed: by
the definition of $\mathcal{G}$, we have
\begin{equation}\label{eq:AG}
\mathcal{G}(u_\Theta)=\Psi(z_c)+\int_{u_\Theta}^{z_c}\Bigl(\frac{2(1+\varepsilon_2)}{\theta(v)}-\frac1k\Bigr)
\frac{\mathrm{d}v}{v} .
\end{equation}
The proof of Corollary~\ref{cor:moment} is unchanged.

\emph{Sections~\ref{s:circle} and~\ref{s:ls}.} These sections use the potential only through
Lemma~\ref{lem:pot}(iv), Corollary~\ref{cor:moment}, \eqref{eq:uzc} and the numbers $\mathcal{G}(u_\Theta)$, $u_\Theta$
and $c_\Theta$. So they apply as they stand, and the proofs in \S\S\ref{ss:major}--\ref{ss:mvproof} and
\S\ref{ss:frac} show that the assertions of Theorems~\ref{thm:explicit}, \ref{thm:almostexplicit}
and~\ref{thm:mvexplicit} hold with the upper limit of the number \eqref{eq:Ydelta}, as $\delta_0$ and
$\varepsilon_2$ tend to $0$, in place of $k\bigl(C(h_k)-2T(\Theta)+2R_k(\Theta)+W_k(\Theta)\bigr)$, and that
Theorem~\ref{thm:fracexplicit} holds when $2s_0$ exceeds the upper limit of
$k\bigl(\mathcal{G}(u_\Theta)+a_*(b)\bigr)$. (In \S\ref{ss:major} the inequality $c_\Theta\le1$ is used; it holds
for the new number $c_\Theta$ as well.) It remains to evaluate these limits. We have $z_c\to z_k$ and $c_\Theta\to\frac2\Theta-\frac1k=\frac2{\Theta'}$, with $\Theta'$ as in~(iii), and
$u_\Theta\to\bar u:=\frac12\sigma_k(\Theta)$, where $\bar u\ge\tau_k$. By \eqref{eq:Athetaz}, as $\delta_0$ decreases to
$0$ the number $\theta(v)$ does not decrease, and it tends to $\min\{\Theta,\theta_k(2v)\}$ for all $v$ outside a
countable set, because $\theta_k$ is monotone. On the range of integration in \eqref{eq:AG} the integrand is at most
$\frac{2.02}{1.78\,v}$, by \eqref{eq:H}, and $v\ge u_\Theta\ge\frac{39}{80}\sigma_k(\Theta)$. By dominated convergence,
the number \eqref{eq:Ydelta} therefore tends to
\[
k\Bigl(\Psi(z_k)+\int_{\bar u}^{z_k}\Bigl(\frac{2}{\min\{\Theta,\theta_k(2v)\}}-\frac1k\Bigr)\frac{\mathrm{d}v}{v}
+\Bigl(\frac2\Theta-\frac1k\Bigr)\log\frac{\bar u}{\tau_k}\Bigr)=\mathcal{Y}_k(\Theta);
\]
the last equation holds because $\theta_k(2v)\ge\Theta$ for $\tau_k\le v\le\bar u$. Similarly $a_*(b)$ tends to
$\frac2{\Theta'}\bigl(\log\frac{\bar u}{\tau_k}-1-\log\frac{9.027901\,\Theta'\,b}2\bigr)$, by \eqref{eq:astar}, and so
$k\bigl(\mathcal{G}(u_\Theta)+a_*(b)\bigr)$ tends to the right hand side of the condition in~(iii).
\end{proof}

The new term $-\log(z_k/\tau_k)$ arises because a step of length $\theta$ is as effective as one of length
$\theta'=\theta/(1-\theta/(2k))$ was taken to be in \S\ref{s:pot}: one has $\frac2{\theta'}=\frac2\theta-\frac1k$. If
the logarithm in the proof of (G3) were kept in place of its lower bound, the integrand $2/\theta-1/k$ would become
$2/(-k\log(1-\theta/k))$, with $\theta=\min\{\Theta,\theta_k(2v)\}$. A quadrature, with $\theta_k$ computed from
Definition~\ref{def:Asaving}, shows that for $\Theta=\Theta_k$ this would lower $\mathcal{Y}_k(\Theta_k)$ by
$0.068$, $0.046$, $0.018$ and $0.008$ for $k=37$, $100$, $1000$ and $5000$; we have preferred the simpler expression, and the recursion of \S\ref{ss:Arec} takes the exact
length of the steps into account in any case.

When $\sigma_k(\Theta)=2\tau_k$, the saving that is available for the largest step is twice the Weyl exponent, and
$\mathcal{Y}_k(\Theta)$ is $k$ times the value at $\tau_k$ of the limit of the potential, in accordance with the
remarks at the end of \S\ref{ss:origin}. The term $W_k(\Theta)$ of Theorem~\ref{thm:explicit} corresponds to the part
of the integral over the range in which $\theta_k(2v)>\Theta$.

\emph{Large $k$.} We now make the bound of Theorem~\ref{thm:Aexplicit} explicit for $k\ge5000$, by means of the
chains of Lemma~\ref{lem:Achain}. Let $D_\star=D_\star(k)$ be the largest integer $D$ with $D^2+6D+32\le k$,
let $D_{\mathrm M}=D_{\mathrm M}(k)$ be the largest integer $D$ with $2D^2+11D+57\le k$, and let
$D_{\mathrm Q}=D_{\mathrm Q}(k)$ be the largest integer $D$ with $(2D+1)(2D+6)\le k$. Then $D_\star=\lfloor\sqrt{k-23}\rfloor-3$; moreover $D_\star\ge67$, $D_{\mathrm M}\ge47$ and $D_{\mathrm Q}\ge33$ for $k\ge5000$,
and $D_{\mathrm Q}<D_{\mathrm M}\le D_\star$. For $D\ge3$ let $p_D$, $\phi_{D,\iota}$ ($0\le\iota\le2$) and
$t_D^{(\iota)}$ be as in \S\ref{ss:Around}, and put
\[
\gamma_{D,1}:=\frac{(D+1)(5D+3)}{3D+1},\qquad\gamma_{D,2}:=\frac{(D+1)(10D+7)}{7D+4}.
\]
Further let $q_3:=\frac3{52}$, and for $D\ge4$ let $q_D:=1/(D^2+2D+2)$ if $D<D_{\mathrm M}$ and $q_D:=p_{D+1}$ if
$D\ge D_{\mathrm M}$. For $p_{D_{\mathrm Q}}<t\le\frac{17}{190}$ let $\gamma^\star(t)$ be the number that belongs to the
linear piece of $\theta^\star$ that contains $t$ (Table~\ref{tab:Abands} and \eqref{eq:Atsplarge}, the end points
being assigned to the piece on their left): $\gamma^\star(t):=3$ on the piece $6-36t$; $\gamma^\star(t):=\gamma_{D,\iota}$
on the pieces $\phi_{D,\iota}$ and $\phi_{D,\iota}^\sharp$ with $\iota\in\{1,2\}$; $\gamma^\star(t):=D+1$ on the pieces
$\phi_{D,0}$; and $\gamma^\star(t):=\gamma_{D,2}$ on the pieces $\phi_{D,3}^\sharp$; except that
$\gamma^\star(t):=(D+1)(12D+7)/(6D)$ on the pieces $\phi_{D,2}^\sharp$ with $3\le D\le5$.

\begin{lemma}\label{lem:Alarge}
Let $k\ge5000$, and put $\Theta:=D_\star/(1+D_\star/k)$. Then $\Theta\le\Theta_k$, the number $\frac{41}{382}$ is a seed
for $k$, and
\[
\theta_k(t)\ge\begin{cases}
\theta^\star(t),& \frac{17}{190}<t\le\frac{41}{191},\\[1pt]
\theta^\star(t)/(1+\gamma^\star(t)/k),& p_{D_{\mathrm Q}}<t\le\frac{17}{190},\\[1pt]
\phi_{D,\iota}(t)/(1+\gamma_{D,\iota}/k),& t_D^{(\iota)}<t\le p_D,\ 3\le D\le D_{\mathrm Q},\ \iota\in\{1,2\},\\[1pt]
(D+1)(1-Dt)/(1+\frac Dk),& q_D<t\le p_D,\ 4\le D<D_\star,\\[1pt]
\phi_{D,0}(t)/(1+\frac{D+1}k),& p_{D+1}<t\le q_D,\ 3\le D<D_{\mathrm M},\\[1pt]
\Theta,& 0<t\le p_{D_\star} .
\end{cases}
\]
\end{lemma}
For instance, the second line gives $\theta_k(t)\ge(6-36t)/(1+\frac3k)$ for $\frac3{34}<t\le\frac{17}{190}$, as well as $\theta_k(t)\ge(168-1104t)/(25+\frac{2150}{9k})$ for $\frac1{12}<t\le\frac3{34}$ and
$\theta_k(t)\ge(104-336t)/(25+\frac{148}k)$ for $\frac3{52}<t\le\frac1{12}$; the pieces $\phi_{D,\iota}$ and $\phi_{D,0}$ in the
second line are covered by the third and the fifth line.
\begin{proof}
Let $\theta$ denote the number on the right for a given $t$, and $\vartheta:=\theta/k$. In all cases
$\theta<D_\star\le\sqrt k-3$, so that $\vartheta<k^{-1/2}<0.0142$; for $t>\frac1{20}$ moreover $\theta<4$, so that
$\vartheta<0.0008$, except on the piece $\phi_{4,2}^\sharp$ of the second line, where $\theta<\frac{65}{16}$; in the
third line $\theta<D+\frac12$, as will be shown, and in the second line $\theta<D+\frac76$ for $t\le p_D$, by
\eqref{eq:Atsharp}, and $D_{\mathrm Q}<D_\star$. We apply Lemma~\ref{lem:Achain}(iii). Let
$\check t_3:=(k+18)/(12k+126)$; then $\frac1{12}<\check t_3<\frac3{34}$, because $k\ge118$; further
$D_{\mathrm M}\le D_\star$ because $2D^2+11D+57>D^2+6D+32$, and $D_{\mathrm Q}<D_{\mathrm M}$ because, for $D\ge6$,
\[
2(D+1)^2+11(D+1)+57\le(2D+1)(2D+6).
\]

\emph{The words.} In the first line $\theta=(P_w-t)/\kappa_w$ for one of the sixteen words of
Table~\ref{tab:Awords} that are named after Lemma~\ref{lem:Alimit}. These words are admissible for $k$, and
$\kappa_w(k-E_w+1)\ge1$, as $\kappa_w\ge\frac4{49}$ and $E_w\le9$; so $\mathcal{P}_{w,2}$ is defined, provided that
$\vartheta\le\vartheta_w$. For the twelve words that begin with $A$ this holds, since $\vartheta_w\ge\frac2{435}>
0.0008$; for the four words that begin with $B$ we have $\vartheta_w=\frac12$ and $c_w\le113$, so that
$1+c_w\vartheta<1.1<2-2t=R_0(t)$. So we may use the chain $\mathcal{P}_{w,2}$ if $w$ begins with $A$, and the chain
$(1,R_0(t)],\mathcal{P}_{w,2}$ if $w$ begins with $B$. The condition $\theta\le R_{w,2}(t)$ reads
$(k\gamma_2+\delta_2)\vartheta\le P_w-t$, and $k\gamma_2+\delta_2=k\kappa_w$, so that it reads
$\theta\le(P_w-t)/\kappa_w$.

\emph{The seed.} Let $w$ be the word $BABAABAAA$, for which $P_w=\frac{145}{243}$ and $\kappa_w=\frac{52}{243}$. By the first line, we have $\theta_k(t)\ge(P_w-t)/\kappa_w$ for $\frac{17}{83}<t\le\frac{41}{191}$. This line passes through
the point $(\frac{41}{191},\frac{341}{191})$, as $\frac{341}{191}$ is the end point of the interval of $w$ in
Table~\ref{tab:Awords}, so that
\[
\theta_k(t)-(2-t)\ge\Bigl(\frac1{\kappa_w}-1\Bigr)\Bigl(\frac{41}{191}-t\Bigr)=\frac{191}{52}\Bigl(\frac{41}{191}-t\Bigr)
\qquad\Bigl(\frac{17}{83}<t\le\frac{41}{191}\Bigr).
\]
As $\frac{41}{191}-\frac{17}{83}>\frac1{102}$, the condition \eqref{eq:Aseed} holds for $z_\star=\frac{41}{382}$ with $c=\frac1{102}$.

\emph{The piece $6-36t$.} Let $\frac1{12}<t\le\frac{17}{190}$. We use
the chain $(1,R_2(t)],\mathcal{M}_3$. Here $1<T=12t\le\frac{102}{95}$, and the five terms of $\mu_3^-$ are at most
$0.08$, $0.003$, $0.42$, $0.12$ and $0.36$, so that $4\mu_3^-<1.7<R_2(t)$; and $2T+7\vartheta<3$. Of the terms of
$\mu_3^+$ the third and the seventh are $\frac34(2-T-\vartheta)$ and $1-\frac14(T+8\vartheta)$; the first, second,
fourth and fifth exceed the third by $\frac14(10-9T-29\vartheta)$, $\frac14(2-T-7\vartheta)$,
$\frac14(2-T-29\vartheta)$ and $\frac14(T-7\vartheta)$, the sixth exceeds the third by $\frac34(T-1)$, and the eighth
exceeds the seventh by $\frac54\vartheta$. As $T\le\frac{102}{95}$ and $\vartheta<0.0008$, it follows that
$\theta\le4\mu_3^+$ if and only if $\theta\le3(2-T-\vartheta)$ and $\theta\le4-T-8\vartheta$, that is, if and only if
$\theta\le(6-36t)/(1+\frac3k)$ and $\theta\le(4-12t)/(1+\frac8k)$. The first of these two numbers is the smaller one
exactly when $t\ge\check t_3$, and this gives the second line on the piece $6-36t$, that is, for
$\frac3{34}<t\le\frac{17}{190}$.

\emph{The fifth line for $D=3$.} Let $\frac1{20}<t\le\frac3{52}$. We use the chain $(1,R_3(t)],\mathcal{M}_4$. Here
$1<T=20t\le\frac{15}{13}<\frac{370}{319}$, and for $1<T\le\frac{370}{319}$ the six
terms of $\mu_4^-$ are at most $0.17$, $0.004$, $0.42$, $0.22$, $0.39$ and $-0.5$, respectively, so that
$5\mu_4^-<2.1<5-30t=R_3(t)$. Further $\theta=4(2-T-\vartheta)$ is $5$ times the third term of $\mu_4^+$, and the
other seven terms exceed the third by
\begin{gather*}
\tfrac1{10}(14-12T-47\vartheta),\quad\tfrac1{15}(6-3T-23\vartheta),\quad\tfrac1{10}(3T-1-47\vartheta),\quad
\tfrac1{15}(7T-4-23\vartheta),\\
\tfrac45(T-1),\quad\tfrac1{30}(19T-18-31\vartheta),\quad\tfrac35(T-1),
\end{gather*}
which are positive, as $12T\le\frac{4440}{319}<13.92$ and $\vartheta<0.0008$.

\emph{The tents.} Let $4\le D\le D_\star$ and $\frac1{(D+1)(D+2)}<t\le\frac1{D(D+1)}$, so that
$\frac{D}{D+2}<t_D\le1$, and let $\theta:=(D+1-t_D)/(1+D/k)$; for $D<D_\star$ this is the number in the fourth line,
for $q_D<t\le p_D$. We show that the conditions of Lemma~\ref{lem:Achain}(iii) hold for the chain
$(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D$, when $D<D_\star$, and also when $D=D_\star$ and $t_D=1$. In the
latter case $\theta=\Theta$, and since the right end points do not decrease and the left end points do not increase
when $t$ decreases while $\vartheta$ is fixed, the last line of the lemma follows for all $t\le p_{D_\star}$. In
particular $\theta_k(2\tau_k)\ge\Theta$, because $D_\star(D_\star+1)<k$.

Here $16t\le1$, and as $t\le\frac1{20}$ we have $l_4=50t+\frac{15}2\vartheta\le5-30t=R_3(t)$. Let $4\le D'<D$. The
number $l_{D'+1}$ does not decrease and the number $r_{D'}$ does not increase when $t$ increases, and
$t\le1/((D'+1)(D'+2))$. So it suffices to verify that $l_{D'+1}\le r_{D'}$ when $t_{D'+1}=1$ and $t_{D'}=D'/(D'+2)$.
A computation shows that this holds if and only if
\[
\vartheta\le\min\Bigl\{\frac{D'^3+4}{(D'+2)(D'^3+4D'^2-2D'-2)},\ \frac{D'(D'^2-3)}{(D'+2)(D'^3+4D'^2-1)},\
\frac{D'}{(D'+2)(D'+4)}\Bigr\},
\]
the three terms corresponding to those of $r_{D'}$. For $4\le D'\le7$ the minimum exceeds $0.066$, and for $D'\ge8$
it is at least $1/(D'+8)$: for the three terms this is equivalent to $2D'^3-6D'^2+10D'+36\ge0$, to
$2D'^3-11D'^2-23D'+2\ge0$ and to $D'\ge4$, respectively. Thus it is enough to show that $\vartheta\le1/(D+7)$, since
$\vartheta<0.0142<0.066$ by the first paragraph of the proof. For $D<D_\star$ this holds because
$\theta(D+7)<(D+1)(D+7)\le D_\star(D_\star+6)<k$; for $D=D_\star$ and $t_D=1$ we have $\vartheta=D_\star/(k+D_\star)$,
and $D_\star(D_\star+7)\le k+D_\star$.

It remains to show that $\theta\le r_D$. The third term of $r_D$ equals $\theta$, by the choice of $\theta$. On
inserting $\theta=D+1-t_D-D\vartheta$, the inequalities between $\theta$ and the second and the first term of $r_D$
become
\[
(D^2+4D-1)\,\vartheta\le(D-3)\,t_D\qquad\text{and}\qquad(D^2+3D-1)\,\vartheta\le D+1-3t_D .
\]
Since $\vartheta=(D+1-t_D)/(k+D)$, the first one is most restrictive for the smallest value of $t_D$, and the second
one for $t_D=1$; for the second note that both of its sides decrease as $t_D$ grows, the right hand side at the
rate $3$ and the left hand side at the rate $(D^2+3D-1)/(k+D)<3$, because $D^2<k$. For $t_D=1$ the two
inequalities read $k+D\ge D(D^2+4D-1)/(D-3)$ and $k+D\ge D(D^2+3D-1)/(D-2)$, that is,
\[
k\ge D^2+6D+20+\frac{60}{D-3}\qquad\text{and}\qquad k\ge D^2+4D+9+\frac{18}{D-2} .
\]
The right hand sides increase with $D$ for $D\ge5$, their derivatives being $2D+6-60/(D-3)^2$ and
$2D+4-18/(D-2)^2$, and both inequalities hold for $D=D_\star$, as $k\ge D_\star^2+6D_\star+32$ and
$D_\star\ge67$; for $D=4$ the right hand sides are $120$ and $50$. So both hold for $4\le D\le D_\star$.
This settles the case $D=D_\star$, and the second inequality in general. For $D<D_\star$ and $t_D=D/(D+2)$ the first
inequality reads
\[
k+D\ge\frac{(D^2+2D+2)(D^2+4D-1)}{D(D-3)}=D^2+9D+36+\frac{114D-2}{D(D-3)} .
\]
If $D\ge41$, the fraction on the right is smaller than $3$, and $D^2+8D+39\le D_\star^2+6D_\star+32\le k$ because
$D\le D_\star-1$. If $D\le40$, the right hand side is smaller than $2000$.

\emph{The fifth line for $D\ge4$.} Let $4\le D<D_{\mathrm M}$ and $p_{D+1}<t\le q_D$, put $D':=D+1$, so that $5\le D'\le
D_{\mathrm M}$ and $2D'^2+11D'+57\le k$, and let $T':=D'(D'+1)t$. Then $1<T'\le T'_{\max}:=D'(D'+1)/(D'^2+1)$, and
$\theta=D'(2-T')/(1+D'/k)$, or equivalently $\theta=D'(2-T'-\vartheta)$ and $\vartheta=D'(2-T')/(k+D')\le D'/(k+D')$; in
particular $D'\vartheta<\frac12$. We use the chain $(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D,\mathcal{M}_{D'}$.
The conditions up to $\mathcal{T}_D$ hold by the preceding paragraphs, since they hold for $\vartheta\le1/(D+7)$ and
$\theta(D+7)<D'(D'+6)\le k$.

The end condition $\theta\le(D'+1)\mu_{D'}^+$. The number $\theta$ is $D'+1$ times the third term of $\mu_{D'}^+$.
Denote the terms of $\mu_{D'}^+$ by $\rho_1,\dots,\rho_8$, in the order of their definition. One finds
\begin{gather*}
\rho_6-\rho_3=\frac{D'(T'-1)}{D'+1},\qquad\rho_8-\rho_3=\frac{(D'-1)(T'-1)}{D'+1},\qquad
\rho_4-\rho_1=\frac{(D'-1)(T'-1)}{D'-2},\\
(D'^2-1)(\rho_5-\rho_3)=(D'^2-2D'-1)(T'-1)+D'-1-(D'^2+2D'-1)\vartheta,\\
(D'^2-1)(\rho_2-\rho_3)=(D'-1)(2-T')-(D'^2+2D'-1)\vartheta,\\
2(D'^2-1)(\rho_7-\rho_3)=(2D'^2-3D'-1)(T'-1)+D'-3-(D'^2+4D'-1)\vartheta,\\
(D'-2)(D'+1)(\rho_1-\rho_3)=4D'-2-3D'T'-(2D'^2+4D'-1)\vartheta .
\end{gather*}
As $T'\ge1$ and $(D'-1)(2-T')\ge(D'-1)(D'^2-D'+2)/(D'^2+1)\ge D'-3$, the terms $\rho_5$, $\rho_2$ and $\rho_7$ are at
least $\rho_3$ if $(D'^2+4D'-1)\vartheta\le D'-3$, and this holds because $\vartheta\le D'/(k+D')$ and
$k\ge D'^2+6D'+20+60/(D'-3)$, as before. It remains to show that $\rho_1\ge\rho_3$. This condition is linear in $t$,
so that it suffices to check it for $T'=1$ and for $T'=T'_{\max}$. For $T'=1$ it reads
$k\ge2D'^2+7D'+15+30/(D'-2)$. For $T'=T'_{\max}$ one has $\vartheta=D'(D'^2-D'+2)/((D'^2+1)(k+D'))$, and the
condition reads
\[
k\ge2D'^2+11D'+51+\epsilon(D'),\qquad\epsilon(D'):=\frac{220D'^2-182D'+102}{D'^3-5D'^2+4D'-2} .
\]
For $D'\ge42$ one has $\epsilon(D')\le6$, as $6D'^3-250D'^2+206D'-114>0$; for $5\le D'\le41$ one has
$\epsilon(D')<261$, so that the right hand side is smaller than $4200$. In all cases the condition follows from
$k\ge2D'^2+11D'+57$ and $k\ge5000$.

The junction $(D'+1)\mu_{D'}^-\le r_D$. Since $T'-1\le(D'-1)/(D'^2+1)<1/D'$ and $D'\vartheta<\frac12$, the six terms of
$\mu_{D'}^-$ are at most
\[
\frac12+\frac1{D'},\quad\frac12,\quad\frac{D'+5}{2D'},\quad\frac{D'+2}{2(D'-1)},\quad\frac{2+1/D'}3,\quad
\frac{D'}{2(D'-3)},
\]
respectively; for $D'\ge14$ these are at most $0.7$. On the other hand $t_D<1$ and $\vartheta<1/(2D')$, and the three
terms of $r_D$ are at least $D-3/(D-2)$, $D+1-\frac54(D+1)/(D-1)$ and $D-\frac12$, so that $r_D\ge D-\frac32$. For
$D\ge13$ we have $0.7(D+2)<D-\frac32$, and the junction condition holds. For $4\le D\le12$ we have
$\vartheta\le13/5013<0.0026$; then the six terms of $\mu_{D'}^-$ are at most $0.24$, $0.04$, $0.44$, $0.36$, $0.43$
and $0.22$, and the three terms of $r_D$ are at least $0.99(D+1)$, $0.82(D+1)$ and $0.99D$, so that again
$(D'+1)\mu_{D'}^-\le0.44(D+2)<0.82D\le r_D$.

\emph{The third line.} Let $3\le D\le D_{\mathrm Q}$ and $\iota\in\{1,2\}$, and let $t_D^{(\iota)}<t\le p_D$. We write
$T:=t_D=D(D+1)t$ and $\varkappa:=\varkappa_\iota$, and we put $P:=(\iota+1)\varkappa$ and $c:=D+1+2PD$. Then
\[
\phi_{D,\iota}(t)=\frac{(D+1)(D+1-P-\varkappa-T)}{D+1-2P},\qquad\gamma_{D,\iota}=\frac{(D+1)c}{D+1-2P},
\]
so that $\theta=\phi_{D,\iota}(t)/(1+\gamma_{D,\iota}/k)$ is the third term of $r^{\mathcal{Q}}_{D,\iota}$, formed
with $\vartheta=\theta/k$. We have $\frac12<T\le1$, because
$D(D+1)t_D^{(\iota)}\ge\frac12$; this is equivalent to $3D^2-3D-2\ge0$ for $\iota=1$ and to $7D^2-5D-8\ge0$ for
$\iota=2$. Moreover $\theta<\phi_{D,\iota}(t_D^{(\iota)})$, and this number is
\[
D+\frac{(D+2)(D+3)}{2(3D^2+4D+2)}\quad(\iota=1),\qquad D+\frac{(D+2)(D+5)}{7D^2+11D+8}\quad(\iota=2),
\]
which is at most $D+\frac12$. Hence $\vartheta<(D+\frac12)/k$ and
$(D+3)\vartheta<(2D+1)(2D+6)/(4k)\le\frac14$, by the definition of $D_{\mathrm Q}$; in particular
$\vartheta\le1/(D+7)$. We use the chain $(1,R_2(t)],\mathcal{T}_3,\mathcal{Q}_{3,\iota}$ if $D=3$, and the chain
$(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D,\mathcal{Q}_{D,\iota}$ if $D\ge4$. For $D=3$ we have $8t\le1$ and
$l_3=24t+4\vartheta\le4-14t=R_2(t)$, because $38t+4\vartheta\le4$. For $D\ge4$ the conditions up to $\mathcal{T}_D$
hold by the paragraph on the tents, since they hold for $t\le p_D$ and $\vartheta\le1/(D+7)$.

The junction $\max\{l_D,D-\frac12\}\le r_D$. As $T\le1$ and $(D+3)\vartheta\le\frac14$, we have
\[
l_D\le\tfrac12(D+1)\bigl(1+(D-1)\vartheta\bigr)\le D-\tfrac12,
\]
because $D^2-1\le4(D+3)(D-2)$. The three terms of $r_D$ are at least
\[
D+1-\frac{(D+1)(2D-1)}{D-2}\,\vartheta,\qquad D+\frac12-\frac1{D-1}-\frac{(D+1)(3D-1)}{2D-2}\,\vartheta,\qquad
D-D\vartheta,
\]
and these are at least $D-\frac12$ when $\vartheta$ is at most $\frac{3(D-2)}{2(D+1)(2D-1)}$, at most
$\frac{2(D-2)}{(D+1)(3D-1)}$ and at most $\frac1{2D}$, respectively. The three bounds are at least $1/(4(D+3))$;
for the first two this is equivalent to $4D^2+5D-35\ge0$ and to $5D^2+6D-47\ge0$.

The end condition $\theta\le r^{\mathcal{Q}}_{D,\iota}$. The second term of $r^{\mathcal{Q}}_{D,\iota}$ exceeds the
third by
\[
\frac{(D+1)\bigl((D-2+2P)T-(P-\varkappa)(2D-1)\bigr)}{(2D-1)(D+1-2P)}+\frac{2P(D+1)^2}{D+1-2P}\,\vartheta,
\]
This is nonnegative: $P-\varkappa$ is $\frac16$ or $\frac17$, so that
\[
(P-\varkappa)(2D-1)\le\tfrac12(D-2+2P)\le(D-2+2P)\,T .
\]
The first term exceeds the third by
\[
\frac{(D+1)\bigl(D+1-(P-\varkappa)D-2\varkappa-(3-2P)T\bigr)}{(D-2)(D+1-2P)}-
\Bigl(\frac{(D+1)(2D-1)}{D-2}-\gamma_{D,\iota}\Bigr)\vartheta .
\]
As $T\le1$, the first fraction is at least $\frac{5(D+1)}{2(3D+1)}$ for $\iota=1$ and at least
$\frac{6(D+1)}{7D+4}$ for $\iota=2$, and the coefficient of $\vartheta$ is
\[
\frac{(D+1)^2(D+5)}{(D-2)(3D+1)}\quad(\iota=1),\qquad\frac{2(D+1)^2(2D+5)}{(D-2)(7D+4)}\quad(\iota=2).
\]
So the difference is nonnegative when $\vartheta\le\frac{5(D-2)}{2(D+1)(D+5)}$ and when
$\vartheta\le\frac{3(D-2)}{(D+1)(2D+5)}$, respectively, and these bounds are at least $1/(4(D+3))$, because
$9D^2+4D-65\ge0$ and $10D^2+5D-77\ge0$.

\emph{The second line.} Let $p_{D_{\mathrm Q}}<t\le\frac{17}{190}$, and let $A-Bt$ be the linear piece of $\theta^\star$
that contains $t$, so that $\theta=(A-Bt)/(1+\gamma/k)$ with $\gamma:=\gamma^\star(t)$. For the piece $6-36t$ this has
been shown. A piece $\phi_{D,\iota}$ with $\iota\in\{1,2\}$ lies in $(t_D^{(\iota)},p_D]$ with $D<D_{\mathrm Q}$, and a
piece $\phi_{D,0}$ occurs only for $D\in\{3,4\}$, in $(p_{D+1},q_D]$; these are covered by the third and the fifth
line. There remain the pieces $\phi_{D',\iota}^\sharp$ and $\phi_{D',3}^\sharp$. Such a piece lies in
$(p_{D+1},p_D]$ with $D':=D+1$, or $D'\in\{3,4\}$ when $t>\frac1{20}$ (Table~\ref{tab:Abands}), and it is a term of
the right end point $r^{\mathcal{N}}_{D',\iota'}$, with $\iota'=\iota$, and $\iota'=2$ for $\phi^\sharp_{D',3}$:
namely the term with $L=T-1$ that comes from $E_5'$, or from $E_7$, formed for $\vartheta=0$. We use the chain
$(1,R_2(t)],\mathcal{N}_{3,2}$ if $D'=3$, the chain $(1,R_3(t)],\mathcal{N}_{4,2}$ if $D'=4$, and the chain
$(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D,\mathcal{N}_{D+1,\iota'}$ if $D'\ge5$. The conditions up to $\mathcal{T}_D$
hold by the paragraph on the tents, since $t\le p_D$ and $\vartheta\le1/(D+7)$, as $\theta(D+7)<(D+\frac76)(D+7)<k$.
All other conditions are linear in $t$ and $\vartheta$, and $0\le\vartheta=\theta/k\le(A-Bt)/5000$. For the end
condition $\theta\le\rho_0-\rho_1t-\rho_2\vartheta$ with a term of $r^{\mathcal{N}}_{D',\iota'}$, which reads
$(A-Bt)(k+\rho_2)/(k+\gamma)\le\rho_0-\rho_1t$, it suffices that
$(A-Bt)\bigl(1+\max\{\rho_2-\gamma,0\}/5000\bigr)\le\rho_0-\rho_1t$; this is linear in $t$. For $D'\le15$ there
are $31$ such pieces, and the program verifies these conditions, the junction conditions and the condition
$(D'+3)\vartheta\le\frac14$ at the end points of the pieces, with $\vartheta=0$ and $\vartheta=(A-Bt)/5000$, in
rational arithmetic. (The factor $(D+1)(12D+7)/(6D)$ is the coefficient $\rho_2$ of the term that comes from $E_8$;
for $3\le D\le5$ this term passes through the right end point of the piece $\phi_{D,2}^\sharp$, at which the piece
$6-36t$, $\phi_{3,0}$ or $\phi_{4,0}$, respectively, begins.)

Now let $15\le D<D_{\mathrm Q}$ and $p_{D+1}<t\le t_D^N$, so that the piece is $\phi^\sharp_{D+1,1}$ and
$\gamma=\gamma_{D+1,1}$, which is the coefficient $\rho_2$ of the term of $r^{\mathcal{N}}_{D+1,1}$ from which the piece
comes. As $\theta<D+\frac76$ and $k\ge(2D+3)(2D+8)$, because $D+1\le D_{\mathrm Q}$, we have
\[
\vartheta\le\vartheta_D:=\frac{D+\frac76}{(2D+3)(2D+8)},
\]
so that $(D+4)\vartheta\le\frac14$ and $D\vartheta<\frac14$. Hence
\[
l^{\mathcal{N}}_{D+1}=\tfrac12(D+2)(1+D\vartheta)\le\tfrac58(D+2)\le D-\tfrac32\le r_D,
\]
where the last inequality holds as in the paragraph on the fifth line for $D\ge4$, since $t_D<1$ and
$\vartheta<1/(2D+2)$. Finally, each of the
other thirteen terms of $r^{\mathcal{N}}_{D+1,1}$ minus the term that equals $\theta$ (both with the same $\vartheta$) is
a linear function of $(t,\vartheta)$, and at the four points with $t\in\{p_{D+1},t_D^N\}$ and
$\vartheta\in\{0,\vartheta_D\}$ it is a rational function of $D$ that is nonnegative for $D\ge15$: the program verifies
that it vanishes or that numerator and denominator, written as polynomials in $D-15$, have coefficients of one sign.
\end{proof}

\begin{proposition}\label{prop:Alarge}
Let $k\ge5000$, and let $D_\star$, $D_{\mathrm M}$, $D_{\mathrm Q}$ and $\Theta$ be as in
Lemma~\textup{\ref{lem:Alarge}}. For $D\ge4$ put
\[
\Lambda_D^{\mathrm T}:=\frac1{D+1}\log\frac{D^2+D+2}{D^2},\qquad\Lambda_D^{\mathrm M}:=\Lambda_D^\star-\Lambda_D^{\mathrm T}.
\]
For $D\ge8$ let $\rho_D:=\gamma_{D,1}a_D+(D+1)b_D$, where $a_D$ and $b_D$ denote the first and
the second term in the definition of $\Lambda_D^{(1)}$. Let $\rho_3$ be the sum of the last five logarithmic terms in
\eqref{eq:Astar}, each multiplied by the number $\gamma^\star$ of its piece, that is,
\[
\rho_3:=\tfrac12\log\tfrac{34}{33}+\tfrac{1075}{756}\log\tfrac{57}{50}+\tfrac{37}{26}\log\tfrac{275}{171}
+\tfrac12\log\tfrac{25}{22}+\tfrac{55}{42}\log\tfrac{39}{32},
\]
and for $D\ge4$ let $\rho_D^\dagger$ be the sum of the terms $c\log x$ of $\Lambda_D^\dagger$, each multiplied by the
number $\gamma^\star$ of its piece; thus $\rho_D^\dagger=\gamma_{D+1,1}a_D^\dagger+\gamma_{D,1}b_D^\dagger$ for $D\ge15$, where
$a_D^\dagger$ and $b_D^\dagger$ denote the first and the second term in the definition of $\Lambda_D^\dagger$. Then
\begin{align*}
\mathcal{Y}_k(\Theta)\le{}&k\Bigl(C_0^\star+2\sum_{D\ge D_{\mathrm Q}}\bigl(\Lambda_D^\sharp-\Lambda_D^\dagger\bigr)
+2\sum_{D>D_{\mathrm Q}}\bigl(\Lambda_D^\star-\Lambda_D^\sharp\bigr)-2\sum_{D\ge D_\star}\Lambda_D^\star\\
&\hspace{2em}+2\sum_{D=D_{\mathrm M}}^{D_\star-1}\bigl(\Lambda_D-\Lambda_D^\star\bigr)
+\frac2\Theta\log\frac{9.027901\,k}{2D_\star(D_\star+1)}\Bigr)+2\rho_3+2\sum_{D=4}^{D_{\mathrm Q}-1}\rho_D^\dagger\\
&+2\rho_{D_{\mathrm Q}}+2\sum_{D=D_{\mathrm Q}+1}^{D_{\mathrm M}-1}\bigl(D\Lambda_D^{\mathrm T}+(D+1)\Lambda_D^{\mathrm M}\bigr)
+2\sum_{D=D_{\mathrm M}}^{D_\star-1}D\Lambda_D-\log\frac{z_k}{\tau_k}\\
<{}&C_0^\star k-c_\star\sqrt k+\tfrac73\log k+11,
\end{align*}
where $c_\star:=4-2\log\frac{9.027901}{2}=0.98565\ldots$. Thus
$G(k)\le C_0^\star k-0.9856\,\sqrt k+\frac73\log k+12$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:Alarge} we have $\Theta\le\Theta_k$, the number $z_k=\frac{41}{382}$ is a seed for $k$, and the functions on
the right hand side there are lower bounds for $\min\{\Theta,\theta_k(t)\}$ on $[2\tau_k,2z_k]$; note that
$2\tau_k<p_{D_\star}$, and that the numbers in the first five lines are smaller than $\Theta$: in the second line
because $\gamma^\star(t)\ge\theta^\star(t)$ and $\theta^\star(t)<D_{\mathrm Q}+1<D_\star$, as $x/(1+x/k)$ increases with
$x$, and in the third, the fourth and the fifth line because they are smaller than $(D+1)/(1+\frac{D+1}k)\le\Theta$,
as $t>p_{D+1}$ and $\gamma_{D,\iota}>D+1$, and as $D+1\le D_\star$. We insert these bounds in the definition of
$\mathcal{Y}_k(\Theta)$, after the substitution $t=2v$, as follows. On $(p_{D_{\mathrm Q}},\frac{41}{191}]$ we use the
first two lines. For $D=D_{\mathrm Q}$ we use the third line with $\iota=1$ on $(t_D^{(1)},p_D]$, and the fifth line on
$(p_{D+1},t_D^{(1)}]$, which is contained in $(p_{D+1},q_D]$, since $t_D^{(1)}\le1/(D^2+2D+2)$ is equivalent to
$D^2-2D+2\ge0$. For $D_{\mathrm Q}<D<D_{\mathrm M}$ we use the fourth and the fifth line, and for
$D_{\mathrm M}\le D<D_\star$ the fourth line. Since
\[
\int\frac{\mathrm{d}t}{t(c-c't)}=\frac1c\log\frac{t}{c-c't},
\]
the sixteen ranges of the words above $\frac{17}{190}$ contribute to $2\int\mathrm{d}t/(t\,\theta_k(t))$ exactly twice
the first sixteen logarithmic terms in \eqref{eq:Astar}; each piece of $\theta^\star$ in
$(p_{D_{\mathrm Q}},\frac{17}{190}]$ contributes twice its term of $\Lambda^\star$, multiplied by $1+\gamma/k$ with its
number $\gamma$, so that these pieces give twice the last five terms of the first part of \eqref{eq:Astar} and twice
the numbers $\Lambda_D^\dagger$ with $4\le D<D_{\mathrm Q}$, together with $2\rho_3/k$ and $2\rho_D^\dagger/k$. The range
$(p_{D+1},p_D]$ with $D=D_{\mathrm Q}$ contributes $2\Lambda_D^\sharp+2\rho_D/k$, by the computation that leads to
$\Lambda_D^{(1)}$. The ranges $(q_D,p_D]$ and $(p_{D+1},q_D]$ contribute $2(1+\frac Dk)\Lambda_D^{\mathrm T}$ and
$2(1+\frac{D+1}k)\Lambda_D^{\mathrm M}$ if $D_{\mathrm Q}<D<D_{\mathrm M}$, as
in the proof of Lemma~\ref{lem:I}, and $2(1+\frac Dk)\Lambda_D$ if $D_{\mathrm M}\le D<D_\star$; and the range
$2\tau_k\le t\le p_{D_\star}$ contributes $\frac2\Theta\log\frac{9.027901\,k}{2D_\star(D_\star+1)}$. As
$\Lambda_D^{\mathrm T}+\Lambda_D^{\mathrm M}=\Lambda_D^\star$, this gives the first inequality, once the differences from
the numbers $\Lambda_D^\dagger$ in $C_0^\star$ are written as
$\Lambda_D^\star-\Lambda_D^\dagger=(\Lambda_D^\star-\Lambda_D^\sharp)+(\Lambda_D^\sharp-\Lambda_D^\dagger)$, the last term of
$\mathcal{Y}_k(\Theta)$ being carried along.

For the second inequality we write $n:=D_\star$, $m:=D_{\mathrm M}$ and $\xi:=k/n$, and we put
$L_1:=\log(9.027901/2)=1.50717\ldots$, so that $c_\star=4-2L_1$. By the definition of $n$, we have
\[
n^2+6n+32\le k<(n+1)^2+6(n+1)+32,
\]
and as $n\ge67$ it follows that
\[
n+6<\xi<\bar\xi:=n+8+\frac{39}n\qquad\text{and}\qquad\sqrt k-4.164<n<\sqrt k-3 ;
\]
for the last assertion note that $n+4>\sqrt{k-23}>\sqrt k-0.164$. Moreover $m\ge47$, and by the definition of $m$
we have $k<2(m+1)^2+11(m+1)+57=2m^2+15m+70$. Finally let $d:=D_{\mathrm Q}$. Then $d\ge33$ and
\[
(2d+1)(2d+6)\le k<(2d+3)(2d+8),
\]
so that $2d+1<\sqrt k$; and $2d\le n$, because $(2d+\frac72)^2\le k+\frac{25}4$ gives $2d<\sqrt k-3.45<n+0.72$.

\emph{The series.} We have $\Lambda_D\ge\frac2{D^2}-\frac2{D^3}-\frac2{D^4}$, because $\log(1+x)\ge x-\frac12x^2$ for
$x\ge0$, and
\[
\Lambda_D-\Lambda_D^\star=\frac1{2(D+1)}\log\Bigl(1+\frac{D^2}{(D^2+D+2)(D^2+3D+2)}\Bigr)\le\frac1{2D^3} .
\]
Hence $\Lambda_D^\star\ge\frac2{D^2}-\frac5{2D^3}-\frac2{D^4}$. The function $x^{-2}$ is convex, so that
$\sum_{D\ge n}D^{-2}\ge\frac1n+\frac1{2n^2}$, by comparison with the trapezoidal rule, while the sums
$\sum_{D\ge n}D^{-3}$ and $\sum_{D\ge n}D^{-4}$ are at most $\frac12(n-\frac12)^{-2}$ and $\frac13(n-\frac12)^{-3}$,
by comparison with the midpoint rule. For $n\ge67$ this gives
$\sum_{D\ge n}\Lambda_D^\star\ge\frac2n-\frac1{4n^2}-\frac2{n^3}$, and therefore
\[
-2k\sum_{D\ge n}\Lambda_D^\star\le-4\xi+\frac\xi{2n}+\frac{4\xi}{n^2}<-4\xi+0.64 .
\]
In the same way, as $k<2m^2+15m+70$ and $k\ge n^2+6n+32$, we have
\[
2k\sum_{D=m}^{n-1}\bigl(\Lambda_D-\Lambda_D^\star\bigr)\le\frac k2\Bigl(\frac1{(m-\frac12)^2}-\frac1{(n-\frac12)^2}\Bigr)
<\frac{2m^2+15m+70}{2(m-\frac12)^2}-\frac12<0.71 .
\]
Next we show that
\[
0\le\Lambda_D^\star-\Lambda_D^\sharp\le\frac1{5D^3}\qquad(D\ge14).
\]
The numbers $\Lambda_D^\sharp$ and $\Lambda_D^\star$ are the integrals of $1/(t\,\theta(t))$ over $(p_{D+1},p_D]$,
where $\theta$ is the function $\theta^\star$ of \eqref{eq:Atsp} and the function that is described after
\eqref{eq:Atsp}, respectively. The two functions agree for $t\le t_D^{(1)}$. For $t_D^{(1)}<t\le p_D$ the first one is
$\phi_{D,1}(t)$, the second is at least $(D+1)(1-Dt)\ge D$ and at most the first, and, as $t_D\ge\frac12$, we have
\[
\phi_{D,1}(t)-(D+1)(1-Dt)=\frac{2}{3D+1}\Bigl(D+\frac12-t_D\Bigr)-\frac12\le\frac{D-1}{2(3D+1)}<\frac16 .
\]
Hence the two integrands differ by at most $1/(6D^2t)$. As $p_D/t_D^{(1)}=1+\frac{7D+4}{D(6D+1)}$, we get
\[
\Lambda_D^\star-\Lambda_D^\sharp\le\frac{7D+4}{6D^3(6D+1)}\le\frac1{5D^3}\qquad(D\ge14).
\]
Therefore
\[
2k\sum_{D>d}\bigl(\Lambda_D^\star-\Lambda_D^\sharp\bigr)\le\frac{k}{5(d+\frac12)^2}
<\frac{(2d+3)(2d+8)}{5(d+\frac12)^2}\le0.91,
\]
the last fraction being decreasing in $d$, and smaller than $0.91$ for $d=33$. Similarly
$0\le\Lambda_D^\sharp-\Lambda_D^\dagger\le1/(6D^3)$ for $D\ge15$. Here the two integrands are $1/(t\,\theta^\star_\circ(t))$ and
$1/(t\,\theta^\star(t))$; by \eqref{eq:Atsp} and \eqref{eq:Atsplarge} they agree for $t_D^N<t\le p_D$, and for
$p_{D+1}<t\le t_D^N$ we have $D\le\theta^\star_\circ(t)\le\theta^\star(t)=\phi^\sharp_{D+1,1}(t)$ and
$\theta^\star_\circ(t)\ge\phi_{D,0}(t)$. The difference $\phi^\sharp_{D+1,1}-\phi_{D,0}$ decreases as $t$ grows, as the slope of
$\phi^\sharp_{D+1,1}$ is the steeper one, and at $p_{D+1}$ it equals $(D+2)(6D+3)/(6D+8)-(D+1)=(D-2)/(6D+8)$. Hence the
integrands differ by at most $(D-2)/((6D+8)D^2t)$, and as $\log(t_D^N/p_{D+1})\le t_D^N/p_{D+1}-1$, the assertion
follows from an inequality between rational functions of $D$ which the program verifies in the same way as above
(polynomials in $D-15$). Therefore, in the same way, we have
\[
2k\sum_{D\ge d}\bigl(\Lambda_D^\sharp-\Lambda_D^\dagger\bigr)\le\frac{k}{6(d-\frac12)^2}
<\frac{(2d+3)(2d+8)}{6(d-\frac12)^2}\le0.81 .
\]

\emph{The sums.} For $D\ge4$ one has $D\Lambda_D\le\frac2D-\frac3{2D^2}+\frac{13}{4D^3}$, and the same bound holds for
$D\Lambda_D^{\mathrm T}+(D+1)\Lambda_D^{\mathrm M}=\frac12\log(1+y_2)+\frac{D-1}{2(D+1)}\log(1+y_1)$, where
$y_1:=(D+2)/D^2$ and $y_2:=(3D+2)/D^2$. Both follow from $\log(1+x)\le x-\frac12x^2+\frac13x^3$; for the second one,
after multiplication by $12(D+1)D^6$ the difference between the two sides becomes
$37s^4+507s^3+2340s^2+3776s+640$ with $s:=D-4$. Further
\[
\rho_D\le\frac{25}{9D}+\frac1{2D^2}\quad(D\ge8),\qquad\rho_D^\dagger\le\frac{10}{3D}+\frac5{4D^2}\quad(D\ge15).
\]
Here $\rho_D=\frac{2(5D+3)}{3(2D+1)}\log(1+y_3)+\frac12\log(1+y_4)$ with
$y_3:=(14D^2+15D+4)/(D(6D+1)(2D-1))$ and $y_4:=(10D-4)/(3(2D^2+D+2))$. With the same inequality for the logarithm
the assertion becomes an inequality between rational functions of $D$, and after multiplication by
$72D^2(2D+1)\bigl(D(6D+1)(2D-1)\bigr)^3\bigl(3(2D^2+D+2)\bigr)^3$ the difference between the two sides is a
polynomial of degree $16$ in $s:=D-8$ whose coefficients are positive (the program of \S\ref{ss:numerics} verifies
this). For $\rho_D^\dagger$ the same inequality for the logarithm, applied to $\log x_{D,1}$ and $\log x_{D,2}$, where
$x_{D,1}$ and $x_{D,2}$ are the arguments of the logarithms in the definition of $\Lambda_D^\dagger$, leads to an
inequality between rational functions of $D$, and the difference between the two sides, written as a quotient of
polynomials in $s:=D-15$, has positive coefficients (the program verifies this). Moreover
$2\rho_3+2\sum_{D=4}^{14}\rho_D^\dagger<11.416$. As $D^{-1}$ is convex, it follows that
\begin{align*}
&2\rho_3+2\sum_{D=4}^{d-1}\rho_D^\dagger+2\rho_d+2\sum_{D=d+1}^{m-1}\bigl(D\Lambda_D^{\mathrm T}+(D+1)\Lambda_D^{\mathrm M}\bigr)
+2\sum_{D=m}^{n-1}D\Lambda_D\\
&\qquad\le11.416+\frac{20}3\log\frac{d-\frac12}{14.5}+\frac5{29}+\frac{50}{9d}+\frac1{d^2}\\
&\qquad\qquad+4\log\frac{n-\frac12}{d+\frac12}-3\Bigl(\frac1{d+1}-\frac1n\Bigr)+\frac{13}{4(d+\frac12)^2}.
\end{align*}
Here $-\frac3{d+1}+\frac3n\le-\frac3{d+1}+\frac3{2d}<0$, because $n\ge2d$, and
$\frac{50}{9d}+\frac1{d^2}+\frac{13}{4(d+\frac12)^2}<0.1722$, as $d\ge33$. As $d-\frac12<d+\frac12<\frac12\sqrt k$ and
$n-\frac12<\sqrt k$, and as
\[
11.416+\tfrac5{29}+0.1722-\tfrac{20}3\log14.5-\tfrac83\log2<-7.91,
\]
the sums together are smaller than $\frac{10}3\log k-7.91$.

\emph{The last term.} Here $2k/\Theta=2\xi+2$ and $k/(n(n+1))=\xi/(n+1)$. The function
\[
F(\xi):=-4\xi+(2\xi+2)\Bigl(L_1+\log\frac{\xi}{n+1}\Bigr)
\]
is increasing for $\xi>n+1$, because $F'(\xi)=2L_1-2+2\log\frac{\xi}{n+1}+\frac2\xi>0$. Hence $F(\xi)<F(\bar\xi)$,
and since $\bar\xi/(n+1)=1+\frac{7n+39}{n(n+1)}$ and $2\bar\xi+2=(2n^2+18n+78)/n$, we have
\[
\begin{aligned}
F(\bar\xi)&\le-c_\star\Bigl(n+8+\frac{39}n\Bigr)+2L_1+14+\frac{190n^2+1248n+3042}{n^2(n+1)}\\
&<-c_\star n-7.885+3.015+14+2.505 ;
\end{aligned}
\]
here $-39c_\star/n+(190n^2+1248n+3042)/(n^2(n+1))$ decreases as $n$ grows, and it is smaller than $2.505$ for
$n=67$. Finally $-c_\star n<-c_\star\sqrt k+4.105$, and
\[
-\log\frac{z_k}{\tau_k}=-\log\Bigl(9.027901\cdot\frac{41}{382}\,k\Bigr)<-\log k+0.0316 .
\]

Adding up we obtain
\[
\mathcal{Y}_k(\Theta)<C_0^\star k-c_\star\sqrt k+\tfrac73\log k+0.64+0.71+0.91+0.81-7.91+11.635+4.105+0.0316,
\]
which gives the second inequality, as the constant is smaller than $11$. The assertion on $G(k)$ follows from
Theorem~\ref{thm:Aexplicit}(i), since $c_\star>0.9856$.
\end{proof}
The coefficient $c_\star$ belongs to the choice $\Theta=(1+o(1))\sqrt k$: the three terms that depend on $\Theta$ are then about $-4k/\Theta$ from the tail of the series, about $4\log\Theta$ from the rounding, and about $(2k/\Theta)\log(9.027901\,k/(2\Theta^2))$; the second of them is about $2\log k$. The rounding losses of the
intervals $\mathcal{Q}_{D,\iota}$ and $\mathcal{N}_{D,\iota}$ with $D\le D_{\mathrm Q}$, which are larger than those of the
tents, add about $\frac43\log k$, and the term $-\log(z_k/\tau_k)$ removes $\log k$. In Theorem~\ref{thm:explicit} the term $2R_k(\Theta)$ is of order
$k^{-1/2}$ when $\Theta$ is of order $\sqrt k$, and becomes infinite as $\Theta(\Theta+4)\to k$; here its place is
taken by a term of order $k^{-1}\log k$. Larger steps are considered in Remark~\ref{rem:Asecond}.

\subsection{The steps of the potential as a recursion}\label{ss:Arec}
Condition (G3) of Lemma~\ref{lem:Apot} requires that the potential decrease by $\frac2k$ between the two ends of a
step, that is, between $z$ and $z/(1-\theta(z)/k)$, apart from the effect of the parameters $\delta_0$ and
$\varepsilon_2$. The potentials of \S\ref{s:pot} and of Theorem~\ref{thm:Aexplicit} achieve this by means of a
differential inequality: their logarithmic derivative at a point $v$ is governed by $\theta(v)$, and since
$\theta(\cdot)$ decreases along a step, they decrease by more than $\frac2k$ along most steps. In this section the
requirement is imposed as it stands. The value of the potential at $z$ is defined to be $\frac2k$ plus its value at
the end of the step that begins at $z$; more precisely, at the least of the end points of the steps that begin at
points $v\ge z$, because the potential has to be monotone. Then $z\,\mathcal{G}(z)$ is no longer concave, and
Lemma~\ref{lem:pot}(iv) and the second assertion of Corollary~\ref{cor:moment} are lost. They were needed in
\S\ref{s:circle} only for Lemma~\ref{lem:admissible}, which provides the admissible exponent with which the arcs of
height $Q\ge P^{1/2}$ are pruned, by means of a moment of $f$ and the bound of Weyl type (compare
Remark~\ref{rem:height}). We prune these arcs in a different way. After the change of variables of
\cite[Lemma~3.4]{BW2023} the bound of Weyl type \cite[(5.6)]{BW2023} holds for each of the shorter sums, so that only
the values of these sums below that bound have to be considered, and the measure of the set on which such a sum is
large is bounded by Proposition~\ref{prop:main} itself (Lemma~\ref{lem:Atrunc} and Proposition~\ref{prop:Aprune}). In
this way arcs on which $f$ saves a factor $Y^{\tau}$ are pruned with any number of variables that exceeds
$k\,\mathcal{G}(z_*)$ for some $z_*<\tau$, whether $z\,\mathcal{G}(z)$ is concave or not. The outcome is
Theorem~\ref{thm:Arec}: it bounds $G(k)$ in terms of a single sequence of steps, which begins just below the
exponent of the bound of Weyl type and ends below $\frac1{10}$, and no integral has to be estimated. The theorem
holds for all $k\ge6$; its numerical consequences are worked out in \S\ref{ss:Anum}.

\emph{Pruning by large values.} We turn to the arcs of height $Q\ge P^{1/2}$. The results below take the place of
Lemma~\ref{lem:admissible} and Proposition~\ref{prop:prune}; the numbers $b$, $r$ and $t$ of \eqref{eq:rst} do not
occur in them. Let $k\ge6$, and let $(\Psi^\circ,\tau^\circ)$ be one of the two pairs of \S\ref{ss:Apot}; in both
cases $\tau^\circ<\frac1{40}$, since $\tau_k\le\tau_6<\frac1{54}$ and $T_k\ge T_7>48$. The admissible exponents of \cite{BW2023} are chosen as in
Lemma~\ref{lem:Ainputs}(iii), so that $\tau(k)\ge\tau^\circ$. For $1\le Y\le P$ and $1\le\pi\le R$ we write
$f(\alpha;Y,\pi):=\sum_{n\in\mathcal{A}(Y,\pi)}e(\alpha n^k)$, and for $q\in\mathbb{N}$ we put
$\mathfrak{N}_q(Q;P):=\mathfrak{M}_q(Q;P)\setminus\mathfrak{M}_q(Q/2;P)$, so that
$\mathfrak{N}(Q;P)\subseteq\bigcup_{q\le Q}\mathfrak{N}_q(Q;P)$. We use the following results of \cite{BW2023}. In \textup{(C1)}--\textup{(C4)}, the number $\varepsilon_3>0$ is arbitrary, the number $s>1$ is real, the parameter $\eta$ is sufficiently small in terms of
$\varepsilon_3$, $k$, $s$ and the admissible exponents, and the implied constants may depend on these numbers. In
\textup{(C2)} and \textup{(C3)} we keep the notation of \cite{BW2023}: $\pi$ is a prime, and $z$ is a natural number.
\begin{enumerate}
\item[\textup{(C1)}] \cite[Lemma~3.4]{BW2023}: if $1\le Q\le P^{k/2}$ and $M\ge R$, and if $1\le q\le Q$, then
\[
\int_{\mathfrak{N}_q(Q;P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll(MR)^{s-1}I_q(M;\mathfrak{N})+QM^sP^{\varepsilon_3-k},
\]
where $I_q(M;\mathfrak{N})$ is the integral of \cite[(3.4)]{BW2023}.
\item[\textup{(C2)}] \cite[(5.4)]{BW2023}: if $1\le Q\le\frac12P^{k/2}R^{-k}$ and $M:=P(2Q)^{-2/k}R^{-1}$, so that
$M\ge R$, then
\[
\sum_{q\le Q}I_q(M;\mathfrak{N})\ll P^{\varepsilon_3}\sum_{\pi\le R}\ \sum_{m\in\mathcal{B}'(M,\pi,R)}m^{-k}
\sum_{z\in\mathcal{A}(P/m,R)}V_s(\pi,m,z),
\]
where $\mathcal{B}'(M,\pi,R)$ is the set of the numbers $v\in\mathcal{A}(M\pi,R)$ with $v>M$ that are divisible by
$\pi$ and have no prime factor smaller than $\pi$; it is denoted by $\mathcal{B}(M,\pi,R)$ in
\cite[Lemma~3.3]{BW2023}, and $\mathcal{B}'(M,\pi,R)\subseteq(M,MR]$. Further
\[
V_s(\pi,m,z):=\int_{\mathfrak{N}(Q;P/m)}\Bigl|f\Bigl(\alpha z^k;\frac P{mz},\pi\Bigr)\Bigr|^s\,\mathrm{d}\alpha .
\]
\item[\textup{(C3)}] \cite[(5.6)]{BW2023}: in the situation of \textup{(C2)} there is a number $C_4$, independent of $Q$,
$\pi$, $m$, $z$ and $\alpha$, such that
\[
\Bigl|f\Bigl(\alpha z^k;\frac P{mz},\pi\Bigr)\Bigr|\le C_4P^{\varepsilon_3}\Bigl(\frac Pm\Bigr)^{1-\tau(k)}z^{-1/2}
\qquad(\alpha\in\mathfrak{N}(Q;P/m)).
\]
\item[\textup{(C4)}] \cite[Lemma~5.1]{BW2023}: let $t'$ be an even integer and $\Delta_{t'}$ an admissible exponent; if
$a'\in\mathbb{Z}$ and $q'\in\mathbb{N}$ are coprime and $\Theta_1:=q'+P^k|q'\alpha-a'|$, then
\[
f(\alpha)\ll q'^{\,\varepsilon_3}P^{1+\varepsilon_3}\bigl(P^{\Delta_{t'}}(\Theta_1^{-1}+P^{-k/2}+P^{-k}\Theta_1)
\bigr)^{2/t'^2}+P^{1/2+\varepsilon_3}.
\]
\end{enumerate}
The displays \cite[(5.4)--(5.6)]{BW2023} are steps in the proof of \cite[Theorem~5.2]{BW2023}; they do not use the
hypothesis of that theorem on the exponent $\Delta_s^*$, which enters only afterwards, and the bound (5.6) holds
uniformly in $\pi$, $m$, $z$ and $\alpha$, as \textup{(C3)} states.

\begin{lemma}[truncated moments]\label{lem:Atrunc}
In the situation of \S\ref{s:circle}, with the parameters as in \S\ref{ss:Apot}, let $\mathcal{G}$ be a nonincreasing
function from $(0,\infty)$ to $[0,\infty)$, let $0<u\le1$, and put
\[
\Phi(x,\lambda):=k\lambda\,\mathcal{G}\bigl(\max\{\lambda,\gamma u\}/x\bigr)\quad(\lambda>0),\qquad\Phi(x,0):=0 .
\]
Suppose that the assertion of Proposition~\textup{\ref{prop:main}} holds with this function $\Phi$, and that for
$\gamma\le x\le1$ the function $\lambda\mapsto\Phi(x,\lambda)-2k\lambda$ is nondecreasing on $[0,\frac15x]$. Let
$s>2k$ and $0<z_*\le\frac15$ be real numbers with $\xi:=s-k\,\mathcal{G}(z_*)>0$. Let $P^\gamma\le Y\le P$ and $a\in\mathcal{W}(Y)$, let $V>0$, and put $w:=\max\{1,\,VY^{z_*-1}\}$. Then, for large $P$, one has
\[
\int_{\mathbb{T}}|F_a(\alpha)|^s\,\mathbf{1}\bigl[|F_a(\alpha)|\le V\bigr]\,\mathrm{d}\alpha
\le s\Bigl(\frac1\xi+\frac1{s-2k}\Bigr)w^{s-2k}\,Y^{s-k-\xi z_*}P^{4k\gamma+2\varepsilon}.
\]
\end{lemma}
\begin{proof}
Let $I$ be the integral, and write $Y=P^y$, so that $\gamma\le y\le1$. As $|F_a|\le Y$, we have
\begin{align*}
I&=\int_0^\infty sU^{s-1}\operatorname{meas}\{\alpha:\ U\le|F_a(\alpha)|\le V\}\,\mathrm{d}U\\
&\le\int_0^{\min\{V,Y\}}sU^{s-1}\operatorname{meas}\{\alpha:\ |F_a(\alpha)|\ge U\}\,\mathrm{d}U .
\end{align*}
Define $\lambda_V$ by $V=YP^{-\lambda_V}$, and let $\lambda^0:=\max\{\lambda_V,0\}$. We substitute $U=YP^{-\lambda}$,
and we use the hypothesis, which gives
\[
\operatorname{meas}\{\alpha:|F_a(\alpha)|\ge YP^{-\lambda}\}\le Y^{-k}D(Y,P^\lambda)\le
Y^{-k}P^{4k\gamma+2\varepsilon+\Phi(y,\lambda)}\qquad(\lambda\ge0).
\]
Thus
\[
I\le sL\,Y^{s-k}P^{4k\gamma+2\varepsilon}\int_{\lambda^0}^\infty P^{\Phi(y,\lambda)-s\lambda}\,\mathrm{d}\lambda .
\]
Let $\lambda_1:=z_*y$, so that $\lambda_1\le\frac15y$. If $\lambda\ge\lambda_1$, then $\max\{\lambda,\gamma u\}/y\ge z_*$; as $\mathcal{G}$ is nonincreasing, this gives $\Phi(y,\lambda)\le k\lambda\,\mathcal{G}(z_*)=(s-\xi)\lambda$. If $0\le\lambda\le\lambda_1$, then $\Phi(y,\lambda)\le\Phi(y,\lambda_1)-
2k(\lambda_1-\lambda)$ by hypothesis, and therefore $\Phi(y,\lambda)-s\lambda\le-\xi\lambda_1+(s-2k)(\lambda_1-
\lambda)$. Hence
\[
\int_{\lambda^0}^\infty P^{\Phi(y,\lambda)-s\lambda}\,\mathrm{d}\lambda\le\frac{P^{-\xi\lambda_1}}L\Bigl(\frac1\xi
+\frac{P^{(s-2k)\max\{\lambda_1-\lambda^0,\,0\}}}{s-2k}\Bigr).
\]
Finally $P^{-\xi\lambda_1}=Y^{-\xi z_*}$, and $P^{\lambda_1-\lambda^0}\le P^{\lambda_1-\lambda_V}=VY^{z_*-1}\le w$.
Since $w\ge1$, the lemma follows.
\end{proof}

The moment of order $s$ over all of $\mathbb{T}$ depends on the values of $\mathcal{G}$ on all of $(0,1]$
(Corollary~\ref{cor:moment}). The truncated moment depends only on its values on $[z_*,\infty)$, apart from the
factor $w^{s-2k}$.

\begin{proposition}\label{prop:Aprune}
Let $\mathcal{G}$, $u$ and $\Phi$ be as in Lemma~\textup{\ref{lem:Atrunc}}, and suppose that the hypotheses of that
lemma on $\Phi$ hold. Let $s>2k$ and $0<z_*<\tau^\circ$ be real numbers with $\xi:=s-k\,\mathcal{G}(z_*)>0$, and
suppose that $(4k+s)\gamma+2\varepsilon\le\xi z_*/(8k)$. If $\eta$ is sufficiently small, then
\[
\int_{\mathfrak{m}(Q)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k}Q^{-\xi z_*/k}\qquad(P^{1/2}\le Q\le P^{k/2}).
\]
\end{proposition}
This is the analogue of \cite[Theorem~5.3]{BW2023}, in which the hypothesis $\Delta_s^*<0$ is replaced by
$k\,\mathcal{G}(z_*)<s$ for some $z_*<\tau^\circ$. The proof follows those of \cite[Theorems~5.2 and~5.3]{BW2023}. The
only change is that the moments of the shorter sums, which are estimated in \cite[\S5]{BW2023} by means of a bound for
their supremum and an admissible exponent, are replaced by truncated moments.
\begin{proof}
Let
\[
\varepsilon_3:=\tfrac12\min\Bigl\{\frac{\xi z_*}{8k},\,\frac{\tau^\circ-z_*}{k+2}\Bigr\},
\]
and let $\eta$ be so small that $\eta s\le\xi z_*/(8k)$ and $k\eta<\tau^\circ-z_*$, and that
\textup{(C1)}--\textup{(C4)} hold with this $\varepsilon_3$. Put $\kappa:=\varepsilon_3+\eta s+(4k+s)\gamma+2\varepsilon$; then $\kappa\le3\xi z_*/(8k)$. Since $0<\xi\le s$ and $z_*<\tau^\circ<\frac1{40}$ (as was noted before \textup{(C1)}), and since $s>2k\ge12$, we have
\begin{equation}\label{eq:zexp}
\tfrac12s-\xi z_*\ge2\qquad\text{and}\qquad s-k-\xi z_*\ge2 .
\end{equation}
Let $Q_1:=\frac12P^{k/2}R^{-k}$, and let $P^{1/2}\le Q\le P^{k/2}$.

\emph{Extreme arcs.} Let $\alpha\in\mathbb{T}\setminus\mathfrak{M}(Q_1;P)$. By Dirichlet's theorem there are coprime
integers $a'$ and $q'$ with $1\le q'\le P^{k/2}$ and $|q'\alpha-a'|\le P^{-k/2}$. The number
$\Theta_1:=q'+P^k|q'\alpha-a'|$ satisfies $\Theta_1\le2P^{k/2}$, and $\Theta_1>Q_1$, since otherwise
$\alpha$ would lie in $\mathfrak{M}(Q_1;P)$. Hence $\Theta_1^{-1}+P^{-k/2}+P^{-k}\Theta_1\le5R^kP^{-k/2}$. Let $w_0\in\mathbb{N}$ be a
number at which the maximum in the definition of $\tau(k)$ is attained; it exists, because $\tau(k)\ge\tau^\circ>0$
while the term that belongs to $w$ is at most $k/(4w^2)$, and apply \textup{(C4)} with $t'=2w_0$, so
that $(k-2\Delta_{t'})/t'^2=\tau(k)\ge\tau^\circ$. As $t'\ge2$ we have $R^{2k/t'^2}\le P^{k\eta/2}$, and we obtain
\[
f(\alpha)\ll P^{1-\tau^\circ+(k/2+1)\varepsilon_3+k\eta/2}+P^{1/2+\varepsilon_3} .
\]
Here $(k/2+1)\varepsilon_3+k\eta/2<\frac34(\tau^\circ-z_*)$, and $z_*+\varepsilon_3<\frac12$. So
$|f(\alpha)|\le P^{1-z_*}$ when $P$ is large, and Lemma~\ref{lem:Atrunc}, applied with $Y=P$, $V=P^{1-z_*}$ and the
indicator function of $\mathcal{A}(P,R)$ (so that $w=1$), gives
\begin{equation}\label{eq:Aextreme}
\begin{split}
\int_{\mathbb{T}\setminus\mathfrak{M}(Q_1;P)}|f(\alpha)|^s\,\mathrm{d}\alpha&\le\int_{\mathbb{T}}|f(\alpha)|^s\,
\mathbf{1}\bigl[|f(\alpha)|\le P^{1-z_*}\bigr]\,\mathrm{d}\alpha\\
&\ll P^{s-k-\xi z_*+4k\gamma+2\varepsilon}\le P^{s-k+\kappa}Q^{-2\xi z_*/k}.
\end{split}
\end{equation}

\emph{Arcs of intermediate height.} Let $P^{1/2}\le Q'\le Q_1$, and let $M:=P(2Q')^{-2/k}R^{-1}$, as in
\textup{(C2)} with $Q'$ in place of $Q$. Let $\pi\le R$ and $m\in\mathcal{B}'(M,\pi,R)$, and let $z\in\mathcal{A}(P/m,R)$, and
put $Y:=P/(mz)$ and $V:=C_4P^{\varepsilon_3}(P/m)^{1-\tau(k)}z^{-1/2}$. By \textup{(C3)}, we have $|f(\alpha z^k;Y,\pi)|\le V$ for $\alpha\in\mathfrak{N}(Q';P/m)$. With
$h(\beta):=|f(\beta;Y,\pi)|^s\,\mathbf{1}[|f(\beta;Y,\pi)|\le V]$ we therefore have
\[
V_s(\pi,m,z)\le\int_0^1h(\alpha z^k)\,\mathrm{d}\alpha=\int_{\mathbb{T}}h(\beta)\,\mathrm{d}\beta ,
\]
because $h$ is nonnegative and $1$-periodic. Here $f(\cdot\,;Y,\pi)=F_a$, where $a$ is the indicator function of
$\mathcal{A}(Y,\pi)$, which belongs to $\mathcal{W}(Y)$ as $\pi\le R$. Suppose first that $Y\ge P^\gamma$. As $m\le MR$,
we have $P/m\ge(2Q')^{2/k}\ge P^{1/k}$; since $\tau(k)\ge\tau^\circ>z_*$ and $\varepsilon_3<(\tau^\circ-z_*)/k$, it
follows that
\[
VY^{z_*-1}=C_4P^{\varepsilon_3}\Bigl(\frac Pm\Bigr)^{z_*-\tau(k)}z^{1/2-z_*}\le
C_4P^{\varepsilon_3-(\tau^\circ-z_*)/k}z^{1/2}\le z^{1/2}
\]
for large $P$. Lemma~\ref{lem:Atrunc}, with $w\le z^{1/2}$, gives
\[
\int_{\mathbb{T}}h(\beta)\,\mathrm{d}\beta\ll z^{(s-2k)/2}\Bigl(\frac P{mz}\Bigr)^{s-k-\xi z_*}P^{4k\gamma+2\varepsilon}
=\Bigl(\frac Pm\Bigr)^{s-k-\xi z_*}z^{\xi z_*-s/2}P^{4k\gamma+2\varepsilon}.
\]
If $Y<P^\gamma$, then trivially (the sum may be empty, when $Y<1$)
\[
\int_{\mathbb{T}}h(\beta)\,\mathrm{d}\beta\le Y^s\le Y^{s-k-\xi z_*}P^{\gamma(k+\xi z_*)}\le\Bigl(\frac Pm
\Bigr)^{s-k-\xi z_*}z^{-(s-k-\xi z_*)}P^{(k+s)\gamma}.
\]
By \eqref{eq:zexp}, in both cases
\[
V_s(\pi,m,z)\ll\Bigl(\frac Pm\Bigr)^{s-k-\xi z_*}z^{-2}P^{(4k+s)\gamma+2\varepsilon}.
\]
We insert this into \textup{(C2)}. The sum over $z$ contributes at most $\sum_zz^{-2}<2$, there are at most
$R=P^\eta$ primes $\pi\le R$, and, as $\mathcal{B}'(M,\pi,R)\subseteq(M,MR]$ and $s-\xi z_*>2$, we have
\[
\sum_{M<m\le MR}m^{-k}\Bigl(\frac Pm\Bigr)^{s-k-\xi z_*}\le P^{s-k-\xi z_*}\sum_{m>M}m^{-(s-\xi z_*)}\ll
P^{s-k}M^{1-s}\Bigl(\frac PM\Bigr)^{-\xi z_*}.
\]
Thus $\sum_{q\le Q'}I_q(M;\mathfrak{N})\ll P^{\varepsilon_3+\eta+(4k+s)\gamma+2\varepsilon}P^{s-k}M^{1-s}
(P/M)^{-\xi z_*}$. Now we sum \textup{(C1)} over $q\le Q'$. As $\mathfrak{N}(Q';P)\subseteq\bigcup_{q\le Q'}
\mathfrak{N}_q(Q';P)$ and $R^{s-1}=P^{\eta(s-1)}$, we have
\[
\int_{\mathfrak{N}(Q';P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+\kappa}\Bigl(\frac PM\Bigr)^{-\xi z_*}
+Q'^{\,2}M^sP^{\varepsilon_3-k}.
\]
Here $P/M=(2Q')^{2/k}R\ge Q'^{\,2/k}$, and $Q'^{\,2}M^s\le P^sQ'^{\,2-2s/k}\le P^sQ'^{\,-2\xi z_*/k}$, because
$s-k\ge\xi z_*$. Hence
\begin{equation}\label{eq:Ainter}
\int_{\mathfrak{N}(Q';P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+\kappa}Q'^{\,-2\xi z_*/k}\qquad
(P^{1/2}\le Q'\le Q_1).
\end{equation}

\emph{Conclusion.} If $Q\ge Q_1$, then $\mathfrak{m}(Q)\subseteq\mathbb{T}\setminus\mathfrak{M}(Q_1;P)$, and
\eqref{eq:Aextreme} applies. If $Q<Q_1$, let $J_0\ge0$ be the least integer with $2^{-J_0-1}Q_1\le Q$. Then
\[
\mathfrak{m}(Q)\subseteq\bigl(\mathbb{T}\setminus\mathfrak{M}(Q_1;P)\bigr)\cup\bigcup_{j=0}^{J_0}
\mathfrak{N}(2^{-j}Q_1;P),
\]
and $2^{-j}Q_1\ge2^{-J_0}Q_1>Q\ge P^{1/2}$ for $0\le j\le J_0$, by the choice of $J_0$. By \eqref{eq:Aextreme} and
\eqref{eq:Ainter}, we have
\[
\int_{\mathfrak{m}(Q)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+\kappa}Q^{-2\xi z_*/k}\Bigl(1+\sum_{i\ge0}
2^{-2i\xi z_*/k}\Bigr)\ll P^{s-k+\kappa}Q^{-2\xi z_*/k}.
\]
Finally $P^\kappa\le Q^{2\kappa}\le Q^{\xi z_*/k}$, as $Q\ge P^{1/2}$ and $2\kappa\le\frac34\xi z_*/k$.
\end{proof}
When $z\,\mathcal{G}(z)$ is concave, the conclusion is the one that is described in Remark~\ref{rem:height}; the
point of the proposition is that the concavity is not needed.

\emph{The theorem.} As before, the pair $(\Psi^\circ,\tau^\circ)$ denotes one of the two pairs of \S\ref{ss:Apot}.

\begin{theorem}\label{thm:Arec}
Let $k\ge6$. Let $n\ge1$ be an integer and $c_0<c_1<\dots<c_n$ real numbers with the following properties:
\begin{enumerate}
\item[\textup{(R1)}] $0<c_0<\tau^\circ$ and $c_n<\frac12\zeta^\circ$;
\item[\textup{(R2)}] $\inf\bigl\{v/(1-\theta_k(2v)/k):\ c_{j-1}\le v<c_j\bigr\}>c_j$ for $1\le j\le n$;
\item[\textup{(R3)}] $\Psi^\circ(c_{n-1})-\Psi^\circ(c_n)\ge\frac2k$.
\end{enumerate}
Put $\mathcal{Y}:=k\,\Psi^\circ(c_n)+2n$, and suppose that $\mathcal{Y}\ge4.19\,k$.

\textup{(i)} One has $G(k)\le\lfloor\mathcal{Y}\rfloor+1$.

\textup{(ii)} The conclusions of Theorem~\textup{\ref{thm:mvexplicit}}, with $\varrho^\dagger$ as defined there, hold for
$k$ and every real number $s_1>\mathcal{Y}$, and the conclusions of Theorem~\textup{\ref{thm:almostexplicit}} hold for
$k$ and every integer $\ell>\frac12\mathcal{Y}$. The parameters are chosen in terms of $k$, of $s_1$ or $\ell$, of the
numbers $c_0,\dots,c_n$, and of the case.
\end{theorem}
Theorems~\ref{thm:almostexplicit} and~\ref{thm:mvexplicit} are stated for $k\ge37$ and for an admissible number
$\Theta$; part~(ii) requires neither. Condition (R2) says that every
step that begins in $[c_{j-1},c_j)$ ends beyond $c_j$. It can be verified by means of Lemma~\ref{lem:Achain}(v): if
$\tilde\theta$ is as in that lemma, on an interval that contains $[2c_{j-1},2c_j]$, then (R2) holds for $j$ as soon
as $c_j<c_{j-1}/(1-\tilde\theta(2c_{j-1})/k)$. Thus the points $c_j$ may be defined recursively, and each step is
as long as the best chain at its starting point allows. Condition (R3) says that the last step does not increase
$\mathcal{Y}$: it is equivalent to $k\,\Psi^\circ(c_n)+2n\le k\,\Psi^\circ(c_{n-1})+2(n-1)$.

\begin{proof}
\emph{The parameters.} By (R2) there is a number $\epsilon\in(0,\frac1k]$ such that
\begin{equation}\label{eq:Aeps}
\frac{v}{1-\theta_k(2v)/k}\ge\frac{c_j}{1-\epsilon}\qquad(c_{j-1}\le v<c_j,\ 1\le j\le n).
\end{equation}
By Lemma~\ref{lem:Ainputs}(i) the function $\Psi^\circ$ is continuous and decreasing, so that by (R3) there is
exactly one number $z_0$ with
\[
c_{n-1}\le z_0<c_n\qquad\text{and}\qquad\Psi^\circ(z_0)=\Psi^\circ(c_n)+\frac2k .
\]
Let $\Theta:=\theta_k(2c_0)$. Then $\frac32\le\theta_k(2c_n)\le\Theta\le\frac12k$; here the first inequality holds
because Lemma~\ref{lem:Asaving}(iii) gives $\sigma_k(\frac32)\ge\frac14$, while $2c_n<\zeta^\circ<\frac14$. Moreover
$\sigma_k(\Theta)\ge2c_0>0$, because $\sigma_k$ is left-continuous. So the paragraph of \S\ref{ss:Apot} on the parameters applies with this
$\Theta$: the parameters $\delta_0$, $\varepsilon_2$, $\gamma$ and $\varepsilon$ are subject to \eqref{eq:Aparams},
and $\theta(\cdot)$ is defined as there. We suppose that $\delta_0$ and $\varepsilon_2$ are so small that
\begin{equation}\label{eq:Asmallpar}
\delta_0+\varepsilon_2\le\epsilon\qquad\text{and}\qquad z_0\le(1-\delta_0)\,c_n .
\end{equation}
Then $\theta(z_0)\ge\theta_k(2c_n)\ge\frac32$, by \eqref{eq:Athetaz}.

\emph{The steps.} For $0<v\le\zeta^\circ$ let $S(v):=v/(1-\theta(v)/((1+\varepsilon_2)k))$, the end point of the
shortest step that is admitted at $v$ in Lemma~\ref{lem:Apot}(ii), and let
\[
\underline{S}(z):=\inf\bigl\{S(v):\ z\le v\le\zeta^\circ\bigr\}\qquad(0<z\le\zeta^\circ).
\]
We need two facts. First, we have
\begin{equation}\label{eq:Astep1}
\frac{z}{1-1/(2k)}\le\underline{S}(z)\le S(z)\le2z,\qquad\underline{S}(z)\le\underline{S}(z')\le\frac{z'}z\,\underline{S}(z)
\end{equation}
for $0<z<z'\le\zeta^\circ$.
Indeed $1\le\theta(v)\le\frac12k$ and $1+\varepsilon_2\le2$, which gives the first chain of inequalities, and
$\underline{S}$ is nondecreasing by its definition. If $\underline{S}(z)<\underline{S}(z')$, then $\underline{S}(z)$ is the infimum
of $S(v)$ over $z\le v<z'$; for these $v$ one has $\theta(v)\ge\theta(z')$, and therefore
$S(v)\ge(z/z')\,S(z')\ge(z/z')\,\underline{S}(z')$. In particular $\underline{S}$ is continuous. Secondly, we have
\begin{equation}\label{eq:Astep2}
\underline{S}(z)\ge c_j\qquad\text{whenever }c_{j-1}\le z\le\zeta^\circ\text{ and }1\le j\le n .
\end{equation}
To see this, let $z\le v\le\zeta^\circ$ and $v':=v/(1-\delta_0)$. Then $v'>c_{j-1}\ge c_0$, so that
$\theta_k(2v')\le\Theta$, and $\theta(v)=\theta_k(2v')$ by \eqref{eq:Athetaz}. For $0\le a\le\frac12$ one has
\[
\frac{1-a}{1-a/(1+\varepsilon_2)}=1-\frac{a\,\varepsilon_2}{1+\varepsilon_2-a}\ge1-\varepsilon_2 ;
\]
with $a=\theta(v)/k$ this shows that
\[
S(v)\ge(1-\delta_0)(1-\varepsilon_2)\,\frac{v'}{1-\theta_k(2v')/k}.
\]
If $v'<c_j$, the last fraction is at least $c_j/(1-\epsilon)$ by \eqref{eq:Aeps}, and if $v'\ge c_j$, it is at least
$c_j/(1-\frac1k)\ge c_j/(1-\epsilon)$. As $(1-\delta_0)(1-\varepsilon_2)\ge1-\epsilon$ by \eqref{eq:Asmallpar},
we get $S(v)\ge c_j$, which is \eqref{eq:Astep2}.

\emph{The potential.} We put
\[
\mathcal{G}(z):=\Psi^\circ(z)\quad(z\ge z_0),\qquad
\mathcal{G}(z):=\max\Bigl\{\Psi^\circ(z_0),\ \frac2k+\mathcal{G}\bigl(\underline{S}(z)\bigr)\Bigr\}\quad(0<z<z_0).
\]
By the first inequality in \eqref{eq:Astep1} this defines $\mathcal{G}$ successively on the intervals
$[z_0(1-\frac1{2k})^m,\infty)$ with $m=1,2,\dots$, and hence on $(0,\infty)$. Let $L:=\Psi^\circ(z_0)-2$. We claim that
$\mathcal{G}$ is continuous and nonincreasing, that
\begin{equation}\label{eq:ALip}
0\le\mathcal{G}(z)-\mathcal{G}(z')\le L\,\log\frac{z'}z\qquad(0<z<z'\le\zeta^\circ),
\end{equation}
and that
\begin{equation}\label{eq:Aval}
\mathcal{G}(z)\le\Psi^\circ(c_n)+\frac{2(n-j+1)}k\qquad(z\ge c_{j-1},\ 1\le j\le n+1).
\end{equation}
On $[z_0,\infty)$ the function $\mathcal{G}$ is continuous and decreasing. For almost all $v\in(z_0,\zeta^\circ)$
the inequality \eqref{eq:Agcirc} gives $\mathfrak{g}^\circ(v)\le\Psi^\circ(v)-2\le L$, so that \eqref{eq:ALip} holds
when $z\ge z_0$. Now suppose that $z_1\le z_0$, and that $\mathcal{G}$ is continuous and nonincreasing on
$[z_1,\infty)$ and satisfies \eqref{eq:ALip} for $z_1\le z<z'\le\zeta^\circ$; we show that the same holds with
$z_1(1-\frac1{2k})$ in place of $z_1$. For $z_1(1-\frac1{2k})\le z<z_0$ we have
$z_1\le\underline{S}(z)\le2z<\zeta^\circ$. So, by \eqref{eq:Astep1}, the function $z\mapsto\mathcal{G}(\underline{S}(z))$ is
continuous and nonincreasing on this range, and for $z<z'$ in it
\[
\mathcal{G}(\underline{S}(z))-\mathcal{G}(\underline{S}(z'))\le L\,\log\frac{\underline{S}(z')}{\underline{S}(z)}\le L\,
\log\frac{z'}z .
\]
These properties are preserved when $\frac2k$ is added and the maximum with a constant is taken. As $z\to z_0$ from below, the value $\mathcal{G}(z)$ tends to $\max\{\Psi^\circ(z_0),\frac2k+\Psi^\circ(\underline{S}(z_0))\}$, and this is
$\Psi^\circ(z_0)=\mathcal{G}(z_0)$, because $\underline{S}(z_0)\ge c_n$ by \eqref{eq:Astep2} and
$\frac2k+\Psi^\circ(c_n)=\Psi^\circ(z_0)$. So $\mathcal{G}$ is continuous at $z_0$, and the claim follows for
$[z_1(1-\frac1{2k}),\infty)$; for $z<z_0<z'$ the two bounds \eqref{eq:ALip} for the pairs $z,z_0$ and $z_0,z'$ are
added. By induction, the function $\mathcal{G}$ is continuous and nonincreasing on $(0,\infty)$, and \eqref{eq:ALip} holds.
Finally \eqref{eq:Aval} is proved by induction on $n+1-j$. For $j=n+1$ it holds because $c_n>z_0$. Let $j\le n$ and
$z\ge c_{j-1}$. If $z\ge z_0$, then $\mathcal{G}(z)\le\Psi^\circ(z_0)=\Psi^\circ(c_n)+\frac2k$. If $z<z_0$, then
$\underline{S}(z)\ge c_j$ by \eqref{eq:Astep2}, so that
$\mathcal{G}(\underline{S}(z))\le\Psi^\circ(c_n)+\frac{2(n-j)}k$ by the case $j+1$, and \eqref{eq:Aval} follows from the
definition of $\mathcal{G}(z)$. For $j=1$ and $z=c_0$ we obtain
\begin{equation}\label{eq:AGc0}
k\,\mathcal{G}(c_0)\le k\,\Psi^\circ(c_n)+2n=\mathcal{Y}.
\end{equation}

\emph{The induction.} We apply Lemma~\ref{lem:Apot} with $u:=c_0$ and with the number $z_0$. We have
$c_0\le c_{n-1}\le z_0<c_n<\frac12\zeta^\circ$ and $\theta(z_0)\ge\frac32$, and (G1) holds by the definition of
$\mathcal{G}$. By what has been shown, the function $\mathcal{G}$ is nonincreasing, and it is locally Lipschitz continuous,
because of \eqref{eq:ALip} and since it agrees with $\Psi^\circ$ on $[z_0,\infty)$. Moreover
\[
-z\,\mathcal{G}'(z)\le L=\Psi^\circ(z_0)-2\le\mathcal{G}(z)-2\qquad\text{for almost all }z\in(0,z_0),
\]
by \eqref{eq:ALip} and since $\mathcal{G}\ge\Psi^\circ(z_0)$ on $(0,z_0]$. This is (G2). For (G3) let $0<z<z_0$
and $z'\ge S(z)$. Then $z'\ge\underline{S}(z)$, and as $\mathcal{G}$ is nonincreasing, the definition of
$\mathcal{G}(z)$ gives
\[
\mathcal{G}(z')\le\mathcal{G}\bigl(\underline{S}(z)\bigr)\le\mathcal{G}(z)-\frac2k .
\]
So Lemma~\ref{lem:Apot} applies. With
$\Phi(x,\lambda):=k\lambda\,\mathcal{G}(\max\{\lambda,\gamma c_0\}/x)$ the assertion of Proposition~\ref{prop:main}
holds, and for $\gamma\le x\le1$ the function $\lambda\mapsto\Phi(x,\lambda)-2k\lambda$ is nondecreasing on
$[0,\zeta^\circ x]$.

\emph{The circle method.} Let $s$ be a real number with $s>\mathcal{Y}$. Then $s>4.19\,k\ge4k+1$, by hypothesis.
Fix $z_*$ with $c_0<z_*<\tau^\circ$. By \eqref{eq:AGc0}, we have $k\,\mathcal{G}(z_*)\le k\,\mathcal{G}(c_0)\le\mathcal{Y}<s$. Thus the
hypotheses of Lemma~\ref{lem:Atrunc} and Proposition~\ref{prop:Aprune} on $\mathcal{G}$, $s$ and $z_*$ hold, with
$u=c_0$ and $\xi=s-k\,\mathcal{G}(z_*)\ge s-\mathcal{Y}$. The potential depends on $\delta_0$ and $\varepsilon_2$, but
not on the parameters that are still to be chosen. We choose $\gamma$ and $\varepsilon$ subject to \eqref{eq:Aparams}
and with $(4k+s)\gamma+2\varepsilon\le\xi z_*/(8k)$, and then $\eta$ so small that, in addition to the requirements of
\S\ref{s:setup} and of Lemmas~\ref{lem:Ainputs} and~\ref{lem:Apot}, Proposition~\ref{prop:Aprune} applies,
\textup{(B3)} of \S\ref{ss:arcs} holds with $u=s$ and $\varrho=1$, and \textup{(V)} holds; this is possible because
$(s-2\lfloor k/2\rfloor-4)/(2k)>(3k-3)/(2k)>1$. Put $\nu_0:=\min\{\xi z_*/k,\,1/(6k)\}$. For $P^{1/2}\le Q\le
P^{k/2}$, Proposition~\ref{prop:Aprune} gives
\[
\int_{\mathfrak{m}(Q)}|f|^s\,\mathrm{d}\alpha\ll P^{s-k}Q^{-\xi z_*/k}\le P^{s-k}Q^{-\nu_0}.
\]
For $1\le Q<P^{1/2}$ we have $\mathfrak{m}(Q)\subseteq\mathfrak{m}(P^{1/2})\cup
\bigl(\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{M}(Q;P)\bigr)$, and \textup{(B3)} bounds the integral over the second
set by $P^{s-k}Q^{-1}$; since $P^{-\nu_0/2}\le Q^{-\nu_0}$ and $Q^{-1}\le Q^{-\nu_0}$, we obtain \eqref{eq:prune} for
$1\le Q\le P^{k/2}$, with this number $\nu_0$. The part of the proof of Theorem~\ref{thm:explicit} that is headed `The
circle method' in \S\ref{ss:major} uses \eqref{eq:prune}, \textup{(V)}, the inequality $s\ge4k+1$ and the
inequality $\nu_0<1/(6k)$ only, and it shows that $G(k)\le s$ when $s$ is an integer. This proves~(i). The proofs of Theorems~\ref{thm:almostexplicit}
and~\ref{thm:mvexplicit} in \S\S\ref{ss:almost} and~\ref{ss:mvproof} depend on the choice of the parameters and on the
potential only through \eqref{eq:prune}, for $s=2\ell$ and for $s=s_1$, and, in the case of
Theorem~\ref{thm:almostexplicit}, through the inequality $2\ell>4.19\,k$, which holds because
$2\ell>\mathcal{Y}\ge4.19\,k$. In the proof of Theorem~\ref{thm:mvexplicit} the inequality $s_1>4.19\,k$ is used only
to show that $\varrho^\dagger>1.5$, and this is not needed: what the proof uses is that
$0<\varrho^\dagger\le(s_1-k-5)/(2k)<(s_1-2\lfloor k/2\rfloor-4)/(2k)$, which holds because $s_1>4k+1$. These proofs do not use the hypothesis $k\ge37$, and
they are the same in both cases. As $2\ell>\mathcal{Y}$ and $s_1>\mathcal{Y}$, what has just been shown applies with
$s=2\ell$ and with $s=s_1$. This gives~(ii).
\end{proof}

The number $k\,\mathcal{G}(c_0)$ in this proof cannot be lowered by another choice of the potential, as long as
the potential is to be nonincreasing, to agree with $\Psi^\circ$ from some point $z_0$ on, and to satisfy
(G3) below $z_0$: the function $\mathcal{G}$ is the least one with these properties. In
comparison with Theorem~\ref{thm:Aexplicit} there are two gains. The potential of that theorem decreases along a
step that begins at $v$ by an amount that is formed with the values of $\theta(\cdot)$ on the whole step, and these
are smaller than $\theta(v)$; summed over the steps between $\tau_k$ and $z_k$, this costs roughly
$\log\bigl(\Theta_k/\theta_k(2z_k)\bigr)$ in $\mathcal{Y}_k(\Theta_k)$. Secondly, the sequence may end at any point
below $\frac12\zeta^\circ$, whereas the seed $z_k$ is prescribed (for $k=37$ one has $z_{37}=\frac1{10}$, and the
sequence that is used below ends at $c_n=0.1048\ldots$).

\subsection{Numerical values}\label{ss:Anum}
\emph{The computation.} The sequences of Theorem~\ref{thm:Arec} are constructed by the program of
\S\ref{ss:numerics}, with directed rounding, as follows. Let
\[
D_k:=\min\bigl\{\lceil1.45\sqrt k\rceil+7,\ k-1\bigr\},
\]
and call the numbers $p_D:=1/(D(D+1))$ with $3\le D\le D_k$, and the numbers $2^{-J-1}$ with $1\le J\le40$, the
\emph{points of division}. For a point of division $b$ let $J(b)$ be the largest integer $J$ with
$0\le J\le\min\{k-2,40\}$ and $2^{J+1}b\le1$, and let $D(b)$ be the largest integer $D$ with $3\le D\le D_k$ and
$b\le p_D$, if there is one. At the levels $t\le b$ we use chains in the sense of Lemma~\ref{lem:Achain}(iii) in
which the intervals $(1,R_{J'}(t)]$ have $J'\le J(b)$ and the tents $\mathcal{T}_D$ have $D\le D(b)$; their types are
admissible for every $t\in(0,b]$ in the sense of Lemma~\ref{lem:Achain}(iv). The program uses the following chains.
First, the interval $(1,R_{J(b)}(t)]$ alone. Secondly, the interval $(1,R_{J'}(t)]$ followed by tents $\mathcal{T}_{D_1},\dots,\mathcal{T}_{D_2}$
with $D_2\le D(b)$, for each $D_1$ with $J'=\min\{J(b),J_c(D_1)\}$ and with $J'=\min\{J(b),J_c(D_1)+1\}$, where
$J_c(D):=\lfloor\frac12(D^2-5)\rfloor$ is the largest $J$ for which the number $a_1=2(J+2)/(D^2-1)$ of the condition
$l_D\le R_J(t)$ is at most $1$. Thirdly, for the words $w\in\mathcal{W}$ that are admissible for $k$ and their indices
$\nu$, the interval $\mathcal{P}_{w,\nu}$, preceded by $(1,R_{J(b)}(t)]$ if $c_w>0$, and followed by no tents or by
tents $\mathcal{T}_{D_1},\dots,\mathcal{T}_{D_2}$ with $D_1\le8$ and $D_2\le D(b)$. In the chains with tents, each pair
$\mathcal{T}_{D-1},\mathcal{T}_D$ of consecutive tents may be bridged by $\mathcal{M}_D$, that is, replaced by
$\mathcal{T}_{D-1},\mathcal{M}_D,\mathcal{T}_D$, and the chain may end with $\mathcal{M}_{D_2+1}$ after
$\mathcal{T}_{D_2}$, if $D_2+1\le k-1$, with $\mathcal{Q}_{D_2,1}$ or $\mathcal{Q}_{D_2,2}$ after
$\mathcal{T}_{D_2}$, if $D_2\le k-2$, or with $\mathcal{N}_{D_2+1,1}$ or $\mathcal{N}_{D_2+1,2}$ after
$\mathcal{T}_{D_2}$, if $D_2+1\le k-2$. Finally, the chains $(1,R_{J(b)}(t)],\mathcal{M}_D$ with $3\le D\le\min\{8,k-1\}$,
and $(1,R_{J(b)}(t)],\mathcal{N}_{D,\iota}$ with $3\le D\le\min\{8,k-2\}$ and $\iota\in\{1,2\}$.
For $0<t\le b$ let $\hat\theta_b(t)$ be the largest of the numbers $\hat\theta(t)$ of Lemma~\ref{lem:Achain}(iv) that
belong to these chains. Then
$\theta_k\ge\hat\theta_b$ on $(0,b]$, and $t\mapsto t/(1-\hat\theta_b(t)/k)$ is nondecreasing there, as the largest
of finitely many nondecreasing functions.

The starting point $c_0$ is a floating point number below $\tau^\circ$, within two units in the last place. Suppose
that $c=c_{j-1}$ has been found, and let $b$ be the least point of division with $b>2c$. By
Lemma~\ref{lem:Achain}(v), applied to each of the chains, we have
\[
\frac{v}{1-\theta_k(2v)/k}\ge\frac{c}{1-\hat\theta_b(2c)/k}\qquad(c\le v\le\tfrac12b).
\]
If the right hand side exceeds $\frac12b$, the range of $v$ is continued beyond $\frac12b$ by means of the next
point of division $b'$, whose chains are used with their values at $b$: in the same way, we have
\[
\frac{v}{1-\theta_k(2v)/k}\ge\frac{\frac12b}{1-\hat\theta_{b'}(b)/k}\qquad(\tfrac12b\le v\le\tfrac12b');
\]
and so on, if necessary. The number $c_j$ is a floating point number below the least of the bounds obtained in this
way, so that (R2) holds for $j$. The second bound matters because $\theta_k$ may jump downwards at the points $p_D$
(the function $\theta^\star_\circ$ of \eqref{eq:Atsp} jumps there by $\frac{D-3}{2(3D+1)}$ when $D\ge8$; the limit
function $\theta^\star$ is continuous there for $D\ge8$, but the chains on the two sides of $p_D$ are different): a
step that begins shortly
before $\frac12p_D$ would otherwise end beyond the end points of steps that begin after it. At the points
$2^{-J-1}$ the right end point of $\mathcal{I}_0\cup\dots\cup\mathcal{I}_J$ does not jump, since
$R_J(2^{-J-1})=R_{J-1}(2^{-J-1})$; these points are needed because the chains that are used on a range must be
admissible throughout it. The sequence is continued as long as $c_j<\frac12\zeta^\circ$, that is, as long as $c_j<\frac{13}{120}$
in the first case and $c_j<\frac1{10}$ in the second. Among the indices $n\ge1$ for which
(R3) holds the program takes the one for which its upper bound for $k\,\Psi^\circ(c_n)+2n$ is least. We denote this
upper bound by
\[
\mathcal{Y}^\flat(k)\quad(6\le k\le5000)\qquad\text{and}\qquad\mathcal{Y}^{\mathrm{VW}}(k)\quad(7\le k\le20)
\]
in the first and in the second case, respectively, and put
\begin{gather*}
G^\flat(k):=\lfloor\mathcal{Y}^\flat(k)\rfloor+1,\qquad\ell^\flat(k):=\lfloor\tfrac12\mathcal{Y}^\flat(k)\rfloor+1,\\
G^{\mathrm{VW}}(k):=\lfloor\mathcal{Y}^{\mathrm{VW}}(k)\rfloor+1,\qquad
\ell^{\mathrm{VW}}(k):=\lfloor\tfrac12\mathcal{Y}^{\mathrm{VW}}(k)\rfloor+1 .
\end{gather*}
In the second case the numbers $\Psi_k^{\mathrm{VW}}(c_j)$ are computed exactly, as fractions, the points $c_j$
being floating point numbers. In the first case the logarithms in (R3) and in $\Psi(c_n)$ are evaluated with
directed rounding, and both are certified a second time in decimal arithmetic with $40$ digits; see
\S\ref{ss:Averif}.

\begin{proposition}\label{prop:Arec}
\textup{(i)} Let $6\le k\le5000$. Then $G(k)\le G^\flat(k)$. If $k$ is not a power of $2$, then
$G^+(k)\le\ell^\flat(k)$. The conclusions of Theorem~\textup{\ref{thm:mvexplicit}} hold for every real number
$s_1>\mathcal{Y}^\flat(k)$.

\textup{(ii)} Let $6\le k\le5000$. Then $G^\flat(k)<C_0^\star k-0.46\sqrt k$ and
$\mathcal{Y}^\flat(k)<C_0^\star k-0.59\sqrt k$. Moreover $G^\flat(k)<C_0^\star k-\sqrt k$ if $k\ge639$, and
$\mathcal{Y}^\flat(k)<C_0^\star k-\sqrt k$ if $k\ge471$.

\textup{(iii)} Let $6\le k\le5000$. Then $\ell^\flat(k)<\frac12C_0^\star k-0.16\sqrt k$, and
$\ell^\flat(k)<\frac12C_0^\star k-\frac12\sqrt k$ if $k\ge873$.
\end{proposition}
\begin{proof}
(i) By construction there is a sequence that satisfies (R1)--(R3) for $(\Psi,\tau_k)$ and has
$k\,\Psi(c_n)+2n\le\mathcal{Y}^\flat(k)$. So the assertions follow from Theorem~\ref{thm:Arec}, since
$2\ell^\flat(k)>\mathcal{Y}^\flat(k)$.

(ii), (iii) We have computed $\mathcal{Y}^\flat(k)$ for each $k$. The assertions are inequalities between
rational numbers and rigorous bounds for $C_0^\star$, and they were checked, in exact arithmetic, for each $k$ in
the ranges stated; the three inequalities with $-\sqrt k$ and $-\frac12\sqrt k$ fail for $k=638$, $470$ and $872$,
respectively, in the order in which they are stated. The largest values of $(G^\flat(k)-C_0^\star k)/\sqrt k$, of
$(\mathcal{Y}^\flat(k)-C_0^\star k)/\sqrt k$ and of $(\ell^\flat(k)-\frac12C_0^\star k)/\sqrt k$ are $-0.4660\ldots$,
$-0.5942\ldots$ and $-0.1668\ldots$, all attained at $k=57$, where $G^\flat(57)=351$ and $\ell^\flat(57)=176$; the
largest value of $G^\flat(k)/k$ is $\frac{30921}{4985}=6.2028\ldots$, attained at $k=4985$, where
$G^\flat(k)=30921$.
\end{proof}

\begin{table}[ht]
\caption{The numbers $\mathcal{Y}^\flat(k)$, $G^\flat(k)$ and $\ell^\flat(k)$ of Proposition~\ref{prop:Arec}, with
the number $n$ of steps of the sequence that is used: one has $G(k)\le G^\flat(k)$, and $G^+(k)\le\ell^\flat(k)$
when $k$ is not a power of $2$. The last column contains the bound for $G(k)$ known before: that of
\eqref{eq:BW} for $k\le36$, and that of Table~\ref{tab:values} for $k\ge37$.}\label{tab:Arec}
\begin{tabular}{@{}rrcrrr@{\hspace{2em}}rrcrrr@{}}
\toprule
$k$ & $n$ & $\mathcal{Y}^\flat(k)$ & $G^\flat$ & $\ell^\flat$ & before & $k$ & $n$ &
$\mathcal{Y}^\flat(k)$ & $G^\flat$ & $\ell^\flat$ & before\\
\midrule
21 & 17 & 121.6761 & 122 & 61 & 153 & 41 & 40 & 248.8133 & 249 & 125 & 297\\
22 & 18 & 128.0010 & 129 & 65 & 161 & 50 & 50 & 306.0160 & 307 & 154 & 353\\
23 & 19 & 134.3320 & 135 & 68 & 169 & 57 & 57 & 350.0322 & 351 & 176 & 405\\
24 & 21 & 140.6089 & 141 & 71 & 178 & 64 & 65 & 393.1624 & 394 & 197 & 456\\
25 & 22 & 146.9290 & 147 & 74 & 186 & 100 & 101 & 614.7822 & 615 & 308 & 680\\
26 & 23 & 153.2301 & 154 & 77 & 194 & 128 & 130 & 787.0870 & 788 & 394 & 854\\
27 & 24 & 159.5223 & 160 & 80 & 203 & 200 & 204 & 1231.2630 & 1232 & 616 & 1306\\
28 & 25 & 165.7901 & 166 & 83 & 211 & 256 & 262 & 1577.3910 & 1578 & 789 & 1662\\
29 & 26 & 172.1266 & 173 & 87 & 220 & 470 & 485 & 2901.5824 & 2902 & 1451 & 3024\\
30 & 27 & 178.4739 & 179 & 90 & 229 & 471 & 486 & 2907.6987 & 2908 & 1454 & 3030\\
31 & 28 & 184.8712 & 185 & 93 & 237 & 500 & 516 & 3087.3875 & 3088 & 1544 & 3215\\
32 & 29 & 191.2973 & 192 & 96 & 246 & 638 & 659 & 3942.0152 & 3943 & 1972 & 4091\\
33 & 31 & 197.6174 & 198 & 99 & 254 & 639 & 660 & 3948.1574 & 3949 & 1975 & 4098\\
34 & 32 & 204.0533 & 205 & 103 & 263 & 872 & 902 & 5392.0269 & 5393 & 2697 & 5577\\
35 & 33 & 210.5121 & 211 & 106 & 272 & 873 & 903 & 5398.2360 & 5399 & 2700 & 5583\\
36 & 34 & 216.9282 & 217 & 109 & 281 & 1000 & 1036 & 6185.5549 & 6186 & 3093 & 6389\\
37 & 35 & 223.3367 & 224 & 112 & 273 & 2000 & 2078 & 12388.2484 & 12389 & 6195 & 12725\\
38 & 36 & 229.7112 & 230 & 115 & 279 & 3000 & 3122 & 18594.7947 & 18595 & 9298 & 19056\\
39 & 37 & 236.1359 & 237 & 119 & 285 & 4985 & 5197 & 30920.0283 & 30921 & 15461 & 31614\\
40 & 39 & 242.4291 & 243 & 122 & 291 & 5000 & 5213 & 31013.1898 & 31014 & 15507 & 31709\\
\bottomrule
\end{tabular}
\end{table}

For example, one has $G(21)\le122$, $G(37)\le224$, $G(50)\le307$, $G(100)\le615$, $G(1000)\le6186$ and $G(5000)\le31014$
(Table~\ref{tab:Arec}), and $\ell^\flat(k)=112$, $154$, $308$ and $3093$ for $k=37$, $50$, $100$ and $1000$. For
$21\le k\le36$ the numbers $G^\flat(k)$ are smaller than the bounds of \eqref{eq:BW} by $31$ to $64$, and the largest
value of $G^\flat(k)/k$ in this range is $\frac{205}{34}=6.0294\ldots$, for $k=34$. For $k=6$ one has
$\mathcal{Y}^\flat(6)=31.2470\ldots$, so that $G^\flat(6)=32$ and $\ell^\flat(6)=16$ (see
Remark~\ref{rem:Asmallk}). For $37\le k\le5000$ the number $n$ of steps lies between $0.94\,k$ and $1.05\,k$, and the
end points $c_n$ lie between $0.1036$ and $\frac{13}{120}$; for $6\le k\le36$ they lie between $0.0730$ and $0.1083$. There is
no subdivision on which the result depends, and the effect of the rounding on $\mathcal{Y}^\flat(k)$ is of the
order of $10^{-8}$ at most; so the integers $G^\flat(k)$ are those that the chains give. In a few cases
$\mathcal{Y}^\flat(k)$ lies just below an integer, or just above one: for $37\le k\le5000$ its fractional part
exceeds $0.999$ for three values of $k$, the largest being $0.99989\ldots$ for $k=917$, and it is smaller than $0.001$
for five values of $k$, the smallest being $0.00024\ldots$ for $k=3227$; for $6\le k\le36$ the numbers
$\mathcal{Y}^\flat(k)$ lie below the next integer by at least $0.048$. We have not carried the recursion beyond $k=5000$; for larger $k$ the bounds of
this appendix rest on Theorem~\ref{thm:Aexplicit} and Proposition~\ref{prop:Alarge}.

\begin{proposition}\label{prop:Arecsmall}
For $7\le k\le20$ one has $G(k)\le G^{\mathrm{VW}}(k)$, where the numbers $G^{\mathrm{VW}}(k)$ are those of
Table~\textup{\ref{tab:Arecsmall}}; that is,
\begin{gather*}
G(7)\le33,\quad G(8)\le39,\quad G(9)\le45,\quad G(10)\le51,\quad G(11)\le57,\\
G(12)\le63,\quad G(13)\le70,\quad G(14)\le76,\quad G(15)\le82,\quad G(16)\le88,\\
G(17)\le95,\quad G(18)\le101,\quad G(19)\le107,\quad G(20)\le113 .
\end{gather*}
Moreover, the conclusions of Theorem~\textup{\ref{thm:almostexplicit}} hold for every integer
$\ell\ge\ell^{\mathrm{VW}}(k)$, and those of Theorem~\textup{\ref{thm:mvexplicit}} for every real number
$s_1>\mathcal{Y}^{\mathrm{VW}}(k)$. In particular $G^+(k)\le\ell^{\mathrm{VW}}(k)$ when $k\ne8,16$; the numbers
$\ell^{\mathrm{VW}}(k)$ are shown in Table~\textup{\ref{tab:Arecsmall}}.
\end{proposition}
\begin{proof}
This is Theorem~\ref{thm:Arec} in the second case. The program verifies (V1)--(V3) and (R3) exactly; it
confirms (R1); the points $c_j$ are constructed in such a way that (R2) holds; and the numbers
$\mathcal{Y}^{\mathrm{VW}}(k)$ exceed $4.19\,k$. Finally $2\ell^{\mathrm{VW}}(k)>\mathcal{Y}^{\mathrm{VW}}(k)$.
\end{proof}

\begin{table}[ht]
\caption{The bounds $G(k)\le G^{\mathrm{VW}}(k)$ and $G^+(k)\le\ell^{\mathrm{VW}}(k)$ of
Proposition~\ref{prop:Arecsmall}, with the number $T_k$ of \S\ref{ss:Apot}, the number $n$ of steps and the end
point $c_n$ of the sequence that is used; for $k=8$ and $k=16$ the numbers $\ell^{\mathrm{VW}}(k)$ are admissible in
Theorem~\ref{thm:almostexplicit}(ii). The columns headed `before' contain the bounds known before: for $G(k)$
those of \cite[Theorem~1.1]{Woo2016} for $k\le13$ and of \cite[Theorem~1.3]{BW2023} for $k\ge14$, and for $G^+(k)$
those of \cite[Theorem~9.1]{BW2023}, with the number of \cite[Theorem~9.2]{BW2023} for $k=16$; for $k=8$, where
$G^+(8)=32$, there is no entry. The bounds of \cite{Dav2026} are compared after Theorem~\ref{thm:Aall} and
Theorem~\ref{thm:Aalmost}.}\label{tab:Arecsmall}
\begin{tabular}{@{}rcrccrrrr@{}}
\toprule
$k$ & $T_k$ & $n$ & $c_n$ & $\mathcal{Y}^{\mathrm{VW}}(k)$ & $G^{\mathrm{VW}}(k)$ & before &
$\ell^{\mathrm{VW}}(k)$ & before\\
\midrule
7 & 48.47 & 2 & 0.0695 & 32.1041 & 33 & 31 & 17 & 22\\
8 & 58.01 & 3 & 0.0796 & 38.1574 & 39 & 39 & 20 & --\\
9 & 67.51 & 4 & 0.0844 & 44.3605 & 45 & 47 & 23 & 29\\
10 & 76.95 & 5 & 0.0886 & 50.5027 & 51 & 55 & 26 & 33\\
11 & 86.40 & 6 & 0.0906 & 56.6732 & 57 & 63 & 29 & 37\\
12 & 95.66 & 7 & 0.0922 & 62.9089 & 63 & 72 & 32 & 41\\
13 & 104.95 & 8 & 0.0930 & 69.1032 & 70 & 81 & 35 & 44\\
14 & 114.19 & 9 & 0.0941 & 75.2936 & 76 & 89 & 38 & 45\\
15 & 123.40 & 10 & 0.0944 & 81.5382 & 82 & 97 & 41 & 49\\
16 & 132.60 & 11 & 0.0946 & 87.8039 & 88 & 105 & 44 & 53\\
17 & 141.78 & 12 & 0.0949 & 94.0387 & 95 & 113 & 48 & 57\\
18 & 150.95 & 13 & 0.0950 & 100.2900 & 101 & 121 & 51 & 61\\
19 & 160.07 & 14 & 0.0949 & 106.6127 & 107 & 129 & 54 & 65\\
20 & 169.18 & 15 & 0.0948 & 112.8939 & 113 & 137 & 57 & 69\\
\bottomrule
\end{tabular}
\end{table}

The tables of \cite{VW2000} enter in two places: through the function $\Psi_k^{\mathrm{VW}}$, which is smaller than
$\Psi$ in the range that matters, and through the exponent $\tau_k^{\mathrm{VW}}$, which is larger than $\tau_k$;
the first of the two is the more important one. The numbers $\mathcal{Y}^{\mathrm{VW}}(k)$ lie below the next
integer by at least $0.09$. For $k=17$ the number $\mathcal{Y}^{\mathrm{VW}}(17)=94.0387\ldots$ exceeds $94$ only
slightly, so that the bound $G(17)\le94$ is missed narrowly. Without the tables, that is, in the first case, the
recursion gives $G^\flat(k)=37$, $42$, $48$, $54$, $60$, $67$, $73$, $79$, $85$, $91$, $97$, $104$, $110$ and $116$
for $7\le k\le20$, which is larger by $2$ to $4$, and the numbers $\ell^\flat(k)$ are larger than
$\ell^{\mathrm{VW}}(k)$ by $1$ or $2$.

\subsection{Fractional parts}\label{ss:Afrac}
Theorem~\ref{thm:Afrac} rests on Theorem~\ref{thm:Aexplicit}(iii), and not on the recursion of \S\ref{ss:Arec}. The
reason is that the proof of Theorem~\ref{thm:fracexplicit} uses the potential through Corollary~\ref{cor:moment},
with numbers $r=2s_0$ that are smaller than $k\,\mathcal{G}(\tau_k)$: it requires an upper bound for
$k\,z\,\mathcal{G}(z)-r\,z$ for all $z\in(0,1]$, and thus bounds for the potential at all points, whereas
Theorem~\ref{thm:Arec} controls it along a single sequence of steps. For the potential of
Theorem~\ref{thm:Aexplicit} these bounds are supplied by Lemma~\ref{lem:pot}(iv). The recursive potential could be
bounded at all points by means of several sequences; one would expect to gain a few units in $2s_0$, as for
$G(k)$, and we have not carried this out.

\emph{The numbers $B^\natural(k)$ and $\Theta^\natural(k)$.} Let $k\ge37$. We bound $\mathcal{Y}_k(\Theta)$ from
above, for a suitable $\Theta$, by means of the chains that are described at the beginning of \S\ref{ss:Anum}; for
$k\ge37$ one has $D_k=\lceil1.45\sqrt k\rceil+7$. Recall that each of these chains, used with a point of division
$b$, has $\hat\theta\le\theta_k$ on $(0,b]$, and that $\hat\theta$ is concave there. Let $0<t'<t''\le b$, and suppose
that $\hat\theta(t'')>1$. The linear function $c-c't$ that agrees with $\hat\theta$ at $t'$ and $t''$ is a positive
minorant of $\hat\theta$, and hence of $\theta_k$, on $[t',t'']$, and
\[
\int_{t'}^{t''}\frac{\mathrm{d}t}{t\,\theta_k(t)}\le\int_{t'}^{t''}\frac{\mathrm{d}t}{t\,(c-c't)}=\frac1c\,
\log\frac{t''\,\hat\theta(t')}{t'\,\hat\theta(t'')} .
\]
The program of \S\ref{ss:numerics} divides $[2\tau_k,2z_k]$ into subintervals $[t',t'']$, and on each of them it uses
one chain in this way, chosen so as to make the right hand side small. The subdivision contains the points of
division of \S\ref{ss:Anum} that lie between $2\tau_k$ and $2z_k$; the range $(\frac1{12},2z_k]$ is divided
further into about $64$ parts, each range between two consecutive numbers $p_D$ into about $32$ parts, and the
remaining range, from $2\tau_k$ to the smallest of these numbers, into about $256$ parts, in geometric progression
in each case (the points $2^{-J-1}$ cut some of these ranges into two, and the parts are distributed in proportion
to the logarithmic lengths). Finally the following numbers are added to the subdivision: the number $\check t_3$
of Lemma~\ref{lem:Alarge} and the number $(7k+408)/(110k+1936)$, which are defined by these formulas for all $k$
(at the latter the chain of the word $AABABABAA$ and the chain $(1,R_2(t)],\mathcal{T}_3$ give the same value when
$k$ is large); the numbers $\frac{17}{190}$, $\frac3{34}$, $\frac3{55}$ and the inner end points of the pieces of
$\theta^\star$ on $(p_{D+1},p_D]$ with $4\le D<D_k$ (Table~\ref{tab:Abands} and \eqref{eq:Atsplarge}), at which the
pieces of $\theta^\star$ meet; the numbers $\frac3{52}$, $\frac9{560}$ and $t_D^{(\iota)}$ with $4\le D<D_k$, where
$\iota=2$ for $D\le6$ and $\iota=1$ for $D\ge7$, at which the pieces of $\theta^\star_\circ$ meet (see \eqref{eq:Atsp});
and the numbers $\frac{37}{638}$ and $1/(D^2+2D+2)$ with $4\le D<D_k$, at which they would meet without the numbers
(f) and (g) of Definition~\ref{def:Asaving}. The pieces of $\theta^\star_\circ$ matter at the levels at which the
numbers (g) of the degree in question are not available, and those without (f) and (g) at the levels at which neither
is. Near
these points the best chain changes, for example near $\frac3{52}$ from one that ends with $\mathcal{M}_4$ to one
that ends with $\mathcal{Q}_{3,2}$; there the largest of the functions $\hat\theta$ has a convex corner, which a chord of a
single chain cannot follow. On a subinterval let $b$ be the least point of division that is not smaller than its
right end point; the chains that are considered there are the one without tents with $J'=J(b)$; for each
$D_1\le\min\{8,D(b)\}$ those with $J'=\min\{J(b),J_c(D_1)\}$ and $D_1\le D_2\le D(b)$, once with direct junctions and
once with every junction bridged by an interval $\mathcal{M}_D$, each of them ending with $\mathcal{T}_{D_2}$, with
$\mathcal{M}_{D_2+1}$, or with one of the intervals $\mathcal{Q}_{D_2,1}$, $\mathcal{Q}_{D_2,2}$, $\mathcal{N}_{D_2+1,1}$
and $\mathcal{N}_{D_2+1,2}$ after $\mathcal{T}_{D_2}$; the chains $(1,R_{J(b)}(t)],\mathcal{M}_D$ and
$(1,R_{J(b)}(t)],\mathcal{N}_{D,\iota}$ with $3\le D\le8$; and the chains of
\S\ref{ss:Anum} that contain an interval $\mathcal{P}_{w,\nu}$, with direct junctions only and without intervals
$\mathcal{M}_D$. On the first subinterval, which begins at $2\tau_k$, the program computes, with all the chains
of \S\ref{ss:Anum} that belong to $b$, a lower bound $\Theta^\natural(k)$ for $\hat\theta_b(t^+)$, where $t^+$ is the
floating point number next to $2\tau_k$ from above.
Then $\Theta^\natural(k)\le\theta_k(2\tau_k)=\Theta_k$. The chords are formed with the numbers
$\min\{\Theta^\natural(k),\tilde\theta(t)\}$ in place of $\tilde\theta(t)$; as the minimum of two concave functions is
concave, they are minorants of $\min\{\Theta^\natural(k),\theta_k\}$, and the program obtains an upper bound
$B^\natural(k)-\frac1k$ for
\[
\Psi(z_k)+2\int_{2\tau_k}^{2z_k}\frac{\mathrm{d}t}{t\,\min\{\Theta^\natural(k),\theta_k(t)\}}-\frac1k\log\frac{z_k}{\tau_k}=
\frac1k\,\mathcal{Y}_k\bigl(\Theta^\natural(k)\bigr).
\]
Therefore
\begin{equation}\label{eq:Anat}
\tfrac94\le\Theta^\natural(k)\le\Theta_k\qquad\text{and}\qquad\mathcal{Y}_k\bigl(\Theta^\natural(k)\bigr)\le
\mathcal{Y}^\natural(k):=k\,B^\natural(k)-1\qquad(37\le k\le5000);
\end{equation}
the inequality $\Theta^\natural(k)\ge\frac94$ is seen from the values computed, the smallest of which is
$\Theta^\natural(37)=6.4791\ldots$. Any subdivision and any choice of chains give valid bounds. When the fractional
part of $k\,B^\natural(k)$ is smaller than $0.01$, which happens for $53$ values of $k$, the computation is repeated
with a subdivision eight times as fine, and $B^\natural(k)$ denotes the smaller of the two numbers obtained. The
same construction applies to every $k\ge37$, and \eqref{eq:Anat} holds for the larger values of $k$ in
Table~\ref{tab:Afrac} as well. The computations are carried out with directed rounding, with an allowance of four
units in the last place for the logarithm of the computer's library. For $37\le k\le5000$ the logarithms at the
arguments that occur are verified in \S\ref{ss:Averif}, so that the numbers obtained are rigorous bounds; for the
larger values of $k$ in Table~\ref{tab:Afrac} they are rigorous under the hypothesis that the library logarithm is
accurate to that extent.

\emph{The exponents.} Let $\chi_0=1+\log2$, as in \S\ref{ss:frac}. For $37\le k\le5000$ let $\Theta:=\Theta^\natural(k)$
and $\Theta':=\Theta/(1-\Theta/(2k))$, as in Theorem~\ref{thm:Aexplicit}(iii), so that $k/\Theta'=k/\Theta-\frac12$,
and put
\[
b^\natural(k):=\frac{4}{9.027901\,\Theta'},\qquad
E^\natural(k):=2s_0^\natural(k)+\bigl(1+b^\natural(k)\bigr)\cdot4.5139505\,k ,
\]
so that $E^\natural(k)=2s_0^\natural(k)+4.5139505\,k+2k/\Theta'$. Here $s_0^\natural(k)$ is a natural number
$s_0\ge\frac52k$ with $2s_0>\mathcal{Y}^\natural(k)-2\chi_0\,k/\Theta'$, namely the least integer that exceeds one half
of the upper bound that the program computes for the right hand side; in all cases this integer exceeds $\frac52k$.
Note that $9.027901\,\Theta'\,b^\natural(k)/2$ equals $2$. So by \eqref{eq:Anat} and
Theorem~\ref{thm:Aexplicit}(iii), applied with $\Theta=\Theta^\natural(k)$ and $b=b^\natural(k)$, the bound
\eqref{eq:fracE} holds for every real number $\rho<1/E^\natural(k)$.

\begin{proposition}\label{prop:Afrac}
\textup{(i)} Let $37\le k\le5000$. Then one has $E^\natural(k)<10.7336\,k-1.51\sqrt k$, $E^\natural(k)<10.8\,k$ and
$E^\natural(k)<k(\log k+8.02113)-44$. Moreover $E^\natural(k)<10.7336\,k-1.97\sqrt k$ for $k\ge699$.

\textup{(ii)} Let $k\ge5000$, and let $\Theta$ be as in Lemma~\textup{\ref{lem:Alarge}}. Put
$\Theta':=\Theta/(1-\Theta/(2k))$ and $b:=4/(9.027901\,\Theta')$, and let $s_0$ be the least integer
$s_0\ge\frac52k$ with $2s_0>\mathcal{Y}_k(\Theta)-2\chi_0\,k/\Theta'$. Then
\[
2s_0+(1+b)\cdot4.5139505\,k<10.7336\,k-2.37\sqrt k+\tfrac73\log k+8.2 .
\]
\end{proposition}
\begin{proof}
(i) We have evaluated an upper bound for $E^\natural(k)$ for each of these $k$ from the numbers $B^\natural(k)$ and
$\Theta^\natural(k)$, and the inequalities were checked for these bounds. In all cases $s_0^\natural(k)>\frac52k$, as
stated above. The largest value of $(E^\natural(k)-10.7336\,k)/\sqrt k$ is $-1.5105\ldots$, attained at $k=85$; one
has $E^\natural(k)<10.7336\,k-1.97\sqrt k$ for $699\le k\le5000$, whereas the computed value of $E^\natural(698)$ exceeds
$10.7336\cdot698-1.97\sqrt{698}$. The largest value of $E^\natural(k)/k$ is $10.7032\ldots$, at $k=4982$, and
$k(\log k+8.02113)-E^\natural(k)>44.9$ for all $k$.

(ii) Write $n:=D_\star$. Then $\Theta=n/(1+n/k)$, so that $k/\Theta=k/n+1$ and $k/\Theta'=k/n+\frac12$. In the
proof of Proposition~\ref{prop:Alarge} we saw that $n\ge67$, that $k/n<n+8+\frac{39}n$, and that
$\sqrt k-4.164<n<\sqrt k-3$. Hence
\[
\sqrt k+3.5<\frac k{\Theta'}<\frac k\Theta<\sqrt k+6.59 ,
\]
the first inequality because $k/n>k/(\sqrt k-3)>\sqrt k+3$. As $b\cdot4.5139505\,k=2k/\Theta'$, the number on the
left of the assertion is $2s_0+4.5139505\,k+2k/\Theta'$. If $2s_0\le5k+1$, it is at most $9.52\,k+2\sqrt k+15$, which
is smaller than the right hand side of the assertion, as $1.2\,k>4.37\sqrt k+7$. Otherwise
\[
2s_0\le\mathcal{Y}_k(\Theta)+2-2\chi_0\,\frac k{\Theta'} .
\]
By Proposition~\ref{prop:Alarge}, and as $C_0^\star+4.5139505<10.7336$ and $\chi_0-1=\log2$, it follows that
\[
2s_0+4.5139505\,k+\frac{2k}{\Theta'}<10.7336\,k-c_\star\sqrt k+\tfrac73\log k+13-2\log2\cdot\frac k{\Theta'} .
\]
Finally one has $2\log2\cdot k/\Theta'>1.3862(\sqrt k+3.5)>1.3862\sqrt k+4.85$, while $c_\star+1.3862>2.37$ and $13-4.85<8.2$.
This proves (ii).
\end{proof}

\begin{table}[ht]
\caption{The number $E^\natural(k)$ of \S\ref{ss:Afrac}: one has $\min_{n\le N}\|\alpha n^k\|<N^{-\rho}$ for
$\rho<1/E^\natural(k)$ and large $N$. The last column contains the number $E^\sharp(k)$ of Table~\ref{tab:frac}.
For $k>5000$ the numbers are defined and computed in the same way as for $k\le5000$, with directed rounding, and
\eqref{eq:fracE} holds for $\rho<1/E^\natural(k)$ in these cases as well.}\label{tab:Afrac}
\begin{tabular}{@{}rrcrrr@{}}
\toprule
$k$ & $\Theta^\natural(k)$ & $b^\natural(k)$ & $2s_0^\natural(k)$ & $E^\natural(k)$ & $E^\sharp(k)$\\
\midrule
37 & 6.479 & 0.0624 & 208 & 385.44 & 419.02\\
46 & 6.777 & 0.0606 & 262 & 482.22 & 513.64\\
50 & 6.875 & 0.0600 & 286 & 525.24 & 555.70\\
100 & 10.560 & 0.0397 & 588 & 1057.33 & 1103.40\\
200 & 15.614 & 0.0273 & 1194 & 2121.41 & 2180.79\\
500 & 26.006 & 0.0166 & 3028 & 5322.43 & 5435.31\\
1000 & 37.615 & 0.0116 & 6102 & 10668.12 & 10850.81\\
2000 & 54.460 & 0.0080 & 12272 & 21372.35 & 21681.83\\
5000 & 87.573 & 0.0050 & 30826 & 53508.94 & 54167.39\\
$10^4$ & 125.397 & 0.0035 & 61810 & 107108.00 & 108306.22\\
$10^5$ & 401.897 & 0.0011 & 620710 & 1072601.69 & 1082770.24\\
$10^6$ & 1276.717 & 0.0003 & 6215630 & 10731146.02 & 10827267.17\\
\bottomrule
\end{tabular}
\end{table}

The exponent of \cite{BW2025} is $1/(k(\log k+8.02113))$. By Proposition~\ref{prop:Afrac}(i) it is smaller than
$1/E^\natural(k)$ for $37\le k\le5000$, and for $k>5000$ it is smaller than $1/(10.7336\,k)$. The remarks on the
limit $k\to\infty$ at the end of \S\ref{ss:weyl} apply with $C_0^\star$ in place of $C_0$. Indeed, let $\Theta$ be as
in Lemma~\ref{lem:Alarge} and $b_0=1/\log k$. The proof of Proposition~\ref{prop:Alarge} shows that, in the limit
$\delta_0,\varepsilon_2\to0$, one has $\mathcal{G}(u_\Theta)\le C_0^\star+O(k^{-1}\log k)$, while
$a_*(b_0)=O(k^{-1/2}\log k)$; so Lemma~\ref{lem:BWthm} applies with $u=2s_0=(C_0^\star+o(1))k$ and $\Delta_u=b_0$. For
instance, the number $\xi_1$ now tends to $1/(1+2C_0^\star/9.027901)=0.4205\ldots$. The conclusions of
\S\ref{ss:decide} remain valid as well. The second condition in \eqref{eq:tcond} becomes
$t/(kb)>2C_0^\star\xi/(1-\xi)$, and this is stronger than the first one exactly when $\xi>0.4205\ldots$; so the
large sieve estimate does not reduce the number of variables. In the proof of Proposition~\ref{prop:exponents}(i)
the inequality $2/\theta^*(2u)<1/(1-u)$ for $u<\frac1{10}$ is replaced by $2/\theta^\star(2u)<1/(1-u)$ for
$u<\frac{41}{382}$ (see the remarks after Lemma~\ref{lem:Alimit}), and $v_c$ by
$v_c^\star=1+\log\frac{341}{41}-\frac{41}{341}=2.9980\ldots$. In part~(ii) the bound $v^{-2}\le(v_c^\star)^{-2}$ alone
no longer suffices, but the exponents for $v_c^\star\le v\le v_c$ are at least $0.109$ (\S\ref{ss:Bmeaning}(h)), so
that the largest value of $(1-2d)/v^2$ is again $1/9.026725\ldots$, and the leading constant is not affected by the
exponent $\tau_k$. The numerical values quoted in
\S\ref{ss:decide} refer to $C_0$ and change accordingly. The exponents that belong to $C_0^\star$ are tabulated in
\S\ref{s:appB}.

\subsection{Proofs of the theorems}\label{ss:Aproofs}
\begin{proof}[Proof of Theorems~\ref{thm:Amain} and~\ref{thm:Aall}]
For $6\le k\le5000$ we have $G(k)\le G^\flat(k)$, by Proposition~\ref{prop:Arec}(i). Part~(ii) of that proposition shows that $G^\flat(k)$ is smaller than $C_0^\star k-0.46\sqrt k$, and smaller than $C_0^\star k-\sqrt k$ when
$k\ge639$. Let $k\ge5000$. By Proposition~\ref{prop:Alarge}, we have
\[
G(k)\le C_0^\star k-0.9856\sqrt k+\tfrac73\log k+12 .
\]
Now $0.5256\sqrt k>\frac73\log k+12$, since this holds for $k=5000$ and $0.5256\sqrt k-\frac73\log k$ increases
with $k$. Hence
$G(k)<C_0^\star k-0.46\sqrt k$. This proves Theorem~\ref{thm:Amain}, and Theorem~\ref{thm:Aall} for $k\ge6$; recall
that $C_0^\star<6.219628$. Finally, for $k\le5$ the bound \eqref{eq:BW} gives
$G(k)\le\lceil k(\log k+4.20032)\rceil\le6k$, and $6k<C_0^\star k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Aalmost}]
(i) For $6\le k\le5000$ this is Proposition~\ref{prop:Arec}(i) and~(iii). Let $k\ge5000$, let $\Theta$ be as in
Lemma~\ref{lem:Alarge}, and $\ell:=\lfloor\frac12\mathcal{Y}_k(\Theta)\rfloor+1$. By Theorem~\ref{thm:Aexplicit}(ii)
and Theorem~\ref{thm:almostexplicit}(i), we have $G^+(k)\le\ell$ when $k$ is not a power of $2$, and by
Proposition~\ref{prop:Alarge}
\[
\ell\le\tfrac12\mathcal{Y}_k(\Theta)+1<\tfrac12C_0^\star k-0.4928\sqrt k+\tfrac76\log k+7<\tfrac12C_0^\star k-0.16\sqrt k ;
\]
the last step holds because $0.3328\sqrt k>\frac76\log k+7$ for $k\ge5000$.

(ii) For $7\le k\le20$ this is Proposition~\ref{prop:Arecsmall}, and for $21\le k\le36$ it is
Proposition~\ref{prop:Arec}(i).
\end{proof}
The numbers $197$, $394$, \dots, $12700$ that were mentioned after Theorem~\ref{thm:Aalmost} are the values of
the numbers $\ell^\flat(k)$ of \S\ref{ss:Anum} for $k=64$, $128$, \dots, $4096$, and the numbers $20$, $44$ and $96$
there are $\ell^{\mathrm{VW}}(8)$, $\ell^{\mathrm{VW}}(16)$ and $\ell^\flat(32)$; by Theorem~\ref{thm:Arec}(ii) and
Proposition~\ref{prop:Arecsmall} they are admissible in Theorem~\ref{thm:almostexplicit}(ii). For $k=37$, $50$, $100$
and $1000$ one finds $\ell^\flat(k)=112$, $154$, $308$ and $3093$, so that $G^+(37)\le112$, $G^+(50)\le154$,
$G^+(100)\le308$ and $G^+(1000)\le3093$; the bounds
recorded after Theorem~\ref{thm:almost} are $137$, $177$, $340$ and $3195$.

\begin{proof}[Proof of Theorem~\ref{thm:Amv}]
Let $6\le k\le5000$. By Proposition~\ref{prop:Arec}(i), the conclusions of Theorem~\ref{thm:mvexplicit}
hold for every real number $s_1>\mathcal{Y}^\flat(k)$, and by part~(ii) of that proposition
$\mathcal{Y}^\flat(k)$ is smaller than $C_0^\star k-0.59\sqrt k$, and smaller than $C_0^\star k-\sqrt k$ when
$k\ge471$. Let $k\ge5000$. By Theorem~\ref{thm:Aexplicit}(ii), the conclusions of Theorem~\ref{thm:mvexplicit} hold
for every real number $s_1>\mathcal{Y}_k(\Theta)$ with $\frac94\le\Theta\le\Theta_k$. We take $\Theta$ as in
Lemma~\ref{lem:Alarge}; then $\mathcal{Y}_k(\Theta)<C_0^\star k-0.54\sqrt k$, by Proposition~\ref{prop:Alarge} and
the inequality $0.4456\sqrt k>\frac73\log k+11$, which holds for $k=5000$, and hence for $k\ge5000$.
Theorem~\ref{thm:mv} is deduced from Theorem~\ref{thm:mvexplicit} at the end of \S\ref{ss:large}, and that
deduction applies without change.
\end{proof}
In the same way one obtains the analogue of Corollary~\ref{cor:mvranges}: the conclusions of
Theorem~\ref{thm:mvexplicit} hold with $s_1=C_0^\star k-0.54\sqrt k$ for $k\ge6$, with $s_1=C_0^\star k-\sqrt k$ for
$471\le k\le5000$, with every $s_1>\mathcal{Y}^{\mathrm{VW}}(k)$ for $7\le k\le20$, and with
$s_1=C_0^\star k-0.9856\sqrt k+\frac73\log k+11$ for $k\ge5000$.

\begin{proof}[Proof of Theorem~\ref{thm:Afrac}]
By Theorem~\ref{thm:Aexplicit}(iii) it suffices to exhibit numbers $\Theta$, $b$ and $s_0$ as in that theorem for
which $2s_0+(1+b)\cdot4.5139505\,k$ is smaller than the reciprocal of the exponent in question. For
$37\le k\le5000$ this is Proposition~\ref{prop:Afrac}(i). For $k\ge5000$ we use Proposition~\ref{prop:Afrac}(ii), in
which $9.027901\,\Theta'\,b/2=2$, and note that $0.40\sqrt k>\frac73\log k+8.2$ for $k\ge5000$, since this holds
for $k=5000$ and $0.40\sqrt k-\frac73\log k$ increases; so
\[
10.7336\,k-2.37\sqrt k+\tfrac73\log k+8.2<10.7336\,k-1.97\sqrt k<10.8\,k .
\]
\end{proof}

\subsection{Remarks}\label{ss:Aremarks}
\begin{remark}[the term of order $\sqrt k$]\label{rem:Asecond}
In Proposition~\ref{prop:Alarge} the largest step $\Theta$ is slightly smaller than $\sqrt k$. Larger steps are
useful, and the chains of \S\ref{ss:Anum} reach them: for the numbers $\Theta^\natural(k)$ and $B^\natural(k)$ of
\S\ref{ss:Afrac} the ratio $\Theta^\natural(k)/\sqrt k$ lies between $0.94$ and $1.25$ for $37\le k\le5000$, and it
is $1.06$, $1.19$ and $1.24$ for $k=100$, $1000$ and $5000$. Accordingly the number
$(k\,B^\natural(k)-C_0^\star k)/\sqrt k$ increases from $-0.70$ at $k=37$ to $-0.25$ at $k=57$, and then decreases,
up to small rises of less than $0.0015$, to $-1.05$ at $k=4999$. For $k<5000$ the seed is $\frac1{10}$, which costs
about $(6.220804-C_0^\star)k=0.00118\,k$ (compare the remarks after Lemma~\ref{lem:Alimit}); at $k=5000$, where the
seed is $\frac{41}{382}$, the number is $-1.13$, and for $k=10^4$, $10^5$ and $10^6$ the same computation gives
$-1.19$, $-1.30$ and $-1.35$.
By Theorem~\ref{thm:Aexplicit}(i) and
\eqref{eq:Anat}, which holds for these $k$ as well, the numbers $\lfloor k\,B^\natural(k)\rfloor$ are upper bounds
for $G(k)$; thus $G(10^4)\le62077$, $G(10^5)\le621551$ and $G(10^6)\le6218281$. These three bounds are
illustrations, which are not used in our theorems; they show that the coefficient $0.9856$ in
Theorem~\ref{thm:Amain} is not the limit of the method. In Proposition~\ref{prop:Alarge} the loss is caused mainly
by the choice of $\Theta$, and only a little by the estimates of Lemma~\ref{lem:Alarge}: at $88$ per cent of the
points $t>1/(D_\star(D_\star+1))$ at which we have compared the two, the lower bound of that lemma agrees with
$\theta_k(t)$, and for $k=5000$ the first bound of Proposition~\ref{prop:Alarge} is $31055.33\ldots$, which exceeds
the value of $\mathcal{Y}_{5000}(\Theta)$ for the same $\Theta$, computed by quadrature, by $1.48$, whereas
$\mathcal{Y}_{5000}(\Theta_{5000})\le\mathcal{Y}^\natural(5000)=31017.15\ldots$. For $\theta>\sqrt k$ the efficient degree in Corollary~\ref{cor:Amv} is no longer the
integer next to $U$, the term $E_1$ takes over, and a heuristic computation suggests that $\sigma_k(\theta)$ is
about $(2-\theta^2/k)\,\theta^{-2}$ for $\sqrt k<\theta<\sqrt{2k}$. If this is so, then $\Theta_k\sim1.28\sqrt k$,
and the bound of Theorem~\ref{thm:Aexplicit} is $C_0^\star k-(c_\infty+o(1))\sqrt k$ with
\[
c_\infty=4-\sqrt2\int_{2/9.027901}^{1}\frac{\sqrt{1+x}}{x}\,\mathrm{d}x=1.3819\ldots .
\]
We have not tried to prove this.
\end{remark}

\begin{remark}[the sources of the improvement]\label{rem:Asources}
Several things have changed in comparison with Theorem~\ref{thm:explicit}: the estimates of
Corollary~\ref{cor:Amv}, of Lemma~\ref{lem:Agreedy}, of Proposition~\ref{prop:Apairs}, of
Corollary~\ref{cor:Amult}, of Corollary~\ref{cor:Acancel} and of Corollary~\ref{cor:Amultc} have been added to the saving function, the rounding
losses are treated differently, the range of the steps is no longer restricted by
Definition~\ref{def:round}, the potential takes the exact length of the steps into account, and, for $k\le5000$, the
recursion of \S\ref{ss:Arec} with its different pruning is used. Corollary~\ref{cor:Amv},
Proposition~\ref{prop:Apairs} and Corollaries~\ref{cor:Amult}, \ref{cor:Acancel} and~\ref{cor:Amultc}, with the change of regime
at $\frac{41}{382}$, account for the constant. The other changes would improve the bounds of \S\ref{s:eval}
even without them. Suppose that Definition~\ref{def:Asaving} is formed with the estimates of \S\ref{s:exp}
alone, that is, with the numbers $\varrho_j(U)-\frac12\vartheta$ of Lemma~\ref{lem:vdc}(ii) in place of (b), and with
Lemma~\ref{lem:mv} in place of (c); Theorem~\ref{thm:Aexplicit} applies to this variant as well. For $k=37$, $100$
and $1000$ the largest steps are then about $4.03$, $8.09$ and $28.00$, and Riemann sums, evaluated with directed
rounding and with the function $\theta_k$ computed by bisection as in Remark~\ref{rem:Acompare}, give the bounds
$246$, $643$ and $6358$, which are the best that Theorem~\ref{thm:Aexplicit}(i) provides in this case;
Table~\ref{tab:values} has $273$, $680$ and $6389$, Theorem~\ref{thm:Aexplicit}(i) with the present saving
function gives $225$, $617$ and $6190$ (Remark~\ref{rem:Acompare}), and the recursion gives $224$,
$615$ and $6186$. Without the numbers in (d) the recursion gives $224$, $618$ and
$6208$; without those in (g) it gives $224$, $615$ and $6187$, the bounds of an earlier version of this
appendix; without those in (f) and (g) it gives $224$, $615$ and $6196$; without those in (e), (f) and (g), and with
the condition $c_n<\frac1{10}$ in place of $c_n<\frac{13}{120}$, it gives $224$, $616$ and $6219$; and if only (b) is
replaced by the numbers $\varrho_j(U)-\frac12\vartheta$, it gives $228$,
$615$ and $6186$ (all computed in double precision, with $\theta_k$ obtained by bisection). So
Proposition~\ref{prop:Apairs} accounts for $0$, $3$ and $22$ of the improvement for these $k$,
Corollary~\ref{cor:Amult} with the change of regime for $0$, $1$ and $23$, Corollary~\ref{cor:Acancel} for $0$, $0$
and $9$, Corollary~\ref{cor:Amultc} for $0$, $0$ and $1$, and Lemma~\ref{lem:Agreedy} for
$4$, $0$ and $0$: for larger $k$ the exponent pairs make the latter redundant. For $k=37$, for example, the largest step in
Proposition~\ref{prop:moderate} is $\Theta^\sharp=\frac{37}{16}$, on account of the condition
$\Theta\le\varpi(\Theta)k$, and the term $W_k(\Theta^\sharp)=1.997$ makes up more than a quarter of the bound;
now $\Theta^\natural(37)=6.48$, and no such term occurs. Thus for small $k$ the improvement that is due to the
saving function is of about the same size as the others taken together, while for large $k$ the saving function is
decisive.
\end{remark}

\begin{remark}[the two potentials compared]\label{rem:Acompare}
For $37\le k\le5000$ the numbers $\mathcal{Y}^\natural(k)$ of \S\ref{ss:Afrac} can be used in
Theorem~\ref{thm:Aexplicit}(i) and~(ii) as well. With $G^\natural(k):=\lfloor k\,B^\natural(k)\rfloor$ and
$\ell^\natural(k):=\lfloor\frac12\mathcal{Y}^\natural(k)\rfloor+1$ they give $G(k)\le G^\natural(k)$, and
$G^+(k)\le\ell^\natural(k)$ when $k$ is not a power of $2$; for
example $G^\natural(k)=225$, $308$, $617$, $6190$ and $31018$ for $k=37$, $50$, $100$, $1000$ and $5000$. The
recursion does better for every $k$ in this range: one has
$1.49<\mathcal{Y}^\natural(k)-\mathcal{Y}^\flat(k)<9.93$, the difference being smallest for $k=45$ and largest for
$k=4974$; the integer $G^\natural(k)-G^\flat(k)$ lies between $1$ and $10$, and $\ell^\natural(k)-\ell^\flat(k)$
between $0$ and $5$. For $k<5000$ a part of the difference comes from the change of regime, which the potential of
Theorem~\ref{thm:Aexplicit} makes at $\frac1{10}$ and the recursion at a point below $\frac{13}{120}$. The difference
is not an effect of the numerical evaluation of $\mathcal{Y}_k$. Indeed, by Lemma~\ref{lem:Achain}(i), the number $\theta_k(t)$ is the largest $\theta\le\frac12k$ for which the intervals of that lemma, formed with $\vartheta=\theta/k$, cover
$(1,\theta]$; so $\theta_k$ can be computed directly from Definition~\ref{def:Asaving}, by bisection and without the
use of chains. In this way one finds that $\Theta^\natural(k)=\Theta_k$, up to rounding errors, for $k=37$, $100$,
$1000$, $3109$, $5000$, $10^4$, $10^5$ and $10^6$. Since $\theta_k$ is nonincreasing, the bisection also gives
lower bounds for $\mathcal{Y}_k(\Theta_k)$, by lower Riemann sums: on a subinterval $[t',t'']$ one has
$\theta_k(t)\le\theta_k(t')<\theta$ for every $\theta$ for which the intervals of Lemma~\ref{lem:Achain} do not cover
$(1,\theta]$ at the level $t'$. Evaluated with directed rounding, such sums show that $\mathcal{Y}_k(\Theta_k)+1$
exceeds $225.84$, $617.79$, $6190.80$ and $31017.89$ for $k=37$, $100$, $1000$ and $5000$, respectively. Hence
$G^\natural(k)=\lfloor\mathcal{Y}_k(\Theta_k)\rfloor+1$ for $k=37$, $100$ and $1000$, so that $G^\natural(k)$ is the
best bound that Theorem~\ref{thm:Aexplicit}(i) can give for them; for $k=5000$ the lower sum lies below
$k\,B^\natural(k)=31018.15\ldots$ by $0.25$, so that $G^\natural(5000)$ exceeds that best bound by at most one.
None of the statements of this remark is used in the proofs.
\end{remark}

\begin{remark}[further refinements]\label{rem:Afurther}
The estimate of Heath-Brown in an appendix to the work of Demeter, Guth and Wang \cite{DGW2020} improves on the
fourth derivative estimate of \cite{HB2017} when the fourth derivative of a sum of length $N$ has a size between
$N^{-2}$ and $N^{-1}$; its proof uses that the cubic Taylor coefficients of all the short sums lie in one short
interval. In Lemma~\ref{lem:Amv} with $D=3$ the corresponding coefficients $\alpha_3(n)=b_1n^{u}/q_3$ are spread over
$\mathbb{T}$, at least when $q_3$ is large, and we have not found a substitute for this step. Words longer than those
of Proposition~\ref{prop:Apairs}, whose proof applies to them with a larger order $N_i$ and a larger bound $p_1$, lower
the limit constant only slowly: with the words of length at most $7$, $10$, $11$ and $12$ (with the same
restrictions) the computation that leads to $C_0^\star$, including the choice of $z_0$, gives $6.22058\ldots$,
$6.21962\ldots$, $6.21957\ldots$ and $6.21954\ldots$, and $61$ and $86$ words occur in the limit function for the last
two lengths.

Along the line of frequencies, Lemmas~\ref{lem:Aseries} and~\ref{lem:Adt} use one or two differencing steps followed
by completion, that is, the exponent pairs $(\frac16,\frac23)$ and $(\frac1{14},\frac{11}{14})$; with one step alone,
in both places, the constant would be $6.2234\ldots$. If all the exponent pairs of Proposition~\ref{prop:Apairs} could
be used along the line in Lemma~\ref{lem:Acancel}, the constant obtained without Corollary~\ref{cor:Amultc} would be
about $6.2215$ in place of $6.2224\ldots$, according to a computation in double precision. In \cite[\S7]{Dav2026b} the
sums $\mathcal{S}$ are restricted to a residue class modulo the prime factors of $m$, so that any available bound for
such sums may be used along the line, with losses of the form $m^{O_D(1)}$; the value $6.219680\ldots$ that is
announced there rests in addition on transforms of Corollaries~\ref{cor:Amv} and~\ref{cor:Amult} by differencing
steps and by Poisson summation \cite[\S\S5, 6]{Dav2026b}, on longer words, and on an iteration of the count of pairs.
In our setting these steps would require exponent pairs along the line with losses as explicit as those of
Proposition~\ref{prop:Apairs}, and a version of Lemma~\ref{lem:Acancel} for a single residue class in which the
diagonal term $1/X$ is not multiplied by a power of $m$; we have not carried them out. In the limit $k\to\infty$ powers
of $m$ do not matter, and the constant is lowered further in Appendix~\ref{s:appLim}.
\end{remark}

\begin{remark}[fifth and sixth powers]\label{rem:Asmallk}
For $k=5$ and $k=6$ the method gives nothing new. The first case of Theorem~\ref{thm:Arec} requires $k\ge6$, because
\cite[Theorem~2.2]{BW2025} is stated for $k\ge6$. For $k=6$ it gives $\mathcal{Y}^\flat(6)=31.2470\ldots$, hence
$G(6)\le32$, which is weaker than $G(6)\le24$ \cite{VW1994}, and $G^+(6)\le16$; the formula of
\cite[Theorem~9.1]{BW2023} gives $18$ for $k=6$, but the estimate $S_{12}(P,R)\ll P^{18+\varepsilon}$ for sixth powers
\cite[(1.1)]{VW1994}, that is, the exponent $\Delta_{12}=0$, is available here, and we have not compared $16$ with what it gives
directly. In the second case one would use the tables of \cite[Appendix]{VW1995} for $k=5$ and $k=6$ (the numbers
$\lambda_s$ for $3\le s\le8$ and $3\le s\le12$, respectively, with $T_5=30.16$ and $T_6=39.21$ formed as in
\S\ref{ss:Apot}). For $k=6$ the last entry gives $\Delta_{12}=0$, so that (V1) fails; for $k=5$ one has in addition
$\Delta_9=0$, by the estimate $S_9(P,R)\ll P^{13+\varepsilon}$ of \cite{VW1995}. With the tabulated numbers the
recursion of \S\ref{ss:Anum} finds no index $n$ for which (R3) holds: the largest decrease of
$k\,\Psi_k^{\mathrm{VW}}$ along a step is $1.17$ for $k=5$ and $1.73$ for $k=6$, while (R3) requires $2$. The program
verifies these tables in the same way as those of \cite{VW2000}.
\end{remark}

\subsection{Numerical verification}\label{ss:Averif}
The program of \S\ref{ss:numerics} contains a part that is devoted to this appendix (Part~14, which takes about
eight hours). Table~\ref{tab:Averif} lists the computations on which the proofs depend; everything else in that
part is a safeguard or reproduces a number that is quoted in a remark.

\begin{table}[ht]
\caption{The computations on which the proofs in this appendix depend.}\label{tab:Averif}
\begin{tabular}{@{}p{0.33\textwidth}p{0.25\textwidth}p{0.34\textwidth}@{}}
\toprule
computation & used in & arithmetic\\
\midrule
\raggedright the data of the words of $\mathcal{W}$, and the comparison in the proof of
Lemma~\ref{lem:Alimit}(ii) & \raggedright
Lemma~\ref{lem:Alimit}, Propositions~\ref{prop:Arec}, \ref{prop:Afrac} & \raggedright exact rational
arithmetic\tabularnewline
\raggedright the pieces of $\theta^\star$ in Table~\ref{tab:Abands}, and the inequalities between rational functions
of $D$ for \eqref{eq:Atsplarge}, in Lemma~\ref{lem:Alarge} and in Proposition~\ref{prop:Alarge}; the conditions of
Lemma~\ref{lem:Alarge} at the end points of the pieces with $D'\le15$ & \raggedright \eqref{eq:Astar},
Lemma~\ref{lem:Alarge}, Proposition~\ref{prop:Alarge} & \raggedright exact rational arithmetic\tabularnewline
\raggedright bounds for $\Lambda^\star$ and $C_0^\star$ & \raggedright Propositions~\ref{prop:Arec}, \ref{prop:Afrac}
& \raggedright directed rounding; confirmed with $30$ decimal digits\tabularnewline
\raggedright the sequences of Theorem~\ref{thm:Arec} in the first case, for $6\le k\le5000$ & \raggedright
Proposition~\ref{prop:Arec} & \raggedright directed rounding; the logarithms confirmed with $40$ decimal
digits\tabularnewline
\raggedright the same in the second case, for $7\le k\le20$, and \textup{(V1)--(V3)} & \raggedright
Proposition~\ref{prop:Arecsmall} & \raggedright directed rounding for the chains, exact rational arithmetic
otherwise\tabularnewline
\raggedright the inequalities of Proposition~\ref{prop:Arec}(ii), (iii) & \raggedright
Theorems~\ref{thm:Amain}--\ref{thm:Amv} & \raggedright exact rational arithmetic\tabularnewline
\raggedright $B^\natural(k)$ and $\Theta^\natural(k)$, $37\le k\le5000$ & \raggedright
Proposition~\ref{prop:Afrac}(i) & \raggedright directed rounding, with an allowance for the library
logarithm that is verified separately\tabularnewline
\raggedright the inequalities of Proposition~\ref{prop:Afrac}(i) & \raggedright Theorem~\ref{thm:Afrac} & \raggedright
exact rational arithmetic\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\emph{Directed rounding.} The computations with chains are carried out in double precision arithmetic. Every
operation whose result enters a bound is followed by a step to the adjacent floating point number in the safe
direction, and the constants in the conditions on the chains are rounded from exact fractions. Under the
IEEE~754 standard, with rounding to nearest, the results of the four basic operations are then rigorous bounds. The
value of a chain is a lower bound for $\theta_k$ only if the choice of $J'$, and of the tents if there are any, is
admissible at the level in question, that is, if $J'\le k-2$ and $2^{J'+1}t\le1$, if the tents are defined at
$t$ and $D_2\le k-1$, if $D_2\le k-2$ when the chain ends with an interval $\mathcal{Q}_{D_2,\iota}$, if
$D_2+1\le k-2$ when it ends with an interval $\mathcal{N}_{D_2+1,\iota}$, and if the
word of a chain of the third kind in Lemma~\ref{lem:Achain}(iii) is admissible for
$k$; these conditions are tested inside the functions that evaluate the chains, and the program stops when one of
them, or another hypothesis of this kind, fails. The conditions $\vartheta\le\vartheta_w$ and
$1+c_w\vartheta\le R_J(t)$ are among the conditions $\vartheta\le a_1-a_2t$ of Lemma~\ref{lem:Achain}(iv), and the
numbers $\kappa_w$, $\lambda_w$, $c_w$ and $\vartheta_w$ enter them as exact fractions, rounded in the safe
direction. The values of the chains are capped at
$\frac12k$. The points $p_D$ are replaced by floating point numbers on the safe side; the points $2^{-J-1}$ are
floating point numbers.

\emph{The constants.} For $\Lambda^\star$ the series in \eqref{eq:Astar} is summed up to $D=10^6$, and the remainder
is bounded by means of the inequalities $2/D^2-13/(3D^3)\le\Lambda_D^\dagger\le2/D^2$; these hold because
$D\le\theta^\star(t)<D+\frac76$ for $p_{D+1}<t\le p_D$, by \eqref{eq:Atsharp}, so that $\Lambda_D^\dagger$ lies
between $\log(1+\frac2D)/(D+\frac76)$ and $\frac1D\log(1+\frac2D)$. The intervals for $\Lambda^\star$ and
$C_0^\star$ that are obtained in double precision arithmetic are confirmed by a second summation, in decimal
arithmetic with $30$ digits, in which the logarithm is correctly rounded and the other operations are rounded in the
safe direction. The inequalities of Proposition~\ref{prop:Arec}(ii) and~(iii) involve $G^\flat(k)$,
$\mathcal{Y}^\flat(k)$ or $\ell^\flat(k)$, the end points of the interval for $C_0^\star$, and $\sqrt k$; they are
decided in exact rational arithmetic.

\emph{The recursion.} For Theorem~\ref{thm:Arec} the values of the chains are rounded downwards, and each number
$c_j$ is obtained by rounding the bound of Lemma~\ref{lem:Achain}(v) downwards and lowering the result by one more
unit in the last place. Up to this point only the four basic operations are used. In the first case the logarithm
enters in two places: in (R3), where it is rounded downwards, and in $\Psi(c_n)$, where it is rounded upwards, the
logarithm of the library being allowed an error of four units in the last place. Both are then verified a second
time, for every $6\le k\le5000$, in decimal arithmetic with $40$ digits and a correctly rounded logarithm, the
floating point numbers $c_{n-1}$, $c_n$ and $\mathcal{Y}^\flat(k)$ being used exactly: the left hand side of (R3)
exceeds $\frac2k$ by at least $10^{-11}$, and $\mathcal{Y}^\flat(k)$ exceeds $k\,\Psi(c_n)+2n$ by at most
$3\cdot10^{-11}$. The first margin is small because for most $k$ the last step ends close to $\frac{41}{382}$, where a
step lowers $\Psi$ by almost exactly $\frac2k$ (see the remarks after Lemma~\ref{lem:Alimit}); the error of the
decimal computation is below $10^{-36}$. Thus Proposition~\ref{prop:Arec} does not depend on the accuracy of the library logarithm. In
the second case the function $\Psi_k^{\mathrm{VW}}$ is evaluated at the floating point numbers $c_j$ exactly, as a
fraction, and (R3), (V1)--(V3) and the numbers $\mathcal{Y}^{\mathrm{VW}}(k)$ are exact.

\emph{The tables of Vaughan and Wooley.} For $7\le k\le20$ the tables of \cite[\S\S9--22]{VW2000} are part of the
program. Each table records, next to $\lambda_s$, the parameter $\phi_1$ of the iteration by which $\lambda_s$ was
obtained, and the two columns are related by
\[
\lambda_s=\lambda_{s-1}(1-\phi_1)+1+(2s-2)\,\phi_1
\]
(compare \cite[(4.10)]{VW2000}). The program contains both columns, and it verifies this relation for each of the
$506$ rows that carry a parameter $\phi_1$ (the entry $\lambda_{20}$ for $k=8$ comes from the process
$\mathrm{D}_s$ and has none); it holds to within $3\cdot10^{-7}$, which is what the $7$ and $8$ decimals of the
entries permit. So an error of transcription in a single entry that exceeds a few units of the seventh decimal would
be detected. In addition the numbers printed below the tables are reproduced; they involve the entries
$\lambda_{k-1}$. The tables of \cite{VW1995} for $k=5$ and $k=6$, which enter Remark~\ref{rem:Asmallk} and, for $k=6$,
\S\ref{s:appL}, are checked in the same way. The option \texttt{--list-appendix} prints the tables as they are used, together with the numbers of
\S\S\ref{ss:Anum} and~\ref{ss:Afrac}; its output is supplied with the program as the file
\texttt{verify\_list\_appendix.log}.

\emph{The numbers $B^\natural(k)$.} In \S\ref{ss:Afrac} the points of division are floating point numbers on the safe
side of the numbers $p_D$, the subdivision covers a range slightly larger than $[2\tau_k,2z_k]$, and
$\Theta^\natural(k)$ is a lower bound for the largest value of a chain at the floating point number next to
$2\tau_k$ from above. The chords involve one logarithm for each subinterval, and here the logarithm of the library
is allowed an error of four units in the last place. The script \texttt{check\_library\_log.py}, which accompanies
the program, reruns this computation for $37\le k\le5000$ with the logarithm recorded, and compares the logarithm at
each argument that occurs (about $46.6$ million arguments, counted once in each call) with the logarithm of the decimal
module of Python, which is correctly rounded, here to $34$ significant digits. The error is below $0.61$ units in the
last place everywhere, and the script reproduces the values of \texttt{verify\_list\_appendix.log}. Hence, under the
IEEE~754 standard, the numbers $B^\natural(k)$ and $\Theta^\natural(k)$ satisfy \eqref{eq:Anat}. The integers $s_0^\natural(k)$ and the bounds for
$E^\natural(k)$ are derived from them with all roundings in the safe direction, and the inequalities of
Proposition~\ref{prop:Afrac}(i) are then decided in exact rational arithmetic. The same applies to the entries of
Table~\ref{tab:Afrac}, to the numbers $G^\natural(k)$ and $\ell^\natural(k)$ and to the lower bounds in
Remark~\ref{rem:Acompare}, and to the bounds in Remarks~\ref{rem:Asecond} and~\ref{rem:Asources} that are obtained
with chains or Riemann sums; for the entries of Table~\ref{tab:Afrac} with $k>5000$ and for these remarks the
logarithms were not verified, and they rest on the hypothesis that the library logarithm is accurate to within four
units in the last place at the arguments that occur. Statements of the form `the largest value of \dots\ is \dots', the fractional parts
quoted in \S\ref{ss:Anum}, and the assertion on $k=698$ in the proof of Proposition~\ref{prop:Afrac} are numerical
observations, made in double precision arithmetic; the proofs use only the inequalities. Finally, the script
\texttt{check\_prop\_a39.py} decides the inequalities of Proposition~\ref{prop:Afrac}(i) once more, from the output of
\texttt{check\_library\_log.py} alone: it takes the values of $E^\natural(k)$ that the verified run prints, rounded to
three decimals, adds $0.0005$ to each of them, and checks the inequalities in exact rational arithmetic, with a lower
bound for $\log k$ from the decimal module; the least margin is $0.0050$, at $k=85$. So
Proposition~\ref{prop:Afrac}(i) does not depend on the machine on which \texttt{verify\_list\_appendix.log} was
produced.

\emph{Safeguards.} For the recursion: the inequalities between the coefficients in the proof of
Lemma~\ref{lem:Achain}(iv) are confirmed for the tents with $D\le3000$; for $D\le1600$ the constants of the program
are compared with the exact fractions that are derived from the end points of Lemma~\ref{lem:Achain}, including
those of the intervals $\mathcal{Q}_{D,\iota}$ and $\mathcal{N}_{D,\iota}$, and so are the
constants of the conditions $l_D\le R_J(t)$ for $J\le40$ and $D\le600$, which are in addition compared with the end
points at random rational points. The chains are compared with $\theta_k$, computed directly from
Definition~\ref{def:Asaving} by bisection (Remark~\ref{rem:Acompare}), at $240$ random points $(k,t)$ with
$6\le k\le5000$. The inequality in (R2) is tested for $126$ single steps, of which $82$ cross a point of division,
by evaluating $v/(1-\theta_k(2v)/k)$ at $201$ points of each step and just beyond each point of division, with
$\theta_k$ computed directly from Definition~\ref{def:Asaving}. The recursion is repeated in plain double
precision, with $\theta_k$ computed in this way and without chains, for $k=6$, $7$, $13$, $21$, $37$, $100$, $577$,
$1000$ and $5000$, and for $7\le k\le20$ with the tables of \cite{VW2000}: it gives the same numbers $n$, and the
same values of $k\,\Psi^\circ(c_n)+2n$ to within $10^{-8}$ for $k\le37$ and in the second case; for $k=100$, $577$,
$1000$ and $5000$ the values given by the chains are larger by at most $2\cdot10^{-3}$, because for some $t$ between
$0.205$ and $0.215$, levels that the last steps of the sequences reach, the chains fall slightly short of
$\theta_k(t)$. And the potential of the proof of
Theorem~\ref{thm:Arec} is computed on a grid of $40\,000$ points for $k=6$, $21$, $37$ and $100$, in the limiting
case $\delta_0=\varepsilon_2=0$: it is nonincreasing, it satisfies (G3) and the bound
$-z\,\mathcal{G}'(z)\le\mathcal{G}(z)-2$ on $(0,\frac15]$, and $k\,\mathcal{G}(c_0)$ agrees with
$\mathcal{Y}^\flat(k)$ to within $0.013$. For \S\ref{ss:Afrac}: the program contains a second implementation in
$40$-digit decimal arithmetic, in which the conditions on a chain are not taken from formulae worked out by hand but
are derived mechanically from the end points in Lemma~\ref{lem:Achain}; for $k=37$, $577$ and $1201$ it agrees with
the computation with directed rounding to within $10^{-9}$ on the same subdivision, and for $k=614$ and $k=1253$ to
within $5\cdot10^{-9}$ on the refined one. For $k\ge5000$: the elementary numerical inequalities in the proofs of
Lemma~\ref{lem:Alarge} and of Propositions~\ref{prop:Alarge} and~\ref{prop:Afrac}(ii) can be checked by hand, and
the program confirms them; in addition the final bounds of these two propositions are compared with the quantities
that they estimate at $55\,019$ values of $k$ between $5000$ and $10^{12}$, where the left hand sides exceed
$C_0^\star k-c_\star\sqrt k+\frac73\log k$ and $10.7336\,k-2.37\sqrt k+\frac73\log k$ by at most $8.61$ and
$3.48$, respectively.

\emph{Further checks, not needed for the proofs.} Lemmas~\ref{lem:Aval} and~\ref{lem:Apairs} are tested by exact
counts: on seven examples of the kind that occurs in the proof of Lemma~\ref{lem:Amv}, and Lemma~\ref{lem:Apairs},
with the intermediate inequalities of its proof, on $200$ random configurations, in which $r_1=1$ and $r_1=r_2$
occur, the integers may be negative, and $\delta_1$ and $\delta_2$ are of several sizes; the largest ratio of a
count to the bound is $0.35$. The last step of the proof of Lemma~\ref{lem:Amv} is confirmed in exact arithmetic for
random values of the quantities involved. The proof of Lemma~\ref{lem:Acancel} is tested on seven configurations
in which $m$ is a prime $p\le23$: the Fourier transforms modulo $A^2$ are computed from the definitions, and the
support of the transform of $\psi_c$, the assertions \eqref{eq:Acancel4}, the bound $|\Omega_p(\ell)|\le p^{\gamma_p}$
for a core prime, and the cancellation in the complete sums along the line of frequencies are confirmed. The bound
of Lemma~\ref{lem:Asaving}(i), without the factor
$X^{\omega+\varepsilon}$, is compared with $60$ explicit sums with $2.4<U<4$; there the saving
$\varsigma^\star(U,\vartheta)$ is positive, at most $0.115$, and comes from Lemma~\ref{lem:Agreedy}, and the largest
ratio of $|\mathcal{S}|$ to $X^{1-\varsigma^\star(U,\vartheta)}$ is $0.052$. This is a consistency check only;
Corollary~\ref{cor:Amv} gives a substantial saving only when $m$ is a small power of $X$, which is out of reach of
direct summation. Lemma~\ref{lem:Alimit} and the value of $C_0^\star$ are compared with
Definition~\ref{def:Asaving}, also on a grid, and the function \eqref{eq:Alimit} is compared with the exact upper
envelope of the lines of (a), (b), (c), (e), (f) and (g) and of the $133$ words, and the continuity and the slopes of
$\theta^\star$ that are used in the remarks after Lemma~\ref{lem:Alimit} are checked exactly; and $\theta_k$, computed directly from Definition~\ref{def:Asaving}, is compared with
the numbers $\Theta^\natural(k)$ and, at $4950$ points, with Lemma~\ref{lem:Alarge}. Finally the numbers in
Tables~\ref{tab:Arec}--\ref{tab:Afrac}, in the comparisons that follow Theorems~\ref{thm:Aall} and~\ref{thm:Aalmost},
in the remark that follows the proof of Theorem~\ref{thm:Aexplicit} and in Remarks~\ref{rem:Asecond}--\ref{rem:Acompare}
and~\ref{rem:Asmallk} are reproduced; the bounds of \cite[Theorem~9.1]{BW2023} that are quoted there are confirmed in
decimal arithmetic. The complete list of the numbers $n$, $c_n$, $\mathcal{Y}^\flat(k)$, $G^\flat(k)$ and
$\ell^\flat(k)$ for $6\le k\le5000$, of the corresponding numbers for $7\le k\le20$, and of the numbers
$\Theta^\natural(k)$, $k\,B^\natural(k)$, $2s_0^\natural(k)$ and $E^\natural(k)$ for $37\le k\le5000$ is printed by
the option \texttt{--list-appendix}.

\subsection{The parts of the constant, and further estimates}\label{s:appD}
This section records how the constant $C_0^\star=6.219627\ldots$ is made up, and how much further estimates for the
sums $\mathcal{S}$ of \S\ref{s:exp} could lower it. For large $k$ such estimates matter only through $C_0^\star$: in
Proposition~\ref{prop:Alarge} the coefficient $c_\star=4-2\log\frac{9.027901}2$ of $\sqrt k$ does not involve
$\theta^\star$, and the remaining terms are of order $\log k$. Nothing in this section is used elsewhere. The
statements of \S\S\ref{ss:Dparts}--\ref{ss:Dvdc} are checked by Part~16 of the program (\S\ref{ss:Dprog}); the values
in \S\ref{ss:Dhypo} rest on estimates that are not proved, and on a computation in double precision that is not part
of the program.

\subsubsection{The parts of the constant}\label{ss:Dparts}
By the remarks after Lemma~\ref{lem:Alimit}, we have
\[
C_0^\star=2+\log\frac{341}{41}+2\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^\star(t)},
\]
and the integral is $\Lambda^\star$. Table~\ref{tab:Dparts} splits $C_0^\star$ according to the range of $t$. For
$D\ge4$ the ranges are unions of the bands $(p_{D+1},p_D]$, where $p_D=1/(D(D+1))$, and $D\le\theta^\star(t)<D+\frac76$
on the band of $D$.

\begin{table}[ht]
\caption{The parts of $C_0^\star$. For a range of $t$ the entry is twice the integral of $1/(t\,\theta^\star(t))$
over that range.}\label{tab:Dparts}
\small
\begin{tabular}{@{}lll@{}}
\toprule
part & what determines it & value\\
\midrule
$2+\log\frac{341}{41}$ & the change of regime at $z_0=\frac{41}{382}$ & $4.118310$\\
$\frac{17}{190}<t\le\frac{41}{191}$ & the words of Table~\ref{tab:Awords} (Proposition~\ref{prop:Apairs}) &
$0.785898$\\
$\frac1{12}<t\le\frac{17}{190}$ & the pieces $\phi_{3,2}^\sharp$ and $6-36t$ & $0.048947$\\
$\frac1{20}<t\le\frac1{12}$ & $D=3$ (Table~\ref{tab:Abands}) & $0.305593$\\
$p_{15}<t\le\frac1{20}$ & $4\le D\le14$ (Table~\ref{tab:Abands}) & $0.697537$\\
$0<t\le p_{15}$ & $D\ge15$ (see \eqref{eq:Atsplarge}) & $0.263342$\\
\midrule
total & & $6.219627$\\
\bottomrule
\end{tabular}
\end{table}

The first entry depends on $\theta^\star$ only through the point $z_0$, at which $\theta^\star(2z_0)=2-2z_0$;
otherwise it comes from the exponents $\mathfrak{d}(t)$ for smooth Weyl sums and from the potential (compare
remark~(2) in \S\ref{s:remarks}). Of the remaining $2\Lambda^\star=2.101317\ldots$, more than half comes from
$t>\frac1{20}$, that is, from the moduli $q=X^U$ with $U<\theta^\star(\frac1{20})=\frac{65}{16}$, and $0.785898$ from the
range of the words alone.

\subsubsection{The bands of large \texorpdfstring{$D$}{D}}\label{ss:Dbands}
For $D\ge4$ the contribution of the band $(p_{D+1},p_D]$ to $\Lambda^\star$ is $\Lambda_D^\dagger$. As stated in the
remarks after Lemma~\ref{lem:Alimit}, it would be $\Lambda_D$ for the tent alone, then $\Lambda_D^\star$ with the prime multipliers (the numbers~(e) of Definition~\ref{def:Asaving}), and $\Lambda_D^\sharp$ with the cancellation in the
count of the pairs in addition (the numbers~(f)). The expansions of the closed forms in powers of $1/D$ give
\begin{equation}\label{eq:Dexp}
\begin{aligned}
\Lambda_D&=\frac2{D^2}-\frac2{D^3}+O\Bigl(\frac1{D^4}\Bigr),&
\Lambda_D^\star&=\frac2{D^2}-\frac5{2D^3}+O\Bigl(\frac1{D^4}\Bigr),\\
\Lambda_D^\sharp&=\frac2{D^2}-\frac{193}{72D^3}+O\Bigl(\frac1{D^4}\Bigr),&
\Lambda_D^\dagger&=\frac2{D^2}-\frac{17}{6D^3}+O\Bigl(\frac1{D^4}\Bigr),
\end{aligned}
\end{equation}
as $D\to\infty$. The leading term $2/D^2$ comes from $\theta^\star(t)\sim D$, and none of the refinements changes it:
the prime multipliers, the cancellation in the count of the pairs, and the combination of the two lower only the
coefficient of $D^{-3}$, by $\frac12$, $\frac{13}{72}$ and $\frac{11}{72}$, respectively. Table~\ref{tab:Dbands} gives
the sums.

\begin{table}[ht]
\caption{The bands $D\ge4$ and $D\ge15$: twice the sums of the contributions, and the changes due to the numbers
(e), (f) and (g) of Definition~\ref{def:Asaving}.}\label{tab:Dbands}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
& $D\ge4$ & $D\ge15$\\
\midrule
$2\sum\Lambda_D$ (the tent alone) & $0.98774$ & $0.26641$\\
$-2\sum(\Lambda_D-\Lambda_D^\star)$ (prime multipliers, (e)) & $-0.01720$ & $-0.00190$\\
$-2\sum(\Lambda_D^\star-\Lambda_D^\sharp)$ (cancellation, (f)) & $-0.00751$ & $-0.00073$\\
$-2\sum(\Lambda_D^\sharp-\Lambda_D^\dagger)$ (the two combined, (g)) & $-0.00215$ & $-0.00044$\\
\midrule
$2\sum\Lambda_D^\dagger$ (present) & $0.96088$ & $0.26334$\\
\bottomrule
\end{tabular}
\end{table}

By \S\ref{s:remarks} and the introduction to Appendix~\ref{s:appendix}, the prime multipliers, together with the
change of regime at $\frac{41}{382}$, lowered the constant from $6.2584\ldots$ to $6.2336\ldots$, the cancellation lowered it to $6.2224\ldots$, and the
combination of the two to $6.219627\ldots$. Of these gains of $0.0248$, $0.0112$ and $0.0028$, the bands with $D\ge4$
account for $0.0172$, $0.0075$ and $0.0022$, and those with $D\ge15$ for $0.0019$, $0.0007$ and $0.0004$.

Any improvement on these bands is limited in the same way. If an estimate raised $\theta^\star$ by $\delta>0$
throughout the bands with $D\ge D_0$, where $D_0\ge4$, then, as $\theta^\star\ge D$ on the band of $D$ and as $z_0$
does not change, $C_0^\star$ would decrease by at most
\begin{equation}\label{eq:Ddelta}
2\sum_{D\ge D_0}\int_{p_{D+1}}^{p_D}\frac{\delta\,\mathrm{d}t}{t\,\theta^\star(t)(\theta^\star(t)+\delta)}
\le2\delta\sum_{D\ge D_0}\frac1{D^2}\log\Bigl(1+\frac2D\Bigr),
\end{equation}
which is less than $0.1365\,\delta$ for $D_0=4$ and less than $0.0091\,\delta$ for $D_0=15$.

\subsubsection{Further van der Corput processes}\label{ss:Dvdc}
(a) In Lemma~\ref{lem:Aseries} the sums along the line of frequencies are estimated by $\iota=1$ or $\iota=2$
differencing steps followed by completion, that is, by the exponent pair
$A^\iota(\frac12,\frac12)=(\varkappa_\iota,1-(\iota+1)\varkappa_\iota)$ with $\varkappa_\iota=1/(2^{\iota+2}-2)$, and
this is how $\varkappa_\iota$ and $\iota$ enter \eqref{eq:Aeta}. With $j\ge3$ differencing steps the formula
\eqref{eq:Aeta} would become
\[
\eta_{D,j}(U)=\varkappa_j\Bigl(\frac{2(j+1)U}{D+1}-j-2\Bigr),\qquad\varkappa_j=\frac1{2^{j+2}-2}.
\]
This is a linear function of $U/(D+1)$ that is smaller than $\eta_D(U)=\max\{\eta_{D,1}(U),\eta_{D,2}(U)\}$ when
$U/(D+1)$ is $\frac34$ or $1$, and so on the whole range $D\le U\le D+\frac12$ (where $D\ge3$) on which $\eta_D(U)$ is used. So further
differencing steps would give nothing in Corollary~\ref{cor:Acancel}; for Corollary~\ref{cor:Amultc} we have not
examined them.

(b) By Remark~\ref{rem:Afurther}, the second step is worth $0.0038$: with $\iota=1$ alone, in both places, the
constant would be $6.2234\ldots$. Words of length $11$ and $12$ (Remark~\ref{rem:Afurther}) would lower $C_0^\star$
by $0.00005$ and $0.00008$. All the exponent pairs of Proposition~\ref{prop:Apairs} along the line would lower the
constant without Corollary~\ref{cor:Amultc} by about $0.0009$, from $6.2224$ to $6.2215$; with
Corollary~\ref{cor:Amultc} they lower the limit constant by $0.000887\ldots$ (Theorem~\ref{thm:Flimit}), and sums over
two variables lower it by a further $0.000861\ldots$ and $0.001183\ldots$ (Theorems~\ref{thm:Hlimit}
and~\ref{thm:Ilimit}). The value $6.219680\ldots$
of \cite{Dav2026b} is of the same size as $C_0^\star$. So further combinations of the processes $A$ and $B$ change $C_0^\star$ by about $10^{-3}$ at
most.

\subsubsection{Estimates beyond the processes \texorpdfstring{$A$ and $B$}{A and B}}\label{ss:Dhypo}
Table~\ref{tab:Dhypo} lists the values that a model of the limit function gives when estimates that are not available
here are assumed. The model computes the integral of \S\ref{ss:Dparts} in double precision, in the setting without
the numbers~(g) of Definition~\ref{def:Asaving}, that is, of an earlier version. It reproduces the constant
$6.2224077\ldots$ of that setting, and the value $6.2250995\ldots$ with $\iota=1$ alone. The values are not part of
the program; the model is supplied with it, as the files whose names begin with \texttt{table20} (the number of
Table~\ref{tab:Dhypo} in an earlier arrangement), together with the earlier version of the program that it uses. The gain of Corollary~\ref{cor:Amultc}, namely $0.0028$, should not simply be added to them, since it concerns
the same count of pairs. As far as we know, none of the estimates in the table that go beyond the processes $A$ and
$B$ is available in a $p$-adic form: the $p$-adic exponent pairs of \cite{Mil2016} come from these two processes.

\begin{table}[ht]
\caption{Hypothetical values of the constant, in the setting without the numbers (g) of
Definition~\ref{def:Asaving}, in which the constant is $6.2224$ (double precision; not proved).}\label{tab:Dhypo}
\small
\begin{tabular}{@{}p{0.74\textwidth}l@{}}
\toprule
assumption & constant\\
\midrule
\emph{Along the line of frequencies in Lemma~\ref{lem:Acancel}:} & \\
\raggedright three differencing steps, that is, the pair $A^3(\frac12,\frac12)=(\frac1{30},\frac{13}{15})$ in addition &
$6.2224$\\
\raggedright a fourth derivative test with the exponent $\frac1{13}$ of \cite{RS2002}, that is, the pair $(\frac1{13},\frac{10}{13})$ in place of $(\frac1{14},\frac{11}{14})$ & $6.2216$\\
the same with the exponent $\frac1{12}$, the limit of \cite{Rob2016} & $6.2204$\\
\raggedright derivative tests of the type of \cite{HB2017}, the $m$th with the exponent $1/(m(m-1))$ for
$3\le m\le8$ & $6.2202$\\
the $133$ pairs of the words of Proposition~\ref{prop:Apairs} & $6.2215$\\
\raggedright\emph{For $U<3$, as further seeds of the processes $A$ and $B$ (in brackets: also along the line):}
& \\
all words (the closure under $A$ and $B$ to depth $14$) & $6.2223$\\
the pair $(\frac1{13},\frac{10}{13})$ & $6.2184$ ($6.2173$)\\
the pair $(\frac{32}{205},\frac{269}{410})$ of Huxley \cite{Hux2005} & $6.1984$ ($6.1968$)\\
the pair $(\frac{13}{84},\frac{55}{84})$ of Bourgain \cite{Bou2017b} & $6.1918$ ($6.1900$)\\
\raggedright\emph{The pairs of translates whose $j$ leading coefficients are close, counted as the pigeonhole
principle allows:} & \\
\raggedright $j=2$, as in Lemma~\ref{lem:Amv} (this is also what the exponent pair conjecture $(0,\frac12)$ along
the line gives) & $6.1956$\\
$j=3$ & $6.1745$\\
$j=4$ & $6.1687$\\
$j=6$ & $6.1653$\\
all $D$ coefficients & $6.1637$\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Summary for large \texorpdfstring{$k$}{k}}\label{ss:Dsummary}
(i) For large $k$ the estimates for the sums $\mathcal{S}$ enter the bounds only through $C_0^\star$. The term
$-c_\star\sqrt k$ of Proposition~\ref{prop:Alarge} is the same in every version; the terms of order $\log k$ grew from
$\frac{16}9\log k$ to $\frac73\log k$ with Corollary~\ref{cor:Amultc}, whose gain at $k=5000$ is $0.035$ per cent,
against $0.045$ per cent in the limit.

(ii) The bands with $D\ge15$ change $C_0^\star$ by less than $0.0091$ for each unit by which $\theta^\star$ is raised
there \eqref{eq:Ddelta}, and the present refinements gain $0.0031$ there in all (Table~\ref{tab:Dbands}).

(iii) Further van der Corput processes give about $10^{-3}$ at most (\S\ref{ss:Dvdc}). Estimates beyond the processes
$A$ and $B$, if they were available in a $p$-adic form, could give up to about $0.03$, and counts of the pairs of
translates as small as the pigeonhole principle allows would give between $6.164$ and $6.196$
(Table~\ref{tab:Dhypo}).

(iv) The largest parts of $C_0^\star$ are $2+\log\frac{341}{41}=4.118\ldots$, which rests on the exponents for smooth
Weyl sums, and the part $1.140$ that comes from $t>\frac1{20}$, that is, from the moduli $X^U$ with $U<\frac{65}{16}$
(Table~\ref{tab:Dparts}). Improvements in these places would count most.

\subsubsection{The program}\label{ss:Dprog}
Part~16 of the program (\texttt{python3 verify\_explicit\_waring.py --appendix-d}, a few seconds) computes the entries
of Table~\ref{tab:Dparts} in decimal arithmetic, from the linear pieces of $\theta^\star$ and the interval for
$\Lambda^\star$ of Part~14. It obtains the expansions \eqref{eq:Dexp} by exact arithmetic with power series in $1/D$,
and the entries of Table~\ref{tab:Dbands} with the remainders bounded as in Part~14. It also evaluates the bound
\eqref{eq:Ddelta} and makes the comparison of \S\ref{ss:Dvdc}(a).

\subsection{Tables of admissible exponents}\label{s:appB}
In this section we tabulate four functions of $v$ that describe admissible exponents for the moments of smooth
Weyl sums of order $vk$, and we explain what the entries mean. The first is the classical exponent of
\eqref{eq:admexp}. The second is the limit, as $k\to\infty$, of the exponents that Corollary~\ref{cor:moment}
provides with the potential of \S\ref{s:pot}, and it is a lower bound for these exponents for every $k$
(Lemma~\ref{lem:Blimit}). The third is the corresponding function for the refinement of Appendix~\ref{s:appendix},
and the fourth that for Appendices~\ref{s:appE} and~\ref{s:appLim}, which give the smallest exponents of this paper
for large $k$ (Lemma~\ref{lem:BQ}). The values are given in Tables~\ref{tab:B1} and~\ref{tab:B2}, and they are drawn
in Figure~\ref{fig:B}.

\subsubsection{The tabulated numbers}\label{ss:Bdef}
Admissible exponents are meant in the sense of \S\ref{ss:arcs}, and we normalise them by $k$: for $v\ge0$ we call
$d$ a \emph{normalised exponent} for $v$ if $kd$ is an admissible exponent for the moment of order $vk$, that is, if
\[
\int_{\mathbb{T}}|f(\alpha;P,R')|^{vk}\,\mathrm{d}\alpha\ll P^{\,(v-1+d)k+\varepsilon'}\qquad(1\le R'\le P^{\eta'})
\]
for every $\varepsilon'>0$, with $\eta'$ as in \S\ref{ss:arcs}. Thus $d$ measures, in units of $k$, the amount by
which the moment may exceed $P^{vk-k}$, which is the contribution of the major arc around $0$.

\emph{The classical exponent.} For every $k$ and every $v\ge0$ the number $\mathfrak{d}(vk)$ of \S\ref{s:apriori} is
a normalised exponent for $v$, by \eqref{eq:admexp}. It is the solution $d\in(0,1]$ of $d+\log d=1-v$, so that it
does not depend on $k$. As $d=\mathrm{e}^{1-v-d}$, one has
$\mathrm{e}^{1-v}(1-\mathrm{e}^{1-v})<\mathfrak{d}(vk)<\mathrm{e}^{1-v}$ for $v>1$; thus $\mathfrak{d}(vk)$ decays
exponentially, but it is positive for every $v$.

\emph{The exponents of Corollary~\textup{\ref{cor:moment}}.} Let $k$, $\Theta$, $\delta_0$ and $\varepsilon_2$ be
fixed, and let $\mathcal{G}$ be the potential of \S\ref{s:pot}. For $v>0$ the hypothesis \eqref{eq:rDelta} of
Corollary~\ref{cor:moment} holds with $r=vk$ and $\Delta=k\sup_{0<z\le1}z(\mathcal{G}(z)-v)$, and the proof of
Lemma~\ref{lem:admissible} shows that this number $\Delta$ is an admissible exponent, indeed a weight-uniform one, for
the moment of order $vk$. So $\sup_{0<z\le1}z(\mathcal{G}(z)-v)$ is a normalised exponent for $v$. By
Lemma~\ref{lem:Blimit} below, it is never smaller than the number $d_\infty(v)$ of \S\ref{ss:decide}, and it tends to
$d_\infty(v)$, uniformly in $v\ge0$, as $k\to\infty$ with suitable choices of $\Theta$, $\delta_0$ and
$\varepsilon_2$; recall that
\[
d_\infty(v)=\sup_{0<z\le1}z\,\bigl(\mathcal{G}_\infty(z)-v\bigr),\qquad\mathcal{G}_\infty(z)=\begin{cases}
1/z,&\frac12\le z\le1,\\ \Psi(z),&\frac1{10}\le z\le\frac12,\\ C_0-2I(2z),&0<z\le\frac1{10}.\end{cases}
\]
For the refinement of Appendix~\ref{s:appendix} we tabulate
\[
d_\infty^\star(v):=\sup_{0<z\le1}z\,\bigl(\mathcal{G}_\infty^\star(z)-v\bigr) ,
\]
where
\[
\mathcal{G}_\infty^\star(z)=\begin{cases}
1/z,&\frac12\le z\le1,\\ \Psi(z),&\frac{41}{382}\le z\le\frac12,\\ C_0^\star-2I^\star(2z),&0<z\le\frac{41}{382},
\end{cases}\qquad
I^\star(t):=\int_0^t\frac{\mathrm{d}s}{s\,\theta^\star(s)}\quad\bigl(0<t\le\tfrac12\bigr),
\]
and $\theta^\star(s)$ is the largest $U$ with $\varsigma^\star(U)\ge s$. Thus $\mathcal{G}_\infty^\star$ is formed like
$\mathcal{G}_\infty$, with $C_0^\star$ and $I^\star$ in place of $C_0$ and $I$, but with the change of regime at the
point $\frac{41}{382}$ that is best for $\theta^\star$ (see the remarks after Lemma~\ref{lem:Alimit}). The function
$\theta^\star$ is given explicitly after Lemma~\ref{lem:Alimit} for $s\le\frac{41}{191}$; for
$\frac{41}{191}\le s\le\frac9{20}$ it is the solution $U\in[\frac{11}{10},\frac{341}{191}]$ of
$\varsigma^\star(U)=s$, where $\varsigma^\star$ is given by the lines of the $B$-led words of
Table~\ref{tab:Awords}; and $\theta^\star(s)=2-2s$ for $\frac9{20}\le s\le\frac12$. Thus
$I^\star(\frac{41}{191})=\Lambda^\star$, and $\mathcal{G}_\infty^\star$ is continuous. The function $d_\infty^\star$ is what the heuristic of \S\ref{ss:origin} gives when $\varsigma^\star$
takes the place of $\varsigma$, and it is the analogue of $d_\infty$ for the potential of \S\ref{ss:Achains} (compare
the end of \S\ref{ss:Afrac}). We do not prove that it is the limit of the exponents that this potential provides:
that would require the convergence of the functions $\theta_k$ of Definition~\ref{def:Asaving} to $\theta^\star$,
which we have not established. The following lemma collects the relations between the three functions.

\begin{lemma}\label{lem:Bprop}
Let $v_c=1+\log9-\frac19=3.0861\ldots$ be as in Proposition~\textup{\ref{prop:exponents}}, and let
$v_c^\star:=1+\log\frac{341}{41}-\frac{41}{341}=2.9980\ldots$.

\textup{(i)} For all $v\ge0$ one has $\max\{0,1-\frac v2\}\le d_\infty^\star(v)\le d_\infty(v)\le\mathfrak{d}(vk)$.

\textup{(ii)} One has $d_\infty(v)=\mathfrak{d}(vk)$ for $0\le v\le v_c$, and $d_\infty^\star(v)=\mathfrak{d}(vk)$
for $0\le v\le v_c^\star$.

\textup{(iii)} One has $d_\infty(v)<\mathfrak{d}(vk)$ for $v>v_c$, and $d_\infty^\star(v)<d_\infty(v)$ for
$v_c^\star<v<C_0$.

\textup{(iv)} One has $d_\infty(v)>0$ for $v<C_0$ and $d_\infty(v)=0$ for $v\ge C_0$; and $d_\infty^\star(v)>0$ for
$v<C_0^\star$ and $d_\infty^\star(v)=0$ for $v\ge C_0^\star$.
\end{lemma}
\begin{proof}
For $v\ge0$ and $0<z\le1$ put $h(z):=z(\mathcal{G}_\infty(z)-v)$ and $h^\star(z):=z(\mathcal{G}_\infty^\star(z)-v)$.
As $\varsigma\le\varsigma^\star$ (Lemma~\ref{lem:Alimit}), we have $\theta^*\le\theta^\star$. Moreover
$2/\theta^\star(2u)<1/(1-u)$ for $u<\frac{41}{382}$, by the remarks after Lemma~\ref{lem:Alimit}. For
$\frac1{10}\le z<\frac{41}{382}$ we therefore have
\[
\mathcal{G}_\infty^\star(z)=\Psi\bigl(\tfrac{41}{382}\bigr)+2\int_z^{41/382}\frac{\mathrm{d}u}{u\,\theta^\star(2u)}<
\Psi\bigl(\tfrac{41}{382}\bigr)+\int_z^{41/382}\frac{\mathrm{d}u}{u(1-u)}=\Psi(z)=\mathcal{G}_\infty(z),
\]
and for $0<z<\frac1{10}$
\[
\mathcal{G}_\infty^\star(z)=\mathcal{G}_\infty^\star\bigl(\tfrac1{10}\bigr)+2\int_z^{1/10}\frac{\mathrm{d}u}{u\,
\theta^\star(2u)}<\Psi\bigl(\tfrac1{10}\bigr)+2\int_z^{1/10}\frac{\mathrm{d}u}{u\,\theta^*(2u)}=\mathcal{G}_\infty(z).
\]
So $\mathcal{G}_\infty^\star<\mathcal{G}_\infty$ on $(0,\frac{41}{382})$, and the two functions agree on
$[\frac{41}{382},1]$. Hence $d_\infty^\star\le d_\infty$, and $d_\infty\le\mathfrak{d}(vk)$ by Proposition~\ref{prop:exponents}(i). Further, we have $d_\infty^\star(v)\ge h^\star(\frac12)=1-\frac v2$, and $d_\infty^\star(v)\ge0$ because $h^\star(z)\to0$ as $z\to0$.
This proves~(i).

The first assertion of~(ii) is part of Proposition~\ref{prop:exponents}(i). Put
$z:=\mathfrak{d}(vk)/(1+\mathfrak{d}(vk))$. This number decreases as $v$ increases, and $z=\frac{41}{382}$ for
$v=v_c^\star$, as $\delta+\log\delta=1-v_c^\star$ when $\delta=\frac{41}{341}$. So for $0\le v\le v_c^\star$ it lies
in $[\frac{41}{382},\frac12]$, where $\mathcal{G}_\infty^\star=\Psi$, and the proof of
Proposition~\ref{prop:exponents}(i) shows that $h^\star(z)=\mathfrak{d}(vk)$. With~(i) this proves~(ii).

The first assertion of~(iii) is part of Proposition~\ref{prop:exponents}(i). Let $v_c^\star<v<C_0$, so that
$d_\infty(v)>0$ by~(iv). As in the proof of Proposition~\ref{prop:exponents}(i), the function $h^\star$ is concave,
with right derivative $\mathcal{G}_\infty^\star(z)-2/\theta^\star(2z+)-v$ for $z<\frac{41}{382}$. As $\theta^\star$ is
continuous at $\frac{41}{191}$, with $\theta^\star(\frac{41}{191})=\frac{341}{191}$, the function $h^\star$ is
differentiable at $\frac{41}{382}$, with derivative $\Psi(\frac{41}{382})-\frac{382}{341}-v=v_c^\star-v<0$. So there is
a number $z_1<\frac{41}{382}$ such that $h^\star$ is decreasing on $[z_1,1]$, and there
$h^\star\le h^\star(z_1)<h(z_1)\le d_\infty(v)$, by the proof of~(i). On $(0,z_1]$ we have $h^\star<h\le d_\infty(v)$,
and $h^\star(z)\to0$ as $z\to0$. As $h$ and $h^\star$ are continuous, the supremum of $h^\star$ over $(0,1]$ is
therefore smaller than $d_\infty(v)$. This proves the second assertion of~(iii).

The assertions of~(iv) about $d_\infty$ are part of Proposition~\ref{prop:exponents}(i). As $I^\star$ is positive, we have $\mathcal{G}_\infty^\star<C_0^\star$ on $(0,\frac{41}{382}]$, and $\mathcal{G}_\infty^\star\le\Psi(\frac{41}{382})<C_0^\star$
on $[\frac{41}{382},1]$; so $h^\star\le0$ when $v\ge C_0^\star$. When $v<C_0^\star$, one has $h^\star(z)>0$ for small $z$,
because $\mathcal{G}_\infty^\star(z)\to C_0^\star$ as $z\to0$.
\end{proof}

The next lemma justifies the description of the second column.

\begin{lemma}\label{lem:Blimit}
For $k\ge37$, an admissible number $\Theta$, and numbers $\delta_0$ and $\varepsilon_2$ as in \eqref{eq:params}, let
$\mathcal{G}$ be the potential of \S\textup{\ref{ss:potdef}}, and put
$d(v):=\sup_{0<z\le1}z(\mathcal{G}(z)-v)$ for $v\ge0$.

\textup{(i)} One has $\mathcal{G}\ge\mathcal{G}_\infty$ on $(0,1]$, and so $d(v)\ge d_\infty(v)$ for all $v\ge0$.

\textup{(ii)} Let $k\to\infty$, and let $\Theta$, $\delta_0$ and $\varepsilon_2$ depend on $k$ in such a way that
$\Theta\to\infty$, $\Theta/\sqrt k\to0$, $\delta_0\to0$ and $\varepsilon_2\to0$. Then
$\sup_{0<z\le1}z\,|\mathcal{G}(z)-\mathcal{G}_\infty(z)|\to0$, and so $d(v)\to d_\infty(v)$ uniformly in $v\ge0$.
\end{lemma}
\begin{proof}
(i) Both functions equal $1/z$ for $z\ge\frac12$, and $\Psi$ on $[\frac1{10},\frac12]$; recall that $z_c<\frac1{10}$
by \eqref{eq:uzc}. For $z_c\le z<\frac1{10}$ one has $\mathcal{G}(z)=\Psi(z)$, while
\[
\mathcal{G}_\infty(z)=\Psi\bigl(\tfrac1{10}\bigr)+2\int_z^{1/10}\frac{\mathrm{d}u}{u\,\theta^*(2u)}\le
\Psi\bigl(\tfrac1{10}\bigr)+\int_z^{1/10}\frac{\mathrm{d}u}{u(1-u)}=\Psi(z),
\]
because $2/\theta^*(2u)<1/(1-u)$ for $u<\frac1{10}$ (\S\ref{ss:origin}). Let $0<u\le z_c$. Then the number
$\theta(u)$ satisfies $\sigma(\theta(u))\ge2M(\theta(u))\ge2u$, so that $\theta(u)\le\theta^*(2u)$. Hence, for
$0<z<z_c$, we have
\[
\mathcal{G}(z)\ge\mathcal{G}(z_c)+2\int_z^{z_c}\frac{\mathrm{d}u}{u\,\theta^*(2u)}\ge\mathcal{G}_\infty(z_c)+
2\int_z^{z_c}\frac{\mathrm{d}u}{u\,\theta^*(2u)}=\mathcal{G}_\infty(z) .
\]
This proves~(i).

(ii) Put $\epsilon_k:=\delta_0+\eta_k(\Theta)$. Then $\epsilon_k\to0$, and $M(\theta)\ge\frac12(1-\epsilon_k)\sigma(\theta)$
for $1\le\theta\le\Theta$. So, for $0<u\le z_c$, the number $\theta':=\min\{\Theta,\theta^*(2u/(1-\epsilon_k))\}$ satisfies
$M(\theta')\ge u$, and therefore $\theta'\le\theta(u)\le\theta^*(2u)$. As $\theta^*$ is monotone, it is continuous
outside a countable set, and $\theta(u)\to\theta^*(2u)$ for almost all $u\in(0,\frac1{10})$. Moreover $h_c\to0$, so
that $z_c\to\frac1{10}$. Let $0<z_0<\frac1{10}$; for large $k$ we have $z_0<z_c$. For $z_c\le z\le1$, part~(i) and the
display above give $0\le\mathcal{G}(z)-\mathcal{G}_\infty(z)\le\Psi(z_c)-\mathcal{G}_\infty(z_c)$, and the right hand
side tends to $0$. For $z_0\le z<z_c$, we have
\[
0\le\mathcal{G}(z)-\mathcal{G}_\infty(z)\le\Psi(z_c)-\mathcal{G}_\infty(z_c)+\int_{z_0}^{z_c}\Bigl(\frac{2(1+
\varepsilon_2)}{\theta(u)}-\frac2{\theta^*(2u)}\Bigr)\frac{\mathrm{d}u}u .
\]
The integrand is nonnegative, it is at most $2(1+\varepsilon_2)/\theta_0<1.13$ by \eqref{eq:H}, and it tends to $0$ for
almost all $u$; so the integral tends to $0$, by dominated convergence. Thus
$\sup_{z_0\le z\le1}|\mathcal{G}(z)-\mathcal{G}_\infty(z)|\to0$. Finally, for $0<z<z_0$ we have
$\mathcal{G}(z)\le\mathcal{G}(z_0)+1.13\log(z_0/z)$, again by \eqref{eq:H}, and $0\le\mathcal{G}_\infty\le\mathcal{G}$;
hence
\[
z\,|\mathcal{G}(z)-\mathcal{G}_\infty(z)|\le z\,\mathcal{G}(z)\le z_0\,\mathcal{G}(z_0)+\frac{1.13\,z_0}{\mathrm{e}} .
\]
As $\mathcal{G}(z_0)\to\mathcal{G}_\infty(z_0)<C_0$, the upper limit of $\sup_{0<z\le1}z|\mathcal{G}(z)-
\mathcal{G}_\infty(z)|$ is at most $(C_0+0.42)\,z_0$, for every $z_0\in(0,\frac1{10})$. This proves the first assertion
of~(ii), and the second follows, because $|d(v)-d_\infty(v)|\le\sup_{0<z\le1}z|\mathcal{G}(z)-\mathcal{G}_\infty(z)|$
for every $v\ge0$.
\end{proof}

\emph{The exponents of Appendices~\textup{\ref{s:appE}} and~\textup{\ref{s:appLim}}.} The differencing step of
Appendix~\ref{s:appE}, in the form of Theorem~\ref{thm:Qmain}(i), lowers the exponents of the moments of every order,
and \S\S\ref{s:appF}--\ref{s:appP} replace $\theta^\star$ by the larger function $\theta^{\mathrm P}$ of
\S\ref{ss:Presult}. For these appendices we tabulate
\[
d_\infty^{\mathrm Q}(v):=\sup_{0<z\le1}z\,\bigl(\mathcal{G}_\infty^{\mathrm Q}(z)-v\bigr),\qquad
\mathcal{G}_\infty^{\mathrm Q}(z)=\begin{cases}
1/z,&\frac12\le z\le1,\\ \Psi^{\mathrm Q}(z),&\frac{41}{382}\le z\le\frac12,\\
C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}-2I^{\mathrm P}(2z),&0<z\le\frac{41}{382},\end{cases}
\]
where $I^{\mathrm P}$ is formed like $I^\star$ with $\theta^{\mathrm P}$ in place of $\theta^\star$, so that
$C_0^{\mathrm P}=\Psi(\frac{41}{382})+2I^{\mathrm P}(\frac{41}{191})$, and $\mathfrak{c}^{\mathrm Q}=0.0171717\ldots$
is the number of \S\ref{ss:Qresult}. Here, with the functions of the proof of Theorem~\ref{thm:Qmain}(ii) for
$\varepsilon=0$, that is, $\mathfrak{a}^*(\delta):=\mathfrak{a}_0^{\mathrm Q}(\delta)$ for $\frac12\le\delta\le1$,
$\mathfrak{a}^*(\delta):=2\delta/(1+\delta)$ for $0<\delta\le\frac12$ and
$\mathfrak{T}(\delta):=2k\int_\delta^1\mathrm{d}x/\mathfrak{a}^*(x)$, we put
$\Psi^{\mathrm Q}(z):=\mathfrak{T}(\delta(z))/k+\delta(z)/z$ for $0<z\le\frac12$, where
$\mathfrak{a}^*(\delta(z))=2z$, as in \S\ref{ss:Elarge}. Thus $\mathfrak{T}(\delta)/k$ depends on $\delta$ only, and
$\mathfrak{T}(\delta)=k(1-\delta-\log\delta-\mathfrak{c}^{\mathrm Q})$ for $\delta\le\frac12$; as $\delta(z)=z/(1-z)$
for $z\le\frac13$, one has $\Psi^{\mathrm Q}=\Psi-\mathfrak{c}^{\mathrm Q}$ on $(0,\frac13]$, as in \eqref{eq:EPsi}.
So $\mathcal{G}_\infty^{\mathrm Q}$ is continuous, and it is formed like the limit of the potential of the proof of
Theorem~\ref{thm:Elarge}, in the form of the proof of Theorem~\ref{thm:Qmain}(ii), as $\varepsilon\to0$, with
$\theta^{\mathrm P}$ in place of $\theta^\star$; this is how the constant $C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$
of Theorem~\ref{thm:Qmain}(ii) arises. Let $\mathfrak{d}^{\mathrm Q}(t)\in(0,1]$ be the inverse function of
$\mathfrak{T}$; then $\mathfrak{d}^{\mathrm Q}(t)=\mathfrak{d}(t+\mathfrak{c}^{\mathrm Q}k)$ for
$t\ge\mathfrak{T}(\frac12)=t^{\mathrm Q}k$, where
$t^{\mathrm Q}:=\frac12+\log2-\mathfrak{c}^{\mathrm Q}=1.1759\ldots$. Finally, let $d_\infty^{\mathrm P}$ be formed
like $d_\infty^\star$ with $C_0^{\mathrm P}$ and $I^{\mathrm P}$ in place of $C_0^\star$ and $I^\star$, and put
$v_c^{\mathrm Q}:=v_c^\star-\mathfrak{c}^{\mathrm Q}=2.9809\ldots$.

\begin{lemma}\label{lem:BQ}
\textup{(i)} For all $v\ge0$ one has $\max\{0,1-\frac v2\}\le d_\infty^{\mathrm Q}(v)\le d_\infty^\star(v)$, and
$d_\infty^{\mathrm Q}(v)<d_\infty^\star(v)$ for $0<v<C_0^\star$. Moreover $d_\infty^{\mathrm Q}(v)<\mathfrak{d}(vk)$ for
every $v>0$.

\textup{(ii)} One has $d_\infty^{\mathrm Q}(v)=\mathfrak{d}^{\mathrm Q}(vk)$ for $0\le v\le v_c^{\mathrm Q}$, so that
$d_\infty^{\mathrm Q}(v)=\mathfrak{d}((v+\mathfrak{c}^{\mathrm Q})k)$ for $t^{\mathrm Q}\le v\le v_c^{\mathrm Q}$; and
$d_\infty^{\mathrm Q}(v)=d_\infty^{\mathrm P}(v+\mathfrak{c}^{\mathrm Q})$ for $v\ge v_c^{\mathrm Q}$.

\textup{(iii)} One has $d_\infty^{\mathrm Q}(v)>0$ for $v<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ and
$d_\infty^{\mathrm Q}(v)=0$ for $v\ge C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$.
\end{lemma}
\begin{proof}
For $v\ge0$ and $0<z\le1$ put $h^{\mathrm Q}(z):=z(\mathcal{G}_\infty^{\mathrm Q}(z)-v)$, and let $h^\star$ be as in
the proof of Lemma~\ref{lem:Bprop}. Let $0<z<\frac12$. The function $\delta\mapsto\mathfrak{T}(\delta)/k+\delta/z$ on
$(0,1]$ has the derivative $1/z-2/\mathfrak{a}^*(\delta)$, which changes sign at $\delta(z)$, because
$\mathfrak{a}^*$ is increasing; so $\Psi^{\mathrm Q}(z)$ is the least value of this function. In the same way
$\Psi(z)$ is the least value of $1-\delta-\log\delta+\delta/z$, attained at $\delta=z/(1-z)<1$. As
$\mathfrak{a}^*(x)\ge2x/(1+x)$, with strict inequality for $\frac12<x<1$, one has
$\mathfrak{T}(\delta)/k<1-\delta-\log\delta$ for $0<\delta<1$, and therefore $\Psi^{\mathrm Q}(z)<\Psi(z)$. Moreover
$\theta^{\mathrm P}\ge\theta^\star$ by construction (\S\ref{ss:Presult}), so that, for $0<z<\frac{41}{382}$,
\[
\mathcal{G}_\infty^{\mathrm Q}(z)=\Psi\bigl(\tfrac{41}{382}\bigr)-\mathfrak{c}^{\mathrm Q}+2\int_{2z}^{41/191}
\frac{\mathrm{d}s}{s\,\theta^{\mathrm P}(s)}<\Psi\bigl(\tfrac{41}{382}\bigr)+2\int_{2z}^{41/191}
\frac{\mathrm{d}s}{s\,\theta^\star(s)}=\mathcal{G}_\infty^\star(z).
\]
So $\mathcal{G}_\infty^{\mathrm Q}<\mathcal{G}_\infty^\star$ on $(0,\frac12)$, and the two functions agree on
$[\frac12,1]$. Hence $d_\infty^{\mathrm Q}\le d_\infty^\star$. Further, $d_\infty^{\mathrm Q}(v)\ge
h^{\mathrm Q}(\frac12)=1-\frac v2$, and $d_\infty^{\mathrm Q}(v)\ge0$ because $h^{\mathrm Q}(z)\to0$ as $z\to0$.

On $[\frac{41}{382},\frac12]$ the function $h^{\mathrm Q}$ is continuously differentiable, with derivative
$\mathfrak{T}(\delta(z))/k-v$, as in the proof of Lemma~\ref{lem:Einputs}; this derivative decreases from
$v_c^{\mathrm Q}-v$ at $\frac{41}{382}$, where $\delta(z)=\frac{41}{341}$, to $-v$ at $\frac12$, where $\delta(z)=1$,
and on $[\frac12,1]$ the derivative is $-v$. On $(0,\frac{41}{382})$ the right derivative of $h^{\mathrm Q}$ is
$\mathcal{G}_\infty^{\mathrm Q}(z)-2/\theta^{\mathrm P}(2z+)-v$, and it is at least $v_c^{\mathrm Q}-v$, because
$\mathcal{G}_\infty^{\mathrm Q}$ decreases, $\theta^{\mathrm P}(2z+)\ge\theta^\star(2z+)\ge
\theta^\star(\frac{41}{191})=\frac{341}{191}$, and $\Psi(\frac{41}{382})-\frac{382}{341}=v_c^\star$. Now let $0\le
v\le v_c^{\mathrm Q}$. Then $h^{\mathrm Q}$ is nondecreasing on $(0,\frac{41}{382}]$, and its supremum is attained on
$[\frac{41}{382},\frac12]$, at the point $z$ where $\mathfrak{T}(\delta(z))=vk$; there
$h^{\mathrm Q}(z)=z(\mathfrak{T}(\delta(z))/k-v)+\delta(z)=\mathfrak{d}^{\mathrm Q}(vk)$. Next let $v\ge
v_c^{\mathrm Q}$. Then $h^{\mathrm Q}$ is nonincreasing on $[\frac{41}{382},1]$, and $d_\infty^{\mathrm Q}(v)$ is the
supremum over $(0,\frac{41}{382}]$ of
$h^{\mathrm Q}(z)=z\bigl(C_0^{\mathrm P}-2I^{\mathrm P}(2z)-(v+\mathfrak{c}^{\mathrm Q})\bigr)$; by the same
argument, with $\Psi$ in place of $\Psi^{\mathrm Q}$, this is $d_\infty^{\mathrm P}(v+\mathfrak{c}^{\mathrm Q})$,
since $v+\mathfrak{c}^{\mathrm Q}\ge v_c^\star$. This proves~(ii).

Let $0<v<C_0^\star$. If $d_\infty^{\mathrm Q}(v)>0$, the supremum of $h^{\mathrm Q}$ is attained at a point
$z_0<\frac12$, because $h^{\mathrm Q}$ is continuous, $h^{\mathrm Q}(z)\to0$ as $z\to0$, and $h^{\mathrm Q}$
decreases on $[\frac12-\eta,1]$ for some $\eta>0$; then $d_\infty^{\mathrm Q}(v)=h^{\mathrm Q}(z_0)<h^\star(z_0)\le
d_\infty^\star(v)$. If $d_\infty^{\mathrm Q}(v)=0$, then $d_\infty^{\mathrm Q}(v)<d_\infty^\star(v)$ by
Lemma~\ref{lem:Bprop}(iv). This proves the second assertion of~(i). The third follows from it for $v<C_0^\star$, as
$d_\infty^\star(v)\le\mathfrak{d}(vk)$ by Lemma~\ref{lem:Bprop}(i); and for $v\ge C_0^\star$ one has
$d_\infty^{\mathrm Q}(v)\le d_\infty^\star(v)=0<\mathfrak{d}(vk)$, by the first assertion and
Lemma~\ref{lem:Bprop}(iv).

(iii) As $I^{\mathrm P}$ is positive, one has
$\mathcal{G}_\infty^{\mathrm Q}<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ on $(0,\frac{41}{382}]$; and on
$[\frac{41}{382},1]$ one has $\mathcal{G}_\infty^{\mathrm Q}\le\Psi(\frac{41}{382})<
C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$, by the first paragraph, as $C_0^{\mathrm P}-\Psi(\frac{41}{382})=
2I^{\mathrm P}(\frac{41}{191})>2$. So $h^{\mathrm Q}\le0$ when $v\ge C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$. When
$v<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$, one has $h^{\mathrm Q}(z)>0$ for small $z$, because
$\mathcal{G}_\infty^{\mathrm Q}(z)\to C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ as $z\to0$.
\end{proof}

By Lemma~\ref{lem:BQ}(ii), for $v\le v_c^{\mathrm Q}$ the fourth function consists of the exponents of the
differencing step alone, and there it is a limit in the sense of Lemma~\ref{lem:Blimit}: for
$0<\varepsilon<\frac1{246}$ and $k\ge k_0(\varepsilon)$ the proof of Theorem~\ref{thm:Qmain}(ii) gives the normalised
exponent $\mathfrak{d}_\varepsilon^{\mathrm Q}(vk)$, formed with $\mathfrak{a}_\varepsilon^{\mathrm Q}$ in place of
$\mathfrak{a}_0^{\mathrm Q}$, and $\mathfrak{d}_\varepsilon^{\mathrm Q}(vk)\to\mathfrak{d}^{\mathrm Q}(vk)$ as
$\varepsilon\to0$. For finite $k\ge6$ Theorem~\ref{thm:Eexp} gives the normalised exponents
$\mathfrak{d}_{\mathrm E}(vk)$; for even $k$ they exceed $\mathfrak{d}^{\mathrm Q}(vk)$ by less than $0.00035$ when
$v\le v_c^{\mathrm Q}$. For $v>v_c^{\mathrm Q}$ the function $d_\infty^{\mathrm Q}$ is, like $d_\infty^\star$, an
analogue of $d_\infty$, and we do not prove that it is the limit of the exponents that the potentials of
Appendices~\ref{s:appE} and~\ref{s:appLim} provide.

\subsubsection{What the entries mean}\label{ss:Bmeaning}
(a) \emph{Reading the tables.} For each $v$ the tables give upper bounds for $\mathfrak{d}(vk)$, $d_\infty(v)$,
$d_\infty^\star(v)$ and $d_\infty^{\mathrm Q}(v)$, obtained by rounding upwards in the sixth decimal place. An entry
$0$ is exact: it occurs precisely for $v\ge C_0$, for $v\ge C_0^\star$ and for $v\ge
C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$, respectively (Lemmas~\ref{lem:Bprop}(iv) and~\ref{lem:BQ}(iii)). An entry
such as
$0.000001$ means that the exponent is positive but at most $10^{-6}$. The entries of the first column are normalised
exponents for every $k$. Those of the second column are limits in the sense of Lemma~\ref{lem:Blimit}: if $d$ is
such an entry and $\varepsilon>0$, then $k(d+\varepsilon)$ is an admissible exponent for the moment of order $vk$ for
all sufficiently large $k$. They are also a floor: for no $k$ does Corollary~\ref{cor:moment}, with the potential of
\S\ref{s:pot}, give a normalised exponent smaller than $d_\infty(v)$ (Lemma~\ref{lem:Blimit}(i)). The convergence is
slow where the entries are small, that is, near the point at which they vanish: there the effects of finite $k$, the
largest step $\Theta$ and the rounding of moduli, are of order $k^{-1/2}$ (\S\ref{ss:origin}), and they decide the
terms of order $\sqrt k$ in the theorems (item~(f)). The third column is the analogue of the second for
Appendix~\ref{s:appendix} that is described in \S\ref{ss:Bdef}, and the fourth the analogue for
Appendices~\ref{s:appE} and~\ref{s:appLim}; for $v\le v_c^{\mathrm Q}$ its entries are limits in the same sense as those
of the second column (the remarks after Lemma~\ref{lem:BQ}). Roughly speaking, an entry $d$ says that the moment of
order $vk$ exceeds $P^{vk-k}$ by a factor $P^{dk}$ at most, up to a factor $P^{o(k)}$ in the last three columns.

(b) \emph{The lower bound.} No normalised exponent is smaller than $\max\{0,1-\frac v2\}$, at least when
$vk\ge2$. Indeed, one has $\#\mathcal{A}(P,R)\gg P$, so that H\"older's inequality gives
\[
\int_{\mathbb{T}}|f|^s\,\mathrm{d}\alpha\ge\Bigl(\int_{\mathbb{T}}|f|^2\,\mathrm{d}\alpha\Bigr)^{s/2}\gg P^{s/2}
\qquad(s\ge2),
\]
and the major arc around $0$ gives $\int_{\mathbb{T}}|f|^s\,\mathrm{d}\alpha\gg P^{s-k}$, as in the proof of
Theorem~\ref{thm:mvexplicit}(i). One expects $\max\{0,1-\frac v2\}$ to be a normalised exponent for every $v$. All
entries of the tables are at least this number, with equality only for $v=0$ and for the entries $0$; for $v\ge2$ the
entries measure the distance from this expectation.

(c) \emph{The orders $vk$ with $v\le v_c$.} Here the first two columns agree, and the third agrees with them for
$v\le v_c^\star=2.9980\ldots$ (Lemma~\ref{lem:Bprop}(ii)); in Table~\ref{tab:B2} the three entries for $v=3$ agree
(the unrounded values differ by $4.5\cdot10^{-8}$), and the third column is smaller from $v=3.05$ on. The reason is
seen from the way in which Corollary~\ref{cor:moment} is proved. By Proposition~\ref{prop:main}, the set on which
$|F_a|\ge X^{1-z}$ has measure at most $X^{kz\mathcal{G}(z)-k+o(1)}$. Its contribution to the moment of order $vk$ is
therefore at most $X^{vk-k+kz(\mathcal{G}(z)-v)+o(1)}$, and the normalised exponent is the largest of the numbers
$z(\mathcal{G}(z)-v)$; the point $z_v$ at which it is attained shows which values of $|f|$ dominate the moment. For
$v\le v_c$ one has $z_v=\mathfrak{d}(vk)/(1+\mathfrak{d}(vk))\ge\frac1{10}$, and for $z\ge\frac1{10}$ the potential
is the a priori bound $\Psi$ of Lemma~\ref{lem:apriori}, which comes from \eqref{eq:admexp} by Chebyshev's inequality.
The fibre steps of \S\ref{s:iter} save nothing at these levels, because $2/\theta^*(2z)\ge1/(1-z)$ for
$z\ge\frac1{10}$ (\S\ref{ss:origin}). For $\theta^\star$ this inequality holds only for $z\ge\frac{41}{382}$ (see the
remarks after Lemma~\ref{lem:Alimit}), and $\mathcal{G}_\infty^\star$ uses the a priori bound only there; the
potentials of Appendix~\ref{s:appendix} make the change of regime at the seed $z_k$ of \S\ref{ss:Achains}, which is
$\frac{41}{382}$ for $k\ge5000$. So the method of this paper does not improve the moments of order up to
$v_ck=3.0861\ldots k$, and the refinement of Appendix~\ref{s:appendix} does not improve those of order up to
$v_c^\star k=2.9980\ldots k$. In particular, neither improves the moments of order about $2k$ on which the exponent
$\tau_k$ rests (item~(h) below). The differencing step of Appendix~\ref{s:appE} does improve them: the fourth column is
smaller than the first for every $v>0$ (Lemma~\ref{lem:BQ}(i)), and for $v\le v_c^{\mathrm Q}=2.9809\ldots$ it consists
of the exponents $\mathfrak{d}^{\mathrm Q}(vk)$ of that step alone (Lemma~\ref{lem:BQ}(ii)). Up to the order
$t^{\mathrm Q}k=1.1759\ldots k$ the step gains gradually, and from there on the moment of order $vk$ has the exponent
that \eqref{eq:admexp} gives for the order $(v+\mathfrak{c}^{\mathrm Q})k$; at $v=2$, for instance, the entry $0.274744$
takes the place of $0.278465$.

(d) \emph{The orders $vk$ with $v_c^\star<v<C_0^\star$.} Here the dominant values of $|f|$ have $z_v<\frac{41}{382}$
for $\mathcal{G}_\infty^\star$, and $z_v<\frac1{10}$ for $\mathcal{G}_\infty$ when $v>v_c$; the fibre steps act, and
the columns decrease from left to right (Lemmas~\ref{lem:Bprop}(iii) and~\ref{lem:BQ}(i)). The function
$z\,\mathcal{G}_\infty^\star(z)$
is continuously differentiable at $\frac{41}{382}$, because $\theta^\star(\frac{41}{191})=2(1-\frac{41}{382})$, so
that $z_v$ moves continuously below $\frac{41}{382}$ as $v$ increases beyond $v_c^\star$. The ratio
$d_\infty^\star(v)/\mathfrak{d}(vk)$ is $0.87$, $0.41$, $0.0072$ and $0.000006$ for $v=4$, $5$, $6$ and $6.2$, respectively, and the dominant level moves towards the largest values: for $\mathcal{G}_\infty^\star$ the point $z_v$ is
about $0.053$, $0.018$, $0.00065$ and $0.000005$, respectively, and for $\mathcal{G}_\infty$ it is about $0.053$,
$0.018$, $0.0013$ and $0.00017$. For $d_\infty^{\mathrm Q}$ the ratio is $0.85$, $0.39$ and $0.0052$ for $v=4$, $5$
and~$6$, the point $z_v$ is about $0.052$, $0.017$ and $0.00053$, and at $v=6.2$ the function vanishes. Near the
point at which they vanish the entries are very small. Indeed, one has $I(s)=(2+o(1))\sqrt s$ as $s\to0$, by
Lemma~\ref{lem:I}(i), so that $\mathcal{G}_\infty(z)=C_0-(4\sqrt2+o(1))\sqrt z$,
and maximising $z(\mathcal{G}_\infty(z)-v)$ gives
\[
d_\infty(v)=(1+o(1))\,\frac{(C_0-v)^3}{216},\qquad z_v=(1+o(1))\,\frac{(C_0-v)^2}{72}\qquad(v\to C_0^-) ;
\]
the same holds for $d_\infty^\star$ and $d_\infty^{\mathrm Q}$ with $C_0^\star$ and
$C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ in place of $C_0$. This is why the entries of Table~\ref{tab:B2}
are so small for $6\le v<C_0$. The third column is smaller than the second throughout this range (in
Table~\ref{tab:B2} from $v=3.05$ on): as $\varsigma^\star>\varsigma$ on $(\frac{11}{10},\infty)$, one has
$\theta^\star>\theta^*$ on $(0,\frac9{20})$, so that the steps differ at every level $z<\frac1{10}$, and for
$\frac1{10}\le z<\frac{41}{382}$ the steps with $\theta^\star$ do better than the a priori bound. For instance
$d_\infty(6)$, $d_\infty^\star(6)$ and $d_\infty^{\mathrm Q}(6)$ are about $1.4\cdot10^{-4}$, $4.8\cdot10^{-5}$ and
$3.5\cdot10^{-5}$. The fourth column is smaller than the third for $0<v<C_0^\star$ (Lemma~\ref{lem:BQ}(i)); for
$v\ge v_c^{\mathrm Q}$ it is the function $d_\infty^{\mathrm P}\le d_\infty^\star$ of the larger function
$\theta^{\mathrm P}$, shifted by $\mathfrak{c}^{\mathrm Q}$ (Lemma~\ref{lem:BQ}(ii)).

(e) \emph{The orders $vk$ with $v\ge C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$.} Here the fourth column vanishes, the
third vanishes for $v\ge C_0^\star$, and the second for $v\ge C_0$. For finite $k$ more precise statements are
available. By Theorem~\ref{thm:Amv}, the moment of order $s$
has the order of magnitude $P^{s-k}$ for every $s\ge C_0^\star k-0.54\sqrt k$ when $k\ge6$, and for every
$s\ge C_0^\star k-\sqrt k$ when $471\le k\le5000$. So for these $k$ all entries $0$ of the second and third columns
are attained, and the moments vanish in this sense even for some $v<C_0^\star$, where the third column is still
positive; for finite $k$ the third column is therefore not a lower bound for what is known. No mean value estimate of
this kind is stated with the constants of Appendices~\ref{s:appE} and~\ref{s:appLim}. Theorem~\ref{thm:mv} gives the
same
only for $v\ge C_0+7/\sqrt k$, or $v\ge C_0+3/\sqrt k$ when $k\ge215$; at $v=6.35$, the first entry $0$ of the second
column of Table~\ref{tab:B2}, this requires $k\ge6659$. These theorems are stated for $R=P^\eta$ with a fixed small $\eta$, which is
slightly less than the uniformity in $1\le R'\le P^{\eta'}$ that the definition of a normalised exponent requires. The
classical exponents are positive for every $v$; at $v=C_0$ the first column gives $\mathfrak{d}(C_0k)=0.00490\ldots$,
that is, an excess of the moment by the factor $P^{0.0049k}$.

(f) \emph{What matters for $G(k)$.} In the circle method of \S\ref{s:circle} an excess $P^b$ in the moment of order
$r$ is compensated by $t>b/\tau_k=9.027901\,kb$ further variables (Proposition~\ref{prop:prune}). With $b=kd$ for a
fixed $d>0$ this costs about $9.03\,d\,k^2$ variables. So for fixed $v<C_0$ a positive entry is of no use for bounds
for $G(k)$ that are linear in $k$, and the leading constant is the least $v$ at which the entries vanish. With the
classical exponents one balances $vk$ against $9.03\,k^2\mathfrak{d}(vk)\approx9.03\,k^2\mathrm{e}^{1-v}$: the least
value of $vk+9.027901\,k^2\mathrm{e}^{1-v}$ is attained at $v=1+\log(9.027901\,k)$, and it is
$k(\log k+2+\log9.027901)=k(\log k+4.20032)$. This is the bound $G(k)\le\lceil k(\log k+4.20032)\rceil$ of
\cite{BW2023}, which comes from an upper bound for the number $G_0(k)$ of \cite[(6.11)]{BW2023}. With the exponents of
Corollary~\ref{cor:moment} the vanishing from $C_0$ on gives $G(k)\le(C_0+o(1))k$ (Theorem~\ref{thm:main}), with
those of Appendix~\ref{s:appendix} the vanishing from $C_0^\star$ on gives $G(k)\le(C_0^\star+o(1))k$
(Theorem~\ref{thm:Amain}), and with those of Appendices~\ref{s:appE} and~\ref{s:appLim} the vanishing from
$C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ on gives $G(k)\le(C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+o(1))k$
(Theorem~\ref{thm:Qmain}(ii)).

Near the point at which the entries vanish, however, they are so small (item~(d)) that the balance is not trivial.
The function $z\,\mathcal{G}_\infty(z)$ is concave, and $d_\infty(v)=\sup_z\bigl(z\,\mathcal{G}_\infty(z)-vz\bigr)$ is
its Legendre transform; by duality, we have
\[
\min_{v\ge0}\bigl(vk+9.027901\,k^2d_\infty(v)\bigr)=k\,\mathcal{G}_\infty(\tau_k)=C_0k-(1.8827\ldots+o(1))\sqrt k ;
\]
the minimum is attained at $v=C_0-(2.82+o(1))/\sqrt k$, where the entry is positive. Numerically, the minimum minus
$C_0k$ is $-19.28$, $-59.98$ and $-188.71$ for $k=10^2$, $10^3$ and $10^4$, and $-19.10$, $-59.80$ and $-188.53$ with
$d_\infty^\star$ and $C_0^\star$; with $d_\infty^{\mathrm Q}$, $C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ and the
number $8.8803$ of Lemma~\ref{lem:Eck}(ii) in place of $9.027901$ it is $-19.2$, $-60.3$ and $-190.1$. This is the
mechanism of \S\ref{ss:origin} and of \eqref{eq:rst}: the moment of order
$r$ is used with a positive exponent $b$, and $t>b/\tau_k$. So the tabulated limits do contain a term of order
$\sqrt k$. For finite $k$ the largest step $\Theta$ and the rounding of moduli change it (\S\ref{ss:origin}); the
terms $1.572\sqrt k$ of Theorem~\ref{thm:main}, $-0.9856\sqrt k$ of Theorem~\ref{thm:Amain} and $-1.0186\sqrt k$ of
Theorem~\ref{thm:Elarge} are of this kind.

(g) \emph{What matters for the fractional parts.} In the same way, let $\sigma$ be the exponent of
Lemma~\ref{lem:BWthm} that is formed with a moment of order $u=vk$, where $v\ge4$, and a weight-uniform admissible
exponent $\Delta_u=kd$. Then
\[
\frac{1}{\sigma k}=v+4.5139505\,(1+kd) .
\]
With the classical exponents the least value of $v+4.5139505(1+k\mathrm{e}^{1-v})$ is attained at
$v=1+\log(4.5139505\,k)$, and it is $\log k+2+\log4.5139505+4.5139505=\log k+8.02112\ldots$; this is the exponent of
\cite{BW2025} that is displayed in \S\ref{ss:results}. With the exponents of Corollary~\ref{cor:moment} one may take
$v$ near $C_0$ with $kd\to0$, which gives $1/\sigma=(C_0+4.51395\ldots+o(1))k$ and Theorem~\ref{thm:frac}; with those
of Appendix~\ref{s:appendix} one obtains $C_0^\star$ in place of $C_0$, and Theorem~\ref{thm:Afrac}; with those of
Appendix~\ref{s:appE}, which also enlarge the exponent of Weyl type (item~(h)), one obtains $C_0^\star-\mathfrak{c}$
and $\frac12\cdot8.8803$ in place of $C_0$ and $4.51395\ldots$, and Theorem~\ref{thm:Eall}(iii); with those of the
fourth column, and with the exponent of Weyl type that they give, one obtains $C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$
and $\frac12\kappa^{\mathrm Q}=4.435445\ldots$, and Theorem~\ref{thm:Dfrac}(ii). At the second
order the Legendre transform enters again:
\begin{align*}
\min_{v\ge4}\bigl(v+4.5139505\,(1+kd_\infty(v))\bigr)k&=k\bigl(\mathcal{G}_\infty(2\tau_k)+4.5139505\bigr)\\
&=(C_0+4.5139505)k-(2.66+o(1))\sqrt k ;
\end{align*}
numerically, the minimum minus $(C_0+4.5139505)k$ is $-27.56$, $-85.09$ and $-267.14$ for $k=10^2$, $10^3$ and $10^4$.
In Theorem~\ref{thm:fracexplicit} the choice $b=4/(9.027901\,\Theta)$ means that the moment of order $2s_0$ is used
through the supporting line of $kz\,\mathcal{G}(z)$ at the same point $z=2\tau_k$, in the limit
$\delta_0,\varepsilon_2\to0$ (Corollary~\ref{cor:moment} and \eqref{eq:astar}).

(h) \emph{The exponent of Weyl type.} The exponent $\tau_k$, on which the pruning rests, uses the table near $v=2$:
the term of the number $\tau(k)$ of \textup{(B1)} that belongs to $w$ is $(1-2d)/(kv^2)$ with $v=2w/k$ and $d$ a
normalised exponent for $v$ (\S\ref{ss:decide}). With the first column its largest value over real $v$, namely
$1/(9.026725\ldots k)$, is attained at $v=1.98464\ldots$, where the first three columns agree; for $v\ge v_c$ it is
at most $1/(v_c^2k)<1/(9.52\,k)$ whatever $d\ge0$ is (Proposition~\ref{prop:exponents}(ii)); and for $v_c^\star\le
v\le v_c$, where the third column may differ from the first two, their entries are at least $0.109$, so that the term
is less than $1/(11.4\,k)$. So the second and third columns do not improve $\tau_k$. The fourth does, because the
differencing step of Appendix~\ref{s:appE} improves the moments of order about $2k$: with $d_\infty^{\mathrm Q}$ the
largest value is $1/(8.870890\ldots k)$, attained at $v=1.9596\ldots$, and with the exponents
$\mathfrak{d}((v+\mathfrak{c})k)$ of Theorem~\ref{thm:Eexp} for even $k$ it is $1/(8.880123\ldots k)$, at
$v=1.9611\ldots$. This is the source of the number $\kappa_k^{\mathrm E}\le8.8803$ of \S\ref{ss:Eexp}; it enters the
terms of lower order in Theorem~\ref{thm:Elarge} and the leading constant of Theorem~\ref{thm:Eall}(iii) (item~(g)).
The number $8.870890\ldots$ is the constant $\kappa^{\mathrm Q}$ of \S\ref{ss:Dfrac}: it is the limit constant of the
unlocalised bound of Theorem~\ref{thm:Dfrac}(i), and it enters part~(ii) of that theorem as $\kappa_k^{\mathrm E}$
enters
Theorem~\ref{thm:Eall}(iii).

In short, the entries for $v\le v_c$ show that the method of this paper gives nothing new for moments of order up to
$3.0861\ldots k$, and those for $v\le v_c^\star$ show the same for the refinement of Appendix~\ref{s:appendix} up to
$2.9980\ldots k$; those for larger $v<C_0^\star$ show an improvement of the mean values, which does not affect the
leading constants of this paper and enters only at the second order, through the small entries just below the point
of vanishing (items~(f) and~(g)); and the point at which the entries vanish, namely $C_0$ or $C_0^\star$, is the leading
constant in Theorems~\ref{thm:main}, \ref{thm:mv}, \ref{thm:Amain} and~\ref{thm:Amv}, and, increased by
$\frac12\cdot9.027901$, in Theorems~\ref{thm:frac} and~\ref{thm:Afrac}. The fourth column is smaller at every order:
up to the order $2.9809\ldots k$ by the differencing step of Appendix~\ref{s:appE}, which also enlarges the exponent
of Weyl type (item~(h)), and beyond it by that step together with the steps of \S\S\ref{s:appF}--\ref{s:appP}; its
point of vanishing, $C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}=6.19750\ldots$, is the leading constant in
Theorem~\ref{thm:Qmain}(ii), and Theorem~\ref{thm:Duniform} gives $G(k)<6.1976\,k$ for every $k$; increased by
$\frac12\kappa^{\mathrm Q}=4.435445\ldots$, it is the limit constant of Theorem~\ref{thm:Dfrac}(ii) on small fractional
parts.

\subsubsection{Computation}\label{ss:Bcomp}
The functions $\theta^*$, $\theta^\star$ and $\theta^{\mathrm P}$ are piecewise linear (Lemma~\ref{lem:theta}(ii),
the formulae after Lemma~\ref{lem:Alimit}, and \S\ref{ss:Presult}), so that the integrals of $1/(s\,\theta(s))$ are
given in closed form on each piece by the formula of Lemma~\ref{lem:I}(ii), which holds for any piecewise linear
function in place of $\theta^*$. The entries were computed by the script \texttt{admissible\_tables.py}, which is
supplied with the program (\S\ref{ss:numerics}). It forms the pieces in exact rational arithmetic, those of
$\theta^\star$ and $\theta^{\mathrm P}$ with the functions of the program, on the bands with $D\le3000$, $D\le1500$
and $D\le600$, respectively, and it evaluates the integrals over them in decimal arithmetic with $60$ digits. Only
the pieces above the point $2z$ are needed, since
$\mathcal{G}_\infty(z)=\Psi(\frac1{10})+2\int_{2z}^{1/5}\mathrm{d}s/(s\,\theta^*(s))$ for $z<\frac1{10}$, and
similarly for $\mathcal{G}_\infty^\star$ and $\mathcal{G}_\infty^{\mathrm Q}$; so the constants $C_0$, $C_0^\star$
and $C_0^{\mathrm P}$ enter only through the entries $0$, which are exact by Lemmas~\ref{lem:Bprop}(iv)
and~\ref{lem:BQ}(iii). For $v_c<v<C_0$ the supremum of $h$ is attained at a point $z<\frac1{10}$ at which the right
derivative of the concave function $h$ changes sign (proof of Lemma~\ref{lem:Bprop}), and the same holds for
$h^\star$ and $h^{\mathrm Q}$, with a point $z<\frac{41}{382}$, when $v_c^\star<v<C_0^\star$ and
$v_c^{\mathrm Q}<v<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$, respectively; the script checks that $\theta^*$,
$\theta^\star$ and $\theta^{\mathrm P}$ are nonincreasing on the pieces that it uses, so that $h$, $h^\star$ and
$h^{\mathrm Q}$ are concave there. The point is located by bisection, and the supremum is bounded above by
$h(z_a)+h'(z_a)(z_b-z_a)$ on the final interval $[z_a,z_b]$. For smaller $v$ the entries are the numbers
$\mathfrak{d}(vk)$, $\mathfrak{d}((v+\mathfrak{c}^{\mathrm Q})k)$ and $\mathfrak{d}^{\mathrm Q}(vk)$ of
Lemmas~\ref{lem:Bprop}(ii) and~\ref{lem:BQ}(ii), computed by Newton's method and by bisection, with $\mathfrak{T}$ in
closed form. As a check, each value is compared with the maximum of the corresponding function over $60000$ values of
$z$: it is never smaller, and it exceeds that maximum by at most $8\cdot10^{-8}$, because the supremum is attained
between two of these points. Apart from the exact values $1$ at $v=0$, no unrounded value lies within
$4\cdot10^{-10}$ of a rounding boundary, which is far more than the error of the computation; the closest is
$d_\infty^{\mathrm Q}(1.4)=0.4290380004\ldots$. The entries of the first three columns agree with those of an
earlier, independent computation in floating point arithmetic with $2\cdot10^6$ pieces, in which the series of
Lemma~\ref{lem:I}(i) and of \eqref{eq:Astar} were summed and the values $I(\frac15)=1.058004862\ldots$ and
$I^\star(\frac{41}{191})=1.050658533\ldots$ were found to agree with $\Lambda$ and $\Lambda^\star$.
Figure~\ref{fig:B} is drawn from the same functions.

\begin{table}[p]
\small
\caption{The functions of \S\ref{ss:Bdef} for $0\le v\le7$: the classical normalised exponent $\mathfrak{d}(vk)$, the
limit $d_\infty(v)$ of the exponents of Corollary~\ref{cor:moment} with the potential of \S\ref{s:pot}
(Lemma~\ref{lem:Blimit}), and its analogues $d_\infty^\star(v)$ for Appendix~\ref{s:appendix} and
$d_\infty^{\mathrm Q}(v)$ for Appendices~\ref{s:appE} and~\ref{s:appLim}. The entries are rounded upwards in the sixth
decimal place, and an entry $0$ is exact.}\label{tab:B1}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccc@{\hspace{1.6em}}ccccc@{}}
\toprule
$v$ & $\mathfrak{d}(vk)$ & $d_\infty(v)$ & $d_\infty^\star(v)$ & $d_\infty^{\mathrm Q}(v)$ & $v$ &
$\mathfrak{d}(vk)$ & $d_\infty(v)$ & $d_\infty^\star(v)$ & $d_\infty^{\mathrm Q}(v)$\\
\midrule
$0.0$ & $1.000000$ & $1.000000$ & $1.000000$ & $1.000000$ & $3.6$ & $0.069301$ & $0.066985$ & $0.066390$ & $0.065001$\\
$0.1$ & $0.950631$ & $0.950631$ & $0.950631$ & $0.950437$ & $3.7$ & $0.063097$ & $0.060090$ & $0.059357$ & $0.058066$\\
$0.2$ & $0.902542$ & $0.902542$ & $0.902542$ & $0.901845$ & $3.8$ & $0.057417$ & $0.053726$ & $0.052826$ & $0.051630$\\
$0.3$ & $0.855763$ & $0.855763$ & $0.855763$ & $0.854359$ & $3.9$ & $0.052224$ & $0.047795$ & $0.046785$ & $0.045682$\\
$0.4$ & $0.810323$ & $0.810323$ & $0.810323$ & $0.808101$ & $4.0$ & $0.047479$ & $0.042275$ & $0.041227$ & $0.040215$\\
$0.5$ & $0.766249$ & $0.766249$ & $0.766249$ & $0.763181$ & $4.1$ & $0.043147$ & $0.037174$ & $0.036139$ & $0.035216$\\
$0.6$ & $0.723565$ & $0.723565$ & $0.723565$ & $0.719689$ & $4.2$ & $0.039196$ & $0.032496$ & $0.031508$ & $0.030663$\\
$0.7$ & $0.682295$ & $0.682295$ & $0.682295$ & $0.677704$ & $4.3$ & $0.035594$ & $0.028239$ & $0.027216$ & $0.026425$\\
$0.8$ & $0.642457$ & $0.642457$ & $0.642457$ & $0.637287$ & $4.4$ & $0.032313$ & $0.024398$ & $0.023300$ & $0.022584$\\
$0.9$ & $0.604069$ & $0.604069$ & $0.604069$ & $0.598484$ & $4.5$ & $0.029325$ & $0.020960$ & $0.019828$ & $0.019195$\\
$1.0$ & $0.567144$ & $0.567144$ & $0.567144$ & $0.561329$ & $4.6$ & $0.026607$ & $0.017892$ & $0.016778$ & $0.016214$\\
$1.1$ & $0.531692$ & $0.531692$ & $0.531692$ & $0.525839$ & $4.7$ & $0.024134$ & $0.015136$ & $0.014020$ & $0.013499$\\
$1.2$ & $0.497720$ & $0.497720$ & $0.497720$ & $0.492035$ & $4.8$ & $0.021887$ & $0.012633$ & $0.011492$ & $0.011024$\\
$1.3$ & $0.465228$ & $0.465228$ & $0.465228$ & $0.459798$ & $4.9$ & $0.019845$ & $0.010403$ & $0.009313$ & $0.008915$\\
$1.4$ & $0.434216$ & $0.434216$ & $0.434216$ & $0.429039$ & $5.0$ & $0.017990$ & $0.008497$ & $0.007451$ & $0.007095$\\
$1.5$ & $0.404674$ & $0.404674$ & $0.404674$ & $0.399749$ & $5.1$ & $0.016305$ & $0.006819$ & $0.005799$ & $0.005495$\\
$1.6$ & $0.376593$ & $0.376593$ & $0.376593$ & $0.371916$ & $5.2$ & $0.014776$ & $0.005330$ & $0.004437$ & $0.004178$\\
$1.7$ & $0.349954$ & $0.349954$ & $0.349954$ & $0.345524$ & $5.3$ & $0.013389$ & $0.004098$ & $0.003280$ & $0.003070$\\
$1.8$ & $0.324738$ & $0.324738$ & $0.324738$ & $0.320549$ & $5.4$ & $0.012130$ & $0.003042$ & $0.002346$ & $0.002173$\\
$1.9$ & $0.300918$ & $0.300918$ & $0.300918$ & $0.296966$ & $5.5$ & $0.010988$ & $0.002180$ & $0.001604$ & $0.001469$\\
$2.0$ & $0.278465$ & $0.278465$ & $0.278465$ & $0.274744$ & $5.6$ & $0.009953$ & $0.001495$ & $0.001036$ & $0.000933$\\
$2.1$ & $0.257344$ & $0.257344$ & $0.257344$ & $0.253848$ & $5.7$ & $0.009014$ & $0.000968$ & $0.000617$ & $0.000544$\\
$2.2$ & $0.237517$ & $0.237517$ & $0.237517$ & $0.234240$ & $5.8$ & $0.008163$ & $0.000576$ & $0.000328$ & $0.000280$\\
$2.3$ & $0.218944$ & $0.218944$ & $0.218944$ & $0.215877$ & $5.9$ & $0.007392$ & $0.000306$ & $0.000147$ & $0.000119$\\
$2.4$ & $0.201579$ & $0.201579$ & $0.201579$ & $0.198715$ & $6.0$ & $0.006694$ & $0.000136$ & $0.000048$ & $0.000035$\\
$2.5$ & $0.185375$ & $0.185375$ & $0.185375$ & $0.182706$ & $6.1$ & $0.006060$ & $0.000044$ & $0.000008$ & $0.000005$\\
$2.6$ & $0.170285$ & $0.170285$ & $0.170285$ & $0.167802$ & $6.2$ & $0.005487$ & $0.000007$ & $0.000001$ & $0$\\
$2.7$ & $0.156257$ & $0.156257$ & $0.156257$ & $0.153951$ & $6.3$ & $0.004967$ & $0.000001$ & $0$ & $0$\\
$2.8$ & $0.143240$ & $0.143240$ & $0.143240$ & $0.141102$ & $6.4$ & $0.004497$ & $0$ & $0$ & $0$\\
$2.9$ & $0.131181$ & $0.131181$ & $0.131181$ & $0.129203$ & $6.5$ & $0.004071$ & $0$ & $0$ & $0$\\
$3.0$ & $0.120029$ & $0.120029$ & $0.120029$ & $0.118197$ & $6.6$ & $0.003685$ & $0$ & $0$ & $0$\\
$3.1$ & $0.109731$ & $0.109728$ & $0.109615$ & $0.107884$ & $6.7$ & $0.003335$ & $0$ & $0$ & $0$\\
$3.2$ & $0.100236$ & $0.100075$ & $0.099812$ & $0.098162$ & $6.8$ & $0.003019$ & $0$ & $0$ & $0$\\
$3.3$ & $0.091493$ & $0.090972$ & $0.090614$ & $0.089030$ & $6.9$ & $0.002732$ & $0$ & $0$ & $0$\\
$3.4$ & $0.083455$ & $0.082422$ & $0.082009$ & $0.080476$ & $7.0$ & $0.002473$ & $0$ & $0$ & $0$\\
$3.5$ & $0.076073$ & $0.074427$ & $0.073939$ & $0.072465$ & & & & &\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\small
\caption{As Table~\ref{tab:B1}, for $3\le v\le6.4$ with step $0.05$. The first two columns agree for
$v\le v_c=3.0861\ldots$, and the third agrees with them for $v\le v_c^\star=2.9980\ldots$; the third is smaller than
the second for $v_c^\star<v<C_0$, and the fourth is smaller than the third for $v<C_0^\star$. The last three columns
vanish for $v\ge C_0=6.313234\ldots$, $v\ge C_0^\star=6.219627\ldots$ and
$v\ge C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}=6.19750\ldots$, respectively.}\label{tab:B2}
\setlength{\tabcolsep}{4pt}
%
\end{center}
\caption{The functions of \S\ref{ss:Bdef} and the lower bound $\max\{0,1-\frac v2\}$ of
\S\ref{ss:Bmeaning}(b): (a) on a linear scale, for $0\le v\le7$; (b) on a logarithmic scale, for $2\le v\le7$,
where the curves for $d_\infty$, $d_\infty^\star$ and $d_\infty^{\mathrm Q}$ are drawn down to the value $10^{-7}$;
(c) the same for $5.9\le v\le6.35$, near the points at which these three functions vanish. The curves of
$\mathfrak{d}(vk)$, $d_\infty$ and $d_\infty^\star$ coincide for $v\le v_c^\star=2.9980\ldots$, the first two for
$v\le v_c$, and $d_\infty^\star<d_\infty$ for $v_c^\star<v<C_0$. The function $d_\infty^{\mathrm Q}$ is smaller than
the other three for $0<v<C_0^\star$, but in (a) and (b) its curve can hardly be told from that of $d_\infty^\star$.
The last three functions vanish for $v\ge C_0$, $v\ge C_0^\star$ and $v\ge C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$,
respectively.}\label{fig:B}
\end{figure}

\clearpage
\section{Classical Weyl sums on the minor arcs}\label{s:appC}
\emph{Final results.} The results of this appendix are Theorem~\ref{thm:Cmain} in \S\ref{ss:Cresults} and the tables
of permissible exponents for $k=13$ and $k=7$ in \S\ref{ss:Ctables} (Propositions~\ref{prop:C13}
and~\ref{prop:C7}). All the bounds of Theorem~\ref{thm:Cmain} are lowered in Appendix~\ref{s:appSmall}, which builds
on the arguments of this appendix and on its table for $k=13$.

In the second case of Theorem~\ref{thm:Arec} the number of variables is decided on the arcs of height at least
$P^{1/2}$, where the moments of $f$ are controlled by the potential and by the bound of Weyl type
(Lemma~\ref{lem:Atrunc} and Proposition~\ref{prop:Aprune}). For the classical Weyl sum a much sharper estimate is
available there: by \cite[Lemma~3.1]{Woo2016}, which rests on \cite[Theorem~2.1]{Woo2012} and on the main conjecture in
Vinogradov's mean value theorem \cite{BDG2016}, the moment of order $k(k+1)$ of the classical Weyl sum over the minor
arcs is smaller than its moment over $\mathbb{T}$ by a factor $P^{1-\varepsilon}$. In this appendix the two estimates
are combined by H\"older's inequality, as in \cite[Lemma~3.2]{Woo2016}, with classical variables in place of some of
the smooth ones. To this end the potential of the proof of Theorem~\ref{thm:Arec} is freed from the sequence
$c_0<c_1<\dots<c_n$ (\S\ref{ss:Cpot}), and Lemma~\ref{lem:Atrunc} and Proposition~\ref{prop:Aprune} are extended to
moments whose order lies below the threshold $k\,\mathcal{G}(z_*)$ (\S\S\ref{ss:Ctrunc} and~\ref{ss:Csmooth}). The
resulting estimate applies to all large natural numbers and, by Bessel's inequality, to almost all of them
(\S\ref{ss:Ccombined}). We also record two tables of permissible exponents, for $k=7$ and $k=13$, that improve on
those of \cite{VW2000} (\S\ref{ss:Ctables}).

\subsection{Results}\label{ss:Cresults}
\begin{theorem}\label{thm:Cmain}
One has $G(8)\le37$, $G(9)\le44$, $G(10)\le50$ and $G(13)\le69$. Moreover $G^+(7)\le16$, $G^+(9)\le22$ and
$G^+(10)\le25$, and for $k=8$ the conclusions of Theorem~\textup{\ref{thm:almostexplicit}(ii)} hold with $\ell=19$.
\end{theorem}

The bounds for $G(8)$, $G(9)$ and $G(10)$ follow from Theorem~\ref{thm:Cmixed} below, and the remaining assertions,
except the bound for $G(13)$, from Theorem~\ref{thm:Calmost}, in both cases with the tables of \cite{VW2000}
(Corollary~\ref{cor:Cvw}). The bound for $G(13)$ follows from Theorem~\ref{thm:Arec}, applied with a table of
permissible exponents that improves on that of \cite{VW2000} for $3\le s\le29$ (Proposition~\ref{prop:C13}). That
table rests on a certification in exact rational arithmetic, which is described in \S\ref{ss:Ctables}; its
certificates are supplied with the program, with a checker of their own. The bound for $G(13)$ depends on them,
whereas the other assertions of Theorem~\ref{thm:Cmain} depend only on the tables of \cite{VW2000} and on the
program.
Table~\ref{tab:Ccompare} compares these bounds with those of Theorems~\ref{thm:Aall} and~\ref{thm:Aalmost}, with
those of \cite{Woo2016,BW2023} and with those of Davidson \cite[Table~1]{Dav2026}. For $k=7$, Theorem~\ref{thm:Cmixed}
gives $G(7)\le31$, which is the bound of \cite{Woo2016}; for $k=11$, $12$, $14$ and $15$, and for $k=13$ beyond
Proposition~\ref{prop:C13}, the classical variables give nothing (Remark~\ref{rem:Csmall}). In
Appendix~\ref{s:appSmall} the estimate for the classical Weyl sum is sharpened on the sets on which $f$ is large, and,
with further devices, all the bounds for $G(k)$ in Theorem~\ref{thm:Cmain} are lowered: to $G(8)\le33$, $G(9)\le39$,
$G(10)\le44$ and $G(13)\le62$ (see the first table of \S\ref{ss:results}), and so
are its bounds for $G^+(k)$, to $G^+(7)\le15$, $G^+(9)\le21$ and $G^+(10)\le24$, with $\ell=18$ for $k=8$
(Theorem~\ref{thm:Gmain}). We keep Theorem~\ref{thm:Cmain}, because
the arguments by which it is proved are the basis of Appendix~\ref{s:appSmall}.

Theorem~\ref{thm:Cmixed} represents a large integer $N$ as a sum of $t$ $k$-th powers of integers in $[1,P]$ and $s$
$k$-th powers of elements of $\mathcal{A}(P,R)$. On the arcs of height at least $P^{1/2}$, H\"older's inequality
separates the two kinds of variables. The moment of order $k(k+1)$ of the classical sum saves a factor
$P^{1-\varepsilon}$ on the arcs of height greater than $P$. With $\omega:=t/(k(k+1))$, the moment of order
$v:=s/(1-\omega)$ of $f$ exceeds $P^{v-k}$ by at most $P^{E+\varepsilon}$ on these arcs, where
$E=\sup_{\lambda\ge z_*}\lambda(k\,\mathcal{G}(\lambda)-v)$. The resulting condition is $(1-\omega)E<\omega$; for
$t=0$ it would be the condition $k\,\mathcal{G}(z_*)<s$ of the proof of Theorem~\ref{thm:Arec}.

\begin{table}[ht]
\caption{Upper bounds for $G(k)$ and $G^+(k)$ when $7\le k\le15$. The columns headed `A' contain the bounds of
Theorems~\ref{thm:Aall} and~\ref{thm:Aalmost} (Table~\ref{tab:Arecsmall}); `before' contains the bounds of
\cite[Theorem~1.1]{Woo2016} for $k\le13$ and of \cite[Theorem~1.3]{BW2023} for $k=14$ and $15$; `D' contains the
bounds of \cite[Table~1]{Dav2026}; and `C' those of this appendix. For $k=8$ the entries for $G^+(k)$ are the numbers
$\ell$ that are admissible in Theorem~\ref{thm:almostexplicit}(ii), or in the result of \cite{Dav2026} for a related
set of residue classes.}\label{tab:Ccompare}
\begin{tabular}{@{}rrrrrcrrr@{}}
\toprule
 & \multicolumn{4}{c}{$G(k)$} & & \multicolumn{3}{c}{$G^+(k)$}\\
\cmidrule{2-5}\cmidrule{7-9}
$k$ & A & before & D & C & & A & D & C\\
\midrule
7 & 33 & 31 & -- & 31 & & 17 & -- & 16\\
8 & 39 & 39 & 38 & 37 & & 20 & 20 & 19\\
9 & 45 & 47 & 44 & 44 & & 23 & 23 & 22\\
10 & 51 & 55 & 51 & 50 & & 26 & 26 & 25\\
11 & 57 & 63 & 57 & 57 & & 29 & 29 & 29\\
12 & 63 & 72 & 64 & 63 & & 32 & 33 & 32\\
13 & 70 & 81 & 70 & 69 & & 35 & 36 & 35\\
14 & 76 & 89 & 77 & 76 & & 38 & 39 & 38\\
15 & 82 & 97 & 83 & 82 & & 41 & 42 & 41\\
\bottomrule
\end{tabular}
\end{table}

Throughout this appendix $k\ge6$, and $(\Psi^\circ,\tau^\circ)$ is the second pair of \S\ref{ss:Apot}, formed with a
table $\lambda_0,\dots,\lambda_S$ of permissible exponents that satisfies (V1)--(V3) with $S$ in place of $S_k$, and
with a number $T_k$ as in Lemma~\ref{lem:Ctables}; tables other than those of \cite{VW2000} are admitted by that
lemma, and in all cases $\tau^\circ<\frac1{40}$ and $\zeta^\circ=\frac15$. We fix $c_0\in(0,\tau^\circ)$ and put
$\Theta:=\theta_k(2c_0)$. As $2c_0<\frac18$, Lemma~\ref{lem:Asaving}(iii) gives $\Theta\ge\frac94$, and
$\sigma_k(\Theta)\ge2c_0>0$, because $\sigma_k$ is left-continuous. So the paragraph of \S\ref{ss:Apot} on the
parameters applies with this $\Theta$: the parameters $\delta_0$, $\varepsilon_2$, $\gamma$, $\varepsilon$ and $\eta$,
the functions $M(\cdot)$ and $\theta(\cdot)$, and the number $u_\Theta$ are as there.

\subsection{Potentials with a free switch point}\label{ss:Cpot}
As in the proof of Theorem~\ref{thm:Arec}, we put, for $0<v\le\frac15$ and $0<z\le\frac15$,
\[
S(v):=\frac v{1-\theta(v)/((1+\varepsilon_2)k)},\qquad
\underline{S}(z):=\inf\bigl\{S(v):\ z\le v\le\tfrac15\bigr\}.
\]
The proof of \eqref{eq:Astep1} that is given there uses only these definitions. So \eqref{eq:Astep1} holds for
$0<z<z'\le\frac15$, and in particular $\underline{S}$ is nondecreasing and continuous on $(0,\frac15]$.

\begin{definition}\label{def:Cpot}
Let $z_0\in[c_0,\frac1{10})$. The \emph{potential with switch point} $z_0$ is the function
$\mathcal{G}=\mathcal{G}_{z_0}$ on $(0,\infty)$ given by $\mathcal{G}(z):=\Psi^\circ(z)$ for $z\ge z_0$ and
\begin{equation}\label{eq:Cpot}
\mathcal{G}(z):=\max\Bigl\{\Psi^\circ(z_0),\ \frac2k+\mathcal{G}\bigl(\underline{S}(z)\bigr)\Bigr\}\qquad(0<z<z_0).
\end{equation}
\end{definition}
By \eqref{eq:Astep1} one has $\underline{S}(z)\ge z/(1-\frac1{2k})$, so that \eqref{eq:Cpot} defines $\mathcal{G}$
successively on the intervals $[z_0(1-\frac1{2k})^m,\infty)$ with $m=1,2,\dots$. When $z_0$ is the number $z_0$ of the proof of Theorem~\ref{thm:Arec}, the function $\mathcal{G}_{z_0}$ is the potential that is constructed there.

\begin{lemma}\label{lem:Cpot}
Let $z_0\in[c_0,\frac1{10})$, and suppose that
\begin{equation}\label{eq:Cswitch}
\Psi^\circ(z_0)-\Psi^\circ\bigl(\underline{S}(z_0)\bigr)\ge\frac2k .
\end{equation}
Then $\mathcal{G}=\mathcal{G}_{z_0}$ is continuous and nonincreasing on $(0,\infty)$, and with
$L_0:=\Psi^\circ(z_0)-2$ one has
\begin{equation}\label{eq:CLip}
0\le\mathcal{G}(z)-\mathcal{G}(z')\le L_0\log\frac{z'}z\qquad(0<z<z'\le\tfrac15).
\end{equation}
Moreover $\theta(z_0)\ge\frac32$, and $\mathcal{G}$ satisfies \textup{(G1)--(G3)} of Lemma~\textup{\ref{lem:Apot}}
with $u:=c_0$ and this $z_0$. Thus Lemma~\textup{\ref{lem:Apot}} applies to $\mathcal{G}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Asaving}(iii), we have $\sigma_k(\frac32)\ge\frac14$; so $\theta_k(t)\ge\frac32$ for $0<t\le\frac14$.
As $2z_0/(1-\delta_0)<\frac14$ and $\Theta\ge\frac94$, it follows from \eqref{eq:Athetaz} that
$\theta(z_0)\ge\frac32$.

On $[z_0,\infty)$ the function $\mathcal{G}=\Psi^\circ$ is continuous and decreasing, by
Lemma~\ref{lem:Ainputs}(i), and $L_0\ge0$, because $\Psi^\circ\ge2$ on $(0,\frac15]$. For $z_0\le z<z'\le\frac15$ we
have
\[
\Psi^\circ(z)-\Psi^\circ(z')=\int_z^{z'}\mathfrak{g}^\circ(v)\,\frac{\mathrm{d}v}v\le L_0\log\frac{z'}z,
\]
because $\mathfrak{g}^\circ(v)\le\Psi^\circ(v)-2\le L_0$ for almost all $v\in(z_0,\frac15)$, by \eqref{eq:Agcirc}.
Next, the function $\underline{S}$ is continuous and $\underline{S}(z_0)>z_0$, so that $\underline{S}(z)>z_0$ for all $z<z_0$
close to $z_0$. For these $z$, the definition \eqref{eq:Cpot} gives
$\mathcal{G}(z)=\max\{\Psi^\circ(z_0),\frac2k+\Psi^\circ(\underline{S}(z))\}$, and this tends to $\Psi^\circ(z_0)$ as
$z\to z_0$, by \eqref{eq:Cswitch}. So $\mathcal{G}$ is continuous at $z_0$.

Now let $z_1\le z_0$, and suppose that $\mathcal{G}$ is continuous and nonincreasing on $[z_1,\infty)$ and satisfies
\eqref{eq:CLip} for $z_1\le z<z'\le\frac15$. For $z_1(1-\frac1{2k})\le z<z_0$, the relation \eqref{eq:Astep1} gives
$z_1\le\underline{S}(z)\le2z<\frac15$. Hence $z\mapsto\mathcal{G}(\underline{S}(z))$ is continuous and nonincreasing
on this range, and for $z<z'$ in it
\[
\mathcal{G}\bigl(\underline{S}(z)\bigr)-\mathcal{G}\bigl(\underline{S}(z')\bigr)\le
L_0\log\frac{\underline{S}(z')}{\underline{S}(z)}\le L_0\log\frac{z'}z,
\]
again by \eqref{eq:Astep1}. These properties are preserved when $\frac2k$ is added and the maximum with the constant
$\Psi^\circ(z_0)$ is taken. Together with the continuity at $z_0$, and adding the bounds \eqref{eq:CLip} for the pairs
$z,z_0$ and $z_0,z'$ when $z<z_0<z'$, we obtain the same properties on $[z_1(1-\frac1{2k}),\infty)$. Starting from
$z_1=z_0$, induction gives them on $(0,\infty)$.

It remains to verify the hypotheses of Lemma~\ref{lem:Apot}. We have $0<c_0\le z_0<\frac1{10}=\frac12\zeta^\circ$ and
$\theta(z_0)\ge\frac32$, and (G1) holds by definition. By \eqref{eq:CLip} and Lemma~\ref{lem:Ainputs}(i), the function $\mathcal{G}$ is locally Lipschitz continuous, and \eqref{eq:CLip} gives
$-z\,\mathcal{G}'(z)\le L_0=\Psi^\circ(z_0)-2\le\mathcal{G}(z)-2$ for almost all $z\in(0,z_0)$, because
$\mathcal{G}\ge\Psi^\circ(z_0)$ on $(0,z_0)$. This is (G2). If $0<z<z_0$ and
$z'\ge z/(1-\theta(z)/((1+\varepsilon_2)k))=S(z)$, then $z'\ge\underline{S}(z)$, and as $\mathcal{G}$ is nonincreasing, the definition \eqref{eq:Cpot} gives $\mathcal{G}(z')\le\mathcal{G}(\underline{S}(z))\le\mathcal{G}(z)-\frac2k$. This
is (G3).
\end{proof}

This is the argument of the paragraphs headed `The potential' and `The induction' in the proof of
Theorem~\ref{thm:Arec}, where (R3) and \eqref{eq:Astep2} supply \eqref{eq:Cswitch}.

\begin{lemma}\label{lem:Cchain}
Let $0<z<z_0$. Put $x_0:=z$ and $x_{j+1}:=\underline{S}(x_j)$, and let $m$ be the least $j\ge1$ with $x_j\ge z_0$; it
exists, since $x_j\ge z(1-\frac1{2k})^{-j}$ as long as $x_{j-1}<z_0$. Then
\[
\mathcal{G}_{z_0}(z)=\frac{2(m-1)}k+\max\Bigl\{\Psi^\circ(z_0),\ \frac2k+\Psi^\circ(x_m)\Bigr\}.
\]
\end{lemma}
\begin{proof}
For $m=1$ this is \eqref{eq:Cpot}. For $m\ge2$ one has $x_1<z_0$, so that $\mathcal{G}_{z_0}(x_1)\ge\Psi^\circ(z_0)$
by \eqref{eq:Cpot}, and therefore $\mathcal{G}_{z_0}(z)=\frac2k+\mathcal{G}_{z_0}(x_1)$. The formula follows by
induction on $m$.
\end{proof}

\begin{corollary}\label{cor:Cthreshold}
Let $s\ge4k+1$ be an integer. Suppose that for some $\delta_0$ and $\varepsilon_2$ as in \eqref{eq:Aparams} there are
$z_0\in[c_0,\frac1{10})$ with \eqref{eq:Cswitch} and $z_*\in(c_0,\tau^\circ)$ with $k\,\mathcal{G}_{z_0}(z_*)<s$. Then
$G(k)\le s$.
\end{corollary}
\begin{proof}
In the proof of Theorem~\ref{thm:Arec} the potential enters only through Lemma~\ref{lem:Apot}, which applies to
$\mathcal{G}_{z_0}$ with $u=c_0$ by Lemma~\ref{lem:Cpot}, and through the inequality $k\,\mathcal{G}(z_*)<s$, which
follows there from \eqref{eq:AGc0}. Given these, the part of that proof that is headed `The circle method' applies;
it uses the hypothesis $\mathcal{Y}\ge4.19\,k$ only through the inequality $s\ge4k+1$, and it shows that $G(k)\le
s$.
\end{proof}

\begin{remark}\label{rem:Cthreshold}
In the proof of Theorem~\ref{thm:Arec} one has $z_0\in[c_{n-1},c_n)$ and $\Psi^\circ(z_0)=\Psi^\circ(c_n)+\frac2k$.
There (R3) and \eqref{eq:Astep2} give \eqref{eq:Cswitch}, the condition $c_n<\frac12\zeta^\circ$ in (R1) gives
$z_0<\frac1{10}$, and \eqref{eq:AGc0} gives $k\,\mathcal{G}(c_0)\le\mathcal{Y}$. In Corollary~\ref{cor:Cthreshold}
only $z_0<\frac1{10}$ is required, so that the last step may end beyond $\frac1{10}$. This lowers the threshold
slightly: for $k=8$ and the table of \cite{VW2000} one has $k\,\mathcal{G}_{z_0}(c_0)<38.104$ with $z_0=0.0804$,
whereas $\mathcal{Y}^{\mathrm{VW}}(8)=38.1574\ldots$ (Table~\ref{tab:Arecsmall}). For $7\le k\le15$ no integer of
Table~\ref{tab:Arecsmall} changes in this way: on a grid of switch points of relative step $0.004$ in
$[0.05,\frac1{10})$ the least value of $k\hat{\mathcal{G}}_0$ (see \S\ref{ss:Cnum}) lies between
$\mathcal{Y}^{\mathrm{VW}}(k)-0.11$ and $\mathcal{Y}^{\mathrm{VW}}(k)-0.05$; for instance, it is $32.016\ldots$ for $k=7$
and $69.043\ldots$ for $k=13$.
\end{remark}

\subsection{Truncated moments with an excess}\label{ss:Ctrunc}
Lemma~\ref{lem:Atrunc} remains valid whatever the sign of $s-k\,\mathcal{G}(z_*)$, if the saving $\xi z_*$ is
replaced by an excess $E$; only a factor $L$ is lost.

\begin{lemma}\label{lem:Ctrunc}
In the situation of \S\ref{s:circle}, with the parameters as in \S\ref{ss:Apot}, let $\mathcal{G}$ be a nonincreasing
function from $(0,\infty)$ to $[0,\infty)$ with $\mathcal{G}(z)=1/z$ for $z\ge\frac12$, let $0<u\le\frac12$, and put
\[
\Phi(x,\lambda):=k\lambda\,\mathcal{G}\bigl(\max\{\lambda,\gamma u\}/x\bigr)\quad(\lambda>0),\qquad\Phi(x,0):=0 .
\]
Suppose that the assertion of Proposition~\textup{\ref{prop:main}} holds with this function $\Phi$, and that for
$\gamma\le x\le1$ the function $\lambda\mapsto\Phi(x,\lambda)-2k\lambda$ is nondecreasing on $[0,\frac15x]$. Let
$s>2k$ and $0<z_*\le\frac15$ be real numbers, and put
\begin{equation}\label{eq:Cexcess}
E:=\sup_{\lambda\ge z_*}\lambda\bigl(k\,\mathcal{G}(\lambda)-s\bigr).
\end{equation}
Let $P^\gamma\le Y\le P$ and $a\in\mathcal{W}(Y)$, let $V>0$, and put $w:=\max\{1,VY^{z_*-1}\}$. Then, for large $P$, one has
\[
\int_{\mathbb{T}}|F_a(\alpha)|^s\,\mathbf{1}\bigl[|F_a(\alpha)|\le V\bigr]\,\mathrm{d}\alpha
\le\Bigl(sL+1+\frac{s\,w^{s-2k}}{s-2k}\Bigr)Y^{s-k+E}P^{4k\gamma+2\varepsilon}.
\]
\end{lemma}
The number $E$ is finite, because $\mathcal{G}$ is nonincreasing and $\lambda(k\,\mathcal{G}(\lambda)-s)=k-s\lambda$
for $\lambda\ge\frac12$; and $E\ge k-\frac12s$, as one sees by taking $\lambda=\frac12$. When $s>k\,\mathcal{G}(z_*)$,
every term in \eqref{eq:Cexcess} is at most $z_*(k\,\mathcal{G}(z_*)-s)$, so that $E=-\xi z_*$ with
$\xi:=s-k\,\mathcal{G}(z_*)$, and the bound is that of Lemma~\ref{lem:Atrunc}, with $sL+1$ in place of
$s\,w^{s-2k}/\xi$. The hypotheses on $\mathcal{G}$ hold for every function that satisfies the hypotheses of
Lemma~\ref{lem:Apot} with $u=c_0$: such a function is nonincreasing and agrees with $\Psi^\circ$ on $[z_0,\infty)$, one
has $\Psi^\circ(z)=1/z$ for $z\ge\frac12$, and parts~(i) and~(iii) of Lemma~\ref{lem:Apot} supply the other two
hypotheses.
\begin{proof}
Let $I$ be the integral, and write $Y=P^y$, so that $\gamma\le y\le1$. As in the proof of Lemma~\ref{lem:Atrunc}, with
$\lambda_V$ defined by $V=YP^{-\lambda_V}$ and with $\lambda^0:=\max\{\lambda_V,0\}$, we have
\[
I\le sL\,Y^{s-k}P^{4k\gamma+2\varepsilon}\int_{\lambda^0}^\infty P^{\Phi(y,\lambda)-s\lambda}\,\mathrm{d}\lambda .
\]
Let $\lambda_1:=z_*y$, so that $\lambda_1\le\frac15y$. If $\lambda\ge\frac12y$, then $\lambda\ge\frac12\gamma\ge
\gamma u$ and $\lambda/y\ge\frac12$, so that $\Phi(y,\lambda)=ky$; hence, as $E\ge k-\frac12s$, we have
\[
\int_{y/2}^\infty P^{\Phi(y,\lambda)-s\lambda}\,\mathrm{d}\lambda\le\frac{P^{y(k-s/2)}}{sL}\le\frac{P^{yE}}{sL} .
\]
If
$\lambda_1\le\lambda\le\frac12y$, then we have $\Phi(y,\lambda)\le k\lambda\,\mathcal{G}(\lambda/y)$, because
$\mathcal{G}$ is nonincreasing and $\max\{\lambda,\gamma u\}\ge\lambda$. With $\lambda':=\lambda/y\ge z_*$ this gives
$\Phi(y,\lambda)-s\lambda\le y\lambda'(k\,\mathcal{G}(\lambda')-s)\le yE$, so that the integral over this range is at
most $\frac12yP^{yE}\le P^{yE}$. If $\lambda^0\le\lambda\le\lambda_1$, the monotonicity hypothesis gives
$\Phi(y,\lambda)\le\Phi(y,\lambda_1)-2k(\lambda_1-\lambda)$, and the previous range, at $\lambda=\lambda_1$, gives
$\Phi(y,\lambda)-s\lambda\le yE+(s-2k)(\lambda_1-\lambda)$. Hence the integral over $[\lambda^0,\lambda_1]$ is at most
$P^{yE}P^{(s-2k)(\lambda_1-\lambda^0)}/((s-2k)L)$. Finally $P^{\lambda_1-\lambda^0}\le w$. Indeed, if
$\lambda^0=\lambda_V$, then $P^{\lambda_1-\lambda_V}=Y^{z_*}V/Y=VY^{z_*-1}$, and if $\lambda^0=0\ge\lambda_V$, then
$P^{\lambda_1}\le P^{\lambda_1-\lambda_V}$. Adding the three ranges, we find that the integral over $[\lambda^0,\infty)$ is at most
$P^{yE}(1+1/(sL)+w^{s-2k}/((s-2k)L))$, and $P^{yE}=Y^E$. The lemma follows.
\end{proof}

\subsection{The minor arcs for the smooth Weyl sum}\label{ss:Csmooth}
On the arcs of height at least $P^{1/2}$ the moment of order $s$ of $f$ exceeds $P^{s-k}$ by at most
$P^{E^++2\kappa}$, whatever the real number $s>2k$ is. The proof is that of Proposition~\ref{prop:Aprune}, with
Lemma~\ref{lem:Ctrunc} in place of Lemma~\ref{lem:Atrunc}. We use \textup{(C1)}--\textup{(C4)} of \S\ref{ss:Arec},
with the admissible exponents chosen as in Lemma~\ref{lem:Ainputs}(iii), so that $\tau(k)\ge\tau^\circ$.

\begin{proposition}\label{prop:Csmooth}
Let $\mathcal{G}$ satisfy the hypotheses of Lemma~\textup{\ref{lem:Apot}}, for some $z_0$, with $u=c_0$, and let
$\Phi$ be as in that lemma. Let $s>2k$ and $c_0<z_*<\tau^\circ$ be real numbers, let $E$ be given by
\eqref{eq:Cexcess}, and put $E^+:=\max\{E,0\}$. Let $\kappa>0$, suppose that
$(4k+s)\gamma+2\varepsilon\le\frac14\kappa$, and let $\eta$ be sufficiently small. Put $Q_1:=\frac12P^{k/2}R^{-k}$.
Then
\begin{equation}\label{eq:Csmooth}
\int_{\mathbb{T}\setminus\mathfrak{M}(Q_1;P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+E^++\kappa}\quad\text{and}\quad
\int_{\mathfrak{N}(Q';P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+E^++\kappa}
\end{equation}
for $P^{1/2}\le Q'\le Q_1$, and consequently
\[
\int_{\mathfrak{m}(Q)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{s-k+E^++2\kappa}\qquad(P^{1/2}\le Q\le P^{k/2}).
\]
\end{proposition}
When $s>k\,\mathcal{G}(z_*)$, and so $E<0$, the stronger bound of Proposition~\ref{prop:Aprune} is available;
Proposition~\ref{prop:Csmooth} is needed only below the threshold.
\begin{proof}
Put $\varepsilon_3:=\min\{\frac14\kappa,(\tau^\circ-z_*)/(2(k+2))\}$, and let $\eta$ be so small that
$\eta s\le\frac14\kappa$ and $k\eta<\tau^\circ-z_*$, and that \textup{(C1)}--\textup{(C4)} hold with this
$\varepsilon_3$. Put $\kappa_1:=\varepsilon_3+\eta s+(4k+s)\gamma+2\varepsilon$, so that $\kappa_1\le\frac34\kappa$.
Note that $E\le k$: by Lemma~\ref{lem:Apot}(i), applied with $x=1$, the function $\lambda\mapsto
k\lambda\,\mathcal{G}(\lambda)$ is nondecreasing for $\lambda\ge\gamma c_0$, and it equals $k$ for $\lambda\ge\frac12$;
as $z_*>c_0$, every term in \eqref{eq:Cexcess} is at most $k$.

\emph{Extreme arcs.} Let $\alpha\in\mathbb{T}\setminus\mathfrak{M}(Q_1;P)$. As in the proof of
Proposition~\ref{prop:Aprune}, \textup{(C4)} gives
\[
f(\alpha)\ll P^{1-\tau^\circ+(k/2+1)\varepsilon_3+k\eta/2}+P^{1/2+\varepsilon_3}.
\]
Here $(\frac12k+1)\varepsilon_3+\frac12k\eta<\frac34(\tau^\circ-z_*)$ and $z_*+\varepsilon_3<\frac12$. So
$|f(\alpha)|\le P^{1-z_*}$ when $P$ is large, and Lemma~\ref{lem:Ctrunc}, applied with $Y=P$, $V=P^{1-z_*}$ and the
indicator function of $\mathcal{A}(P,R)$ (so that $w=1$), gives
\begin{align*}
\int_{\mathbb{T}\setminus\mathfrak{M}(Q_1;P)}|f(\alpha)|^s\,\mathrm{d}\alpha&\le\int_{\mathbb{T}}|f(\alpha)|^s\,
\mathbf{1}\bigl[|f(\alpha)|\le P^{1-z_*}\bigr]\,\mathrm{d}\alpha\\
&\ll L\,P^{s-k+E+4k\gamma+2\varepsilon}\ll P^{s-k+E^++\kappa}.
\end{align*}

\emph{Arcs of intermediate height.} Let $P^{1/2}\le Q'\le Q_1$ and $M:=P(2Q')^{-2/k}R^{-1}$, and let $\pi$, $m$, $z$,
$Y:=P/(mz)$, $V:=C_4P^{\varepsilon_3}(P/m)^{1-\tau(k)}z^{-1/2}$ and the function $h$ be as in the proof of
Proposition~\ref{prop:Aprune}, so that $V_s(\pi,m,z)\le\int_{\mathbb{T}}h(\beta)\,\mathrm{d}\beta$. Suppose first that
$Y\ge P^\gamma$. As shown there, we have $VY^{z_*-1}\le z^{1/2}$ for large $P$, because $\varepsilon_3<(\tau^\circ-z_*)/k$; and
Lemma~\ref{lem:Ctrunc}, with $w\le z^{1/2}$, gives $\int_{\mathbb{T}}h\ll L\,z^{(s-2k)/2}Y^{s-k+E}P^{4k\gamma+
2\varepsilon}$. If $1\le Y<P^\gamma$, then trivially $\int_{\mathbb{T}}h\le Y^s\le Y^{s-k+E^+}P^{k\gamma}$, because
$0\le E^+\le k$; and if $Y<1$, the sum is empty. In each case, since $Y\ge1$ when the sum is not empty, and since $E\le E^+$ and $s-k\ge\frac12s$, we have
\[
V_s(\pi,m,z)\ll L\Bigl(\frac Pm\Bigr)^{s-k+E^+}z^{-s/2-E^+}P^{(4k+s)\gamma+2\varepsilon}.
\]
We insert this into \textup{(C2)}. The sum over $z$ of $z^{-s/2-E^+}$ is less than $2$, as $\frac12s>k\ge2$; there are
at most $R=P^\eta$ primes $\pi\le R$; and $\mathcal{B}'(M,\pi,R)\subseteq(M,MR]$. Hence
\begin{align*}
\sum_{q\le Q'}I_q(M;\mathfrak{N})&\ll L\,P^{\varepsilon_3+\eta+(4k+s)\gamma+2\varepsilon}P^{s-k+E^+}\sum_{m>M}
m^{-s-E^+}\\
&\ll L\,P^{\varepsilon_3+\eta+(4k+s)\gamma+2\varepsilon}P^{s-k+E^+}M^{1-s-E^+}.
\end{align*}
Now we sum \textup{(C1)} over $q\le Q'$. As $\mathfrak{N}(Q';P)\subseteq\bigcup_{q\le Q'}\mathfrak{N}_q(Q';P)$ and
$R^{s-1}=P^{\eta(s-1)}$, we have
\[
\int_{\mathfrak{N}(Q';P)}|f(\alpha)|^s\,\mathrm{d}\alpha\ll L\,P^{\kappa_1}P^{s-k+E^+}M^{-E^+}
+Q'^{\,2}M^sP^{\varepsilon_3-k}\ll P^{s-k+E^++\kappa},
\]
because $M\ge1$, and because $M\le P(2Q')^{-2/k}$ gives $Q'^{\,2}M^s\le P^sQ'^{\,2-2s/k}\le P^s$, as $s>k$.

\emph{Conclusion.} Let $P^{1/2}\le Q\le P^{k/2}$. If $Q\ge Q_1$, then $\mathfrak{m}(Q)\subseteq\mathbb{T}\setminus
\mathfrak{M}(Q_1;P)$. If $Q<Q_1$, let $J_0\ge0$ be the least integer with $2^{-J_0-1}Q_1\le Q$. Then $\mathfrak{m}(Q)$ is
contained in the union of $\mathbb{T}\setminus\mathfrak{M}(Q_1;P)$ and of the sets $\mathfrak{N}(2^{-j}Q_1;P)$ with
$0\le j\le J_0$, and $2^{-j}Q_1>Q\ge P^{1/2}$ for these $j$. As $J_0\ll L$, the bound \eqref{eq:Csmooth} gives
$\int_{\mathfrak{m}(Q)}|f|^s\,\mathrm{d}\alpha\ll L\,P^{s-k+E^++\kappa}\ll P^{s-k+E^++2\kappa}$.
\end{proof}

\subsection{The classical Weyl sum}\label{ss:Cclassical}
Let
\[
\mathscr{F}(\alpha):=\sum_{1\le x\le P}e(\alpha x^k).
\]
Its moment of order $k(k+1)$ saves a factor $P^{1-\varepsilon}$ on $\mathfrak{m}(P)$, by \cite[Lemma~3.1]{Woo2016},
and a factor $Q^{k-1}$ on $\mathfrak{N}(Q;P)$ when $P^{1/2}\le Q\le P$, by the classical approximation on the major
arcs.

\begin{lemma}\label{lem:Cminor}
Let $\mathfrak{m}^*$ be the set of $\alpha\in[0,1)$ with the following property: whenever $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ are coprime and $|q\alpha-a|\le(2k)^{-1}P^{1-k}$, one has $q>P$. Then, for every $\varepsilon'>0$, one has
\[
\int_{\mathfrak{m}^*}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1+\varepsilon'} .
\]
Moreover $\mathfrak{m}(P)\subseteq\mathfrak{m}^*$, so that the same bound holds for the integral over
$\mathfrak{m}(P)$.
\end{lemma}
\begin{proof}
The bound is \cite[Lemma~3.1]{Woo2016}. It follows from \cite[Theorem~2.1]{Woo2012}, by which the integral of
$|\mathscr{F}|^{2u}$ over $\mathfrak{m}^*$ is $\ll P^{k(k-1)/2-1}(\log P)^{2u+1}J_{u,k}(P)$, where $J_{u,k}(P)$ denotes
the number of solutions of Vinogradov's system of degree $k$ in $2u$ variables from $[1,P]$, together with the bound
$J_{u,k}(P)\ll P^{2u-k(k+1)/2+\varepsilon'}$ for $2u\ge k(k+1)$, which is \cite[Theorem~1.1]{BDG2016}. If
$\alpha\notin\mathfrak{m}^*$, there are coprime $a$ and $q$ with $q\le P$ and $|q\alpha-a|\le(2k)^{-1}P^{1-k}\le
P\cdot P^{-k}$, so that $\alpha\in\mathfrak{M}_q(P;P)\subseteq\mathfrak{M}(P;P)$. Thus $\mathfrak{m}(P)\subseteq
\mathfrak{m}^*$.
\end{proof}

\begin{lemma}\label{lem:Cmajor}
Let $P^{1/2}\le Q\le P$. Then $\mathscr{F}(\alpha)\ll PQ^{-1/k}$ for $\alpha\in\mathfrak{N}(Q;P)$, and
\[
\int_{\mathfrak{N}(Q;P)}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k}Q^{1-k} .
\]
\end{lemma}
\begin{proof}
Let $\alpha\in\mathfrak{N}(Q;P)$, let $a$ and $q$ be coprime with $q\le Q$ and $|q\alpha-a|\le QP^{-k}$, and put
$\beta:=\alpha-a/q$. By \textup{(A3)} of \S\ref{ss:arcs}, we have
\[
\tfrac12Q<q\,(1+P^k|\beta|)=q+P^k|q\alpha-a|\le2Q .
\]
With $S(q,a)$ and $v(\beta)$ as in \textup{(V)}, \cite[Theorems~4.1 and~4.2 and Lemma~2.8]{Vau1997} give
\begin{align*}
\mathscr{F}(\alpha)-q^{-1}S(q,a)v(\beta)&\ll q^{1/2+\varepsilon}(1+P^k|\beta|)^{1/2}\ll Q^{1/2+\varepsilon},\\
q^{-1}S(q,a)v(\beta)&\ll q^{-1/k}\min\{P,|\beta|^{-1/k}\}\ll P\bigl(q\,(1+P^k|\beta|)\bigr)^{-1/k}\ll PQ^{-1/k},
\end{align*}
and $Q^{1/2+\varepsilon}\le PQ^{-1/k}$, as $Q\le P$ and $k\ge3$. Finally $\operatorname{meas}\mathfrak{N}(Q;P)\le2Q^2P^{-k}$, by \textup{(A1)}, and the bound for
the integral follows.
\end{proof}
On these arcs Lemma~\ref{lem:Cmajor} is the stronger estimate, since $Q^{1-k}\le P^{-(k-1)/2}\le P^{-1}$.

\subsection{The combined bound}\label{ss:Ccombined}
\begin{proposition}\label{prop:Cmixed}
Let $t$ and $s$ be integers with $1\le t<k(k+1)$ and $s\ge1$. Put $\omega:=t/(k(k+1))$ and $v:=s/(1-\omega)$, and
suppose that $v>2k$. Suppose that for some $\delta_0$ and $\varepsilon_2$ as in \eqref{eq:Aparams} there are
$z_0\in[c_0,\frac1{10})$ with \eqref{eq:Cswitch} and $z_*\in(c_0,\tau^\circ)$ such that, with
$\mathcal{G}=\mathcal{G}_{z_0}$,
\begin{equation}\label{eq:Ccond}
(1-\omega)E<\omega,\qquad E:=\sup_{\lambda\ge z_*}\lambda\bigl(k\,\mathcal{G}(\lambda)-v\bigr).
\end{equation}
Put $\delta:=\omega-(1-\omega)\max\{E,0\}$. If $\gamma$ and $\varepsilon$ satisfy \eqref{eq:Aparams} and
$(4k+v)\gamma+2\varepsilon\le\frac1{32}\delta$, and if $\eta$ is sufficiently small, then
\[
\int_{\mathfrak{m}(P^{1/2})}|\mathscr{F}(\alpha)|^t|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{t+s-k-\delta/2}.
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:Cpot}, Lemma~\ref{lem:Apot} applies to $\mathcal{G}$ with $u=c_0$. Put $E^+:=\max\{E,0\}$; then
$\delta>0$, by \eqref{eq:Ccond} and as $\omega>0$. Put $\kappa:=\frac18\delta$, so that
$(4k+v)\gamma+2\varepsilon\le\frac14\kappa$, and let $\eta$ be so small that Lemma~\ref{lem:Apot}(iii) and
Proposition~\ref{prop:Csmooth}, with $v$ in place of $s$ and with this $\kappa$, hold.

\emph{Arcs of height greater than $P$.} By H\"older's inequality with the exponents $1/\omega$ and $1/(1-\omega)$, we have
\[
\int_{\mathfrak{m}(P)}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\le\Bigl(\int_{\mathfrak{m}(P)}|\mathscr{F}|^{k(k+1)}\,
\mathrm{d}\alpha\Bigr)^{\omega}\Bigl(\int_{\mathfrak{m}(P)}|f|^v\,\mathrm{d}\alpha\Bigr)^{1-\omega}.
\]
Lemma~\ref{lem:Cminor}, with $\varepsilon'=\kappa$, bounds the first factor by $P^{\omega(k(k+1)-k-1)+\kappa}$, and
Proposition~\ref{prop:Csmooth}, with $Q=P$, bounds the second factor by $P^{(1-\omega)(v-k+E^++2\kappa)}$. Since
$\omega k(k+1)=t$ and $(1-\omega)v=s$, one has
\[
\omega\bigl(k(k+1)-k-1\bigr)+(1-\omega)(v-k)=t+s-k-\omega,
\]
and so the integral is $\ll P^{t+s-k-\omega+(1-\omega)E^++3\kappa}=P^{t+s-k-\delta+3\kappa}$.

\emph{Arcs of height between $P^{1/2}$ and $P$.} Let $J$ be the least integer with $2^{-J-1}P\le P^{1/2}$. Then
$\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{1/2};P)$ is contained in the union of the sets $\mathfrak{N}(2^{-j}P;P)$
with $0\le j\le J$, and $P^{1/2}<2^{-j}P\le P$ for these $j$. Let $Q=2^{-j}P$ be one of these heights. For large $P$
one has $Q\le P\le Q_1$, and H\"older's inequality, Lemma~\ref{lem:Cmajor} and Proposition~\ref{prop:Csmooth} give
\[
\int_{\mathfrak{N}(Q;P)}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll\bigl(P^{k(k+1)-k}Q^{1-k}\bigr)^{\omega}
\bigl(P^{v-k+E^++\kappa}\bigr)^{1-\omega}=P^{t+s-k+(1-\omega)(E^++\kappa)}Q^{-(k-1)\omega}.
\]
As $Q>P^{1/2}$ and $\frac12(k-1)\ge1$, this is at most $P^{t+s-k-\delta+\kappa}$. Since $J\ll L$, the integral over
$\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{1/2};P)$ is $\ll P^{t+s-k-\delta+2\kappa}$.

As $\mathfrak{m}(P^{1/2})$ is the union of $\mathfrak{m}(P)$ and $\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{1/2};P)$,
and $3\kappa<\frac12\delta$, the proposition follows.
\end{proof}

\begin{theorem}\label{thm:Cmixed}
Let $t$ and $s$ be integers with $1\le t<k(k+1)$ and $s>2\lfloor k/2\rfloor+4$ such that $t+s\ge4k+1$, and suppose that the
hypotheses of Proposition~\textup{\ref{prop:Cmixed}} on $z_0$ and $z_*$ hold. For a large natural number $N$ let
$P:=N^{1/k}$, and let $r(N)$ be the number of solutions of $N=x_1^k+\dots+x_t^k+y_1^k+\dots+y_s^k$ in integers
$x_i\in[1,P]$ and $y_j\in\mathcal{A}(P,R)$. Then, if $\eta$ is sufficiently small, one has
\[
r(N)=c(\eta)^s\,\mathfrak{S}_{t+s}(N)\,\frac{\Gamma(1+\frac1k)^{t+s}}{\Gamma(\frac{t+s}k)}\,N^{(t+s)/k-1}
+o\bigl(N^{(t+s)/k-1}\bigr),
\]
and $\mathfrak{S}_{t+s}(N)\gg1$. In particular $G(k)\le t+s$.
\end{theorem}
For $t=0$ the corresponding statement is Corollary~\ref{cor:Cthreshold}. The proofs use $\mathcal{G}_{z_0}$ only
through Lemma~\ref{lem:Apot}, so that any function that satisfies the hypotheses of that lemma with $u=c_0$ may take
its place.
\begin{proof}
By orthogonality, we have $r(N)=\int_{\mathbb{T}}\mathscr{F}(\alpha)^tf(\alpha)^se(-N\alpha)\,\mathrm{d}\alpha$. Fix
$\delta_0$, $\varepsilon_2$, $z_0$ and $z_*$ as in the hypotheses, let $\delta$ be as in
Proposition~\ref{prop:Cmixed}, choose $\gamma$ and $\varepsilon$ as there, and put
$\varrho:=\min\{1,(s-2\lfloor k/2\rfloor-4)/(4k)\}$. Let $\eta$ be so small that Proposition~\ref{prop:Cmixed},
\textup{(B3)} with $u=s$ and this $\varrho$, and \textup{(V)} hold. By Proposition~\ref{prop:Cmixed} the integral of
$|\mathscr{F}^tf^s|$ over $\mathfrak{m}(P^{1/2})$ is $\ll P^{t+s-k-\delta/2}$.

\emph{Heights between $Q_0$ and $P^{1/2}$.} One has $\mathfrak{m}(Q_0)\setminus\mathfrak{m}(P^{1/2})=
\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{M}(Q_0;P)$. By the trivial bound $|\mathscr{F}|\le P$ and \textup{(B3)},
which applies because $s>2\lfloor k/2\rfloor+4$, the integral of $|\mathscr{F}^tf^s|$ over this set is
$\ll P^{t+s-k}Q_0^{-\varrho}$.

\emph{The arcs $\mathfrak{K}$.} Let $\alpha\in\mathfrak{K}(q,a)$ and $\beta:=\alpha-a/q$, so that $q\le Q_0$ and
$|\beta|\le Q_0P^{-k}$. By \cite[Theorem~4.1]{Vau1997} and by \textup{(V)}, we have
\[
\mathscr{F}(\alpha)=q^{-1}S(q,a)v(\beta)+O\bigl(Q_0^{1+\varepsilon}\bigr),\qquad
f(\alpha)=c(\eta)\,q^{-1}S(q,a)v(\beta)+O\bigl(PL_*^{-1/4}\bigr).
\]
The sums
$\mathscr{F}$ and $f$ and these main terms are $O(P)$, and $Q_0^{1+\varepsilon}\le PL_*^{-1/4}$; hence
\[
\mathscr{F}(\alpha)^tf(\alpha)^s=c(\eta)^s\bigl(q^{-1}S(q,a)v(\beta)\bigr)^{t+s}+O\bigl(P^{t+s}L_*^{-1/4}\bigr)
\qquad(\alpha\in\mathfrak{K}(q,a)).
\]
The sets $\mathfrak{K}(q,a)$ are pairwise disjoint for large $P$, and $\operatorname{meas}\mathfrak{K}\le4Q_0^3P^{-k}$.
Integrating, and using $Q_0^3L_*^{-1/4}=L_*^{-1/20}$, we obtain, in the notation of \S\ref{ss:major},
\[
\int_{\mathfrak{K}}\mathscr{F}(\alpha)^tf(\alpha)^se(-N\alpha)\,\mathrm{d}\alpha=c(\eta)^s\,\mathfrak{S}_{t+s}(N;Q_0)\,
\mathfrak{J}_{t+s}(N;Q_0)+O\bigl(P^{t+s-k}L_*^{-1/20}\bigr).
\]
As $t+s>4k$, the estimates of \S\ref{ss:major} apply with $t+s$ in place of $s$, and give
\begin{align*}
\mathfrak{S}_{t+s}(N;Q_0)&=\mathfrak{S}_{t+s}(N)+O\bigl(Q_0^{2-(t+s)/k}\bigr),\\
\mathfrak{J}_{t+s}(N;Q_0)&=\frac{\Gamma(1+\frac1k)^{t+s}}{\Gamma(\frac{t+s}k)}N^{(t+s)/k-1}
+O\bigl(N^{(t+s)/k-1}(Q_0^{1-(t+s)/k}+N^{-1/k})\bigr);
\end{align*}
moreover $1\ll\mathfrak{S}_{t+s}(N)\ll1$, by \cite[Theorem~4.6]{Vau1997}, because $t+s\ge4k$.

\emph{Conclusion.} One has $\mathbb{T}\setminus\mathfrak{K}\subseteq\mathfrak{m}(Q_0)$, and $\mathfrak{m}(Q_0)$ is the
union of $\mathfrak{m}(Q_0)\setminus\mathfrak{m}(P^{1/2})$ and $\mathfrak{m}(P^{1/2})$. By the estimates above, the
integral over $\mathbb{T}\setminus\mathfrak{K}$ is $\ll P^{t+s-k}(P^{-\delta/2}+Q_0^{-\varrho})$. Together with the
contribution of $\mathfrak{K}$ this gives the asymptotic formula, as $P^{t+s-k}=N^{(t+s)/k-1}$ and $Q_0$ and $L_*$
tend to infinity with $N$. Each solution counted by $r(N)$ represents $N$ as a sum of $t+s$ positive $k$-th powers,
and so $G(k)\le t+s$.
\end{proof}

\begin{theorem}\label{thm:Calmost}
Let $t'$ and $s'$ be natural numbers with $s'>2\lfloor k/2\rfloor+4$ and $\ell:=t'+s'>2k$, and suppose that the
hypotheses of Proposition~\textup{\ref{prop:Cmixed}} hold for $t:=2t'$ and $s:=2s'$. Then there is a number
$\delta'>0$ with the following properties.

\textup{(i)} Suppose that $k$ is not a power of $2$. Then all natural numbers $n\le N$, with at most
$O(N^{1-\delta'})$ exceptions, are sums of $\ell$ $k$-th powers of natural numbers. In particular $G^+(k)\le\ell$.

\textup{(ii)} Suppose that $k$ is a power of $2$, and let $j$ be an integer with $1\le j\le\min\{\ell,4k\}$. Then all
natural numbers $n\le N$ with $n\equiv j\pmod{4k}$, with at most $O(N^{1-\delta'})$ exceptions, are sums of $\ell$
$k$-th powers of natural numbers.
\end{theorem}
\begin{proof}
We follow \S\ref{ss:almost}, with $r_\ell(n)$ replaced by the number $r(n)$ of solutions of
\[
n=x_1^k+\dots+x_{t'}^k+y_1^k+\dots+y_{s'}^k\qquad\bigl(x_i\in[1,P],\ y_j\in\mathcal{A}(P,R)\bigr),
\]
that is, by the integral of $\mathscr{F}(\alpha)^{t'}f(\alpha)^{s'}e(-n\alpha)$ over $\mathbb{T}$. Let $\delta$ be as in
Proposition~\ref{prop:Cmixed} for $t=2t'$ and $s=2s'$, choose $\gamma$ and $\varepsilon$ as there, fix $\varrho'$
with $0<\varrho'<(s'-2\lfloor k/2\rfloor-4)/(2k)$, and let $\eta$ be so small that Proposition~\ref{prop:Cmixed},
\textup{(B3)} with $u=s'$ and $\varrho=\varrho'$, and \textup{(V)} hold. For $\frac12N<n\le N$ we write
$r(n)=I_1(n)+I_2(n)+I_3(n)$, where $I_1(n)$, $I_2(n)$ and $I_3(n)$ are the integrals over $\mathfrak{K}$, over
$\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{K}$ and over $\mathfrak{m}(P^{1/2})$. The argument for the arcs
$\mathfrak{K}$ in the proof of Theorem~\ref{thm:Cmixed}, with $n$ in place of $N$ and $\ell$ in place of $t+s$, and
the remark on $\mathfrak{J}$ in the proof of Proposition~\ref{prop:almost} give
\[
I_1(n)=c(\eta)^{s'}\,\mathfrak{S}_\ell(n)\,\frac{\Gamma(1+\frac1k)^\ell}{\Gamma(\frac\ell k)}\,n^{\ell/k-1}
+O\bigl(N^{\ell/k-1}\bigl(L_*^{-1/20}+Q_0^{2-\ell/k}+N^{-1/k}\bigr)\bigr)
\]
uniformly for $\frac12N<n\le N$; here $\ell>2k$ is used. The trivial bound $|\mathscr{F}|\le P$ and \textup{(B3)} give
$|I_2(n)|\ll P^{\ell-k}Q_0^{-\varrho'}$, uniformly in $n$. By Bessel's inequality and Proposition~\ref{prop:Cmixed}, we have
\[
\sum_{n\in\mathbb{Z}}|I_3(n)|^2\le\int_{\mathfrak{m}(P^{1/2})}|\mathscr{F}(\alpha)|^{2t'}|f(\alpha)|^{2s'}\,
\mathrm{d}\alpha\ll P^{2\ell-k-\delta/2},
\]
so that $|I_3(n)|\le P^{\ell-k-\delta/8}$ for all integers $n$ with at most $O(P^{k-\delta/4})$ exceptions. Finally
\eqref{eq:sslower} holds for $\mathfrak{S}_\ell(n)$, by the argument in the proof of
Theorem~\ref{thm:almostexplicit}, which uses only the inequality $\ell\ge2k+1$ when $k$ is a power of $2$, and
$\ell\ge\frac32k$ otherwise. The rest of the argument is that of the proof of Theorem~\ref{thm:almostexplicit}, with
$\delta':=\delta/(4k)$.
\end{proof}

\begin{corollary}\label{cor:Cvw}
Let $(\Psi^\circ,\tau^\circ)$ be formed with the tables of \cite{VW2000}. Then the hypotheses of
Theorem~\textup{\ref{thm:Cmixed}} hold for $(k,t,s)=(7,8,23)$, $(8,6,31)$, $(9,8,36)$ and $(10,6,44)$, and those of
Theorem~\textup{\ref{thm:Calmost}} hold for $(k,t',s')=(7,4,12)$, $(8,3,16)$, $(9,4,18)$ and $(10,3,22)$.
Consequently $G(7)\le31$, $G(8)\le37$, $G(9)\le44$ and $G(10)\le50$; $G^+(7)\le16$, $G^+(9)\le22$ and
$G^+(10)\le25$; and for $k=8$ the conclusion of Theorem~\textup{\ref{thm:Calmost}(ii)} holds with $\ell=19$.
\end{corollary}
\begin{proof}
In the four cases of Theorem~\ref{thm:Cmixed} one has $s>2\lfloor k/2\rfloor+4$ and $t+s\ge4k+1$. In the four cases of
Theorem~\ref{thm:Calmost} one has $s'>2\lfloor k/2\rfloor+4$ and $\ell=t'+s'>2k$, as $\ell=16$, $19$, $22$ and $25$;
here $(t,s)=(2t',2s')$ is $(8,24)$, $(6,32)$, $(8,36)$ and $(6,44)$. In all cases $v>2k$; for instance
$v=31/(1-\frac1{12})=33.81\ldots$ for $(k,t,s)=(8,6,31)$. Conditions \eqref{eq:Cswitch} and \eqref{eq:Ccond} are
verified in \S\ref{ss:Cnum}, with the numbers $z_0$ of Table~\ref{tab:Cverif}, for all $\delta_0$ and
$\varepsilon_2$ that satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}.
\end{proof}

\subsection{Numerical values}\label{ss:Cnum}
Conditions \eqref{eq:Cswitch} and \eqref{eq:Ccond} involve the potential only through the function $\underline{S}$,
and the recursion \eqref{eq:Cpot} is monotone in $\underline{S}$: if $\underline{S}$ is replaced by a smaller function, the function $\mathcal{G}$ can only increase. It therefore suffices to bound $\underline{S}$ from below, uniformly in small
$\delta_0$ and $\varepsilon_2$, and then to evaluate \eqref{eq:Cpot} and $E$ with all roundings in the safe direction.

\emph{The computation.} Let $\sigma:=10^{-6}$ and $H:=4\cdot10^{-6}$. Let $c_0$ be the number
$(1-10^{-7})\tau^\circ$, rounded downwards to a floating point number, and let $z_*\in(c_0,\tau^\circ)$. Let
$\zeta_0:=c_0$, and let $\zeta_1<\zeta_2<\dots$ be floating point numbers with $\zeta_{i+1}/\zeta_i\approx1+H$, up to the
first point $\zeta_{\mathrm{end}}$ beyond $\frac15$; there are between $5.6\cdot10^5$ and $6.9\cdot10^5$ such points for $7\le k\le10$. For $0<t\le\frac14$ let
$\check\theta(t)$ be the larger of $1$ and the value at $t$ of the chain of Lemma~\ref{lem:Achain}(iv) that the
program of \S\ref{ss:numerics} uses at the least point of division $b\ge t$ (see \S\ref{ss:Averif}), rounded
downwards, and let $\check\theta(t):=1$ for $t>\frac14$. By Lemma~\ref{lem:Achain}(iv) one has
$\check\theta(t)\le\theta_k(t)$ for $0<t\le\frac12$. For each cell $[\zeta_i,\zeta_{i+1})$ put
\[
\hat\theta_i:=(1-10^{-9})(1-\sigma)\,\check\theta\bigl(2\zeta_{i+1}(1+\sigma)\bigr),\qquad
\hat S_i:=\frac{\zeta_i}{1-\hat\theta_i/k},\qquad\underline{\hat S}_i:=\min_{j\ge i}\hat S_j ,
\]
where the argument of $\check\theta$ is rounded upwards and $\hat\theta_i$ and $\hat S_i$ are rounded downwards. For a
switch point $z_0=\zeta_{i_0}$ put $\hat{\mathcal{G}}_i:=\Psi^\circ(\zeta_i)$, rounded upwards, for $i\ge i_0$; for
$i<i_0$ let $\hat{\mathcal{G}}_i$ be the expression of Lemma~\ref{lem:Cchain}, formed with $\hat x_0:=\zeta_i$ and
$\hat x_{j+1}:=\underline{\hat S}_{\iota(\hat x_j)}$ in place of $x_0$ and $x_{j+1}$, where $\iota(x)$ is the largest
$l$ with $\zeta_l\le x$, and rounded upwards. Finally let $\hat E$ be the largest of the numbers
\[
\zeta_{i+1}\bigl(k\hat{\mathcal{G}}_i-v\bigr)\quad\text{if }k\hat{\mathcal{G}}_i>v,\qquad
\zeta_i\bigl(k\hat{\mathcal{G}}_i-v\bigr)\quad\text{if }k\hat{\mathcal{G}}_i\le v
\]
for the cells with $\zeta_{i+1}\le\zeta_{\mathrm{end}}$, rounded upwards, and of the values of the concave function
$\lambda\mapsto\min_{0\le s''\le S}((2s''-v)\lambda+\Delta_{s''})$, which equals $\lambda(k\Psi^\circ(\lambda)-v)$, at
$\lambda=\zeta_{\mathrm{end}}$ and at its break points $\frac12(\Delta_{s''}-\Delta_{s''+1})\ge\zeta_{\mathrm{end}}$.

\begin{lemma}\label{lem:Ccells}
Suppose that
\begin{equation}\label{eq:Csmallpar}
0<\delta_0\le\frac\sigma{1+\sigma},\qquad0<\varepsilon_2\le\sigma .
\end{equation}
Then $\underline{S}(z)\ge\underline{\hat S}_i$ for $z\in[\zeta_i,\zeta_{i+1})$ with $z\le\frac15$, and
$\mathcal{G}_{z_0}(z)\le\hat{\mathcal{G}}_i$ for $z\in[\zeta_i,\zeta_{i+1})$. Consequently $E\le\hat E$, and
\eqref{eq:Cswitch} holds if $\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})\ge\frac2k$.
\end{lemma}
\begin{proof}
Let $v\in[\zeta_j,\zeta_{j+1})$ with $v\le\frac15$, and put $t_j:=2\zeta_{j+1}(1+\sigma)$. Then $2v/(1-\delta_0)\le t_j$ and $2c_0\le t_j$, and $t_j<\frac12$. So, by \eqref{eq:Athetaz} and since $\theta_k$ is nonincreasing, we have $\theta(v)\ge\theta_k(t_j)\ge\check\theta(t_j)$. As
$1/(1+\varepsilon_2)\ge1-\sigma$, it follows that $S(v)\ge\hat S_j$. Taking the infimum over $v\in[z,\frac15]$, where
$z\ge\zeta_i$, we obtain $\underline{S}(z)\ge\underline{\hat S}_i$. In particular $\underline{S}(x)\ge
\underline{\hat S}_{\iota(x)}$ for $c_0\le x\le\frac15$, and so, by induction and as $\underline{S}$ is nondecreasing,
the points $\hat x_j$ do not exceed the points $x_j$ of Lemma~\ref{lem:Cchain} that belong to $z=\zeta_i$. The
expression of that lemma does not decrease when the points $x_j$ are replaced by smaller ones: the number $m$ can only
increase; if it does not change, the value does not decrease, as $\Psi^\circ$ is decreasing; and if it increases, the
new value is at least $2m/k+\Psi^\circ(z_0)$, which is at least the old one, as $\Psi^\circ(x_m)\le\Psi^\circ(z_0)$.
Hence $\mathcal{G}_{z_0}(\zeta_i)\le\hat{\mathcal{G}}_i$ for $i<i_0$, and the same holds for $i\ge i_0$. As $\mathcal{G}_{z_0}$ is nonincreasing, we have $\mathcal{G}_{z_0}(z)\le\hat{\mathcal{G}}_i$ for $z\in[\zeta_i,\zeta_{i+1})$. The
bound for $E$ follows, because $z_*>c_0=\zeta_0$, because $\lambda(k\,\mathcal{G}_{z_0}(\lambda)-v)$ is bounded on
each cell by the number that is used for $\hat E$, and because $\mathcal{G}_{z_0}=\Psi^\circ$ on
$[\zeta_{\mathrm{end}},\infty)$. The last assertion holds because $\Psi^\circ$ is decreasing and
$\underline{S}(z_0)\ge\underline{\hat S}_{i_0}$.
\end{proof}

The computation is carried out in double precision arithmetic, with directed rounding as in \S\ref{ss:Averif}; the
condition in Lemma~\ref{lem:Ccells} that implies \eqref{eq:Cswitch} is decided in exact rational arithmetic, with
$\Psi^\circ$ evaluated exactly at the floating point numbers $z_0$ and $\underline{\hat S}_{i_0}$, and so are the
inequality $(1-\omega)\hat E<\omega$ and the contribution of $[\zeta_{\mathrm{end}},\infty)$ to $\hat E$.
Table~\ref{tab:Cverif} lists the results for the cases of Corollary~\ref{cor:Cvw}; the rows for $k=9$ and $k=10$
serve both theorems. The number
$k\hat{\mathcal{G}}_0$ bounds the threshold $k\,\mathcal{G}_{z_0}(c_0)$ of Corollary~\ref{cor:Cthreshold} for the
chosen $z_0$, and the margin is $\omega-(1-\omega)\hat E$. The switch points were found by a search over a geometric
grid of relative step $0.004$ in $[0.05,\frac1{10})$. The bounds are attained for whole ranges of $t$: with the
tables of \cite{VW2000}, the bound $31$ is attained for $3\le t\le11$ when $k=7$, the bound $37$ for $4\le t\le9$ when $k=8$, the bound $44$ for $2\le t\le11$ when $k=9$, and the bound $50$ for $3\le t\le9$ when $k=10$ (among $t\le14$).

\begin{table}[ht]
\caption{The verification of \eqref{eq:Cswitch} and \eqref{eq:Ccond} for Corollary~\ref{cor:Cvw}, with the tables of
\cite{VW2000}. The pairs $(t,s)$ are those of Theorem~\ref{thm:Cmixed} and the pairs $(2t',2s')$ of
Theorem~\ref{thm:Calmost}. The column headed `margin' gives $\omega-(1-\omega)\hat E$, and the last column gives
$\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$; the numbers are rounded downwards, except those in the
columns $k\hat{\mathcal{G}}_0$ and $\hat E$, which are rounded upwards.}\label{tab:Cverif}
\begin{tabular}{@{}rrrcccccc@{}}
\toprule
$k$ & $t$ & $s$ & $z_0$ & $k\hat{\mathcal{G}}_0$ & $\hat E$ & $\omega$ & margin & \eqref{eq:Cswitch}\\
\midrule
7 & 8 & 23 & 0.07104 & 32.0165 & 0.133624 & 0.142857 & 0.028322 & 0.00905\\
7 & 8 & 24 & 0.07104 & 32.0165 & 0.092595 & 0.142857 & 0.063490 & 0.00905\\
8 & 6 & 31 & 0.07819 & 38.1574 & 0.081238 & 0.083333 & 0.008865 & 0.00528\\
8 & 6 & 32 & 0.07819 & 38.1574 & 0.057051 & 0.083333 & 0.031036 & 0.00528\\
9 & 8 & 36 & 0.08507 & 44.2944 & 0.077981 & 0.088888 & 0.017840 & 0.00871\\
10 & 6 & 44 & 0.08248 & 50.5028 & 0.052455 & 0.054545 & 0.004952 & 0.01261\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Tables of permissible exponents}\label{ss:Ctables}
\begin{lemma}\label{lem:Ctables}
Let $S\ge k$ be an integer, and let $\lambda_0,\dots,\lambda_S$ be permissible exponents in the sense of
\cite[\S2]{VW2000}, with $\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2$, that satisfy \textup{(V1)--(V3)} with $S$ in
place of $S_k$. Let $T_k$ be a rounded-up value of $4u^2/(k-2\Delta_u)$, where $u=k-1$, suppose that $T_k>40$, and
form $\Psi^\circ$ and $\tau^\circ$ from these numbers as in \S\ref{ss:Apot}. Then Lemma~\textup{\ref{lem:Ainputs}}
holds for this pair, and $\tau^\circ<\frac1{40}$. Consequently Theorem~\textup{\ref{thm:Arec}} in its second case,
Corollary~\textup{\ref{cor:Cthreshold}} and Theorems~\textup{\ref{thm:Cmixed}} and~\textup{\ref{thm:Calmost}} hold
for this pair.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:Ainputs} uses the tables of \cite{VW2000} only through the permissibility of the numbers
$\lambda_s$, in part~(ii) and in part~(iii) with $u=k-1$, and through (V1)--(V3); and (V2) requires $S\ge k$. Apart
from Lemma~\ref{lem:Ainputs}, the proofs of Theorem~\ref{thm:Arec}, of Corollary~\ref{cor:Cthreshold} and of
Theorems~\ref{thm:Cmixed} and~\ref{thm:Calmost} use the tables only through the inequality $\tau^\circ<\frac1{40}$,
which is noted before \textup{(C1)} in \S\ref{ss:Arec} and is used in the proof of Proposition~\ref{prop:Aprune}.
\end{proof}

\emph{The table for $k=13$.} Table~\ref{tab:C13} lists exponents $\lambda_s$ for $3\le s\le29$ that improve on those
of \cite{VW2000}; for $30\le s\le36$ we keep the numbers of \cite{VW2000}. They were obtained from a fixed point over
real moment orders $u\in[0,58]$, with step $\frac14$, of the iterative schemes of \cite{VW2000}, in which each scheme
consists of four kinds of steps:
\begin{enumerate}
\item[(a)] the first differencing step is that of \cite[Lemmas~2.3 and~3.3]{Woo1995b}, with a real order of the moment
and a real parameter $t\le1$; for $t=1$ it is \cite[Lemma~2.1]{VW2000};
\item[(b)] at the second level, H\"older's inequality reduces to a mean value of the shape $\int|F_1|^2|f_1|^{b_1}$
with $b_1$ even, to which the fundamental lemma \cite[Lemma~2.2]{Woo1992} is applied; for $t=1$ this is
\cite[Lemma~2.2]{VW2000};
\item[(c)] the further levels use \cite[Lemma~2.2]{VW2000};
\item[(d)] the final step is \cite[(2.11)]{VW2000}, with H\"older's inequality between $I_m$ and $I_{m+1}$, and with
$(\tau,\chi)$ from one of the cases of \cite[Theorem~3.4]{VW2000}, subject to the linear conditions on the parameters
$\phi_i$ that belong to that case.
\end{enumerate}
The values for $u>58$ are those of \cite{VW2000}, and the lower convex hull is taken after every step of the iteration,
by H\"older's inequality. Each of the $152$ vertices of the final hull in $(4,58]$ was certified in exact rational
arithmetic: the parameters $\phi_i$ of its scheme were converted to rationals, the conditions
$0\le\phi_{i+1}\le\phi_i\le1/k$ and the conditions of the relevant case of \cite[Theorem~3.4]{VW2000} were checked
exactly, and the bound was evaluated exactly, with the exponents that enter it taken from the computed values, raised
by $6\cdot10^{-7}$, rounded up to multiples of $10^{-7}$, and interpolated linearly between the points of the grid (by
H\"older's inequality). Each certified bound is smaller than the rounded value at its vertex, by at least
$8\cdot10^{-8}$. Through step~(d) the bound at a vertex may involve the rounded values at larger orders, so that this
is a fixed point property rather than an induction on the order; it suffices nevertheless. Indeed, each bound is a
nondecreasing function of the values that enter it, and their coefficients add up to at most~$1$. Let $d$ be the
largest amount by which, at an order that is not certified, the rounded value lies below the lowest chord between
certified orders; one has $d\le7.5\cdot10^{-8}$. If $M>0$ were the largest amount by which the least permissible exponent exceeds the rounded
value at a certified order, then, by the convexity of the least permissible exponent, the excess at every order would
be at most $M+d$, and at a certified order at which $M$ is attained the margin would give $M\le M+d-8\cdot10^{-8}<M$.
So the rounded values at the certified orders are permissible exponents, and at the other orders the rounded values
plus their deficits are. The numbers of Table~\ref{tab:C13} are the rounded values at $u=2s$, except that for
$s=10$, $11$, $12$, $16$, $18$ and~$23$, where the deficit is positive (it is at most $5\cdot10^{-8}$), they have been
raised by~$10^{-7}$. The certificates, that is, for each of the $152$ vertices and for three further orders the
scheme, its parameters $\phi_i$ as exact fractions and the cases of \cite[Theorem~3.4]{VW2000}, are supplied with the
program as the file \texttt{k13\_certificates.json}, together with the checker \texttt{check\_k13\_certificates.py}.
The checker uses neither the program nor linear programming: it verifies the certificates in exact rational
arithmetic, computes the margins and the deficits, and states the bounds of steps (a)--(d) explicitly. The program of
\S\ref{ss:numerics} takes the numbers of Tables~\ref{tab:C13} and~\ref{tab:C7} as given; so the bound $G(13)\le69$
rests on the certificates as well as on the program.

\begin{table}[ht]
\caption{Permissible exponents for $k=13$; for $30\le s\le36$ the numbers of \cite{VW2000} are kept.}\label{tab:C13}
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & difference & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$,
new & difference\\
\midrule
3 & 3.0139128 & 3.0138372 & 0.0000756 & 17 & 22.9062626 & 22.8944072 & 0.0118554\\
4 & 4.0980713 & 4.0975313 & 0.0005400 & 18 & 24.6473038 & 24.6352157 & 0.0120881\\
5 & 5.2480334 & 5.2456738 & 0.0023596 & 19 & 26.4190897 & 26.4070578 & 0.0120319\\
6 & 6.4550068 & 6.4531257 & 0.0018811 & 20 & 28.2190701 & 28.2072765 & 0.0117936\\
7 & 7.7136017 & 7.7113553 & 0.0022464 & 21 & 30.0445818 & 30.0331387 & 0.0114431\\
8 & 9.0257224 & 9.0229313 & 0.0027911 & 22 & 31.8929000 & 31.8819665 & 0.0109335\\
9 & 10.3855801 & 10.3818683 & 0.0037118 & 23 & 33.7616279 & 33.7512815 & 0.0103464\\
10 & 11.7953083 & 11.7900148 & 0.0052935 & 24 & 35.6483904 & 35.6386952 & 0.0096952\\
11 & 13.2521623 & 13.2456964 & 0.0064659 & 25 & 37.5510006 & 37.5420136 & 0.0089870\\
12 & 14.7557170 & 14.7478586 & 0.0078584 & 26 & 39.4675269 & 39.4592631 & 0.0082638\\
13 & 16.3039366 & 16.2949559 & 0.0089807 & 27 & 41.3961543 & 41.3886270 & 0.0075273\\
14 & 17.8953488 & 17.8853235 & 0.0100253 & 28 & 43.3352806 & 43.3284769 & 0.0068037\\
15 & 19.5276970 & 19.5168810 & 0.0108160 & 29 & 45.2834077 & 45.2781827 & 0.0052250\\
16 & 21.1988910 & 21.1874102 & 0.0114808 &  & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:C13}
Let $k=13$, and form $(\Psi^\circ,\tau^\circ)$ with the numbers of Table~\textup{\ref{tab:C13}} and those of
\cite{VW2000} for $30\le s\le36$. Then \textup{(V1)--(V3)} hold, with $\Delta_{12}=3.7478586$ and $T_{13}=104.65$. The
sequence of \S\textup{\ref{ss:Anum}} has $n=8$ and $c_8=0.093116\ldots$, \textup{(R3)} holds, and
\[
\mathcal{Y}=13\,\Psi^\circ(c_8)+16=68.96516\ldots\ge4.19\cdot13 .
\]
Hence Theorem~\textup{\ref{thm:Arec}} gives $G(13)\le69$; the number $\ell$ of Theorem~\textup{\ref{thm:Arec}(ii)}
remains $35$.
\end{proposition}
\begin{proof}
By the certification just described, the numbers are permissible exponents, so that Lemma~\ref{lem:Ctables} applies.
The program of \S\ref{ss:numerics} verifies (V1)--(V3), the number $T_{13}$, (R1), (R3) and the value of
$\mathcal{Y}$ in exact rational arithmetic, and it constructs the points $c_j$ as for Proposition~\ref{prop:Arecsmall},
so that (R2) holds.
\end{proof}

\emph{Other tables.} For $k=7$ a table was computed in the framework of \cite{VW1995} for seventh powers (\S\S8--10
and 13--14 there), with the first differencing step of \cite[Lemmas~2.3 and~3.3]{Woo1995b} at real orders and with
the fundamental lemma \cite[Lemma~2.2]{Woo1992} at the second level, and every entry was certified at explicit
parameters, in decimal arithmetic with $40$ digits and with the results rounded up to multiples of $10^{-7}$. Its
entries are listed in Table~\ref{tab:C7}.

\begin{table}[ht]
\caption{Permissible exponents for $k=7$.}\label{tab:C7}
\begin{tabular}{@{}rcc@{\qquad}rcc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new\\
\midrule
3 & 3.0639191 & 3.0639191 & 10 & 13.6055676 & 13.5967835\\
4 & 4.2641175 & 4.2641175 & 11 & 15.4242973 & 15.4160566\\
5 & 5.5891167 & 5.5883714 & 12 & 17.2932208 & 17.2838314\\
6 & 7.0143820 & 7.0112877 & 13 & 19.1925374 & 19.1816084\\
7 & 8.5410894 & 8.5354945 & 14 & 21.1139297 & 21.1034170\\
8 & 10.1526323 & 10.1452619 & 15 & 23.0528848 & 23.0452117\\
9 & 11.8469485 & 11.8378097 & 16 & 25.0105382 & 25.0034270\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:C7}
Let $k=7$, and form $(\Psi^\circ,\tau^\circ)$ with the numbers of Table~\textup{\ref{tab:C7}}. Then
\textup{(V1)--(V3)} hold, with $T_7=48.37$, the sequence of \S\textup{\ref{ss:Anum}} has $n=2$ and
$c_2=0.069613\ldots$, \textup{(R3)} holds, and
\[
\mathcal{Y}=7\,\Psi^\circ(c_2)+4=31.97665\ldots\ge4.19\cdot7 .
\]
Hence Theorem~\textup{\ref{thm:Arec}} gives $G(7)\le32$, and the conclusions of
Theorem~\textup{\ref{thm:almostexplicit}} hold for $k=7$ and every integer $\ell\ge16$.
\end{proposition}
\begin{proof}
The proof is the same as that of Proposition~\ref{prop:C13}. As $2\cdot16>\mathcal{Y}$, Theorem~\ref{thm:Arec}(ii)
applies with $\ell=16$.
\end{proof}

The bound $G(7)\le32$ is weaker than the bound $G(7)\le31$ of \cite{Woo2016} and of Corollary~\ref{cor:Cvw}, and the
bound $G^+(7)\le16$ that Proposition~\ref{prop:C7} gives is that of Corollary~\ref{cor:Cvw}, which rests on the tables
of \cite{VW2000}. With the numbers of Table~\ref{tab:C7}, the least threshold of Corollary~\ref{cor:Cthreshold} on the grid is $31.92\ldots$, and Theorem~\ref{thm:Cmixed} again gives $31$, now for $3\le t\le12$; for the total $30$ the largest margin that we found is about $-0.007$, for $(t,s)=(7,23)$. For $k=8$, \dots, $12$, $14$ and $15$ tables were computed in the same way as for
$k=13$, but they were not certified; they lower the numbers $\mathcal{Y}^{\mathrm{VW}}(k)$ of
Table~\ref{tab:Arecsmall} by $0.11$ to $0.15$, and they change no integer, in Theorem~\ref{thm:Arec} or in
Theorem~\ref{thm:Cmixed}.

\subsection{Remarks}\label{ss:Cremarks}
\begin{remark}\label{rem:Cverif}
Part~15 of the program of \S\ref{ss:numerics} carries out the computations of \S\ref{ss:Cnum} and
the recursions of Propositions~\ref{prop:C13} and~\ref{prop:C7}; it takes about two minutes. The program contains
Tables~\ref{tab:C13} and~\ref{tab:C7}, compares the column `$\lambda_s$ of \cite{VW2000}' with the tables of
\cite{VW2000} that it contains, and evaluates the triples of Table~\ref{tab:Cverif}, the thresholds of
Remark~\ref{rem:Cthreshold} at the switch points stated there, and the numbers of Propositions~\ref{prop:C13}
and~\ref{prop:C7}. The searches by which the switch points and the ranges of $t$ in \S\ref{ss:Cnum} and in
Remark~\ref{rem:Csmall} were found are not part of it; their results are numerical observations, which the proofs do
not use.
\end{remark}

\begin{remark}\label{rem:Csmall}
For $k=6$ the method fails, for the table of \cite[Appendix]{VW1995}, truncated at $S=11$ because
$\Delta_{12}=0$: at the switch points of a grid of relative step $5\cdot10^{-4}$ in $[c_0,\frac1{10})$ the largest
value of $k(\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0}))$ is $1.854$, whereas \eqref{eq:Cswitch} requires
$2$. This is the obstruction of Remark~\ref{rem:Asmallk}, where the largest decrease of $k\Psi^\circ$ along a step of
the sequence of \S\ref{ss:Anum} is $1.73$. For $k=7$ and the tables of \cite{VW2000}, Theorem~\ref{thm:Cmixed} gives
$31$ for $3\le t\le11$, which is the bound of \cite{Woo2016}; the largest margin is $0.0283$, for $(t,s)=(8,23)$, and
for the total $30$ it is $-0.0146$, for $(t,s)=(8,22)$.

For $k\ge11$ the classical variables do not help. Heuristically, if the supremum in \eqref{eq:Ccond} is attained at
$\lambda=z_*\approx\tau^\circ$, each classical variable changes the number of variables by about
$1-(k\,\mathcal{G}(z_*)+T_k)/(k(k+1))$; with $k\,\mathcal{G}(z_*)\approx\mathcal{Y}^{\mathrm{VW}}(k)$ this is $-0.08$
and $-0.02$ for $k=11$ and $12$, and positive for $13\le k\le15$. A search over $t\le3k$ for $k=11$ and $12$, and over
$t\le k$ for $13\le k\le15$, with switch points on a grid of relative step $0.01$ in $[0.07,\frac1{10})$, found no
pair $(t,s)$ with $t+s=G^{\mathrm{VW}}(k)-1$. The case $k=11$ comes closest: the largest margin is $-0.0029$, for
$(t,s)=(5,51)$, and it stays negative on a grid of relative step $0.0005$ in $[0.085,\frac1{10})$. With the numbers of
Table~\ref{tab:C13}, the least threshold of Corollary~\ref{cor:Cthreshold} on the grid of
Remark~\ref{rem:Cthreshold} is $68.92\ldots$, and a search over $t\le20$, with switch points in $[0.08,\frac1{10})$,
found no pair $(t,s)$ with $t+s=68$.
\end{remark}

\clearpage
\section{A differencing step for moments of small order}\label{s:appE}
\emph{Final results.} Let $\mathfrak{c}_k$ be the number defined in \S\ref{ss:Eresults}; it equals
$\mathfrak{c}=0.016152\ldots$ when $k$ is even, and $\mathfrak{c}-\frac1{12k}<\mathfrak{c}_k<\mathfrak{c}$ when $k\ge7$
is odd. For every $k\ge6$ one has $G(k)<(C_0^\star-\mathfrak{c}_k)\,k-0.52\sqrt k$, and
$G^+(k)<\frac12(C_0^\star-\mathfrak{c}_k)\,k-0.20\sqrt k$ when $k$ is not a power of $2$. Consequently
$G(k)<6.203476\,k$ for every $k$ (lowered to $6.1976\,k$ in \S\ref{ss:Duniform}), and
$\limsup_{k\to\infty}G(k)/k\le C_0^\star-\mathfrak{c}$, where $C_0^\star-\mathfrak{c}=6.203475\ldots$.
Moreover, for $k\ge37$, every real $\alpha$ and every sufficiently large $N$ one has
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.6437\,k-1.45\sqrt k)}
\]
(Theorems~\ref{thm:Elarge} and~\ref{thm:Eall}); \S\ref{ss:Dfrac} improves this for large $k$, and gives the exponent
$1/(10.6330\,k)$ for every $k\ge37$. The exponent of Weyl type of this appendix, together with tables of permissible
exponents when $k\le23$, also improves the unlocalised bound of \cite{Woo1993}: when $k\ge6$, for every real $\alpha$
there are infinitely many natural numbers $n$ with $\|\alpha n^k\|<n^{-1/(8.9091\,k)}$
(Theorem~\ref{thm:Dfrac}(i)). For $6\le k\le5000$ one has $G(k)\le G^{\mathrm E}(k)$, and
$G^+(k)\le\ell^{\mathrm E}(k)$ when $k$ is not a power of
$2$, with the numbers of Proposition~\ref{prop:Enum} (see Table~\ref{tab:Erec}); for instance $G(37)\le223$,
$G(50)\le306$, $G(100)\le613$ and $G(1000)\le6169$. New tables of permissible exponents give $G(17)\le94$,
$G(18)\le100$, $G(21)\le119$, $G(22)\le126$ and $G(23)\le132$, and $G^+(17)\le47$, $G^+(18)\le50$, $G^+(21)\le60$,
$G^+(22)\le63$ and $G^+(23)\le66$ (Proposition~\ref{prop:Etables}); Appendix~\ref{s:appSmall} lowers the bounds for
$G(k)$ with $k\le23$ further. These results rest on the differencing step of Theorem~\ref{thm:Estep};
Theorem~\ref{thm:Egeneral} gives a more general form of it, and Theorem~\ref{thm:Ereal} a form for moments of real
order. Together with Appendix~\ref{s:appLim}, the step gives the admissible exponents in the last column of
Tables~\ref{tab:B1} and~\ref{tab:B2} (\S\ref{s:appB}).

The largest part of the constant $C_0^\star$ is the number $2+\log\frac{341}{41}=4.118\ldots$, the value of the
potential at the point where the regime changes; it rests on the exponents $k\,\mathfrak{d}(t)$ of \eqref{eq:admexp}
for the moments of smooth Weyl sums (Table~\ref{tab:Dparts} and \S\ref{ss:Dsummary}(iv)). These exponents come from
repeated efficient differencing \cite{Woo1992,Woo1993}. In this appendix they are improved for the orders
$t<1.18\,k$, by a differencing step of a different kind, and the constant decreases accordingly, by
$0.016152\ldots$ (Theorems~\ref{thm:Elarge} and~\ref{thm:Eall}).

In the iterative method of Vaughan and Wooley \cite{Vau1989,Woo1992,VW1995} the first differencing step leads from
the moment of order $2s+2$ of $f(\alpha;P,R)$ to the mean value of $F_1(\alpha)f(\alpha;Q,R)^{2s}$, where $F_1$ is an
exponential sum over $z\le2P$, over $h\le H$ and over a divisor $m$, formed with the differenced polynomial
$m^{-k}((z+hm^k)^k-(z-hm^k)^k)$ (Lemma~\ref{lem:EVW} below). The length of the step is governed by $H$: the larger
$H$ may be taken, the smaller is the exponent that results. In \cite{Woo1992,VW1995} this mean value is estimated by
Cauchy's inequality, applied to the sums over $h$ and $m$, and by further differencing steps; the terms that belong
to two different values of $h$ are thereby discarded. Here Cauchy's inequality is applied to the sum over $m$ only.
A second divisor $m_2$ is extracted from the smooth variables in the usual way, and one has to count the pairs
$(z,h)$, $(z',h')$ at which the values of the differenced polynomial are congruent modulo $m_2^k$. For a single $h$
the values at the points $z\le2P$ cannot be equidistributed to a modulus that exceeds $P$. For the pairs $(z,h)$ we
show that they are equidistributed in mean square, up to a factor $P^{\varepsilon}$, to moduli $m_2^k$ as large as
$P^{4/3}$ (Proposition~\ref{prop:Ecount}), and then no further differencing is needed. The outcome is
Theorem~\ref{thm:Estep}: when $k$ is even and the exponent $\Delta$ for the moment of order $2s$ is at least $k/2$,
the step can be carried out with $H=P^{2\Delta/(3k)}$, whereas repeated differencing leads to
$H=P^{\Delta/(k+\Delta)}$, apart from a term that decays exponentially with $k$.

The count rests on three observations. First, within a pair of residue classes modulo $m_2^{\lceil k/2\rceil}$ the
congruence modulo $m_2^k$ is linear in $z$ and $z'$, so that one has to count points of lattices; this reduces the
problem to two polynomial congruences in two variables, one for the values and one for the slopes
(Lemma~\ref{lem:Elin}). Secondly, the solutions of these two congruences modulo a power of a prime $p$ are counted
by Hensel's lemma, according to the power of $p$ that divides their Jacobian determinant, and those at which this
power is high satisfy a third congruence (Lemma~\ref{lem:Etwo}). Thirdly, the differenced polynomial is homogeneous
in $z$ and $hm^k$, and in consequence the solutions of the three congruences lie on one plane curve that depends
neither on $h$ and $h'$ nor on the slope (Lemma~\ref{lem:Ecurve}). This makes it possible to sum over $h$, $h'$ and
the slopes (Lemma~\ref{lem:Esum}). Degenerate configurations, for instance $h=h'$, where the two congruences have a
common component, are covered by the same argument; no case distinction is needed.

The differencing step has no error term, and it applies to every $k\ge4$. The results for large $k$ are stated in
\S\ref{ss:Eresults}. The count is carried out in \S\ref{ss:Ecount}, Theorem~\ref{thm:Estep} is proved in
\S\ref{ss:Emv}, the exponents for all real orders are derived in \S\ref{ss:Eexp}, and \S\ref{ss:Elarge} contains the
application to large $k$. A more general form of the step is given in \S\ref{ss:Egeneral}. In \S\ref{ss:Erec} the
new exponents are combined with the recursion of \S\ref{ss:Arec}; this gives $G(k)<6.203476\,k$ for every $k$, and
smaller bounds for $G(k)$ for most $k\ge22$ (Theorem~\ref{thm:Eall} and Table~\ref{tab:Erec}). The new
exponents also give a larger exponent of Weyl type (Lemma~\ref{lem:Eck}); this improves the terms of lower order,
and together with $\mathfrak{c}$ it lowers the constant $10.7336$ of Theorem~\ref{thm:Afrac} on fractional parts to
$10.6437$ (Theorem~\ref{thm:Eall}(iii)). In
\S\ref{ss:Etables} the step is extended to moments of real order and put into the iterative schemes that produce
tables of permissible exponents; this gives $G(17)\le94$ and $G(18)\le100$, and tables for $k=21$, $k=22$ and $k=23$
with which the bounds for $G(k)$ are smaller than those of \S\ref{ss:Erec} by $3$, $2$ and $2$, respectively
(Proposition~\ref{prop:Etables}). The parts of the
program that concern this appendix are described in \S\ref{ss:Everif}.

\subsection{Results}\label{ss:Eresults}
Recall from \S\ref{ss:arcs} and \S\ref{ss:weyl} the notions of an admissible exponent and of a weight-uniform
admissible exponent for the moment of order $u$. For $k\ge4$ put
\[
\mathfrak{e}_k:=\frac{k}{k+\lceil k/2\rceil},\qquad\text{so that}\qquad \mathfrak{e}_k=\frac23\ \text{ if $k$ is
even},\qquad\mathfrak{e}_k=\frac{2k}{3k+1}\ \text{ if $k$ is odd.}
\]

\begin{theorem}\label{thm:Estep}
Let $k\ge4$ and $s\in\mathbb{N}$, and let $\Delta$ be an admissible exponent for the moment of order $2s$ with
$\frac12k\le\Delta\le k$. Then the number
\[
\Delta-1+\Bigl(1-\frac{\mathfrak{e}_k\,\Delta}{k}\Bigr)\Bigl(1-\frac{\Delta}{k}\Bigr)
\]
is an admissible exponent for the moment of order $2s+2$.
\end{theorem}

In terms of $\delta:=\Delta/k$ the step lowers the exponent by
\[
\mathfrak{a}_k(\delta):=\delta\bigl(1+\mathfrak{e}_k(1-\delta)\bigr).
\]
The step by which \eqref{eq:admexp} is proved lowers it by $(2-\mathfrak{o})\delta/(1+\delta)$, where
$0\le\mathfrak{o}\le2^{1-k}$ (Lemma~\ref{lem:Eclassical}). Now $\mathfrak{a}_k(\delta)-2\delta/(1+\delta)$ equals
$\delta(1-\delta)(\mathfrak{e}_k(1+\delta)-1)/(1+\delta)$, which for $0<\delta<1$ is positive exactly when
\[
\delta>\delta_k^\circ:=\frac{1-\mathfrak{e}_k}{\mathfrak{e}_k};\qquad\delta_k^\circ=\frac12\ \text{ if $k$ is
even},\qquad\delta_k^\circ=\frac{k+1}{2k}\ \text{ if $k$ is odd.}
\]
So the new step is the longer one for the exponents that exceed $k\,\delta_k^\circ$, and we combine the two. For
$k\ge6$ let
\[
t_k^\circ:=\frac{2k}{1+\mathfrak{e}_k}\,\log\frac{2\,\mathfrak{e}_k^2}{1-\mathfrak{e}_k},\qquad
\mathfrak{c}_k:=1-\delta_k^\circ-\log\delta_k^\circ-\frac{t_k^\circ}{k},
\]
and for $t\ge0$ let $\mathfrak{d}_{\mathrm E}(t)\in(0,1]$ be defined by
\begin{equation}\label{eq:EdE}
\frac{\mathfrak{d}_{\mathrm E}(t)}{1+\mathfrak{e}_k-\mathfrak{e}_k\,\mathfrak{d}_{\mathrm E}(t)}
=\exp\Bigl(-\frac{(1+\mathfrak{e}_k)\,t}{2k}\Bigr)\quad(0\le t\le t_k^\circ),\qquad
\mathfrak{d}_{\mathrm E}(t):=\mathfrak{d}(t+\mathfrak{c}_kk)\quad(t\ge t_k^\circ).
\end{equation}
The left hand side of the first equation increases with $\mathfrak{d}_{\mathrm E}(t)$, and at $t=t_k^\circ$ both
definitions give the value $\delta_k^\circ$: for the first one note that
$\delta_k^\circ/(1+\mathfrak{e}_k-\mathfrak{e}_k\delta_k^\circ)=(1-\mathfrak{e}_k)/(2\mathfrak{e}_k^2)$, and for the
second that $\mathfrak{d}(t)+\log\mathfrak{d}(t)=1-t/k$. The function $\mathfrak{d}_{\mathrm E}$ is the solution of
the differential equation
\begin{equation}\label{eq:Eode}
\frac{\mathrm{d}\delta}{\mathrm{d}t}=-\frac{\mathfrak{a}_k^*(\delta)}{2k},\qquad
\mathfrak{a}_k^*(\delta):=\max\Bigl\{\mathfrak{a}_k(\delta),\,\frac{2\delta}{1+\delta}\Bigr\},
\end{equation}
with $\delta(0)=1$ (see \S\ref{ss:Eexp}), whereas $\mathfrak{d}$ solves the same equation with
$2\delta/(1+\delta)$ in place of $\mathfrak{a}_k^*(\delta)$; so $\mathfrak{d}_{\mathrm E}(t)<\mathfrak{d}(t)$ for
$t>0$. When $k$ is even, we have $t_k^\circ=\frac65\,k\log\frac83=1.176995\ldots k$ and
\begin{equation}\label{eq:Ec}
\mathfrak{c}_k=\mathfrak{c}:=\frac12+\log2-\frac65\log\frac83=0.016152\ldots,\qquad
\mathfrak{d}_{\mathrm E}(t)=\frac{5}{2+3\,\mathrm{e}^{5t/(6k)}}\quad(0\le t\le t_k^\circ).
\end{equation}
When $k\ge7$ is odd, one has $\mathfrak{c}-\frac1{12k}<\mathfrak{c}_k<\mathfrak{c}$ (Lemma~\ref{lem:Eck}).
The functions $\mathfrak{a}_k^*$, $\mathfrak{d}_{\mathrm E}$ and the numbers $t_k^\circ$, $\mathfrak{c}_k$ depend on
$k$ only through $\mathfrak{e}_k$ and through the scaling of $t$.

\begin{theorem}\label{thm:Eexp}
Let $k\ge6$. For every real number $t>0$ the number $k\,\mathfrak{d}_{\mathrm E}(t)$ is a weight-uniform admissible
exponent for the moment of order $t$. In particular, the mean value estimate \eqref{eq:admexp} holds with
$\mathfrak{d}_{\mathrm E}$ in place of $\mathfrak{d}$, and for $t\ge t_k^\circ$ the exponent that \eqref{eq:admexp}
provides for the order $t+\mathfrak{c}_kk$ is available already for the order $t$.
\end{theorem}

For large $k$ we combine this with the potential of \S\ref{ss:Achains}. Let $\mathcal{Y}_k(\Theta)$ be the number that
is defined there, and let $\mathcal{Y}_k^{\mathrm E}(\Theta)$ be the number that is defined in the same way with
$\tau_k^{\mathrm E}=1/(\kappa_k^{\mathrm E}k)$ in place of $\tau_k=1/(9.027901\,k)$, where $\kappa_k^{\mathrm E}\le8.8803$
is the number of \S\ref{ss:Eexp}: by Lemma~\ref{lem:Eck}(ii), Theorem~\ref{thm:Eexp} gives an exponent of Weyl type
that exceeds $\tau_k^{\mathrm E}$.

\begin{theorem}\label{thm:Elarge}
Let $k\ge5000$, and let $\Theta$ be as in Lemma~\textup{\ref{lem:Alarge}}. Then the assertions of
Theorem~\textup{\ref{thm:Aexplicit}(i)} and~\textup{(ii)} hold with $\mathcal{Y}_k^{\mathrm E}(\Theta)-\mathfrak{c}_k\,k$
in place of $\mathcal{Y}_k(\Theta)$. Consequently
\[
G(k)\le(C_0^\star-\mathfrak{c}_k)\,k-1.0186\,\sqrt k+\tfrac73\log k+12 ,
\]
and if $k$ is not a power of $2$, then
$G^+(k)\le\frac12(C_0^\star-\mathfrak{c}_k)\,k-0.5093\,\sqrt k+\frac76\log k+7$. In particular
\[
\limsup_{k\to\infty}\frac{G(k)}{k}\le C_0^\star-\mathfrak{c}=6.203475\ldots .
\]
\end{theorem}

Thus the first entry of Table~\ref{tab:Dparts}, the number $2+\log\frac{341}{41}=4.118310\ldots$, is replaced by
$4.102158\ldots$, and the other entries are unchanged. For comparison, the refinements of Appendix~\ref{s:appendix}
gain $0.0031$ in all on the bands with $D\ge15$, and further van der Corput processes would give about $10^{-3}$ at
most (\S\ref{ss:Dsummary}). The gain $\mathfrak{c}$ has a different source: the moments of smooth Weyl sums, and not
the sums $\mathcal{S}$ of \S\ref{s:exp}. In the same way the constant $C_0$
of the main text becomes $C_0-\mathfrak{c}=6.297082\ldots$ for large $k$; we do not carry this out, since the bounds
of Theorem~\ref{thm:Elarge} are smaller. Three remarks on the scope of these results follow.

(1) Theorem~\ref{thm:Estep} gains nothing when $\Delta<k\,\delta_k^\circ$, and its proof does not extend to smaller
$\Delta$: with a modulus $m_2^k=P^{X}$ the diagonal terms of the count require that $H\le P^{1-X(1-\delta)}$ and the
other terms that $H\le P^{X\delta/2}$, where $\delta=\Delta/k$, and for $\delta<\frac12$ the best choice of $X$
gives $H=P^{\delta/(2-\delta)}$, which is smaller than $P^{\delta/(1+\delta)}$.

(2) Theorem~\ref{thm:Eexp} also enlarges the exponent of Weyl type, the number $\tau(k)$ of \textup{(B1)}. For even
$k\ge6$ the term $w=k$, with the exponent $k\,\mathfrak{d}_{\mathrm E}(2k)$, gives $\tau(k)\ge1/(8.887459\,k)$, whereas
$\tau_k=1/(9.027901\,k)$; the term with $w$ near $0.9806\,k$ gives a little more, namely $\tau(k)>1/(8.8803\,k)$ for
$k\ge5000$ (Lemma~\ref{lem:Eck}(ii)). This is the source of the number $\mathcal{Y}_k^{\mathrm E}(\Theta)$ in
Theorem~\ref{thm:Elarge}; with $\tau_k$ the coefficient of $\sqrt k$ there would be $0.9856$. The same exponent shortens
the sequences of \S\ref{ss:Erec}, and in Theorem~\ref{thm:Eall}(iii) it lowers, together with $\mathfrak{c}$, the
constant $10.7336$ of Theorem~\ref{thm:Afrac} on fractional parts to $10.6437$; of the difference, $0.0738$ comes from
the exponent of Weyl type and $0.0162$ from $\mathfrak{c}$.

(3) The theorems of Appendix~\ref{s:appendix} for $k<5000$ rest on the recursion of \S\ref{ss:Arec}. It is combined
with Theorem~\ref{thm:Eexp} in \S\ref{ss:Erec}. For the exponents $k$ for which tables of permissible exponents are
available, the step is more useful in the form of Theorem~\ref{thm:Egeneral} (\S\ref{ss:Egeneral}), and in
\S\ref{ss:Etables} it is used in that form.

\subsection{Congruences for the differenced polynomial}\label{ss:Ecount}
In this subsection $k\ge4$ and $D$ are natural numbers, and $P\ge1$ and $H\ge1$ are real numbers. We write $\omega(m)$
for the number of distinct prime factors of a natural number $m$, and $d(m)$ for the number of its divisors. For
integers $z$ and $h$ let
\begin{gather*}
\mathfrak{f}_h(z):=D^{-1}\bigl((z+hD)^k-(z-hD)^k\bigr)=h\,\Phi_0(z,hD),\\
\text{where}\qquad\Phi_0(z,y):=2\sum_{0\le j<k/2}\binom{k}{2j+1}z^{k-1-2j}y^{2j} .
\end{gather*}
For $D=m^k$ this is the polynomial $m^{-k}((z+hm^k)^k-(z-hm^k)^k)$ of \cite[\S2]{VW1995}. Derivatives of
$\mathfrak{f}_h$ are taken with respect to $z$. Let
\[
\mathfrak{w}(v):=(v+1)^k-(v-1)^k,\qquad
\mathfrak{q}:=\mathfrak{w}'^{\,2}\,\mathfrak{w}''+\mathfrak{w}\,\mathfrak{w}'\,\mathfrak{w}'''
-2\,\mathfrak{w}\,\mathfrak{w}''^{\,2} ;
\]
thus $\mathfrak{w}(v)=\Phi_0(v,1)$ is a polynomial of degree $k-1$ with leading coefficient $2k$, and
$\mathfrak{q}/\mathfrak{w}'^{\,3}$ is the derivative of $\mathfrak{w}\mathfrak{w}''/\mathfrak{w}'^{\,2}$. The form
$\partial_z^i\Phi_0$ has degree $k-1-i$ and integer coefficients, and so
\begin{equation}\label{eq:Ehom}
\mathfrak{f}_h^{(i)}(z)=h^{k-i}D^{k-1-i}\,\mathfrak{w}^{(i)}\Bigl(\frac{z}{hD}\Bigr)\qquad(0\le i\le3,\ h\ne0);
\end{equation}
moreover, if $p$ is a prime with $p\nmid hD$, and if $a\equiv vhD\pmod{p^j}$, then the same holds as a congruence,
namely $\mathfrak{f}_h^{(i)}(a)\equiv h^{k-i}D^{k-1-i}\,\mathfrak{w}^{(i)}(v)\pmod{p^j}$. The polynomial
$\mathfrak{q}$ is not identically zero: the roots of $\mathfrak{w}$ are the $k-1$ distinct numbers $(\zeta+1)/(\zeta-1)$ with
$\zeta^k=1$ and $\zeta\ne1$, at each of them $\mathfrak{q}=\mathfrak{w}'^{\,2}\mathfrak{w}''$ and
$\mathfrak{w}'\ne0$, and $\mathfrak{w}''$ is a non-zero polynomial of degree $k-3$. For
$\mathfrak{z}=(z,h)\in\mathbb{Z}^2$ we write $\mathfrak{f}(\mathfrak{z}):=\mathfrak{f}_h(z)$ and
\[
\mathfrak{D}(\mathfrak{z}):=h\,\mathfrak{f}_h'(z)\,\mathfrak{f}_h''(z)\,\Bigl(\mathfrak{f}_h'(z)^2\mathfrak{f}_h''(z)
+\mathfrak{f}_h(z)\mathfrak{f}_h'(z)\mathfrak{f}_h'''(z)-2\,\mathfrak{f}_h(z)\mathfrak{f}_h''(z)^2\Bigr),
\]
so that, by \eqref{eq:Ehom},
\begin{equation}\label{eq:ED}
\mathfrak{D}(\mathfrak{z})=h^{5k-6}D^{5k-12}\,\bigl(\mathfrak{w}'\,\mathfrak{w}''\,\mathfrak{q}\bigr)
\Bigl(\frac{z}{hD}\Bigr)\qquad(h\ne0),
\end{equation}
with the corresponding congruence modulo $p$ when $p\nmid hD$. Let $\mathscr{Z}$ be the set of all
$\mathfrak{z}=(z,h)\in\mathbb{Z}^2$ with $1\le z\le2P$ and $1\le h\le H$, and for $m\in\mathbb{N}$ let
$\mathscr{Z}(m)$ be the set of all $\mathfrak{z}\in\mathscr{Z}$ with $(m,\mathfrak{D}(\mathfrak{z}))=1$.

\begin{proposition}\label{prop:Ecount}
Let $m$ be a natural number with $(m,k!\,D)=1$, put
\[
q:=m^k,\qquad r_1:=m^{\lceil k/2\rceil},\qquad r_2:=m^{\lfloor k/2\rfloor},
\]
and suppose that $r_1\le2P$. Let $\mathscr{N}(m)$ be the number of pairs
$(\mathfrak{z},\mathfrak{z}')\in\mathscr{Z}(m)^2$ with
$\mathfrak{f}(\mathfrak{z})\equiv\mathfrak{f}(\mathfrak{z}')\pmod q$. Then, for every $\varepsilon>0$,
\[
\mathscr{N}(m)\ll m^{\varepsilon}\Bigl(H^2\Bigl(r_1+\frac{P}{r_2^{1/2}}+\frac{P^2}{q}\Bigr)
+H\Bigl(P+\frac{P^2}{r_1r_2^{1/2}}\Bigr)\Bigr),
\]
where the implied constant depends on $k$ and $\varepsilon$ only.
\end{proposition}
The pairs with $\mathfrak{z}=\mathfrak{z}'$ contribute $\#\mathscr{Z}(m)$ to $\mathscr{N}(m)$, and a count of the
remaining pairs that corresponds to equidistribution modulo $q$ would be about $(PH)^2/q$. When $k$ is even and $q$
is of size $P^{4/3}$, the bound of the proposition is $P^{\varepsilon}(H^2P^{2/3}+HP)$, which is the sum of these two
numbers, up to the factor $P^{\varepsilon}$. For odd $k$ this holds with $q$ of size $P^{4k/(3k+1)}$; see the proof of
Theorem~\ref{thm:Estep}.

\begin{lemma}[linearisation]\label{lem:Elin}
Let $m$, $q$, $r_1$ and $r_2$ be as in Proposition~\textup{\ref{prop:Ecount}}, and let
$B:=\lceil2P/r_1\rceil$. For natural numbers $h$ and $h'$ that are coprime to $m$, for coprime integers $n$ and $n'$,
and for a divisor $r_3$ of $r_2$, let $\mathscr{I}(r_3;h,h',n,n')$ be the set of all pairs $(a,a')$ of residue classes
modulo $r_3$ with $(r_3,\mathfrak{D}(a,h)\mathfrak{D}(a',h'))=1$ and
$E_1(a,a')\equiv E_2(a,a')\equiv0\pmod{r_3}$, where
\[
E_1(a,a'):=\mathfrak{f}_h(a)-\mathfrak{f}_{h'}(a'),\qquad E_2(a,a'):=n\,\mathfrak{f}_h'(a)-n'\,\mathfrak{f}_{h'}'(a').
\]
Then
\[
\mathscr{N}(m)\le(k-1)^{\omega(m)}\Bigl(H^2r_1+\sum_{1\le d<B}\frac{r_1}{r_3(d)}\sum_{h,h'}\sum_{(n,n')}
\#\mathscr{I}\bigl(r_3(d);h,h',n,n'\bigr)\Bigr),
\]
where $r_3(d):=r_2/(d,r_2)$, where $h$ and $h'$ run over the natural numbers up to $H$ that are coprime to $m$, and $(n,n')$ over the pairs of
coprime integers with $|n|<B/d$ and $|n'|<B/d$.
\end{lemma}
\begin{proof}
If $(z,h)\in\mathscr{Z}(m)$, then $(h,m)=1$, since $h$ divides $\mathfrak{D}(z,h)$. Fix natural numbers $h,h'\le H$
that are coprime to $m$. Every integer $z$ with $1\le z\le2P$ can be written as $z=a+r_1t$ with $1\le a\le r_1$ and
$0\le t<B$. The Taylor coefficients $\mathfrak{f}_h^{(i)}(a)/i!$ are integers, and $r_1^2\equiv0\pmod q$. Hence, for
$z=a+r_1t$ and $z'=a'+r_1t'$, we have
\[
\mathfrak{f}_h(z)-\mathfrak{f}_{h'}(z')\equiv E_1(a,a')+r_1\bigl(t\,\mathfrak{f}_h'(a)-t'\,\mathfrak{f}_{h'}'(a')\bigr)
\pmod q .
\]
Suppose that $(z,h)$ and $(z',h')$ lie in $\mathscr{Z}(m)$ and that the left hand side is divisible by $q$. Then
$(m,\mathfrak{D}(a,h)\mathfrak{D}(a',h'))=1$, because $\mathfrak{D}(z,h)\equiv\mathfrak{D}(a,h)$ modulo every prime
that divides $m$, and $E_1(a,a')\equiv0\pmod{r_1}$. Let $\mathscr{C}_{h,h'}$ be the set of the pairs $(a,a')$ with
$1\le a,a'\le r_1$ that have these two properties. For $(a,a')\in\mathscr{C}_{h,h'}$ the admissible pairs $(t,t')$
satisfy
\[
t\,\mathfrak{f}_h'(a)-t'\,\mathfrak{f}_{h'}'(a')\equiv-E_1(a,a')/r_1\pmod{r_2},
\]
so that the difference of two of them lies in the lattice
\[
\mathscr{L}_{a,a'}:=\{(x,x')\in\mathbb{Z}^2:\ x\,\mathfrak{f}_h'(a)\equiv x'\,\mathfrak{f}_{h'}'(a')\pmod{r_2}\}
\]
and in the square $(-B,B)^2$. Hence their number is at most the number of points of $\mathscr{L}_{a,a'}$ in
$(-B,B)^2$, that is, at most $1$ plus the number of such points other than the origin.

The set $\mathscr{C}_{h,h'}$ has at most $(k-1)^{\omega(m)}r_1$ elements. Indeed, let $a$ be given, and let $p^l$ be
the power of a prime $p$ that divides $r_1$ exactly. The polynomial $\mathfrak{f}_{h'}(X)-\mathfrak{f}_h(a)$ has
degree $k-1$ modulo $p$, since $p\nmid2kh'$, and $p\nmid\mathfrak{f}_{h'}'(a')$ when $p\nmid\mathfrak{D}(a',h')$. So
it has at most $k-1$ roots $a'$ modulo $p$ of the kind required, these are simple, and each is the reduction of
exactly one root modulo $p^l$.

Now let $(x,x')\ne(0,0)$ be a point of $(-B,B)^2$, and write $(x,x')=d\,(n,n')$ with $d\in\mathbb{N}$ and coprime
integers $n$ and $n'$; then $d<B$, and $|n|,|n'|<B/d$. This point lies in $\mathscr{L}_{a,a'}$ if and only if
$E_2(a,a')\equiv0\pmod{r_3(d)}$. In that case the reduction of $(a,a')$ modulo $r_3(d)$ lies in
$\mathscr{I}(r_3(d);h,h',n,n')$. Conversely, each element of this set is the reduction of at most
$(k-1)^{\omega(m)}r_1/r_3(d)$ elements of $\mathscr{C}_{h,h'}$: there are $r_1/r_3(d)$ choices for $a$, and then, by
the argument of the preceding paragraph, the class of $a'$ modulo $p^l$ is determined by its class modulo the power
of $p$ in $r_3(d)$ when $p\mid r_3(d)$, and it is one of at most $k-1$ classes otherwise. The lemma follows on summing
over $(a,a')$, over $(x,x')$ and over $h$ and $h'$.
\end{proof}

We need Hensel's lemma for two polynomials in two variables, in a form that counts the solutions near a zero at
which the Jacobian determinant is divisible by $p$.

\begin{lemma}\label{lem:Ehensel}
Let $p$ be a prime, let $f=(f_1,f_2)$ with $f_1,f_2\in\mathbb{Z}_p[x_1,x_2]$, and let $J$ be the determinant of
the matrix $\mathrm{D}f:=(\partial f_i/\partial x_j)$. Let $l$ and $i$ be integers with $0\le2i<l$, and let
$\mathbf{c}\in\mathbb{Z}_p^2$ be a point with $f(\mathbf{c})\equiv0\pmod{p^l}$ and $p^i\,\|\,J(\mathbf{c})$.

\textup{(i)} There is exactly one $\boldsymbol\xi\in\mathbb{Z}_p^2$ with $f(\boldsymbol\xi)=0$ and
$\boldsymbol\xi\equiv\mathbf{c}\pmod{p^{l-i}}$, and $p^i\,\|\,J(\boldsymbol\xi)$.

\textup{(ii)} Exactly $p^i$ residue classes $\mathbf{c}'$ modulo $p^l$ satisfy
$\mathbf{c}'\equiv\boldsymbol\xi\pmod{p^{l-i}}$ and $f(\mathbf{c}')\equiv0\pmod{p^l}$.
\end{lemma}
\begin{proof}
For $\mathbf{x},\mathbf{y}\in\mathbb{Z}_p^2$ the difference
$f(\mathbf{x}+\mathbf{y})-f(\mathbf{x})-\mathrm{D}f(\mathbf{x})\mathbf{y}$ is a combination of $y_1^2$, $y_1y_2$
and $y_2^2$ with coefficients in $\mathbb{Z}_p^2$. Let $A(\mathbf{x})$ be the adjugate of $\mathrm{D}f(\mathbf{x})$,
so that $\mathrm{D}f\cdot A=A\cdot\mathrm{D}f=J$ times the identity. (i) Put
$\mathbf{c}_1:=\mathbf{c}-J(\mathbf{c})^{-1}A(\mathbf{c})f(\mathbf{c})$. Then
$\mathbf{c}_1\equiv\mathbf{c}\pmod{p^{l-i}}$, hence $f(\mathbf{c}_1)\equiv0\pmod{p^{2(l-i)}}$ by the first remark,
and $p^i\,\|\,J(\mathbf{c}_1)$ because $l-i>i$. As $2(l-i)\ge l+1$, we may repeat this with $\mathbf{c}_1$ and
$2(l-i)$ in place of $\mathbf{c}$ and $l$, and so on; the points so obtained converge to a zero
$\boldsymbol\xi$ of $f$ with the properties stated. If $\boldsymbol\xi+\mathbf{y}$ is another zero with
$\mathbf{y}\equiv0\pmod{p^{l-i}}$ and $\mathbf{y}\ne0$, then $\mathrm{D}f(\boldsymbol\xi)\mathbf{y}$ is a combination
of the products $y_ay_b$, and on multiplying by $A(\boldsymbol\xi)$ we see that $J(\boldsymbol\xi)\mathbf{y}$ is one
as well. This is impossible: if $p^e$ is the exact power of $p$ that divides $\mathbf{y}$, then $e>i$, and the two
sides are divisible exactly by $p^{i+e}$ and at least by $p^{2e}$. (ii) For $\mathbf{u}\in\mathbb{Z}_p^2$ we have
$f(\boldsymbol\xi+p^{l-i}\mathbf{u})\equiv p^{l-i}\,\mathrm{D}f(\boldsymbol\xi)\mathbf{u}\pmod{p^l}$, since
$2(l-i)\ge l$. So we have to count the classes $\mathbf{u}$ modulo $p^i$ with
$\mathrm{D}f(\boldsymbol\xi)\mathbf{u}\equiv0\pmod{p^i}$. By the theory of elementary divisors,
$\mathrm{D}f(\boldsymbol\xi)$ is the product of a diagonal matrix with entries $p^{e_1}$ and $p^{e_2}$, where
$e_1+e_2=i$, with invertible matrices over $\mathbb{Z}_p$ on either side, and the number of these classes is
$p^{e_1}p^{e_2}=p^i$.
\end{proof}

\begin{lemma}[two congruences]\label{lem:Etwo}
Let $p$ be a prime with $p\nmid k!\,D$, let $h$ and $h'$ be natural numbers that are not divisible by $p$, let $n$
and $n'$ be coprime integers, and let $E_1$ and $E_2$ be as in Lemma~\textup{\ref{lem:Elin}}. Put
\[
E_3(a,a'):=n^2\,\mathfrak{f}_h''(a)-n'^2\,\mathfrak{f}_{h'}''(a'),
\]
and for integers $i\ge0$ let $\mathscr{T}(p^i)$ be the set of all pairs $(a,a')$ of residue classes modulo $p^i$
with $p\nmid\mathfrak{D}(a,h)\mathfrak{D}(a',h')$ and $E_1\equiv E_2\equiv E_3\equiv0\pmod{p^i}$; thus
$\mathscr{T}(p^0)$ has one element. Let $l\in\mathbb{N}$ and $l_1:=\lceil l/2\rceil$. Then
\[
\#\mathscr{I}(p^l;h,h',n,n')\le(k-1)(k-2)\sum_{\substack{0\le i<l_1\\ \mathscr{T}(p^i)\ne\emptyset}}p^i
+p^{\,l-l_1}\,\#\mathscr{T}(p^{l_1}) .
\]
\end{lemma}
\begin{proof}
Let $(a,a')\in\mathscr{I}(p^l;h,h',n,n')$. Then $\mathfrak{f}_h'(a)$ and $\mathfrak{f}_{h'}'(a')$ are not divisible
by $p$, and as $E_2(a,a')\equiv0\pmod p$ and $(n,n')=1$, neither are $n$ and $n'$. Let $J$ be the Jacobian
determinant of $(E_1,E_2)$ with respect to $(a,a')$. Then
\begin{equation}\label{eq:EJ}
J=n\,\mathfrak{f}_h''(a)\mathfrak{f}_{h'}'(a')-n'\,\mathfrak{f}_h'(a)\mathfrak{f}_{h'}''(a'),\qquad
n\,J=\mathfrak{f}_{h'}'(a')\,E_3-n'\,\mathfrak{f}_{h'}''(a')\,E_2 ,
\end{equation}
as one checks by expanding the right hand side of the second equation. We call $(a,a')$ \emph{shallow of level $i$}
if $p^i\,\|\,J(a,a')$ with $2i<l$, and \emph{deep} if $p^{l_1}\mid J(a,a')$; each element of the set is of exactly
one of these kinds.

Let $(a,a')$ be shallow of level $i$. By Lemma~\ref{lem:Ehensel}(i) there is a point
$\boldsymbol\xi\in\mathbb{Z}_p^2$ with $E_1(\boldsymbol\xi)=E_2(\boldsymbol\xi)=0$,
$\boldsymbol\xi\equiv(a,a')\pmod{p^{l-i}}$ and $p^i\,\|\,J(\boldsymbol\xi)$, and by
Lemma~\ref{lem:Ehensel}(ii) at most $p^i$ elements of $\mathscr{I}(p^l;h,h',n,n')$ belong to the same
$\boldsymbol\xi$. The number of zeros $\boldsymbol\xi$ of $(E_1,E_2)$ in $\mathbb{Z}_p^2$ with
$J(\boldsymbol\xi)\ne0$ is at most $(k-1)(k-2)$: if $G$ is a greatest common divisor of $E_1$ and $E_2$ in
$\mathbb{Q}_p[a,a']$, then $G(\boldsymbol\xi)\ne0$, since otherwise the gradients of $E_1$ and $E_2$ at
$\boldsymbol\xi$ would both be multiples of that of $G$, and $J(\boldsymbol\xi)$ would vanish; so $\boldsymbol\xi$ is
a common zero of the coprime polynomials $E_1/G$ and $E_2/G$, whose degrees are at most $k-1$ and $k-2$, and
B\'ezout's theorem applies. Finally, by \eqref{eq:EJ} and since $E_2(\boldsymbol\xi)=0$, the number
$E_3(\boldsymbol\xi)$ is divisible by $p^i$, so that the reduction of $\boldsymbol\xi$ modulo $p^i$ belongs to
$\mathscr{T}(p^i)$. This accounts for the first term.

Let $(a,a')$ be deep. By \eqref{eq:EJ} and since $E_2(a,a')\equiv0\pmod{p^l}$, we have
$E_3(a,a')\equiv0\pmod{p^{l_1}}$, so that the reduction of $(a,a')$ modulo $p^{l_1}$ belongs to
$\mathscr{T}(p^{l_1})$. Conversely, each element of $\mathscr{T}(p^{l_1})$ is the reduction of at most $p^{\,l-l_1}$
pairs $(a,a')$ modulo $p^l$ with $E_1(a,a')\equiv0\pmod{p^l}$: there are $p^{\,l-l_1}$ choices for $a$, and $a'$ is
then determined, because $p\nmid\mathfrak{f}_{h'}'(a')$.
\end{proof}
A common component of the curves $E_1=0$ and $E_2=0$, such as the line $a=a'$ when $h=h'$ and $n=n'$, causes no
difficulty here: its points are deep.

Next we use the homogeneity \eqref{eq:Ehom}. Let $p$, $h$, $h'$, $n$ and $n'$ be as in Lemma~\ref{lem:Etwo}, with
$p\nmid nn'$, let $i\ge0$, and let $\mu$ and $\nu$ be the residue classes modulo $p^i$ with $h'\equiv\mu h$ and
$n'\equiv\nu n$. The substitution $a\equiv vhD$, $a'\equiv v'h'D\pmod{p^i}$ is a bijection between the pairs $(a,a')$
and the pairs $(v,v')$ of residue classes modulo $p^i$. By \eqref{eq:Ehom} and \eqref{eq:ED} it carries
$\mathscr{T}(p^i)$ to the set of the pairs $(v,v')$ for which
\begin{equation}\label{eq:Eunits}
p\nmid\mathfrak{w}'(v)\,\mathfrak{w}''(v)\,\mathfrak{q}(v)\,\mathfrak{w}'(v')\,\mathfrak{w}''(v')\,\mathfrak{q}(v')
\end{equation}
and
\begin{equation}\label{eq:Esys}
\mathfrak{w}(v)\equiv\mu^k\,\mathfrak{w}(v'),\qquad\mathfrak{w}'(v)\equiv\nu\mu^{k-1}\,\mathfrak{w}'(v'),\qquad
\mathfrak{w}''(v)\equiv\nu^2\mu^{k-2}\,\mathfrak{w}''(v')\pmod{p^i} .
\end{equation}
In particular $\#\mathscr{T}(p^i)$ is a number $T(p^i;\mu,\nu)$ that depends only on $p^i$, $\mu$ and $\nu$, and
neither on $D$ nor otherwise on $h$, $h'$, $n$ and $n'$.

\begin{lemma}[the curve of the triple system]\label{lem:Ecurve}
Let $p>k$ be a prime and $i\ge0$, and let $\mathscr{V}(p^i)$ be the set of all pairs $(v,v')$ of residue classes modulo
$p^i$ that satisfy \eqref{eq:Eunits} and
\[
\mathfrak{w}(v)\,\mathfrak{w}''(v)\,\mathfrak{w}'(v')^2\equiv\mathfrak{w}(v')\,\mathfrak{w}''(v')\,\mathfrak{w}'(v)^2
\pmod{p^i} .
\]

\textup{(i)} One has $\#\mathscr{V}(p^i)\le(2k-4)\,p^i$.

\textup{(ii)} For every $\nu$ that is not divisible by $p$, the sum of $T(p^i;\mu,\nu)$ over the classes $\mu$
modulo $p^i$ that are not divisible by $p$ is the number of $(v,v')\in\mathscr{V}(p^i)$ with
\[
\varrho_1^{\,2-k}\varrho_2^{\,k-1}\equiv\nu^k\pmod{p^i},\qquad\text{where}\quad
\varrho_1:=\frac{\mathfrak{w}'(v)}{\mathfrak{w}'(v')},\quad\varrho_2:=\frac{\mathfrak{w}''(v)}{\mathfrak{w}''(v')} .
\]
\end{lemma}
\begin{proof}
For $i=0$ both assertions are trivial; let $i\ge1$. (i) Fix $v$, and let
\[
G(X):=\mathfrak{w}(v)\,\mathfrak{w}''(v)\,\mathfrak{w}'(X)^2-\mathfrak{w}'(v)^2\,\mathfrak{w}(X)\,\mathfrak{w}''(X),
\]
a polynomial of degree at most $2k-4$. Let $v'$ be a root of $G$ modulo $p$ for which \eqref{eq:Eunits} holds. Then
$\mathfrak{w}(v)\mathfrak{w}''(v)$ is congruent to
$\mathfrak{w}'(v)^2\mathfrak{w}(v')\mathfrak{w}''(v')/\mathfrak{w}'(v')^2$, and on inserting this in the
derivative of $G$ we find that
\[
G'(v')\equiv-\mathfrak{w}'(v)^2\,\frac{\mathfrak{q}(v')}{\mathfrak{w}'(v')}\not\equiv0\pmod p .
\]
So these roots are simple. In particular, if there is one, then $G$ does not vanish identically modulo $p$; so
there are at most $2k-4$ of them, and each is the reduction of exactly one root modulo $p^i$. (ii) Let $(v,v')$ and $\mu$ satisfy \eqref{eq:Eunits} and \eqref{eq:Esys}. The last two congruences of
\eqref{eq:Esys} read $\nu\mu^{k-1}\equiv\varrho_1$ and $\nu^2\mu^{k-2}\equiv\varrho_2$. They give
$\mu^k\equiv\varrho_1^2/\varrho_2$, so that the first congruence is the one that defines $\mathscr{V}(p^i)$, and
$\mu\equiv\nu\varrho_1/\varrho_2$; inserting this in $\nu\mu^{k-1}\equiv\varrho_1$ we obtain
$\nu^k\equiv\varrho_1^{2-k}\varrho_2^{k-1}$. Conversely, if $(v,v')\in\mathscr{V}(p^i)$ satisfies the last congruence,
then $\mu:=\nu\varrho_1/\varrho_2$ satisfies $\nu\mu^{k-1}\equiv\varrho_1$, hence
$\mu^k\equiv\varrho_1^2/\varrho_2$ and $\nu^2\mu^{k-2}\equiv\varrho_2$, and \eqref{eq:Esys} holds; and no other
$\mu$ does.
\end{proof}

\begin{lemma}[the sum over $h$, $h'$ and the slopes]\label{lem:Esum}
Let $r_3$ be a natural number with $(r_3,k!\,D)=1$, and let $L\ge1$. Then
\[
\sum_{h,h'}\sum_{(n,n')}\#\mathscr{I}(r_3;h,h',n,n')\le36\,d(r_3)\,C^{\omega(r_3)}\,H\bigl(H+r_3^{1/2}\bigr)
\bigl(r_3^{1/2}+L^2\bigr),
\]
where $h$ and $h'$ run over the natural numbers up to $H$ that are coprime to $r_3$, the pair $(n,n')$ runs over the
pairs of coprime integers with $|n|\le L$ and $|n'|\le L$, and $C:=2k^4$.
\end{lemma}
\begin{proof}
Let $r_3=\prod_pp^{l_p}$, and put $l_{1,p}:=\lceil l_p/2\rceil$. Fix $h$, $h'$, $n$ and $n'$. If $nn'$ is not coprime to
$r_3$, the set $\mathscr{I}(r_3;h,h',n,n')$ is empty, by the first remark in the proof of Lemma~\ref{lem:Etwo}.
Otherwise its cardinality is the product over $p\mid r_3$ of the numbers $\#\mathscr{I}(p^{l_p};h,h',n,n')$, by the
Chinese remainder theorem, and Lemma~\ref{lem:Etwo} bounds each factor by a sum of $l_{1,p}+1$ terms: the terms
$(k-1)(k-2)p^i\,T(p^i;\mu,\nu)$ with $0\le i<l_{1,p}$, and the term $p^{\,l_p-l_{1,p}}\,T(p^{l_{1,p}};\mu,\nu)$, which
we associate with $i=l_{1,p}$. We expand the product. A term of the expansion is given by a choice of
$i_p\in\{0,1,\dots,l_{1,p}\}$ for each $p\mid r_3$, and there are at most $d(r_3)$ choices. For a given choice let
\[
w:=\prod_{p\mid r_3}p^{i_p},\qquad w_1:=\prod_{\substack{p\mid r_3,\ i_p=l_{1,p}\\ l_p\ \mathrm{odd}}}p .
\]
Then $w\le(r_3w_1)^{1/2}$, and the term is at most
\begin{equation}\label{eq:Eterm}
k^{2\omega(r_3)}\,\frac{w}{w_1}\,\prod_{p\mid r_3}T(p^{i_p};\mu,\nu),
\end{equation}
where $\mu$ and $\nu$ now denote the residue classes modulo $w$ with $h'\equiv\mu h$ and $n'\equiv\nu n$.

We sum \eqref{eq:Eterm} over $h$ and $h'$. For each $h$ at most $H/w+1$ natural numbers $h'\le H$ lie in a
given residue class modulo $w$. By Lemma~\ref{lem:Ecurve}(ii) and the Chinese remainder theorem, the sum of
$\prod_pT(p^{i_p};\mu,\nu)$ over the classes $\mu$ modulo $w$ that are coprime to $w$ is the number of points
$y\in\mathscr{V}(w)$ with $\varrho(y)\equiv\nu^k\pmod w$; here $\mathscr{V}(w)$ is the product of the sets
$\mathscr{V}(p^{i_p})$, regarded as a set of pairs of residue classes modulo $w$, and
$\varrho:=\varrho_1^{2-k}\varrho_2^{k-1}$. Hence the sum of \eqref{eq:Eterm} over $h$ and $h'$ is at most
\[
k^{2\omega(r_3)}\,\frac{w}{w_1}\,H\Bigl(\frac Hw+1\Bigr)\,\#\{y\in\mathscr{V}(w):\ \varrho(y)\equiv\nu^k\pmod w\}.
\]

Now we sum over $(n,n')$. Let $y\in\mathscr{V}(w)$. If $(n'/n)^k\equiv\varrho(y)\pmod w$, then $n'\equiv\rho n\pmod w$
for one of the classes $\rho$ with $\rho^k\equiv\varrho(y)$; there are at most $k^{\omega(w)}$ of these, because the
groups of units modulo the powers of the primes $p\mid w$ are cyclic. For each $\rho$ the pairs
$(n,n')$ with $n'\equiv\rho n\pmod w$ form a lattice $\mathscr{L}$ of determinant $w$, and we claim that at most
$2+36L^2/w$ of the points of $\mathscr{L}$ in $[-L,L]^2$ have coprime coordinates. To see this, let
$\mathbf{b}_1,\mathbf{b}_2$ be a reduced basis of $\mathscr{L}$; then $|\mathbf{b}_1|\le|\mathbf{b}_2|$ and
$|\mathbf{b}_1||\mathbf{b}_2|\ge w$ for the Euclidean norm, and
$|x\mathbf{b}_1+y\mathbf{b}_2|^2\ge\frac12(x^2|\mathbf{b}_1|^2+y^2|\mathbf{b}_2|^2)$ for all integers $x$ and $y$. A
point $x\mathbf{b}_1+y\mathbf{b}_2$ of the square has norm at most $\sqrt2L$, so that $|x|\le2L/|\mathbf{b}_1|$ and
$|y|\le2L/|\mathbf{b}_2|$. If $|\mathbf{b}_2|>2L$, then $y=0$, and only the points $\pm\mathbf{b}_1$ can have coprime
coordinates. If $|\mathbf{b}_2|\le2L$, the number of points is at most
$(4L/|\mathbf{b}_1|+1)(4L/|\mathbf{b}_2|+1)\le36L^2/w$. With Lemma~\ref{lem:Ecurve}(i) it follows that the sum over
$(n,n')$ of the number of points $y$ in the last display is at most
\[
\#\mathscr{V}(w)\,k^{\omega(w)}\Bigl(2+\frac{36L^2}{w}\Bigr)\le(2k^2)^{\omega(r_3)}\bigl(2w+36L^2\bigr).
\]
Altogether, the contribution of the choice $(i_p)$ to the sum of the lemma is at most
\[
(2k^4)^{\omega(r_3)}\,\frac1{w_1}\,H(H+w)\bigl(2w+36L^2\bigr)\le36\,(2k^4)^{\omega(r_3)}\,H\bigl(H+r_3^{1/2}\bigr)
\bigl(r_3^{1/2}+L^2\bigr),
\]
because $w\le(r_3w_1)^{1/2}$ and $w_1\ge1$. As there are at most $d(r_3)$ choices, this proves the lemma when $r_3>1$;
for $r_3=1$ the left hand side is at most $H^2(2L+1)^2\le9H^2L^2$.
\end{proof}
The term $2w$, which comes from the lattices that have a single short vector, is where all degenerate configurations
are accounted for; it is harmless because $w$ does not exceed $r_3^{1/2}$ by more than the factor $w_1^{1/2}$, which
the factor $1/w_1$ in \eqref{eq:Eterm} compensates.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:Ecount}}]
We apply Lemma~\ref{lem:Elin}, and we estimate the inner sums there by Lemma~\ref{lem:Esum}, with $r_3=r_3(d)$
and $L=B/d$. Write $g:=(d,r_2)$, so that $r_3(d)=r_2/g$. This gives
\[
\mathscr{N}(m)\le(k-1)^{\omega(m)}\Bigl(H^2r_1+36\,d(r_2)\,C^{\omega(m)}\,\frac{r_1}{r_2}\,H\sum_{1\le d<B}g\,\Bigl(H+
\frac{r_2^{1/2}}{g^{1/2}}\Bigr)\Bigl(\frac{r_2^{1/2}}{g^{1/2}}+\frac{B^2}{d^2}\Bigr)\Bigr).
\]
The sum of $g^{1/2}$ over $d<B$ is at most $\sum_{g\mid r_2}g^{1/2}B/g\le d(r_2)B$, and the sums of $g/d^2$ and of
$g^{1/2}/d^2$ over all $d$ are at most $\sum_{g\mid r_2}g\sum_{j\ge1}(gj)^{-2}\le2d(r_2)$. Hence the sum over $d$ is at
most
\[
d(r_2)\bigl(Hr_2^{1/2}B+r_2B+2HB^2+2r_2^{1/2}B^2\bigr),
\]
and as $B\le4P/r_1$, because $r_1\le2P$, we obtain
\[
\mathscr{N}(m)\le1152\,d(r_2)^2\,(kC)^{\omega(m)}\Bigl(H^2\Bigl(r_1+\frac{P}{r_2^{1/2}}+\frac{P^2}{r_1r_2}\Bigr)
+H\Bigl(P+\frac{P^2}{r_1r_2^{1/2}}\Bigr)\Bigr).
\]
Finally $r_1r_2=q$, and $d(r_2)^2(kC)^{\omega(m)}\ll m^{\varepsilon}$.
\end{proof}

\subsection{The mean value}\label{ss:Emv}
In this subsection $k\ge4$ and $s\in\mathbb{N}$ are fixed, $\varepsilon$ is an arbitrary positive number, $P$ is
large, and $R=P^\eta$, where $\eta>0$ is sufficiently small in terms of $k$, $s$ and $\varepsilon$; implied
constants may depend on $k$, $s$, $\varepsilon$ and $\eta$. For $X\ge1$ and integers $t\ge0$ let
\[
\mathfrak{U}_t(X):=\int_{\mathbb{T}}|f(\alpha;X,R)|^{2t}\,\mathrm{d}\alpha ,
\]
which is the number of solutions of the equation
\[
u_1^k+\dots+u_t^k-v_1^k-\dots-v_t^k=n\qquad\bigl(u_i,v_i\in\mathcal{A}(X,R)\bigr)
\]
for $n=0$. Thus $\mathfrak{U}_0(X)=1$ and $\mathfrak{U}_1(X)\le X$, and the number $\mathfrak{U}_t(X)$ does not
decrease when $X$ increases. For every integer $n$ this equation has at most $\mathfrak{U}_t(X)$ solutions,
because their number is the integral of $|f(\alpha;X,R)|^{2t}e(-n\alpha)$.

Let $\Delta\le k$ be an admissible exponent for the moment of order $2s$, and put
\[
\lambda:=2s-k+\Delta,\qquad\lambda_t:=\min\{2t,\ \lambda-s+t\}\quad(0\le t\le s).
\]
The number $\lambda$ is a permissible exponent in the sense of \cite[\S2]{VW2000}. The solutions with $u_i=v_i$
for all $i$ show that $\mathfrak{U}_s(X)\ge(\#\mathcal{A}(X,R))^s\gg X^s$, and therefore $\lambda\ge s$. Hence
$\lambda_0=0$, $\lambda_s=\lambda$, and $\lambda_{t-1}+1\le\lambda_t\le2t$ for $1\le t\le s$. Let $c_0>0$.
If $\eta$ is sufficiently small in terms of $c_0$ as well, then
\begin{equation}\label{eq:EU}
\mathfrak{U}_t(X)\ll X^{\lambda_t+\varepsilon}\qquad\bigl(0\le t\le s,\ P^{c_0}\le X\le2P\bigr).
\end{equation}
For $t=s$ this holds because $\Delta$ is admissible and $R\le X^{\eta/c_0}$, and for $t\le1$ it is trivial, as is
the bound $\mathfrak{U}_t(X)\le X^{2t}$. For $1<t<s$ we have
$\mathfrak{U}_t\le\mathfrak{U}_1^{(s-t)/(s-1)}\,\mathfrak{U}_s^{(t-1)/(s-1)}$, by H\"older's inequality, and
\[
\frac{s-t+(t-1)\lambda}{s-1}=\lambda-s+t-\frac{(s-t)(\lambda-s)}{s-1}\le\lambda-s+t .
\]

\begin{lemma}[the first differencing step]\label{lem:EVW}
Let $0\le\phi\le1/k$, and put $M:=P^{\phi}$, $H:=2PM^{-k}$ and $Q:=2P/M$. Let
\[
F_1(\alpha):=\sum_{1\le z\le2P}\ \sum_{1\le h\le H}\ \sum_{\substack{M<m\le MR\\ m\in\mathcal{A}(P,R)}}
e\Bigl(\alpha\,m^{-k}\bigl((z+hm^k)^k-(z-hm^k)^k\bigr)\Bigr).
\]
Then
\[
\int_{\mathbb{T}}|f(\alpha;P,R)|^{2s+2}\,\mathrm{d}\alpha\ll P^{\varepsilon}M^{2s-1}\Bigl(PM\,Q^{\lambda}
+\int_{\mathbb{T}}\bigl|F_1(\alpha)\,f(\alpha;Q,R)^{2s}\bigr|\,\mathrm{d}\alpha\Bigr).
\]
\end{lemma}
\begin{proof}
This is \cite[Lemma~2.1]{VW1995}. In the notation of \cite[\S2]{VW1995} we have $P_1=2P$, $M_1=M$, $H_1=H$ and
$Q_1=Q$, the polynomial in the exponent is $\Psi_1(z;h;m)$, and $F_1$ and $f(\cdot\,;Q,R)$ are the sums $F_1$ and
$f_1$ there. As is noted there, a consideration of the underlying Diophantine equations shows that the left hand
side is at most the mean value of $F_0^2f_0^{2s}$, where $F_0(\alpha)$ is the sum of $e(\alpha z^k)$ over
$1\le z\le P$ and $f_0=f(\cdot\,;P,R)$; and the lemma quoted bounds this mean value by the right hand side. The proof
of that lemma rests on \cite[Lemmas~2.3 and~3.1]{Woo1992}.
\end{proof}

For a fixed $m$ the inner sums of $F_1$ are the sum
\[
\mathfrak{G}(\alpha):=\sum_{\mathfrak{z}\in\mathscr{Z}}e\bigl(\alpha\,\mathfrak{f}(\mathfrak{z})\bigr)
\]
that belongs to $D=m^k$ in the notation of \S\ref{ss:Ecount}. The next lemma estimates its mean square against
powers of a smooth Weyl sum, in terms of the numbers $\mathscr{N}(m_2)$ of Proposition~\ref{prop:Ecount}.

\begin{lemma}[the second modulus]\label{lem:Emod}
Let $c_0>0$, and let $\eta$ be sufficiently small in terms of $c_0$ as well. Let $D$ be a natural number with
$D\le P^2$, and let $H$, $Q$ and $M_2$ be real numbers with
\[
1\le H\le2P,\qquad P^{c_0}\le M_2\le P^{-c_0}Q,\qquad Q\le2P,\qquad(M_2R)^{\lceil k/2\rceil}\le2P .
\]
Let $\mathscr{Z}$, $\mathfrak{f}$, $\mathfrak{G}$ and $\mathscr{N}(m)$ be formed with $D$, $P$ and $H$ as above, let
\[
\mathfrak{I}_t:=\int_{\mathbb{T}}|\mathfrak{G}(\alpha)|^2\,|f(\alpha;Q,R)|^{2t}\,\mathrm{d}\alpha\qquad(0\le t\le s),
\]
and let $\mathscr{N}^*$ be the maximum of $\mathscr{N}(m)$ over the natural numbers $m$ with $M_2<m\le M_2R$ and
$(m,k!\,D)=1$. Then
\[
\mathfrak{I}_t\ll P^{\varepsilon}\,(M_2R)^{2t}\Bigl(\frac{Q}{M_2}\Bigr)^{\lambda_t}\bigl(\mathscr{N}^*+H^2\bigr)
\qquad(0\le t\le s),
\]
and the implied constant does not depend on $D$, $H$, $Q$ and $M_2$.
\end{lemma}
\begin{proof}
Write $f(\alpha)$ for $f(\alpha;Q,R)$, and put $g:=k!\,D$. The number $\mathfrak{I}_t$ is the number of solutions of
the equation
\begin{equation}\label{eq:Eeq}
\mathfrak{f}(\mathfrak{z})+u_1^k+\dots+u_t^k=\mathfrak{f}(\mathfrak{z}')+v_1^k+\dots+v_t^k
\end{equation}
with $\mathfrak{z},\mathfrak{z}'\in\mathscr{Z}$ and $u_i,v_i\in\mathcal{A}(Q,R)$. Let $\mathscr{Z}_0$ be the set of
all $\mathfrak{z}\in\mathscr{Z}$ with $\mathfrak{D}(\mathfrak{z})=0$. The polynomial
$\mathfrak{w}'\mathfrak{w}''\mathfrak{q}$ is not identically zero, and its degree is less than $5k$; so
$\#\mathscr{Z}_0\le5kH$, by \eqref{eq:ED}. For $\mathfrak{z},\mathfrak{z}'\in\mathscr{Z}\setminus\mathscr{Z}_0$ the
number
\[
L(\mathfrak{z},\mathfrak{z}'):=g\,\mathfrak{D}(\mathfrak{z})\,\mathfrak{D}(\mathfrak{z}')
\]
is a non-zero integer of absolute value at most $P^{C}$, where $C$ depends on $k$ only. Hence it has at most
$C/c_0$ prime factors that exceed $M_2$, and it has $\ll P^{\varepsilon}$ divisors. We prove the lemma by induction
on $t$.

\emph{The case $t=0$.} Here we have to count the pairs $(\mathfrak{z},\mathfrak{z}')$ with
$\mathfrak{f}(\mathfrak{z})=\mathfrak{f}(\mathfrak{z}')$. The polynomial $\mathfrak{f}_{h'}$ has degree $k-1$, so
that for given $\mathfrak{z}$ and $h'$ there are at most $k-1$ numbers $z'$ of this kind; hence at most
$10k^2H^2$ of the pairs have a member in $\mathscr{Z}_0$. Consider one of the other pairs. When $P$ is large, the
interval $(M_2,2M_2]$ contains more than $2C/c_0$ primes, and so at least half of the primes $\ell$ in this interval
do not divide $L(\mathfrak{z},\mathfrak{z}')$. For these primes $(\ell,g)=1$, both $\mathfrak{z}$ and
$\mathfrak{z}'$ belong to $\mathscr{Z}(\ell)$, and the pair is counted by $\mathscr{N}(\ell)$; moreover
$\ell\le M_2R$. On summing over $\ell$ we see that the number of these pairs is at most $2\mathscr{N}^*$. Thus
$\mathfrak{I}_0\ll\mathscr{N}^*+H^2$.

\emph{The case $t\ge1$.} We suppose that the assertion holds for $t-1$, and we divide the solutions of
\eqref{eq:Eeq} into three classes.

\emph{Class~1: $\mathfrak{z}\in\mathscr{Z}_0$ or $\mathfrak{z}'\in\mathscr{Z}_0$.} With $\mathfrak{G}_0(\alpha)$
denoting the part of the sum $\mathfrak{G}(\alpha)$ with $\mathfrak{z}\in\mathscr{Z}_0$, the number of these
solutions is at most
\[
2\int_{\mathbb{T}}|\mathfrak{G}_0\,\mathfrak{G}|\,|f|^{2t}\,\mathrm{d}\alpha\le2\,\#\mathscr{Z}_0\,
\Bigl(\int_{\mathbb{T}}|\mathfrak{G}|^2|f|^{2t}\,\mathrm{d}\alpha\Bigr)^{1/2}\Bigl(\int_{\mathbb{T}}|f|^{2t}\,
\mathrm{d}\alpha\Bigr)^{1/2}\le10kH\,\bigl(\mathfrak{I}_t\,\mathfrak{U}_t(Q)\bigr)^{1/2}.
\]

\emph{Class~2: $\mathfrak{z},\mathfrak{z}'\notin\mathscr{Z}_0$, and for one of the numbers $u_i$, $v_i$ the largest
divisor that is coprime to $L(\mathfrak{z},\mathfrak{z}')$ is at most $M_2$.} By symmetry it suffices to count the
solutions in which this happens for $u_1$, and to multiply by $2t$. Let $d$ be the largest divisor of $u_1$ that is
coprime to $L=L(\mathfrak{z},\mathfrak{z}')$. All prime factors of $u_1/d$ divide $L$. Write $u_1/d=e\,e'$, where
$e$ is the largest divisor of $u_1/d$ all of whose prime factors divide $g\,\mathfrak{D}(\mathfrak{z})$; then the
prime factors of $e'$ divide $\mathfrak{D}(\mathfrak{z}')$. For a squarefree number $\gamma$ let
$\mathfrak{G}_\gamma(\alpha)$ be the part of the sum $\mathfrak{G}(\alpha)$ with
$\mathfrak{z}\notin\mathscr{Z}_0$ and $\gamma\mid g\,\mathfrak{D}(\mathfrak{z})$, and for squarefree numbers
$\gamma$ and $\gamma'$ let
\[
E_{\gamma,\gamma'}(\alpha):=\sum_{(d,e,e')}e\bigl(\alpha\,(d\,e\,e')^k\bigr),
\]
where the sum is over the triples of natural numbers with $d\le M_2$, $d\,e\,e'\le Q$,
$\operatorname{rad}(e)=\gamma$ and $\operatorname{rad}(e')=\gamma'$. Then the number of the solutions under
consideration is at most
\begin{equation}\label{eq:Eclass2}
\sum_{\gamma,\gamma'}\int_{\mathbb{T}}\bigl|\mathfrak{G}_\gamma\,\mathfrak{G}_{\gamma'}\,E_{\gamma,\gamma'}\bigr|\,
|f|^{2t-1}\,\mathrm{d}\alpha\le\int_{\mathbb{T}}\Bigl(\sum_{\gamma}|\mathfrak{G}_\gamma|^2\Bigr)
\Bigl(\sum_{\gamma,\gamma'}|E_{\gamma,\gamma'}|^2\Bigr)^{1/2}|f|^{2t-1}\,\mathrm{d}\alpha ,
\end{equation}
by Cauchy's inequality; the sums are over the squarefree numbers up to $Q$. The number of natural numbers $e\le Q$
with $\operatorname{rad}(e)=\gamma$ is at most
\[
\sum_{\operatorname{rad}(e)=\gamma}\Bigl(\frac Qe\Bigr)^{\varepsilon}=Q^{\varepsilon}\prod_{p\mid\gamma}
\frac1{p^{\varepsilon}-1}\ll Q^{\varepsilon},
\]
because $p^{\varepsilon}\ge2$ for all but boundedly many primes. Hence $E_{\gamma,\gamma'}$ has
$\ll M_2Q^{2\varepsilon}$ terms, while the sums $E_{\gamma,\gamma'}$ together have at most as many terms as there
are triples $(d,e,e')$ with $d\,e\,e'\le Q$, that is, at most $Q(1+\log Q)^2$. Therefore
\[
\sum_{\gamma,\gamma'}|E_{\gamma,\gamma'}(\alpha)|^2\ll M_2Q^{1+3\varepsilon}
\]
for all $\alpha$. Next, for $j=t-1$ and $j=t$ the integral of $\sum_\gamma|\mathfrak{G}_\gamma|^2|f|^{2j}$ counts
each solution of \eqref{eq:Eeq}, with $j$ in place of $t$ and with
$\mathfrak{z},\mathfrak{z}'\notin\mathscr{Z}_0$, once for every squarefree number $\gamma$ that divides both
$g\,\mathfrak{D}(\mathfrak{z})$ and $g\,\mathfrak{D}(\mathfrak{z}')$; so this integral is
$\ll P^{\varepsilon}\mathfrak{I}_j$. By Cauchy's inequality, applied to the integral on the right of
\eqref{eq:Eclass2}, the number of solutions of class~2 is therefore
$\ll P^{3\varepsilon}\bigl(M_2Q\,\mathfrak{I}_{t-1}\,\mathfrak{I}_t\bigr)^{1/2}$.

\emph{Class~3: the remaining solutions.} Here $\mathfrak{z},\mathfrak{z}'\notin\mathscr{Z}_0$, and for each of the
numbers $u_i$ and $v_i$ the largest divisor that is coprime to $L=L(\mathfrak{z},\mathfrak{z}')$ exceeds $M_2$. The
prime factors of this divisor are at most $R$, and so it has a divisor $m$ with $M_2<m\le M_2R$. Thus
$u_i=m_iw_i$ and $v_i=m_i'w_i'$ with
\[
M_2<m_i,m_i'\le M_2R,\quad(m_i,L)=(m_i',L)=1,\quad w_i\in\mathcal{A}(Q/m_i,R),\quad
w_i'\in\mathcal{A}(Q/m_i',R).
\]
Fix the tuple $\mathbf{m}=(m_1,\dots,m_t,m_1',\dots,m_t')$, and let $\Pi$ be the product of its entries. The
corresponding solutions are counted by the integral of
$|\mathfrak{G}_{\mathbf{m}}|^2\,\tilde f_{m_1}\cdots\tilde f_{m_t}\,\overline{\tilde f_{m_1'}\cdots\tilde f_{m_t'}}$,
where $\mathfrak{G}_{\mathbf{m}}(\alpha)$ is the part of the sum $\mathfrak{G}(\alpha)$ with
$(\Pi,\mathfrak{D}(\mathfrak{z}))=1$, and
\[
\tilde f_m(\alpha):=\sum_{w\in\mathcal{A}(Q/m,R)}e\bigl(\alpha\,m^kw^k\bigr).
\]
The product of the $2t$ numbers $|\tilde f_m|$ is at most the arithmetic mean of their $2t$-th powers. For an entry
$m$ of $\mathbf{m}$ the integral of $|\mathfrak{G}_{\mathbf{m}}|^2|\tilde f_m|^{2t}$ is the number of solutions of
\[
\mathfrak{f}(\mathfrak{z})-\mathfrak{f}(\mathfrak{z}')=m^k\bigl(w_1'^k+\dots+w_t'^k-w_1^k-\dots-w_t^k\bigr)
\]
with $w_i,w_i'\in\mathcal{A}(Q/m,R)$ and with $\mathfrak{z}$ and $\mathfrak{z}'$ in the range of summation of
$\mathfrak{G}_{\mathbf{m}}$, which is contained in $\mathscr{Z}(m)$. The condition on $\mathfrak{z}$ does not
involve $\mathfrak{z}'$, and the condition on $\mathfrak{z}'$ does not involve $\mathfrak{z}$; this is what allows
us to enlarge the range of both to $\mathscr{Z}(m)$. In each solution
$\mathfrak{f}(\mathfrak{z})\equiv\mathfrak{f}(\mathfrak{z}')\pmod{m^k}$, and for a given pair
$(\mathfrak{z},\mathfrak{z}')$ there are at most $\mathfrak{U}_t(Q/m)$ choices of the $w_i$ and $w_i'$. Moreover
$(m,g)=1$, since $g$ divides $L$. So the integral is at most $\mathscr{N}(m)\,\mathfrak{U}_t(Q/m)$, and on summing
over $\mathbf{m}$ we find that the number of solutions of class~3 is at most
\[
(M_2R)^{2t-1}\sum_{\substack{M_2<m\le M_2R\\ (m,g)=1}}\mathscr{N}(m)\,\mathfrak{U}_t(Q/m)\le(M_2R)^{2t}\,
\mathscr{N}^*\,\mathfrak{U}_t(Q/M_2).
\]

\emph{Conclusion.} The number $\mathfrak{I}_t$ is at most three times the number of solutions in the largest of the
three classes. In view of \eqref{eq:EU}, applied with $X=Q$ and with $X=Q/M_2$, it follows that
\[
\mathfrak{I}_t\ll H^2Q^{\lambda_t+\varepsilon}+P^{6\varepsilon}M_2Q\,\mathfrak{I}_{t-1}+(M_2R)^{2t}\,
\Bigl(\frac{Q}{M_2}\Bigr)^{\lambda_t+\varepsilon}\mathscr{N}^* .
\]
Here $Q^{\lambda_t}\le M_2^{2t}(Q/M_2)^{\lambda_t}$, because $\lambda_t\le2t$, and by the case $t-1$ of the lemma
\[
M_2Q\,\mathfrak{I}_{t-1}\ll P^{\varepsilon}(M_2R)^{2t-2}M_2^2\Bigl(\frac{Q}{M_2}\Bigr)^{\lambda_{t-1}+1}
\bigl(\mathscr{N}^*+H^2\bigr)\le P^{\varepsilon}(M_2R)^{2t}\Bigl(\frac{Q}{M_2}\Bigr)^{\lambda_t}
\bigl(\mathscr{N}^*+H^2\bigr),
\]
because $\lambda_{t-1}+1\le\lambda_t$ and $M_2\le Q$. This proves the assertion for $t$, with $8\varepsilon$ in place
of $\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:Estep}}]
Let $\Delta$ be as in the theorem, write $\delta:=\Delta/k$ and $\mathfrak{e}:=\mathfrak{e}_k$, and let
$\lambda$ and $\lambda_t$ be as above. Thus $\frac12\le\delta\le1$ and $\frac35\le\mathfrak{e}\le\frac23$. We apply
Lemma~\ref{lem:EVW} with
\[
\phi:=\frac{1-\mathfrak{e}\,\delta}{k},\qquad\text{so that}\qquad M=P^{\phi},\quad H=2P^{\mathfrak{e}\delta},\quad
Q=2P^{1-\phi},
\]
and we put $M_2:=P^{2\mathfrak{e}/k}$. Let $m_1$ be a natural number with $M<m_1\le MR$, and let $D:=m_1^k$; then
$D\le P^2$. The hypotheses of Lemma~\ref{lem:Emod} hold with $c_0=1/k$ when $\eta\le1/(5k)$: we have
$2\mathfrak{e}/k\ge1/k$ and $1-\phi-2\mathfrak{e}/k\ge1-\frac7{3k}\ge\frac1k$, and
\[
M_2^{\lceil k/2\rceil}=P^{2-2\mathfrak{e}},\qquad M_2^{\lfloor k/2\rfloor/2}=P^{2\mathfrak{e}-1},\qquad
M_2^{k}=P^{2\mathfrak{e}},
\]
by the definition of $\mathfrak{e}_k$, while $2-2\mathfrak{e}\le\frac45$ and $R^k\le P^{1/5}$. Let $m$ be a natural number with
$M_2<m\le M_2R$ and $(m,k!\,D)=1$. In Proposition~\ref{prop:Ecount} we then have $r_1\le R^kP^{2-2\mathfrak{e}}\le2P$,
and
\[
\frac{P}{r_2^{1/2}}\le P^{2-2\mathfrak{e}},\qquad\frac{P^2}{q}\le P^{2-2\mathfrak{e}},\qquad
\frac{P^2}{r_1r_2^{1/2}}\le P ,
\]
so that $\mathscr{N}(m)\ll P^{\varepsilon}R^k\bigl(H^2P^{2-2\mathfrak{e}}+HP\bigr)$. Since
$M_2^{2s-\lambda}=M_2^{k(1-\delta)}=P^{2\mathfrak{e}(1-\delta)}$, Lemma~\ref{lem:Emod} with $t=s$ gives
\[
\mathfrak{I}_s\ll P^{2\varepsilon}R^{2s+k}\,Q^{\lambda}\,P^{2\mathfrak{e}(1-\delta)}
\bigl(H^2P^{2-2\mathfrak{e}}+HP\bigr)\ll P^{2+2\varepsilon}R^{2s+k}\,Q^{\lambda}:
\]
the first term in the bracket contributes $4P^{2\mathfrak{e}(1-\delta)+2\mathfrak{e}\delta+2-2\mathfrak{e}}=4P^2$,
and the second contributes $2P^{1+2\mathfrak{e}-\mathfrak{e}\delta}$, which is at most $2P^2$ because
$\mathfrak{e}\,(2-\delta)\le\frac32\,\mathfrak{e}\le1$. This is where the hypothesis $\Delta\ge\frac12k$ is used.
The bound is uniform in $m_1$.

The sum $F_1$ of Lemma~\ref{lem:EVW} is the sum of the sums $\mathfrak{G}$ that belong to $D=m_1^k$, over at most
$MR$ numbers $m_1$. By Cauchy's inequality, applied first to this sum and then to the integral, and by \eqref{eq:EU},
\[
\int_{\mathbb{T}}|F_1\,f(\alpha;Q,R)^{2s}|\,\mathrm{d}\alpha\le MR\,\max_{m_1}\mathfrak{I}_s^{1/2}\;
\mathfrak{U}_s(Q)^{1/2}\ll P^{1+2\varepsilon}R^{s+k}\,M\,Q^{\lambda}.
\]
Lemma~\ref{lem:EVW} now shows that the moment of order $2s+2$ of $f(\alpha;P,R)$ is
\[
\ll P^{1+3\varepsilon}R^{s+k}M^{2s}Q^{\lambda}\ll P^{\,1+\lambda+\phi\,(2s-\lambda)+3\varepsilon+(s+k)\eta}.
\]
As $2s-\lambda=k(1-\delta)$, the exponent is
$(2s+2)-k+\Delta-1+(1-\mathfrak{e}\delta)(1-\delta)+3\varepsilon+(s+k)\eta$. Here $\varepsilon$ is arbitrary, and
$\eta$ may be taken as small as we please; and if the bound holds for $R=P^\eta$, it holds for all $R'\le P^\eta$,
because the moments of even order do not decrease when $R'$ increases. This proves the theorem.
\end{proof}
The difference from \cite{Woo1992,VW1995} lies in the two applications of Cauchy's inequality in the last proof.
There the inequality is applied to the sum over $h$ as well, which costs a factor $H$ in the diagonal terms and
leads on to a further differencing step. Here the terms with $h\ne h'$ are kept, and
Proposition~\ref{prop:Ecount} shows that they are harmless as long as $H^2\le P^{2\mathfrak{e}\delta}$.

\subsection{Admissible exponents for all real orders}\label{ss:Eexp}
We now combine Theorem~\ref{thm:Estep} with the step that leads to \eqref{eq:admexp}.

\begin{lemma}[the classical step]\label{lem:Eclassical}
Let $k\ge4$ and $s\ge2$ be integers, let $0<\delta<1$, and suppose that $k\,\delta$ is an admissible exponent for the
moment of order $2s$. Then
\[
k\,\delta\,\Bigl(1-\frac{2-\mathfrak{o}}{k\,(1+\delta)}\Bigr),\qquad\text{where}\quad
\mathfrak{o}:=2^{1-k}(1-\delta),
\]
is an admissible exponent for the moment of order $2s+2$.
\end{lemma}
\begin{proof}
This is the inductive step in the proof of \cite[Theorem~2.1]{Woo1993}. By \cite[Lemma~3.2]{Woo1992}, in the form
in which it is applied there, the number $k\delta(1-\theta)+k\theta-1=k\delta-1+(1-\delta)\,k\theta$ is an
admissible exponent for the moment of order $2s+2$, where
\[
k\,\theta:=\frac1{1+\delta}+\frac{\delta}{1+\delta}\Bigl(\frac{1-\delta}{2}\Bigr)^{k-1}\le
\frac{1+2^{1-k}\delta}{1+\delta},
\]
and
\[
k\delta-1+(1-\delta)\,\frac{1+2^{1-k}\delta}{1+\delta}=k\delta-\frac{(2-\mathfrak{o})\,\delta}{1+\delta} .
\]
The same step is used in the proof of \cite[Theorem~2.2]{BW2025}.
\end{proof}

Let $k\ge6$, and write $\mathfrak{e}:=\mathfrak{e}_k$, $\delta^\circ:=\delta_k^\circ$, $\mathfrak{a}:=\mathfrak{a}_k$
and $\mathfrak{a}^*:=\mathfrak{a}_k^*$. Recall that $\mathfrak{a}^*(\delta)=\mathfrak{a}(\delta)$ for
$\delta^\circ\le\delta\le1$ and $\mathfrak{a}^*(\delta)=2\delta/(1+\delta)$ for $0<\delta\le\delta^\circ$. Both
functions are increasing on $(0,1]$, since $\mathfrak{a}'(\delta)=1+\mathfrak{e}-2\mathfrak{e}\delta\ge1-\mathfrak{e}$;
so $\mathfrak{a}^*$ is continuous and increasing, with $\mathfrak{a}^*(1)=1$. For $0<\delta\le1$ let
\[
\mathfrak{T}(\delta):=2k\int_\delta^1\frac{\mathrm{d}x}{\mathfrak{a}^*(x)} .
\]
This function is decreasing, with $\mathfrak{T}(1)=0$. For $\delta\ge\delta^\circ$ the integrand is
$\frac1{1+\mathfrak{e}}\bigl(\frac1x+\frac{\mathfrak{e}}{1+\mathfrak{e}-\mathfrak{e}x}\bigr)$, and for
$\delta\le\delta^\circ$ it is $\frac12\bigl(1+\frac1x\bigr)$; hence
\begin{equation}\label{eq:ET}
\mathfrak{T}(\delta)=\frac{2k}{1+\mathfrak{e}}\,\log\frac{1+\mathfrak{e}-\mathfrak{e}\,\delta}{\delta}\quad
(\delta^\circ\le\delta\le1),\qquad
\mathfrak{T}(\delta)=k\,\bigl(1-\delta-\log\delta-\mathfrak{c}_k\bigr)\quad(0<\delta\le\delta^\circ),
\end{equation}
where we have used that $\mathfrak{T}(\delta^\circ)=t_k^\circ$ and the definition of $\mathfrak{c}_k$. On comparing
this with \eqref{eq:EdE} we see that
\begin{equation}\label{eq:ETinv}
\mathfrak{T}\bigl(\mathfrak{d}_{\mathrm E}(t)\bigr)=t\qquad(t\ge0),
\end{equation}
that is, $\mathfrak{d}_{\mathrm E}$ is the inverse function of $\mathfrak{T}$. In particular it satisfies the
differential equation \eqref{eq:Eode}, and it is decreasing.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:Eexp}}]
Define a sequence $(\delta_s^*)_{s\ge0}$ by $\delta_0^*:=1$ and
\[
\delta_{s+1}^*:=\delta_s^*-\frac{\mathfrak{a}(\delta_s^*)}{k}\quad\text{if }\delta_s^*\ge\delta^\circ,\qquad
\delta_{s+1}^*:=\delta_s^*\Bigl(1-\frac{2-\mathfrak{o}_s}{k\,(1+\delta_s^*)}\Bigr)\quad\text{if }
\delta_s^*<\delta^\circ,
\]
where $\mathfrak{o}_s:=2^{1-k}(1-\delta_s^*)$. These numbers are positive, and they decrease. We have
$\delta_1^*=1-\frac1k$, and $\delta^\circ\le\frac47<1-\frac1k$; so the second rule is used only when $s\ge2$.

\emph{The numbers $k\,\delta_s^*$ are admissible.} We claim that $k\,\delta_s^*$ is an admissible exponent for the
moment of order $2s$, for every $s\ge1$. For $s=1$ this holds because the moment of order $2$ of $f(\alpha;P,R')$ is
$\#\mathcal{A}(P,R')\le P$. If it holds for $s$, and if $\delta_s^*\ge\delta^\circ$, then
$\frac12k\le k\delta_s^*\le k$, and Theorem~\ref{thm:Estep} shows that
$k\delta_s^*-\mathfrak{a}(\delta_s^*)=k\delta_{s+1}^*$ is admissible for the order $2s+2$. If
$\delta_s^*<\delta^\circ$, then $s\ge2$, and the same follows from Lemma~\ref{lem:Eclassical}.

\emph{The inequality $\mathfrak{T}(\delta_s^*)\ge2s+\frac1{3k}$ for $s\ge1$.} Let $0\le v\le1$. First let
$\delta:=\delta_s^*\ge\delta^\circ$, and put $\delta':=\delta-v\,\mathfrak{a}(\delta)/k$. As
$\mathfrak{a}^*(x)\le\mathfrak{a}^*(\delta)=\mathfrak{a}(\delta)$ for $x\le\delta$, we have
\begin{equation}\label{eq:EclaimA}
\mathfrak{T}(\delta')-\mathfrak{T}(\delta)=2k\int_{\delta'}^{\delta}\frac{\mathrm{d}x}{\mathfrak{a}^*(x)}\ge
\frac{2k\,(\delta-\delta')}{\mathfrak{a}(\delta)}=2v .
\end{equation}
Next let $\delta:=\delta_s^*<\delta^\circ$, and put $y:=(2-\mathfrak{o}_s)/(k(1+\delta))$ and
$\delta':=\delta\,(1-vy)$. By \eqref{eq:ET} and the inequality $-\log(1-x)\ge x+\frac12x^2$,
\begin{equation}\label{eq:EclaimB}
\mathfrak{T}(\delta')-\mathfrak{T}(\delta)=k\bigl(\delta\,vy-\log(1-vy)\bigr)\ge k(1+\delta)\,vy+\tfrac12k\,v^2y^2
=v\,(2-\mathfrak{o}_s)+\frac{v^2(2-\mathfrak{o}_s)^2}{2k\,(1+\delta)^2} .
\end{equation}
Here $\mathfrak{o}_s\le2^{1-k}\le\frac1{3k}$, because $k\ge6$, and $(2-\mathfrak{o}_s)^2\ge3\ge(1+\delta)^2$. So the
right hand side of \eqref{eq:EclaimB} is at least $2v-\frac1{3k}$ for every $v$, and for $v=1$ it is at least
$2-\frac1{3k}+\frac1{2k}\ge2$. With $v=1$ the inequalities \eqref{eq:EclaimA} and \eqref{eq:EclaimB} give
$\mathfrak{T}(\delta_{s+1}^*)\ge\mathfrak{T}(\delta_s^*)+2$ for all $s\ge0$. Finally, for
$1-\frac1k\le x\le1$ we have $\mathfrak{a}(x)=1-(1-x)(1-\mathfrak{e}x)\le1-(1-\mathfrak{e})(1-x)$, and hence
$1/\mathfrak{a}(x)\ge1+(1-\mathfrak{e})(1-x)$; so
\[
\mathfrak{T}(\delta_1^*)\ge2k\int_{1-1/k}^1\bigl(1+(1-\mathfrak{e})(1-x)\bigr)\,\mathrm{d}x=2+\frac{1-\mathfrak{e}}{k}
\ge2+\frac1{3k} .
\]
The inequality follows by induction.

\emph{Real orders.} Let $t>0$ be real, and write $t=2s+2v$ with an integer $s\ge0$ and $0\le v<1$. Let
$w:\mathbb{N}\to\mathbb{C}$ be a function, and let $U(u)$ denote the mean value of order $u$ of the sum of
$w(n)e(\alpha n^k)$ over $n\in\mathcal{A}(P,R')$. By H\"older's inequality $U(t)\le U(2s)^{1-v}\,U(2s+2)^{v}$, and by
orthogonality $U(2j)$ is at most $\|w\|^{2j}$ times the moment of order $2j$ of $f(\alpha;P,R')$, for every integer
$j\ge0$; compare \cite[(2.5) and (2.7)]{BW2025}. Since $k\,\delta_j^*$ is an admissible exponent for the moment of
order $2j$ when $j\ge1$, and since $U(0)=1$, it follows that
\[
k\,\delta_t,\qquad\text{where}\quad\delta_t:=(1-v)\,\delta_s^*+v\,\delta_{s+1}^*,
\]
is a weight-uniform admissible exponent for the moment of order $t$. Now $\delta_t$ is the number $\delta'$ of
\eqref{eq:EclaimA} or of \eqref{eq:EclaimB} that belongs to $\delta=\delta_s^*$ and $v$. If $s=0$, then
\eqref{eq:EclaimA} gives $\mathfrak{T}(\delta_t)\ge2v=t$; and if $s\ge1$, then
\[
\mathfrak{T}(\delta_t)\ge\mathfrak{T}(\delta_s^*)+2v-\frac1{3k}\ge2s+2v=t .
\]
As $\mathfrak{T}$ is decreasing, we conclude from \eqref{eq:ETinv} that $\delta_t\le\mathfrak{d}_{\mathrm E}(t)$. So
$k\,\mathfrak{d}_{\mathrm E}(t)$ is a weight-uniform admissible exponent for the moment of order $t$, for every real
$t>0$; for $t=0$ there is nothing to prove. The estimate \eqref{eq:admexp} with $\mathfrak{d}_{\mathrm E}$ in place
of $\mathfrak{d}$ is a restatement, and the last assertion of the theorem is the second part of \eqref{eq:EdE}.
\end{proof}

\begin{lemma}\label{lem:Eck}
\textup{(i)} If $k\ge6$ is even, then $\mathfrak{c}_k=\mathfrak{c}$. If $k\ge7$ is odd, then
$\mathfrak{c}-\frac1{12k}<\mathfrak{c}_k<\mathfrak{c}$.

\textup{(ii)} Let $k\ge6$, let $w$ be a natural number with $2w\ge t_k^\circ$, and put
\[
\kappa_k(w):=\frac{4w^2}{k^2\bigl(1-2\,\mathfrak{d}_{\mathrm E}(2w)\bigr)} .
\]
Then the number $\tau(k)$ of \textup{(B1)}, formed with the exponents $\Delta_{2v}:=k\,\mathfrak{d}_{\mathrm E}(2v)$ of
Theorem~\textup{\ref{thm:Eexp}}, satisfies $\tau(k)\ge1/(\kappa_k(w)\,k)$. If $k\ge5000$ and $w$ is the natural number
nearest to $0.9806\,k$, then $\kappa_k(w)<8.8803$.
\end{lemma}
\begin{proof}
(i) We have $\mathfrak{c}_k=c(\mathfrak{e}_k)$, where
\[
c(x):=2-\frac1x+\log\frac{x}{1-x}-\frac{2}{1+x}\log\frac{2x^2}{1-x}\qquad(\tfrac12<x<1),
\]
and $\mathfrak{c}=c(\frac23)$. Let $k\ge7$ be odd. Then $\frac7{11}\le\mathfrak{e}_k<\frac23$ and
$\frac23-\mathfrak{e}_k=2/(3(3k+1))<\frac2{9k}$. A calculation gives
\[
c'(x)=\frac{1-2x}{x^2(1+x)}+\frac{2}{(1+x)^2}\log\frac{2x^2}{1-x} .
\]
On $[\frac7{11},\frac23]$ the first term is decreasing, since its derivative is $(4x^2-x-2)/(x^3(1+x)^2)$, and it lies
between $-\frac9{20}$ and $-\frac{363}{882}$. The second term lies between
$\frac{18}{25}\log\frac{49}{22}$ and $\frac{121}{162}\log\frac83$. Hence
\[
0.126<-\tfrac9{20}+\tfrac{18}{25}\log\tfrac{49}{22}\le c'(x)\le-\tfrac{363}{882}+\tfrac{121}{162}\log\tfrac83<0.322
\qquad(\tfrac7{11}\le x\le\tfrac23),
\]
and the mean value theorem gives $0<\mathfrak{c}-\mathfrak{c}_k<0.322\cdot\frac2{9k}<\frac1{12k}$.

(ii) By Theorem~\ref{thm:Eexp} the numbers $k\,\mathfrak{d}_{\mathrm E}(2v)$ are admissible exponents for the moments
of order $2v$, and the term $v=w$ in the definition of $\tau(k)$ is
\[
\frac{k-2k\,\mathfrak{d}_{\mathrm E}(2w)}{4w^2}=\frac1{\kappa_k(w)\,k} .
\]
As $2w\ge t_k^\circ$, the second part of \eqref{eq:EdE} gives
$\mathfrak{d}_{\mathrm E}(2w)=\mathfrak{d}(2w+\mathfrak{c}_kk)$, that is,
\[
\mathfrak{d}_{\mathrm E}(2w)+\log\mathfrak{d}_{\mathrm E}(2w)=1-\frac{2w}k-\mathfrak{c}_k ;
\]
so $\mathfrak{d}_{\mathrm E}(2w)$ decreases when $w/k$ or $\mathfrak{c}_k$ increases. Now let $k\ge5000$, and let $w$
be the natural number nearest to $0.9806\,k$. Then $|w/k-0.9806|\le\frac1{2k}\le10^{-4}$, so that $2w>1.96\,k>t_k^\circ$,
and $\mathfrak{c}_k>\mathfrak{c}-\frac1{60012}$, by~(i). Divide $[0.9805,0.9807]$ into $400$ intervals $[a,b]$ of
equal length. If $a\le w/k\le b$, then $\kappa_k(w)\le4b^2/(1-2d_a)$, where $d_a$ is the solution of
$d+\log d=1-2a-\mathfrak{c}+\frac1{60012}$. Part~17 of the program evaluates these $400$ bounds in decimal arithmetic
with $40$ digits, with a lower bound for $\mathfrak{c}$ and an upper bound for $d_a$; the largest of them is
$8.8802842\ldots$.
\end{proof}
For odd $k\to\infty$ one has $k\,(\mathfrak{c}-\mathfrak{c}_k)\to\frac29\,c'(\frac23)=0.0569\ldots$. Here and below
$t_k^\circ<1.18\,k$ for every $k\ge6$, because $t_k^\circ/k=\frac2{1+\mathfrak{e}_k}\log\frac{2\mathfrak{e}_k^2}{1-\mathfrak{e}_k}$
increases with $\mathfrak{e}_k\le\frac23$.

\emph{The exponent of Weyl type.} We put $\kappa_k^{\mathrm E}:=8.8803$ for $k>5000$. For $6\le k\le5000$ let
$\kappa_k^{\mathrm E}$ be the number that Part~17 of the program computes: it takes the natural number $w\ge0.93\,k$ at
which $\kappa_k(w)$ is smallest in floating point arithmetic, forms an upper bound for $\kappa_k(w)$ in decimal
arithmetic as in the proof of~(ii), and lets $\kappa_k^{\mathrm E}$ be the least multiple of $10^{-7}$ above this bound,
increased by $10^{-7}$; here $2w\ge1.86\,k>t_k^\circ$. Put
\[
\tau_k^{\mathrm E}:=\frac1{\kappa_k^{\mathrm E}\,k} .
\]
By Lemma~\ref{lem:Eck}(ii), the number $\tau(k)$ of \textup{(B1)}, formed with the exponents of
Theorem~\ref{thm:Eexp}, exceeds $\tau_k^{\mathrm E}$ for every $k\ge6$. One has $8.8801241\le\kappa_k^{\mathrm E}\le8.9449550$
for $6\le k\le5000$, with the largest value at $k=7$, and $\kappa_k^{\mathrm E}\le8.8803$ for $k\ge5000$; so
$\tau_k^{\mathrm E}<\frac1{40}$. For comparison, $1/(k\tau_k)=9.027901$, and for even $k$ the term $w=k$ alone gives
$4/(1-2\,\mathfrak{d}_{\mathrm E}(2k))=8.887458\ldots$.

\subsection{Large \texorpdfstring{$k$}{k}}\label{ss:Elarge}
Let $k\ge6$. To the two pairs $(\Psi^\circ,\tau^\circ)$ of \S\ref{ss:Apot} we add a third one. For $0<z\le\frac12$ let
$\delta(z)\in(0,1]$ be the number with $\mathfrak{a}_k^*(\delta(z))=2z$; it exists and is unique, because
$\mathfrak{a}_k^*$ is continuous and increasing on $(0,1]$, with limit $0$ at $0$ and with
$\mathfrak{a}_k^*(1)=1$. Put
\[
\Psi_{\mathrm E}(z):=\frac{\mathfrak{T}(\delta(z))}{k}+\frac{\delta(z)}{z}\qquad(0<z\le\tfrac12),
\]
with $\mathfrak{T}$ as in \S\ref{ss:Eexp}. As $\mathfrak{a}_k^*(\delta_k^\circ)=2(1-\mathfrak{e}_k)$, we have
$\delta(z)=z/(1-z)$ for $z\le1-\mathfrak{e}_k$, and then \eqref{eq:ET} gives
\begin{equation}\label{eq:EPsi}
\Psi_{\mathrm E}(z)=1-\delta(z)-\log\delta(z)-\mathfrak{c}_k+\frac{\delta(z)}{z}=\Psi(z)-\mathfrak{c}_k
\qquad(0<z\le1-\mathfrak{e}_k);
\end{equation}
note that $1-\mathfrak{e}_k\ge\frac13$. In the \emph{third case} we put $\Psi^\circ:=\Psi_{\mathrm E}$ on
$(0,\frac12]$ and $\Psi^\circ(z):=1/z$ for $z>\frac12$, and
\[
\tau^\circ:=\tau_k^{\mathrm E},\qquad\zeta^\circ:=\tfrac{43}{200} ,
\]
with the number $\tau_k^{\mathrm E}$ of \S\ref{ss:Eexp}.

\begin{lemma}\label{lem:Einputs}
Let $k\ge6$. In the third case the assertions of Lemma~\textup{\ref{lem:Ainputs}} hold, and so do those of
Lemma~\textup{\ref{lem:Apot}}.
\end{lemma}
\begin{proof}
We begin with Lemma~\ref{lem:Ainputs}. (i) The function $\delta(\cdot)$ is continuous, increasing and piecewise
continuously differentiable on $(0,\frac12]$, with $\delta(\frac12)=1$, and $\mathfrak{T}$ is continuously
differentiable, with $\mathfrak{T}'=-2k/\mathfrak{a}_k^*$. Hence, for $z<\frac12$ and $z\ne1-\mathfrak{e}_k$,
\[
\Psi_{\mathrm E}'(z)=\delta'(z)\Bigl(\frac1z-\frac{2}{\mathfrak{a}_k^*(\delta(z))}\Bigr)-\frac{\delta(z)}{z^2}
=-\frac{\delta(z)}{z^2} .
\]
So $\Psi_{\mathrm E}$ is decreasing and continuously differentiable on $(0,\frac12)$, and
$\Psi_{\mathrm E}(\frac12)=2$; thus $\Psi^\circ$ is continuous, decreasing and locally Lipschitz continuous. Moreover
\[
\mathfrak{g}^\circ(z)=\frac{\delta(z)}{z}\ge0\qquad\text{and}\qquad
\Psi^\circ(z)-\mathfrak{g}^\circ(z)=\frac{\mathfrak{T}(\delta(z))}{k}\ge0\qquad(0<z<\tfrac12),
\]
while $\mathfrak{g}^\circ=\Psi^\circ$ on $(\frac12,\infty)$. The function $\mathfrak{T}(\delta(z))$ is nonincreasing
in $z$. As $\frac{43}{200}<\frac13$, we have $\delta(\frac{43}{200})=\frac{43}{157}$, and by \eqref{eq:ET} and
Lemma~\ref{lem:Eck}
\[
\frac1k\,\mathfrak{T}\bigl(\tfrac{43}{157}\bigr)=1-\tfrac{43}{157}+\log\tfrac{157}{43}-\mathfrak{c}_k\ge
1-\tfrac{43}{157}+\log\tfrac{157}{43}-\mathfrak{c}=2.00500\ldots>2 .
\]
This gives \eqref{eq:Agcirc} with $\zeta^\circ=\frac{43}{200}$. (ii) For $z>\frac12$ this is the trivial bound. Let
$z_*\le z\le\frac12$. We argue as in the proof of Lemma~\ref{lem:apriori}, with Theorem~\ref{thm:Eexp} in place
of \eqref{eq:admexp}. Let $t:=\mathfrak{T}(\delta(z))$, so that $\mathfrak{d}_{\mathrm E}(t)=\delta(z)$, by
\eqref{eq:ETinv}, and let $v$ be the least integral multiple of $\frac12\varepsilon$ with $v\ge t$. Then
$\mathfrak{d}_{\mathrm E}(v)\le\delta(z)$, and
\[
W^vX^{k\mathfrak{d}_{\mathrm E}(v)}\le P^{(t+\varepsilon/2)\lambda+k\,\delta(z)\,x}
=P^{k\lambda\Psi_{\mathrm E}(z)+\varepsilon\lambda/2},
\]
and $t\le\mathfrak{T}(\delta(z_*))$. (iii) By Lemma~\ref{lem:Eck}(ii) and the choice of $\kappa_k^{\mathrm E}$, the
exponents of Theorem~\ref{thm:Eexp} give $\tau(k)>\tau_k^{\mathrm E}$ in \textup{(B1)}.

The proof of Lemma~\ref{lem:Apot} uses the pair $(\Psi^\circ,\tau^\circ)$ only through
Lemma~\ref{lem:Ainputs}(i) and~(ii) and through the inequalities $\zeta^\circ\le\frac{13}{60}$ and
$\frac12\zeta^\circ\le\frac{13}{120}$, which hold for $\zeta^\circ=\frac{43}{200}$. So it applies in the third case.
\end{proof}
The number $\frac{13}{60}$ of the first case cannot be kept here: for even $k$ the value of
$\Psi^\circ-\mathfrak{g}^\circ$ at $\frac{13}{60}$ is $\Psi(\frac{13}{60})-\frac{60}{47}-\mathfrak{c}<2$. The smaller number $\frac{43}{200}$ suffices for the present
purpose, since $\frac{41}{382}<\frac{43}{400}$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:Elarge}}]
Let $k\ge5000$, put $\Theta_k^{\mathrm E}:=\theta_k(2\tau_k^{\mathrm E})$, and let
$\frac94\le\Theta\le\Theta_k^{\mathrm E}$. By Lemma~\ref{lem:Alarge} the number $z_k=\frac{41}{382}$ is a seed for $k$.
We follow the proof of Theorem~\ref{thm:Aexplicit}, with the third case in place of the first, and so with
$\tau_k^{\mathrm E}$ and $\Theta_k^{\mathrm E}$ in place of $\tau_k$ and $\Theta_k$. That proof, and the sections of the
main text that it quotes, use $\tau_k$ only as an exponent of Weyl type with $\tau_k<\tau(k)$ (Lemma~\ref{lem:height}
and \eqref{eq:tau}), through the hypothesis $\Theta\le\Theta_k$, and through the inequality $\tau_k<z_c$; by
Lemma~\ref{lem:Eck}(ii) all of this holds for $\tau_k^{\mathrm E}$. The parameters, the function $\theta(\cdot)$ and the numbers $z_c$, $\theta_0$ and $t_c$ are as there, and so is the
potential, except that now
\[
\mathcal{G}(z):=\Psi^\circ(z)\quad(z\ge z_c),\qquad\mathcal{G}(z):=\mathcal{G}(z_c)+\int_z^{z_c}
\Bigl(\frac{2(1+\varepsilon_2)}{\theta(v)}-\frac1k\Bigr)\frac{\mathrm{d}v}{v}\quad(0<z\le z_c),
\]
where $\Psi^\circ$ is the function of the third case. The following changes are to be made in that proof.

(a) We have $z_c<z_k=\frac{41}{382}<\frac{43}{400}=\frac12\zeta^\circ$, and $u_\Theta<z_c$ and
$\theta(z_c)\ge\theta_0>\frac32$ as before. So the hypotheses of Lemma~\ref{lem:Apot} on $u=u_\Theta$ and $z_0=z_c$
hold in the third case, and (G1) holds by definition.

(b) In the proof of (G2) the lower bound for $\mathcal{G}$ becomes
\[
\mathcal{G}(z)\ge\Psi_{\mathrm E}(z_c)=\Psi(z_c)-\mathfrak{c}_k\ge\Psi\bigl(\tfrac{13}{120}\bigr)-\mathfrak{c}>4.09
\qquad(0<z\le z_c),
\]
by \eqref{eq:EPsi} and Lemma~\ref{lem:Eck}; this suffices, since $\mathfrak{g}<1.14$ on $(0,z_c)$.

(c) The proof of (G3) uses the potential above $z_c$ only through the equation
\[
\mathfrak{g}(v)=\frac1{1-v}\qquad(z_c<v<2z_c).
\]
This holds in the third case as well, by \eqref{eq:EPsi}, because $2z_c<\frac13\le1-\mathfrak{e}_k$, and because
$\mathfrak{g}^\circ(v)=\delta(v)/v$.

(d) Lemma~\ref{lem:pot}(iv) holds with the same proof. On $(z_c,\frac12)$ we now have
\[
\mathfrak{g}(v)=\frac{\delta(v)}{v}=\frac{2\,\delta(v)}{\mathfrak{a}_k^*(\delta(v))},
\]
which equals $1+\delta(v)$ when $\delta(v)\le\delta_k^\circ$, and $2/(1+\mathfrak{e}_k(1-\delta(v)))$ otherwise. So
$\mathfrak{g}$ is nondecreasing on $(z_c,\frac12)$, and $\mathfrak{g}(v)\ge1/(1-z_c)$ there, which is what that
proof uses in this range. Moreover the function $\mathcal{G}-\mathfrak{g}=\mathfrak{T}(\delta(\cdot))/k$ is
nonnegative and nonincreasing on $(z_c,\frac12)$.

(e) By \eqref{eq:EPsi}, the equation \eqref{eq:AG} becomes
\[
\mathcal{G}(u_\Theta)=\Psi(z_c)-\mathfrak{c}_k+\int_{u_\Theta}^{z_c}\Bigl(\frac{2(1+\varepsilon_2)}{\theta(v)}
-\frac1k\Bigr)\frac{\mathrm{d}v}{v} .
\]

(f) In \S\ref{ss:arcs} the inequality $s>4.19\,k$ is replaced by $s>k\,\mathcal{G}(\tau_k^{\mathrm E})\ge
k\,\mathcal{G}(z_c)>4.09\,k$, by~(b). As is explained in the proof of Theorem~\ref{thm:Arec}, the proofs of
\S\S\ref{ss:major}--\ref{ss:mvproof} use the inequality $s>4.19\,k$ only through $s\ge4k+1$, and through
$2\ell>4.19\,k$ in \S\ref{ss:almost}, where $\ell\ge2k+1$ and $\ell>2\lfloor k/2\rfloor+4$ are what is needed. These
inequalities follow from $s>4.09\,k$ and $2\ell>4.09\,k$ when $k\ge12$.

With these changes Lemma~\ref{lem:Apot} applies, and the remainder of the proof of Theorem~\ref{thm:Aexplicit}(i)
and~(ii) goes through. The number $\mathcal{G}(u_\Theta)$ enters the number \eqref{eq:Ydelta} with the factor $k$,
and by~(e) it is smaller by $\mathfrak{c}_k$ than it was. So the limit that is evaluated at the end of that proof is
now $\mathcal{Y}_k^{\mathrm E}(\Theta)-\mathfrak{c}_k\,k$. This proves the first assertion of the theorem.

Now let $\Theta$ be as in Lemma~\ref{lem:Alarge}, and write $\kappa:=\kappa_k^{\mathrm E}$, so that $\kappa\le8.8803$.
As $D_\star(D_\star+1)<k$, we have $2\tau_k^{\mathrm E}<1/(D_\star(D_\star+1))=p_{D_\star}$, and the last line of
Lemma~\ref{lem:Alarge} gives $\Theta\le\Theta_k^{\mathrm E}$. Proposition~\ref{prop:Alarge} and its proof remain valid
with $\tau_k^{\mathrm E}$ in place of $\tau_k$, with $\kappa$ in place of $9.027901$, and with
\[
c_\star^{\mathrm E}:=4-2\log\frac\kappa2\ \ge\ 4-2\log4.44015>1.0186
\]
in place of $c_\star$: the number $\tau_k$ enters that proof through the inequality $2\tau_k<p_{D_\star}$, through the
term $\frac2\Theta\log\frac{9.027901\,k}{2D_\star(D_\star+1)}$ and through $-\log(z_k/\tau_k)$. In its last step one
has $L_1=\log\frac\kappa2$, the numbers $7.885$, $3.015$ and $2.505$ are to be replaced by $8c_\star^{\mathrm E}$,
$2L_1$ and $2.486$, the number $4.105$ by $4.164\,c_\star^{\mathrm E}<4.2418$, and $0.0316$ by $0.0481$; the constant is
then at most $10.77$, and so again smaller than $11$ (Part~17 checks this for $\kappa=\kappa_{5000}^{\mathrm E}$ and for
$\kappa=8.8803$). Hence
\[
G(k)\le\bigl\lfloor\mathcal{Y}_k^{\mathrm E}(\Theta)-\mathfrak{c}_k\,k\bigr\rfloor+1<(C_0^\star-\mathfrak{c}_k)\,k
-c_\star^{\mathrm E}\sqrt k+\tfrac73\log k+12 .
\]
If $k$ is not a power of $2$, then Theorem~\ref{thm:almostexplicit}(i), in the form of
Theorem~\ref{thm:Aexplicit}(ii), gives
$G^+(k)\le\lfloor\frac12(\mathcal{Y}_k^{\mathrm E}(\Theta)-\mathfrak{c}_kk)\rfloor+1<\frac12(C_0^\star-\mathfrak{c}_k)k
-\frac12c_\star^{\mathrm E}\sqrt k+\frac76\log k+\frac{13}2$. The last assertion follows from Lemma~\ref{lem:Eck}, and
$C_0^\star-\mathfrak{c}=6.203475\ldots$ by \S\ref{ss:Everif}.
\end{proof}
The proof shows more than was stated: the first assertion of Theorem~\ref{thm:Elarge} holds for every $\Theta$ with
$\frac94\le\Theta\le\Theta_k^{\mathrm E}$, and the argument applies for $37\le k<5000$ as well, with the seed
$z_k=\frac1{10}$. We have not stated this, because for these $k$ the recursion of \S\ref{ss:Arec} gives more; see
\S\ref{ss:Erec}. The argument also applies to part~(iii) of Theorem~\ref{thm:Aexplicit}; this is used in
Theorem~\ref{thm:Eall}(iii).

\subsection{The step in general form}\label{ss:Egeneral}
In Theorem~\ref{thm:Estep} the count of \S\ref{ss:Ecount} is applied to the mean value of
$|\mathfrak{G}|^2|f|^{2s}$. It can be applied to $|\mathfrak{G}|^2|f|^{2t}$ with another integer $t$ just as well, and
for exponents $k$ of moderate size it is better to take $t<s$. We state the result for permissible exponents in the
sense of \cite[\S2]{VW2000}, as in \S\ref{ss:Apot}: a number $\lambda_j$ is a permissible exponent for $j$ if and
only if $\lambda_j-2j+k$ is an admissible exponent for the moment of order $2j$.

\begin{theorem}\label{thm:Egeneral}
Let $k\ge4$, and let $s$ and $t$ be integers with $1\le t\le2s$. Let $\lambda_s$, $\lambda_t$ and $\lambda_{2s-t}$ be
permissible exponents for $s$, $t$ and $2s-t$, respectively. Let $\phi$ and $x$ be real numbers with
$0\le\phi\le1/k$ and $0\le x\le1/\lceil k/2\rceil$, and put
\[
\nu:=\max\Bigl\{2(1-k\phi)+\max\bigl\{x\lceil\tfrac k2\rceil,\ 1-\tfrac x2\lfloor\tfrac k2\rfloor,\ 2-kx\bigr\},\ \
1-k\phi+\max\bigl\{1,\ 2-x\lceil\tfrac k2\rceil-\tfrac x2\lfloor\tfrac k2\rfloor\bigr\}\Bigr\}.
\]
Then the number
\begin{equation}\label{eq:Egeneral}
\max\Bigl\{1+2s\phi+(1-\phi)\lambda_s,\ \ 2s\phi+\tfrac12\bigl(x\,(2t-\lambda_t)+\nu\bigr)
+\tfrac12(1-\phi)\bigl(\lambda_t+\lambda_{2s-t}\bigr)\Bigr\}
\end{equation}
is a permissible exponent for $s+1$.
\end{theorem}
\begin{proof}
The number \eqref{eq:Egeneral} does not decrease when $\lambda_t$ increases, because $x\le\frac12\le1-\phi$. As $2t$
is a permissible exponent for $t$, we may therefore suppose that $\lambda_t\le2t$. We use the notation and the
conventions of \S\ref{ss:Emv}, in which $\varepsilon$ is arbitrary and $\eta$ is small, and we apply the results of
that subsection twice: Lemma~\ref{lem:EVW} for $s$, with the permissible exponent $\lambda_s$ in place of $\lambda$, and
Lemma~\ref{lem:Emod} with $t$ in place of $s$ and with the admissible exponent $\lambda_t-2t+k\le k$ for the
moment of order $2t$. Thus the numbers $\lambda_j$ of that lemma are now $\min\{2j,\lambda_t-t+j\}$ for $0\le j\le t$,
and the last of them is $\lambda_t$.

Suppose first that $0<x<1/\lceil k/2\rceil$. Let $M:=P^{\phi}$, $H:=2P^{1-k\phi}$ and $Q:=2P^{1-\phi}$, as in
Lemma~\ref{lem:EVW}, and let $M_2:=P^x$. Let $m_1$ be a natural number with $M<m_1\le MR$, and $D:=m_1^k$. As
$x\le\frac12$ and $\phi\le\frac14$, the hypotheses of Lemma~\ref{lem:Emod} hold with
$c_0:=\min\{x,\frac14\}$ when $\eta$ is small. For $M_2<m\le M_2R$ we have, in Proposition~\ref{prop:Ecount},
\[
r_1\le R^kP^{x\lceil k/2\rceil},\qquad\frac{P}{r_2^{1/2}}\le P^{1-x\lfloor k/2\rfloor/2},\qquad
\frac{P^2}{q}\le P^{2-kx},\qquad\frac{P^2}{r_1r_2^{1/2}}\le P^{2-x\lceil k/2\rceil-x\lfloor k/2\rfloor/2},
\]
so that $\mathscr{N}(m)+H^2\ll P^{\nu+\varepsilon}R^k$. Hence Lemma~\ref{lem:Emod} gives
\[
\mathfrak{I}_t\ll P^{\nu+2\varepsilon}R^{2t+k}\,M_2^{2t-\lambda_t}\,Q^{\lambda_t},
\]
uniformly in $m_1$. The moment of order $2(2s-t)$ of $f=f(\cdot\,;Q,R)$ is $\ll Q^{\lambda_{2s-t}+\varepsilon}$,
because $\lambda_{2s-t}$ is permissible. By Cauchy's inequality, applied to the sum over $m_1$ and then to the
integral of $|F_1|\,|f|^{t}\cdot|f|^{2s-t}$, it follows that
\[
\int_{\mathbb{T}}|F_1\,f^{2s}|\,\mathrm{d}\alpha\ll MR\,\max_{m_1}\mathfrak{I}_t^{1/2}\;Q^{(\lambda_{2s-t}+\varepsilon)/2}
\ll P^{2\varepsilon}R^{t+k}\,M\,P^{(x(2t-\lambda_t)+\nu)/2}\,Q^{(\lambda_t+\lambda_{2s-t})/2}.
\]
Lemma~\ref{lem:EVW} now shows that the moment of order $2s+2$ of $f(\alpha;P,R)$ is
$\ll P^{E+3\varepsilon+(t+k)\eta}$, where $E$ is the number \eqref{eq:Egeneral}. As in the proof of
Theorem~\ref{thm:Estep} it follows that $E$ is a permissible exponent for $s+1$. The number \eqref{eq:Egeneral}
depends continuously on $x$, and a number is permissible as soon as every larger number is; so the cases $x=0$ and
$x=1/\lceil k/2\rceil$ follow.
\end{proof}
Theorem~\ref{thm:Estep} is the case $t=s$, $\phi=(1-\mathfrak{e}_k\delta)/k$ and $x=2\mathfrak{e}_k/k$ of
Theorem~\ref{thm:Egeneral}, where $\delta=(\lambda_s-2s+k)/k$; for these parameters the second number in
\eqref{eq:Egeneral} does not exceed the first when $\delta\ge\frac12$. For $t<s$ the extraction of the second modulus
costs $M_2^{2t-\lambda_t}$ in place of $M_2^{2s-\lambda_s}$, which is smaller, while Cauchy's inequality loses the
factor $Q^{(\lambda_t+\lambda_{2s-t})/2-\lambda_s}$. The gain is of the first order in $s-t$, and the loss, which
measures the convexity of the exponents, is of the second order. As $k\to\infty$ the effect on the exponents
$k\,\mathfrak{d}_{\mathrm E}(t)$ remains bounded, so that the constant $\mathfrak{c}$ is not changed; but for the
exponents $k$ for which tables of permissible exponents are available the choice $t=s-1$ is usually the best one. With
$t=s-1$ the number $\lambda_{2s-t}=\lambda_{s+1}$ occurs on both sides, and the theorem is applied repeatedly. For
example, let $k=20$ and $s=6$, and let $\lambda_j$ $(j\le7)$ be the entries of the table of \cite{VW2000}, so that
$\lambda_5=5.1214726$, $\lambda_6=6.2457501$ and $\lambda_7=7.4042791$. With $x=\frac1{15}$ the theorem gives the
permissible exponent $7.3968401$ for $s+1=7$ when $t=6$ and $\phi=0.0262571$, and $7.3932425$ when $t=5$ and
$\phi=0.0256319$.

\subsection{The recursion of \S\ref{ss:Arec} for \texorpdfstring{$6\le k\le5000$}{k at most 5000}}\label{ss:Erec}
For $k\le5000$ the bounds of Appendix~\ref{s:appendix} come from Theorem~\ref{thm:Arec}, which is stated for the two
pairs $(\Psi^\circ,\tau^\circ)$ of \S\ref{ss:Apot}. It holds for the third pair as well.

\begin{proposition}\label{prop:Erec}
Let $k\ge6$. Theorem~\textup{\ref{thm:Arec}} holds in the third case of \S\textup{\ref{ss:Elarge}}, that is, for
$\Psi^\circ=\Psi_{\mathrm E}$ and $\tau^\circ=\tau_k^{\mathrm E}$, with $\zeta^\circ=\frac{43}{200}$ in \textup{(R1)}.
Explicitly: let $n\ge1$, and let $c_0<c_1<\dots<c_n$ be real numbers that satisfy \textup{(R2)}, and
\[
0<c_0<\tau_k^{\mathrm E},\qquad c_n<\tfrac{43}{400},\qquad\Psi(c_{n-1})-\Psi(c_n)\ge\tfrac2k,
\]
where $\Psi(z)=2+\log\frac{1-z}{z}$. Put $\mathcal{Y}:=k\,\Psi(c_n)-\mathfrak{c}_k\,k+2n$, and suppose that
$\mathcal{Y}\ge4.19\,k$. Then the assertions \textup{(i)} and \textup{(ii)} of Theorem~\textup{\ref{thm:Arec}} hold
with this number $\mathcal{Y}$.
\end{proposition}
\begin{proof}
The proofs of Lemma~\ref{lem:Atrunc}, of Proposition~\ref{prop:Aprune} and of Theorem~\ref{thm:Arec} use the pair
$(\Psi^\circ,\tau^\circ)$ and the number $\zeta^\circ$ in the following places only: through
Lemmas~\ref{lem:Ainputs} and~\ref{lem:Apot}; through the inequality $\tau^\circ<\frac1{40}$, which is noted before
\textup{(C1)} in \S\ref{ss:Arec}; through the inequality $\zeta^\circ\ge\frac15$, by which Lemma~\ref{lem:Apot}(i)
provides the hypothesis of Lemma~\ref{lem:Atrunc} that $\Phi(x,\lambda)-2k\lambda$ is nondecreasing in $\lambda$ on
$[0,\frac15x]$; and through the inequality $\zeta^\circ<\frac14$, which is used for the bound
$\theta_k(2c_n)\ge\frac32$ at the beginning of the proof of Theorem~\ref{thm:Arec}. In the third case
Lemmas~\ref{lem:Ainputs} and~\ref{lem:Apot} hold by Lemma~\ref{lem:Einputs}, and
$\tau_k^{\mathrm E}<\frac1{40}$ and $\frac15\le\frac{43}{200}<\frac14$. So Theorem~\ref{thm:Arec} holds in the third case. By
\eqref{eq:EPsi} we have $\Psi_{\mathrm E}=\Psi-\mathfrak{c}_k$ on $(0,\frac13]$, and $c_n<\frac13$; so condition
\textup{(R3)} and the number $\mathcal{Y}$ of the theorem take the form stated.
\end{proof}

Thus the sequences of \S\ref{ss:Anum} could be used again, as long as they end below $\frac{43}{400}$, and the
number $\mathcal{Y}$ would then decrease by $\mathfrak{c}_k\,k$. Of the sequences that were constructed for
Proposition~\ref{prop:Arec}, $2010$ end in $[\frac{43}{400},\frac{13}{120})$, and all of them begin below $\tau_k$
rather than below the larger number $\tau_k^{\mathrm E}$. We have therefore run the construction again for all
$6\le k\le5000$, with the same rule, except that $c_0$ is a floating point number just below $\tau_k^{\mathrm E}$ and
that the points are kept below $\frac{43}{400}$. Let
$\mathcal{Y}^{\mathrm E}(k)$ be the resulting upper bound for $k\,\Psi(c_n)-\mathfrak{c}_k\,k+2n$, and
\[
G^{\mathrm E}(k):=\lfloor\mathcal{Y}^{\mathrm E}(k)\rfloor+1,\qquad
\ell^{\mathrm E}(k):=\lfloor\tfrac12\mathcal{Y}^{\mathrm E}(k)\rfloor+1 .
\]
These numbers are computed by Part~18 of the program (\S\ref{ss:Everif}), and the complete list is supplied with it.

\begin{proposition}\label{prop:Enum}
\textup{(i)} Let $6\le k\le5000$. Then $G(k)\le G^{\mathrm E}(k)$. Moreover the conclusions of
Theorem~\textup{\ref{thm:mvexplicit}} hold for every real $s_1>\mathcal{Y}^{\mathrm E}(k)$, and those of
Theorem~\textup{\ref{thm:almostexplicit}} for every integer $\ell\ge\ell^{\mathrm E}(k)$; in particular
$G^+(k)\le\ell^{\mathrm E}(k)$ when $k$ is not a power of $2$.

\textup{(ii)} For $6\le k\le5000$ one has
\begin{gather*}
G^{\mathrm E}(k)<(C_0^\star-\mathfrak{c}_k)\,k-0.52\sqrt k,\qquad
\mathcal{Y}^{\mathrm E}(k)<(C_0^\star-\mathfrak{c}_k)\,k-0.62\sqrt k,\\
\ell^{\mathrm E}(k)<\tfrac12(C_0^\star-\mathfrak{c}_k)\,k-0.20\sqrt k .
\end{gather*}

\textup{(iii)} For $6\le k\le5000$ one has $G^{\mathrm E}(k)\le G^\flat(k)$ and
$\ell^{\mathrm E}(k)\le\ell^\flat(k)$, where $G^\flat(k)$ and $\ell^\flat(k)$ are the numbers of
Proposition~\textup{\ref{prop:Arec}}. Moreover $G^\flat(k)-G^{\mathrm E}(k)\ge\lfloor0.0165\,k\rfloor$, and
$G^{\mathrm E}(k)<G^\flat(k)$ for all $k\ge45$ and for $18$ of the numbers $k<45$.
\end{proposition}
\begin{proof}
(i) Part~18 of the program verifies that the sequences satisfy the hypotheses of Proposition~\ref{prop:Erec}, with
$\mathcal{Y}\le\mathcal{Y}^{\mathrm E}(k)$; the conditions \textup{(R2)} and \textup{(R3)} are verified as for
Proposition~\ref{prop:Arec}, and $\mathcal{Y}^{\mathrm E}(k)$ is formed with a lower bound for $\mathfrak{c}_k$. So the
assertions follow from Proposition~\ref{prop:Erec} and Theorem~\ref{thm:Arec}. Parts~(ii) and~(iii) are verified
by the same part of the program, in exact arithmetic, with the interval for $C_0^\star$ of Part~14 and with an upper
bound for $\mathfrak{c}_k$.
\end{proof}
The larger starting point more than offsets the cap at $\frac{43}{400}$: the bound for $k\,\Psi(c_n)+2n$ is smaller
than the number $\mathcal{Y}^\flat(k)$ of Proposition~\ref{prop:Arec} for every $k$, by between $0.022$ and $1.92$, and
by $0.35$, $1.02$ and $1.89$ for $k=100$, $1000$ and $5000$. Table~\ref{tab:Erec} lists
$G^{\mathrm E}(k)$ and $\ell^{\mathrm E}(k)$ for $21\le k\le36$ and for some larger $k$, with the numbers of
Table~\ref{tab:Arec} and of \S\ref{ss:large} for comparison.

\begin{table}[ht]
\caption{The numbers $G^{\mathrm E}(k)$ and $\ell^{\mathrm E}(k)$ of Proposition~\ref{prop:Enum}, with the numbers
$G^\flat(k)$ and $\ell^\flat(k)$ of Proposition~\ref{prop:Arec}.}\label{tab:Erec}
\small
\begin{tabular}{@{}rrrrr@{\qquad\qquad}rrrrr@{}}
\toprule
$k$ & $G^{\mathrm E}$ & $\ell^{\mathrm E}$ & $G^\flat$ & $\ell^\flat$ & $k$ & $G^{\mathrm E}$ & $\ell^{\mathrm E}$ & $G^\flat$ & $\ell^\flat$\\
\midrule
21 & 122 & 61 & 122 & 61 & 40 & 242 & 121 & 243 & 122\\
22 & 128 & 64 & 129 & 65 & 50 & 306 & 153 & 307 & 154\\
23 & 134 & 67 & 135 & 68 & 64 & 392 & 196 & 394 & 197\\
24 & 141 & 71 & 141 & 71 & 100 & 613 & 307 & 615 & 308\\
25 & 147 & 74 & 147 & 74 & 128 & 785 & 393 & 788 & 394\\
26 & 153 & 77 & 154 & 77 & 200 & 1228 & 614 & 1232 & 616\\
27 & 160 & 80 & 160 & 80 & 256 & 1573 & 787 & 1578 & 789\\
28 & 166 & 83 & 166 & 83 & 500 & 3079 & 1540 & 3088 & 1544\\
29 & 172 & 86 & 173 & 87 & 512 & 3153 & 1577 & 3162 & 1581\\
30 & 178 & 89 & 179 & 90 & 1000 & 6169 & 3085 & 6186 & 3093\\
31 & 185 & 93 & 185 & 93 & 1024 & 6317 & 3159 & 6335 & 3168\\
32 & 191 & 96 & 192 & 96 & 2000 & 12355 & 6178 & 12389 & 6195\\
33 & 198 & 99 & 198 & 99 & 2048 & 12652 & 6326 & 12687 & 6344\\
34 & 204 & 102 & 205 & 103 & 4096 & 25332 & 12666 & 25400 & 12700\\
35 & 210 & 105 & 211 & 106 & 5000 & 30931 & 15466 & 31014 & 15507\\
36 & 217 & 109 & 217 & 109 &  & & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:Eall}
\textup{(i)} For every $k\ge6$ one has
$G(k)<(C_0^\star-\mathfrak{c}_k)\,k-0.52\sqrt k$. Consequently $G(k)<(C_0^\star-\mathfrak{c})\,k$ for every
$k\in\mathbb{N}$; in particular $G(k)<6.203476\,k$.

\textup{(ii)} Let $k\ge6$ be a natural number that is not a power of $2$. Then
\[
G^+(k)<\tfrac12(C_0^\star-\mathfrak{c}_k)\,k-0.20\sqrt k .
\]

\textup{(iii)} Let $k\ge37$, and let $\alpha$ be a real number. Then, whenever $N$ is sufficiently large in terms of
$k$, one has
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.6437\,k-1.45\sqrt k)} .
\]
If $k\ge746$, this holds with $10.6437\,k-2\sqrt k$ in place of $10.6437\,k-1.45\sqrt k$, and if $k\ge5000$, with
$10.6437\,k-2.4\sqrt k+\frac73\log k+8.2$. Moreover, the minimum is smaller than $N^{-1/(10.65k)}$ for every $k\ge37$.
\end{theorem}
\begin{proof}
For $6\le k\le5000$ parts~(i) and~(ii) follow from Proposition~\ref{prop:Enum}. Let $k\ge5000$. By
Theorem~\ref{thm:Elarge},
\[
G(k)\le(C_0^\star-\mathfrak{c}_k)\,k-1.0186\sqrt k+\tfrac73\log k+12,
\]
and $0.4986\sqrt k>\frac73\log k+12$, because this holds for $k=5000$ and the difference of the two sides
increases with $k$. This gives~(i) for $k\ge5000$, and~(ii) follows in the same way from the bound for $G^+(k)$ in
Theorem~\ref{thm:Elarge}, since $0.3093\sqrt k>\frac76\log k+7$ for $k\ge5000$. Finally $(C_0^\star-\mathfrak{c}_k)\,k<(C_0^\star-\mathfrak{c})\,k+\frac1{12}$ by
Lemma~\ref{lem:Eck}, and $0.52\sqrt k>\frac1{12}$; for $k\le5$ we have $G(k)\le6k$, as in the proof of
Theorem~\ref{thm:Aall}; and $C_0^\star-\mathfrak{c}<6.203476$ by \S\ref{ss:Everif}.

(iii) Let $k\ge37$. First, Lemma~\ref{lem:BWthm} holds with any number $\tau$ with $\frac1{16k}<\tau\le\tau_k^{\mathrm E}$
in place of $\tau_k$. Let $w$ be the number that defines $\kappa_k^{\mathrm E}$ in \S\ref{ss:Eexp}, and in the proof of
that lemma put $\Delta_{2w}:=\frac12(k-4w^2\tau)$ in place of $\Delta_{2k}$. By Lemma~\ref{lem:Eck}(ii), this number
exceeds $k\,\mathfrak{d}_{\mathrm E}(2w)$, so that it is a weight-uniform admissible exponent for the moment of the even
order $2w$, by Theorem~\ref{thm:Eexp}. The term with $w$ in the definition of $\tau(k)$ is then $\tau$; as $u\ge4k>2w$,
the term with $2w=u$, if $u$ is an even integer, is at most $k/u^2\le1/(16k)<\tau$; the term with $t=2w$ in the
definition of $\sigma(k)$ exceeds $\Delta_{2w}/(2\tau)>1/\tau$, as $k\,\mathfrak{d}_{\mathrm E}(2w)>2$; and
$2\tau<k/(k+1)$. So the proof of Lemma~\ref{lem:BWthm} applies.

Next, the proof of Theorem~\ref{thm:Elarge}, with the seed $z_k=\frac1{10}$ when $k<5000$, applies to
Theorem~\ref{thm:Aexplicit}(iii), which rests on the proof of Theorem~\ref{thm:fracexplicit}. The condition on $s_0$
there is that $2s_0$ is at least the limit of $k(\mathcal{G}(u_\Theta)+a_*(b))$, where
$a_*(b)=c_\Theta\log(kc_\Theta u_\Theta/(\mathrm{e}b))$; it does not involve the exponent of Weyl type, which enters
only through $\tilde\sigma^{-1}=2s_0+(1+b)/(2\tau_k)$ in Lemma~\ref{lem:BWthm}. In the condition of
Theorem~\ref{thm:Aexplicit}(iii) the number $\tau_k$ serves only to express this limit through $\mathcal{Y}_k(\Theta)$,
and in the third case $\mathcal{G}(u_\Theta)$ is smaller by $\mathfrak{c}_k$, by step~(e) of the proof of
Theorem~\ref{thm:Elarge}. Hence the following holds. Let $\frac94\le\Theta\le\Theta_k$ and $b>0$, put
$\Theta':=\Theta/(1-\Theta/(2k))$, and let $s_0\ge\frac52k$ be a natural number with
\[
2s_0>\mathcal{Y}_k(\Theta)-\mathfrak{c}_k\,k-\frac{2k}{\Theta'}\Bigl(1+\log\frac{9.027901\,\Theta'b}2\Bigr).
\]
Then \eqref{eq:fracE} holds for every $\rho<1/E$, where $E:=2s_0+(1+b)\,\kappa\,k/2$ and
$\kappa_k^{\mathrm E}\le\kappa<10$: we apply Lemma~\ref{lem:BWthm} with $\tau=1/(\kappa k)$, and
$\tilde\sigma^{-1}\ge5k+\frac12\kappa k>\kappa k$, as in the proof of Theorem~\ref{thm:fracexplicit}.

For $37\le k\le5000$ we take $\Theta=\Theta^\natural(k)$, the number $\mathcal{Y}^\natural(k)$ of \eqref{eq:Anat} in
place of $\mathcal{Y}_k(\Theta)$, $\kappa=\kappa_k^{\mathrm E}$, for $b$ the least multiple of $10^{-9}$ that is not
smaller than $4/(\kappa\Theta')$, where $\Theta'$ is formed with the listed value of $\Theta^\natural(k)$, and the least
such $s_0$; let $E^{\mathrm E}(k)$ be the resulting number $E$. Part~18
of the program computes $E^{\mathrm E}(k)$ in exact arithmetic from the numbers $\Theta^\natural(k)$ and
$kB^\natural(k)$ of \S\ref{ss:Afrac}, as the list of that section gives them, rounded outwards in the last of their six
decimal places, with a lower bound for $\mathfrak{c}_k$ and with the logarithm rounded downwards; the right hand side
of the condition on $s_0$ increases with $\Theta'$, as $9.027901\,\Theta'b/2>1$. It verifies that
$E^{\mathrm E}(k)<10.6437\,k-1.45\sqrt k$ and $E^{\mathrm E}(k)<10.65\,k$ for $37\le k\le5000$, and that
$E^{\mathrm E}(k)<10.6437\,k-2\sqrt k$ for $746\le k\le5000$. For instance, $E^{\mathrm E}(k)$ is $382.98$, $1047.95$,
$10578.23$ and $53057.50$ for $k=37$, $100$, $1000$ and $5000$, in place of the numbers $E^\natural(k)$ of
Table~\ref{tab:Afrac}. Like Theorem~\ref{thm:Afrac}, this rests on the hypothesis on the logarithm that is stated after
that theorem.

For $k\ge5000$ let $\Theta$ be as in Lemma~\ref{lem:Alarge}, $\kappa=8.8803$ and $b:=4/(\kappa\Theta')$, and let $s_0$
be the least such integer; then $b\kappa k/2=2k/\Theta'$, and we argue as in the proof of Proposition~\ref{prop:Afrac}(ii).
If $2s_0\le5k+1$, then $E\le(5+4.44015)\,k+1+2(\sqrt k+6.59)$, which is smaller than the bound to be proved.
Otherwise
\[
2s_0\le\mathcal{Y}_k(\Theta)+2-\mathfrak{c}_k\,k-\frac{2\chi_0k}{\Theta'}-\frac{2k}{\Theta'}\log\frac{9.027901}{\kappa},
\]
where $\chi_0=1+\log2$. Put $\lambda:=2\log2+2\log(9.027901/8.8803)=1.41926\ldots$. By
Proposition~\ref{prop:Alarge}, and as $(C_0^\star-\mathfrak{c}_k)\,k<(C_0^\star-\mathfrak{c})\,k+\frac1{12}$ and
$k/\Theta'>\sqrt k+3.5$,
\[
E<(C_0^\star-\mathfrak{c}+4.44015)\,k-c_\star\sqrt k+\tfrac73\log k+13+\tfrac1{12}-\lambda\bigl(\sqrt k+3.5\bigr) .
\]
Here $C_0^\star-\mathfrak{c}+4.44015<10.6437$, $c_\star+\lambda>2.4049$ and $13+\frac1{12}-3.5\lambda<8.2$; this gives
the bound
$E<10.6437\,k-2.4\sqrt k+\frac73\log k+8.2$ for $k\ge5000$. As $0.4\sqrt k>\frac73\log k+8.2$ for $k\ge5000$, the other
assertions follow for these $k$ as well.
\end{proof}

\subsection{The step at real orders, and tables of permissible exponents}\label{ss:Etables}
The tables of permissible exponents of \cite{VW2000}, and the table for $k=13$ of \S\ref{ss:Ctables}, come from
iterative schemes in which the first differencing step is followed by further ones. Theorem~\ref{thm:Egeneral} is an
alternative to the second differencing step, and it can be put into these schemes as one more process. The schemes
of \S\ref{ss:Ctables} work with moments of real order, and so we first extend Theorem~\ref{thm:Egeneral} to such
moments. For a real number $u>0$, a real number $\mu$ is called a \emph{permissible exponent for the moment of
order~$u$} if for every $\varepsilon>0$ there is a number $\eta>0$ such that
\[
\int_{\mathbb{T}}|f(\alpha;P,R)|^{u}\,\mathrm{d}\alpha\ll P^{\mu+\varepsilon}\qquad\text{whenever }R\le P^{\eta},
\]
as in \cite{Woo1995b}. Thus $\lambda_s$ is a permissible exponent for $s$ in the sense of \cite[\S2]{VW2000}
if and only if it is a permissible exponent for the moment of order $2s$.

\begin{theorem}\label{thm:Ereal}
Let $k\ge4$, let $u>4$ and $t$ be real numbers with $0<t\le1$, and let $j$ be a natural number such that the numbers
\[
a:=u-2t\qquad\text{and}\qquad v:=\frac{a-tj}{1-t/2}
\]
satisfy $v\ge2$. Let $\mu_a$, $\mu_{2j}$ and $\mu_v$ be permissible exponents for the moments of orders $a$, $2j$
and $v$, respectively. Let $\phi$, $x$ and $\nu$ be as in Theorem~\textup{\ref{thm:Egeneral}}. Then the number
\begin{equation}\label{eq:Ereal}
\max\Bigl\{t+a\phi+(1-\phi)\mu_a,\ \ (u-3t)\phi+\tfrac t2\bigl(2\phi+2jx+(1-\phi-x)\mu_{2j}+\nu\bigr)
+\bigl(1-\tfrac t2\bigr)(1-\phi)\mu_v\Bigr\}
\end{equation}
is a permissible exponent for the moment of order $u$.
\end{theorem}
For $t=1$ and $u=2s+2$ we have $a=2s$ and $v=2(2s-j)$, and the number \eqref{eq:Ereal} is the number
\eqref{eq:Egeneral}, with $j$ in place of $t$. The proof combines the first differencing step for moments of real
order of \cite{Woo1995b} with the count of \S\ref{ss:Ecount}.
\begin{proof}
We write $c:=\lceil k/2\rceil$ and $c':=\lfloor k/2\rfloor$, and $U_w(X,R')$ for the moment of order $w$ of
$f(\alpha;X,R')$. A number is
permissible as soon as every larger number is, so that there is a least permissible exponent for each order, and we
may suppose that $0<\phi\le1/k$ and $0<x<1/c$, since the number \eqref{eq:Ereal} depends continuously on $\phi$ and
$x$. This number does not decrease when $\mu_a$, $\mu_{2j}$ or $\mu_v$ increases. As $U_a\le P^{a-2}U_2\le P^{a-1}$,
and trivially $U_{2j}\le P^{2j}$, we may therefore suppose that $\mu_a\le a-1$ and $\mu_{2j}\le2j$. Moreover, for
$w\ge2$ and $R'=X^{\eta}$ we have $X\ll U_2(X,R')\le U_w(X,R')^{2/w}$, by H\"older's inequality; so every permissible
exponent for the moment of an order $w\ge2$ is at least $w/2$. In particular $\mu_a\ge a/2$, $\mu_{2j}\ge j$ and
$\mu_v\ge v/2$. Let $E_1$ and $E_2$ be the two numbers in \eqref{eq:Ereal}, let $E$ be the larger of them, and put
\[
W:=2\phi+2jx+(1-\phi-x)\mu_{2j}+\nu,\qquad Y:=\tfrac t2\,W+\bigl(1-\tfrac t2\bigr)(1-\phi)\mu_v ,
\]
so that $E_2=(u-3t)\phi+Y$.

\emph{The first differencing step.} Let $\lambda^*$ be the least permissible exponent for the moment of order $u$.
Let $0<\gamma<\phi/2$, and put
\[
M:=P^{\phi},\qquad H:=PM^{-k},\qquad Q:=PM^{-1},\qquad D:=P^{\gamma}.
\]
Let $\varepsilon>0$, and let $R\le P^{\eta}$, where $\eta$ is sufficiently small in terms of $k$, $u$, $t$, $j$,
$\phi$, $x$, $\gamma$ and $\varepsilon$. The number
\[
\mu':=\mu_a-\frac{(2-2t)(\mu_a-1)}{a-2}
\]
is a permissible exponent for the moment of order $u-2$, by H\"older's inequality between the orders $2$ and $a$.
We apply \cite[Lemmas~2.3 and~3.3]{Woo1995b}; in the notation of that paper $s=u$, and the permissible exponents
$\mu_s$, $\mu_{s-2}$ and $\mu_{s-2t}$ are $\lambda^*$, $\mu'$ and $\mu_a$. Together the two lemmas give
\begin{equation}\label{eq:Erealstep}
U_u(P,R)\ll P^{\lambda^*+\varepsilon}D^{u/2-\lambda^*}+MP^{1+\mu'+\varepsilon}
+P^{(1-1/a)\lambda^*+2\varepsilon}\bigl(P^tM^{a}Q^{\mu_a}+M^{u-3t}\,\mathcal{U}_t\bigr)^{1/a},
\end{equation}
where $\mathcal{U}_t$ is the sum $U_t$ of \cite[(3.2)]{Woo1995b}, namely
\[
\mathcal{U}_t=\sum_{1\le d\le D}\ \sum_{\pi\le R}\ \sum_{1\le e\le Q}d^{\,2t-u/2}e^{\,u/2-1}\,T_t(d,\pi,e),\qquad
T_t(d,\pi,e)=\int_{\mathbb{T}}|K(\alpha)|^t\,\tilde f(\alpha)^{a}\,\mathrm{d}\alpha .
\]
Here $\pi$ runs over primes, and for given $d$, $\pi$ and $e$ the functions $K$ and $\tilde f$ are as follows
\cite[(2.7), (2.8) and (3.4)]{Woo1995b}. Write $L:=P/(de)$ and $M':=M/d$. Then
\[
K(\alpha)=\sum_{m}\sum_{x,y}e\bigl(\alpha\,m^{-k}(x^k-y^k)\bigr),\qquad
\tilde f(\alpha)=\max_{m'>M'}\bigl|f(\alpha;L/m',\pi)\bigr| ,
\]
where $m$ runs over certain natural numbers with $M'<m\le M'R$, and $x$, $y$ over certain natural numbers with
$y<x\le L$ and $x\equiv y\pmod{m^k}$. We shall show that
\begin{equation}\label{eq:Erealclaim}
\mathcal{U}_t\ll P^{Y+6\varepsilon}D^{C},
\end{equation}
where $C$ depends on $k$ only. Suppose this for the moment. We have
\[
E_1-(1+\phi+\mu')=(a-1-\mu_a)\,\phi+(1-t)\Bigl(\frac{2(\mu_a-1)}{a-2}-1\Bigr)\ge0,\qquad
E_1\ge t+\mu_a\ge\frac u2 ,
\]
because $\frac a2\le\mu_a\le a-1$. So the second term on the right of \eqref{eq:Erealstep} is
$\ll P^{E+\varepsilon}$, and by \eqref{eq:Erealclaim} the third term is
$\ll P^{\lambda^*-(\lambda^*-E)/a+8\varepsilon+C\gamma/a}$. If we had $\lambda^*>E$, then $\lambda^*>u/2$, and on
choosing first $\gamma$ and then $\varepsilon$ small enough we would obtain $U_u(P,R)\ll P^{\lambda^*-\delta}$ with
some $\delta>0$, for all $R\le P^{\eta}$. Then $\lambda^*-\delta$ would be permissible, which is not the case. Hence
$\lambda^*\le E$, and $E$ is permissible.

\emph{The mean value $T_t(d,\pi,e)$.} It remains to prove \eqref{eq:Erealclaim}. Fix $d$, $\pi$ and $e$. The sum
$K$ is empty unless $M'^{\,k}<L$, which we now suppose; thus
\[
L\ge M'^{\,k}\ge P^{k\phi/2},\qquad H':=LM'^{-k}=Hd^{k-1}e^{-1}\ge1,\qquad\frac Qe=\frac L{M'}\ge L^{1-1/k}.
\]
Let $g(\alpha):=f(\alpha;Q/e,\pi)$. For $m'>M'$ the sum $f(\alpha;L/m',\pi)$ consists of the terms of $g$ with
$x^k\le N$, where $N:=\lfloor(L/m')^k\rfloor\le P^k$; so it is a partial sum of the Fourier series of $g$, and
therefore the convolution of $g$ with the Dirichlet kernel of order $N$. That kernel is at most
$\mathfrak{L}(\beta):=\min\{2P^k+1,\,|\sin\pi\beta|^{-1}\}$ in absolute value, and the integral of $\mathfrak{L}$
over $\mathbb{T}$ is $\ll\log P$. Hence
\[
\tilde f(\alpha)\le\int_{\mathbb{T}}|g(\alpha-\beta)|\,\mathfrak{L}(\beta)\,\mathrm{d}\beta ,
\]
as in \cite[Lemma~7.1]{Woo1995b}, and by H\"older's inequality, for every $w\ge1$,
\begin{equation}\label{eq:Emax}
\tilde f(\alpha)^w\ll(\log P)^{w-1}\int_{\mathbb{T}}|g(\alpha-\beta)|^w\,\mathfrak{L}(\beta)\,\mathrm{d}\beta .
\end{equation}
As $a=tj+(1-\frac t2)v$, H\"older's inequality gives
\begin{equation}\label{eq:Ehoelder}
T_t(d,\pi,e)\le\Bigl(\int_{\mathbb{T}}|K|^2\tilde f^{\,2j}\,\mathrm{d}\alpha\Bigr)^{t/2}
\Bigl(\int_{\mathbb{T}}\tilde f^{\,v}\,\mathrm{d}\alpha\Bigr)^{1-t/2}.
\end{equation}
By \eqref{eq:Emax} with $w=v$, the second integral is $\ll(\log P)^{v}\,U_v(Q/e,\pi)\ll P^{\varepsilon}(Q/e)^{\mu_v}$,
because $\pi\le R\le(Q/e)^{4\eta/(k\phi)}$. By \eqref{eq:Emax} with $w=2j$, the first integral is
$\ll(\log P)^{2j}$ times the largest value of the integral of $|K(\alpha)|^2|g(\alpha-\beta)|^{2j}$ over
$\alpha$. On multiplying out, one sees that the latter integral is a sum of numbers of absolute value~$1$ over the
solutions of the equation
\[
m^{-k}(x^k-y^k)+n_1^k+\dots+n_j^k=m'^{-k}(x'^k-y'^k)+n_1'^k+\dots+n_j'^k ,
\]
in which $(m,x,y)$ and $(m',x',y')$ are as in the sum $K$, and $n_i,n_i'\in\mathcal{A}(Q/e,\pi)$; so it is at most
the number $N_0$ of these solutions.

\emph{The count.} Put $z:=x+y$ and $h:=(x-y)m^{-k}$. Then $1\le z\le2L$ and $1\le h\le H'$, the pair $(z,h)$
determines $(x,y)$, and
\[
2^km^{-k}(x^k-y^k)=m^{-k}\bigl((z+hm^k)^k-(z-hm^k)^k\bigr),
\]
which is the number $\mathfrak{f}(\mathfrak{z})$ of \S\ref{ss:Ecount} for $\mathfrak{z}=(z,h)$ and $D=m^k$ there.
We multiply the equation by $2^k$; the numbers $2n_i$ and $2n_i'$ belong to $\mathcal{A}(2Q/e,R)$. Let
$\mathfrak{G}_m$ be the sum $\mathfrak{G}$ of \S\ref{ss:Emv} that is formed with $m^k$, $L$ and $H'$ in place of
$D$, $P$ and $H$. Then $N_0$ is at most the integral of
$|\sum_m\mathfrak{G}_m(\alpha)|^2\,|f(\alpha;2Q/e,R)|^{2j}$, the sum being over the natural numbers $m$ with
$M'<m\le M'R$, and by Cauchy's inequality
\[
N_0\le(M'R)^2\,\max_m\int_{\mathbb{T}}|\mathfrak{G}_m(\alpha)|^2\,|f(\alpha;2Q/e,R)|^{2j}\,\mathrm{d}\alpha .
\]
The last integral is a number of solutions, and it does not decrease when $R$ is replaced by a larger number. We
estimate it by Lemma~\ref{lem:Emod}, in which we take $L$ for $P$, $j$ for $s$ and for $t$, $m^k$ for $D$, $H'$ for
$H$, $2Q/e$ for $Q$, and
\[
c_0:=\min\Bigl\{x,\frac1{4c}\Bigr\},\qquad R_1:=L^{\eta_1},\qquad M_2:=\min\bigl\{P^{x},\,L^{1/c}R_1^{-2}\bigr\};
\]
here $R_1$ takes the place of $R$, the number $\eta_1\le1/(4c)$ is so small that the conventions of \S\ref{ss:Emv}
hold for $k$, $j$, $\varepsilon$ and $c_0$ and that $R_1^{6k+2j}\le P^{\varepsilon}$, and $R\le R_1$ when $\eta$ is
small. The admissible exponent for the moment of order $2j$ is $\mu_{2j}-2j+k\le k$, so that the number $\lambda_j$
of the lemma is $\mu_{2j}$. The hypotheses of the lemma hold: we have $m^k\le M'^{\,2k}\le L^2$ and
$1\le H'\le L$; moreover $M_2\ge L^{c_0}$, and $M_2\le L^{1/2}\le L^{-c_0}\,2Q/e$ because
$Q/e\ge L^{3/4}$; and $2Q/e\le2L$ and $(M_2R_1)^{c}\le L$. For a natural number $m_2$ with $M_2<m_2\le M_2R_1$ we
have, in Proposition~\ref{prop:Ecount},
\begin{gather*}
r_1\le R_1^{k}P^{xc},\qquad\frac{L}{r_2^{1/2}}\le R_1^{k}P^{1-xc'/2},\qquad
\frac{L^2}{q}\le R_1^{2k}P^{2-kx},\\
\frac{L^2}{r_1r_2^{1/2}}\le\frac{R_1^{2k}}{e}\max\bigl\{P,\,P^{2-xc-xc'/2}\bigr\}.
\end{gather*}
When $M_2=P^{x}$ this is plain, since $L\le P/e$. When $M_2=L^{1/c}R_1^{-2}<P^{x}$ the first bound holds because
$m_2\le M_2R_1$, and for the others we note that $x\le1/c$ and $k\le2c$, so that
\begin{gather*}
\frac{L}{M_2^{c'/2}}\le R_1^{k}L^{1-c'/(2c)}\le R_1^kP^{1-xc'/2},
\qquad\frac{L^2}{M_2^{k}}=R_1^{2k}L^{2-k/c}\le R_1^{2k}P^{2-kx},\\
\frac{L^2}{M_2^{c+c'/2}}\le R_1^{2k}L\le\frac{R_1^{2k}P}{e} .
\end{gather*}
As $H'\le D^{k}H/e$ and $L\le P/e$, and as $H=P^{1-k\phi}$, Proposition~\ref{prop:Ecount} now shows that
$\mathscr{N}(m_2)+H'^2\ll P^{\nu+\varepsilon}R_1^{2k}D^{2k}e^{-2}$. Since $\mu_{2j}\le2j$ and $M_2\le P^{x}$,
Lemma~\ref{lem:Emod} gives
\[
\int_{\mathbb{T}}|\mathfrak{G}_m(\alpha)|^2\,|f(\alpha;2Q/e,R_1)|^{2j}\,\mathrm{d}\alpha\ll
P^{\nu+2\varepsilon}R_1^{2k+2j}D^{2k}\,P^{x(2j-\mu_{2j})}\,Q^{\mu_{2j}}\,e^{-2-\mu_{2j}},
\]
uniformly in $m$. Consequently
\[
\int_{\mathbb{T}}|K|^2\tilde f^{\,2j}\,\mathrm{d}\alpha\ll(\log P)^{2j}N_0\ll
P^{W+4\varepsilon}D^{2k}\,e^{-2-\mu_{2j}} .
\]

\emph{The sums over $d$, $\pi$ and $e$.} By \eqref{eq:Ehoelder} and the bounds for the two integrals,
\[
T_t(d,\pi,e)\ll P^{Y+5\varepsilon}D^{2k}\,e^{-\kappa},\qquad
\kappa:=\tfrac t2\,(2+\mu_{2j})+\bigl(1-\tfrac t2\bigr)\mu_v\ge t+\tfrac{tj}2+\tfrac{a-tj}{2}=\frac u2 ,
\]
because $\mu_{2j}\ge j$ and $\mu_v\ge v/2$. Hence $e^{u/2-1}\,T_t(d,\pi,e)\ll P^{Y+5\varepsilon}D^{2k}e^{-1}$. As
$d^{\,2t-u/2}\le1$, the sum over $e\le Q$, over the primes $\pi\le R$ and over $d\le D$ gives
\eqref{eq:Erealclaim} with $C=2k+1$.
\end{proof}

\emph{The schemes.} Each scheme of \S\ref{ss:Ctables} bounds the least permissible exponent for the moment of an
order $u>4$ in terms of the least permissible exponents for other orders. To the four kinds of steps (a)--(d) listed
there we add a fifth:
\begin{enumerate}
\item[(e)] Theorem~\ref{thm:Ereal}, with parameters $t$, $j$, $\phi$ and $x$; that is, the first differencing
step~(a), followed by the count of \S\ref{ss:Ecount} in place of the steps (b)--(d).
\end{enumerate}
The number \eqref{eq:Ereal} is a nondecreasing function of $\mu_a$, $\mu_{2j}$ and $\mu_v$, and these enter it with
the coefficients $1-\phi$ in the first number, and $\frac t2(1-\phi-x)$ and $(1-\frac t2)(1-\phi)$ in the second,
which add up to at most~$1$. So the argument of \S\ref{ss:Ctables}, by which certified bounds at the vertices of a
table show that the table consists of permissible exponents, applies to the schemes with the steps (a)--(e) without
change. The iteration is also that of \S\ref{ss:Ctables}, with the new scheme among those that are tried.

The certificates of the tables below are supplied with the program, in one file for each $k$, together with a
checker; the files are
\begin{gather*}
\texttt{k17\_certificates.json},\quad\texttt{k18\_certificates.json},\quad\dots\\
\text{and}\qquad\texttt{check\_table\_certificates.py}.
\end{gather*}
The checker is that of \S\ref{ss:Ctables}, extended by the bound
\eqref{eq:Ereal}; like that one, it works in exact rational arithmetic and uses neither the program nor linear
programming. In each file the values of the table at the points of the grid are the computed values, raised by
$2\cdot10^{-5}$ and rounded up to multiples of $10^{-10}$. Certificates are given for the vertices of the lower convex
hull of the computed values; where necessary, the values at the other points were raised to the chords between
certified points, so that no deficit in the sense of \S\ref{ss:Ctables} remains. In none of the files does a scheme
use the table at an order beyond the largest certified one; so the certificates do not depend on the values from
which the iteration starts. The numbers $\lambda_s$ in the tables below are the values
at $u=2s$, rounded up to multiples of $10^{-7}$.

\emph{The tables for $k=17$ and $k=18$.} Tables~\ref{tab:E17} and~\ref{tab:E18} list exponents $\lambda_s$ for $3\le s\le33$ and $3\le s\le36$, respectively, that improve on those of \cite{VW2000}. They come
from the fixed points over the real orders $u\in[0,66]$ and $u\in[0,72]$, with step $\frac14$, that start from the tables of \cite{VW2000}.
There are $174$ and $190$ certificates, and each certified bound is smaller than the value at its vertex by at least $7.3\cdot10^{-7}$.
Step~(e) is used in $27$ and $34$ of them, namely at all the vertices with $11.75\le u\le20$ for $k=17$ and $11.5\le u\le22$ for $k=18$; there $t=1$ and $x=2\mathfrak{e}_k/k$, as in
Theorem~\ref{thm:Estep}, and $2j$ lies between $8$ and $16$ for $k=17$, and between $8$ and $18$ for $k=18$.

\begin{table}[ht]
\caption{Permissible exponents for $k=17$.}\label{tab:E17}
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & difference & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$,
new & difference\\
\midrule
3 & 3.0061404 & 3.0056720 & 0.0004684 & 19 & 24.6403737 & 24.6192061 & 0.0211676\\
4 & 4.0554335 & 4.0540282 & 0.0014053 & 20 & 26.2860071 & 26.2650157 & 0.0209914\\
5 & 5.1619828 & 5.1591018 & 0.0028810 & 21 & 27.9604002 & 27.9396575 & 0.0207427\\
6 & 6.3136071 & 6.3067712 & 0.0068359 & 22 & 29.6620874 & 29.6416941 & 0.0203933\\
7 & 7.5040992 & 7.4909723 & 0.0131269 & 23 & 31.3896134 & 31.3696485 & 0.0199649\\
8 & 8.7323022 & 8.7146509 & 0.0176513 & 24 & 33.1414245 & 33.1219790 & 0.0194455\\
9 & 10.0004288 & 9.9786035 & 0.0218253 & 25 & 34.9159903 & 34.8971342 & 0.0188561\\
10 & 11.3043577 & 11.2834338 & 0.0209239 & 26 & 36.7117441 & 36.6935474 & 0.0181967\\
11 & 12.6459140 & 12.6252381 & 0.0206759 & 27 & 38.5271601 & 38.5096739 & 0.0174862\\
12 & 14.0233197 & 14.0026894 & 0.0206303 & 28 & 40.3607211 & 40.3439972 & 0.0167239\\
13 & 15.4369512 & 15.4162283 & 0.0207229 & 29 & 42.2109803 & 42.1950520 & 0.0159283\\
14 & 16.8860867 & 16.8652049 & 0.0208818 & 30 & 44.0765377 & 44.0614275 & 0.0151102\\
15 & 18.3702735 & 18.3492096 & 0.0210639 & 31 & 45.9560566 & 45.9417774 & 0.0142792\\
16 & 19.8886761 & 19.8675076 & 0.0211685 & 32 & 47.8482757 & 47.8348316 & 0.0134441\\
17 & 21.4405373 & 21.4192844 & 0.0212529 & 33 & 49.7520144 & 49.7406073 & 0.0114071\\
18 & 23.0247863 & 23.0035473 & 0.0212390 &  & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Permissible exponents for $k=18$.}\label{tab:E18}
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & difference & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$,
new & difference\\
\midrule
3 & 3.0050870 & 3.0046016 & 0.0004854 & 20 & 25.9186447 & 25.8846255 & 0.0340192\\
4 & 4.0484489 & 4.0463155 & 0.0021334 & 21 & 27.5596769 & 27.5267486 & 0.0329283\\
5 & 5.1469671 & 5.1431181 & 0.0038490 & 22 & 29.2280189 & 29.1962186 & 0.0318003\\
6 & 6.2893077 & 6.2775038 & 0.0118039 & 23 & 30.9224199 & 30.8917851 & 0.0306348\\
7 & 7.4676627 & 7.4459163 & 0.0217464 & 24 & 32.6415685 & 32.6121341 & 0.0294344\\
8 & 8.6816032 & 8.6509165 & 0.0306867 & 25 & 34.3841221 & 34.3559167 & 0.0282054\\
9 & 9.9332381 & 9.8935527 & 0.0396854 & 26 & 36.1487034 & 36.1217521 & 0.0269513\\
10 & 11.2185989 & 11.1746134 & 0.0439855 & 27 & 37.9339369 & 37.9082570 & 0.0256799\\
11 & 12.5388988 & 12.4944163 & 0.0444825 & 28 & 39.7384452 & 39.7140455 & 0.0243997\\
12 & 13.8936352 & 13.8515335 & 0.0421017 & 29 & 41.5608774 & 41.5377555 & 0.0231219\\
13 & 15.2823305 & 15.2414192 & 0.0409113 & 30 & 43.3999089 & 43.3780599 & 0.0218490\\
14 & 16.7049932 & 16.6650264 & 0.0399668 & 31 & 45.2542644 & 45.2336739 & 0.0205905\\
15 & 18.1609021 & 18.1219192 & 0.0389829 & 32 & 47.1227175 & 47.1033632 & 0.0193543\\
16 & 19.6497248 & 19.6116707 & 0.0380541 & 33 & 49.0040975 & 48.9859505 & 0.0181470\\
17 & 21.1706906 & 21.1336190 & 0.0370716 & 34 & 50.8972954 & 50.8803218 & 0.0169736\\
18 & 22.7231221 & 22.6870290 & 0.0360931 & 35 & 52.8012695 & 52.7854300 & 0.0158395\\
19 & 24.3060925 & 24.2710244 & 0.0350681 & 36 & 54.7150443 & 54.7013265 & 0.0137178\\
\bottomrule
\end{tabular}
\end{table}

\emph{Tables for $k\ge21$.} The tables of \cite{VW2000} end at $k=20$. For $k=21$, $22$ and $23$ we have run the same iteration,
with step $\frac12$, starting from the exponents $u-k+k\,\mathfrak{d}_{\mathrm E}(u)$ of Theorem~\ref{thm:Eexp}
(and, for $k=22$, from the short table for the exponent $22$ in \cite[\S23]{VW2000}). In
step~(d) the cases of \cite[Theorem~3.4]{VW2000} whose conditions involve the numbers $\delta_r$ of
\cite[\S23]{VW2000} are not used, because these numbers are not available for $k\ge21$. The results are in
Tables~\ref{tab:Ebig1} and~\ref{tab:Ebig2}, for $3\le s\le S_k$ with $S_k=43$, $45$ and $47$. In the order of these $k$, there are $131$, $136$ and $145$ certificates, and each
certified bound is smaller than the value at its vertex by at least $5.5\cdot10^{-7}$. Step~(e) is used in $25$, $28$ and $30$ of them, namely
at all the vertices with $12\le u\le25.5$, $12\le u\le27.5$ and $12\le u\le28$, always with $t=1$ and $x=2\mathfrak{e}_k/k$, and with $2j$ between $8$ and $24$.

\begin{table}[ht]
\caption{Permissible exponents $\lambda_s$ for $k=21$ and $k=22$.}\label{tab:Ebig1}
\small
\begin{tabular}{@{}rcc@{\qquad\quad}rcc@{}}
\toprule
$s$ & $k=21$ & $k=22$ & $s$ & $k=21$ & $k=22$\\
\midrule
3 & 3.0026798 & 3.0021572 & 25 & 33.0012090 & 32.6080561\\
4 & 4.0319104 & 4.0278817 & 26 & 34.6788395 & 34.2595419\\
5 & 5.1089625 & 5.0985529 & 27 & 36.3784300 & 35.9329776\\
6 & 6.2219996 & 6.2033567 & 28 & 38.0990206 & 37.6275270\\
7 & 7.3622937 & 7.3335972 & 29 & 39.8396250 & 39.3423223\\
8 & 8.5326490 & 8.4919979 & 30 & 41.5992420 & 41.0764731\\
9 & 9.7340059 & 9.6795504 & 31 & 43.3768627 & 42.8290722\\
10 & 10.9672687 & 10.8972149 & 32 & 45.1714802 & 44.5992048\\
11 & 12.2330165 & 12.1456618 & 33 & 46.9820955 & 46.3859541\\
12 & 13.5315757 & 13.4253315 & 34 & 48.8077259 & 48.1884084\\
13 & 14.8628180 & 14.7364377 & 35 & 50.6474109 & 50.0056668\\
14 & 16.2217005 & 16.0792586 & 36 & 52.5002174 & 51.8368450\\
15 & 17.6094819 & 17.4492472 & 37 & 54.3652441 & 53.6810803\\
16 & 19.0260090 & 18.8465656 & 38 & 56.2416251 & 55.5375351\\
17 & 20.4709981 & 20.2711769 & 39 & 58.1285328 & 57.4054003\\
18 & 21.9441505 & 21.7228495 & 40 & 60.0251797 & 59.2838989\\
19 & 23.4450537 & 23.2012833 & 41 & 61.9308198 & 61.1722868\\
20 & 24.9732395 & 24.7061024 & 42 & 63.8447492 & 63.0698554\\
21 & 26.5281415 & 26.2368627 & 43 & 65.7671118 & 64.9759322\\
22 & 28.1091316 & 27.7930502 & 44 &  & 66.8898807\\
23 & 29.7154961 & 29.3740832 & 45 &  & 68.8118724\\
24 & 31.3464673 & 30.9793194 &  &  & \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Permissible exponents $\lambda_s$ for $k=23$.}\label{tab:Ebig2}
\small
\begin{tabular}{@{}rc@{\qquad\quad}rc@{}}
\toprule
$s$ & $k=23$ & $s$ & $k=23$\\
\midrule
3 & 3.0018088 & 26 & 33.8889685\\
4 & 4.0251859 & 27 & 35.5363467\\
5 & 5.0910537 & 28 & 37.2048484\\
6 & 6.1921567 & 29 & 38.8937166\\
7 & 7.3171022 & 30 & 40.6021661\\
8 & 8.4687374 & 31 & 42.3293890\\
9 & 9.6479487 & 32 & 44.0745623\\
10 & 10.8556554 & 33 & 45.8368525\\
11 & 12.0925185 & 34 & 47.6154231\\
12 & 13.3590000 & 35 & 49.4094388\\
13 & 14.6553625 & 36 & 51.2180719\\
14 & 15.9816473 & 37 & 53.0405062\\
15 & 17.3338633 & 38 & 54.8759419\\
16 & 18.7122120 & 39 & 56.7235993\\
17 & 20.1167745 & 40 & 58.5827215\\
18 & 21.5473519 & 41 & 60.4525777\\
19 & 23.0037368 & 42 & 62.3324648\\
20 & 24.4856296 & 43 & 64.2217095\\
21 & 25.9926896 & 44 & 66.1196688\\
22 & 27.5244997 & 45 & 68.0257317\\
23 & 29.0805912 & 46 & 69.9393186\\
24 & 30.6604315 & 47 & 71.8606300\\
25 & 32.2634361 &  & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:Etables}
Let $k$ be one of the numbers $17$, $18$, $21$, $22$ and $23$. Let $\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2$, and for $s\ge3$ let
$\lambda_s$ be the following numbers. For $k=17$ and $k=18$: those of Tables~\textup{\ref{tab:E17}} and~\textup{\ref{tab:E18}} when $3\le s\le S_k'$, where $S_{17}'=33$ and $S_{18}'=36$; those of \cite{VW2000}
when $S_k'+2\le s\le S_k$, where $S_{17}=50$ and $S_{18}=54$; and $\lambda_s:=\frac12(\lambda_{s-1}+\lambda_{s+1})$ for $s=S_k'+1$. For
$k\ge21$: those of Tables~\textup{\ref{tab:Ebig1}} and~\textup{\ref{tab:Ebig2}}, for $3\le s\le S_k$. These numbers are permissible exponents, they satisfy
\textup{(V1)--(V3)} with $S=S_k$, and Theorem~\textup{\ref{thm:Arec}} applies in its second case with the numbers
$T_k$, $n$, $c_n$ and $\mathcal{Y}$ of Table~\textup{\ref{tab:Eres}}. Consequently
\[
G(17)\le94,\qquad G(18)\le100,\qquad G(21)\le119,\qquad G(22)\le126,\qquad G(23)\le132 .
\]
Moreover, for these $k$ the conclusions of Theorem~\textup{\ref{thm:almostexplicit}} hold for every integer
$\ell\ge\ell(k)$, with the numbers $\ell(k)$ of Table~\textup{\ref{tab:Eres}}, and those of
Theorem~\textup{\ref{thm:mvexplicit}} for every real number $s_1>\mathcal{Y}$. In particular
\[
G^+(17)\le47,\qquad G^+(18)\le50,\qquad G^+(21)\le60,\qquad G^+(22)\le63,\qquad G^+(23)\le66 .
\]
\end{proposition}
\begin{proof}
The numbers of the tables are permissible exponents, by the certification described above. For $k=17$ and $k=18$ the number
$\lambda_s$ with $s=S_k'+1$ is a permissible exponent by Cauchy's inequality; it is smaller than the entry of
\cite{VW2000} by $0.0010085$ and $0.0028339$, respectively, and with that entry the sequence would not be convex. As $T_k>40$,
Lemma~\ref{lem:Ctables} applies. Part~19 of the program (\S\ref{ss:Everif}) verifies \textup{(V1)--(V3)},
\textup{(R1)}, \textup{(R3)} and the inequality $\mathcal{Y}\ge4.19\,k$ in exact rational arithmetic, and it
constructs the points $c_j$ as for Proposition~\ref{prop:Arecsmall}, so that \textup{(R2)} holds. Finally
$2\ell(k)>\mathcal{Y}$, and none of these $k$ is a power of~$2$.
\end{proof}

\begin{table}[ht]
\caption{The bounds $G(k)\le\lfloor\mathcal{Y}\rfloor+1$ and $G^+(k)\le\ell(k)$ of Proposition~\ref{prop:Etables}, with
the length $S_k$ of the table, the number $T_k$ of \S\ref{ss:Apot}, the number $n$ of steps and the end point $c_n$ of
the sequence that is used. The columns headed `before' contain the bounds of Proposition~\ref{prop:Arecsmall} for
$k\le20$ and of Proposition~\ref{prop:Enum} for $k\ge21$.}\label{tab:Eres}
\begin{tabular}{@{}rrcrccrrrr@{}}
\toprule
$k$ & $S_k$ & $T_k$ & $n$ & $c_n$ & $\mathcal{Y}$ & $G(k)\le$ & before & $\ell(k)$ & before\\
\midrule
17 & 50 & 140.96 & 12 & 0.0951 & 93.8168 & 94 & 95 & 47 & 48\\
18 & 54 & 149.50 & 13 & 0.0953 & 99.9794 & 100 & 101 & 50 & 51\\
21 & 43 & 176.73 & 16 & 0.0947 & 118.9193 & 119 & 122 & 60 & 61\\
22 & 45 & 185.18 & 17 & 0.0946 & 125.1320 & 126 & 128 & 63 & 64\\
23 & 47 & 194.56 & 18 & 0.0944 & 131.5062 & 132 & 134 & 66 & 67\\
\bottomrule
\end{tabular}
\end{table}

\emph{Remarks.} (1) \emph{The share of step~\textup{(e)}.} For $k=17$, $18$ and $21$ we have run the iteration a
second time without step~(e): three sweeps of the grid for $k=17$, two for $k=18$, and six for $k=21$. These runs are
not certified. In place of the numbers $93.817$, $99.979$ and $118.919$ of Table~\ref{tab:Eres} they give
$\mathcal{Y}=93.888$, $100.139$ and $119.090$, respectively. So the bound $G(17)\le94$ does not depend on step~(e): it
is obtained with the schemes of \S\ref{ss:Ctables} alone, and step~(e) lowers $\mathcal{Y}$ by a further $0.07$. The
bounds $G(18)\le100$ and $G(21)\le119$ do depend on step~(e): without it these computations give $101$ and $120$.
The bounds for $G^+(17)$ and $G^+(21)$ are the same without step~(e), and that for $G^+(18)$ is $51$.

(2) \emph{The other exponents $k\le20$.} For $k=14$ a first sweep of the iteration with step~(e) gives
$\mathcal{Y}=75.130$. For $k=17$ and $k=18$ the later sweeps lowered the exponents $\lambda_s$ near the decisive $s$
by less than $0.002$, which changes $\mathcal{Y}$ by about $0.02$; so the bound $G(14)\le76$ is not improved. For
$k=15$, $16$, $19$ and $20$ the number $\mathcal{Y}^{\mathrm{VW}}(k)$ of Table~\ref{tab:Arecsmall} exceeds an integer
by more than $0.5$, whereas the iteration lowered $\mathcal{Y}$ by $0.22$ for $k=17$ and by $0.31$ for $k=18$; we
have not run it for these $k$.

(3) \emph{Larger $k$.} For $k=21$, $k=22$ and $k=23$ the bounds for $G(k)$ in Table~\ref{tab:Eres} are smaller by $3$, $2$ and $2$, respectively, than those of
Proposition~\ref{prop:Enum}. The table of \cite{VW2000} has the same effect for $k=20$:
Proposition~\ref{prop:Arecsmall} gives $G(20)\le113$, where the first case of Theorem~\ref{thm:Arec} would give
$116$. Tables for further $k$ can be computed in the same manner; for each of these $k$ a run took
less than an hour on one processor core. A finer grid, and the cases of \cite[Theorem~3.4]{VW2000} that were left out, for which
the numbers $\delta_r$ would have to be computed first, may lower the exponents further.

\subsection{Numerical verification}\label{ss:Everif}
Parts~17, 18 and~19 of the program concern this appendix. Part~17 is run by
\texttt{python3 verify\_explicit\_waring.py --appendix-e} and takes about half a minute. It uses decimal arithmetic with
$50$ digits for the constants, and exact integer and rational arithmetic otherwise.

(a) It computes $t_k^\circ/k=\frac65\log\frac83=1.176995\ldots$ and $\mathfrak{c}=0.016152076\ldots$ for even $k$,
and, with the interval for $C_0^\star$ of Part~14, the numbers $2+\log\frac{341}{41}-\mathfrak{c}=4.102158\ldots$
and $C_0^\star-\mathfrak{c}=6.203475\ldots$ of \S\ref{ss:Eresults}. It checks that the two definitions in
\eqref{eq:EdE} agree at $t_k^\circ$, for several even and odd $k$, and it confirms the identities for
$\mathfrak{e}_k$ that are used in the proof of Theorem~\ref{thm:Estep}, for $4\le k\le2000$.

(b) It checks the numerical inequalities of the proofs: those of Lemma~\ref{lem:Eck}, together with the values of
$k(\mathfrak{c}-\mathfrak{c}_k)$ for a list of odd $k$, which lie between $0.0468$ and $0.0570$; the inequalities
$1-\frac{43}{157}+\log\frac{157}{43}-\mathfrak{c}>2$, $\Psi(\frac{13}{60})-\frac{60}{47}-\mathfrak{c}<2$ and
$\Psi(\frac{13}{120})-\mathfrak{c}>4.09$ of \S\ref{ss:Elarge}; the inequalities
$\frac{41}{382}<\frac{43}{400}<\frac{13}{120}$; and those for $k=6$ in the proof of Theorem~\ref{thm:Eexp}. It
verifies the bound $\kappa_k(w)<8.8803$ of Lemma~\ref{lem:Eck}(ii) for $k\ge5000$, computes the numbers
$\kappa_k^{\mathrm E}$ of \S\ref{ss:Eexp} for $6\le k\le5000$, and checks the constants of the proof of
Theorem~\ref{thm:Elarge}, for $\kappa=\kappa_{5000}^{\mathrm E}$ and $\kappa=8.8803$, and those of the proof of
Theorem~\ref{thm:Eall}(iii) for $k\ge5000$.

(c) It computes the number $4/(1-2\delta)=8.887458\ldots$ of the second remark in \S\ref{ss:Eresults}, where
$\delta$ is the solution of the equation $\delta+\log\delta=-1-\mathfrak{c}$, and it evaluates the example that
follows Theorem~\ref{thm:Egeneral} in exact arithmetic.

(d) The remaining checks are safeguards, which the proofs do not use. The program iterates the sequence
$(\delta_s^*)$ of the proof of Theorem~\ref{thm:Eexp} for $6\le k\le60$ and for $k=100$, $101$, $1000$ and $1001$,
as far as $s=3k$, and checks that $\mathfrak{T}(\delta_s^*)\ge2s+\frac1{3k}$ throughout, and that
$\mathfrak{T}((1-v)\delta_s^*+v\delta_{s+1}^*)\ge2s+2v$ for $v=\frac14$, $\frac12$ and $\frac34$. It verifies the
inequality of Lemma~\ref{lem:Etwo} by enumeration in $1440$ cases, with $k\in\{4,5,6\}$,
$p^l\in\{7,49,343,11,121\}$, $D\in\{1,3\}$, eight pairs $(h,h')$ and six pairs $(n,n')$; in $90$ of them $h=h'$ and
$n=n'$, and the largest ratio of the two sides is $\frac{88}{94}$, attained in such a case. Finally it verifies
both parts of Lemma~\ref{lem:Ecurve} by enumeration for twelve pairs $(k,p^i)$ with $k\le10$ and $p^i\le49$, and it
confirms in examples that the number of elements of $\mathscr{T}(p^i)$ depends on $h'/h$ and $n'/n$ only, as
\eqref{eq:Esys} asserts.

Part~18 is run by \texttt{python3 verify\_explicit\_waring.py --appendix-e-rec}. It constructs the sequences of
\S\ref{ss:Erec} for $6\le k\le5000$ with the functions of Part~14, starting just below $\tau_k^{\mathrm E}$, the points
being kept below $\frac{43}{400}$, and
verifies the hypotheses of Proposition~\ref{prop:Erec}: condition \textup{(R2)} holds by construction, as in
\S\ref{ss:Averif}, and \textup{(R3)} and the bound for $k\,\Psi(c_n)+2n$ are verified a second time in decimal
arithmetic with $40$ digits. The numbers $\mathcal{Y}^{\mathrm E}(k)$ are exact fractions, formed with a lower bound
for $\mathfrak{c}_k$. Parts~(ii) and~(iii) of Proposition~\ref{prop:Enum} and the two inequalities for $k=5000$ in
the proof of Theorem~\ref{thm:Eall} are decided in exact rational arithmetic; the comparison in part~(iii) uses the
table of Proposition~\ref{prop:Arec}, which Part~14 computes. The construction takes about half an hour, and the
comparison as long again when Part~18 is run alone. The option \texttt{--list-appendix-e} prints $n$, $c_n$,
$\mathcal{Y}^{\mathrm E}(k)$, $G^{\mathrm E}(k)$ and $\ell^{\mathrm E}(k)$ for all $6\le k\le5000$. Part~18 also
computes the numbers $E^{\mathrm E}(k)$ of the proof of Theorem~\ref{thm:Eall}(iii) for $37\le k\le5000$, from the
list of \S\ref{ss:Afrac} in the file \texttt{verify\_list\_appendix.log}, compares that list with the function that
computes $B^\natural(k)$ and $\Theta^\natural(k)$ for $k=37$, $500$, $2000$ and $5000$, and decides the inequalities
of that proof in exact rational arithmetic.

Part~19 is run by \texttt{python3 verify\_explicit\_waring.py --appendix-e-tables} and takes a few seconds. It
takes the numbers of the tables of \S\ref{ss:Etables} as given, forms the sequences of
Proposition~\ref{prop:Etables} as lower convex hulls, in exact rational arithmetic, and checks that the tables are
convex apart from the entries of \cite{VW2000} that are replaced in that proposition. It then
verifies \textup{(V1)--(V3)} and $T_k>40$ and evaluates Theorem~\ref{thm:Arec} in its second case, as Part~14 does
for the tables of \cite{VW2000}. If the certificate files are in the folder of the program, it also checks that the
numbers of the tables agree with the entries certified there. The permissibility of the numbers in the tables rests on
the certificates; these
are verified by \texttt{python3 check\_table\_certificates.py} followed by the names of the files, which takes
a few seconds. For each file the checker reports the number of certificates, the smallest margin, the
largest order at which a scheme uses the table, and the largest deficit, and it compares the values beyond the
certified range with the chords of the table of \cite{VW2000} for $k\le20$, and for $k\ge21$ with the exponents of
Theorem~\ref{thm:Eexp}, the latter in decimal arithmetic with $60$ digits.

\clearpage
\section{The limit constant}\label{s:appLim}
\emph{Final results.} With the constant $C_0^{\mathrm P}$ of \S\ref{s:appP} and the number $\mathfrak{c}^{\mathrm Q}$
of \S\ref{s:appQ}, Theorem~\ref{thm:Qmain}(ii) gives
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}=6.19750\ldots,
\]
with $6.1975090<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}<6.1975095$, and
$G^+(k)\le\frac12(C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+o(1))\,k$ as $k$ tends to infinity through the integers
that are not powers of $2$. In \S\ref{ss:Duniform} these steps are made explicit for $k\ge5000$, and with
Theorem~\ref{thm:Eall}(i) for smaller $k$ this gives
\[
G(k)<6.1976\,k\qquad(k\in\mathbb{N})
\]
(Theorem~\ref{thm:Duniform}). For the individual $k\le5000$ the bounds of Appendices~\ref{s:appE}
and~\ref{s:appSmall} are smaller. The admissible exponents that belong to the constant
$C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}$ are tabulated, in the limit $k\to\infty$, in the last column of
Tables~\ref{tab:B1} and~\ref{tab:B2} (\S\ref{s:appB}). The differencing step in the form of Theorem~\ref{thm:Qmain}(i)
also enlarges the exponent of Weyl type, and this improves the bounds for small fractional parts
(Theorem~\ref{thm:Dfrac}): for every real $\alpha$ there are infinitely many natural numbers $n$ with
$\|\alpha n^k\|<n^{-1/(8.8718\,k)}$ when $k\ge5000$, and
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.6330\,k)}\qquad(k\ge37)
\]
for all sufficiently large $N$. When $k$ is large, the numbers $8.8718$ and $10.6330$ may be replaced by any numbers
larger than $\kappa^{\mathrm Q}=8.870890\ldots$ and $10.632954\ldots$, respectively, where the second is the number
$C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+\frac12\kappa^{\mathrm Q}$.

In this appendix the limit constant of Theorem~\ref{thm:Elarge} is lowered in six steps. In
\S\S\ref{s:appF}--\ref{s:appP} the estimates that enter the limit function are refined further, after \cite{Dav2026b}
and the research note that is cited in \S\ref{s:appH}: by exponent pairs along the line of frequencies
(\S\ref{s:appF}), by keeping the frequency of the Fej\'er kernel as a second variable of summation (\S\ref{s:appH}),
by a differencing step in both variables, for which the sums are estimated at the folds of the phase
(\S\ref{s:appI}), by keeping the sum over the shifts of a differencing step with its signs near $U=2$
(\S\ref{s:appN}), and by a last differencing step in both variables after that signed shift (\S\ref{s:appP}). In
these five sections the sums are restricted to one residue class modulo the prime factors of $m$, the losses are
powers of $m$, and the results concern the limit $k\to\infty$; in \S\ref{ss:Duniform} the losses are made
explicit for $k\ge5000$, which gives a bound for $G(k)/k$ that holds for every $k$, and \S\ref{ss:Dfrac} applies the
new exponents to small fractional parts of $\alpha n^k$; but we have not combined the new
estimates with the recursion of \S\ref{ss:Arec}. In \S\ref{s:appQ} the range of the
second moduli in the differencing step of Appendix~\ref{s:appE} is extended, for moduli whose prime factors are all
large; there, too, the losses are powers of $m$, and the result concerns the limit. The successive values of the
limit constant are $6.202587\ldots$, $6.201726\ldots$, $6.200542\ldots$, $6.199682\ldots$, $6.19852\ldots$ and
$6.19750\ldots$ (Theorems~\ref{thm:Flimit}, \ref{thm:Hlimit}, \ref{thm:Ilimit}, \ref{thm:Nlimit}, \ref{thm:Plimit}
and~\ref{thm:Qmain}). The first five of these theorems are proved together in \S\ref{ss:Dlimit}, from the estimates of
their sections. The numerical values are verified as described in \S\ref{ss:Limprog}.

\subsection{Exponent pairs along the line of frequencies}\label{s:appF}
In the proof of Lemma~\ref{lem:Acancel} the sum along the line of frequencies is estimated by
Lemma~\ref{lem:Aseries}, that is, by one or two differencing steps followed by completion; these are the exponent
pairs $(\frac16,\frac23)$ and $(\frac1{14},\frac{11}{14})$. The pairs of Proposition~\ref{prop:Apairs}, in which the
process $B$ occurs, require a phase that has a type in the sense of the proof of that proposition. Along the line this
fails when the two members of a pair $(n,n')$ lie in different residue classes modulo a core prime $p$: then the
phase at $p$ is the difference of two different dual phases (the case $\rho=0$ in the proof of
Lemma~\ref{lem:Acancel}). As Davidson does in \cite[\S7]{Dav2026b}, we restrict the sums to one residue class modulo
the prime factors of $m$. Then the two members of each pair lie in the same class, the phase along the line arises
from a single dual phase by a differencing step, and it has a type, so that the induction in the proof of
Proposition~\ref{prop:Apairs} applies to it (Lemma~\ref{lem:Fline}). The restriction costs a power of $m$, and so do
the primes along the line whose exponents are small. A power of $m$ is $X^{O(\vartheta)}$, and in the limit
$k\to\infty$ the steps of the potential on which the constant depends have bounded length $\theta$, so that
$\vartheta=\theta/k$ tends to $0$ and these losses disappear. In this section we carry this out for the limit, with
the pairs of all the words of $\mathcal{W}$; the outcome is Theorem~\ref{thm:Flimit}.

\subsubsection{The result}\label{ss:Fresult}
For an integer $D\ge3$, a word $w\in\mathcal{W}$ and a real number $t$ put $P_w:=1-\lambda_w$, $T:=D(D+1)t$ and
\begin{equation}\label{eq:Fphi}
\begin{gathered}
\phi_D^w(t):=\frac{(D+1)(D+1-P_w-\kappa_w-T)}{D+1-2P_w},\\
\theta_D^w(t):=\min\Bigl\{\frac{(D+1)(D-1-T)}{D-2},\ (D+1)\Bigl(1-\frac T{2D-1}\Bigr),\ \phi_D^w(t)\Bigr\}.
\end{gathered}
\end{equation}
The words $A$ and $AA$, which do not belong to $\mathcal{W}$, have the pairs $(\frac16,\frac23)$ and
$(\frac1{14},\frac{11}{14})$; for them $\phi_D^w$ is the function $\phi_{D,1}$ and $\phi_{D,2}$ of \eqref{eq:Aphi},
respectively, and $\theta_D^w(t)$ is the right end point of the interval $\mathcal{Q}_{D,\iota}$ of
Lemma~\ref{lem:Achain} for $\vartheta=0$. With $p_D=1/(D(D+1))$, as in \S\ref{ss:Around}, let
$\theta^{\mathrm F}(t):=\theta^\star(t)$ for $\frac1{12}<t\le\frac{41}{191}$,
\[
\theta^{\mathrm F}(t):=\max\Bigl\{\theta^\star(t),\ \max_{w\in\mathcal{W}}\theta_D^w(t)\Bigr\}\qquad(p_{D+1}<t\le p_D,\
D\ge3),
\]
and
\[
\Lambda^{\mathrm F}:=\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^{\mathrm F}(t)},\qquad
C_0^{\mathrm F}:=2+\log\frac{341}{41}+2\Lambda^{\mathrm F}.
\]
Thus $\theta^{\mathrm F}\ge\theta^\star$ and $C_0^{\mathrm F}\le C_0^\star$.

\begin{theorem}\label{thm:Flimit}
One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm F}-\mathfrak{c},
\]
where $\mathfrak{c}=0.016152\ldots$ is the number of \eqref{eq:Ec}, and $G^+(k)\le\frac12\bigl(C_0^{\mathrm F}-\mathfrak{c}
+o(1)\bigr)k$ as $k$ tends to infinity through the integers that are not powers of $2$. Here
$C_0^{\mathrm F}=6.218739\ldots$ and $C_0^{\mathrm F}-\mathfrak{c}=6.202587\ldots$.
\end{theorem}

Compared with Theorem~\ref{thm:Elarge}, the constant decreases by $2(\Lambda^\star-\Lambda^{\mathrm F})=0.000887\ldots$,
from $6.203475\ldots$ to $6.202587\ldots$. On the band $(p_{D+1},p_D]$ the function $\theta^{\mathrm F}$ exceeds
$\theta^\star$ near the pieces $\phi_{D,\iota}$ of $\theta^\star$, which come from the cancellation in the count of the
pairs; there some of the functions $\phi_D^w$ lie above $\theta^\star$. Most of the gain comes from small $D$
(Table~\ref{tab:Fbands}). Fifteen
words of $\mathcal{W}$ occur, all of which begin with $A$. For large $D$ the word $ABAAABAAA$ is the relevant one: for
fixed $T$ the difference $\phi_D^w(t)-\phi_{D,1}(t)$ tends to $(P_w-\kappa_w)-\frac16=\frac7{1632}$ for this word as
$D\to\infty$, and the contribution of the band of $D$ is about $0.0043\,D^{-3}$.

\begin{table}[ht]
\caption{The contributions $2\delta_D$ to $C_0^\star-C_0^{\mathrm F}$, where $\delta_D$ is the integral of
$(1/\theta^\star(t)-1/\theta^{\mathrm F}(t))/t$ over the band $(p_{D+1},p_D]$, and the words $w$ whose functions
$\phi_D^w$ occur in $\theta^{\mathrm F}$ on that band. The last two lines are formed with the bands $D\le3000$; the other
bands contribute less than $2.3\cdot10^{-7}$ in all.}\label{tab:Fbands}
\small
\begin{tabular}{@{}rrp{0.66\textwidth}@{}}
\toprule
$D$ & $2\delta_D\cdot10^5$ & words\\
\midrule
$3$ & $22.479$ & \raggedright $AABAAABAAA$, $AABAABABAA$, $ABABAAA$, $ABABAAABAA$, $ABABAABAA$, $ABABAABAAA$,
$ABABABABAA$\tabularnewline
$4$ & $18.288$ & $ABABAABAAA$, $ABABABAA$, $ABABABABAA$\\
$5$ & $13.662$ & $ABABABAA$, $ABABABAAA$, $ABABABABAA$\\
$6$ & $9.907$ & $ABAABAAA$, $ABABABAAA$\\
$7$ & $7.179$ & $ABAABAAA$, $ABAABAABAA$, $ABABABAAA$\\
$8$ & $4.775$ & $ABAABAAA$, $ABAABAABAA$\\
$9$ & $3.084$ & $ABAABAABAA$\\
$10$ & $2.088$ & $ABAABAA$, $ABAABAABAA$\\
$11$--$14$ & $3.989$ & $ABAABAA$, $ABAABABAA$\\
$\ge15$ & $3.308$ & \raggedright $ABAABABAA$ ($D\le25$), $ABAABABAAA$ ($25\le D\le54$), $ABAAABAAA$
($54\le D\le3000$)\tabularnewline
\midrule
total & $88.759$ & \\
\bottomrule
\end{tabular}
\end{table}

In terms of the saving function, the function $\theta^{\mathrm F}$ is obtained as follows. For $D\ge3$, $w\in\mathcal{W}$
and $D-\frac12\le U\le D+1$ put $U_1:=U/(D+1)$ and $\eta_D^w(U):=P_w(2U_1-1)-\kappa_w$, which for the words $A$ and
$AA$ is the function $\eta_{D,1}$ and $\eta_{D,2}$ of \eqref{eq:Aeta}, respectively, and
\[
c_D^w(U):=\frac{\min\{1,\,2U_1,\,D-1-(D-2)U_1,\,D+1-U+\eta_D^w(U),\,(2D-1)(1-U_1)\}}{D(D+1)};
\]
these are the numbers (f$^{\mathrm F}$) of Definition~\ref{def:Dsaving} below for $\vartheta=0$. For
$p_{D+1}<t\le p_D$ the number $\theta^{\mathrm F}(t)$ is the largest $U$ at which $\varsigma^\star(U)$ or one of the
numbers $c_{D'}^w(U)$ is at least $t$. Indeed, one has $\theta^\star(t)\ge D$, as $\varsigma^\star(D)\ge p_D$; the
numbers $c_{D'}^w(U)$ with $D'>D$ are at most $p_{D'}<t$, and those with $D'<D$ are defined for $U\le D'+1\le D$
only; and for $D'=D$ the largest $U$ with $c_D^w(U)\ge t$ is $\theta_D^w(t)$, when this number is at least
$D-\frac12$, because $2U/(D+1)\ge1\ge T$ for $U\ge D-\frac12$.

\subsubsection{Sums along the line of frequencies}\label{ss:Fline}
For a word $w=w_1\cdots w_r\in\mathcal{W}$ and an index $j$ with $w_j=A$ let $\Pi_{0,j}$ be the product of the numbers
$\kappa_{w^{(l)}}/(1-\lambda_{w^{(l)}})$ over the indices $l$ with $1\le l<j$ and $w_l=B$, as in the proof of
Proposition~\ref{prop:Apairs}, and put
\[
c_w^{\mathrm F}:=\max_j\frac{3+a(w^{(j)})}{\Pi_{0,j}},
\]
the maximum being taken over the indices $j$ with $w_j=A$. If $w_1=A$, then $c_w^{\mathrm F}=1/\vartheta_w$, with
$\vartheta_w$ as in \eqref{eq:Acw}.

\begin{lemma}\label{lem:Fline}
Let $k\ge5$. There is a number $p_2(k)\ge3k$ such that the following holds for every word $w\in\mathcal{W}$ and every
integer $u$ with $2\le u\le k$. In the situation of \S\ref{s:exp}, let $0<\omega<1/k$, and suppose that every prime
factor of $m$ lies in $(p_2(k),X^\omega]$. Let $r>1$ be a divisor of $m^k$ with $\epsilon_p:=v_p(r)\ge2$ for every
prime $p\mid r$, put $M:=\operatorname{rad}(r)$, let $y$ be an integer, and for every prime $p\mid M$ let $\Psi_p$ be a
power series with coefficients in $\mathbb{Z}_p$ on the disk $y+p\mathbb{Z}_p$ that has type $1/u$ and order $11$, in
the sense of the proof of Proposition~\textup{\ref{prop:Apairs}} (with $1/u$ in place of the numbers $v_i$ there), and
whose coefficient of degree $1$ is a unit. Let $N$ be a real number with $m^{c_w^{\mathrm F}}\le N\le r$, and let
$\mathcal{J}$ be a set of consecutive integers that is contained in an interval of length $N$. Then, for every
$\varepsilon>0$,
\[
\sum_{\substack{n\in\mathcal{J}\\ n\equiv y\bmod M}}\ \prod_{p\mid M}e\Bigl(\frac{\Psi_p(n)}{p^{\epsilon_p}}\Bigr)\ll
N^{\lambda_w-\kappa_w}\,r^{\kappa_w}\,m^{1/2}\,X^{10\omega+\varepsilon},
\]
with an implied constant at most $c(k,\varepsilon)^J$.
\end{lemma}
\begin{proof}
Let $v_0:=1/u$, and let $v_1,\dots,v_r$ be formed from $v_0$ and $w$ by the rule that precedes \eqref{eq:Acw}:
$v_i:=v_{i-1}-1$ if $w_i=A$ and $v_i:=v_{i-1}/(v_{i-1}-1)$ if $w_i=B$. As $0<v_0<1$, and as the maps $x\mapsto x-1$
and $x\mapsto x/(x-1)$ take the set $(-\infty,0)\cup(0,1)$ into itself, none of the numbers $v_i$ is $0$ or $1$. We
choose $p_2(k)\ge\max\{3k,13\}$ so large that, for every $w\in\mathcal{W}$ and every $u$ with $2\le u\le k$, no prime
$p>p_2(k)$ divides the numerator or the denominator of one of the numbers $v_i$ and $v_i-1$; then, for $p>p_2(k)$ and
$l\le12$, the binomial coefficients $\binom{v_i}l$, $\binom{v_i-1}l$ and $\binom{1/(v_i-1)}l$ are $p$-adic integers.
In the proof of Proposition~\ref{prop:Apairs} the claim and the operations (O1)--(O4) use the numbers $v_i$ only
through these properties, together with $p>N$ for the order $N$, and the paragraph on the shift moduli uses the
inequality $\vartheta>\omega$, which holds as $m^k\ge q>X$. So all of this applies to the types formed here.

The sum in the lemma is the member of a system $\mathfrak{F}$ with modulus $r$, length $N$, the set $\mathcal{J}$, no
twist, an index set with the single element $c:=1$, the class $\kappa(c):=y$ and the power series
$\Phi_{p,c}:=\Psi_p$; it has type $v_0$ and order $11$. We take $r$ in place of the number $r_2$ of the paragraph on
regular systems. A system with a single member, indexed by $c=1$, satisfies the conditions (R1)--(R3), whatever the
numbers $s_i$ are; its multiplicity is $1$; and it is of the first kind exactly when its residues $\delta_p$ are
nonzero. The operations (O2), (O3) and (O4) take systems with a single member to systems with a single member, and,
by the computation in (O2), the systems that arise in a step $A$ have nonzero residues. We run the induction in the
proof of Proposition~\ref{prop:Apairs} for the word $w$, for systems with a single member, with the types $v_i$
formed here and the orders $N_i=11-a(w)+a(w^{(i)})$. As no word of $\mathcal{W}$ contains two consecutive letters $B$,
a system of level $i\ge1$ to which a step $B$ is applied arises from a step $A$, so that it is of the first kind; for
$i=0$ this follows from the hypothesis on the coefficients of degree $1$. With $X'=N=X^\ell$ the condition
\eqref{eq:Alength} for $i=0$ reads $\ell\,\Pi_{0,j}\ge(3+a(w^{(j)}))\vartheta$ for the indices $j$ with $w_j=A$, and it
follows from $N\ge m^{c_w^{\mathrm F}}$; moreover the exponent $\nu=\log r/\log N$ of $\mathfrak{F}$ is at least $1$.
So $\mathfrak{F}$ is a system of level $0$, and \eqref{eq:Aindpair} gives $|\mathfrak{F}|\ll
N^{1-g_0(\nu)}\,\Xi(\mathfrak{F})\,X^{10\omega+\varepsilon}$, since $w$ has length at most $10$. Here
$1-g_0(\nu)\le\lambda_w+\kappa_w(\nu-1)$, so that $N^{1-g_0(\nu)}\le N^{\lambda_w-\kappa_w}r^{\kappa_w}$, and
$\Xi(\mathfrak{F})\le M^{1/2}\le m^{1/2}$.
\end{proof}

\subsubsection{Counting the pairs within one residue class}\label{ss:Fcancel}
Recall that $m$ is squarefree (\S\ref{s:exp}).

\begin{lemma}\label{lem:Fcancel}
Let $3\le D\le k-2$, let $u$, $A$, $q_D$, $q_{D-1}$, $Y$, $\mathfrak{j}$ and $L$ be as in Lemma~\ref{lem:Acancel}, and
suppose that $(D+1)A\le X$ and $m\le X$, that $0<\omega<1/k$, and that every prime factor of $m$ lies in
$(p_2(k),X^\omega]$. Let $w\in\mathcal{W}$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll m^{\frac2{D(D+1)}}X^{1+\varepsilon}\biggl(\frac1X+\frac1{q_{D-1}}+\frac{q_{D-1}}{Y^{D-1}Xq_D^2}
+\frac1{Y^{D-1}q_D}+\frac1{Y^{2D-1}}+\frac{q_D}{Y^DX}\,\mathcal{E}^{\mathrm F}\biggr)^{\frac1{D(D+1)}},
\]
where
\[
\mathcal{E}^{\mathrm F}:=X^{\kappa_w+10\omega}m^{1/2}L^{-P_w}\mathfrak{j}^{\,1+2P_w}
+\mathfrak{j}^2m^{c_w^{\mathrm F}/2}L^{-1/2}+\frac{X\mathfrak{j}^2}{A^2}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{lem:Acancel} and describe the changes. In the proof of Lemma~\ref{lem:Amv} we split
the integers $n$ of the outer sum, which are prime to $m$, into their residue classes modulo $m$; as $m\mid A$, we have
$n+Ay\equiv n\pmod m$. There are at most $m$ classes, each of them is a set of pairwise equivalent integers, and each
has at most $3X/m$ elements, as $m\le X$. When H\"older's inequality \eqref{eq:Ahol} is applied to each class, with
$(3X/m)^{1-2/(D(D+1))}$ in place of $(2X)^{1-2/(D(D+1))}$, the argument there gives
\[
\mathcal{S}\ll m^{\frac2{D(D+1)}}X^{1+\varepsilon}\max_{\mathcal{V}}\bigl(\mathcal{M}/X^2\bigr)^{\frac1{D(D+1)}},
\]
where $\mathcal{V}$ runs over the classes and $\mathcal{M}$ is as there. We fix a class, of the integers $n\equiv
y_0\pmod m$ say, take it for $\mathcal{V}$ in the proof of Lemma~\ref{lem:Acancel}, and replace the indicator
$\mathbf 1_{\mathcal{X}}$ by the indicator of this class throughout. In the definition of $\Omega_p(\ell)$ the pairs
$(x,x')$ then run over residues with $x\equiv x'\equiv y_0\pmod p$, and in $T_\xi(\ell)$ the residues $x$ satisfy
$x\equiv y_0\pmod p$. The count of the pairs with $q_D\mid n-n'$, the treatment of the term $g=0$, the completion,
and \eqref{eq:Acancel3}, \eqref{eq:Acancel4} and \eqref{eq:Acancel8} remain valid, since the integers of a class have
the same residue modulo each prime $p\mid m$.

Let $p$ be a core prime for $g$ and $r$. As $n\equiv n'\pmod p$ for the pairs that are counted,
Lemma~\ref{lem:Aval} gives $p\mid n^u-n'^u$, and $p\mid q_D$, because $s_p>\rho_p+j_p\ge j_p$; hence $p\mid r$, that
is, $\rho_p\ge1$. On the disk $y_0+p\mathbb{Z}_p$ the polynomial $\Phi_\xi$ has type $u+1$ and every order, with the
constants $\bar a_p\beta'y_0^{u+1}$ and $y_0^{-1}$; we apply the claim in the proof of
Proposition~\ref{prop:Apairs} with $v=u+1$, $N=12$ and $e=\epsilon$, which is possible because $p>p_2(k)$ (its proof
uses only that $p>N$ and that the binomial coefficients of $v$, $v-1$ and $1/(v-1)$ of degree at most $N$ are $p$-adic
integers). As in the proof of Lemma~\ref{lem:Acancel}, $T_\xi(\ell)$ vanishes unless $p^\gamma\mid\ell$ and
$(u+1)\beta'y_0^u\equiv\ell'\pmod p$, and then the formula there holds with this $y_0$; and by the last assertion of
the claim the function $z\mapsto\Phi^*_{\xi,y_0}(\bar a_pz)$ is a power series with coefficients in $\mathbb{Z}_p$ on
the disk of the numbers $z\equiv(u+1)\beta'y_0^u\pmod p$, of type $(u+1)/u$ and order $12$, with the constants
$-u\bar a_p\beta'y_0^{u+1}$ and $1/((u+1)\beta'y_0^u)$. As $\rho\ge1$, we have $\ell'-\ell_0'\equiv\ell'\pmod p$, so
that $y_0'=y_0$, and \eqref{eq:Acancel6} holds with
\[
\Psi_\xi(z)=p^{-\rho}\bigl(\Phi^*_{\xi,y_0}(\bar a_pz)-\Phi^*_{\xi,y_0}(\bar a_p(z-\ell_0'))\bigr).
\]
By the computation in (O2), with the shift $\ell_0'$, whose valuation is $\rho\ge1$, in place of $hB_0$, and after
an expansion about another point of the disk, $\Psi_\xi$ is a power series with coefficients in $\mathbb{Z}_p$ on the
disk of $\ell'$ that has type $\frac{u+1}u-1=\frac1u$ and order $11$, and its coefficient of degree $1$ is a unit, as
$\frac{u+1}u\cdot\frac1u\not\equiv0\pmod p$.

In the paragraph on the sum along the line, the product of the factors $\Omega_p(\ell)$ over the core primes vanishes
unless $\ell'\equiv(u+1)\beta'y_0^u\pmod p$ for every core prime $p$, where $\ell'=\ell p^{-\gamma_p}$; as $\ell'$ is
$\ell_1p^{-\gamma_p}$ plus a unit multiple of $n$, this determines $n$ modulo $M_{\mathrm c}$. So only one class $y$
of $n$ modulo $M_{\mathrm c}$ contributes, and the factor $M_{\mathrm c}$ in the bound for $|K_r(g)|$ is replaced by
$1$. The series $\tilde\Psi_p$ have type $1/u$ and order $11$ on the disk $y+p\mathbb{Z}_p$, and their coefficients of
degree $1$ are units, as $R_0p^{-\gamma_p}$ is a unit. Moreover $r_{\mathrm c}\ge N$, as shown there, and
$r_{\mathrm c}$ divides $A^2$, hence $m^k$, as $2s_p\le2\lceil k/4\rceil\le k$. If $N\ge m^{c_w^{\mathrm F}}$, then
Lemma~\ref{lem:Fline}, applied with the modulus $r_{\mathrm c}$, the type $1/u$ and the word $w$ to every set of
consecutive integers in the range of $n$, and partial summation give, in place of the bound of
Lemma~\ref{lem:Aseries} used there, the bound $c(k,\varepsilon)^JN^{\lambda_w-\kappa_w}r_{\mathrm c}^{\kappa_w}m^{1/2}
X^{10\omega+\varepsilon}$, which is at most $c(k,\varepsilon)^JN^{1-P_w}X^{\kappa_w}m^{1/2}X^{10\omega+\varepsilon}$,
because $r_{\mathrm c}/N\le X$. As there, since $A_{\mathrm n}^2d_{\mathrm c}N=4L$ and
$X^2L/A^2=\frac14X$, it follows that $|K_r(g)|$ is at most $c(k,\varepsilon)^J$ times
$X^{1+\kappa_w+10\omega+\varepsilon}m^{1/2}L^{-P_w}\mathfrak{j}_{\mathrm n}R_0^{P_w}$. As there, $R_0\le\mathfrak{j}^2G^2$,
so that $N\ge m^{c_w^{\mathrm F}}$ holds when $4L\ge m^{c_w^{\mathrm F}}\mathfrak{j}^2G^2$, and then $|K_r(g)|$ is at
most $c(k,\varepsilon)^J$ times $X^{1+\kappa_w+10\omega+\varepsilon}m^{1/2}L^{-P_w}\mathfrak{j}^{1+2P_w}G^{2P_w}$. As
$2P_w<1$, the sums of $G^{2P_w}$ over $g$ and $r$ are bounded as there; we use \eqref{eq:Acancel8} for the pairs
$(g,r)$ with $G>G_0:=(4L)^{1/2}m^{-c_w^{\mathrm F}/2}\mathfrak{j}^{-1}$, whose number is at most
$4ZH\,d(A)d(q_D)/G_0$. This gives \eqref{eq:Acancel1} with $\mathcal{E}^{\mathrm F}$ in place of $\mathcal{E}$, and the
lemma follows as there.
\end{proof}

\begin{corollary}\label{cor:Fcancel}
Let $3\le D\le k-2$ and $w\in\mathcal{W}$, and put
\[
\vartheta_{D,w}^{\mathrm F}:=\min\Bigl\{\frac1{8D},\ \frac{\kappa_w}{D+c_w^{\mathrm F}}\Bigr\}.
\]
Suppose that $U\ge D-\frac12$, that $U/(D+1)+\vartheta<1$ and that $\vartheta\le\vartheta_{D,w}^{\mathrm F}$. Let
$0<\omega<1/k$, and suppose that every prime factor of $m$ lies in $(p_2(k),X^\omega]$. Put $U_1:=U/(D+1)$, let
$E_1$ and $E_2$ be as in Corollary~\ref{cor:Amv} and $E_6$ as in Corollary~\ref{cor:Acancel}, and put
\[
E_5^w:=D+1-U+P_w(2U_1-1)-\kappa_w-\bigl(D+\tfrac32+2P_wD\bigr)\vartheta .
\]
Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon+\omega-\varrho},\qquad\text{where}\quad
\varrho:=\frac{\min\{1,E_1,E_2,E_5^w,E_6\}-2\vartheta}{D(D+1)}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
We follow the proof of Corollary~\ref{cor:Acancel}, with Lemma~\ref{lem:Fcancel} in place of
Lemma~\ref{lem:Acancel}. The factor $m^{2/(D(D+1))}$ in that lemma is $X^{2\vartheta/(D(D+1))}$. In the product of the bound for
$q_D/(Y^DX)$ that is obtained there and the first term of $\mathcal{E}^{\mathrm F}$ a prime $p\mid m$ occurs with the
exponent $j_p+2P_w\min\{j_p,s_p\}+\frac12$, which is at most $D+\frac32+2P_wD$: if $e_p\ge1$, then $j_p\le D$, and if
$e_p=0$, then $j_p=D+1$ and $s_p=1$. As $L\ge\frac14X^{2U_1-1}$, the first term of $\mathcal{E}^{\mathrm F}$ therefore
contributes $\ll X^{-E_5^w+10\omega}$, and $10\omega/(D(D+1))<\omega$. It remains to show that the other two terms of
$\mathcal{E}^{\mathrm F}$ do not exceed a constant multiple of the first, for which it suffices that
\[
\mathfrak{j}^{\,1-2P_w}m^{(c_w^{\mathrm F}-1)/2}\le X^{\kappa_w}L^{\frac12-P_w}\qquad\text{and}\qquad
\mathfrak{j}^{\,1-2P_w}\le X^{\kappa_w}L^{1-P_w},
\]
up to constant factors (for the second, note that $A^2=4XL$). Here $\mathfrak{j}\le m^D$, $L\ge\frac14X^{2U_1-1}$,
$U_1\ge\frac58$ and $0<P_w<\frac12$. Hence $L^{\frac12-P_w}\ge\frac12$, and the first inequality holds, up to a
constant factor, when $(D+\frac12c_w^{\mathrm F})\vartheta\le\kappa_w$; and $L^{1-P_w}\ge\frac14X^{(1-P_w)(2U_1-1)}
\ge\frac14X^{1/8}$, so that the second holds, up to a constant factor, when $D\vartheta\le\frac18$. Both conditions
follow from $\vartheta\le\vartheta_{D,w}^{\mathrm F}$.
\end{proof}

\subsection{The Fej\'er frequency as a second variable}\label{s:appH}
In the proofs of Lemmas~\ref{lem:Acancel} and~\ref{lem:Fcancel} the condition on $\alpha_{D-1}$ is detected by a
Fej\'er kernel with the frequencies $|g|<Z$, and in \eqref{eq:Acancel2} the terms $K_r(g)$ are estimated one at a
time. The kernel is nonnegative, so that the summation over $g$ may be kept inside. In a research note that
accompanied \cite{Dav2026c} (\emph{A smaller asymptotic coefficient in Waring's problem}, research note for
M.~Davidson, 4 December 2026, \S5; see the statement at the end of this paper) it is observed that the terms then
depend on the two variables $\ell$ and $g$ through a phase which, at each core prime, is to first order a multiple of
$\ell^{w}g^{1-w}$, where $w=1/u$. This function is homogeneous of degree~$1$, so that its Hessian vanishes; but after
$n\ge1$ differencing steps in the variable $\ell$ the phase has the shape $\ell^{w-n}g^{1-w}$, whose Hessian is
$n(w-n)(1-w)$ times a unit, and the sum over both variables can be completed. In this section we carry this out with
one and with two differencing steps, in the setting of \S\ref{s:appF} (Theorem~\ref{thm:Hlimit}).

\subsubsection{The result}\label{ss:Hresult}
For an integer $D\ge3$ and real numbers $U$ and $t$ put $U_1:=U/(D+1)$, $T:=D(D+1)t$,
\begin{equation}\label{eq:Heta}
\eta_{D,1}^{\mathrm H}(U):=\tfrac14(D-3)(1-U_1),\qquad\eta_{D,2}^{\mathrm H}(U):=\tfrac1{10}\bigl(1+(D-5)(1-U_1)\bigr),
\end{equation}
and
\begin{equation}\label{eq:Hphi}
\begin{gathered}
\phi_{D,1}^{\mathrm H}(t):=(D+1)\Bigl(1-\frac{4T}{5D+1}\Bigr),\qquad
\phi_{D,2}^{\mathrm H}(t):=\frac{(D+1)(11D+6-10T)}{11D+5},\\
\theta_{D,\iota}^{\mathrm H}(t):=\min\Bigl\{\frac{(D+1)(D-1-T)}{D-2},\ (D+1)\Bigl(1-\frac T{2D-1}\Bigr),\
\phi_{D,\iota}^{\mathrm H}(t)\Bigr\}\qquad(\iota\in\{1,2\}).
\end{gathered}
\end{equation}
The number $U=\phi_{D,\iota}^{\mathrm H}(t)$ is the solution of the equation $D+1-U+\eta_{D,\iota}^{\mathrm H}(U)=T$.
With $p_D=1/(D(D+1))$ and $\theta^{\mathrm F}$ as in \S\ref{ss:Fresult}, let
$\theta^{\mathrm H}(t):=\theta^{\mathrm F}(t)$ for $\frac1{12}<t\le\frac{41}{191}$,
\[
\theta^{\mathrm H}(t):=\max\bigl\{\theta^{\mathrm F}(t),\ \theta_{D,1}^{\mathrm H}(t),\ \theta_{D,2}^{\mathrm H}(t)\bigr\}
\qquad(p_{D+1}<t\le p_D,\ D\ge3),
\]
and
\[
\Lambda^{\mathrm H}:=\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^{\mathrm H}(t)},\qquad
C_0^{\mathrm H}:=2+\log\frac{341}{41}+2\Lambda^{\mathrm H}.
\]
Thus $\theta^{\mathrm H}\ge\theta^{\mathrm F}$ and $C_0^{\mathrm H}\le C_0^{\mathrm F}$.

\begin{theorem}\label{thm:Hlimit}
One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm H}-\mathfrak{c},
\]
where $\mathfrak{c}=0.016152\ldots$ is the number of \eqref{eq:Ec}, and $G^+(k)\le\frac12\bigl(C_0^{\mathrm H}-\mathfrak{c}
+o(1)\bigr)k$ as $k$ tends to infinity through the integers that are not powers of $2$. Here
$C_0^{\mathrm H}=6.217878\ldots$ and $C_0^{\mathrm H}-\mathfrak{c}=6.201726\ldots$.
\end{theorem}

Compared with Theorem~\ref{thm:Flimit}, the constant decreases by $2(\Lambda^{\mathrm F}-\Lambda^{\mathrm H})=
0.000861\ldots$, from $6.202587\ldots$ to $6.201726\ldots$. The numbers $\eta_{D,\iota}^{\mathrm H}(U)$ take the place of
the numbers $\eta_D^w(U)$ of \S\ref{ss:Fresult}. Let $a:=2U_1-1$ and $b:=(D-1)(1-U_1)$, so that, apart from powers of
$m$, the frequencies $\ell$ and $g$ range over $X^a$ and $X^b$ integers and the phase has the modulus $X^{1+a}$. Then
\[
\eta_{D,1}^{\mathrm H}(U)=\tfrac14(a+b-1),\qquad\eta_{D,2}^{\mathrm H}(U)=\tfrac1{10}(2a+b-1),\qquad
\eta_D^w(U)=P_wa-\kappa_w ;
\]
the first two are the exponents saved by Lemma~\ref{lem:Htwo} below, and the third is the one saved by
Lemma~\ref{lem:Fline}. With $\iota=1$ the saving $1/(D(D+1))$ of the band of $D$ persists up to the point
$U-D=(D-3)/(5D+1)$, and with $\iota=2$ up to $U-D=(2D-4)/(11D+5)$. As $D\to\infty$ these numbers tend to $\frac15$ and
$\frac2{11}$, whereas with the words of $\mathcal{W}$ the corresponding limit is the largest of the numbers
$P_w-\kappa_w$, which is $\frac{93}{544}=0.1709\ldots$. For $D\le11$ the function $\theta^{\mathrm H}$ is formed with
$\iota=2$ alone, and for $17\le D\le3000$ with $\iota=1$ alone; for $D\le5$ the function $\theta_{D,1}^{\mathrm H}$ does
not exceed $\theta^{\mathrm F}$ (Table~\ref{tab:Hbands}). Further differencing steps in the same variable would not help:
three and four steps lead in the same way to lines which do not change $\theta^{\mathrm H}$ on the bands $D\le3000$
(\S\ref{ss:Hverif}).

\begin{table}[ht]
\caption{The contributions $2\delta_D^{\mathrm H}$ to $C_0^{\mathrm F}-C_0^{\mathrm H}$, where $\delta_D^{\mathrm H}$ is
the integral of $(1/\theta^{\mathrm F}(t)-1/\theta^{\mathrm H}(t))/t$ over the band $(p_{D+1},p_D]$, and the same
numbers when only $\theta_{D,1}^{\mathrm H}$, or only $\theta_{D,2}^{\mathrm H}$, is admitted in the definition of
$\theta^{\mathrm H}$. All entries are multiplied by $10^5$. The bands $D>3000$ contribute less than $2.3\cdot10^{-7}$
to $C_0^\star-C_0^{\mathrm H}$ in all.}\label{tab:Hbands}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$D$ & $\iota=1$ alone & $\iota=2$ alone & $2\delta_D^{\mathrm H}\cdot10^5$\\
\midrule
$3$ & $0.000$ & $19.378$ & $19.378$\\
$4$ & $0.000$ & $16.927$ & $16.927$\\
$5$ & $0.000$ & $11.910$ & $11.910$\\
$6$ & $0.024$ & $8.423$ & $8.423$\\
$7$ & $0.424$ & $5.924$ & $5.924$\\
$8$ & $0.752$ & $4.178$ & $4.178$\\
$9$ & $0.931$ & $3.031$ & $3.031$\\
$10$ & $1.014$ & $2.263$ & $2.263$\\
$11$--$14$ & $3.886$ & $5.009$ & $5.157$\\
$15$--$400$ & $8.905$ & $5.590$ & $8.927$\\
$401$--$3000$ & & & $0.018$\\
\midrule
total, $D\le3000$ & & & $86.136$\\
\bottomrule
\end{tabular}
\end{table}

In terms of the saving function, the function $\theta^{\mathrm H}$ is obtained as follows. For $D\ge3$ and
$\iota\in\{1,2\}$ put
\[
c_{D,\iota}^{\mathrm H}(U):=\frac{\min\{1,\,2U_1,\,D-1-(D-2)U_1,\,D+1-U+\eta_{D,\iota}^{\mathrm H}(U),\,
(2D-1)(1-U_1)\}}{D(D+1)},
\]
for $D-\frac12\le U\le D+1$ if $\iota=1$ and for $D-\frac12\le U\le D+\frac12$ if $\iota=2$; these are the numbers
(f$^{\mathrm H}$) of Definition~\ref{def:Dsaving} below for $\vartheta=0$. For $p_{D+1}<t\le p_D$ the number
$\theta^{\mathrm H}(t)$ is the largest $U$ at which $\varsigma^\star(U)$ or one of the numbers $c_{D'}^w(U)$ and
$c_{D',\iota}^{\mathrm H}(U)$ is at least $t$. This is seen as in \S\ref{ss:Fresult}; the restriction to
$U\le D+\frac12$ for $\iota=2$ does not matter, because
\begin{equation}\label{eq:Hhalf}
\phi_{D,2}^{\mathrm H}(t)<D+\tfrac12\qquad(t>p_{D+1},\ D\ge3) .
\end{equation}
Indeed, $\phi_{D,2}^{\mathrm H}$ is decreasing, and $T=D/(D+2)$ when $t=p_{D+1}$; for this value of $T$ the inequality
\[
(D+1)(11D+6-10T)<(D+\tfrac12)(11D+5)
\]
is equivalent to $7D^2-13D-14>0$.

\subsubsection{Sums over two variables}\label{ss:Htwo}
Let $p$ be an odd prime. We consider power series
\[
\Psi(y_1+Y_1,y_2+Y_2)=\sum_{a,b\ge0}\alpha_{ab}\,Y_1^aY_2^b
\]
with integers $y_1$, $y_2$ and coefficients $\alpha_{ab}\in\mathbb{Z}_p$, on the bidisk
$(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$. As for one variable (see the proof of
Proposition~\ref{prop:Apairs}), the expansion of $\Psi$ about another point of the bidisk has coefficients in
$\mathbb{Z}_p$ that are congruent modulo $p$ to the coefficients $\alpha_{ab}$, and the residue of $\Psi(x)$ modulo $p^e$
depends only on $x$ modulo $p^e$. We put
\[
\nabla\Psi:=(\alpha_{10},\alpha_{01}),\qquad\mathfrak{h}(\Psi):=4\alpha_{20}\alpha_{02}-\alpha_{11}^2 ;
\]
the residues of these numbers modulo $p$ do not depend on the centre $(y_1,y_2)$. For $x=(x_1,x_2)$ and
$\lambda=(\lambda_1,\lambda_2)$ we write $\lambda\cdot x:=\lambda_1x_1+\lambda_2x_2$.

\begin{lemma}[local sums in two variables]\label{lem:Hlocal}
Let $p$ be an odd prime, let $e\ge2$ be an integer, and let $\Psi$ be a power series as above such that
$\mathfrak{h}(\Psi)$ is a unit. For $\lambda\in\mathbb{Z}_p^2$ let $S(\lambda)$ be the sum of
$e\bigl((\Psi(x)-\lambda\cdot x)/p^e\bigr)$ over the pairs $x=(x_1,x_2)$ of residues modulo $p^e$ with
$x_i\equiv y_i\pmod p$ for $i=1,2$. Then $S(\lambda)=0$ unless $\lambda\equiv\nabla\Psi\pmod p$, and
$|S(\lambda)|=p^{e}$ otherwise.
\end{lemma}
\begin{proof}
This is the argument of the claim in the proof of Proposition~\ref{prop:Apairs}, in two variables. Put
$F(x):=\Psi(x)-\lambda\cdot x$ and $\nu:=\lceil e/2\rceil$, and write $x=y+p^\nu t$, with pairs $y$ of residues modulo
$p^\nu$ and pairs $t$ of residues modulo $p^{e-\nu}$. As $2\nu\ge e$, we have $F(x)\equiv F(y)+p^\nu\,\nabla F(y)\cdot t
\pmod{p^e}$, where $\nabla F(y)$ is the pair of the linear coefficients of the expansion of $F$ about $y$. So
$S(\lambda)$ is $p^{2(e-\nu)}$ times the sum of $e(F(y)/p^e)$ over the pairs $y$ modulo $p^\nu$ in the bidisk with
$\nabla F(y)\equiv0\pmod{p^{e-\nu}}$. On the bidisk $\nabla F\equiv\nabla\Psi-\lambda\pmod p$. For a power series
$G$ with coefficients $g_{ab}\in\mathbb{Z}_p$ and two points $y+Y$, $y+Y'$ of the bidisk, the identity
$Y_1^aY_2^b-Y_1'^aY_2'^b=(Y_1^a-Y_1'^a)Y_2^b+Y_1'^a(Y_2^b-Y_2'^b)$ shows that
\[
G(y+Y)-G(y+Y')=(Y_1-Y_1')\,G_1+(Y_2-Y_2')\,G_2\qquad\text{with}\quad G_1\equiv g_{10},\ G_2\equiv g_{01}\pmod p .
\]
Applied to the two components of $\nabla F$, this gives $\nabla F(x)-\nabla F(x')=\mathcal{H}\,(x-x')$ for the
points $x$, $x'$ of the bidisk, where $\mathcal{H}$ is a matrix with entries in $\mathbb{Z}_p$ that is congruent
modulo $p$ to the matrix with the rows $(2\alpha_{20},\alpha_{11})$ and $(\alpha_{11},2\alpha_{02})$, whose
determinant is the unit $\mathfrak{h}(\Psi)$. Hence there are no pairs $y$ in question if
$\lambda\not\equiv\nabla\Psi\pmod p$. Otherwise $\nabla F$ has exactly one zero $x_\lambda$ in the bidisk, by Hensel's
lemma for two equations in two unknowns with an invertible Jacobian matrix, and the pairs in question are those with
$y\equiv x_\lambda\pmod{p^{e-\nu}}$. If $e=2\nu$, there is one such pair, and $|S(\lambda)|=p^{2\nu}=p^e$. If
$e=2\nu-1$, the pairs are $y=x_\lambda+p^{\nu-1}z$ with pairs $z$ of residues modulo $p$, and
\[
F(y)\equiv F(x_\lambda)+p^{e-1}\bigl(\alpha_{20}'z_1^2+\alpha_{11}'z_1z_2+\alpha_{02}'z_2^2\bigr)\pmod{p^e},
\]
because $3(\nu-1)\ge e$; here the $\alpha'_{ab}$ are the coefficients of the expansion about $x_\lambda$, which are
congruent to the $\alpha_{ab}$. The quadratic form has the discriminant $-\mathfrak{h}(\Psi)$, a unit, and $p$ is odd;
so the sum over $z$ has modulus $p$, and $|S(\lambda)|=p^{2(e-\nu)}\cdot p=p^e$.
\end{proof}

Let $v_1$ and $v_2$ be rational numbers whose denominators are prime to $p$, and let $N<p$ be a natural number. We
say that $\Psi$ has \emph{bitype $(v_1,v_2)$ and order $N$, with constants $A,B_1,B_2\in\mathbb{Z}_p^\times$}, if
\begin{equation}\label{eq:Hbitype}
\alpha_{ab}\equiv A\,B_1^aB_2^b\binom{v_1}a\binom{v_2}b\pmod p
\end{equation}
for all $a\ge1$ and $b\ge0$ with $a+b\le N$, and that it has \emph{full} bitype $(v_1,v_2)$ and order $N$ if
\eqref{eq:Hbitype} holds for all $a,b\ge0$ with $1\le a+b\le N$. Thus $\Psi$ agrees with
$A(1+B_1Y_1)^{v_1}(1+B_2Y_2)^{v_2}$ modulo $p$ in the degrees in question. If $\Psi$ has full bitype $(v_1,v_2)$ and
order $N\ge2$, then
\begin{equation}\label{eq:Hhess}
\nabla\Psi\equiv(AB_1v_1,\ AB_2v_2),\qquad\mathfrak{h}(\Psi)\equiv A^2B_1^2B_2^2\,v_1v_2\,(1-v_1-v_2)\pmod p ,
\end{equation}
since $4\binom{v_1}2\binom{v_2}2-v_1^2v_2^2=v_1v_2\bigl((v_1-1)(v_2-1)-v_1v_2\bigr)$. In particular, for
$v_1+v_2=1$ the number $\mathfrak{h}(\Psi)$ is not a unit; this is the case of the phase that we shall meet. A
difference in the first variable lowers $v_1$ by $1$, and then $1-v_1-v_2$ becomes a unit.

In the following lemma the sums are
\begin{equation}\label{eq:Hsum}
S:=\sum_{\substack{n_1\in\mathcal{J}_1,\ n_2\in\mathcal{J}_2\\ n_i\equiv y_i\bmod M\ (i=1,2)}}e(\alpha_1n_1+\alpha_2n_2)
\prod_{p\mid M}e\Bigl(\frac{\Psi_p(n_1,n_2)}{p^{\epsilon_p}}\Bigr).
\end{equation}

\begin{lemma}[differencing in one of two variables]\label{lem:Htwo}
Let $0<\omega\le1$, and suppose that every prime factor of $m$ lies in $(11,X^\omega]$. Let $u\ge2$ be an integer such
that every prime factor of $m$ exceeds $2u$, and put $v:=1/u$. Let $r>1$ be a natural number all of whose prime
factors divide $m$, with $\epsilon_p:=v_p(r)\ge2$ for every prime $p\mid r$, and put $M:=\operatorname{rad}(r)$. Let
$y_1$, $y_2$ be integers, let $\alpha_1$, $\alpha_2$ be real numbers, let $\kappa\in\{0,1\}$ and $\iota\in\{1,2\}$ with
$\kappa+\iota\le2$, and for every prime $p\mid M$ let $\Psi_p$ be a power series with coefficients in $\mathbb{Z}_p$ on
the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has bitype $(v-\kappa,1-v)$ and order $\iota+2$. Let
$N_1,N_2\ge1$ be real numbers, let $\mathcal{J}_1$ and $\mathcal{J}_2$ be sets of at most $N_1$ and at most $N_2$
consecutive integers, respectively, and let $S$ be the sum \eqref{eq:Hsum}.

\textup{(i)} If $\iota=1$, $N_1\le r$ and $N_2\le r$, then
\[
|S|\le22\,M\,X^{\omega/2}\log(3r)\,N_1^{1/2}N_2^{3/4}r^{1/4}.
\]

\textup{(ii)} If $\iota=2$, $N_1\le r$, $N_1^2\le N_2\,r$ and $M^5N_2\le N_1^2\,r$, then
\[
|S|\le25\,M^{1/2}X^{\omega/2}\log(3r)\,N_1^{7/10}N_2^{9/10}r^{1/10}.
\]
\end{lemma}
\begin{proof}
The numbers $v$, $v-1$, $v-2$ and $1-v$ are $-1/u$ times $-1$, $u-1$, $2u-1$ and $1-u$, and the primes in question
exceed $2u$ and $11$; so these numbers are units at each of them, and the binomial coefficients in
\eqref{eq:Hbitype} are $p$-adic integers. In (a) and (b) below, $r'>1$ denotes a natural number with
$v_p(r')\ge2$ for all primes $p\mid r'$, whose prime factors divide $m$, and the sums are sums \eqref{eq:Hsum} with
$r'$ in place of $r$.

\emph{\textup{(a)} Completion.} Let $T$ be such a sum with $\alpha_1=\alpha_2=0$, over arbitrary finite sets of
consecutive integers, and suppose that for every $p\mid r'$ the number $\mathfrak{h}(\Psi_p)$ and both components of
$\nabla\Psi_p$ are units. Then
\[
|T|\le r'\,(1+\log r')^2 .
\]
Indeed, let $M':=\operatorname{rad}(r')$ and $\epsilon_p:=v_p(r')$. The function
\[
\psi(n):=\mathbf 1_{n\equiv y\bmod M'}\prod_{p\mid r'}e\Bigl(\frac{\Psi_p(n)}{p^{\epsilon_p}}\Bigr)\qquad
\bigl(n=(n_1,n_2)\in\mathbb{Z}^2\bigr)
\]
has period $r'$ in each variable. As in \textup{(O1)} in the proof of Proposition~\ref{prop:Apairs}, its Fourier
coefficients are
\[
\widehat\psi(\ell):=r'^{-2}\sum_{n\bmod r'}\psi(n)\,e(-\ell\cdot n/r')=r'^{-2}\prod_{p\mid r'}S_p(\bar u_p\ell),
\]
where $S_p$ is the sum of Lemma~\ref{lem:Hlocal} for $\Psi_p$ and $e=\epsilon_p$, and $\bar u_p$ is the inverse of
$r'/p^{\epsilon_p}$ modulo $p^{\epsilon_p}$. By that lemma $|\widehat\psi(\ell)|\le r'^{-1}$, and $\widehat\psi(\ell)=0$ unless $\bar u_p\ell\equiv\nabla\Psi_p\pmod p$ for
all $p$; in particular $\widehat\psi(\ell)=0$ if $\ell_1=0$ or $\ell_2=0$. With $G_i(\zeta):=\sum_{n\in
\mathcal{J}_i}e(\zeta n)$, for which $|G_i(\zeta)|\le1/(2|\zeta|)$ when $0<|\zeta|\le\frac12$, we have
$T=\sum_\ell\widehat\psi(\ell)G_1(\ell_1/r')G_2(\ell_2/r')$, the sum over the pairs of integers in
$(-\frac12r',\frac12r']$, and therefore
\[
|T|\le\frac1{r'}\Bigl(\sum_{0<|\ell|\le r'/2}\frac{r'}{2|\ell|}\Bigr)^2\le r'\,(1+\log r')^2 .
\]

\emph{\textup{(b)} Differencing.} Let $S$ be such a sum, with arbitrary $\alpha_1$, $\alpha_2$, in which the series
$\Psi_p$ have bitype $(w_1,1-v)$ and order $N\ge3$, where $w_1\in\{v,v-1\}$, with constants $A$, $B_1$, $B_2$ (they
depend on $p$). Let $B_0$ be a natural number with $\operatorname{rad}(r')\mid B_0\mid r'$ and $B_0\le N_1$, and put
$H:=\lfloor N_1/B_0\rfloor$ and $r_0:=r'/B_0$. Then
\begin{equation}\label{eq:Hdiff}
|S|^2\le\frac{6N_1N_2}{H}\Bigl(4N_1N_2+\sum_{0<|h|<H}|S_h|\Bigr),
\end{equation}
where $S_h$ is the sum of $\prod_pe\bigl((\Psi_p(n_1+hB_0,n_2)-\Psi_p(n_1,n_2))/p^{\epsilon_p}\bigr)$ over the pairs
$(n_1,n_2)$ with $n_i\equiv y_i\pmod{\operatorname{rad}(r')}$, $n_1,n_1+hB_0\in\mathcal{J}_1$ and
$n_2\in\mathcal{J}_2$. To see this, fix $n_2$ and put $\xi_n:=e(\alpha_1n)\prod_pe(\Psi_p(n,n_2)/p^{\epsilon_p})$ for
$n\in\mathcal{J}_1$ with $n\equiv y_1$, and $\xi_n:=0$ otherwise. As in \textup{(O2)}, we have
$H\sum_n\xi_n=\sum_n\sum_{0\le h<H}\xi_{n+hB_0}$, where only the integers $n$ of an interval of length $2N_1$ occur,
at most $3N_1$ in number, and Cauchy's inequality gives
\[
\Bigl|\sum_n\xi_n\Bigr|^2\le\frac{3N_1}{H^2}\sum_{|h|<H}(H-|h|)\sum_n\xi_{n+hB_0}\overline{\xi_n}.
\]
There are at most $N_2+1\le2N_2$ integers $n_2$, so that, by Cauchy's inequality once more, $|S|^2$ is at most $2N_2$
times the sum over $n_2$ of the left hand side. Now we sum over $n_2$ under the sum over $h$; this is the point at
which the second variable is kept. The factors $e(\alpha_2n_2)$ have disappeared, the term $h=0$ is at most
$(N_1+1)(N_2+1)\le4N_1N_2$, and for $h\ne0$ the sum over $n_2$ and $n$ is $e(\alpha_1hB_0)S_h$. This gives
\eqref{eq:Hdiff}.

Let $0<|h|<H$, and for $p\mid r'$ let $j:=v_p(hB_0)\ge1$. If $j\le\epsilon_p-2$, the factor of $S_h$ that belongs to
$p$ is $e(\Psi_{p,h}(n_1,n_2)/p^{\epsilon_p-j})$ with $\Psi_{p,h}(x_1,x_2):=p^{-j}(\Psi_p(x_1+hB_0,x_2)-
\Psi_p(x_1,x_2))$. On expanding $(Y_1+hB_0)^a$ one finds, as in \textup{(O2)}, that $\Psi_{p,h}$ is a power series on
the same bidisk with coefficients in $\mathbb{Z}_p$, whose coefficient of $Y_1^aY_2^b$ is congruent to
$c\,(a+1)\,\alpha_{a+1,b}$ modulo $p$ for all $a,b\ge0$, where $c:=hB_0p^{-j}$ is a unit. As
$(a+1)\binom{w_1}{a+1}=w_1\binom{w_1-1}a$, the series $\Psi_{p,h}$ has full bitype $(w_1-1,1-v)$ and order $N-1$, with
the constants $cAB_1w_1$, $B_1$ and $B_2$. By \eqref{eq:Hhess}, both components of $\nabla\Psi_{p,h}$ are units, and so
is $\mathfrak{h}(\Psi_{p,h})$, as $1-(w_1-1)-(1-v)\in\{1,2\}$. If $j\ge\epsilon_p-1$, the factor of $S_h$ at $p$ is
constant on the classes of $y_1$ and $y_2$ modulo $p$. Let $r_h$ be the product of the numbers $p^{\epsilon_p-j}$ over
the primes of the first kind; it divides $r_0$. Let $P$ be the product of the primes of the second kind. If $r_h>1$,
we write $n_i=\tilde y_i+Pn_i'$ with $0\le\tilde y_i<P$, as in \textup{(O3)}; the series $x\mapsto\Psi_{p,h}(\tilde y_1
+Px_1,\tilde y_2+Px_2)$ have the same full bitype and order, with $PB_1$ and $PB_2$ in place of $B_1$ and $B_2$. So,
up to a factor of modulus $1$, the sum $S_h$ is a sum \eqref{eq:Hsum} with the modulus $r_h$ and without twists, over
sets of at most $N_1$ and at most $N_2$ consecutive integers, whose series have full bitype $(w_1-1,1-v)$ and order
$N-1$. If $r_h=1$, then $|S_h|\le4N_1N_2$, and $h$ is a multiple of $r_0/\operatorname{rad}(r_0)$; the number of these
$h$ is at most $2H\operatorname{rad}(r')/r_0$.

\emph{\textup{(c)} Proof of \textup{(i)}.} Let $B_*:=\max\{M,(r/N_2)^{1/2}\}$; then $M\le B_*\le r$, as $M^2\le r$.
We claim that
\begin{equation}\label{eq:Hc}
|S|^2\le108\,M^2X^\omega(1+\log r)^2\,N_1N_2^{3/2}r^{1/2},
\end{equation}
which gives \textup{(i)}, because $1+\log r\le2\log(3r)$. As $N_2\le r$, we have $B_*N_2^2\le MN_2^{3/2}r^{1/2}$. If
$B_*X^\omega>N_1$, then $|S|^2\le16N_1^2N_2^2<16X^\omega B_*N_1N_2^2$, and \eqref{eq:Hc} holds. Otherwise we choose
$B_0$ as in Lemma~\ref{lem:Agreedy}: starting from $M$ we multiply by prime factors of $r/B_0$ as long as $B_0<B_*$,
and obtain $\operatorname{rad}(r)\mid B_0\mid r$ and $B_*\le B_0<B_*X^\omega\le N_1$. In (b), with $r'=r$ and $N=3$,
we have $N_1/H\le2B_0$ and $r/(B_*X^\omega)<r_0\le r/B_*$, and the sums $S_h$ with $r_h>1$ satisfy
$|S_h|\le r_0(1+\log r)^2$, by (a). Hence
\[
|S|^2\le48B_0N_1N_2^2+12N_1N_2\,r_0\,(1+\log r)^2+\frac{48MN_1^2N_2^2}{r_0}.
\]
The first term is at most $48X^\omega B_*N_1N_2^2$, and we have seen that this does not exceed
$48MX^\omega N_1N_2^{3/2}r^{1/2}$. In the second term, $r_0\le r/B_*\le(rN_2)^{1/2}$. The third term is at most
$48MX^\omega B_*N_1^2N_2^2/r$. If $B_*=(r/N_2)^{1/2}$, this is
\[
48MX^\omega N_1^2N_2^{3/2}r^{-1/2}\le48MX^\omega N_1N_2^{3/2}r^{1/2},
\]
as $N_1\le r$; and if $B_*=M$, it is
\[
48M^2X^\omega N_1^2N_2^2\,r^{-1}\le48M^2X^\omega N_1N_2^{3/2}r^{1/2},
\]
as $N_1N_2^{1/2}\le r^{3/2}$. This proves \eqref{eq:Hc}.

\emph{\textup{(d)} Proof of \textup{(ii)}.} Here $\kappa=0$. Let $B_*:=N_1^{2/5}N_2^{-1/5}r^{1/5}$ and $Q:=N_2B_*$, so
that
\begin{equation}\label{eq:Hd}
N_1N_2^2B_*=\bigl(N_1^{7/10}N_2^{9/10}r^{1/10}\bigr)^2\qquad\text{and}\qquad N_1^{1/2}N_2^{3/4}(r/B_*)^{1/4}=Q .
\end{equation}
The hypotheses $M^5N_2\le N_1^2r$ and $N_1^2\le N_2r$ give $M\le B_*\le r^{2/5}$. If $B_*X^\omega>N_1$, then
$|S|^2\le16N_1^2N_2^2<16X^\omega N_1N_2^2B_*$, and we are done. Otherwise we choose $B_0$ with
$\operatorname{rad}(r)\mid B_0\mid r$ and $B_*\le B_0<B_*X^\omega\le N_1$, and apply (b) with $r'=r$, $N=4$ and
$w_1=v$. Let $0<|h|<H$ with $r_h>1$; recall that $r_h\le r_0\le r/B_*$, and that $S_h$ is a sum with full bitype
$(v-1,1-v)$ and order $3$. If $r_h\le Q$, then $|S_h|\le Q(1+\log r)^2$, by (a). Let $r_h>Q$; then $N_2\le Q<r_h$.
We split the range of $n_1$ into at most $2N_1/N_1'$ sets of at most $N_1':=\min\{N_1,r_h\}$ consecutive integers,
and apply \textup{(i)}, with $\kappa=1$, to each of them. This gives
\[
|S_h|\le44\,MX^{\omega/2}\log(3r)\,\frac{N_1}{N_1'^{1/2}}\,N_2^{3/4}r_h^{1/4}\le44\,MX^{\omega/2}\log(3r)\,Q .
\]
Indeed, if $N_1'=N_1$, this follows from $r_h\le r/B_*$ and \eqref{eq:Hd}; and if $N_1'=r_h$, the middle term is
$N_1N_2^{3/4}r_h^{-1/4}<N_1N_2^{3/4}Q^{-1/4}$, which is at most $Q$, because $Q^{5/4}=N_1^{1/2}N_2\,r^{1/4}$ and
$N_1^2\le N_2r$. The sums $S_h$ with $r_h=1$ contribute to the sum over $h$ at most
\[
\frac{8HMN_1N_2}{r_0}<\frac{8HMX^\omega N_1N_2B_*}{r}\le8HMX^\omega Q,
\]
as $N_1\le r$. Altogether
\[
\sum_{0<|h|<H}|S_h|\le96\,H\,MX^{\omega}\log^2(3r)\,Q,
\]
and \eqref{eq:Hdiff}, with $N_1/H\le2B_0<2B_*X^\omega$, gives $|S|^2\le(48+576)\,MX^\omega\log^2(3r)\,N_1N_2^2B_*$. By
\eqref{eq:Hd}, this is \textup{(ii)}.
\end{proof}

\subsubsection{Counting the pairs with the frequency kept inside}\label{ss:Hcancel}
\begin{lemma}\label{lem:Hcancel}
Let $3\le D\le k-2$, let $u$, $A$, $q_D$, $q_{D-1}$, $Y$, $\mathfrak{j}$ and $L$ be as in Lemma~\ref{lem:Acancel}, and
put $H:=2q_DY^{-D}$ and $Z:=\lfloor Y^{D-1}/4\rfloor$, as in its proof. Suppose that $(D+1)A\le X$ and $m\le X$, that
$0<\omega\le1$, and that every prime factor of $m$ lies in $(3k,X^\omega]$. Let $\iota\in\{1,2\}$, and if $\iota=2$,
suppose that $HL\le XZ$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll m^{\frac2{D(D+1)}}X^{1+\varepsilon}\biggl(\frac1X+\frac1{q_{D-1}}+\frac{q_{D-1}}{Y^{D-1}Xq_D^2}
+\frac1{Y^{D-1}q_D}+\frac1{Y^{2D-1}}+\frac{q_D}{Y^DX}\,\mathcal{E}_\iota^{\mathrm H}\biggr)^{\frac1{D(D+1)}},
\]
where
\begin{align*}
\mathcal{E}_1^{\mathrm H}&:=X^{\frac14+\frac\omega2}(LZ)^{-\frac14}m^2\mathfrak{j}^2
+\mathfrak{j}^2\bigl(L^{-\frac12}+Z^{-\frac12}\bigr)+\frac{X\mathfrak{j}^2}{A^2},\\
\mathcal{E}_2^{\mathrm H}&:=X^{\frac1{10}+\frac\omega2}L^{-\frac15}Z^{-\frac1{10}}m^{\frac32}\mathfrak{j}^{\frac85}
+\mathfrak{j}^2\Bigl(L^{-\frac12}+Z^{-\frac12}+\Bigl(\frac{m^5ZH}{XL^3}\Bigr)^{\frac16}\Bigr)+\frac{X\mathfrak{j}^2}{A^2}.
\end{align*}
The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}
\begin{proof}
We follow the proofs of Lemmas~\ref{lem:Acancel} and~\ref{lem:Fcancel}, with the notation used there. As in the proof
of Lemma~\ref{lem:Fcancel}, the integers are split into their residue classes modulo $m$, which gives the factor
$m^{2/(D(D+1))}$; we fix the class of $y_0$ modulo $m$, take it for $\mathcal{V}$, and replace $\mathbf 1_{\mathcal{X}}$
by the indicator of this class. It suffices to prove \eqref{eq:Acancel1} with $\mathcal{E}_\iota^{\mathrm H}$ in place
of $\mathcal{E}$. The treatment of the pairs with $q_D\mid n-n'$, the weights, the completion, and
\eqref{eq:Acancel3}, \eqref{eq:Acancel4} and \eqref{eq:Acancel8} remain valid. The integers $n$ and $n'$ of a pair that
is counted lie in one class modulo each prime $p\mid m$, so that $p\mid n^u-n'^u$; hence $\mathcal{N}(r)=0$ unless
every prime factor of $q_D$ divides $r$. We consider these $r$ only. Then $\rho_p\ge1$ for every core prime $p$, because
the core primes divide $q_D$. The evaluation of $\Omega_p$ in the proof of Lemma~\ref{lem:Acancel}, with the residues
$x$ and $x'$ restricted to the class of $y_0$ as in the proof of Lemma~\ref{lem:Fcancel}, then gives the following for a
core prime $p$: one has $y_0'=y_0$, the factor $\Omega_p(\ell)$ vanishes unless $p^\gamma\mid\ell$ and
$\ell'\equiv(u+1)\beta'y_0^u\pmod p$, and otherwise \eqref{eq:Acancel6} holds with
$\mathfrak{g}\overline{\mathfrak{g}'}=1$, since the numbers $\mathfrak{g}$ and $\mathfrak{g}'$ belong to the same
polynomial $\Phi_\xi$ on the same disk.

\emph{The kernel.} Let $r\ne0$. The numbers $w(n)$ are nonnegative, $w(n)\ge2$ for $|n|\le X$, and the Fej\'er sum
in the proof of Lemma~\ref{lem:Acancel} is nonnegative for all $t$ and at least $4Z/\pi^2$ when
$\|t\|\le2Y^{1-D}$. Therefore
\begin{equation}\label{eq:Hkernel}
\mathcal{N}(r)\le\frac{\pi^2}{16Z}\sum_{|g|<Z}\Bigl(1-\frac{|g|}Z\Bigr)K_r(g) ;
\end{equation}
in \eqref{eq:Acancel2} the moduli of the terms were taken. The term $g=0$ is treated as before. Let
$G:=(g,A)(r,q_D)$, and
\[
G_0:=\mathfrak{j}^{-1}\min\Bigl\{(2L)^{\frac12},\ (2Z)^{\frac12},\ \Bigl(\frac{16XL^3}{m^5ZH}\Bigr)^{\frac16}\Bigr\},
\]
the third number being omitted if $\iota=1$. For the pairs $(g,r)$ with $G>G_0$ we use \eqref{eq:Acancel8}. Their number
is at most $4ZH\,d(A)d(q_D)/G_0$, and the sum of $(g,A)$ over all pairs is at most $4ZH\,d(A)$; so these pairs
contribute to the sum of the right hand side of \eqref{eq:Hkernel} over $r$ at most
\[
c_8^JH\Bigl(\frac{X\mathfrak{j}}{G_0}+\frac{X^2\mathfrak{j}^2}{A^2}\Bigr)\le c_8^JHX\Bigl(\mathfrak{j}^2\Bigl(L^{-\frac12}
+Z^{-\frac12}+\Bigl(\frac{m^5ZH}{XL^3}\Bigr)^{\frac16}\Bigr)+\frac{X\mathfrak{j}^2}{A^2}\Bigr),
\]
without the third term in the inner bracket if $\iota=1$. As $HX=2q_DX/Y^D$, these are the last terms of
$\mathcal{E}_\iota^{\mathrm H}$. It remains to show that for each $r$ the set $\mathcal{G}_r$ of the integers $g$ with
$0<|g|<Z$ and $G\le G_0$ satisfies
\begin{equation}\label{eq:Hmain}
\Bigl|\sum_{g\in\mathcal{G}_r}\Bigl(1-\frac{|g|}Z\Bigr)K_r(g)\Bigr|\le c_9^JX^{\varepsilon}\,Z\,X\,(r,q_D)\,
\mathcal{E}^\flat_\iota,
\end{equation}
where $\mathcal{E}^\flat_\iota$ denotes the first term of $\mathcal{E}_\iota^{\mathrm H}$; for the sum of $(r,q_D)$ over
$0<|r|\le H$ is at most $2H\,d(q_D)$.

\emph{Patterns and classes.} Let $g\in\mathcal{G}_r$, let $\mathcal{C}$ be the set of the core primes for $g$ and $r$,
and let $A_{\mathrm n}$, $d_{\mathrm c}$, $d_{\mathrm n}$, $M_{\mathrm c}$, $r_{\mathrm c}$ and
$\mathfrak{j}_{\mathrm n}$ be as in the proof of Lemma~\ref{lem:Acancel}; put
\[
d_\tau:=\prod_{p\in\mathcal{C}}p^{\tau_p},\qquad R_0:=A_{\mathrm n}^2d_{\mathrm c},\qquad G_1:=A_{\mathrm n}^2d_\tau,
\qquad\mathfrak{j}_{\mathrm c}:=\prod_{p\in\mathcal{C}}p^{j_p}=\frac{d_{\mathrm c}}{d_\tau}=
\frac{\mathfrak{j}}{\mathfrak{j}_{\mathrm n}} .
\]
As is shown there, $A_{\mathrm n}\le\mathfrak{j}_{\mathrm n}G_{\mathrm n}$ and $d_{\mathrm c}\le
\mathfrak{j}_{\mathrm c}G/G_{\mathrm n}$, where $G_{\mathrm n}$ is the part of $G$ that belongs to the primes outside
$\mathcal{C}$, so that
\begin{equation}\label{eq:HR0}
G_1\le R_0\le\mathfrak{j}^2G^2\le\mathfrak{j}^2G_0^2\le\min\{2L,2Z\} .
\end{equation}
In particular $R_0<A^2$, so that $\mathcal{C}$ is not empty. The \emph{pattern} of $g$ consists of the set
$\mathcal{C}$ and of the numbers $\tau_p=v_p(g)$ for $p\in\mathcal{C}$; recall that $\tau_p<f_p:=s_p-j_p$ for these
primes, and that a prime $p\notin\mathcal{C}$ with $s_p>\rho_p+j_p$ has $v_p(g)\ge f_p$. There are at most $(k+1)^J$
patterns. We fix one of them, and let $F$ be the product of the numbers $p^{f_p}$ over the primes
$p\notin\mathcal{C}$ with $s_p>\rho_p+j_p$. If $p\notin\mathcal{C}$ and $s_p\le\rho_p+j_p$, then either $s_p\le j_p$, or
$p^{f_p}$ divides $(r,q_D)$; hence
\begin{equation}\label{eq:HAn}
\frac{A_{\mathrm n}}F\le\mathfrak{j}_{\mathrm n}\,(r,q_D).
\end{equation}
The integers $g$ with the given pattern lie in the residue classes $g_1$ modulo $G_1$ with $d_\tau F\mid g_1$, of which
there are $A_{\mathrm n}^2/F$. On such a class we write $g=g_1+G_1n_2$. For $p\in\mathcal{C}$ the number
$g':=gp^{-\tau_p}$ is $g_1p^{-\tau_p}$ plus a unit multiple of $n_2$, and the pattern requires that $p\nmid g'$. We
split according to the class $y_2$ of $n_2$ modulo $M_{\mathrm c}$; at most $M_{\mathrm c}$ classes occur. On each of
them the numbers $(g,A)$, $G$ and $d_{\mathrm n}$ are constant, and we keep the classes with $G\le G_0$. For the
frequencies $\ell$ we proceed as in the proof of Lemma~\ref{lem:Acancel}: they are split into the classes $\ell_1$
modulo $R_0$ with $d_{\mathrm n}d_{\mathrm c}\mid\ell_1$, of which there are $A_{\mathrm n}^2/d_{\mathrm n}$, and we
write $\ell=\ell_1+R_0n_1$. The product of the factors $\Omega_p(\ell)$ over the primes $p\notin\mathcal{C}$ depends
only on $\ell$ and $g$ modulo $A_{\mathrm n}^2$, so that it is constant on the classes, and it is at most
$d_{\mathrm n}\mathfrak{j}_{\mathrm n}$ in modulus. For $p\in\mathcal{C}$ the number $\ell'=\ell p^{-\gamma_p}$ is
$\ell_1p^{-\gamma_p}$ plus a unit multiple of $n_1$, and $\Omega_p(\ell)$ vanishes unless
$\ell'\equiv(u+1)\beta'y_0^u\pmod p$; as $\beta'$ is a unit multiple of $g'$, this determines the class $y_1$ of $n_1$
modulo $M_{\mathrm c}$ in terms of $y_2$. By \eqref{eq:Acancel6}, the contribution of the classes $g_1$, $\ell_1$ and
$y_2$ to the sum in \eqref{eq:Hmain} is therefore $\pi^4X^2/A^2$ times a number of modulus at most
$d_{\mathrm n}\mathfrak{j}_{\mathrm n}d_{\mathrm c}$ times a mean, over the tuples $(\xi_p)_{p\in\mathcal{C}}$ and with
coefficients of modulus $1$, of the sums
\begin{equation}\label{eq:Hdouble}
\sum_{\substack{n_1\equiv y_1,\ n_2\equiv y_2\\ \bmod M_{\mathrm c}}}\mathfrak{w}(n_1,n_2)\prod_{p\in\mathcal{C}}
e\Bigl(\frac{\tilde\Psi_p(n_1,n_2)}{p^{2s_p-\gamma_p-\rho_p}}\Bigr),\qquad
\mathfrak{w}(n_1,n_2):=\Bigl(1-\frac{|g|}Z\Bigr)^+W(\ell),
\end{equation}
where $\ell=\ell_1+R_0n_1$ and $g=g_1+G_1n_2$, the weight $W$ of \eqref{eq:Acancel3} is formed with this $g$, and
$\tilde\Psi_p(n_1,n_2)$ is the number $\Psi_{\xi_p}(\ell')$ of \eqref{eq:Acancel6} for this $g$ and this $\ell$.

\emph{The phase at a core prime.} Let $p\in\mathcal{C}$, and write $s$, $j$, $\tau$, $\rho$, $\gamma=\tau+j$, $f$ and
$\epsilon=2s-\gamma$ as in the proof of Lemma~\ref{lem:Acancel}. Put $\beta_1:=b_2A^2/(q_{D-1}p^{j})$ and
$c_0:=\mathfrak{j}Dp^{-j}$, and write $r=p^\rho r'$. By \eqref{eq:Ajp}, the numbers $\beta_1$ and $c_0$ are
$p$-adic units, and $\beta'=\beta_1g'$ and $\ell_0'=c_0rg'$. For $w\in\mathbb{Z}_p^\times$ and a residue $\xi$ modulo
$p^f$ let $\Phi_{\xi,w}(x):=\bar a_p\beta_1w\,x^{u+1}+\xi b_1p^{\,s-\tau}x^u$, so that the polynomial $\Phi_\xi$ of the
proof of Lemma~\ref{lem:Acancel} is $\Phi_{\xi,g'}$. Let $w_0$ be an integer prime to $p$, and $z_0$ an integer with
$z_0\equiv(u+1)\beta_1w_0y_0^u\pmod p$. For $z\in z_0+p\mathbb{Z}_p$ and $w\in w_0+p\mathbb{Z}_p$ the equation
$\Phi_{\xi,w}'(x)=\bar a_pz$ has exactly one solution $x=x(z,w)$ in $y_0+p\mathbb{Z}_p$, as in the claim in the proof of
Proposition~\ref{prop:Apairs}, since $p\nmid u(u+1)y_0$. With $x_0:=x(z_0,w_0)$ the equation for $T:=x-x_0$ reads
\[
\sum_{i\ge1}c_iT^i+(u+1)\bar a_p\beta_1V\,(x_0+T)^u-\bar a_pZ=0\qquad(Z:=z-z_0,\ V:=w-w_0),
\]
with coefficients $c_i\in\mathbb{Z}_p$, of which $c_1$ is a unit; solving it for $T$ by successive substitution, we
see that $x(z_0+Z,w_0+V)$ is a power series in $Z$ and $V$ with coefficients in $\mathbb{Z}_p$. Hence so is
\[
E_\xi(z,w):=\Phi_{\xi,w}\bigl(x(z,w)\bigr)-\bar a_pz\,x(z,w),
\]
which is the number $\Phi^*_{\xi,y_0}(\bar a_pz)$ of the proof of Lemma~\ref{lem:Acancel} when $g'=w$. One has
$\partial E_\xi/\partial z=-\bar a_p\,x(z,w)$. The function $\Psi_\xi$ of \eqref{eq:Acancel6}, formed with $g'=w$, is
\[
\Psi_\xi(z;w):=p^{-\rho}\bigl(E_\xi(z,w)-E_\xi(z-c_0rw,w)\bigr),
\]
and by Taylor's formula in the first variable
\[
\Psi_\xi(z;w)=\sum_{i\ge1}(-1)^{i-1}p^{(i-1)\rho}\,(c_0r'w)^i\,\frac1{i!}\,\frac{\partial^iE_\xi}{\partial z^i}(z,w),
\]
where the divided derivatives are power series in $Z$ and $V$ with coefficients in $\mathbb{Z}_p$. As $\rho\ge1$, it
follows that $\Psi_\xi(z_0+Z;w_0+V)$ is a power series with coefficients in $\mathbb{Z}_p$ which is congruent modulo
$p$, coefficient by coefficient, to $-\bar a_pc_0r'(w_0+V)\,x(z_0+Z,w_0+V)$. Modulo $p$ the equation for $x$ is
$(u+1)\beta_1w\,x^u=z$, because $s>\tau$; its solution with the constant term $y_0$ is
$y_0(1+Z/z_0)^{1/u}(1+V/w_0)^{-1/u}$, by the choice of $z_0$. Therefore
\[
\Psi_\xi(z_0+Z;w_0+V)\equiv-\bar a_pc_0r'w_0y_0\,\Bigl(1+\frac Z{z_0}\Bigr)^{\frac1u}\Bigl(1+\frac V{w_0}\Bigr)^{1-\frac1u}
\pmod p,
\]
coefficient by coefficient: the series has full bitype $(\frac1u,1-\frac1u)$ and every order $N<p$, with constants in
$\mathbb{Z}_p^\times$. Now $\ell'$ and $g'$ are $\ell_1p^{-\gamma}$ and $g_1p^{-\tau}$ plus unit multiples of $n_1$ and
$n_2$. So $\tilde\Psi_p$ is a power series with coefficients in $\mathbb{Z}_p$ on the bidisk
$(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has full bitype $(\frac1u,1-\frac1u)$ and order~$4$, with constants
in $\mathbb{Z}_p^\times$.

\emph{The weights.} For real $t$ and $\lambda>0$ one has $(1-|t|/\lambda)^+=\int_{\mathbb{R}}\mathfrak{f}_\lambda(\theta)
e(\theta t)\,\mathrm{d}\theta$, where $\mathfrak{f}_\lambda(\theta):=\lambda\bigl(\sin(\pi\lambda\theta)/(\pi\lambda\theta)
\bigr)^2$ is nonnegative and has the integral $1$. The three factors of $\mathfrak{w}$ are of this form, with
$t=g$, $t=\ell$ and $t=\ell-\ell_0=\ell-\mathfrak{j}Drg$, and $\mathfrak{w}(n_1,n_2)$ vanishes unless $n_1$ lies in
the set $\mathcal{J}_1$ of the integers with $|\ell_1+R_0n_1|<L$ and $n_2$ in the set $\mathcal{J}_2$ of the integers
with $|g_1+G_1n_2|<Z$. So the sum \eqref{eq:Hdouble} is a mean, with a nonnegative weight of total mass $1$, of
numbers of modulus $1$ times sums \eqref{eq:Hsum} over $\mathcal{J}_1$ and $\mathcal{J}_2$, with the modulus
$r_{\mathrm c}$, the classes $y_1$, $y_2$ modulo $M_{\mathrm c}=\operatorname{rad}(r_{\mathrm c})$, the series
$\tilde\Psi_p$ and real twists $\alpha_1$, $\alpha_2$. By \eqref{eq:HR0}, the sets $\mathcal{J}_1$ and $\mathcal{J}_2$
have at most $N_1:=4L/R_0$ and at most $N_2:=4Z/G_1$ elements.

\emph{Application of Lemma~\textup{\ref{lem:Htwo}}.} We apply the lemma with $r=r_{\mathrm c}$, $v=1/u$ and $\kappa=0$;
its hypotheses on the primes hold because $p>3k\ge\max\{11,2u\}$, and the exponents $2s_p-\gamma_p-\rho_p$ are at
least $2$. Let $\rho_{\mathrm c}$ be the product of the numbers $p^{\rho_p}$ over $p\in\mathcal{C}$; then
$r_{\mathrm c}=A^2/(R_0\rho_{\mathrm c})$ and $\rho_{\mathrm c}\le|r|\le H\le\frac14X$. As $A^2=4XL$, we have
$N_1\le r_{\mathrm c}$. Further, $R_0/G_1=\mathfrak{j}_{\mathrm c}\le\mathfrak{j}$ and $ZH\le q_D/(2Y)$, so that
$4Z\rho_{\mathrm c}R_0/G_1\le2A/Y\le A^2$, that is, $N_2\le r_{\mathrm c}$. If $\iota=2$, then
\[
\frac{N_1^2}{N_2\,r_{\mathrm c}}=\frac{L\,\rho_{\mathrm c}\,G_1}{XZ\,R_0}\le\frac{LH}{XZ}\le1,\qquad
\frac{M_{\mathrm c}^5N_2}{N_1^2\,r_{\mathrm c}}=\frac{M_{\mathrm c}^5Z\,R_0^3\rho_{\mathrm c}}{16XL^3\,G_1}\le
\frac{m^5ZH\,(\mathfrak{j}G_0)^6}{16XL^3}\le1,
\]
by the hypothesis $HL\le XZ$, by \eqref{eq:HR0} and by the choice of $G_0$. So the sum \eqref{eq:Hdouble} is at most
\[
22\,M_{\mathrm c}X^{\frac\omega2}\log(3A^2)\,N_1^{\frac12}N_2^{\frac34}r_{\mathrm c}^{\frac14}\quad(\iota=1),\qquad
25\,M_{\mathrm c}^{\frac12}X^{\frac\omega2}\log(3A^2)\,N_1^{\frac7{10}}N_2^{\frac9{10}}r_{\mathrm c}^{\frac1{10}}
\quad(\iota=2).
\]
We multiply by $\pi^4X^2/A^2$, by $d_{\mathrm n}\mathfrak{j}_{\mathrm n}d_{\mathrm c}$ and by the numbers
$A_{\mathrm n}^2/F$, $A_{\mathrm n}^2/d_{\mathrm n}$ and $M_{\mathrm c}$ of the classes $g_1$, $\ell_1$ and $y_2$.
For $\iota=1$ the powers of $A_{\mathrm n}$, $d_{\mathrm c}$, $d_\tau$ and $\rho_{\mathrm c}$ that result are
\[
\frac{A_{\mathrm n}^4d_{\mathrm c}}{F}\,R_0^{-\frac12}G_1^{-\frac34}(R_0\rho_{\mathrm c})^{-\frac14}
=\frac{A_{\mathrm n}}{F}\,\Bigl(\frac{d_{\mathrm c}}{d_\tau}\Bigr)^{\frac14}d_\tau^{-\frac12}\rho_{\mathrm c}^{-\frac14}
\le\mathfrak{j}_{\mathrm n}\mathfrak{j}_{\mathrm c}\,(r,q_D),
\]
by \eqref{eq:HAn}, and as $X^2A^{-2}(4L)^{1/2}A^{1/2}=X^{5/4}(4L)^{-1/4}$, the contribution of the pattern to
\eqref{eq:Hmain} is at most
\[
c_{10}\,X^{\frac54+\frac\omega2}L^{-\frac14}Z^{\frac34}\log(3X)\,M_{\mathrm c}^2\,\mathfrak{j}_{\mathrm n}^2
\mathfrak{j}_{\mathrm c}\,(r,q_D)\le c_{10}\,Z\,X\,(r,q_D)\,\mathcal{E}_1^\flat\log(3X).
\]
For $\iota=2$ the powers are
\[
\frac{A_{\mathrm n}^4d_{\mathrm c}}{F}\,R_0^{-\frac7{10}}G_1^{-\frac9{10}}(R_0\rho_{\mathrm c})^{-\frac1{10}}
=\frac{A_{\mathrm n}^{3/5}}{F}\,\Bigl(\frac{d_{\mathrm c}}{d_\tau}\Bigr)^{\frac15}d_\tau^{-\frac7{10}}
\rho_{\mathrm c}^{-\frac1{10}}\le\bigl(\mathfrak{j}_{\mathrm n}(r,q_D)\bigr)^{\frac35}\mathfrak{j}_{\mathrm c}^{\frac15},
\]
and $X^2A^{-2}(4L)^{7/10}A^{1/5}=X^{11/10}(4L)^{-1/5}$, so that the contribution is at most
\[
c_{10}\,X^{\frac{11}{10}+\frac\omega2}L^{-\frac15}Z^{\frac9{10}}\log(3X)\,M_{\mathrm c}^{\frac32}\,
\mathfrak{j}_{\mathrm n}^{\frac85}\mathfrak{j}_{\mathrm c}^{\frac15}\,(r,q_D)\le c_{10}\,Z\,X\,(r,q_D)\,
\mathcal{E}_2^\flat\log(3X).
\]
As there are at most $(k+1)^J$ patterns, and $\log(3X)\ll X^\varepsilon$, this proves \eqref{eq:Hmain}, and the lemma.
\end{proof}

\begin{corollary}\label{cor:Hcancel}
Let $3\le D\le k-2$ and $\iota\in\{1,2\}$. Suppose that $U\ge D-\frac12$ and $U/(D+1)+\vartheta<1$, and, if $\iota=2$,
that
\begin{equation}\label{eq:Hcond}
U+(2D+1)\vartheta\le D+\tfrac12\qquad\text{and}\qquad\vartheta\le\frac1{16D}.
\end{equation}
Suppose that $0<\omega\le1$, and that every prime factor of $m$ lies in $(3k,X^\omega]$. Put $U_1:=U/(D+1)$, let $E_1$
and $E_2$ be as in Corollary~\ref{cor:Amv} and $E_6$ as in Corollary~\ref{cor:Acancel}, and put
\[
E_{5,1}^{\mathrm H}:=D+1-U+\eta_{D,1}^{\mathrm H}(U)-\tfrac14(9D+7)\vartheta,\qquad
E_{5,2}^{\mathrm H}:=D+1-U+\eta_{D,2}^{\mathrm H}(U)-\tfrac1{10}(17D+14)\vartheta .
\]
Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon+\omega-\varrho},\qquad\text{where}\quad
\varrho:=\frac{\min\{1,E_1,E_2,E_{5,\iota}^{\mathrm H},E_6\}-2\vartheta}{D(D+1)}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
We follow the proofs of Corollaries~\ref{cor:Acancel} and~\ref{cor:Fcancel}. We may suppose that $E_6>0$ and
$(D+1)A\le X$; then $m\le X$, and
\begin{equation}\label{eq:Hsizes}
X^{U_1}\le A\le X^{U_1+\vartheta},\qquad q_D\le X^{U_1},\qquad Y\ge\tfrac D{D+1}\cdot\tfrac XA\ge\tfrac12X^{1-U_1-\vartheta},
\qquad L\ge\tfrac14X^{2U_1-1},
\end{equation}
by \eqref{eq:Asizes}. As $Y\ge4$ and $D\ge3$, we have $Y^{D-1}\ge16$, and therefore $\frac18Y^{D-1}\le Z\le\frac14
Y^{D-1}$. Moreover $U_1\ge\frac58$, and $\mathfrak{j}\le m^D$.

Let $\iota=2$. We verify the hypothesis $HL\le XZ$ of Lemma~\ref{lem:Hcancel}. As $H\le2X^{U_1}Y^{-D}$, $L=A^2/(4X)$
and $Z\ge\frac18Y^{D-1}$, it suffices that $4X^{U_1}A^2\le X^2Y^{2D-1}$, and by \eqref{eq:Hsizes} this holds if
$4(\frac43)^{2D-1}X^{U_1}A^{2D+1}\le X^{2D+1}$. Here $X^{U_1}A^{2D+1}\le X^{2U+(2D+1)\vartheta}\le X^{2D+1}m^{-2D-1}$, by
the first condition in \eqref{eq:Hcond}, and $4(\frac43)^{2D-1}\le m^{2D+1}$, as $m>3k$.

So Lemma~\ref{lem:Hcancel} applies in both cases. The factor $m^{2/(D(D+1))}$ is $X^{2\vartheta/(D(D+1))}$, the first
four terms in the lemma are $\ll X^{-E}$ with $E$ equal to $1$, $E_1$, $E_2+1-U_1$ and $E_2$, and the fifth is
$\ll X^{-E_6}$, as in the proof of Corollary~\ref{cor:Acancel}; and, as there,
\[
\frac{q_D}{Y^DX}\le\frac3{\mathfrak{j}}\,X^{U-D-1}\prod_{p\mid m}p^{j_p}.
\]
By \eqref{eq:Hsizes}, we have $L^{-1}\le4X^{-a}$ and $Z^{-1}\le2^{D+2}X^{-b+(D-1)\vartheta}$, with $a:=2U_1-1$ and
$b:=(D-1)(1-U_1)$. In the product of the bound for $q_D/(Y^DX)$ and the first term of $\mathcal{E}_1^{\mathrm H}$ a
prime $p\mid m$ occurs with the exponent $j_p+\min\{j_p,s_p\}+2$, which is at most $2D+2$: if $e_p\ge1$, then
$j_p\le D$, and if $e_p=0$, then $j_p=D+1$ and $s_p=1$. As $\frac14(a+b-1)=\eta_{D,1}^{\mathrm H}(U)$, the first term of
$\mathcal{E}_1^{\mathrm H}$ therefore contributes $\ll X^{-E}$ with
\[
E=D+1-U+\eta_{D,1}^{\mathrm H}(U)-\tfrac\omega2-\bigl(2D+2+\tfrac14(D-1)\bigr)\vartheta=E_{5,1}^{\mathrm H}-\tfrac\omega2 .
\]
For $\iota=2$ the exponent of $p$ is $j_p+\frac35\min\{j_p,s_p\}+\frac32$, which is at most $\frac85D+\frac32$ in both
cases, and $\frac1{10}(2a+b-1)=\eta_{D,2}^{\mathrm H}(U)$; so the first term of $\mathcal{E}_2^{\mathrm H}$ contributes
$\ll X^{-E}$ with
\[
E=D+1-U+\eta_{D,2}^{\mathrm H}(U)-\tfrac\omega2-\bigl(\tfrac85D+\tfrac32+\tfrac1{10}(D-1)\bigr)\vartheta=
E_{5,2}^{\mathrm H}-\tfrac\omega2 .
\]
It remains to show that the other terms of $\mathcal{E}_\iota^{\mathrm H}$ do not exceed a constant multiple of the
first; the constants may depend on $D$. We use that
\begin{equation}\label{eq:HZL}
Z\le XL,\qquad L\le2^{D}XZ,\qquad ZH\le3L .
\end{equation}
Indeed, $Z\le\frac14(X/A)^{D-1}$ and $XL=\frac14A^2$, and $A^{D+1}\ge X^{U}\ge X^{D-1}$. Next, by \eqref{eq:Hsizes},
\[
\frac L{XZ}\le\frac{2A^2}{X^2Y^{D-1}}\le2^{D}X^{(D+1)(U_1+\vartheta-1)}\le2^{D}.
\]
Finally, $ZH\le q_D/(2Y)\le A/(2Y)$, and $A/(2Y)\le\frac23A^2/X\le3L$.

Let $\iota=1$. By the first two inequalities in \eqref{eq:HZL}, the terms $\mathfrak{j}^2L^{-1/2}$ and
$\mathfrak{j}^2Z^{-1/2}$ are at most a constant multiple of $X^{1/4}(LZ)^{-1/4}\mathfrak{j}^2$. The last term is
$X\mathfrak{j}^2/A^2=\mathfrak{j}^2/(4L)$, and the inequality $L^{-1}\le X^{1/4}(LZ)^{-1/4}$ follows, up to a constant,
from $Z\le XL$ and $L\ge\frac14$.

Let $\iota=2$; now the first term contains $\mathfrak{j}^{8/5}$ only, and $\mathfrak{j}^{2/5}\le X^{2D\vartheta/5}$. It
suffices to show that the numbers
\[
\mathfrak{j}^{\frac25}L^{-\frac12},\qquad\mathfrak{j}^{\frac25}Z^{-\frac12},\qquad
\mathfrak{j}^{\frac25}\Bigl(\frac{m^5ZH}{XL^3}\Bigr)^{\frac16},\qquad\mathfrak{j}^{\frac25}L^{-1}
\]
are at most constant multiples of $X^{1/10}L^{-1/5}Z^{-1/10}$. For the first and the fourth this follows from
$\mathfrak{j}^4Z\le16XL^3$, which holds because $Z\le XL$ and $\mathfrak{j}^4\le X^{4D\vartheta}\le X^{1/2}\le16L^2$,
by \eqref{eq:Hcond} and $U_1\ge\frac58$. For the third, the thirtieth powers are to be compared: by \eqref{eq:HZL},
one has $\mathfrak{j}^{12}m^{25}Z^8H^5\le243\,\mathfrak{j}^{12}m^{25}X^3L^8$, and
$\mathfrak{j}^{12}m^{25}\le X^{(12D+25)\vartheta}\le X^{4}$, while $L\ge\frac14$; so
$\mathfrak{j}^{12}m^{25}Z^8H^5\ll X^8L^9$. For the second we have to show that $\mathfrak{j}^4L^2\ll XZ^4$. By
\eqref{eq:Hsizes}, the quotient $\mathfrak{j}^4L^2/(XZ^4)$ is at most a constant times $X^{\varpi}$ with
\[
\varpi:=4D\vartheta+2(2U_1+2\vartheta-1)-1-4(D-1)(1-U_1-\vartheta)=\frac{4D}{D+1}\Bigl(U-D-\frac34+\frac1{4D}\Bigr)+8D\vartheta ,
\]
and the first condition in \eqref{eq:Hcond} gives $\varpi\le\frac{4D}{D+1}\bigl(\vartheta-\frac14+\frac1{4D}\bigr)$,
which is negative, as $\vartheta\le\frac1{16D}$.
\end{proof}

\subsubsection{Remarks}\label{ss:Hremarks}
\begin{remark}\label{rem:Hfurther}
More can be saved along these lines. First, a differencing step in which both variables are shifted makes use of both
lengths. Applied to sums with unit Hessians and followed by the completion, it leads to the exponents
$(\frac12,\frac12,\frac13)$ in place of the exponents $(\frac12,\frac34,\frac14)$ of Lemma~\ref{lem:Htwo}(i); and
preceded by one step in the first variable, to the exponents $(\frac{11}{16},\frac{13}{16},\frac18)$, that is, to the
saving $\frac1{16}(3a+3b-2)$ in place of $\eta_{D,2}^{\mathrm H}=\frac1{10}(2a+b-1)$, which would lower the constant by
a further $0.0012$. For the phase that arises after one step in the first variable, which is of the shape
$\ell^{w-1}g^{1-w}$, the Hessian of the difference in a direction $(c_1,c_2)$ is, however, the binary quadratic form
$(w-1)^2\bigl(-2(w-1)(w-2)c_1^2+4w(w-2)c_1c_2-2w(w-1)c_2^2\bigr)$ in suitable coordinates, whose discriminant is $2u-1$
times a square. At the primes modulo which $2u-1$ is a square there are therefore two directions of the shift for
which the Hessian is not a unit; they require an estimate of Airy type in two variables, as in Lemma~\ref{lem:Aairy}
for one variable. This is carried out in \S\ref{s:appI}. Secondly, the research note mentioned at the beginning of
this section applies a similar argument to the sums $\mathcal{S}$ themselves, with the shift of a Weyl difference as
the second variable; this concerns the saving function near $U=2$, and it is carried out in \S\ref{s:appN}.
\end{remark}

\subsection{A difference in both variables}\label{s:appI}
In \S\ref{s:appH} the sums over the two frequencies $\ell$ and $g$ are differenced in the variable $\ell$ only.
After one such step the phase at a core prime is, to first order, a multiple of $\ell^{w-1}g^{1-w}$ with $w=1/u$, a
function of the quotient $g/\ell$, and its Hessian is a unit. A second differencing step in which both variables are
shifted by multiples of one modulus makes use of both lengths (Remark~\ref{rem:Hfurther}); steps of this kind are used
in the research note that is cited in \S\ref{s:appH}, for a restricted set of primes. The phase that results is
the derivative of $\ell^{w-1}g^{1-w}$ in the direction of the shift, and at the primes modulo which $2u-1$ is a square
its Hessian vanishes modulo $p$ for two directions. In this section we show that in these directions the phase has a
fold: the Hessian has rank one, and the third derivative along its kernel is a unit (Lemma~\ref{lem:Ishift}). At a fold
the complete sums in two variables are products of a Gauss sum and a sum in one variable of the kind that is treated in
Lemma~\ref{lem:Aairy} (Lemma~\ref{lem:Ifold}), and in the completion of the differenced sums the folds cost an additive
term only, in which the shorter of the two lengths occurs (Lemma~\ref{lem:Icomp}). No condition is imposed on the primes.
The result is Theorem~\ref{thm:Ilimit}.

\subsubsection{The result}\label{ss:Iresult}
For an integer $D\ge3$ and real numbers $U$ and $t$ put $U_1:=U/(D+1)$, $T:=D(D+1)t$, $a:=2U_1-1$ and
$b:=(D-1)(1-U_1)$, as in \S\ref{ss:Hresult}, and
\begin{equation}\label{eq:Ieta}
\begin{aligned}
\eta_D^{\mathrm I}(U):=\min\Bigl\{&\frac{3a+3b-2}{16},\ \frac{a+2b-1}6,\ \frac{13a+b-2}{56},\\
&\frac{6a+b-1}{26},\ \frac{10-5a-5b}8,\ \frac b4\Bigr\}.
\end{aligned}
\end{equation}
With $x:=1-U_1$ the six terms are
\begin{equation}\label{eq:Iterms}
\begin{gathered}
\frac{1+3(D-3)x}{16},\qquad\frac{(D-2)x}3,\qquad\frac{11+(D-27)x}{56},\\
\frac{5+(D-13)x}{26},\qquad\frac{5(1-(D-3)x)}8,\qquad\frac{(D-1)x}4 ;
\end{gathered}
\end{equation}
they are nonnegative for $D\le U\le D+1$, that is, for $0\le x\le1/(D+1)$, and one has $a-b=U-D$. Let
\begin{equation}\label{eq:Iphi}
\begin{gathered}
\phi_{D,1}^{\mathrm I}(t):=\frac{(D+1)(19D+8-16T)}{19D+7},\qquad
\phi_{D,2}^{\mathrm I}(t):=(D+1)\Bigl(1-\frac{3T}{4D+1}\Bigr),\\
\phi_{D,3}^{\mathrm I}(t):=\frac{(D+1)(57D+40-56T)}{57D+29},\qquad
\phi_{D,4}^{\mathrm I}(t):=\frac{(D+1)(27D+18-26T)}{27D+13},\\
\phi_{D,5}^{\mathrm I}(t):=\frac{(D+1)(3D+28-8T)}{3D+23},\qquad
\phi_{D,6}^{\mathrm I}(t):=(D+1)\Bigl(1-\frac{4T}{5D+3}\Bigr),\\
\theta_D^{\mathrm I}(t):=\min\Bigl\{\frac{(D+1)(D-1-T)}{D-2},\ (D+1)\Bigl(1-\frac T{2D-1}\Bigr),\
\phi_{D,1}^{\mathrm I}(t),\dots,\phi_{D,6}^{\mathrm I}(t)\Bigr\}.
\end{gathered}
\end{equation}
The number $U=\phi_{D,i}^{\mathrm I}(t)$ is the solution of the equation $D+1-U+e_i(U)=T$, where $e_i(U)$ is the $i$-th
term of \eqref{eq:Ieta}; as the functions $U\mapsto D+1-U+e_i(U)$ are decreasing, the least of the six numbers
$\phi_{D,i}^{\mathrm I}(t)$ is the largest $U$ with $D+1-U+\eta_D^{\mathrm I}(U)\ge T$. For $T\le1$ each of the eight
terms of $\theta_D^{\mathrm I}(t)$ exceeds $D$, and $\theta_D^{\mathrm I}(t)\le\phi_{D,2}^{\mathrm I}(t)\le D+1$ for
$T\ge0$. With $p_D=1/(D(D+1))$ and $\theta^{\mathrm H}$ as in \S\ref{ss:Hresult}, let
$\theta^{\mathrm I}(t):=\theta^{\mathrm H}(t)$ for $\frac1{12}<t\le\frac{41}{191}$,
\[
\theta^{\mathrm I}(t):=\max\bigl\{\theta^{\mathrm H}(t),\ \theta_D^{\mathrm I}(t)\bigr\}\qquad(p_{D+1}<t\le p_D,\ D\ge3),
\]
and
\[
\Lambda^{\mathrm I}:=\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^{\mathrm I}(t)},\qquad
C_0^{\mathrm I}:=2+\log\frac{341}{41}+2\Lambda^{\mathrm I}.
\]
Thus $\theta^{\mathrm I}\ge\theta^{\mathrm H}$ and $C_0^{\mathrm I}\le C_0^{\mathrm H}$.

\begin{theorem}\label{thm:Ilimit}
One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm I}-\mathfrak{c},
\]
where $\mathfrak{c}=0.016152\ldots$ is the number of \eqref{eq:Ec}, and $G^+(k)\le\frac12\bigl(C_0^{\mathrm I}-\mathfrak{c}
+o(1)\bigr)k$ as $k$ tends to infinity through the integers that are not powers of $2$. Here
$C_0^{\mathrm I}=6.216694\ldots$ and $C_0^{\mathrm I}-\mathfrak{c}=6.200542\ldots$.
\end{theorem}

Compared with Theorem~\ref{thm:Hlimit}, the constant decreases by $2(\Lambda^{\mathrm H}-\Lambda^{\mathrm I})=
0.001183\ldots$, from $6.201726\ldots$ to $6.200542\ldots$. The number $\eta_D^{\mathrm I}(U)$ takes the place of the
numbers $\eta_{D,\iota}^{\mathrm H}(U)$. Its first term is the saving of Remark~\ref{rem:Hfurther}, which belongs to the
exponents $(\frac{11}{16},\frac{13}{16},\frac18)$. The second term arises because the shift modulus of the second step
cannot exceed the shorter length; the third and the fourth come from the folds; the fifth comes from frequencies near
the origin at a fold; and the sixth from the frequencies on the coordinate axes. With the first term alone the bands
$D\le400$ would give $0.001209\ldots$ (\S\ref{ss:Hverif}); so the other five terms cost less than $0.00003$. For
$D\le17$ the saving $1/(D(D+1))$ of the band of $D$ now persists up to the point $U-D=(4D-8)/(19D+7)$; for $D=3$ this is
$\frac1{16}$, against $\frac1{19}$ in \S\ref{s:appH}. For larger $D$ the last two terms of \eqref{eq:Ieta} take
over: the saving persists up to $U-D=(D-1)/(5D+3)$ for $18\le D\le27$, and up to $U-D=20/(3D+23)$ for $D\ge28$. For
$D\ge39$ nothing is gained: there $\theta^{\mathrm I}=\theta^{\mathrm H}$ on the band of $D$ (\S\ref{ss:Iverif}), so
that $C_0^{\mathrm H}-C_0^{\mathrm I}$ is the sum of the $36$ entries of Table~\ref{tab:Ibands}.

\begin{table}[ht]
\caption{The contributions $2\delta_D^{\mathrm I}$ to $C_0^{\mathrm H}-C_0^{\mathrm I}$, where $\delta_D^{\mathrm I}$ is
the integral of $(1/\theta^{\mathrm H}(t)-1/\theta^{\mathrm I}(t))/t$ over the band $(p_{D+1},p_D]$, multiplied by
$10^5$. The bands $D\ge39$ contribute nothing (\S\ref{ss:Iverif}).}\label{tab:Ibands}
\small
\begin{tabular}{@{}rrcrrcrr@{}}
\toprule
$D$ & $2\delta_D^{\mathrm I}\cdot10^5$ && $D$ & $2\delta_D^{\mathrm I}\cdot10^5$ && $D$ & $2\delta_D^{\mathrm I}\cdot10^5$\\
\midrule
$3$ & $19.710$ && $15$ & $1.295$ && $27$ & $0.126$\\
$4$ & $22.240$ && $16$ & $1.022$ && $28$ & $0.109$\\
$5$ & $18.903$ && $17$ & $0.807$ && $29$ & $0.090$\\
$6$ & $13.924$ && $18$ & $0.642$ && $30$ & $0.071$\\
$7$ & $10.060$ && $19$ & $0.517$ && $31$ & $0.054$\\
$8$ & $7.396$ && $20$ & $0.421$ && $32$ & $0.040$\\
$9$ & $5.555$ && $21$ & $0.346$ && $33$ & $0.029$\\
$10$ & $4.260$ && $22$ & $0.287$ && $34$ & $0.021$\\
$11$ & $3.330$ && $23$ & $0.240$ && $35$ & $0.014$\\
$12$ & $2.630$ && $24$ & $0.203$ && $36$ & $0.008$\\
$13$ & $2.077$ && $25$ & $0.172$ && $37$ & $0.003$\\
$14$ & $1.642$ && $26$ & $0.147$ && $38$ & $0.000$\\
\midrule
&&&&&& total & $118.393$\\
\bottomrule
\end{tabular}
\end{table}

In terms of the saving function, $\theta^{\mathrm I}$ is obtained as in \S\ref{ss:Hresult}. For
$D\le U\le D+1$ put
\[
c_D^{\mathrm I}(U):=\frac{\min\{1,\,2U_1,\,D-1-(D-2)U_1,\,D+1-U+\eta_D^{\mathrm I}(U),\,(2D-1)(1-U_1)\}}{D(D+1)} ;
\]
these are the numbers (f$^{\mathrm I}$) of Definition~\ref{def:Dsaving} below for $\vartheta=0$. Then the number
$\theta^{\mathrm I}(t)$ is, for $p_{D+1}<t\le p_D$, the largest $U$ at which $\varsigma^\star(U)$ or one of the numbers
$c_{D'}^w(U)$, $c_{D',\iota}^{\mathrm H}(U)$ and $c_{D'}^{\mathrm I}(U)$ is at least $t$.

\subsubsection{Folds}\label{ss:Ifold}
Let $p\ge13$ be a prime, and let $\Psi$ be a power series as in \S\ref{ss:Htwo}, with the coefficients $\alpha_{ab}$.
We write
\[
q_\Psi(\xi):=\alpha_{20}\xi_1^2+\alpha_{11}\xi_1\xi_2+\alpha_{02}\xi_2^2,\qquad
c_\Psi(\xi):=\alpha_{30}\xi_1^3+\alpha_{21}\xi_1^2\xi_2+\alpha_{12}\xi_1\xi_2^2+\alpha_{03}\xi_2^3
\]
for its quadratic and its cubic form, and we say that $\Psi$ is \emph{of fold type} if $p\mid\mathfrak{h}(\Psi)$, the
coefficients $\alpha_{20}$ and $\alpha_{02}$ are units, and $c_\Psi(-\alpha_{11},2\alpha_{20})$ is a unit. These
conditions concern the residues of the coefficients modulo $p$ only, so that they do not depend on the centre of the
expansion; and they are preserved when $Y_1$ and $Y_2$ are multiplied by units, and when $\Psi$ is multiplied by a unit.
If $p\mid\mathfrak{h}(\Psi)$ and $\alpha_{20}$ is a unit, then
\begin{equation}\label{eq:Irank}
q_\Psi(\xi)\equiv\alpha_{20}\Bigl(\xi_1+\frac{\alpha_{11}}{2\alpha_{20}}\,\xi_2\Bigr)^2\pmod p,
\end{equation}
so that modulo $p$ the form $q_\Psi$ has rank one, and the vectors $\kappa$ with $q_\Psi(\xi+\kappa)\equiv q_\Psi(\xi)$
for all $\xi$ are the multiples of $(-\alpha_{11},2\alpha_{20})$. If $\alpha_{02}$ is a unit as well, then
$\alpha_{11}^2\equiv4\alpha_{20}\alpha_{02}$ is a unit, and $(2\alpha_{02},-\alpha_{11})$ is a unit multiple of
$(-\alpha_{11},2\alpha_{20})$ modulo $p$. So the definition is symmetric in the two variables: if $\Psi$ is of fold type,
then so is the series $\Psi(x_2,x_1)$.

\begin{lemma}[local sums at a fold]\label{lem:Ifold}
Let $p\ge13$ be a prime, let $e\ge2$ be an integer, and let $\Psi$ be a power series as above that is of fold type. For
$\lambda\in\mathbb{Z}_p^2$ let $S(\lambda)$ be the sum of Lemma~\textup{\ref{lem:Hlocal}}. Then $S(\lambda)=0$ unless
$\lambda_1\equiv\alpha_{10}\pmod p$. Moreover, for every $\lambda_1\in\mathbb{Z}_p$ with
$\lambda_1\equiv\alpha_{10}\pmod p$ there are a number $\kappa\in\mathbb{Z}_p$ and finitely many pairs $(\varpi_i,d_i)$ of a real number $\varpi_i>0$ and an integer $d_i$ with
$1\le d_i\le e$ such that
\begin{gather*}
|S(\lambda_1,\lambda_2)|\le p^{e/2}\sum_i\varpi_i\,\mathbf 1_{\lambda_2\equiv\kappa\bmod p^{d_i}}\qquad
(\lambda_2\in\mathbb{Z}_p),\\
\sum_i\varpi_ip^{-d_i}\le2p^{e/2-1},\qquad\sum_i\varpi_i\le2p^{(2e+1)/3}.
\end{gather*}
\end{lemma}
\begin{proof}
The proof of the claim in the proof of Proposition~\ref{prop:Apairs} uses the type of the series only to the effect that
its coefficient of degree $2$ is a unit. So it shows the following: \emph{if $\Phi(y_0+y)=\sum_i\beta_iy^i$ has
coefficients in $\mathbb{Z}_p$ and $\beta_2$ is a unit, then the sum of $e((\Phi(x)-\ell x)/p^e)$ over $x$ modulo $p^e$
with $x\equiv y_0\pmod p$ vanishes unless $\ell\equiv\beta_1\pmod p$; otherwise the equation $\Phi'(x)=\ell$ has exactly
one solution $x_\ell\in y_0+p\mathbb{Z}_p$, and the sum equals $p^{e/2}\,\mathfrak{g}\,e\bigl((\Phi(x_\ell)-\ell
x_\ell)/p^e\bigr)$, where $|\mathfrak{g}|=1$ and $\mathfrak{g}$ depends only on $p$, $e$ and $\beta_2$ modulo $p$.}

We apply this to the sum over $x_1$ in $S(\lambda)$, for a fixed residue $x_2\equiv y_2\pmod p$: the series
$x_1\mapsto\Psi(x_1,x_2)$ has the coefficients $\sum_b\alpha_{ab}(x_2-y_2)^b$, which are congruent to $\alpha_{a0}$
modulo $p$, and $\alpha_{20}$ is a unit. Hence $S(\lambda)=0$ unless $\lambda_1\equiv\alpha_{10}\pmod p$. Let
$\lambda_1\equiv\alpha_{10}\pmod p$. For $x_2\in y_2+p\mathbb{Z}_p$ let $x_1^*(x_2)$ be the number
$x_1\in y_1+p\mathbb{Z}_p$ at which the derivative of $\Psi$ with respect to its first variable takes the value
$\lambda_1$, the second variable being $x_2$. Then
\[
S(\lambda)=p^{e/2}\,\mathfrak{g}\sum_{\substack{x_2\bmod p^e\\ x_2\equiv y_2\bmod p}}e\Bigl(\frac{R(x_2)-\lambda_2x_2}{p^e}
\Bigr),\qquad R(x_2):=\Psi\bigl(x_1^*(x_2),x_2\bigr)-\lambda_1x_1^*(x_2),
\]
where $\mathfrak{g}$ is a number of modulus $1$ that does not depend on $x_2$. Put $\xi:=x_1^*(y_2+y)-y_1$. The
equation for $\xi$ is
\[
(\alpha_{10}-\lambda_1)+2\alpha_{20}\xi+\alpha_{11}y+3\alpha_{30}\xi^2+2\alpha_{21}\xi y+\alpha_{12}y^2+\dots=0,
\]
where the terms that are not written have degree at least $3$ in $(\xi,y)$. As $\alpha_{10}-\lambda_1\in p\mathbb{Z}_p$
and $2\alpha_{20}$ is a unit, its solution is a power series $\xi(y)=\sum_{l\ge0}\xi_ly^l$ with coefficients in
$\mathbb{Z}_p$ and $\xi_0\in p\mathbb{Z}_p$ (compare the proof of Lemma~\ref{lem:Hcancel}), and
\[
\xi_1\equiv\kappa_1:=-\frac{\alpha_{11}}{2\alpha_{20}},\qquad
\xi_2\equiv-\frac{3\alpha_{30}\kappa_1^2+2\alpha_{21}\kappa_1+\alpha_{12}}{2\alpha_{20}}\pmod p.
\]
Hence $R(y_2+y)=\sum_{l\ge0}\rho_ly^l$ is a power series with coefficients in $\mathbb{Z}_p$. Its derivative is the
derivative of $\Psi$ with respect to its second variable at the point $(y_1+\xi(y),y_2+y)$, because the derivative
with respect to the first variable equals $\lambda_1$ at this point. This gives
\[
\sum_{l\ge1}l\rho_ly^{l-1}\equiv\alpha_{01}+(\alpha_{11}\kappa_1+2\alpha_{02})\,y+\bigl(\alpha_{11}\xi_2+\alpha_{21}
\kappa_1^2+2\alpha_{12}\kappa_1+3\alpha_{03}\bigr)y^2\pmod{p,\ y^3}.
\]
Here $\alpha_{11}\kappa_1+2\alpha_{02}=\mathfrak{h}(\Psi)/(2\alpha_{20})$, and, as $\alpha_{11}=-2\alpha_{20}\kappa_1$,
the coefficient of $y^2$ is congruent to $3c_\Psi(\kappa_1,1)$. So $\rho_2\equiv0\pmod p$, and
$\rho_3\equiv c_\Psi(\kappa_1,1)=c_\Psi(-\alpha_{11},2\alpha_{20})/(2\alpha_{20})^3$ is a unit. Let
$G(y):=\sum_{l\ge2}\rho_ly^l$. In the notation of Lemma~\ref{lem:Aairy} we have
\[
|S(\lambda)|=p^{e/2}\,|S_G(\lambda_2-\rho_1)|,
\]
and that lemma, applied to $G$, gives the assertion with $\kappa:=\rho_1+\lambda_*$.
\end{proof}

In the following lemma the sums are sums \eqref{eq:Hsum} without twists. For the primes at which the Hessian is a unit
no hypothesis on $\nabla\Psi_p$ is made.

\begin{lemma}[completion in two variables]\label{lem:Icomp}
Let $r>1$ be an integer whose prime factors are at least $13$, with $\epsilon_p:=v_p(r)\ge2$ for every prime $p\mid r$,
and put $M:=\operatorname{rad}(r)$. Let $y_1$, $y_2$ be integers, and for every prime $p\mid M$ let $\Psi_p$ be a power
series with coefficients in $\mathbb{Z}_p$ on the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ such that
$\mathfrak{h}(\Psi_p)$ is a unit or $\Psi_p$ is of fold type. Let $\mathcal{D}$ be the set of the primes of the second
kind, and
\[
F:=\prod_{p\in\mathcal{D}}2\,p^{\,\epsilon_p/6+1/3} .
\]
Let $N_1,N_2\ge1$ be real numbers, and let $\mathcal{J}_1$ and $\mathcal{J}_2$ be sets of at most $N_1$ and at most
$N_2$ consecutive integers. Then, with $\mathcal{L}:=2+\log r$,
\begin{align*}
\Bigl|\sum_{\substack{n_1\in\mathcal{J}_1,\ n_2\in\mathcal{J}_2\\ n_i\equiv y_i\bmod M}}\ \prod_{p\mid M}
e\Bigl(\frac{\Psi_p(n_1,n_2)}{p^{\epsilon_p}}\Bigr)\Bigr|\le{}&2^{|\mathcal{D}|}\mathcal{L}^2\Bigl(\frac r{M^2}+
\frac{2\max\{N_1,N_2\}}M\Bigr)\\
&+\frac{2F\mathcal{L}\min\{N_1,N_2\}}M+\frac{4F\,N_1N_2}r .
\end{align*}
\end{lemma}
\begin{proof}
By the symmetry of the hypotheses we may suppose that $N_2\le N_1$. Let $\psi(n)$ be the summand for
$n\equiv y\pmod M$, and $0$ for the other $n\in\mathbb{Z}^2$. As in part (a) of the proof of Lemma~\ref{lem:Htwo}, the
sum of the lemma is $\sum_\lambda\widehat\psi(\lambda)G_1(\lambda_1/r)G_2(\lambda_2/r)$, where $\lambda$ runs over the
pairs of integers in $(-\frac12r,\frac12r]$, where $|G_i(\zeta)|\le\min\{N_i+1,1/(2|\zeta|)\}$, and where
$r|\widehat\psi(\lambda)|$ is the product over $p\mid M$ of the numbers $p^{-\epsilon_p}|S_p(\bar u_p\lambda)|$; here
$S_p$ is the sum of Lemma~\ref{lem:Hlocal} for $\Psi_p$ and $e=\epsilon_p$, and $\bar u_p$ is the inverse of
$r/p^{\epsilon_p}$ modulo $p^{\epsilon_p}$. We claim that for every prime $p\mid M$ there is a residue $a_p$ modulo
$p$ such that $S_p(\bar u_p\lambda)=0$ unless $\lambda_1\equiv a_p\pmod p$, and that for every integer
$\lambda_1\equiv a_p\pmod p$ there are a residue $\kappa_p$ modulo $p^{\epsilon_p}$ and pairs $(w_{p,i},d_{p,i})$ of a
real number $w_{p,i}>0$ and an integer $d_{p,i}$ with $1\le d_{p,i}\le\epsilon_p$ such that
\begin{equation}\label{eq:Ilocal}
p^{-\epsilon_p}|S_p(\bar u_p\lambda)|\le\sum_iw_{p,i}\,\mathbf 1_{\lambda_2\equiv\kappa_p\bmod p^{d_{p,i}}}
\qquad(\lambda_2\in\mathbb{Z})
\end{equation}
and
\[
\sum_iw_{p,i}\,p^{-d_{p,i}}\le\frac{c_p}p,\qquad\sum_iw_{p,i}\le f_p,\qquad\text{with}\quad
(c_p,f_p):=\begin{cases}(2,\ 2p^{\,\epsilon_p/6+1/3})&(p\in\mathcal{D}),\\ (1,\ 1)&(p\notin\mathcal{D}).\end{cases}
\]
For $p\notin\mathcal{D}$ this follows from Lemma~\ref{lem:Hlocal}, with the single pair $(1,1)$: the left hand side of
\eqref{eq:Ilocal} is $1$ if $\bar u_p\lambda\equiv\nabla\Psi_p\pmod p$, and $0$ otherwise. For $p\in\mathcal{D}$ it
follows from Lemma~\ref{lem:Ifold}, with $w_{p,i}:=\varpi_ip^{-\epsilon_p/2}$ for the pairs $(\varpi_i,d_i)$ that
belong to $\bar u_p\lambda_1$, and with $\kappa_p$ the residue of $\kappa$ divided by $\bar u_p$.

Let $a$ be the residue modulo $M$ with $a\equiv a_p\pmod p$ for all $p$; then $\widehat\psi(\lambda)=0$ unless
$\lambda_1\equiv a\pmod M$. Fix an integer $\lambda_1\equiv a\pmod M$. Multiplying out the product of the right hand
sides of \eqref{eq:Ilocal} we find, as in the proof of Lemma~\ref{lem:Acomp}, that $r|\widehat\psi(\lambda)|$ is at most
the sum, over the tuples $\mathbf i=(i_p)_{p\mid M}$, of $w_{\mathbf i}\mathbf 1_{\lambda_2\equiv\kappa_{\mathbf i}\bmod
Q_{\mathbf i}}$, where $w_{\mathbf i}$ is the product of the numbers $w_{p,i_p}$, the number $Q_{\mathbf i}$ is the
product of the numbers $p^{d_{p,i_p}}$, a divisor of $r$, and $\kappa_{\mathbf i}$ is a residue modulo
$Q_{\mathbf i}$. By the inequality in the
proof of Lemma~\ref{lem:Acomp}, for $Q\mid r$ and every residue $\kappa$ one has
\[
\sum_{\substack{|\lambda_2|\le r/2\\ \lambda_2\equiv\kappa\bmod Q}}\min\Bigl\{N_2+1,\frac r{2|\lambda_2|}\Bigr\}\le
2N_2+\frac rQ\,\mathcal{L},
\]
and the same holds for $\lambda_1$ and $N_1$. Therefore, for the integer $\lambda_1$ that was fixed,
\begin{align*}
r\sum_{\lambda_2}|\widehat\psi(\lambda)||G_2(\lambda_2/r)|&\le\sum_{\mathbf i}w_{\mathbf i}\Bigl(2N_2+
\frac r{Q_{\mathbf i}}\mathcal{L}\Bigr)\\
&=2N_2\prod_{p\mid M}\sum_iw_{p,i}+r\mathcal{L}\prod_{p\mid M}\sum_iw_{p,i}p^{-d_{p,i}}
\le2N_2F+\frac{2^{|\mathcal{D}|}r\mathcal{L}}M,
\end{align*}
and the sum of $|G_1(\lambda_1/r)|$ over the integers $\lambda_1\equiv a\pmod M$ with $|\lambda_1|\le\frac12r$ is at
most $2N_1+r\mathcal{L}/M$. So the sum of the lemma is at most
\[
\frac1r\Bigl(2N_1+\frac{r\mathcal{L}}M\Bigr)\Bigl(2N_2F+\frac{2^{|\mathcal{D}|}r\mathcal{L}}M\Bigr)
=\frac{4FN_1N_2}r+\frac{2\cdot2^{|\mathcal{D}|}\mathcal{L}N_1}M+\frac{2F\mathcal{L}N_2}M+
\frac{2^{|\mathcal{D}|}\mathcal{L}^2r}{M^2},
\]
which is the assertion.
\end{proof}

\subsubsection{The derivatives of the phase in a direction}\label{ss:Ishift}
For a rational number $w$ let
\[
Q_w(\gamma_1,\gamma_2):=-2(w-1)(w-2)\,\gamma_1^2+4w(w-2)\,\gamma_1\gamma_2-2w(w-1)\,\gamma_2^2 .
\]
The discriminant of this form is $16w(2-w)$; for $w=1/u$ it is $(4/u)^2(2u-1)$.

\begin{lemma}[shifted phases]\label{lem:Ishift}
Let $u\ge2$ be an integer, let $p\ge13$ be a prime with $p>2u$, and put $w:=1/u$. Let $\Phi$ be a power series as in
\S\ref{ss:Htwo}, with coefficients $\alpha_{ab}$, that has full bitype $(w-1,1-w)$ and order $4$, with constants $A$,
$B_1$ and $B_2$. Let $c_1,c_2\in\mathbb{Z}_p$, not both divisible by $p$, and let $\Phi^c$ be a power series on the same
bidisk, with coefficients $\beta_{ab}\in\mathbb{Z}_p$, such that
\begin{equation}\label{eq:Idir}
\beta_{ab}\equiv c_1(a+1)\,\alpha_{a+1,b}+c_2(b+1)\,\alpha_{a,b+1}\pmod p\qquad(2\le a+b\le3).
\end{equation}
Then
\[
\mathfrak{h}(\Phi^c)\equiv A^2B_1^2B_2^2\,(w-1)^2\,Q_w(c_1B_1,c_2B_2)\pmod p,
\]
and if this number is not a unit, then $\Phi^c$ is of fold type. If $p$ divides $c_1$ or $c_2$, it is a unit.
\end{lemma}
\begin{proof}
Put $\mu:=w-1$ and $\gamma_i:=c_iB_i$. The numbers $\mu-1$, $\mu$, $\mu+1$ and $\mu+2$ are $1/u$ times $1-2u$, $1-u$,
$1$ and $1+u$, so that they are units, as $p>2u$; so are $2$, $3$ and $u$; and $\gamma_1$, $\gamma_2$ are not both
divisible by $p$. Let
\[
\mathcal{G}(X_1,X_2):=\gamma_1\frac{\partial}{\partial X_1}\bigl(X_1^{\mu}X_2^{-\mu}\bigr)+\gamma_2
\frac{\partial}{\partial X_2}\bigl(X_1^{\mu}X_2^{-\mu}\bigr)=\mu\,X_1^{\mu-1}X_2^{-\mu-1}(\gamma_1X_2-\gamma_2X_1),
\]
expanded in powers of $X_1-1$ and $X_2-1$ by the binomial series. By \eqref{eq:Hbitype} and \eqref{eq:Idir}, the
coefficients $\beta_{ab}$ with $2\le a+b\le3$ are congruent modulo $p$ to those of the series
$A\,\mathcal{G}(1+B_1Y_1,1+B_2Y_2)$. Neither the factor $A$ nor the substitution $X_i-1=B_iY_i$ affects the property of
being of fold type, and together they multiply the number $\mathfrak{h}$ by $A^2B_1^2B_2^2$. So it suffices to consider
the quadratic form $q$ and the cubic form $c$ of $\mathcal{G}$ at the point $(1,1)$, which are forms with coefficients
in $\mathbb{Z}_p$.

The function $\mathcal{G}$ is homogeneous of degree $-1$, so that $\mathcal{G}(X_1,X_2)=X_1^{-1}g(X_2/X_1)$ with
\[
g(t):=\mathcal{G}(1,t)=\mu\bigl(\gamma_1t^{-\mu}-\gamma_2t^{-\mu-1}\bigr).
\]
Write $g_j:=g^{(j)}(1)$; thus
\begin{gather*}
g_0=\mu(\gamma_1-\gamma_2),\qquad g_1=\mu\bigl(-\mu\gamma_1+(\mu+1)\gamma_2\bigr),\\
g_2=\mu(\mu+1)\bigl(\mu\gamma_1-(\mu+2)\gamma_2\bigr),\qquad
g_3=-\mu(\mu+1)(\mu+2)\bigl(\mu\gamma_1-(\mu+3)\gamma_2\bigr).
\end{gather*}
For a vector $\kappa=(\kappa_1,\kappa_2)$ put $\delta:=\kappa_2-\kappa_1$. Then
\begin{gather*}
\mathcal{G}(1+s\kappa_1,1+s\kappa_2)=\frac1{1+s\kappa_1}\;g\Bigl(\frac{1+s\kappa_2}{1+s\kappa_1}\Bigr),\\
\frac{1+s\kappa_2}{1+s\kappa_1}=1+\delta s-\delta\kappa_1s^2+\delta\kappa_1^2s^3-\cdots,
\end{gather*}
and on expanding in powers of $s$ one finds that the coefficients of $s^2$ and of $s^3$ in the first of these series
are
\begin{equation}\label{eq:Iforms}
q(\kappa)=\tfrac12g_2\,\delta^2-2g_1\,\delta\kappa_1+g_0\,\kappa_1^2,\qquad
c(\kappa)=\tfrac16g_3\,\delta^3-\tfrac32g_2\,\delta^2\kappa_1+3g_1\,\delta\kappa_1^2-g_0\,\kappa_1^3 .
\end{equation}
The substitution $(\kappa_1,\kappa_2)\mapsto(\delta,\kappa_1)$ has determinant $-1$. Hence
$\mathfrak{h}(\mathcal{G})=2g_0g_2-4g_1^2$, and a computation gives
\begin{equation}\label{eq:IP2}
\begin{gathered}
\mathfrak{h}(\mathcal{G})=2\mu^2P_2(\gamma)=(w-1)^2Q_w(\gamma),\qquad\text{where}\\
P_2(\gamma):=-\mu(\mu-1)\gamma_1^2+2(\mu+1)(\mu-1)\gamma_1\gamma_2-\mu(\mu+1)\gamma_2^2 .
\end{gathered}
\end{equation}
This is the first assertion. If $\gamma_2\equiv0$, then $P_2(\gamma)\equiv-\mu(\mu-1)\gamma_1^2$ is a unit, and if
$\gamma_1\equiv0$, then $P_2(\gamma)\equiv-\mu(\mu+1)\gamma_2^2$ is a unit; this is the last assertion.

Suppose now that $p\mid\mathfrak{h}(\mathcal{G})$, so that $g_0g_2\equiv2g_1^2\pmod p$; all congruences that follow are
modulo $p$. We show first that $g_0$, $g_1$ and $g_0+g_1$ are units. If $g_0\equiv0$, then $g_1\equiv0$, that is,
$\gamma_1\equiv\gamma_2$ and $\gamma_2\equiv0$, which is excluded. If $g_1\equiv0$, then $\gamma\equiv\tau(\mu+1,\mu)$
with a unit $\tau$, and $g_0\equiv\mu\tau$, $g_2\equiv-\mu^2(\mu+1)\tau$, so that $\mathfrak{h}(\mathcal{G})\equiv
2g_0g_2\equiv-2\mu^3(\mu+1)\tau^2$ is a unit, a contradiction. If $g_0+g_1\equiv0$, then
$(1-\mu)\gamma_1+\mu\gamma_2\equiv0$, so that $\gamma\equiv\tau(\mu,\mu-1)$ with a unit $\tau$; then
\[
g_0\equiv\mu\tau,\qquad g_1\equiv-\mu\tau,\qquad g_2\equiv\mu(\mu+1)(2-\mu)\tau,\qquad
\mathfrak{h}(\mathcal{G})\equiv-2\mu^3(\mu-1)\tau^2,
\]
and this is a unit, a contradiction again. Next, by \eqref{eq:Iforms} and $\frac12g_2\equiv g_1^2/g_0$,
\[
q(\kappa)\equiv g_0\Bigl(\kappa_1-\frac{g_1}{g_0}\,\delta\Bigr)^2 .
\]
The coefficients of $\kappa_1^2$ and of $\kappa_2^2$ in $q$ are the values
\[
q(1,0)\equiv\frac{(g_0+g_1)^2}{g_0}\qquad\text{and}\qquad q(0,1)\equiv\frac{g_1^2}{g_0},
\]
which are units. The vector $\kappa^0:=(g_1,g_0+g_1)$, for which $\delta=g_0$, satisfies
$q(\xi+\kappa^0)\equiv q(\xi)$ for all $\xi$, and it is not divisible by $p$; by the remark that follows
\eqref{eq:Irank}, it is a unit multiple of the vector that occurs in the definition of the fold type. So it remains to
show that $c(\kappa^0)$ is a unit. By \eqref{eq:Iforms},
\[
c(\kappa^0)=\tfrac16g_3g_0^3-\tfrac32g_2g_0^2g_1+2g_0g_1^3\equiv\tfrac16g_0^2\bigl(g_0g_3-3g_1g_2\bigr),
\]
because $2g_0g_1^3\equiv g_0^2g_1g_2$. A computation gives
\[
g_0g_3-3g_1g_2=2\mu^2(\mu+1)P_3(\gamma),\qquad
P_3(\gamma):=\mu(\mu-1)\gamma_1^2-(2\mu+3)(\mu-1)\gamma_1\gamma_2+\mu(\mu+2)\gamma_2^2,
\]
and one has $P_2(\gamma)+P_3(\gamma)=\gamma_2\bigl(\mu\gamma_2-(\mu-1)\gamma_1\bigr)$. If $P_3(\gamma)\equiv0$, then, as
$P_2(\gamma)\equiv0$, either $\gamma_2\equiv0$, which was excluded above, or $\mu\gamma_2\equiv(\mu-1)\gamma_1$, which
is the case $g_0+g_1\equiv0$ that was excluded as well. So $P_3(\gamma)$ is a unit, and so is $c(\kappa^0)$.
\end{proof}

\subsubsection{Differencing in both variables}\label{ss:Iboth}
In this section $J$ denotes the number of the prime factors of $m$, and for a nonzero pair $k=(k_1,k_2)$ of integers and
a prime $p$ we write $v_p(k):=\min\{v_p(k_1),v_p(k_2)\}$.

\begin{lemma}[a difference in both variables]\label{lem:Iboth}
Let $\omega$, $m$, $u$ and $v=1/u$ be as in Lemma~\textup{\ref{lem:Htwo}}. Let $r'>1$ be a natural number all of whose
prime factors divide $m$, with $\epsilon_p:=v_p(r')\ge2$ for every prime $p\mid r'$, and put
$M':=\operatorname{rad}(r')$. Let $y_1$, $y_2$ be integers, let $\alpha_1$, $\alpha_2$ be real numbers, and for every
prime $p\mid M'$ let $\Phi_p$ be a power series with coefficients in $\mathbb{Z}_p$ on the bidisk
$(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has full bitype $(v-1,1-v)$ and order $4$. Let $N_1,N_2\ge1$ be real
numbers, let $\mathcal{J}_1$ and $\mathcal{J}_2$ be sets of at most $N_1$ and at most $N_2$ consecutive integers, and let
$T$ be the sum \eqref{eq:Hsum}, formed with $r'$, $M'$ and the series $\Phi_p$. Let $C$ be a natural number with
$M'\mid C\mid r'$ and $C\le\min\{N_1,N_2\}$. Then, with $N_+:=\max\{N_1,N_2\}$ and $N_-:=\min\{N_1,N_2\}$,
\[
|T|^2\le288\cdot6^J(2+\log r')^2\,N_1N_2\Bigl(C^2+\frac{r'}C+N_++M'^{\frac13}N_-\Bigl(\frac{r'}C\Bigr)^{\frac16}
+M'^{\frac76}N_1N_2\Bigl(\frac C{r'}\Bigr)^{\frac56}\Bigr).
\]
\end{lemma}
\begin{proof}
Put $K_i:=\lfloor N_i/C\rfloor$, so that $K_i\ge N_i/(2C)$, and for $n=(n_1,n_2)$ let $\xi_n$ be the summand of $T$ if
$n\in\mathcal{J}_1\times\mathcal{J}_2$ and $n\equiv y\pmod{M'}$, and $\xi_n:=0$ otherwise. Then $K_1K_2T$ is the sum
of $\xi_{n+Ck}$ over the pairs $n$ and the pairs $k$ with $0\le k_i<K_i$, in which at most
$(2N_1+1)(2N_2+1)\le9N_1N_2$ pairs $n$ occur. By Cauchy's inequality,
\begin{equation}\label{eq:Iboth1}
|T|^2\le\frac{9N_1N_2}{K_1K_2}\Bigl(4N_1N_2+\sum_{k\ne0}|T_k|\Bigr),\qquad
T_k:=\sum_{n}\xi_{n+Ck}\overline{\xi_n},
\end{equation}
where $k$ runs over the pairs of integers with $|k_i|<K_i$; the term $k=0$ is at most $(N_1+1)(N_2+1)\le4N_1N_2$. As
$M'\mid C$, the sum $T_k$ is, up to a factor of modulus $1$, the sum of
$\prod_pe\bigl((\Phi_p(n+Ck)-\Phi_p(n))/p^{\epsilon_p}\bigr)$ over the pairs $n\equiv y\pmod{M'}$ with $n$ and $n+Ck$ in
$\mathcal{J}_1\times\mathcal{J}_2$; the twists have disappeared.

Let $k\ne0$, and for $p\mid M'$ let $j:=v_p(C)+v_p(k)\ge1$. If $j\le\epsilon_p-2$, the factor of $T_k$ that belongs to
$p$ is $e(\Phi_{p,k}(n)/p^{\epsilon_p-j})$ with $\Phi_{p,k}(x):=p^{-j}(\Phi_p(x+Ck)-\Phi_p(x))$. On expanding
$(Y_1+Ck_1)^a(Y_2+Ck_2)^b$ one finds, as in \textup{(O2)}, that $\Phi_{p,k}$ is a power series on the same bidisk with
coefficients in $\mathbb{Z}_p$, and that these satisfy \eqref{eq:Idir} for all $a,b\ge0$ with $a+b\le3$, with
$c:=Ck\,p^{-j}$ and with the coefficients $\alpha_{ab}$ of $\Phi_p$: the terms that are linear in $Ck$ give the right
hand side of \eqref{eq:Idir}, multiplied by $p^{j}$, and the others are divisible by $p^{2j}$. The pair $c$ is not
divisible by $p$. By Lemma~\ref{lem:Ishift}, the number $\mathfrak{h}(\Phi_{p,k})$ is a unit, or $\Phi_{p,k}$ is of
fold type. If $j\ge\epsilon_p-1$, the factor of $T_k$ at $p$ is constant on the classes of $y_1$ and $y_2$ modulo $p$.
Let $r_k$ be the product of the numbers $p^{\epsilon_p-j}$ over the primes of the first kind, and $P$ the product of the
primes of the second kind. As $C\mid r'$, the number $r_k$ divides $r'/C$; and as $\epsilon_p-j\le1$ for the primes of
the second kind,
\begin{equation}\label{eq:Irk}
r_k\ge\frac{r'}{C\,M'\,\mathfrak{g}(k)},\qquad\text{where}\quad\mathfrak{g}(k):=\prod_{p\mid M'}p^{v_p(k)} .
\end{equation}
If $r_k=1$, we use that $|T_k|\le4N_1N_2$. Let $r_k>1$. Writing $n_i=\tilde y_i+Pn_i'$ as in part (b) of the proof of
Lemma~\ref{lem:Htwo}, we see that $T_k$ is, up to a factor of modulus $1$, a sum of the kind considered in
Lemma~\ref{lem:Icomp}, with the modulus $r_k$, over sets of at most $N_1$ and at most $N_2$ consecutive integers; the
substitution multiplies $Y_1$ and $Y_2$ by the unit $P$, so that the series still have unit Hessians or are of fold
type. With $\mathcal{L}:=2+\log r'$, and with $F_k\le2^JM'^{1/3}r_k^{1/6}$ for the number $F$ of that lemma, we obtain
\[
|T_k|\le2^J\mathcal{L}^2\bigl(r_k+2N_+\bigr)+2^{J+1}M'^{\frac13}\mathcal{L}\,N_-\,r_k^{\frac16}+
4\cdot2^JM'^{\frac13}N_1N_2\,r_k^{-\frac56},
\]
and this holds for $r_k=1$ as well. In the first two terms we use that $r_k\le r'/C$, and in the last one
\eqref{eq:Irk}. The sum of $\mathfrak{g}(k)^{5/6}$ over the pairs $k\ne0$ with $|k_i|<K_i$ is at most
$8\cdot3^JK_1K_2$: the pairs with $k_1k_2\ne0$ for which a given natural number $g$ divides both $k_1$ and $k_2$ number at
most $4K_1K_2/g^2$, and the sum of $g^{-7/6}$ over the natural numbers $g$ all of whose prime factors divide $M'$ is at
most $\prod_{p\mid M'}(1-p^{-7/6})^{-1}\le2^J$; for the pairs with $k_2=0$ one has $\mathfrak{g}(k)\mid k_1$, there
are at most $2K_1/g$ integers $k_1$ in question that are divisible by $g$, and the sum of $g^{-1/6}$ over the numbers $g$
as before is at most $\prod_{p\mid M'}(1-p^{-1/6})^{-1}\le3^J$; and likewise for the pairs with $k_1=0$. Altogether
\[
\sum_{k\ne0}|T_k|\le4K_1K_2\Bigl(2^J\mathcal{L}^2\Bigl(\frac{r'}C+2N_+\Bigr)+2^{J+1}M'^{\frac13}\mathcal{L}\,N_-
\Bigl(\frac{r'}C\Bigr)^{\frac16}\Bigr)+32\cdot6^JM'^{\frac76}N_1N_2\Bigl(\frac C{r'}\Bigr)^{\frac56}K_1K_2 .
\]
We insert this into \eqref{eq:Iboth1} and use that $1/(K_1K_2)\le4C^2/(N_1N_2)$ in the term $4N_1N_2$. This gives the
assertion.
\end{proof}

\begin{lemma}[differencing in the first variable and then in both]\label{lem:Itwo}
Let $\omega$, $m$, $u$, $v$, $r$, $M$, $\epsilon_p$, $y_1$, $y_2$, $\alpha_1$ and $\alpha_2$ be as in
Lemma~\textup{\ref{lem:Htwo}}, and for every prime $p\mid M$ let $\Psi_p$ be a power series with coefficients in
$\mathbb{Z}_p$ on the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has bitype $(v,1-v)$ and order $5$. Let
$N_1$, $N_2$, $\mathcal{J}_1$, $\mathcal{J}_2$ and $S$ be as there. Let $B$ be a natural number with $M\mid B\mid r$ and
$B\le N_1$, and let $C_*\ge1$ be a real number such that
\[
C^+:=\max\{C_*X^\omega,M\}\le\min\{N_1,N_2\}.
\]
Then, with $N_+:=\max\{N_1,N_2\}$ and $N_-:=\min\{N_1,N_2\}$,
\begin{align*}
|S|^2\le{}&48\,BN_1N_2^2+216\cdot12^J(2+\log r)^2\,N_1^{\frac32}N_2^{\frac32}\\
&\times\Bigl(C^++\Bigl(\frac r{BC_*}\Bigr)^{\frac12}+N_+^{\frac12}+M^{\frac16}N_-^{\frac12}\Bigl(\frac r{BC_*}
\Bigr)^{\frac1{12}}+M\,(N_1N_2)^{\frac12}\Bigl(\frac{BC^+}r\Bigr)^{\frac5{12}}\Bigr).
\end{align*}
\end{lemma}
\begin{proof}
We use part (b) of the proof of Lemma~\ref{lem:Htwo}, with $r'=r$, $N=5$, $w_1=v$ and $B_0=B$. Put
$H:=\lfloor N_1/B\rfloor\ge N_1/(2B)$, $r_0:=r/B$ and $\mathcal{L}:=2+\log r$. By \eqref{eq:Hdiff},
\begin{equation}\label{eq:Itwo1}
|S|^2\le48\,BN_1N_2^2+\frac{6N_1N_2}H\sum_{0<|h|<H}|S_h|,
\end{equation}
and for $0<|h|<H$ the following holds. There is a divisor $r_h$ of $r_0$, the product of the numbers
$p^{\epsilon_p-v_p(hB)}$ over the primes $p\mid M$ with $v_p(hB)\le\epsilon_p-2$, such that $|S_h|\le4N_1N_2$ if $r_h=1$,
and such that, if $r_h>1$, the sum $S_h$ is, up to a factor of modulus $1$, a sum \eqref{eq:Hsum} with the modulus $r_h$
and without twists, over sets of at most $N_1$ and at most $N_2$ consecutive integers, whose series have full bitype
$(v-1,1-v)$ and order $4$. As in \eqref{eq:Irk},
\begin{equation}\label{eq:Irh}
r_h\ge\frac{r_0}{M\,\mathfrak{g}(h)},\qquad\text{where}\quad\mathfrak{g}(h):=\prod_{p\mid M}p^{v_p(h)} .
\end{equation}
Let $r_h>1$. If $r_h\le C_*$, part (a) of the proof of Lemma~\ref{lem:Htwo} gives
\[
|S_h|\le r_h(1+\log r_h)^2\le C_*\mathcal{L}^2 .
\]
Let $r_h>C_*$, and let $M_h:=\operatorname{rad}(r_h)$. Starting from $M_h$ we multiply by prime
factors of $r_h/C_h$ as long as $C_h<C_*$, and obtain a natural number $C_h$ with
\[
M_h\mid C_h\mid r_h\qquad\text{and}\qquad C_*\le C_h\le\max\{C_*X^\omega,M_h\}\le C^+ .
\]
Lemma~\ref{lem:Iboth}, applied to $S_h$ with $C=C_h$, together with $r_h\le r_0$ and \eqref{eq:Irh}, gives
\[
|S_h|^2\le288\cdot6^J\mathcal{L}^2\,N_1N_2\Bigl(C^{+2}+\frac{r_0}{C_*}+N_++M^{\frac13}N_-\Bigl(\frac{r_0}{C_*}
\Bigr)^{\frac16}+M^2N_1N_2\Bigl(\frac{C^+\mathfrak{g}(h)}{r_0}\Bigr)^{\frac56}\Bigr).
\]
The square root of the right hand side is at most
\[
17\cdot6^{J/2}\mathcal{L}\,(N_1N_2)^{\frac12}\Bigl(C^++\Bigl(\frac{r_0}{C_*}\Bigr)^{\frac12}+N_+^{\frac12}+
M^{\frac16}N_-^{\frac12}\Bigl(\frac{r_0}{C_*}\Bigr)^{\frac1{12}}+M\,(N_1N_2)^{\frac12}\Bigl(\frac{C^+\mathfrak{g}(h)}
{r_0}\Bigr)^{\frac5{12}}\Bigr),
\]
and this number is at least $4N_1N_2$ when $r_h=1$, because then $M\mathfrak{g}(h)\ge r_0$ and $C^+\ge M$. So in all
cases $|S_h|$ is at most the sum of this number and of $C_*\mathcal{L}^2$. The sum of $\mathfrak{g}(h)^{5/12}$ over
$0<|h|<H$ is at most $2H\prod_{p\mid M}(1-p^{-7/12})^{-1}\le2^{J+1}H$. We insert this into \eqref{eq:Itwo1}, and note
that $C_*\le C^+$, that $(N_1N_2)^{1/2}\ge1$ and that $6^{J/2}2^J\le12^J$. This gives the assertion.
\end{proof}

\subsubsection{Counting the pairs}\label{ss:Ipairs}
\begin{lemma}\label{lem:Ipairs}
Let $3\le D\le k-2$, and let $u$, $A$, $q_D$, $q_{D-1}$, $Y$, $\mathfrak{j}$, $L$, $H$ and $Z$ be as in
Lemma~\ref{lem:Hcancel}. Suppose that $(D+1)A\le X$ and $m\le X$, that $0<\omega\le1$, and that every prime factor of
$m$ lies in $(3k,X^\omega]$. Let $\mathfrak{B}\ge1$ and $\mathfrak{C}\ge1$ be real numbers, and suppose that
$\mathfrak{j}Z\le L$. Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll m^{\frac2{D(D+1)}}X^{1+\varepsilon}\biggl(\frac1X+\frac1{q_{D-1}}+\frac{q_{D-1}}{Y^{D-1}Xq_D^2}
+\frac1{Y^{D-1}q_D}+\frac1{Y^{2D-1}}+\frac{q_D}{Y^DX}\,\mathcal{E}^{\mathrm I}\biggr)^{\frac1{D(D+1)}},
\]
where $\mathcal{E}^{\mathrm I}:=m^2X^{\omega/2}\mathfrak{j}^{5/2}\,\mathfrak{E}+X\mathfrak{j}^2/A^2$ and
\begin{align*}
\mathfrak{E}^2:={}&\frac{\mathfrak{B}}L+\frac{\mathfrak{C}}{(LZ)^{1/2}}+\Bigl(\frac X{Z\mathfrak{B}\mathfrak{C}}
\Bigr)^{\frac12}+\Bigl(\frac X{Z^2\mathfrak{B}}\Bigr)^{\frac12}+\frac1{Z^{1/2}}\\
&+L^{-\frac5{12}}\Bigl(\frac X{\mathfrak{B}\mathfrak{C}}\Bigr)^{\frac1{12}}+L^{-\frac5{12}}\Bigl(\frac X{Z\mathfrak{B}}
\Bigr)^{\frac1{12}}+\Bigl(\frac{\mathfrak{B}\mathfrak{C}}{XL}\Bigr)^{\frac5{12}}.
\end{align*}
The implied constant is at most $c(k,\varepsilon)^J$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{lem:Hcancel}, with the notation used there, and describe the changes. Let
\[
G_0:=\mathfrak{j}^{-1}\min\Bigl\{\Bigl(\frac{2L}{\mathfrak{B}X^\omega m}\Bigr)^{\frac12},\ \Bigl(\frac{2Z}{X^\omega m}
\Bigr)^{\frac12}\Bigr\}.
\]
The restriction to one residue class modulo $m$, the inequality \eqref{eq:Hkernel} and the treatment of the term
$g=0$ are as there. For the pairs $(g,r)$ with $G>G_0$ we use \eqref{eq:Acancel8}; as there, they contribute to the sum
of the right hand side of \eqref{eq:Hkernel} over $r$ at most $c_8^JHX(\mathfrak{j}/G_0+X\mathfrak{j}^2/A^2)$, and
\[
\frac{\mathfrak{j}}{G_0}=\mathfrak{j}^2(X^\omega m)^{\frac12}\max\Bigl\{\Bigl(\frac{\mathfrak{B}}{2L}\Bigr)^{\frac12},\
(2Z)^{-\frac12}\Bigr\}\le m^{\frac12}X^{\frac\omega2}\mathfrak{j}^2\,\mathfrak{E},
\]
because $\mathfrak{E}^2\ge\mathfrak{B}/L$ and $\mathfrak{E}^2\ge Z^{-1/2}\ge Z^{-1}$. So it remains to show that for each
$r$ the set $\mathcal{G}_r$ of the integers $g$ with $0<|g|<Z$ and $G\le G_0$ satisfies
\begin{equation}\label{eq:Imain}
\Bigl|\sum_{g\in\mathcal{G}_r}\Bigl(1-\frac{|g|}Z\Bigr)K_r(g)\Bigr|\le c_9^JX^{\varepsilon}\,Z\,X\,(r,q_D)\,
m^2X^{\frac\omega2}\mathfrak{j}^{\frac52}\,\mathfrak{E}.
\end{equation}

\emph{Patterns and classes.} The paragraphs of the proof of Lemma~\ref{lem:Hcancel} on the patterns and classes, on the
phase at a core prime and on the weights apply without change; in place of \eqref{eq:HR0} one now has
\begin{equation}\label{eq:IR0}
G_1\le R_0\le\mathfrak{j}^2G_0^2=\min\Bigl\{\frac{2L}{\mathfrak{B}X^\omega m},\ \frac{2Z}{X^\omega m}\Bigr\}.
\end{equation}
The argument that gave \eqref{eq:HAn} shows more. Let $\rho_{\mathrm c}$ be the product of the numbers $p^{\rho_p}$
over $p\in\mathcal{C}$. The number $A_{\mathrm n}/(F\mathfrak{j}_{\mathrm n})$ is the product of the numbers $p^{f_p}$
over the primes $p\notin\mathcal{C}$ with $j_p<s_p\le\rho_p+j_p$, and for these primes $p^{f_p}$ divides $(r,q_D)$;
and a prime $p\in\mathcal{C}$ divides $(r,q_D)$ exactly to the power $p^{\rho_p}$, because $v_p(q_D)=s_p-j_p>\rho_p$.
Hence
\begin{equation}\label{eq:IAn}
\frac{A_{\mathrm n}}F\le\frac{\mathfrak{j}_{\mathrm n}\,(r,q_D)}{\rho_{\mathrm c}} .
\end{equation}
We have to estimate the sums \eqref{eq:Hsum} over $\mathcal{J}_1$ and $\mathcal{J}_2$ with the modulus
$r_{\mathrm c}=A^2/(R_0\rho_{\mathrm c})$, the classes $y_1$, $y_2$ modulo $M_{\mathrm c}$ and the series
$\tilde\Psi_p$; as is shown there, these series have full bitype $(\frac1u,1-\frac1u)$ and every order less than $p$,
in particular the order~$5$. Recall that $N_1=4L/R_0$ and $N_2=4Z/G_1$. By \eqref{eq:IR0},
\begin{equation}\label{eq:IN}
N_1\ge2\,\mathfrak{B}X^\omega m,\qquad N_2\ge2X^\omega m,\qquad N_2\le N_1,\qquad r_{\mathrm c}\ge4N_1 ;
\end{equation}
for the third inequality note that $N_1/N_2=L/(Z\mathfrak{j}_{\mathrm c})$ and $\mathfrak{j}_{\mathrm c}\le\mathfrak{j}$,
and for the last that $\rho_{\mathrm c}\le|r|\le H\le\frac14X$ and $A^2=4XL$.

\emph{Application of Lemma~\textup{\ref{lem:Itwo}}.} Starting from $M_{\mathrm c}$ we multiply by prime factors of
$r_{\mathrm c}/B$ as long as $B<\mathfrak{B}$. As $r_{\mathrm c}>\mathfrak{B}$, this gives a natural number $B$ with
\[
M_{\mathrm c}\mid B\mid r_{\mathrm c}\qquad\text{and}\qquad\mathfrak{B}\le B\le\max\{\mathfrak{B}X^\omega,M_{\mathrm c}\}
\le\mathfrak{B}X^\omega m\le N_1 .
\]
Put $C_*:=\min\{\mathfrak{C},N_2/(X^\omega m)\}$. Then $C_*\ge1$, and the number
$C^+:=\max\{C_*X^\omega,M_{\mathrm c}\}$ satisfies $C^+\le N_2=\min\{N_1,N_2\}$ and
$C^+\le\mathfrak{C}X^\omega m$. So Lemma~\ref{lem:Itwo} applies to the sums in question, with $r=r_{\mathrm c}$,
$M=M_{\mathrm c}$ and $v=1/u$; its hypotheses on the primes hold because $p>3k\ge\max\{11,2u\}$, and the exponents
$2s_p-\gamma_p-\rho_p$ are at least $2$. Let $S$ be one of these sums. As $r_{\mathrm c}\le A^2\le X^2$, we have
$2+\log r_{\mathrm c}\le2\log(3X)$, and the lemma gives
\begin{align*}
\frac{|S|^2}{N_1^2N_2^2}\le\frac{48B}{N_1}+864\cdot12^J\log^2(3X)\biggl(&\frac{C^+}{(N_1N_2)^{1/2}}+
\Bigl(\frac{r_{\mathrm c}}{BC_*N_1N_2}\Bigr)^{\frac12}+\frac1{N_2^{1/2}}\\
&+\frac{M_{\mathrm c}^{1/6}}{N_1^{1/2}}\Bigl(\frac{r_{\mathrm c}}{BC_*}\Bigr)^{\frac1{12}}+M_{\mathrm c}
\Bigl(\frac{BC^+}{r_{\mathrm c}}\Bigr)^{\frac5{12}}\biggr).
\end{align*}
We claim that each of the numbers $B/N_1$ and the five terms in the bracket is at most
\begin{equation}\label{eq:Iclaim}
m^2X^\omega\,\mathfrak{j}\,G_1\rho_{\mathrm c}^2\,\mathfrak{E}^2 .
\end{equation}
We use that
\[
R_0=\mathfrak{j}_{\mathrm c}G_1\le\mathfrak{j}G_1,\qquad N_1N_2=\frac{16LZ}{R_0G_1},\qquad
\frac{r_{\mathrm c}}{N_1N_2}=\frac{XG_1}{4Z\rho_{\mathrm c}},\qquad r_{\mathrm c}\le\frac{4XL}{R_0},
\]
and that $1/C_*$ is the larger of $1/\mathfrak{C}$ and $X^\omega mG_1/(4Z)$. First,
\[
\frac B{N_1}\le\frac{\mathfrak{B}X^\omega m\,R_0}{4L}\le X^\omega m\,\mathfrak{j}G_1\cdot\frac{\mathfrak{B}}L .
\]
Secondly,
\[
\frac{C^+}{(N_1N_2)^{1/2}}\le\frac{\mathfrak{C}X^\omega m\,(R_0G_1)^{1/2}}{4(LZ)^{1/2}}\le
X^\omega m\,\mathfrak{j}^{\frac12}G_1\cdot\frac{\mathfrak{C}}{(LZ)^{1/2}} .
\]
Thirdly,
\begin{align*}
\Bigl(\frac{r_{\mathrm c}}{BC_*N_1N_2}\Bigr)^{\frac12}&\le\Bigl(\frac{XG_1}{4Z\mathfrak{B}}\Bigr)^{\frac12}\max\Bigl\{
\mathfrak{C}^{-\frac12},\Bigl(\frac{X^\omega mG_1}{4Z}\Bigr)^{\frac12}\Bigr\}\\
&\le(X^\omega m)^{\frac12}G_1\max\Bigl\{
\Bigl(\frac X{Z\mathfrak{B}\mathfrak{C}}\Bigr)^{\frac12},\Bigl(\frac X{Z^2\mathfrak{B}}\Bigr)^{\frac12}\Bigr\}.
\end{align*}
Fourthly, $N_2^{-1/2}\le G_1^{1/2}Z^{-1/2}$. Fifthly,
\[
\frac{M_{\mathrm c}^{1/6}}{N_1^{1/2}}\Bigl(\frac{r_{\mathrm c}}{BC_*}\Bigr)^{\frac1{12}}\le
m^{\frac16}R_0^{\frac5{12}}L^{-\frac5{12}}\Bigl(\frac X{\mathfrak{B}}\Bigr)^{\frac1{12}}\max\Bigl\{
\mathfrak{C}^{-\frac1{12}},\Bigl(\frac{X^\omega mG_1}{Z}\Bigr)^{\frac1{12}}\Bigr\},
\]
and $R_0^{5/12}G_1^{1/12}\le\mathfrak{j}^{5/12}G_1^{1/2}$; so this term is at most
$m^{1/4}X^{\omega/12}\mathfrak{j}^{5/12}G_1^{1/2}$ times the larger of the sixth and the seventh term of
$\mathfrak{E}^2$. Finally,
\[
M_{\mathrm c}\Bigl(\frac{BC^+}{r_{\mathrm c}}\Bigr)^{\frac5{12}}\le m\Bigl(\frac{\mathfrak{B}X^\omega m\cdot
\mathfrak{C}X^\omega m\cdot R_0\rho_{\mathrm c}}{4XL}\Bigr)^{\frac5{12}}\le m^{\frac{11}6}X^{\frac{5\omega}6}
(\mathfrak{j}G_1\rho_{\mathrm c})^{\frac5{12}}\Bigl(\frac{\mathfrak{B}\mathfrak{C}}{XL}\Bigr)^{\frac5{12}}.
\]
This proves the claim, and it follows that
\begin{equation}\label{eq:IS}
|S|\le c_{10}^J\log(3X)\;m\,X^{\frac\omega2}\mathfrak{j}^{\frac12}\,G_1^{\frac12}\rho_{\mathrm c}\,\mathfrak{E}\cdot
N_1N_2 .
\end{equation}

\emph{Conclusion.} As in the proof of Lemma~\ref{lem:Hcancel}, the contribution of a pattern to \eqref{eq:Imain} is at
most the bound \eqref{eq:IS}, multiplied by $\pi^4X^2/A^2$, by $d_{\mathrm n}\mathfrak{j}_{\mathrm n}d_{\mathrm c}$ and by
the numbers $A_{\mathrm n}^2/F$, $A_{\mathrm n}^2/d_{\mathrm n}$ and $M_{\mathrm c}$ of the classes $g_1$,
$\ell_1$ and $y_2$, respectively. As $X^2/A^2=X/(4L)$ and $N_1N_2=16LZ/(A_{\mathrm n}^4d_{\mathrm c}d_\tau)$, the product of these factors and of
$N_1N_2$ is
\[
\frac{4\pi^4XZ\,\mathfrak{j}_{\mathrm n}M_{\mathrm c}}{Fd_\tau} .
\]
Moreover $G_1^{1/2}=A_{\mathrm n}d_\tau^{1/2}\le A_{\mathrm n}d_\tau$, so that, by \eqref{eq:IAn},
\[
\frac{\mathfrak{j}_{\mathrm n}M_{\mathrm c}}{Fd_\tau}\cdot G_1^{\frac12}\rho_{\mathrm c}\le\mathfrak{j}_{\mathrm n}
M_{\mathrm c}\,\frac{A_{\mathrm n}}F\,\rho_{\mathrm c}\le\mathfrak{j}_{\mathrm n}^2M_{\mathrm c}\,(r,q_D)\le
m\,\mathfrak{j}^2\,(r,q_D).
\]
Hence the contribution of a pattern is at most $c_{11}^J\log(3X)\,Z\,X\,(r,q_D)\,m^2X^{\omega/2}\mathfrak{j}^{5/2}\,
\mathfrak{E}$. There are at most $(k+1)^J$ patterns, and $\log(3X)\ll X^\varepsilon$. This proves \eqref{eq:Imain}, and
the lemma.
\end{proof}

The common factors of the frequencies with the modulus are harmless in this argument for the following reason: on a
class with the numbers $R_0$, $G_1$ and $\rho_{\mathrm c}$ the two lengths and the modulus are smaller than $4L$, $4Z$
and $A^2$ by the factors $R_0$, $G_1$ and $R_0\rho_{\mathrm c}$, each of the terms of Lemma~\ref{lem:Itwo}, divided by
$(N_1N_2)^2$, increases by at most the factor $G_1\rho_{\mathrm c}^2$, up to powers of $\mathfrak{j}$, and the number
and the weight of the classes make up for the factor $G_1^{1/2}\rho_{\mathrm c}$ in \eqref{eq:IS}.

\begin{corollary}\label{cor:Ipairs}
Let $3\le D\le k-2$. Suppose that $U\ge D+D\vartheta$ and $U/(D+1)+\vartheta<1$. Suppose that $0<\omega\le1$, and that
every prime factor of $m$ lies in $(3k,X^\omega]$. Put $U_1:=U/(D+1)$, let $E_1$ and $E_2$ be as in
Corollary~\ref{cor:Amv} and $E_6$ as in Corollary~\ref{cor:Acancel}, and put
\[
E_5^{\mathrm I}:=D+1-U+\eta_D^{\mathrm I}(U)-(3D+2)\vartheta .
\]
Then, for every $\varepsilon>0$, one has
\[
\mathcal{S}\ll X^{1+\varepsilon+\omega-\varrho},\qquad\text{where}\quad
\varrho:=\frac{\min\{1,E_1,E_2,E_5^{\mathrm I},E_6\}-2\vartheta}{D(D+1)}.
\]
The implied constant is at most $c(k,\varepsilon)^J$.
\end{corollary}
\begin{proof}
We follow the proofs of Corollaries~\ref{cor:Acancel} and~\ref{cor:Hcancel}. We may suppose that $E_6>0$ and
$(D+1)A\le X$; then $m\le X$, the inequalities \eqref{eq:Hsizes} hold, $\frac18Y^{D-1}\le Z\le\frac14Y^{D-1}$, and
$\mathfrak{j}\le m^D$. Let $a:=2U_1-1$ and $b:=(D-1)(1-U_1)$, so that $a-b=U-D\ge D\vartheta$, and put
$\xi:=X^{(D-1)\vartheta}$. Then
\begin{equation}\label{eq:Isizes}
L^{-1}\le4X^{-a},\qquad Z\le\tfrac14X^{b},\qquad Z^{-1}\le2^{D+2}X^{-b}\,\xi ,
\end{equation}
because $Y\le X/A\le X^{1-U_1}$ and $Y\ge\frac12X^{1-U_1-\vartheta}$. In particular
$\mathfrak{j}Z\le\frac14X^{D\vartheta+b}\le\frac14X^{a}\le L$. As $D\le U<D+1$, the number
$\eta:=\eta_D^{\mathrm I}(U)$ is nonnegative (\S\ref{ss:Iresult}), and by \eqref{eq:Ieta}
\begin{equation}\label{eq:Isix}
\begin{gathered}
16\eta\le3a+3b-2,\qquad6\eta\le a+2b-1,\qquad56\eta\le13a+b-2,\\
26\eta\le6a+b-1,\qquad8\eta\le10-5a-5b,\qquad4\eta\le b\le a .
\end{gathered}
\end{equation}
We apply Lemma~\ref{lem:Ipairs} with
\[
\mathfrak{B}:=\max\bigl\{1,\tfrac14X^{a-2\eta}\bigr\},\qquad\mathfrak{C}:=X^{\frac12(a+b)-2\eta};
\]
then $\frac14X^{a-2\eta}\le\mathfrak{B}\le X^{a-2\eta}$, as $2\eta\le a$, and $\mathfrak{C}\ge1$, as
$\frac12(a+b)-2\eta\ge\frac18(a+b+2)$ by the first inequality in \eqref{eq:Isix}. We claim that each of the eight
terms of $\mathfrak{E}^2$ is at most $c_D\,X^{-2\eta}\,\xi$, where $c_D$ depends on $D$ only. By \eqref{eq:Isizes}, the
eight terms are at most a constant, which depends on $D$ only, times
\begin{gather*}
X^{-2\eta},\qquad X^{-2\eta}\,\xi^{\frac12},\qquad X^{-2\eta}\,\xi^{\frac12}\,X^{\frac1{4}(2-3a-3b+16\eta)},\qquad
X^{-2\eta}\,\xi\,X^{\frac12(1-a-2b+6\eta)},\\
X^{-2\eta}\,\xi^{\frac12}\,X^{\frac12(4\eta-b)},\qquad X^{-2\eta}\,X^{\frac1{24}(2-13a-b+56\eta)},\qquad
X^{-2\eta}\,\xi^{\frac1{12}}\,X^{\frac1{12}(1-6a-b+26\eta)},\\
X^{-2\eta}\,X^{\frac1{24}(5a+5b-10+8\eta)},
\end{gather*}
in this order, and by \eqref{eq:Isix} none of the exponents that are written last is positive. Hence
$\mathfrak{E}\le c_D^{1/2}X^{-\eta}\xi^{1/2}$.

The factor $m^{2/(D(D+1))}$ in Lemma~\ref{lem:Ipairs} is $X^{2\vartheta/(D(D+1))}$, the first four terms there are
$\ll X^{-E}$ with $E$ equal to $1$, $E_1$, $E_2+1-U_1$ and $E_2$, and the fifth is $\ll X^{-E_6}$, as in the proof of
Corollary~\ref{cor:Acancel}; and, as there,
\[
\frac{q_D}{Y^DX}\le\frac3{\mathfrak{j}}\,X^{U-D-1}\prod_{p\mid m}p^{j_p}.
\]
In the product of this bound and $m^2\mathfrak{j}^{5/2}$ a prime $p\mid m$ occurs with the exponent
$j_p+\frac32\min\{j_p,s_p\}+2$, which is at most $\frac52D+2$: if $e_p\ge1$, then $j_p\le D$, and if $e_p=0$, then
$j_p=D+1$ and $s_p=1$. So the first term of $\mathcal{E}^{\mathrm I}$ contributes $\ll X^{-E}$ with
\[
E=D+1-U+\eta-\tfrac\omega2-\bigl(\tfrac52D+2+\tfrac12(D-1)\bigr)\vartheta\ge E_5^{\mathrm I}-\tfrac\omega2 .
\]
The second term of $\mathcal{E}^{\mathrm I}$ is $\mathfrak{j}^2/(4L)$. It does not exceed the first term, because
$L\ge\frac14$ and $\mathfrak{E}^2\ge\mathfrak{B}/L\ge1/L$. The corollary follows.
\end{proof}

\subsubsection{Remarks}\label{ss:Iremarks}
\begin{remark}\label{rem:Ifurther}
Within the words that consist of differencing steps and the completion, not much more is to be expected along these
lines. First, if two or three steps in the first variable are made before the step in both variables, the rule of
\S\ref{ss:Hverif} leads to the exponents $(\frac{29}{36},\frac{11}{12},\frac1{18})$ and
$(\frac{67}{76},\frac{73}{76},\frac1{38})$ in place of $(\frac{11}{16},\frac{13}{16},\frac18)$, that is, to the numbers
$\frac1{36}(5a+3b-2)$ and $\frac1{76}(7a+3b-2)$ in place of the first term of \eqref{eq:Ieta}. Even if these numbers were
admitted without the terms that would correspond to the other five terms of \eqref{eq:Ieta}, the function
$\theta^{\mathrm I}$ would not change on the bands $D\le3000$ (\S\ref{ss:Iverif}). Secondly, for a step in both
variables that is followed by sums with the exponents $(\alpha,\beta,\gamma)$ the rule is that the exponents become
$\frac12+\frac\alpha{2+\gamma}$, $\frac12+\frac\beta{2+\gamma}$ and $\frac\gamma{2+\gamma}$. Two such steps after the
step in the first variable would give the exponents $(\frac{13}{16},\frac78,\frac1{16})$, that is, the number
$\frac1{16}(2a+2b-1)$, which does not exceed the first term of \eqref{eq:Ieta}, because $a+b=1+(D-3)(1-U_1)\ge1$. We
have not examined words that contain Fourier transforms in both variables, the analogue of the process $B$.
\end{remark}

\subsection{A signed shift near \texorpdfstring{$U=2$}{U=2}}\label{s:appN}
In the estimates of \S\ref{s:exp}, and in the words of Table~\ref{tab:Awords}, the sums that arise after a differencing
step are estimated one shift at a time. In the research note that is cited in \S\ref{s:appH} (\S4 there) it is
observed that near $U=2$ the sum over the shifts may be kept with its signs. After a differencing step with shifts that
are multiples of a divisor $M$ of $q$, and a Fourier transform in the original variable, the sums depend on the shift $v$
and on the dual frequency $\ell$ through a phase which is, at each prime, to first order a multiple of
$v^{-1/(k-2)}\ell^{(k-1)/(k-2)}$. As in \S\ref{s:appH}, this function is homogeneous of degree~$1$, and after a
differencing step in one of the variables the sum over both variables can be completed. With three differencing steps in
the longer of the two variables, this raises the saving function on the interval $(\frac{102}{55},\frac{102}{47})$ to
the lines $(32-11U)/58$ and $(13-4U)/29$, and it brings the limit constant below $6.2$ (Theorem~\ref{thm:Nlimit}). 

\subsubsection{The result}\label{ss:Nresult}
For real numbers $U$ put
\begin{equation}\label{eq:Ns}
s^{\mathrm N}(U):=\frac{32-11U}{58}\quad(U\le2),\qquad s^{\mathrm N}(U):=\frac{13-4U}{29}\quad(U\ge2),
\end{equation}
and for $\frac7{47}\le t\le\frac15$ let $\psi^{\mathrm N}(t)$ be the solution $U$ of the equation $s^{\mathrm N}(U)=t$,
that is,
\[
\psi^{\mathrm N}(t):=\frac{32-58t}{11}\quad\Bigl(\frac5{29}\le t\le\frac15\Bigr),\qquad
\psi^{\mathrm N}(t):=\frac{13-29t}4\quad\Bigl(\frac7{47}\le t\le\frac5{29}\Bigr).
\]
With $\theta^{\mathrm I}$ as in \S\ref{ss:Iresult}, let $\theta^{\mathrm N}(t):=\max\{\theta^{\mathrm I}(t),
\psi^{\mathrm N}(t)\}$ for $\frac7{47}<t<\frac15$, let $\theta^{\mathrm N}(t):=\theta^{\mathrm I}(t)$ for the other
numbers $t\in(0,\frac{41}{191}]$, and put
\[
\Lambda^{\mathrm N}:=\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^{\mathrm N}(t)},\qquad
C_0^{\mathrm N}:=2+\log\frac{341}{41}+2\Lambda^{\mathrm N}.
\]
Thus $\theta^{\mathrm N}\ge\theta^{\mathrm I}$ and $C_0^{\mathrm N}\le C_0^{\mathrm I}$.

\begin{theorem}\label{thm:Nlimit}
One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm N}-\mathfrak{c},
\]
where $\mathfrak{c}=0.016152\ldots$ is the number of \eqref{eq:Ec}, and $G^+(k)\le\frac12\bigl(C_0^{\mathrm N}-\mathfrak{c}
+o(1)\bigr)k$ as $k$ tends to infinity through the integers that are not powers of $2$. Here
$C_0^{\mathrm N}=6.215834\ldots$ and $C_0^{\mathrm N}-\mathfrak{c}=6.199682\ldots$.
\end{theorem}

Compared with Theorem~\ref{thm:Ilimit}, the constant decreases by $2(\Lambda^{\mathrm I}-\Lambda^{\mathrm N})=
0.000859\ldots$, from $6.200542\ldots$ to $6.199682\ldots$. On $(\frac1{12},\frac{41}{191}]$ the function
$\theta^{\mathrm I}$ is the function $\theta^\star$ of \S\ref{ss:Around}, the inverse of $\varsigma^\star$, and there
$\theta^\star(t)=(P_w-t)/\kappa_w$ for the words $w$ of Table~\ref{tab:Awords}. The lines \eqref{eq:Ns} meet the lines of
the words $BABAABAA$ and $ABAABAA$ at the points $U=\frac{102}{55}$ and $U=\frac{102}{47}$, at which $\varsigma^\star$
takes the values $\frac15$ and $\frac7{47}$; on the interval $[\frac{31}{17},\frac{31}{14}]$, on which $s^{\mathrm N}$
will be admitted, one has $s^{\mathrm N}(U)>\varsigma^\star(U)$ exactly for $\frac{102}{55}<U<\frac{102}{47}$
(\S\ref{ss:Nverif}). Hence $\theta^{\mathrm N}(t)=\psi^{\mathrm N}(t)>\theta^\star(t)$ for $\frac7{47}<t<\frac15$. At
$U=2$ the saving $\frac5{29}=0.1724\ldots$ takes the place of $\varsigma^\star(2)=\frac{93}{544}=0.1709\ldots$.

The numbers \eqref{eq:Ns} arise as follows. Let
\begin{equation}\label{eq:NhT}
\begin{gathered}
c:=\frac{11U-3}{29}\quad(U\le2),\qquad c:=\frac{8U+3}{29}\quad(U\ge2),\\
h:=1-c,\qquad\rho:=U-c,\qquad l:=\rho-1,\qquad t_0:=\max\{h,l\},\qquad T:=\frac{h+l+3t_0-\rho}{22}.
\end{gathered}
\end{equation}
Then $t_0=h$ for $U\le2$ and $t_0=l$ for $U\ge2$, and
\[
s^{\mathrm N}(U)=\frac h2,\qquad h=1-\frac\rho2+T .
\]
In the proof of Proposition~\ref{prop:NS} below, the sum $\mathcal{S}$ is differenced with about $X^h$ shifts that are
multiples of a divisor $M$ of $q$ of size about $X^c$, so that the diagonal terms contribute $X^{-h}$ to
$|\mathcal{S}/X|^2$. The shifts $j$ with $(j,q/M)$ of size $X^\mu$ lead, after a Fourier transform, to sums over
rectangles whose sides have the lengths $X^{h-\mu}$ and $X^{l-\mu}$, with a modulus of size about $X^{\rho-\mu}$, and
these contribute $X^{\rho/2-1-3\mu/2}$ times the saving in the sums over the rectangles. Three differencing steps in the
longer side, of length $X^{t_0-\mu}$, followed by the completion, save $X^{-\tau}$ provided that
$22\tau\le h+l+3t_0-\rho-4\mu$ (Lemma~\ref{lem:Nthree}); with $\tau=T-\frac32\mu$ the contribution is
$X^{\rho/2-1-T}=X^{-h}$, and for $\mu\ge\frac23T$ the completion in one variable suffices. The lines \eqref{eq:Ns} and
the choice \eqref{eq:NhT} of $c$ are those of the research note.

\subsubsection{A Fourier transform in one of two variables}\label{ss:Ndual}
We use the notation of \S\ref{ss:Htwo}. We say that a power series $\Psi$ on a bidisk has \emph{bitype $(v_1,v_2)$ and
order $N$ apart from the linear terms}, with constants $A,B_1,B_2\in\mathbb{Z}_p^\times$, if \eqref{eq:Hbitype} holds
for all $a,b\ge0$ with $2\le a+b\le N$. A series of full bitype $(v_1,v_2)$ and order $N$ has this property. We write
$\partial_i$ for the partial derivative with respect to the $i$-th variable.

\begin{lemma}\label{lem:Ndual}
Let $p$ be an odd prime, let $e\ge2$ and $N$ be integers with $2\le N<p$, and let $\Phi$ be a power series on the bidisk
$(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$, with coefficients $\alpha_{ab}\in\mathbb{Z}_p$, that has full bitype
$(v_1,v_2)$ and order $N$ with constants $A$, $B_1$, $B_2$, where the denominators of $v_1$ and $v_2$ are prime to $p$
and $v_2(v_2-1)$ is a unit. For $x_1\in y_1+p\mathbb{Z}_p$ and $\lambda\in\mathbb{Z}_p$ let $S(x_1,\lambda)$ be the sum of
$e\bigl((\Phi(x_1,x_2)-\lambda x_2)/p^e\bigr)$ over the residues $x_2$ modulo $p^e$ with $x_2\equiv y_2\pmod p$. Then
$S(x_1,\lambda)=0$ unless $\lambda\equiv\alpha_{01}\pmod p$. There are a number $\mathfrak{g}$ with $|\mathfrak{g}|=1$,
which depends only on $p$, $e$ and $\alpha_{02}\bmod p$, and a power series $\Phi^*$ on the bidisk
$(y_1+p\mathbb{Z}_p)\times(\alpha_{01}+p\mathbb{Z}_p)$, with coefficients in $\mathbb{Z}_p$, such that
\[
S(x_1,\lambda)=p^{e/2}\,\mathfrak{g}\,e\bigl(\Phi^*(x_1,\lambda)/p^e\bigr)\qquad\text{for }x_1\equiv y_1\text{ and }
\lambda\equiv\alpha_{01}\pmod p ;
\]
and $\Phi^*$ has bitype $(v_1^*,v_2^*)$ and order $N$ apart from the linear terms, with the constants $(1-v_2)A$, $B_1$
and $1/(v_2AB_2)$, where
\[
v_1^*:=-\frac{v_1}{v_2-1},\qquad v_2^*:=\frac{v_2}{v_2-1}.
\]
\end{lemma}
\begin{proof}
Fix $x_1\in y_1+p\mathbb{Z}_p$. The series $x_2\mapsto\Phi(x_1,x_2)$, expanded about $y_2$, has the coefficients
$\sum_a\alpha_{ab}(x_1-y_1)^a\equiv\alpha_{0b}\pmod p$, and its coefficient of degree $2$ is congruent to the unit
$\frac12AB_2^2v_2(v_2-1)$. The argument of the claim in the proof of Proposition~\ref{prop:Apairs}, which uses only that
this coefficient is a unit and that $p$ is odd, shows that $S(x_1,\lambda)=0$ unless $\lambda\equiv\alpha_{01}\pmod p$,
and that otherwise the equation $\partial_2\Phi(x_1,x_2)=\lambda$ has exactly one solution $x_2=\xi(x_1,\lambda)$ in
$y_2+p\mathbb{Z}_p$, and $S(x_1,\lambda)=p^{e/2}\mathfrak{g}\,e(\Phi^*(x_1,\lambda)/p^e)$ with
$\Phi^*(x_1,\lambda):=\Phi(x_1,\xi)-\lambda\xi$ and with $\mathfrak{g}$ as stated.

Let $G(Y_1,Y_2):=\partial_2\Phi(y_1+Y_1,y_2+Y_2)-\alpha_{01}=\sum_{a,b}(b+1)\alpha_{a,b+1}Y_1^aY_2^b-\alpha_{01}$. Its
constant term is $0$, and its coefficient of $Y_2$ is the unit $2\alpha_{02}$. Hence there is exactly one power series
$t(Y_1,s)$ without constant term such that $G(Y_1,t(Y_1,s))=s$; its coefficients are found recursively by comparing
coefficients, with divisions by $2\alpha_{02}$ only, so that they lie in $\mathbb{Z}_p$. For $Y_1,s\in p\mathbb{Z}_p$
the series converge, and $\xi(y_1+Y_1,\alpha_{01}+s)=y_2+t(Y_1,s)$, by the uniqueness of $\xi$. So
\[
\Phi^*(y_1+Y_1,\alpha_{01}+s)=\Phi(y_1+Y_1,y_2+t)-(\alpha_{01}+s)(y_2+t)
\]
is a power series in $Y_1$ and $s$ with coefficients in $\mathbb{Z}_p$, and, as $\partial_2\Phi(y_1+Y_1,y_2+t)=
\alpha_{01}+s$,
\begin{equation}\label{eq:Npartials}
\frac{\partial\Phi^*}{\partial s}=-y_2-t(Y_1,s),\qquad
\frac{\partial\Phi^*}{\partial Y_1}=(\partial_1\Phi)\bigl(y_1+Y_1,y_2+t(Y_1,s)\bigr).
\end{equation}
For power series $F$ and $F'$ we write $F\equiv_NF'$ if their coefficients of total degree less than $N$ are congruent
modulo $p$. The binomial series $(1+x)^\alpha$ with $\alpha\in\mathbb{Z}_p$ have coefficients in $\mathbb{Z}_p$, and
the usual rules hold for them. As $\alpha_{01}\equiv AB_2v_2$ and $(b+1)\binom{v_2}{b+1}=v_2\binom{v_2-1}b$, full
bitype gives
\begin{gather*}
G\equiv_NAB_2v_2\bigl((1+B_1Y_1)^{v_1}(1+B_2Y_2)^{v_2-1}-1\bigr),\\
\partial_1\Phi(y_1+Y_1,y_2+Y_2)\equiv_NAB_1v_1(1+B_1Y_1)^{v_1-1}(1+B_2Y_2)^{v_2},
\end{gather*}
and these congruences persist when $Y_2$ is replaced by a power series without constant term. Put $\hat s:=s/(v_2AB_2)$ and
\[
R:=(1+\hat s)^{1/(v_2-1)}(1+B_1Y_1)^{v_1^*}.
\]
Then $G\bigl(Y_1,(R-1)/B_2\bigr)\equiv_NAB_2v_2\hat s=s$, as $v_1^*(v_2-1)=-v_1$. The solution of $G(Y_1,t)\equiv_Ns$ is unique in the sense of
$\equiv_N$, since $G(Y_1,t)-G(Y_1,t')$ is $t-t'$ times a power series with the constant term $2\alpha_{02}$; so
$1+B_2t\equiv_NR$. By \eqref{eq:Npartials} it follows that
\begin{gather*}
\frac{\partial\Phi^*}{\partial s}\equiv_N-y_2+\frac1{B_2}-\frac R{B_2},\\
\frac{\partial\Phi^*}{\partial Y_1}\equiv_NAB_1v_1(1+B_1Y_1)^{v_1-1}R^{v_2}=AB_1v_1(1+B_1Y_1)^{v_1^*-1}
(1+\hat s)^{v_2^*},
\end{gather*}
because $v_1-1-v_1v_2/(v_2-1)=v_1^*-1$. The series $\Phi^\natural:=(1-v_2)A(1+B_1Y_1)^{v_1^*}(1+\hat s)^{v_2^*}$ has the
partial derivatives $-R/B_2$ and $AB_1v_1(1+B_1Y_1)^{v_1^*-1}(1+\hat s)^{v_2^*}$, since $(1-v_2)v_2^*=-v_2$ and
$(1-v_2)v_1^*=v_1$. Let $\beta_{ab}$ and $\beta_{ab}^\natural$ be the coefficients of $\Phi^*$ and $\Phi^\natural$.
Comparing coefficients we find $a\beta_{ab}\equiv a\beta^\natural_{ab}\pmod p$ for $a+b\le N$, and
$b\beta_{ab}\equiv b\beta^\natural_{ab}\pmod p$ for $2\le a+b\le N$. As $a,b\le N<p$, it follows that
$\beta_{ab}\equiv\beta^\natural_{ab}\pmod p$ for $2\le a+b\le N$ (and for $(a,b)=(1,0)$). This proves the assertion,
since $(1+\hat s)^{v_2^*}=(1+B_2^*s)^{v_2^*}$ with $B_2^*:=1/(v_2AB_2)$.
\end{proof}

\subsubsection{Three differencing steps}\label{ss:Nthree}
\begin{lemma}\label{lem:Nthree}
Let $0<\omega\le1$, and suppose that every prime factor of $m$ lies in $(5,X^\omega]$. Let $v_1$ and $v_2$ be rational
numbers with $v_1+v_2=1$ such that, for every prime $p\mid m$, their denominators are prime to $p$ and the numbers
$v_1$, $v_1-1$, $v_1-2$, $v_1-3$ and $v_2$ are units in $\mathbb{Z}_p$. Let $r>1$ be a natural number all of whose prime
factors divide $m$, with $\epsilon_p:=v_p(r)\ge2$ for every prime $p\mid r$, and put $M:=\operatorname{rad}(r)$. Let
$y_1$, $y_2$ be integers and $\alpha_1$, $\alpha_2$ real numbers, and for every prime $p\mid M$ let $\Psi_p$ be a power
series with coefficients in $\mathbb{Z}_p$ on the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has bitype
$(v_1,v_2)$ and order $5$ apart from the linear terms. Let $N_1,N_2\ge1$ be real numbers, let $\mathcal{J}_1$ and
$\mathcal{J}_2$ be sets of at most $N_1$ and at most $N_2$ consecutive integers, and let $S$ be the sum
\eqref{eq:Hsum}. Let $\tau\ge0$, and suppose that
\begin{equation}\label{eq:Ncond}
MX^\omega N_1\le r,\qquad MX^{8\tau+\omega}\le N_1,\qquad MX^{4\tau+\omega}\le N_2,\qquad
r\le N_1^4N_2X^{-22\tau}.
\end{equation}
Then $|S|\le17X^{\omega/2}(1+\log r)\,N_1N_2X^{-\tau}$.
\end{lemma}
\begin{proof}
We use parts (a) and (b) of the proof of Lemma~\ref{lem:Htwo}. Part (a) applies to every sum \eqref{eq:Hsum} without
twists whose series $\Psi_p$ have units as the components of $\nabla\Psi_p$ and as $\mathfrak{h}(\Psi_p)$. Part (b)
applies, with the same proof, to sums whose series have bitype $(w_1,v_2)$ and order $N\ge3$ apart from the linear
terms, where $w_1\in\{v_1,v_1-1,v_1-2\}$, in place of the bitype $(w_1,1-v)$. Indeed, the coefficient of
$Y_1^aY_2^b$ in $\Psi_{p,h}$ is congruent to $c(a+1)\alpha_{a+1,b}$, which for $a+b\ge1$ involves only coefficients of
degree at least $2$; so $\Psi_{p,h}$ has full bitype $(w_1-1,v_2)$ and order $N-1$, with the constants $cAB_1w_1$,
$B_1$ and $B_2$, and by \eqref{eq:Hhess} the components of $\nabla\Psi_{p,h}$ and the number $\mathfrak{h}(\Psi_{p,h})$
are units, because $w_1-1=v_1-j$ with $j\in\{1,2,3\}$, and $1-(v_1-j)-v_2=j$, and $p>5$.

For $j\in\{1,2,3\}$ we say that a sum \eqref{eq:Hsum} is of \emph{level} $j$ if it has no twists, if it is taken over
sets of at most $N_1$ and at most $N_2$ consecutive integers, if its modulus $r'>1$ divides $r$ (all exponents being at
least $2$), and if its series have full bitype $(v_1-j,v_2)$ and order $5-j$; the sum $S$ is of level $0$. Put
$L:=1+\log r$, $\Theta_j:=X^{-2^j\tau}$ and $\Sigma(S'):=|S'|/(N_1N_2)$. By (a), every sum $S'$ of level $j\ge1$ with
modulus $r'$ satisfies $\Sigma(S')\le r'L^2/(N_1N_2)$. We may suppose that $\tau\ge\omega/2$, since otherwise the
assertion is trivial.

Let $S'$ be a sum of level $j\le2$ with a modulus $r'\ge N_1\Theta_{j+1}$. We have $\operatorname{rad}(r')\le M$,
and $M\le N_1\Theta_3X^{-\omega}\le N_1\Theta_{j+1}$, by \eqref{eq:Ncond}. So we may choose a number $B$ with
$\operatorname{rad}(r')\mid B\mid r'$ and $N_1\Theta_{j+1}\le B<N_1\Theta_{j+1}X^\omega$, as in the proof of
Lemma~\ref{lem:Htwo}(c); then $B\le N_1$, as $\tau\ge\omega/2$, and $H:=\lfloor N_1/B\rfloor\ge N_1/(2B)$. Part (b), with
$r'$ and $B_0:=B$, gives
\begin{equation}\label{eq:Nstep}
\Sigma(S')^2\le\frac{24}H+\frac6{HN_1N_2}\sum_{0<|h|<H}|S'_h|\le48X^\omega\Theta_{j+1}+12\max_h\Sigma(S'_h)+
\frac{48MB}{r'},
\end{equation}
where the maximum is taken over the $h$ with $r_h>1$; for these $h$ the sum $S'_h$ is, up to a factor of modulus $1$, a
sum of level $j+1$ whose modulus divides $r'/B$, and the other $h$, at most $2HMB/r'$ in number, have
$\Sigma(S'_h)\le4$.

A sum of level $3$ arises from $S$ by three such steps, with numbers $B$ that are at least $N_1\Theta_1$, $N_1\Theta_2$
and $N_1\Theta_3$, respectively. So its modulus is at most $r/(N_1^3\Theta_1\Theta_2\Theta_3)$, and, as
$\Theta_1\Theta_2\Theta_3^2=X^{-22\tau}$, the last condition in \eqref{eq:Ncond} shows that its value of $\Sigma$ is at
most $L^2\Theta_3$. Let $S_2$ be a sum of level $2$ with modulus $r_2$. If $r_2\le N_1N_2\Theta_2$, then
$\Sigma(S_2)\le L^2\Theta_2$. Otherwise $r_2\ge N_1\Theta_3$, and \eqref{eq:Nstep} gives
\[
\Sigma(S_2)^2\le(48X^\omega+12L^2+48)\Theta_3\le108X^\omega L^2\Theta_3,
\]
as $MB/r_2<MX^\omega\Theta_3/(N_2\Theta_2)$, which is at most $\Theta_3$ by the third condition in \eqref{eq:Ncond}.
Hence $\Sigma(S_2)\le11X^{\omega/2}L^2\Theta_2$ in both cases. In the same way, a sum $S_1$ of level $1$ with a modulus
$r_1>N_1N_2\Theta_1$ satisfies
\[
\Sigma(S_1)^2\le(48X^\omega+132X^{\omega/2}L^2+48)\Theta_2\le228X^\omega L^2\Theta_2,
\]
as $MB/r_1<MX^\omega\Theta_2/(N_2\Theta_1)\le\Theta_2$; so $\Sigma(S_1)\le16X^{\omega/2}L^2\Theta_1$ for all sums of
level $1$. Finally $r\ge MX^\omega N_1\ge N_1\Theta_1$, and \eqref{eq:Nstep} gives
\[
\Sigma(S)^2\le(48X^\omega+192X^{\omega/2}L^2+48)\Theta_1\le288X^\omega L^2\Theta_1,
\]
as $MB/r<MX^\omega N_1\Theta_1/r$, which is at most $\Theta_1$ by the first condition in \eqref{eq:Ncond}. As
$\Theta_1=X^{-2\tau}$, this is the assertion.
\end{proof}

\subsubsection{The sums \texorpdfstring{$\mathcal{S}$}{S} near \texorpdfstring{$U=2$}{U=2}}\label{ss:NS}
\begin{proposition}\label{prop:NS}
Let $k\ge5$. In the situation of \S\ref{s:exp}, suppose that $m\le X$, that every prime factor of $m$ lies in
$(3k,X^\omega]$, where $0<\omega\le\frac1{100}$, that $\vartheta\le\frac1{100}$ and that $\frac{31}{17}\le U\le
\frac{31}{14}$. Then, for every $\varepsilon>0$,
\[
\mathcal{S}\ll X^{1-s^{\mathrm N}(U)+2\vartheta+\omega+\varepsilon},
\]
with an implied constant at most $c(k,\varepsilon)^J$.
\end{proposition}
\begin{proof}
Implied constants have the form $c(k,\varepsilon)^J$, factors $\log X$ are absorbed into the factor $X^\varepsilon$, and
we may suppose that $X$ is large in terms of $\varepsilon$. Let $c$, $h$, $\rho$, $l$, $t_0$ and $T$ be the numbers of
\eqref{eq:NhT}. They are linear in $U$ on $[\frac{31}{17},2]$ and on $[2,\frac{31}{14}]$, and on $[\frac{31}{17},
\frac{31}{14}]$ one has (\S\ref{ss:Nverif})
\begin{equation}\label{eq:Nineq}
t_0-8T\ge\tfrac3{17},\quad\min\{h,l\}-4T\ge\tfrac2{17},\quad\rho-t_0\ge\tfrac{14}{17},\quad U+c\ge2,\quad
c\ge\tfrac{10}{17},\quad T\ge\tfrac1{58}.
\end{equation}

\emph{Smoothing.} Put $m_0:=m/\operatorname{rad}(q)$. For a residue $y$ modulo $m$ with $(y,m)=1$ let $\mathcal{S}_y$ be
the sum of the terms of $\mathcal{S}$ with $n\equiv y\pmod m$, so that $\mathcal{S}=\sum_y\mathcal{S}_y$. Fix a smooth
function $W_0:\mathbb{R}\to[0,1]$ that is $1$ on $[0,1]$ and $0$ outside $(-1,2)$, and let $R:=\lfloor3X\rfloor+2$. The
function of period $R$ on $\mathbb{Z}$ that is $1$ at the integers in $[1,X]$ and $0$ at the other residues agrees with
$\mathbf 1_{[1,X]}$ on $(-X,2X)$, and its Fourier coefficients $\gamma_i$ satisfy $\sum_{i\bmod R}|\gamma_i|\le2+\log
R$. Hence $\mathcal{S}_y=\sum_i\gamma_i\mathcal{S}_y(i/R)$, where
\[
\mathcal{S}_y(\beta):=\sum_{n\equiv y\bmod m}W_0(n/X)\,e\bigl(\beta n+an^k/q\bigr),
\]
and $|\mathcal{S}|\le m(2+\log R)\max_{y,\beta}|\mathcal{S}_y(\beta)|$.

\emph{Differencing with signs.} We have $\operatorname{rad}(q)\le m\le X^c\le q$. So we may choose a divisor $M_q$
of $q$ with $\operatorname{rad}(q)\mid M_q$ and $X^c\le M_q<X^{c+\omega}$, as in the proof of
Lemma~\ref{lem:Htwo}(c). Put
$M:=m_0M_q$, so that $m\mid M$, and $H:=\lfloor X/M\rfloor$; then $X^{h-\omega}/(2m)\le H\le X^h$. Let
$\xi_n:=W_0(n/X)e(\beta n+an^k/q)$ for $n\equiv y\pmod m$, and $\xi_n:=0$ otherwise. As $m\mid M$, the integers $n$ that
occur in the proof of \eqref{eq:WvdC}, with $A:=M$ and $Y:=H$, lie in one class modulo $m$ and in an interval of length
$4X$; there are at most $5X/m$ of them, and that proof gives, before the absolute values are taken,
\[
|\mathcal{S}_y(\beta)|^2\le\frac{5X}{mH^2}\sum_{|j|<H}(H-|j|)\sum_n\xi_{n+jM}\overline{\xi_n}.
\]
The term $j=0$ is at most $5X(3X/m+1)/(mH)\le20X^2/(m^2H)$. For $j\ne0$ and $n\equiv y\pmod m$ we have
\[
\xi_{n+jM}\overline{\xi_n}=e(\beta jM)\,W_j(n)\,e\Bigl(\frac{a((n+jM)^k-n^k)}q\Bigr),\qquad
W_j(x):=W_0\Bigl(\frac{x+jM}X\Bigr)W_0\Bigl(\frac xX\Bigr).
\]
Hence
\begin{equation}\label{eq:NT}
\frac{|\mathcal{S}_y(\beta)|^2}{(X/m)^2}\le\frac{20}H+\frac{5m}{XH}\,|\mathcal{T}|,
\end{equation}
where
\[
\mathcal{T}:=\sum_{0<|j|<H}\Bigl(1-\frac{|j|}H\Bigr)e(\beta jM)\sum_{n\equiv y\bmod m}W_j(n)\,
e\Bigl(\frac{a((n+jM)^k-n^k)}q\Bigr).
\]

\emph{The shifts.} Put $q_1:=q/M_q$, so that $X^{\rho-\omega}<q_1\le X^\rho$. For $j\ne0$ let $d:=(j,q_1)$, $v:=j/d$
and $Q:=q_1/d$; then $(v,Q)=1$. With $F_d(v,x):=\sum_{i=1}^k\binom ki(Md)^{i-1}x^{k-i}v^i$ we have
$(n+Mdv)^k-n^k=MdF_d(v,n)$, and the phase in $\mathcal{T}$ is $am_0F_d(v,n)/Q$. We write $\mathcal{T}=\sum_{d\mid q_1}
\mathcal{T}_d$ accordingly; there are at most $(k+1)^J$ numbers $d$. Let $\mu:=\log d/\log X$, so that
$X^{\rho-\mu-\omega}<Q\le X^{\rho-\mu}$.

\emph{The Fourier transform.} Fix $d$, and $v$ with $0<|dv|<H$ and $(v,Q)=1$. Let $\mathfrak{P}$ be the set of primes
$p\mid Q$ with $e_p:=v_p(Q)\ge2$, put $Q_2:=\prod_{p\in\mathfrak{P}}p^{e_p}$, $M_2:=\operatorname{rad}(Q_2)$,
$P_1:=m/M_2$ and $Q_1:=Q/Q_2$; then $Q_1$ is squarefree, $Q_1\mid P_1$ and $Q_2\ge Q/m$. Every prime $p\mid Q$ divides
$M$, so that $F_d(v,x)\equiv kvx^{k-1}\pmod p$. Let $\bar u_p'$ be the inverse of $Q/p^{v_p(Q)}$ modulo $p^{v_p(Q)}$;
then $am_0F_d(v,n)/Q\equiv\sum_{p\mid Q}\bar u_p'am_0F_d(v,n)/p^{v_p(Q)}\pmod1$. For $p\mid Q_1$ the term depends only on
$v$ and $n$ modulo $p$; for $n\equiv y\pmod m$ the product of the corresponding factors $e(\cdot)$ is therefore a number
$\chi(v)$ of modulus $1$ that depends only on $v$ modulo $Q_1$. We write $n=\tilde y+P_1x$ with $0\le\tilde y<P_1$ and
$\tilde y\equiv y\pmod{P_1}$; then $n\equiv y\pmod m$ if and only if $x\equiv y'\pmod{M_2}$, where $y'$ is the class
with $P_1y'\equiv y-\tilde y\pmod{M_2}$. Thus the inner sum in $\mathcal{T}$ is
\begin{equation}\label{eq:Nn}
\chi(v)\sum_{x\equiv y'\bmod M_2}W_v'(x)\prod_{p\in\mathfrak{P}}e\Bigl(\frac{\Phi_p(v,x)}{p^{e_p}}\Bigr),\qquad
W_v'(x):=W_{dv}(\tilde y+P_1x),
\end{equation}
where $\Phi_p(v,x):=\bar u_p'am_0F_d(v,\tilde y+P_1x)$. For $p\in\mathfrak{P}$ and a residue $z$ modulo $p$ with $p\nmid
z$, the polynomial $\Phi_p$, as a power series on $(z+p\mathbb{Z}_p)\times(y'+p\mathbb{Z}_p)$, has full bitype
$(1,k-1)$ and every order, with the constants $\bar u_p'am_0kzn_0^{k-1}$, $1/z$ and $P_1/n_0$, where $n_0:=\tilde
y+P_1y'$; these are units, since $p>3k$ and $p\nmid am_0P_1n_0$. The function $x\mapsto\mathbf 1_{x\equiv y'\bmod M_2}
\prod_pe(\Phi_p(v,x)/p^{e_p})$ has period $Q_2$; with $\bar u_p$ the inverse of $Q_2/p^{e_p}$ modulo $p^{e_p}$, its
Fourier coefficients are $Q_2^{-1}\prod_{p\in\mathfrak{P}}S_p(v,\bar u_p\ell)$, where $S_p(v,\lambda)$ is the sum of
Lemma~\ref{lem:Ndual} for $\Phi_p$, with $e=e_p$, $x_1=v$ and $y_2=y'$. By Poisson's summation formula, the sum over $x$
in \eqref{eq:Nn} is
\[
\frac1{Q_2}\sum_{\ell\in\mathbb{Z}}\widehat{W_v'}\Bigl(-\frac\ell{Q_2}\Bigr)\prod_{p\in\mathfrak{P}}S_p(v,\bar u_p\ell),
\qquad\text{where}\quad\widehat{W_v'}(\zeta):=\int_{\mathbb{R}}W_v'(x)\,e(-x\zeta)\,\mathrm{d}x .
\]
By Lemma~\ref{lem:Ndual}, with $N:=5<p$, $v_1:=1$ and $v_2:=k-1$, so that $v_2(v_2-1)$ is a unit, we have
$S_p(v,\lambda)=0$ unless $\lambda\equiv\gamma_p(z)\pmod p$, where $z\equiv v\pmod p$ and $\gamma_p(z)$ is the residue
of $\partial_2\Phi_p$ on the bidisk; otherwise $S_p(v,\lambda)=p^{e_p/2}\mathfrak{g}_p\,e(\Phi^*_p(v,\lambda)/p^{e_p})$,
where $|\mathfrak{g}_p|=1$ and $\mathfrak{g}_p$ depends only on $p$, $e_p$ and $z$, and where $\Phi^*_p$ is a power
series on $(z+p\mathbb{Z}_p)\times(\gamma_p(z)+p\mathbb{Z}_p)$ that has bitype $(-\frac1{k-2},\frac{k-1}{k-2})$ and
order $5$ apart from the linear terms, with unit constants. Hence, for $v\equiv z\pmod{\operatorname{rad}(Q)}$, the
inner sum in $\mathcal{T}$ is
\begin{equation}\label{eq:Ndualsum}
\frac{\chi(z)\mathfrak{g}(z)}{Q_2^{1/2}}\sum_{\ell\equiv\kappa^*(z)\bmod M_2}\widehat{W_v'}\Bigl(-\frac\ell{Q_2}\Bigr)
\prod_{p\in\mathfrak{P}}e\Bigl(\frac{\Phi^*_p(v,\bar u_p\ell)}{p^{e_p}}\Bigr),
\end{equation}
where $\mathfrak{g}(z):=\prod_p\mathfrak{g}_p$ and $\kappa^*(z)$ is the class modulo $M_2$ with
$\bar u_p\kappa^*(z)\equiv\gamma_p(z)\pmod p$ for all $p\in\mathfrak{P}$. The function $W_v'$ vanishes outside an
interval of length $3X/P_1$, and its derivatives satisfy $(W_v')^{(i)}\ll(P_1/X)^i$; its derivative with respect to $v$
satisfies the same bounds, multiplied by $dM/X\le d/H$. Integration by parts gives, for $i,i'\in\{0,1\}$ and every
$A\ge1$,
\begin{equation}\label{eq:NW}
\frac{\partial^{i+i'}}{\partial v^i\partial\zeta^{i'}}\widehat{W_v'}(\zeta)\ll_A\Bigl(\frac dH\Bigr)^i
\Bigl(\frac X{P_1}\Bigr)^{1+i'}\Bigl(1+\frac{|\zeta|X}{P_1}\Bigr)^{-A}.
\end{equation}

\emph{One variable.} By \eqref{eq:Ndualsum} and \eqref{eq:NW}, the inner sum in $\mathcal{T}$ is
\[
\ll Q_2^{-1/2}\Bigl(\frac X{P_1}+\frac{Q_2}{M_2}\Bigr)\le m^{1/2}X^{1-(\rho-\mu-\omega)/2}+X^{(\rho-\mu)/2}.
\]
Summing over the at most $2H/d$ numbers $v$, we obtain
\begin{equation}\label{eq:None}
\frac{5m}{XH}\,|\mathcal{T}_d|\ll m^{3/2}\bigl(X^{-\rho/2-\mu/2+\omega/2}+X^{\rho/2-1-3\mu/2}\bigr).
\end{equation}

\emph{Two variables.} Let $\delta:=(5\omega+4\vartheta)/22$, and suppose that $\mu\le\frac23(T-\delta)$. We put
$\tau:=T-\frac32\mu-\delta$, so that $\tau\ge0$. We split the numbers $v$ in $\mathcal{T}_d$ according to their sign and to their class
$z$ modulo $\operatorname{rad}(Q)$, into at most $2m$ parts, and in \eqref{eq:Ndualsum} we omit the $\ell$ with
$|\ell|>L_2:=X^\varepsilon P_1Q_2/X$; by \eqref{eq:NW}, they contribute $O(X^{-1})$ to $\mathcal{T}_d$. Consider the
positive numbers $v\equiv z$, say. The double sum over $v$ and $\ell$ has the form
\[
\sum_v\sum_\ell\phi(v,\ell)\,\mathfrak{a}(v,\ell),\qquad\phi(v,\ell):=\Bigl(1-\frac{dv}H\Bigr)
\widehat{W_v'}\Bigl(-\frac\ell{Q_2}\Bigr),
\]
with numbers $\mathfrak{a}(v,\ell)$ of modulus at most $1$. We write $\phi(v,\ell)$ as its value at the corner of the box with the least coordinates plus
integrals of $\partial_v\phi$, $\partial_\ell\phi$ and $\partial_v\partial_\ell\phi$; by \eqref{eq:NW}, as the sides of
the box are less than $H/d$ and $3L_2$, this shows that the double sum is
\[
\ll X^\varepsilon\,\frac X{P_1}\,\max_{v_1,\ell_1}\Bigl|\sum_{v\ge v_1}\sum_{\ell\ge\ell_1}\mathfrak{a}(v,\ell)\Bigr|,
\]
where the maximum is taken over the points $(v_1,\ell_1)$ of the box. We write $v=\tilde z+Q_1v'$ with $0\le\tilde
z<Q_1$ and $\tilde z\equiv z\pmod{Q_1}$, as in \textup{(O3)} in the proof of Proposition~\ref{prop:Apairs}. Then each of
these sums is, up to a factor of modulus $1$, a sum \eqref{eq:Hsum} with the modulus $Q_2$ and the class condition modulo
$M_2$, in the variables $v'$ and $\ell$, over sets of at most $N_v:=H/d$ and $N_\ell:=3L_2$ consecutive integers, with
the twist $e(\beta dMQ_1v')$, whose series $(x_1,x_2)\mapsto\Phi^*_p(\tilde z+Q_1x_1,\bar u_px_2)$ have bitype
$(-\frac1{k-2},\frac{k-1}{k-2})$ and order $5$ apart from the linear terms.

We apply Lemma~\ref{lem:Nthree} to these sums, with $r:=Q_2$ and $M_2$ in place of $M$; with
$(v_1,v_2):=(-\frac1{k-2},\frac{k-1}{k-2})$ and $(N_1,N_2):=(N_v,N_\ell)$ if $U\le2$, and with the two variables
interchanged, $(v_1,v_2):=(\frac{k-1}{k-2},-\frac1{k-2})$ and $(N_1,N_2):=(N_\ell,N_v)$, if $U>2$. The numbers $v_1-i$
$(0\le i\le3)$ and $v_2$ are $-(1+i(k-2))/(k-2)$ and $(k-1)/(k-2)$ in the first case, and $(k-1-i(k-2))/(k-2)$ and
$-1/(k-2)$ in the second; their numerators and denominators are nonzero integers of modulus less than $3k$, so that they
are units at the primes of $m$. We have $M_2\le m=X^\vartheta$,
\[
\frac{X^{h-\mu-\omega}}{2m}\le N_v\le X^{h-\mu},\qquad X^{l-\mu-\omega+\varepsilon}\le N_\ell\le3mX^{l-\mu+\varepsilon},
\qquad\frac{X^{\rho-\mu-\omega}}m\le Q_2\le X^{\rho-\mu},
\]
as $Q\le P_1Q_2\le mQ$. Hence, for large $X$, the first three conditions in \eqref{eq:Ncond} follow from
\eqref{eq:Nineq}, as $\vartheta,\omega\le\frac1{100}$, $t_0-\mu-8\tau\ge t_0-8T$ and $\min\{h,l\}-\mu-4\tau\ge
\min\{h,l\}-4T$. In both cases $N_1^4N_2\ge X^{h+l+3t_0-5\mu-5\omega-4\vartheta+\varepsilon}/16$, and the fourth
condition follows from
\[
22\tau=22T-33\mu-22\delta\le h+l+3t_0-\rho-4\mu-5\omega-4\vartheta .
\]
So each of the sums is at most $17X^{\omega/2}(1+\log Q_2)N_vN_\ell X^{-\tau}$, and therefore
\[
|\mathcal{T}_d|\ll\frac m{Q_2^{1/2}}\,X^{3\varepsilon}\,\frac X{P_1}\,X^{\omega/2}\,\frac Hd\,\frac{P_1Q_2}X\,X^{-\tau}+
X^{-1}=mX^{\omega/2+3\varepsilon}\,\frac Hd\,Q_2^{1/2}X^{-\tau}+X^{-1}.
\]
As $\rho/2-1-\frac32\mu-\tau=\rho/2-1-T+\delta=-h+\delta$, it follows that
\begin{equation}\label{eq:Ntwo}
\frac{5m}{XH}\,|\mathcal{T}_d|\ll m^2X^{\rho/2-1-3\mu/2-\tau+\omega/2+3\varepsilon}=m^2X^{-h+\delta+\omega/2+3\varepsilon}.
\end{equation}

\emph{Conclusion.} If $\mu>\frac23(T-\delta)$, then \eqref{eq:None} gives the bound $m^{3/2}(X^{-h+\omega/2}+
X^{-h+\delta})$, as $\rho\ge2h$, that is, $U+c\ge2$. The term $20/H$ in \eqref{eq:NT} is at most $40mX^{-h+\omega}$.
Summing over $d$ we obtain $|\mathcal{S}_y(\beta)|^2/(X/m)^2\ll m^2X^{-h+\delta+\omega+3\varepsilon}$, and therefore
\[
\mathcal{S}\ll mX^\varepsilon\max_{y,\beta}|\mathcal{S}_y(\beta)|\ll X^{1-h/2+\vartheta+(\delta+\omega)/2+3\varepsilon}.
\]
As $h/2=s^{\mathrm N}(U)$ and $\vartheta+\frac12(\delta+\omega)=\frac{12}{11}\vartheta+\frac{27}{44}\omega$, the
proposition follows.
\end{proof}

\subsubsection{Remarks}\label{ss:Nremarks}
\begin{remark}\label{rem:Nfurther}
The three differencing steps of Lemma~\ref{lem:Nthree} are all taken in the longer of the two variables. The research
note also treats a variant in which the last step has shifts in both variables. The Hessian of the resulting phase can
then vanish modulo $p$, and an estimate at the corresponding frequencies, of the kind of Lemma~\ref{lem:Ifold}, is
required; the note obtains in this way the saving $\frac4{23}$ in place of $\frac5{29}$ at $U=2$. This variant is
carried out in \S\ref{s:appP}; we have not examined the further devices of the note.
\end{remark}

\subsection{A difference in both variables after the signed shift}\label{s:appP}
In \S\ref{s:appN} the sums over the shift $v$ and the dual frequency $\ell$ are differenced three times in the longer
of the two variables (Lemma~\ref{lem:Nthree}). In the research note that is cited in \S\ref{s:appH} (\S4.1 there)
the last of these steps has shifts in both variables (Remark~\ref{rem:Nfurther}). After two steps in the first variable
the phase is, at each prime, to first order a multiple of a monomial $X_1^wX_2^{-1-w}$, a function that is homogeneous of
degree $-1$, and the last step replaces it by its derivative in the direction of the shift. In this section we show that
the Hessian of this derivative vanishes modulo $p$ for at most two directions, and that in these directions the phase
has a fold, as in \S\ref{s:appI} (Lemma~\ref{lem:Pshift}); so the completion in two variables of
Lemma~\ref{lem:Icomp} applies (Lemmas~\ref{lem:Pboth} and~\ref{lem:Ptwo}). This raises the saving at $U=2$ from
$\frac5{29}$ to $\frac4{23}$, the value of the note, on the interval $(\frac{152}{83},\frac{940}{427})$, and it lowers
the limit constant to $6.19852\ldots$ (Theorem~\ref{thm:Plimit}). 

\subsubsection{The result}\label{ss:Presult}
For $\frac{183}{100}\le U\le\frac{221}{100}$ put
\begin{equation}\label{eq:Pc}
c^{\mathrm P}(U):=\begin{cases}(3U+1)/11&(U\le\frac{90}{49}),\\(17U-4)/46&(\frac{90}{49}\le U\le2),\\
(13U+4)/46&(2\le U\le\frac{90}{41}),\\(4U-1)/11&(U\ge\frac{90}{41}),\end{cases}
\qquad s^{\mathrm P}(U):=\frac{1-c^{\mathrm P}(U)}2 ;
\end{equation}
the two definitions agree at $\frac{90}{49}$, $2$ and $\frac{90}{41}$, and
\begin{equation}\label{eq:Ps}
s^{\mathrm P}(U)=\frac{10-3U}{22},\quad\frac{50-17U}{92},\quad\frac{42-13U}{92},\quad\frac{6-2U}{11}
\end{equation}
on the four intervals, respectively. The function $s^{\mathrm P}$ is continuous and decreasing; it takes the values
$\frac{41}{200}$, $\frac{10}{49}$, $\frac4{23}$, $\frac6{41}$ and $\frac{79}{550}$ at $\frac{183}{100}$, $\frac{90}{49}$,
$2$, $\frac{90}{41}$ and $\frac{221}{100}$. For $\frac{79}{550}\le t\le\frac{41}{200}$ let $\psi^{\mathrm P}(t)$ be the
solution $U$ of the equation $s^{\mathrm P}(U)=t$, that is,
\[
\psi^{\mathrm P}(t):=\frac{10-22t}3,\quad\frac{50-92t}{17},\quad\frac{42-92t}{13},\quad\frac{6-11t}2
\]
for $t$ in $[\frac{10}{49},\frac{41}{200}]$, $[\frac4{23},\frac{10}{49}]$, $[\frac6{41},\frac4{23}]$ and
$[\frac{79}{550},\frac6{41}]$, respectively. With $\theta^{\mathrm N}$ as in \S\ref{ss:Nresult}, let
$\theta^{\mathrm P}(t):=\max\{\theta^{\mathrm N}(t),\psi^{\mathrm P}(t)\}$ for $\frac{79}{550}<t<\frac{41}{200}$, let
$\theta^{\mathrm P}(t):=\theta^{\mathrm N}(t)$ for the other numbers $t\in(0,\frac{41}{191}]$, and put
\[
\Lambda^{\mathrm P}:=\int_0^{41/191}\frac{\mathrm{d}t}{t\,\theta^{\mathrm P}(t)},\qquad
C_0^{\mathrm P}:=2+\log\frac{341}{41}+2\Lambda^{\mathrm P}.
\]
Thus $\theta^{\mathrm P}\ge\theta^{\mathrm N}$ and $C_0^{\mathrm P}\le C_0^{\mathrm N}$.

\begin{theorem}\label{thm:Plimit}
One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm P}-\mathfrak{c},
\]
where $\mathfrak{c}=0.016152\ldots$ is the number of \eqref{eq:Ec}, and $G^+(k)\le\frac12\bigl(C_0^{\mathrm P}-\mathfrak{c}
+o(1)\bigr)k$ as $k$ tends to infinity through the integers that are not powers of $2$. Here
$6.2146808<C_0^{\mathrm P}<6.2146812$ and $6.1985287<C_0^{\mathrm P}-\mathfrak{c}<6.1985292$; in particular
$C_0^{\mathrm P}-\mathfrak{c}=6.19852\ldots$.
\end{theorem}

Compared with Theorem~\ref{thm:Nlimit}, the constant decreases by $2(\Lambda^{\mathrm N}-\Lambda^{\mathrm P})=
0.001153\ldots$, from $6.199682\ldots$ to $6.19852\ldots$. The function $s^{\mathrm P}$ meets $\varsigma^\star$ at the points
$U=\frac{152}{83}$ and $U=\frac{940}{427}$, where $\varsigma^\star$ takes the values $\frac{17}{83}$ and $\frac{62}{427}$;
there $\varsigma^\star$ is given by the lines of the words $BABAABAA$ and $ABAABAABAA$ of Table~\ref{tab:Awords}. On
$[\frac{183}{100},\frac{221}{100}]$ one has $s^{\mathrm P}(U)>\varsigma^\star(U)$ exactly for $\frac{152}{83}<U<
\frac{940}{427}$, and $s^{\mathrm P}>s^{\mathrm N}$ on $[\frac{102}{55},\frac{102}{47}]$ (\S\ref{ss:Pverif}). Hence
$\theta^{\mathrm P}(t)=\psi^{\mathrm P}(t)>\theta^{\mathrm N}(t)$ for $\frac{62}{427}<t<\frac{17}{83}$, and
$\theta^{\mathrm P}=\theta^{\mathrm N}$ elsewhere. At $U=2$ the saving $\frac4{23}=0.1739\ldots$ takes the place of
$s^{\mathrm N}(2)=\frac5{29}=0.1724\ldots$.

The numbers \eqref{eq:Ps} arise as follows. For $\frac{183}{100}\le U\le\frac{221}{100}$ let
\begin{equation}\label{eq:PhT}
\begin{gathered}
c:=c^{\mathrm P}(U),\qquad h:=1-c,\qquad\rho:=U-c,\qquad l:=\rho-1,\\
t_0:=\max\{h,l\},\qquad m_0:=\min\{h,l\},\qquad T:=\frac{U-3c}2 .
\end{gathered}
\end{equation}
Then $t_0=h$ for $U\le2$ and $t_0=l$ for $U\ge2$, and
\[
s^{\mathrm P}(U)=\frac h2,\qquad h=1-\frac\rho2+T .
\]
In the proof of Proposition~\ref{prop:PS} below the sum $\mathcal{S}$ is differenced with signs as in the proof of
Proposition~\ref{prop:NS}, with shifts that are multiples of a divisor of $q$ of size about $X^c$, so that the diagonal
terms contribute $X^{-h}$ to $|\mathcal{S}/X|^2$. After the Fourier transform the shifts $j$ with $(j,q/M)$ of size
$X^\mu$ lead to sums over rectangles whose sides have the lengths $X^{t_0-\mu}$ and $X^{m_0-\mu}$, with a modulus of
size about $X^{\rho-\mu}$. These sums are differenced twice in the longer variable, with shifts that are multiples of
numbers of the sizes $X^{t_0-2T-\mu}$ and $X^{t_0-4T-\mu}$, and then once in both variables, with shifts that are
multiples of a number of size $X^{(h+l)/2-4T-\mu}$; the sums that result are completed with Lemma~\ref{lem:Icomp}.
With $\tau=T-\frac32\mu$ this saves $X^{-\tau}$ (Lemma~\ref{lem:Ptwo}), and the contribution is $X^{\rho/2-1-T}=X^{-h}$;
for $\mu\ge\frac23T$ the completion in one variable suffices. On the two middle intervals $T$ is the largest number
with $18T\le\frac32(h+l)+2t_0-\rho$, the condition that comes from the completion; these are the lines of the research
note, which uses them on $[\frac{46}{25},\frac{54}{25}]$. On the two outer intervals $T=m_0/8$; there the term of
Lemma~\ref{lem:Icomp} that contains the larger of the two lengths sets the limit. All the numbers \eqref{eq:PhT} are
linear in $U$ on each of the four intervals, and on $[\frac{183}{100},\frac{221}{100}]$ one has (\S\ref{ss:Pverif})
\begin{equation}\label{eq:Pineq}
\begin{gathered}
18T\le\tfrac32(h+l)+2t_0-\rho,\qquad8T\le m_0,\qquad8T-(t_0-m_0)\ge\tfrac7{100},\qquad m_0-\tfrac{14}3T\ge\tfrac1{10},\\
\rho-2t_0-\tfrac12(h+l)+10T\le6t_0-48T-\tfrac{12}{23},\qquad96T\le5(h+l)-\tfrac{16}{49},\\
\rho-t_0\ge\tfrac{83}{100},\qquad U+c\ge2+\tfrac{21}{50},\qquad T\ge\tfrac1{46},\qquad c\ge\tfrac{59}{100}.
\end{gathered}
\end{equation}

\subsubsection{The phases after a difference in both variables}\label{ss:Pshift}
For a rational number $w$ and $\gamma=(\gamma_1,\gamma_2)$ let
\[
Q_w(\gamma):=w(w-1)\,\gamma_1^2-2(w-1)(w+2)\,\gamma_1\gamma_2+(w+1)(w+2)\,\gamma_2^2,
\]
and put $a_w:=w^3-3w^2-12w+16$, $b_w:=-(w^3-9w-8)$ and
\[
A_w(\gamma):=w^2(w-1)(w-5)\,\gamma_1^2-2w(w-1)(w^2-2w-6)\,\gamma_1\gamma_2+(w+2)(w^3-2w^2-3w-24)\,\gamma_2^2 .
\]
One has $w(w-1)Q_w(\gamma)=\bigl(w(w-1)\gamma_1-(w-1)(w+2)\gamma_2\bigr)^2+2(w-1)(w+2)\gamma_2^2$, so that, for a prime
$p\ge5$ at which $w(w-1)$ is a unit, the form $Q_w$ has a nontrivial zero modulo $p$ if and only if $-2(w-1)(w+2)$ is a
square modulo $p$.

\begin{lemma}[shifted phases of degree $-1$]\label{lem:Pshift}
Let $p\ge5$ be a prime, and let $w$ be a rational number whose denominator is prime to $p$ such that $w$, $w-1$, $w+1$
and $w+2$ are units in $\mathbb{Z}_p$. Let $\Phi$ be a power series as in \S\ref{ss:Htwo} that has full bitype
$(w,-1-w)$ and order $4$, with constants $A$, $B_1$ and $B_2$. Let $c_1,c_2\in\mathbb{Z}_p$, not both divisible by $p$,
and let $\Phi^c$ be a power series on the same bidisk, with coefficients $\beta_{ab}\in\mathbb{Z}_p$ that satisfy
\eqref{eq:Idir} for $2\le a+b\le3$. Then
\[
\mathfrak{h}(\Phi^c)\equiv-3A^2B_1^2B_2^2\,w(w+1)\,Q_w(c_1B_1,c_2B_2)\pmod p ;
\]
this number is a unit if $p$ divides $c_1$ or $c_2$, and if it is not a unit, then $\Phi^c$ is of fold type.
\end{lemma}
\begin{proof}
Put $\gamma_i:=c_iB_i$, $F(X_1,X_2):=X_1^wX_2^{-1-w}$ and
\[
\mathcal{G}(X_1,X_2):=\gamma_1\frac{\partial F}{\partial X_1}+\gamma_2\frac{\partial F}{\partial X_2}=
\gamma_1w\,X_1^{w-1}X_2^{-1-w}-\gamma_2(w+1)\,X_1^wX_2^{-2-w},
\]
expanded in powers of $X_1-1$ and $X_2-1$ by the binomial series. As $(a+1)\binom w{a+1}=w\binom{w-1}a$ and
$(b+1)\binom{-1-w}{b+1}=-(w+1)\binom{-2-w}b$, the full bitype of $\Phi$ and \eqref{eq:Idir} show that the coefficients
of $\Phi^c$ of degrees $2$ and $3$ are congruent modulo $p$ to those of the series $A\,\mathcal{G}(1+B_1Y_1,1+B_2Y_2)$.
As in the proof of Lemma~\ref{lem:Ishift}, neither the factor $A$ nor the substitution $X_i-1=B_iY_i$ affects the
property of being of fold type, and together they multiply the number $\mathfrak{h}$ by $A^2B_1^2B_2^2$. So it suffices
to consider the coefficients $g_{ab}$ of $\mathcal{G}(1+Y_1,1+Y_2)$, which are
\[
g_{ab}=\gamma_1w\binom{w-1}a\binom{-1-w}b-\gamma_2(w+1)\binom wa\binom{-2-w}b .
\]
In particular
\[
g_{20}=\tfrac12w(w-1)L_{20},\qquad g_{02}=\tfrac12(w+1)(w+2)L_{02},\qquad g_{11}=-w(w+1)L_{11},
\]
with $L_{20}:=(w-2)\gamma_1-(w+1)\gamma_2$, $L_{02}:=w\gamma_1-(w+3)\gamma_2$ and $L_{11}:=(w-1)\gamma_1-(w+2)\gamma_2$,
and a computation gives $\mathfrak{h}(\mathcal{G})=4g_{20}g_{02}-g_{11}^2=-3w(w+1)Q_w(\gamma)$. This is the first
assertion. The second follows, as $Q_w(\gamma)\equiv w(w-1)\gamma_1^2$ if $p\mid\gamma_2$, and
$Q_w(\gamma)\equiv(w+1)(w+2)\gamma_2^2$ if $p\mid\gamma_1$.

Suppose now that $Q_w(\gamma)\equiv0\pmod p$; all congruences that follow are modulo $p$. By what was just shown,
$\gamma_1$ and $\gamma_2$ are units. If $g_{20}\equiv0$, then $L_{20}\equiv0$, so that $\gamma\equiv\lambda(w+1,w-2)$ with
$\lambda:=\gamma_1/(w+1)$, a unit; but $Q_w(w+1,w-2)=3w(w+1)$, so that $Q_w(\gamma)\equiv3w(w+1)\lambda^2$ would be a unit.
In the same way, if $g_{02}\equiv0$, then $\gamma\equiv\lambda(w+3,w)$ with $\lambda:=\gamma_2/w$, and
$Q_w(w+3,w)=3w(w+1)$. So $g_{20}$ and $g_{02}$ are units, and by the remark that follows \eqref{eq:Irank} it remains to
show that the cubic form $c_{\mathcal{G}}$ takes a unit value at $\kappa:=(-g_{11},2g_{20})$. A computation gives
\[
2\,c_{\mathcal{G}}(\kappa)=w(w-1)(w+1)\Bigl((w-2)A_w(\gamma)\,Q_w(\gamma)-12(w+2)\,\gamma_2^3\,(a_w\gamma_1+b_w\gamma_2)
\Bigr),
\]
and here $Q_w(\gamma)\equiv0$, while $w$, $w-1$, $w+1$, $w+2$ and $\gamma_2$ are units. The polynomials
$w^3-3w^2-12w+16$ and $w^3-9w-8$ have the resultant $6912=2^8\cdot3^3$, and their leading coefficients are $1$; so their
values at $w$ are not both divisible by $p$. Hence, if $a_w\gamma_1+b_w\gamma_2\equiv0$, then $\gamma\equiv\lambda(-b_w,a_w)$ with a unit
$\lambda$, and $Q_w(-b_w,a_w)=3w^3(w+1)^3$ is a unit, a contradiction. So $a_w\gamma_1+b_w\gamma_2$ and $c_{\mathcal{G}}(\kappa)$
are units, and $\Phi^c$ is of fold type.
\end{proof}

\subsubsection{Differencing in both variables}\label{ss:Pboth}
In this section $J$ is the number of the prime factors of $m$, and the sums are sums \eqref{eq:Hsum}.

\begin{lemma}[a difference in both variables]\label{lem:Pboth}
Suppose that every prime factor of $m$ is at least $13$, and let $w$ be a rational number such that, for every prime
$p\mid m$, its denominator is prime to $p$ and $w$, $w-1$, $w+1$ and $w+2$ are units in $\mathbb{Z}_p$. Let $r'$, $M'$,
$y_1$, $y_2$, $\alpha_1$, $\alpha_2$, $N_1$, $N_2$, $\mathcal{J}_1$, $\mathcal{J}_2$ and $C$ be as in
Lemma~\textup{\ref{lem:Iboth}}, and for every prime $p\mid M'$ let $\Phi_p$ be a power series with coefficients in
$\mathbb{Z}_p$ on the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has full bitype $(w,-1-w)$ and order
$4$. Then the sum $T$ formed with $r'$, $M'$ and the series $\Phi_p$ satisfies the inequality of
Lemma~\textup{\ref{lem:Iboth}}.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:Iboth} uses the bitype of the series only in order to show, by
Lemma~\ref{lem:Ishift}, that every series $\Phi_{p,k}$ that occurs there has a unit Hessian or is of fold type; the rest of that proof, including the
application of Lemma~\ref{lem:Icomp}, requires only that the prime factors of $M'$ are at least $13$. Here the
coefficients of $\Phi_{p,k}$ satisfy \eqref{eq:Idir} for $2\le a+b\le3$, with a pair $c$ that is not divisible by $p$,
and Lemma~\ref{lem:Pshift} gives the same conclusion.
\end{proof}

\begin{lemma}[two differences in the first variable and one in both]\label{lem:Ptwo}
Let $0<\omega\le1$, and suppose that every prime factor of $m$ lies in $[13,X^\omega]$. Let $v_1$ and $v_2$ be rational
numbers with $v_1+v_2=1$ such that, for every prime $p\mid m$, their denominators are prime to $p$ and the numbers
$v_1$, $v_1-1$, $v_1-2$, $v_1-3$ and $v_2$ are units in $\mathbb{Z}_p$. Let $r$, $M$, $\epsilon_p$, $y_1$, $y_2$,
$\alpha_1$ and $\alpha_2$ be as in Lemma~\textup{\ref{lem:Nthree}}, and for every prime $p\mid M$ let $\Psi_p$ be a power
series with coefficients in $\mathbb{Z}_p$ on the bidisk $(y_1+p\mathbb{Z}_p)\times(y_2+p\mathbb{Z}_p)$ that has bitype
$(v_1,v_2)$ and order $6$ apart from the linear terms. Let $N_1$, $N_2$, $\mathcal{J}_1$, $\mathcal{J}_2$ and $S$ be as
in Lemma~\textup{\ref{lem:Nthree}}, and put $N_+:=\max\{N_1,N_2\}$ and $N_-:=\min\{N_1,N_2\}$. Let $T\ge\tau\ge0$, and
suppose that
\begin{equation}\label{eq:Pcond}
\begin{gathered}
MX^\omega N_1\le r,\qquad MX^{4T+\omega}\le N_-,\qquad N_+\le N_-X^{8T-2\omega},\qquad X^{8\tau}\le N_-,\\
r\le N_1^{7/2}N_2^{3/2}X^{-10T-8\tau},\qquad M^2rX^{10T}\le N_1^{5/2}N_2^{1/2}N_+^6X^{-48\tau},\\
M^{14}X^{10\omega}\le(N_1N_2)^5X^{-96\tau}.
\end{gathered}
\end{equation}
Then $|S|\le20\cdot6^{J/8}X^{\omega/2}(2+\log r)\,N_1N_2X^{-\tau}$.
\end{lemma}
\begin{proof}
Let $L:=1+\log r$, and $\Sigma(S'):=|S'|/(N_1N_2)$ for a sum $S'$, as in the proof of Lemma~\ref{lem:Nthree}.
For $j\in\{1,2\}$ a sum \eqref{eq:Hsum} is of \emph{level} $j$ if it has no twists, if it is taken over sets of at most $N_1$
and at most $N_2$ consecutive integers, if its modulus $r'>1$ divides $r$ (all exponents being at least $2$), and if its
series have full bitype $(v_1-j,v_2)$ and order $6-j$. Put $\Theta_j:=X^{-2^j\tau}$. As in that proof, part~(b) of the
proof of Lemma~\ref{lem:Htwo} applies to $S$ and to the sums of level $1$, and part~(a) applies to the sums of levels
$1$ and $2$, since $1-(v_1-j)-v_2=j$ is a unit; so a sum $S'$ of level $j\in\{1,2\}$ with modulus $r'$ satisfies
$\Sigma(S')\le r'L^2/(N_1N_2)$. We may suppose that $\tau\ge\omega/2$, since otherwise the assertion is trivial; then
$2T\ge\omega$. Let $S'$ be $S$ or a sum of level $1$, with modulus $r'$, and let $B$ be a number with
$\operatorname{rad}(r')\mid B\mid r'$ and $B\le N_1$. As in \eqref{eq:Nstep}, part~(b) gives
\begin{equation}\label{eq:Pstep}
\Sigma(S')^2\le\frac{48B}{N_1}+12\max_h\Sigma(S'_h)+\frac{48MB}{r'},
\end{equation}
where the maximum is taken over the $h$ with $r_h>1$, and for these $h$ the sum $S'_h$ is, up to a factor of modulus
$1$, a sum of the next level whose modulus divides $r'/B$.

\emph{Level $2$.} Let $S_2$ be of level $2$, with modulus $r_2$. If $r_2\le N_1N_2\Theta_2$, then
$\Sigma(S_2)\le L^2\Theta_2$. Otherwise put $C_*:=(N_1N_2)^{1/2}X^{-4T}$. Then $\operatorname{rad}(r_2)\le M\le C_*$, by
the second condition in \eqref{eq:Pcond}, and $C_*\le r_2$, as $\tau\le T$. Starting from $\operatorname{rad}(r_2)$
we multiply by prime factors of $r_2/C$ as long as $C<C_*$, and obtain a number $C$ with $\operatorname{rad}(r_2)\mid
C\mid r_2$ and $C_*\le C<C_*X^\omega$; by the third condition in \eqref{eq:Pcond}, $C\le N_-$. The series of $S_2$ have
full bitype $(w,-1-w)$ with $w:=v_1-2$, and $w$, $w-1$, $w+1$ and $w+2$ are the units $v_1-2$, $v_1-3$, $v_1-1$ and $v_1$.
So Lemma~\ref{lem:Pboth} applies, and with $\mathcal{L}:=2+\log r$ it gives
\[
\Sigma(S_2)^2\le288\cdot6^J\mathcal{L}^2\Bigl(\frac{C^2}{N_1N_2}+\frac{r_2}{CN_1N_2}+\frac1{N_-}+
\frac{M^{1/3}}{N_+}\Bigl(\frac{r_2}C\Bigr)^{\frac16}+M^{\frac76}\Bigl(\frac C{r_2}\Bigr)^{\frac56}\Bigr).
\]
Here $C^2/(N_1N_2)<X^{2\omega}\Theta_3$. The modulus $r_2$ is at most $r/(B_1B_2)$, where $B_1\ge N_1X^{-2T}$ and
$B_2\ge N_1X^{-4T}$ are the numbers of the two steps below; so $r_2/C\le rX^{10T}N_1^{-5/2}N_2^{-1/2}$, and the fifth and
the sixth condition in \eqref{eq:Pcond} show that the second and the fourth term are at most $\Theta_3$. The third term
is at most $\Theta_3$ by the fourth condition. Finally $C/r_2<C_*X^\omega/(N_1N_2\Theta_2)\le X^\omega(N_1N_2)^{-1/2}$, as
$\tau\le T$, and the last condition shows that the last term is at most $\Theta_3$. Hence $\Sigma(S_2)^2\le1440\cdot
6^JX^{2\omega}\mathcal{L}^2\Theta_3$, and in both cases
\[
\Sigma(S_2)\le K_2\Theta_2,\qquad K_2:=38\cdot6^{J/2}X^\omega\mathcal{L}^2 .
\]

\emph{Level $1$.} Let $S_1$ be of level $1$, with modulus $r_1$. If $r_1\le N_1N_2\Theta_1$, then
$\Sigma(S_1)\le L^2\Theta_1$. Otherwise $N_1X^{-4T}\le r_1$, and $\operatorname{rad}(r_1)\le M\le N_1X^{-4T}$; so we may
choose $B_2$ with $\operatorname{rad}(r_1)\mid B_2\mid r_1$ and $N_1X^{-4T}\le B_2<N_1X^{-4T+\omega}$, as in the proof of
Lemma~\ref{lem:Htwo}(c); then $B_2\le N_1$. In \eqref{eq:Pstep} the first term is at most $48X^\omega\Theta_2$, and the
last one is less than $48MX^{\omega-4T}/(N_2\Theta_1)\le48X^{-8T+2\tau}\le48\Theta_2$, by the second condition in
\eqref{eq:Pcond}. Hence $\Sigma(S_1)^2\le(96X^\omega+12K_2)\Theta_2\le552\cdot6^{J/2}X^\omega\mathcal{L}^2\Theta_2$, and in
both cases
\[
\Sigma(S_1)\le K_1\Theta_1,\qquad K_1:=24\cdot6^{J/4}X^{\omega/2}\mathcal{L}^2 .
\]

\emph{Level $0$.} We have $N_1X^{-2T}\le r$ and $M\le N_1X^{-2T}$, so we may choose $B_1$ with
$\operatorname{rad}(r)\mid B_1\mid r$ and $N_1X^{-2T}\le B_1<N_1X^{-2T+\omega}$. In \eqref{eq:Pstep} the first term is
at most $48X^\omega\Theta_1$, and the last one is less than $48MN_1X^{\omega-2T}/r\le48\Theta_1$, by the first condition
in \eqref{eq:Pcond}. Hence
\[
\Sigma(S)^2\le(96X^\omega+12K_1)\Theta_1\le384\cdot6^{J/4}X^\omega\mathcal{L}^2\Theta_1,
\]
and $\Sigma(S)\le20\cdot6^{J/8}X^{\omega/2}\mathcal{L}X^{-\tau}$, as $\Theta_1=X^{-2\tau}$.
\end{proof}

\subsubsection{The sums \texorpdfstring{$\mathcal{S}$}{S} near \texorpdfstring{$U=2$}{U=2}}\label{ss:PS}
\begin{proposition}\label{prop:PS}
Let $k\ge5$. In the situation of \S\ref{s:exp}, suppose that $m\le X$, that every prime factor of $m$ lies in
$(3k,X^\omega]$, where $0<\omega\le\frac1{100}$, that $\vartheta\le\frac1{100}$ and that $\frac{183}{100}\le U\le
\frac{221}{100}$. Then, for every $\varepsilon>0$,
\[
\mathcal{S}\ll X^{1-s^{\mathrm P}(U)+2\vartheta+\omega+\varepsilon},
\]
with an implied constant at most $c(k,\varepsilon)^J$.
\end{proposition}
\begin{proof}
We repeat the proof of Proposition~\ref{prop:NS}, with the following changes. The numbers $c$, $h$, $\rho$, $l$, $t_0$
and $T$ are those of \eqref{eq:PhT}; they satisfy \eqref{eq:Pineq}, which takes the place of \eqref{eq:Nineq}. In
particular $c\ge\frac{59}{100}$, so that $\operatorname{rad}(q)\le m\le X^c\le q$, and $U+c\ge2$. In the paragraph on
the Fourier transform, Lemma~\ref{lem:Ndual} is applied with $N:=6<p$, so that the series $\Phi^*_p$ have bitype
$(-\frac1{k-2},\frac{k-1}{k-2})$ and order $6$ apart from the linear terms. In the paragraph on two variables we put
$\delta:=\omega+\vartheta$, we suppose that $\mu\le\frac23(T-\delta)$, and we put $\tau:=T-\frac32\mu-\delta\ge0$; and we
apply Lemma~\ref{lem:Ptwo} in place of Lemma~\ref{lem:Nthree}, with $r:=Q_2$, with $M_2$ in place of $M$, and with the
same choice of $(v_1,v_2)$ and $(N_1,N_2)$ as there. The numbers $v_1-i$ $(0\le i\le3)$ and $v_2$ are units at the
primes of $m$, as was shown there, and these primes exceed $3k\ge15$. By \eqref{eq:PhT}, $N_1$ is the sum over the
longer variable: $t_0=h$ and $(N_1,N_2)=(N_v,N_\ell)$ for $U\le2$, and $t_0=l$ and $(N_1,N_2)=(N_\ell,N_v)$ for $U>2$.

It remains to verify \eqref{eq:Pcond}. We have $M_2\le m=X^\vartheta$ and, by the bounds in the proof of
Proposition~\ref{prop:NS},
\[
\begin{gathered}
\tfrac12X^{t_0-\mu-\omega-\vartheta}\le N_1\le3X^{t_0-\mu+\vartheta+\varepsilon},\qquad
\tfrac12X^{m_0-\mu-\omega-\vartheta}\le N_2\le3X^{m_0-\mu+\vartheta+\varepsilon},\\
X^{\rho-\mu-\omega-\vartheta}\le Q_2\le X^{\rho-\mu}.
\end{gathered}
\]
Moreover $8\tau=8T-12\mu-8\delta$, and $\mu\le\frac23T$. Hence, for large $X$ and as $\vartheta,\omega\le\frac1{100}$,
the conditions \eqref{eq:Pcond} follow from \eqref{eq:Pineq}, in this order: the first from $\rho-t_0\ge\frac{83}{100}$;
the second from $m_0-\frac{14}3T\ge\frac1{10}$; the third from $8T-(t_0-m_0)\ge\frac7{100}$; the fourth from $8T\le m_0$,
as $8\delta>\omega+\vartheta$; the fifth from $18T\le\frac32(h+l)+2t_0-\rho=\frac72t_0+\frac32m_0-\rho$, which gives
$\frac72(t_0-\mu)+\frac32(m_0-\mu)-10T-8\tau-(\rho-\mu)\ge8\mu+8\delta$, together with $8\delta>5(\omega+\vartheta)$; the
sixth from the inequality in the second line of \eqref{eq:Pineq}, as $48\delta>11\vartheta+9\omega$; and the last from
$96T\le5(h+l)$, as $96\delta>24\vartheta+20\omega$. In each case the terms in $\mu$ have the right sign, and the
constants $2$ and $3$ are absorbed for large $X$, as $\omega>0$. So each of the sums is at most
$20\cdot6^{J/8}X^{\omega/2}(2+\log Q_2)N_vN_\ell X^{-\tau}$, and \eqref{eq:Ntwo} follows as before, with an implied
constant at most $c(k,\varepsilon)^J$; here $\rho/2-1-\frac32\mu-\tau=\rho/2-1-T+\delta=-h+\delta$.

In the conclusion, for $\mu>\frac23(T-\delta)$ the bound \eqref{eq:None} gives $m^{3/2}(X^{-h+\omega/2}+X^{-h+\delta})$,
as $\rho\ge2h$. As in the proof of Proposition~\ref{prop:NS} we obtain $\mathcal{S}\ll
X^{1-h/2+\vartheta+(\delta+\omega)/2+3\varepsilon}$. As $h/2=s^{\mathrm P}(U)$ and $\vartheta+\frac12(\delta+\omega)=
\frac32\vartheta+\omega$, the proposition follows.
\end{proof}

\subsubsection{Remarks}\label{ss:Premarks}
\begin{remark}\label{rem:Pfurther}
Of the decrease $2(\Lambda^{\mathrm N}-\Lambda^{\mathrm P})=0.001153\ldots$, the two middle pieces of $s^{\mathrm P}$,
which belong to $t\in(\frac6{41},\frac{10}{49})$, give $0.001146\ldots$ (\S\ref{ss:Pverif}); the outer pieces give the
rest. The forms $Q_w$ that occur in the proof of Proposition~\ref{prop:PS} belong to $w=-\frac{2k-3}{k-2}$ for $U\le2$ and
to $w=-\frac{k-3}{k-2}$ for $U>2$, and $-2(w-1)(w+2)$ is then $-2(3k-5)/(k-2)^2$ and $2(2k-5)(k-1)/(k-2)^2$; so the
Hessian of the phase in Lemma~\ref{lem:Pshift} vanishes modulo $p$ for some directions exactly at the primes $p$ modulo
which $-2(3k-5)$, respectively $2(2k-5)(k-1)$, is a square. The research note
contains further devices for the sums over rectangles, among them further arithmetic differences and Fourier transforms
in one of the variables; we have not examined them.
\end{remark}

\subsection{The saving functions, and the proofs of Theorems~\ref{thm:Flimit}, \ref{thm:Hlimit},
\ref{thm:Ilimit}, \ref{thm:Nlimit} and~\ref{thm:Plimit}}\label{ss:Dlimit}
The five theorems are proved together. The letters F, H, I, N and P refer to \S\S\ref{s:appF}, \ref{s:appH},
\ref{s:appI}, \ref{s:appN} and~\ref{s:appP}, in this order. In this subsection X denotes one of them, and X$'$ the
letter that precedes it; the functions with the index F$'$ are those of Appendix~\ref{s:appendix}, that is,
$\varsigma^{\mathrm F'}:=\varsigma^\star$, $\sigma_k^{\mathrm F'}:=\sigma_k$ and $\theta_k^{\mathrm F'}:=\theta_k$.

\begin{definition}\label{def:Dsaving}
Let $k\ge5$, $U>1$ and $\vartheta\ge0$. For $\mathrm X=\mathrm F,\mathrm H,\mathrm I,\mathrm N,\mathrm P$, in this
order, let $\varsigma^{\mathrm X}(U,\vartheta)$ denote the largest of the number $\varsigma^{\mathrm X'}(U,\vartheta)$
and of the numbers (f$^{\mathrm X}$) below, a number being admitted only when the conditions stated with it hold. In
(f$^{\mathrm F}$), (f$^{\mathrm H}$) and (f$^{\mathrm I}$) the integer $D$ satisfies $3\le D\le k-2$, the numbers $E_1$
and $E_2$ are as in Corollary~\ref{cor:Amv}, and $E_6$ is as in Corollary~\ref{cor:Acancel}.
\begin{enumerate}
\item[\textup{(f$^{\mathrm F}$)}] For words $w\in\mathcal{W}$, provided that $U\ge D-\frac12$, that
$U/(D+1)+\vartheta<1$ and that $\vartheta\le\vartheta_{D,w}^{\mathrm F}$: the number
\[
\frac{\min\{1,E_1,E_2,E_5^w,E_6\}-2\vartheta}{D(D+1)},
\]
with $E_5^w$ as in Corollary~\ref{cor:Fcancel}.
\item[\textup{(f$^{\mathrm H}$)}] For $\iota\in\{1,2\}$, provided that $U\ge D-\frac12$ and $U/(D+1)+\vartheta<1$,
and, if $\iota=2$, that \eqref{eq:Hcond} holds: the number that is formed as in (f$^{\mathrm F}$), with
$E_{5,\iota}^{\mathrm H}$ of Corollary~\ref{cor:Hcancel} in place of $E_5^w$.
\item[\textup{(f$^{\mathrm I}$)}] Provided that $U\ge D+D\vartheta$ and that $U/(D+1)+\vartheta<1$: the number that
is formed as in (f$^{\mathrm F}$), with $E_5^{\mathrm I}$ of Corollary~\ref{cor:Ipairs} in place of $E_5^w$.
\item[\textup{(f$^{\mathrm N}$)}] Provided that $k\ge100$, that $\vartheta\le\frac1{100}$ and that
$\frac{31}{17}\le U\le\frac{31}{14}$: the number $s^{\mathrm N}(U)-2\vartheta$, with $s^{\mathrm N}$ as in
\eqref{eq:Ns}.
\item[\textup{(f$^{\mathrm P}$)}] Provided that $k\ge100$, that $\vartheta\le\frac1{100}$ and that
$\frac{183}{100}\le U\le\frac{221}{100}$: the number $s^{\mathrm P}(U)-2\vartheta$, with $s^{\mathrm P}$ as in
\eqref{eq:Pc}.
\end{enumerate}
Let $\sigma_k^{\mathrm X}$ and $\theta_k^{\mathrm X}$ be defined as $\sigma_k$ and $\theta_k$ in
Definition~\ref{def:Asaving}, with $\varsigma^{\mathrm X}$ in place of $\varsigma^\star$.
\end{definition}

\begin{lemma}\label{lem:Dsaving}
Let $k\ge5$, and let X be one of the letters F, H, I, N and P.

\textup{(i)} Lemma~\textup{\ref{lem:Asaving}} holds with $\varsigma^{\mathrm X}$ and $\sigma_k^{\mathrm X}$ in place of
$\varsigma^\star$ and $\sigma_k$, when in part~\textup{(i)} the number $p_1(k)$ is replaced by the larger of $p_1(k)$
and $p_2(k)$. Moreover $\varsigma^{\mathrm X}\ge\varsigma^{\mathrm X'}$, $\sigma_k^{\mathrm X}\ge\sigma_k^{\mathrm X'}$
and $\theta_k^{\mathrm X}\ge\theta_k^{\mathrm X'}$.

\textup{(ii)} Let $t>0$ and $0\le\vartheta\le\frac12$. For integers $D$ with $3\le D\le k-2$ put $T:=D(D+1)t$,
$\ell_D:=\max\{\frac12(D+1)(T+(D+1)\vartheta),D-\frac12\}$ and
\[
r_{D,1}:=\frac{(D+1)\bigl(D-1-T-(2D+1)\vartheta\bigr)}{D-2},\qquad
r_{D,2}:=(D+1)\Bigl(1-\vartheta-\frac{T+2\vartheta}{2D-1}\Bigr),
\]
and define the following sets, of which the first three are empty if $T+2\vartheta>1$.
\begin{enumerate}
\item[\textup{(a)}] For $w\in\mathcal{W}$, the set $\mathcal{Q}_D^w$ is empty if $\vartheta>\vartheta_{D,w}^{\mathrm F}$,
and otherwise it is the interval from $\ell_D$ to the least $r_D^w$ of the numbers $r_{D,1}$, $r_{D,2}$ and
\[
\frac{(D+1)\bigl(D+1-P_w-\kappa_w-T-(D+\frac72+2P_wD)\vartheta\bigr)}{D+1-2P_w}.
\]
\item[\textup{(b)}] For $\iota\in\{1,2\}$, the set $\mathcal{Q}_{D,\iota}^{\mathrm H}$ is empty if $\iota=2$ and
$\vartheta>1/(16D)$, and otherwise it is the interval from $\ell_D$ to the number $r_{D,\iota}^{\mathrm H}$, which for
$\iota=1$ is the least of $r_{D,1}$, $r_{D,2}$ and $(D+1)(5D+1-4T-(9D+15)\vartheta)/(5D+1)$, and for $\iota=2$ the least
of $r_{D,1}$, $r_{D,2}$ and the numbers
\[
\frac{(D+1)\bigl(11D+6-10T-(17D+34)\vartheta\bigr)}{11D+5},\qquad D+\tfrac12-(2D+1)\vartheta .
\]
\item[\textup{(c)}] Put $t':=t+(3D+4)\vartheta/(D(D+1))$. The set $\mathcal{Q}_D^{\mathrm I}$ is the interval from
the larger of the numbers $\frac12(D+1)(T+(D+1)\vartheta)$ and $D+D\vartheta$ to the least $r_D^{\mathrm I}$ of the
eight numbers $r_{D,1}$, $r_{D,2}$ and $\phi_{D,i}^{\mathrm I}(t')$ with $1\le i\le6$.
\item[\textup{(d)}] The set $\mathcal{V}^{\mathrm N}$ is empty if $k<100$ or $\vartheta>\frac1{100}$, and otherwise it
is the set of the numbers $U\in[\frac{31}{17},\frac{31}{14}]$ with $s^{\mathrm N}(U)\ge t+2\vartheta$; the set
$\mathcal{V}^{\mathrm P}$ is defined in the same way, with $[\frac{183}{100},\frac{221}{100}]$ and $s^{\mathrm P}$.
\end{enumerate}
The sets of \textup{(a)}, \textup{(b)} and \textup{(c)} belong to the letters F, H and I, and $\mathcal{V}^{\mathrm N}$
and $\mathcal{V}^{\mathrm P}$ to N and P; these two are empty or intervals with the left end points $\frac{31}{17}$ and
$\frac{183}{100}$. Every number $U$ with $1<U\le k\vartheta$ that lies in a set which belongs to X or to a preceding
letter satisfies $\varsigma^{\mathrm X}(U,\vartheta)\ge t$, and part~\textup{(iii)} of
Lemma~\textup{\ref{lem:Achain}} holds for $\sigma_k^{\mathrm X}$ and $\theta_k^{\mathrm X}$ when these sets may occur in
the chains.
\end{lemma}
\begin{proof}
(i) As $\varsigma^{\mathrm X}$ is the larger of $\varsigma^{\mathrm X'}$ and of the numbers (f$^{\mathrm X}$), we may
proceed letter by letter, starting from Lemma~\ref{lem:Asaving}, and it suffices to consider the numbers
(f$^{\mathrm X}$). In the situation of Lemma~\ref{lem:Asaving}(i), with the larger of $p_1(k)$ and $p_2(k)$ in place of
$p_1(k)$, one has $p_1(k)\ge3k$ and $m\le X$, and $\omega<1/k\le\frac1{100}$ when $k\ge100$. So the numbers in
(f$^{\mathrm F}$), (f$^{\mathrm H}$) and (f$^{\mathrm I}$), when they are admitted, are the exponents of
Corollaries~\ref{cor:Fcancel}, \ref{cor:Hcancel} and~\ref{cor:Ipairs}, whose hypotheses then hold, and
$X^{1+\varepsilon+\omega-\varrho}\le X^{1-\varrho+10\omega+\varepsilon}$; and Propositions~\ref{prop:NS}
and~\ref{prop:PS} apply when the numbers in (f$^{\mathrm N}$) and (f$^{\mathrm P}$) are admitted, and their bounds are
at most $X^{1-\varsigma+10\omega+\varepsilon}$, where $\varsigma$ is that number. The implied constants are at most
$c(k,\varepsilon)^J$; for (f$^{\mathrm F}$) the number $J$ enters as in Lemma~\ref{lem:Acancel} and through the
constants of Lemma~\ref{lem:Fline}. The numbers (f$^{\mathrm X}$) are nonincreasing in $\vartheta$, the conditions
attached to them remain valid when $\vartheta$ decreases, and they are less than $\frac12$; those in (f$^{\mathrm F}$),
(f$^{\mathrm H}$) and (f$^{\mathrm I}$) are at most $1/(D(D+1))\le\frac1{12}$. Each of them, as a function of
$(U,\vartheta)$ with the value $0$ where it is not admitted or negative, is the positive part of a continuous function on
a closed set, and $0$ outside it, as in case~(f) in the proof of Lemma~\ref{lem:Asaving}(ii) (the functions
$\eta_{D,\iota}^{\mathrm H}$ and $\eta_D^{\mathrm I}$ are continuous, as minima of linear functions); so it is upper
semicontinuous, and that proof applies. The last assertion of (i) is clear from the definitions, and it gives
$\sigma_k^{\mathrm X}\ge\sigma_k$ and $\theta_k^{\mathrm X}\ge\theta_k$; so the first and the last assertions of
part~(iii) of Lemma~\ref{lem:Asaving}, and the bound $\sigma_k^{\mathrm X}(\frac94)\ge\frac18$, hold. The numbers in
(f$^{\mathrm F}$), (f$^{\mathrm H}$) and (f$^{\mathrm I}$) are admitted only for $U\ge\frac52$, and those in
(f$^{\mathrm N}$) and (f$^{\mathrm P}$) only for $U\le\frac{221}{100}<\frac94$; hence $\sigma_k^{\mathrm X}(\frac94)\le
\varsigma^{\mathrm X}(\frac94,\frac9{4k})=\varsigma^\star(\frac94,\frac9{4k})$, which is at most $\frac{271}{1944}$, as in
the proof of Lemma~\ref{lem:Asaving}(iii).

(ii) Let $U$ be as stated. If $U\in\mathcal{Q}_D^w$, then $\vartheta\le\vartheta_{D,w}^{\mathrm F}$ and
$U\ge D-\frac12$; the inequality $U\ge\frac12(D+1)(T+(D+1)\vartheta)$ says that $E_1\ge T+2\vartheta$, and the three
inequalities $U\le r_D^w$ say that $E_2$, $E_6$ and $E_5^w$ are at least $T+2\vartheta$; moreover $1\ge T+2\vartheta$,
and $U/(D+1)+\vartheta<1$, as $E_6>0$. So the number in (f$^{\mathrm F}$) that belongs to $D$ and $w$ is admitted, and it
is at least $t$. The same argument applies to the numbers in (f$^{\mathrm H}$) and (f$^{\mathrm I}$) when $U$ lies in
$\mathcal{Q}_{D,\iota}^{\mathrm H}$ or in $\mathcal{Q}_D^{\mathrm I}$. There the third inequality
$U\le r_{D,\iota}^{\mathrm H}$ says that $E_{5,\iota}^{\mathrm H}\ge T+2\vartheta$: with $U_1:=U/(D+1)$, for $\iota=1$
it reads $\frac14(5D+1)(1-U_1)\ge T+\frac14(9D+15)\vartheta$, and for $\iota=2$ it reads
$\frac1{10}(11D+5)(1-U_1)+\frac1{10}\ge T+\frac1{10}(17D+34)\vartheta$; for $\iota=2$ the fourth inequality and the
condition $\vartheta\le1/(16D)$ are \eqref{eq:Hcond}. The six inequalities $U\le\phi_{D,i}^{\mathrm I}(t')$ say that
$D+1-U+e_i(U)\ge T+(3D+4)\vartheta$ for the six terms $e_i(U)$ of \eqref{eq:Ieta} (\S\ref{ss:Iresult}), that is, that
$E_5^{\mathrm I}\ge T+2\vartheta$; and $U\ge D+D\vartheta$ on $\mathcal{Q}_D^{\mathrm I}$. If
$U\in\mathcal{V}^{\mathrm N}$, then $k\ge100$, $\vartheta\le\frac1{100}$ and $\frac{31}{17}\le U\le\frac{31}{14}$, so
that the number in (f$^{\mathrm N}$) is admitted, and it is at least $t$; and the same holds for
$\mathcal{V}^{\mathrm P}$. As $s^{\mathrm N}$ and $s^{\mathrm P}$ are decreasing, $\mathcal{V}^{\mathrm N}$ and
$\mathcal{V}^{\mathrm P}$ are empty or intervals with the stated left end points. By the monotonicity in~(i),
$\varsigma^{\mathrm X}(U,\vartheta)\ge t$ in each case. The proof of part~(iii) of Lemma~\ref{lem:Achain} uses part~(i)
of that lemma only to the effect that a number $U$ which lies in one of the intervals satisfies
$\varsigma^\star(U,\vartheta)\ge t$. So it applies to $\sigma_k^{\mathrm X}$ and $\theta_k^{\mathrm X}$, with these sets
in addition.
\end{proof}

\begin{lemma}\label{lem:Dband}
\textup{(i)} Let $D\ge3$ and $p_{D+1}<t<p_D$. Then $\liminf_{k\to\infty}\theta_k^{\mathrm F}(t)\ge\theta_D^w(t)$ for
$w\in\mathcal{W}$, $\liminf_{k\to\infty}\theta_k^{\mathrm H}(t)\ge\theta_{D,\iota}^{\mathrm H}(t)$ for $\iota\in\{1,2\}$,
and $\liminf_{k\to\infty}\theta_k^{\mathrm I}(t)\ge\theta_D^{\mathrm I}(t)$.

\textup{(ii)} One has $\liminf_{k\to\infty}\theta_k^{\mathrm N}(t)\ge\psi^{\mathrm N}(t)$ for $\frac7{47}<t<\frac15$,
and $\liminf_{k\to\infty}\theta_k^{\mathrm P}(t)\ge\psi^{\mathrm P}(t)$ for $\frac{79}{550}<t<\frac{41}{200}$.

By Lemma~\textup{\ref{lem:Dsaving}(i)}, each of these bounds holds also for the functions $\theta_k^{\mathrm X}$ of
the later letters.
\end{lemma}
\begin{proof}
(i) Let X be F, H or I, and let $\phi(t)$ be the function on the right. For large $k$ one has
$\theta_k^{\mathrm X}(t)\ge\theta_k(t)\ge\theta^\star(t)/(1+\gamma^\star(t)/k)$, by Lemma~\ref{lem:Dsaving}(i) and the
second line in Lemma~\ref{lem:Alarge}, and $\theta^\star(t)\ge D$, as $\varsigma^\star(D)\ge p_D>t$. So we may suppose
that $\phi(t)>D$. Let $D<\theta<\phi(t)$, put $T:=D(D+1)t$, so that $T<1$, and for large $k$ let
$\vartheta:=\theta/k$. Let $\mathcal{Q}$ be the set $\mathcal{Q}_D^w$, $\mathcal{Q}_{D,\iota}^{\mathrm H}$ or
$\mathcal{Q}_D^{\mathrm I}$ of Lemma~\ref{lem:Dsaving}(ii). We use the chain $(1,R_2(t)],\mathcal{T}_3,\mathcal{Q}$ if
$D=3$, and the chain $(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D,\mathcal{Q}$ if $D\ge4$. In the proof of
Lemma~\ref{lem:Alarge}, in the paragraph on the tents and in that on the third line, it is shown that the conditions of
Lemma~\ref{lem:Achain}(iii) that concern the intervals up to $\mathcal{T}_D$ hold, and that $D-\frac12\le r_D$, when
$t\le p_D$ and $(D+3)\vartheta\le\frac14$ (for $D=3$ the condition $l_3\le R_2(t)$ reads $38t+4\vartheta\le4$); these
arguments use no other property of $t$ and $\vartheta$. As $\vartheta<(D+1)/k$, these conditions hold for large $k$, and
so do the inequalities $T+2\vartheta\le1$, $\vartheta\le\vartheta_{D,w}^{\mathrm F}$ and $\vartheta\le1/(16D)$. As
$\frac12(D+1)T<\frac12(D+1)\le D-\frac12$, the sets $\mathcal{Q}_D^w$ and $\mathcal{Q}_{D,\iota}^{\mathrm H}$ then begin
at $D-\frac12$, which does not exceed $r_D$. The left end point of $\mathcal{Q}_D^{\mathrm I}$ tends to $D$ as
$k\to\infty$, whereas $r_D$ tends to the least of the numbers
\[
\frac{(D+1)(D-1-T)}{D-2},\qquad(D+1)\Bigl(1-\frac T{2D-2}\Bigr),\qquad D+1-T,
\]
each of which exceeds $D$, because $T<1$ and $D\ge3$; so that left end point does not exceed $r_D$ for large $k$.
Finally, as $k\to\infty$, the numbers in the definitions of $r_D^w$, $r_{D,\iota}^{\mathrm H}$ and $r_D^{\mathrm I}$ tend
to the terms in the definitions \eqref{eq:Fphi}, \eqref{eq:Hphi} and~\eqref{eq:Iphi} of $\theta_D^w(t)$,
$\theta_{D,\iota}^{\mathrm H}(t)$ and $\theta_D^{\mathrm I}(t)$, and, for $r_{D,2}^{\mathrm H}$, to $D+\frac12$, which
exceeds $\theta_{D,2}^{\mathrm H}(t)$ by \eqref{eq:Hhalf}. So the right end point of $\mathcal{Q}$ exceeds $\theta$ for
large $k$, and Lemma~\ref{lem:Dsaving}(ii) and Lemma~\ref{lem:Achain}(iii) give $\theta_k^{\mathrm X}(t)\ge\theta$. As
$\theta<\phi(t)$ was arbitrary, the assertion follows.

(ii) Let X be N or P, let $(a,b)$ be $(\frac7{47},\frac15)$ or $(\frac{79}{550},\frac{41}{200})$, respectively, let
$\mathcal{V}:=\mathcal{V}^{\mathrm X}$, and let $u_0$ be its left end point, $\frac{31}{17}$ or $\frac{183}{100}$. Let
$a<t<b$ and $u_0<\theta<\psi^{\mathrm X}(t)$; this is possible, as $\psi^{\mathrm X}(t)>\psi^{\mathrm X}(b)$, which is
$\frac{102}{55}$ for N and $\frac{183}{100}$ for P. For large $k$ put $\vartheta:=\theta/k$. Let $w_0$ be the word
$BABAABAA$, for which $\kappa_{w_0}=\frac{11}{53}$, $\lambda_{w_0}=\frac{33}{53}$, $P_{w_0}=\frac{31}{53}$,
$E_{w_0}=7$, $c_{w_0}=42$ and $\vartheta_{w_0}=\frac12$. We use the chain $(1,R_0(t)],\mathcal{P}_{w_0,2},\mathcal{V}$.
As in the paragraph on the words in the proof of Lemma~\ref{lem:Alarge}, for $k\ge5000$ the interval
$\mathcal{P}_{w_0,2}$ is defined, and its left end point $1+42\vartheta$ is less than $R_0(t)=2-2t$, since
$\vartheta<4/k\le0.0008$. Its right end point is $R_{w_0,2}(t)=(P_{w_0}-t-\delta_2\vartheta)/\gamma_2$, where
$\gamma_2=\frac{11}{53}-1/(2(k-6))$ and $\delta_2\vartheta=\theta/(2(k-6))$; as $k\to\infty$, it tends to
$(31-53t)/11$, which exceeds $u_0$, because $t<\frac15<\frac{186}{901}$ for N, and $t<\frac{41}{200}$ for P
(\S\ref{ss:Pverif}). For large $k$ we have $k\ge100$, $\vartheta\le\frac1{100}$ and $a<t+2\vartheta<b$, so that
$\mathcal{V}=[u_0,\psi^{\mathrm X}(t+2\vartheta)]$, and $\psi^{\mathrm X}(t+2\vartheta)$ tends to
$\psi^{\mathrm X}(t)>\theta$. So for large $k$ the left end point of $\mathcal{V}$ does not exceed $R_{w_0,2}(t)$, and
$\theta$ does not exceed the right end point of $\mathcal{V}$. By Lemma~\ref{lem:Dsaving}(ii) and
Lemma~\ref{lem:Achain}(iii), we have $\theta_k^{\mathrm X}(t)\ge\theta$ for large $k$. As $\theta<\psi^{\mathrm X}(t)$
was arbitrary, the assertion follows.
\end{proof}

\begin{proof}[Proofs of Theorems~\textup{\ref{thm:Flimit}}, \textup{\ref{thm:Hlimit}}, \textup{\ref{thm:Ilimit}},
\textup{\ref{thm:Nlimit}} and~\textup{\ref{thm:Plimit}}]
Let X be one of the letters, and $\theta^{\mathrm X}$, $\Lambda^{\mathrm X}$ and $C_0^{\mathrm X}$ the function and the
numbers of the corresponding theorem. The proofs of Theorems~\ref{thm:Aexplicit} and~\ref{thm:Elarge}, and the parts
of the paper that they quote, use the function $\varsigma^\star$ only through Lemma~\ref{lem:Asaving}, and they use
$\theta_k$ only through the definitions in \S\ref{ss:Apot}, through the property of the seed, and through the
inequality $\Theta\le\theta_k(2\tau_k^{\mathrm E})$. By Lemma~\ref{lem:Dsaving}(i), and as
$\theta_k^{\mathrm X}\ge\theta_k$, they remain valid with $\varsigma^{\mathrm X}$, $\sigma_k^{\mathrm X}$ and
$\theta_k^{\mathrm X}$ in place of $\varsigma^\star$, $\sigma_k$ and $\theta_k$. Let $k\ge5000$, let $\Theta$ be as in
Lemma~\ref{lem:Alarge}, and let $\mathcal{Y}_k^{\mathrm{E,X}}(\Theta)$ be defined as
$\mathcal{Y}_k^{\mathrm E}(\Theta)$, with $\theta_k^{\mathrm X}$ in place of $\theta_k$. Then
$G(k)\le\lfloor\mathcal{Y}_k^{\mathrm{E,X}}(\Theta)-\mathfrak{c}_kk\rfloor+1$, and the number
$\mathcal{Y}_k^{\mathrm{E,X}}(\Theta)$ does not decrease when $\theta_k^{\mathrm X}$ is replaced in the integral that
defines it by a smaller positive function (compare the remark that follows Theorem~\ref{thm:Aexplicit}).

Let $D_1\ge3$ be an integer, and put $\mathcal{R}:=(p_{D_1+1},\frac1{12}]$; let $\mathcal{R}_{\mathrm X}:=\mathcal{R}$ if
X is F, H or I, $\mathcal{R}_{\mathrm N}:=\mathcal{R}\cup(\frac7{47},\frac15)$ and
$\mathcal{R}_{\mathrm P}:=\mathcal{R}\cup(\frac{79}{550},\frac{41}{200})$. Let $\tilde\theta_k$ denote the function on
$(0,\frac{41}{191}]$ that is given by the right hand side in Lemma~\ref{lem:Alarge}, so that
$\tilde\theta_k\le\theta_k\le\theta_k^{\mathrm X}$ on $[2\tau_k^{\mathrm E},\frac{41}{191}]$. For $t\in\mathcal{R}$, in
the band of $D$ say, let $\phi_D^{\mathrm X}(t)$ be the largest of the numbers $\theta_D^w(t)$ with $w\in\mathcal{W}$,
of $\theta_{D,1}^{\mathrm H}(t)$ and $\theta_{D,2}^{\mathrm H}(t)$ if X is not F, and of $\theta_D^{\mathrm I}(t)$ if X is
neither F nor H, and put
\[
\hat\theta_k(t):=\max\bigl\{\tilde\theta_k(t),\ \min\{\theta_k^{\mathrm X}(t),\ \phi_D^{\mathrm X}(t)\}\bigr\};
\]
for $t\in\mathcal{R}_{\mathrm X}\setminus\mathcal{R}$ put $\hat\theta_k(t):=\max\{\theta^\star(t),\ \min\{\theta_k^{\mathrm
X}(t),\psi^{\mathrm X}(t)\}\}$, and put $\hat\theta_k:=\tilde\theta_k$ outside $\mathcal{R}_{\mathrm X}$. On
$\mathcal{R}_{\mathrm X}\setminus\mathcal{R}$ the first line of Lemma~\ref{lem:Alarge} gives
$\tilde\theta_k=\theta^\star\le\theta_k\le\theta_k^{\mathrm X}$; so $\tilde\theta_k\le\hat\theta_k\le
\theta_k^{\mathrm X}$ everywhere. Let $k$ be so large that $D_{\mathrm Q}(k)>D_1+1$, that $\Theta\ge D_1+2$ and that
$2\tau_k^{\mathrm E}<p_{D_1+1}$. On $\mathcal{R}$ the second line of Lemma~\ref{lem:Alarge} gives
$\tilde\theta_k(t)=\theta^\star(t)/(1+\gamma^\star(t)/k)$, and $\hat\theta_k(t)\le\max\{\theta^\star(t),D+1\}<D+2\le
\Theta$ on the band of $D$, as $\theta^\star<D+\frac76$ there and the functions $\theta_D^w$,
$\theta_{D,\iota}^{\mathrm H}$ and $\theta_D^{\mathrm I}\le\phi_{D,2}^{\mathrm I}$ do not exceed $D+1$; on
$\mathcal{R}_{\mathrm X}\setminus\mathcal{R}$ one has $\hat\theta_k<3<\Theta$. The proof of Theorem~\ref{thm:Elarge}, in
which $\mathcal{Y}_k^{\mathrm E}(\Theta)$ is bounded by inserting the function $\tilde\theta_k$
(Proposition~\ref{prop:Alarge}), therefore gives, after the substitution $t=2v$,
\[
G(k)<(C_0^\star-\mathfrak{c}_k)\,k-c_\star^{\mathrm E}\sqrt k+\tfrac73\log k+12-2k\,\Delta_k,\qquad
\Delta_k:=\int_{\mathcal{R}_{\mathrm X}}\Bigl(\frac1{\tilde\theta_k(t)}-\frac1{\hat\theta_k(t)}\Bigr)\frac{\mathrm{d}t}t\ge0.
\]
As $k\to\infty$, we have $\tilde\theta_k(t)\to\theta^\star(t)$ on $\mathcal{R}$. By Lemma~\ref{lem:Dband},
$\liminf_{k\to\infty}\hat\theta_k(t)$ is at least $\max\{\theta^\star(t),\phi_D^{\mathrm X}(t)\}$ at every
$t\in\mathcal{R}$ that is not an end point of a band, and at least $\max\{\theta^\star(t),\psi^{\mathrm X}(t)\}$ on
$\mathcal{R}_{\mathrm X}\setminus\mathcal{R}$; these are the values of $\theta^{\mathrm X}(t)$ (for $\mathrm X=\mathrm P$
because $\psi^{\mathrm P}>\psi^{\mathrm N}$ on $[\frac7{47},\frac15]$, by \S\ref{ss:Pverif}). Moreover
$\hat\theta_k\le\theta^{\mathrm X}$ on $\mathcal{R}_{\mathrm X}$, as $\tilde\theta_k\le\theta^\star$. So
$\hat\theta_k\to\theta^{\mathrm X}$ almost everywhere on $\mathcal{R}_{\mathrm X}$. The integrand is bounded on
$\mathcal{R}_{\mathrm X}$, as $t>p_{D_1+1}$ there and $\hat\theta_k\ge\tilde\theta_k\ge\frac12\theta^\star\ge\frac12$
for large $k$, and by dominated convergence
\[
\lim_{k\to\infty}\Delta_k=\int_{\mathcal{R}_{\mathrm X}}\Bigl(\frac1{\theta^\star(t)}-\frac1{\theta^{\mathrm X}(t)}\Bigr)
\frac{\mathrm{d}t}t .
\]
As $\mathfrak{c}_k\to\mathfrak{c}$ (Lemma~\ref{lem:Eck}), it follows that $\limsup G(k)/k$ is at most
$C_0^\star-\mathfrak{c}$ minus twice this integral. Since $\theta^{\mathrm X}=\theta^\star$ on the part of
$(\frac1{12},\frac{41}{191}]$ outside $\mathcal{R}_{\mathrm X}$, the integral tends to $\Lambda^\star-\Lambda^{\mathrm X}$
as $D_1\to\infty$, and $C_0^\star-2(\Lambda^\star-\Lambda^{\mathrm X})=C_0^{\mathrm X}$. This proves the assertion on
$G(k)$, and the assertion on $G^+(k)$ follows in the same way from the bound for $G^+(k)$ in the proof of
Theorem~\ref{thm:Elarge}. The numerical values are verified by Parts~20, 22, 23, 28 and~30 of the program, for F, H, I,
N and P, respectively (\S\ref{ss:Limprog}).
\end{proof}

\subsection{Smooth second moduli}\label{s:appQ}

Proposition~\ref{prop:Ecount} counts the pairs $(\mathfrak{z},\mathfrak{z}')$ with
$\mathfrak{f}(\mathfrak{z})\equiv\mathfrak{f}(\mathfrak{z}')\pmod{m^k}$, up to the factor $P^{\varepsilon}$, when
$q=m^k$ is at most about $P^{4/3}$, and this range determines the number $\mathfrak{e}_k$ of Theorem~\ref{thm:Estep}.
The obstruction is the term $H^2r_1$, which comes from one lattice point in each pair of residue classes. Here we use
that the second moduli of Lemma~\ref{lem:Emod} are divisors of smooth numbers. They may be taken squarefree, with all
prime factors above a number $p_0$ that depends on $k$ only (Lemma~\ref{lem:Qsqfree}). For such moduli the count
becomes, after a Fourier expansion within suitable residue classes, a family of short exponential sums whose phases are
$p$-adic power series at every prime $p\mid m$. Three differencing steps with shifts that are divisible by powers of
the primes $p\mid m$, followed by a completion, save a power of $q$ in these sums (Lemma~\ref{lem:Qvdc}): this is the
$q$-analogue of the exponent pair $A^3B(0,1)=(\frac1{30},\frac{13}{15})$, and the tools are those of the proof of
Proposition~\ref{prop:Apairs}. The argument needs two local invariants of the curve
$\mathfrak{f}_h(X)=\mathfrak{f}_{h'}(X')$, its curvature and the fifth coefficient of its Legendre transform, to be
units. Where they are not, we refine the residue classes $p$-adically. What makes this work is that the orders of
vanishing of these invariants modulo $p$ are bounded independently of $p$ (\S\ref{ss:Qgeom}): flexes are simple away
from the two lines that the curve can contain, also for the curves near these lines, and the fifth Legendre coefficient
vanishes to order at most $34$. At a prime $p$ the refined classes are at most a constant multiple of $p$ in number,
and none of them contributes more than a class that needs no refinement, with two exceptions that the argument can
afford: very short dual sums, and the main term of the final completion at the primes where the fifth coefficient is
very degenerate. We obtain the count for $q$ up to $P^{55/41}$ (Proposition~\ref{prop:Qall}). Consequently the number $\mathfrak{e}_k$ may be replaced by
$\min\{\frac{55}{82}-\varepsilon,1/(2-\delta)\}$ for large $k$, and the limit constant $6.19852\ldots$ of
Theorem~\ref{thm:Plimit} decreases by $0.00102$, to $6.19750\ldots$ (Theorem~\ref{thm:Qmain}). 

\subsubsection{The result}\label{ss:Qresult}
For $0\le\varepsilon<\frac1{246}$ and $\frac12\le\delta\le1$ put
\begin{gather*}
\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta):=\min\Bigl\{\frac{55}{82}-\varepsilon,\ \frac1{2-\delta}\Bigr\},\qquad
\mathfrak{a}_\varepsilon^{\mathrm Q}(\delta):=\delta\bigl(1+\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta)(1-\delta)\bigr),\\
\mathfrak{c}^{\mathrm Q}_\varepsilon:=\frac12+\log2-2\int_{1/2}^1\frac{\mathrm{d}\delta}
{\mathfrak{a}_\varepsilon^{\mathrm Q}(\delta)},
\end{gather*}
and $\mathfrak{c}^{\mathrm Q}:=\mathfrak{c}^{\mathrm Q}_0$. As $\frac{55}{82}-\frac23=\frac1{246}$, we have
$\mathfrak{e}_\varepsilon^{\mathrm Q}(\frac12)=\frac23$ and $\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta)>\frac23$ for
$\delta>\frac12$; for $\varepsilon=0$ the two terms of the minimum agree at $\delta=\frac{28}{55}$, and a calculation
gives
\[
\mathfrak{c}^{\mathrm Q}=\frac12+\log2-\frac43\log\frac{56}{55}+\frac13\log\frac{109}{110}-\frac{164}{137}\log
\frac{5995}{2296}=0.0171717\ldots .
\]
With $\frac23$ in place of $\mathfrak{e}_\varepsilon^{\mathrm Q}$ the same integral gives the number $\mathfrak{c}$
of \eqref{eq:Ec}. Thus $\mathfrak{c}^{\mathrm Q}$ exceeds $\mathfrak{c}$ by $0.0010197\ldots$. The function $\mathfrak{a}^{\mathrm Q}_
\varepsilon$ is continuous and increasing, and $\mathfrak{c}^{\mathrm Q}_\varepsilon$ increases to
$\mathfrak{c}^{\mathrm Q}$ as $\varepsilon$ decreases to $0$.

\begin{theorem}\label{thm:Qmain}
\textup{(i)} For every $\varepsilon\in(0,\frac1{246})$ there is a number $k_0(\varepsilon)$ such that for every
$k\ge k_0(\varepsilon)$ the assertion of Theorem~\textup{\ref{thm:Estep}} holds with
$\mathfrak{e}_\varepsilon^{\mathrm Q}(\Delta/k)$ in place of $\mathfrak{e}_k$.

\textup{(ii)} One has
\[
\limsup_{k\to\infty}\frac{G(k)}k\le C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q},
\]
and $G^+(k)\le\frac12\bigl(C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+o(1)\bigr)k$ as $k$ tends to infinity through the
integers that are not powers of $2$. Here $6.1975090<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}<6.1975095$.
\end{theorem}

\subsubsection{Squarefree second moduli}\label{ss:Qsqfree}
For $\mathfrak{z}=(z,h)\in\mathbb{Z}^2$ put $\mathfrak{D}^{\mathrm Q}(\mathfrak{z}):=(z^2-h^2D^2)\,\mathfrak{D}(\mathfrak{z})$,
with $\mathfrak{D}$ as in \eqref{eq:ED}. For $m\in\mathbb{N}$ let $\mathscr{Z}^{\mathrm Q}(m)$ be the set of all
$\mathfrak{z}\in\mathscr{Z}$ with $(m,\mathfrak{D}^{\mathrm Q}(\mathfrak{z}))=1$, and let $\mathscr{N}^{\mathrm Q}(m)$ be
the number of pairs $(\mathfrak{z},\mathfrak{z}')\in\mathscr{Z}^{\mathrm Q}(m)^2$ with
$\mathfrak{f}(\mathfrak{z})\equiv\mathfrak{f}(\mathfrak{z}')\pmod{m^k}$. Thus
$\mathscr{N}^{\mathrm Q}(m)\le\mathscr{N}(m)$; the extra factor excludes the points with $z\equiv\pm hD$ modulo a prime
factor of $m$, at which the arguments of \S\ref{ss:Qgeom} fail.

\begin{lemma}\label{lem:Qsqfree}
Let the notation and the hypotheses be those of Lemma~\textup{\ref{lem:Emod}}, except that
$(M_2R)^{\lceil k/2\rceil}\le2P$ is not assumed. Let $p_0\ge2$ be a number that depends on $k$ only, and let
$\mathscr{N}^\flat$ be the maximum of $\mathscr{N}^{\mathrm Q}(m)$ over the squarefree natural numbers $m$ with
$M_2<m\le M_2R^2$ and $(m,k!\,D)=1$ all of whose prime factors exceed $p_0$. Then
\[
\mathfrak{I}_t\ll P^{\varepsilon}\,(M_2R)^{2t}\Bigl(\frac{Q}{M_2}\Bigr)^{\lambda_t}\bigl(\mathscr{N}^\flat+H^2\bigr)
\qquad(0\le t\le s),
\]
where the implied constant may depend on $p_0$ as well.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:Emod} does not use the hypothesis $(M_2R)^{\lceil k/2\rceil}\le2P$, and it goes through
with $\mathfrak{D}^{\mathrm Q}$ in place of $\mathfrak{D}$: by \eqref{eq:ED},
$\mathfrak{D}^{\mathrm Q}(\mathfrak{z})=h^{5k-4}D^{5k-10}\bigl((X^2-1)\mathfrak{w}'\mathfrak{w}''\mathfrak{q}\bigr)
(z/(hD))$, and this polynomial in $X$ is not identically zero and has degree less than $5k$, so that
$\mathfrak{D}^{\mathrm Q}$ vanishes at no more than $5kH$ points of $\mathscr{Z}$; and
$|\mathfrak{D}^{\mathrm Q}(\mathfrak{z})|\le P^{C}$ for $\mathfrak{z}\in\mathscr{Z}$, with $C$ depending on $k$ only. We follow it, with $\mathfrak{D}^{\mathrm Q}$ in place of $\mathfrak{D}$, and with three
changes.

\emph{The case $t=0$.} Let $J$ be the least natural number with $(R/2)^J>M_2$. As $M_2\le Q\le2P$ and $R=P^\eta$, the
number $J$ is bounded in terms of $\eta$, and
\[
R^J=2^J(R/2)^J\le2^{J-1}RM_2\le M_2R^2
\]
when $P$ is large. Let $C$ be the number of that proof, put $I:=\lceil4C/\eta\rceil+2$, and choose pairwise disjoint sets
$\mathcal{P}_1,\dots,\mathcal{P}_I$ of $J$ primes each in $(R/2,R]$; for large $P$ this is possible. The product $m_i$
of the primes in $\mathcal{P}_i$ is squarefree, its prime factors exceed $R/2>p_0$, and $M_2<m_i\le M_2R^2$. A non-zero
integer $L$ with $|L|\le P^C$ has at most $C\log P/\log(R/2)\le2C/\eta$ prime factors in $(R/2,R]$, and each of them
divides at most one of the numbers $m_i$. So $(m_i,L(\mathfrak{z},\mathfrak{z}'))=1$ for at least $I-2C/\eta\ge\frac12I$
indices $i$, and for these $(m_i,k!\,D)=1$, both $\mathfrak{z}$ and $\mathfrak{z}'$ belong to
$\mathscr{Z}^{\mathrm Q}(m_i)$, and the pair is counted by $\mathscr{N}^{\mathrm Q}(m_i)\le\mathscr{N}^\flat$. On summing
over $i$ we see that the pairs in question number at most $2\mathscr{N}^\flat$.

\emph{Class~2.} Its definition is changed as follows: for one of the numbers $u_i$, $v_i$, the largest divisor all of
whose prime factors exceed $p_0$ and do not divide $L(\mathfrak{z},\mathfrak{z}')$ has radical at most $M_2$. We write
$u_1=d\,e\,e'e''$, where $e''$ is the largest divisor of $u_1$ whose prime factors are at most $p_0$, $d$ is the largest
divisor of $u_1/e''$ that is coprime to $L$, and $e$ and $e'$ are as there. In the definition of $E_{\gamma,\gamma'}$
the conditions $d\le M_2$ and $d\,e\,e'\le Q$ are replaced by $\operatorname{rad}(d)\le M_2$ and $d\,e\,e'e''\le Q$, and
$e''$ runs over the natural numbers whose prime factors are at most $p_0$. The number of $d\le Q$ with
$\operatorname{rad}(d)\le M_2$ is the sum over the squarefree $r\le M_2$ of the numbers of $d\le Q$ with
$\operatorname{rad}(d)=r$, so it is $\ll M_2Q^{\varepsilon}$ by the bound in that proof; and there are at most
$(1+\log Q/\log2)^{p_0}\ll Q^{\varepsilon}$ numbers $e''\le Q$. Hence $E_{\gamma,\gamma'}$ has $\ll M_2Q^{4\varepsilon}$
terms, while the sums $E_{\gamma,\gamma'}$ together have at most $Q(1+\log Q)^3$ terms, so that
$\sum_{\gamma,\gamma'}|E_{\gamma,\gamma'}(\alpha)|^2\ll M_2Q^{1+5\varepsilon}$. The rest of the argument is unchanged.

\emph{Class~3.} Now, for each of the numbers $u_i$ and $v_i$, the divisor just described has radical greater than
$M_2$. This radical is squarefree, its prime factors lie in $(p_0,R]$ and do not divide $L$, and so it has a divisor
$m$ with $M_2<m\le M_2R$. Such an $m$ is squarefree, its prime factors exceed $p_0$, and it divides the variable in
question. With these divisors in place of those of that proof the argument goes through, and it gives the bound with
the maximum of $\mathscr{N}^{\mathrm Q}(m)$ over such $m$, which is at most $\mathscr{N}^\flat$.
\end{proof}

\subsubsection{Local sums}\label{ss:Qlocal}
For a squarefree number $m$ let $\widehat{\mathbb{Z}}_m:=\prod_{p\mid m}\mathbb{Z}_p$, which contains $\mathbb{Z}$
diagonally. For $x\in\widehat{\mathbb{Z}}_m$ and a natural number $r$ whose prime factors divide $m$ we write
$e(x/r)$ for $e(x'/r)$, where $x'$ is an integer with $x'\equiv x$ modulo $r\widehat{\mathbb{Z}}_m$. A power series
$\Phi(t)=\sum_{j\ge0}\varphi_jt^j$ with $\varphi_j\in\widehat{\mathbb{Z}}_m$ whose components tend to $0$ defines
$\Phi(t)\in\widehat{\mathbb{Z}}_m$ for $t\in\mathbb{Z}$, and the residue of $\Phi(t)$ modulo $r\widehat{\mathbb{Z}}_m$
depends only on $t$ modulo $r$. We write $v_p$ for the $p$-adic valuation, extended to $\mathbb{C}_p$. For
$t_0\in\mathbb{Z}_p$ the \emph{Taylor coefficients} of a power series $\Phi$ with coefficients in $\mathbb{Z}_p$ at
$t_0$ are the numbers $\varphi_j(t_0)$ with $\Phi(t_0+y)=\sum_j\varphi_j(t_0)y^j$. We use the following form of the
Weierstrass preparation theorem: a power series $F\in\mathbb{Z}_p[[\tau]]$ whose reduction modulo $p$ is not zero has
exactly $\operatorname{ord}_\tau\bar F$ zeros in $\{\tau\in\mathbb{C}_p:|\tau|<1\}$, counted with multiplicity, where
$\bar F\in\mathbb{F}_p[[\tau]]$ is the reduction, and $F$ is the product of the monic polynomial with these zeros and a
power series with coefficients in $\mathbb{Z}_p$ and constant term in $\mathbb{Z}_p^\times$; and a power series
$F\in\mathbb{Z}_p[[x]]$ whose coefficients tend to $0$ and which has no zero in $\{x\in\mathbb{C}_p:|x|\le1\}$ is
$p^{f}$ times such a series whose coefficients tend to $0$, where $p^{-f}=\max_{|x|\le1}|F(x)|_p$.

\begin{lemma}[graded Gauss sums]\label{lem:Qgauss}
Let $p$ be an odd prime, let $n>w\ge0$ be integers, let $\rho\in\mathbb{Z}_p$, and let $Q(x)=\sum_{i\ge2}c_ix^i$ with
$c_i\in\mathbb{Z}_p$, $c_i\to0$, $v_p(c_2)=w$ and $v_p(c_i)\ge w+i-2$ for $i\ge3$. Put
\[
S:=\sum_{x\bmod p^n}e\Bigl(\frac{\rho x+Q(x)}{p^n}\Bigr).
\]
\textup{(i)} If $p^w\nmid\rho$, then $S=0$.

\textup{(ii)} If $p^w\mid\rho$, the equation $\rho+Q'(x)=0$ has exactly one solution $x_\rho\in\mathbb{Z}_p$, and
\[
S=p^{(n+w)/2}\,\mathfrak{g}\,e\Bigl(\frac{Q^*(\rho)}{p^n}\Bigr),\qquad Q^*(\rho):=\rho x_\rho+Q(x_\rho),
\]
where $|\mathfrak{g}|=1$ and $\mathfrak{g}$ depends only on $p$, $n-w$ and the residue of $p^{-w}c_2$ modulo $p$.

\textup{(iii)} Put $u_i:=p^{-w-i+2}c_i\in\mathbb{Z}_p$. For $r\in\mathbb{Z}_p$ one has
$Q^*(p^wr)=p^w\sum_{i\ge2}p^{i-2}E_ir^i$, where $E_i\in\mathbb{Z}_p$, $E_2=-1/(4u_2)$ and
\[
E_5=-\frac{4u_2^2u_5-24u_2u_3u_4+27u_3^3}{128\,u_2^7} .
\]
\end{lemma}
\begin{proof}
Put $\tilde Q:=p^{-w}Q$, whose coefficients $\tilde c_i:=p^{-w}c_i$ satisfy $v_p(\tilde c_2)=0$ and
$v_p(\tilde c_i)\ge i-2$. (i) All coefficients of $Q$ are divisible by $p^w$, so that
$Q(x+p^{n-w}y)\equiv Q(x)\pmod{p^n}$ for $x,y\in\mathbb{Z}_p$; indeed $Q(x+h)-Q(x)-hQ'(x)$ is $h^2$ times a power
series in $x$ and $h$ with coefficients in $p^w\mathbb{Z}_p$, and $Q'$ has its coefficients in $p^w\mathbb{Z}_p$.
Hence $S$ is the sum over $x$ modulo $p^{n-w}$ of $e((\rho x+Q(x))/p^n)$ times $\sum_{y\bmod p^w}e(\rho y/p^w)$, which
vanishes unless $p^w\mid\rho$.

(ii) Let $\rho=p^wr$. Then $(\rho x+Q(x))/p^n=F(x)/p^e$ with $F(x):=rx+\tilde Q(x)$ and $e:=n-w\ge1$, and the
summand has period $p^e$; so $S=p^w\tilde S$, where
\[
\tilde S:=\sum_{x\bmod p^e}e\Bigl(\frac{F(x)}{p^e}\Bigr).
\] For $x,x'\in\mathbb{Z}_p$
we have $F'(x)-F'(x')=(x-x')\,\xi$ with $\xi\equiv2\tilde c_2\pmod p$, as $p\mid\tilde c_i$ for $i\ge3$. So $F'$ has
exactly one zero $x_\rho$ in $\mathbb{Z}_p$, by Hensel's lemma. If $e=1$, then $F(x)\equiv rx+\tilde c_2x^2\pmod p$,
and on completing the square we obtain $\tilde S=p^{1/2}\mathfrak{g}\,e(F(x_\rho)/p)$ with the normalised Gauss sum
$\mathfrak{g}$ that belongs to $\tilde c_2$, since $x_\rho\equiv-r/(2\tilde c_2)\pmod p$. If $e\ge2$, the argument of
the claim in the proof of Proposition~\ref{prop:Apairs} applies, with the whole of $\mathbb{Z}_p$ in place of the disk,
on which $F''\equiv2\tilde c_2\pmod p$: it gives $\tilde S=p^{e/2}\mathfrak{g}\,e(F(x_\rho)/p^e)$, where $\mathfrak{g}=1$
if $e$ is even and $\mathfrak{g}$ is the normalised Gauss sum that belongs to $\frac12F''(x_\rho)\equiv\tilde c_2$ if
$e$ is odd. As $F(x_\rho)/p^e=Q^*(\rho)/p^n$, this proves (ii).

(iii) Let $U(y):=\sum_{i\ge2}u_iy^i$, so that $\tilde Q(x)=p^{-2}U(px)$. The series $U'(y)=2u_2y+\dots$ has the unit
$2u_2$ as its linear coefficient, so that the equation $U'(y)=-s$ has a solution $y(s)=\sum_{j\ge1}\eta_js^j$ with
$\eta_j\in\mathbb{Z}_p$, and $U^*(s):=sy(s)+U(y(s))=\sum_{i\ge2}E_is^i$ is a power series with coefficients in
$\mathbb{Z}_p$. For $r\in\mathbb{Z}_p$ the point $x=y(pr)/p\in\mathbb{Z}_p$ satisfies $r+\tilde Q'(x)=0$, so that
$x_{p^wr}=y(pr)/p$, and $Q^*(p^wr)=p^w\bigl(rx+p^{-2}U(px)\bigr)=p^{w-2}U^*(pr)$. The coefficients $E_i$ are those
of the Legendre transform of $U$; they are polynomials in $u_2^{-1},u_3,\dots,u_i$ with rational coefficients whose
denominators are powers of $2$, and the formal computation gives $E_2$ and $E_5$ as stated.
\end{proof}

\begin{lemma}[branches]\label{lem:Qbranch}
Let $p>k$ be a prime with $p\nmid D$, let $h$ and $h'$ be integers not divisible by $p$, and let $a$ and $a'$ be
integers with $\mathfrak{f}_h(a)\equiv\mathfrak{f}_{h'}(a')\pmod p$ and $p\nmid\mathfrak{f}_h'(a)\,
\mathfrak{f}_{h'}'(a')$. Then there are $\gamma_i\in\mathbb{Z}_p$ $(i\ge0)$, with $\gamma_0\equiv a\pmod p$ and
$\gamma_1\in\mathbb{Z}_p^\times$, such that $G(t):=\sum_{i\ge0}\gamma_i(t-a')^i$ satisfies
$\mathfrak{f}_h(G(t))=\mathfrak{f}_{h'}(t)$ for $t\in a'+p\mathbb{Z}_p$. For integers $z\equiv a$ and
$z'\equiv a'\pmod p$, and for $l\ge1$, one has $\mathfrak{f}_h(z)\equiv\mathfrak{f}_{h'}(z')\pmod{p^l}$ if and only if
$z\equiv G(z')\pmod{p^l}$. The residues of the numbers $\gamma_i$ modulo $p$ depend only on $h$, $h'$, $D$ and the
residues of $a$ and $a'$ modulo $p$.
\end{lemma}
\begin{proof}
By Hensel's lemma there is $\gamma_0\in a+p\mathbb{Z}_p$ with $\mathfrak{f}_h(\gamma_0)=\mathfrak{f}_{h'}(a')$. The
polynomial $\mathfrak{f}_h(\gamma_0+X)-\mathfrak{f}_h(\gamma_0)$ has coefficients in $\mathbb{Z}_p$ and the unit
$\mathfrak{f}_h'(\gamma_0)$ as its linear coefficient, so that its compositional inverse $E$ is a power series with
coefficients in $\mathbb{Z}_p$. Put $G(a'+s):=\gamma_0+E\bigl(\mathfrak{f}_{h'}(a'+s)-\mathfrak{f}_{h'}(a')\bigr)$.
This is a power series in $s$ with coefficients in $\mathbb{Z}_p$, it converges for $s\in p\mathbb{Z}_p$, its linear
coefficient is $\gamma_1=\mathfrak{f}_{h'}'(a')/\mathfrak{f}_h'(\gamma_0)$, and $\mathfrak{f}_h(G(t))=
\mathfrak{f}_{h'}(t)$. For $z\equiv a$ and $z'\equiv a'$ we have
$\mathfrak{f}_h(z)-\mathfrak{f}_{h'}(z')=\mathfrak{f}_h(z)-\mathfrak{f}_h(G(z'))=(z-G(z'))\,\xi$ with
$\xi\equiv\mathfrak{f}_h'(a)\not\equiv0\pmod p$, which gives the equivalence. The coefficients of $E$ modulo $p$ depend
only on the residue of $\gamma_0$, and the expansion of $G$ about another point $a''\equiv a'$ of the disk has the
coefficients $\sum_{l\ge i}\gamma_l\binom li(a''-a')^{l-i}\equiv\gamma_i\pmod p$; this gives the last assertion.
\end{proof}

\subsubsection{The geometry of the branches}\label{ss:Qgeom}
In this subsection $k\ge9$, and $K$ is a field whose characteristic is $0$ or a prime exceeding $6k+40$. For
$\lambda\in K^\times$ let $\mathscr{C}_\lambda$ be the plane curve $\mathfrak{w}(X)=\lambda\mathfrak{w}(X')$. We call a
point $(v,v')\in K^2$ of $\mathscr{C}_\lambda$ \emph{admissible} if $v,v'\notin\{1,-1\}$ and
$\mathfrak{w}'(v)\mathfrak{w}'(v')\ne0$. At such a point there is exactly one power series $V$ in $X'-v'$ with
$V(v')=v$ and $\mathfrak{w}(V)=\lambda\mathfrak{w}(X')$, by the formal implicit function theorem; we call it the
\emph{branch}. For a power series $F$ in $X'-v'$ we define the power series $F_i(x)$ in $x-v'$ by
$F(x+y)=\sum_{i\ge0}F_i(x)y^i$, and we put
\[
\mathfrak{d}_5(F)(x):=4F_2(x)^2F_5(x)-24F_2(x)F_3(x)F_4(x)+27F_3(x)^3,
\]
$F_i:=F_i(v')$ and $\mathfrak{d}_5(F):=\mathfrak{d}_5(F)(v')$. By $\operatorname{ord}$ we denote the order of a power
series at the point about which it is expanded. Note that $F_2(x)'=3F_3(x)$, as $3<\operatorname{char}K$ if this is
positive. The field that we need is $\mathbb{F}_p$, and the series are reductions of those of \S\ref{ss:Qdisks}.

\begin{lemma}[lines and flexes]\label{lem:Qlines}
Let $(v,v')$ be an admissible point of $\mathscr{C}_\lambda$, with branch $V$. If $V_2=V_3=0$, then either $\lambda=1$,
$v=v'$ and $V=X'$, or $\lambda=(-1)^{k+1}$, $v=-v'$ and $V=-X'$.
\end{lemma}
\begin{proof}
Put $s:=X'-v'$ and
\[
F(s):=\mathfrak{w}(v+V_1s)-\lambda\mathfrak{w}(v'+s)=\sum_{i=1}^4c_i(\alpha_i+\beta_is)^k,
\]
where $(c_i,\alpha_i,\beta_i)$ is $(1,v+1,V_1)$, $(-1,v-1,V_1)$, $(-\lambda,v'+1,1)$ and $(\lambda,v'-1,1)$ for
$i=1,2,3,4$. As $V=v+V_1s+O(s^4)$, we have $F(s)=O(s^4)$; and $V_1=\lambda\mathfrak{w}'(v')/\mathfrak{w}'(v)\ne0$. The coefficient of $s^j$ in $F$ is $\binom kj\sum_iA_ix_i^j$, where $A_i:=c_i\alpha_i^k\ne0$ and
$x_i:=\beta_i/\alpha_i$. As $\binom kj\ne0$ in $K$ for $j\le3$, we have $\sum_iA_ix_i^j=0$ for $0\le j\le3$. We group the
indices according to the value of $x_i$. There are at most four groups, and so the Vandermonde determinant shows that
the sum of the numbers $A_i$ over each group vanishes. As $A_i\ne0$, no group has one element; and as $x_1\ne x_2$ and
$x_3\ne x_4$, the groups are $\{1,3\},\{2,4\}$ or $\{1,4\},\{2,3\}$. In the first case $V_1(v'+1)=v+1$ and
$V_1(v'-1)=v-1$, so that $V_1=1$ and $v=v'$, and $A_1+A_3=(1-\lambda)(v+1)^k=0$ gives $\lambda=1$; then $X'$ is a
branch through $(v,v)$, and so $V=X'$. In the second case $V_1(v'-1)=v+1$ and $V_1(v'+1)=v-1$, so that $V_1=-1$ and
$v=-v'$, and $A_1+A_4=(1+(-1)^k\lambda)(v+1)^k=0$ gives $\lambda=(-1)^{k+1}$; then $V=-X'$, because
$\mathfrak{w}(-X)=(-1)^{k+1}\mathfrak{w}(X)$.
\end{proof}

\begin{lemma}[the fifth Legendre coefficient]\label{lem:Qfifth}
Let $(v,v')$ be an admissible point of $\mathscr{C}_\lambda$ whose branch $V$ is not $\pm X'$. If $V_2=0$, then
$\mathfrak{d}_5(V)\ne0$. If $V_2\ne0$, then $\operatorname{ord}\mathfrak{d}_5(V)(x)\le34$.
\end{lemma}
\begin{proof}
If $V_2=0$, then $V_3\ne0$ by Lemma~\ref{lem:Qlines}, and $\mathfrak{d}_5(V)=27V_3^3\ne0$. Let $V_2\ne0$, put
$s_0:=V_1$, and let $\chi$ be the power series in $s-s_0$ with $\chi(s_0)=v'$ and $V'(\chi(s))=s$, which exists as
$V''(v')=2V_2\ne0$. Put $\ell(s):=s\chi(s)-V(\chi(s))$. Then $\ell'=\chi$, so that the branch is the curve
$s\mapsto(\ell'(s),s\ell'(s)-\ell(s))$, and $\ell''=\chi'$ is a unit. For $x=\chi(s)$ the series
$U(y):=-\sum_{i\ge2}V_i(x)y^i$ satisfies $U'(y)=-\sigma$ for $y=\chi(s+\sigma)-\chi(s)$, and
$\sigma y+U(y)=\ell(s+\sigma)-\ell(s)-\ell'(s)\sigma$. So the Taylor coefficients $\ell_i(s)$ of $\ell$ at $s$ with
$i\ge2$ are the numbers $E_i$ of Lemma~\ref{lem:Qgauss}(iii) for $U$, and that formal computation, valid over $K$ as
$\operatorname{char}K\ne2$, gives $\ell_5(s)=-\mathfrak{d}_5(V)(\chi(s))/(128V_2(\chi(s))^7)$. As $\chi(s)-v'$ has order
$1$, the order of $\mathfrak{d}_5(V)(x)$ is that of $\ell_5(s)$.

Suppose that this order is at least $35$. As $\ell_5(s)=\sum_{i\ge5}\binom i5\ell_i(s_0)(s-s_0)^{i-5}$ and
$\binom i5\ne0$ in $K$ for $i\le39$, the difference $\ell-\Lambda$ has order at least $40$, where $\Lambda$ is the
Taylor polynomial of degree $4$ of $\ell$ at $s_0$. Let $d:=\deg\Lambda$; then $d\ge2$, as $\ell_2(s_0)\ne0$. Put
$\mathfrak{a}:=\Lambda'$ and $\mathfrak{b}:=s\Lambda'-\Lambda$, polynomials of degrees $d-1$ and $d$, and
$\Phi(s):=\mathfrak{w}(\mathfrak{b}(s))-\lambda\mathfrak{w}(\mathfrak{a}(s))$. With $F(X',X):=\mathfrak{w}(X)-
\lambda\mathfrak{w}(X')$ we have $F(\ell',s\ell'-\ell)=0$; differentiating, we find $F_{X'}=-sF_X$ along the branch,
where $F_{X'}$ and $F_X$ are the partial derivatives. Put $\delta_1:=\mathfrak{a}-\ell'$ and
$\delta_2:=\mathfrak{b}-(s\ell'-\ell)$, of orders at least $39$; then $\delta_2-s\delta_1=\ell-\Lambda$, and Taylor's
formula gives $\Phi=F_X\cdot(\delta_2-s\delta_1)+O((s-s_0)^{78})$. So $\operatorname{ord}\Phi\ge40$.

Now $\Phi=f_1^k-f_2^k-\lambda f_3^k+\lambda f_4^k$ with $f_1:=\mathfrak{b}+1$, $f_2:=\mathfrak{b}-1$,
$f_3:=\mathfrak{a}+1$ and $f_4:=\mathfrak{a}-1$, and $f_1(s_0)f_2(s_0)f_3(s_0)f_4(s_0)=(v^2-1)(v'^2-1)\ne0$. The
polynomials $f_i^k$ are linearly independent over $K$. Indeed, in a relation $\sum_ia_if_i^k=0$ the terms of degree
$kd$ show that $a_1+a_2=0$; then $a_1(f_1^k-f_2^k)=a_1\mathfrak{w}(\mathfrak{b})$ has degree $(k-1)d$ unless $a_1=0$,
whereas $a_3f_3^k+a_4f_4^k$ has degree $k(d-1)$ or $(k-1)(d-1)$, or vanishes, and so $a_1=a_2=0$, as $d<k$; finally a
relation between $f_3^k$ and $f_4^k$ would make $((\mathfrak{a}+1)/(\mathfrak{a}-1))^k$ constant, so that the
derivative of $(\mathfrak{a}+1)/(\mathfrak{a}-1)$ would vanish, which is impossible as $\mathfrak{a}$ is not constant
and has degree less than the characteristic. The degrees of the $f_i^k$ are at most $4k$, less than the
characteristic if this is positive, and so their Wronskian $W$ is not $0$. As
$\lambda W=W(f_1^k,f_2^k,f_3^k,\Phi)$, and the last column of this determinant consists of $\Phi,\Phi',\Phi'',\Phi'''$,
we have $\operatorname{ord}W\ge37$. On the other hand $(f^k)^{(j)}=kf^{k-3}f^{3-j}P_j(f)$ for $1\le j\le3$, with
$P_1(f)=f'$, $P_2(f)=(k-1)f'^2+ff''$ and $P_3(f)=(k-1)(k-2)f'^3+3(k-1)ff'f''+f^2f'''$. So
$W=k^3(f_1f_2f_3f_4)^{k-3}\widetilde W$, where $\widetilde W$ is the determinant of the matrix whose row $i$ is
$(f_i^3,f_i^2P_1(f_i),f_iP_2(f_i),P_3(f_i))$. The entry in row $i$ and column $j\in\{0,1,2,3\}$ has degree at most
$3\deg f_i-j$, so that $\deg\widetilde W\le3(2d+2(d-1))-6\le36$, and $\widetilde W\ne0$. As $f_i(s_0)\ne0$, we obtain
$\operatorname{ord}W=\operatorname{ord}\widetilde W\le36$, a contradiction.
\end{proof}

Near the lines $X=\pm X'$ the curves $\mathscr{C}_\lambda$ with $\lambda$ close to $\pm1$ are governed by the function
$\mathfrak{w}/\mathfrak{w}'$ (Lemma~\ref{lem:Qdisk} below), and we need the corresponding facts for it.

\begin{lemma}[the deformation of the lines]\label{lem:Qdeform}
Let $g:=\mathfrak{w}/\mathfrak{w}'$, and let $v'\in K\setminus\{1,-1\}$ with $\mathfrak{w}'(v')\ne0$; we expand $g$
about $v'$. Then $g_2$ and $g_3$ are not both $0$. If $g_2=0$, then $\mathfrak{d}_5(g)\ne0$; if $g_2\ne0$, then
$\operatorname{ord}\mathfrak{d}_5(g)(x)\le9$.
\end{lemma}
\begin{proof}
Put $\rho:=(X'+1)/(X'-1)$ and $\psi:=\mathfrak{w}\mathfrak{w}''/\mathfrak{w}'^2$, so that $g'=1-\psi$. As
$\mathfrak{w}^{(i)}=\frac{k!}{(k-i)!}(X'-1)^{k-i}(\rho^{k-i}-1)$ for $i\le2$, one finds
\[
\psi=\frac{k-1}k\cdot\frac{(\rho^k-1)(\rho^{k-2}-1)}{(\rho^{k-1}-1)^2},\qquad
\frac{\mathrm{d}\psi}{\mathrm{d}\rho}=\frac{k-1}k\cdot\frac{\rho^{k-3}(\rho-1)\,\mathscr{Q}(\rho)}{(\rho^{k-1}-1)^3},
\]
where $\mathscr{Q}(\rho):=(k-2)\rho^k-k\rho^{k-1}+k\rho-(k-2)$. At $v'$ the function $\rho$ takes a value
$\rho_0\notin\{0,1\}$ with $\rho_0^{k-1}\ne1$, as $\mathfrak{w}'(v')\ne0$, and $\mathrm{d}\rho/\mathrm{d}X'=
-2/(X'-1)^2\ne0$. Hence $g_2=g_3=0$, that is $\psi'(v')=\psi''(v')=0$, would give
$\mathscr{Q}(\rho_0)=\mathscr{Q}'(\rho_0)=0$. With $y:=\rho_0^{k-1}$ these equations read
$(k-2)y\rho_0-ky+k\rho_0-(k-2)=0$ and $(k-2)y\rho_0-(k-1)y+\rho_0=0$, the second after multiplication by $\rho_0/k$.
Their difference gives $y=(k-1)\rho_0-(k-2)$, and inserting this in the second equation we obtain
$(k-1)(k-2)(\rho_0-1)^2=0$, a contradiction.

If $g_2=0$, then $g_3\ne0$ and $\mathfrak{d}_5(g)=27g_3^3\ne0$. Let $g_2\ne0$, and suppose that
$\operatorname{ord}\mathfrak{d}_5(g)(x)\ge10$. We form $s_0:=g_1$, $\chi$, $\ell$, $\Lambda$, $\mathfrak{a}$ and
$\mathfrak{b}$ as in the proof of Lemma~\ref{lem:Qfifth}, with $g$ in place of $V$. Then $\ell-\Lambda$ has order at
least $15$, and the argument there, with $F(X',Y):=Y-g(X')$, shows that $\mathfrak{b}-g(\mathfrak{a})$ has order at
least $15$. Put $A:=\mathfrak{a}+1$, $B:=\mathfrak{a}-1$, $\alpha:=A-k\mathfrak{b}$ and $\beta:=B-k\mathfrak{b}$. Then
$\mathfrak{w}(\mathfrak{a})-\mathfrak{b}\,\mathfrak{w}'(\mathfrak{a})=A^{k-1}\alpha-B^{k-1}\beta$, and as
$\mathfrak{w}'(\mathfrak{a}(s_0))=\mathfrak{w}'(v')\ne0$, this polynomial has order at least $15$. At $s_0$ we have
$\mathfrak{a}=v'$ and $\mathfrak{b}=g(v')$, so that $A,B\ne0$,
\[
\alpha(s_0)=\frac{(v'+1)\mathfrak{w}'(v')-k\mathfrak{w}(v')}{\mathfrak{w}'(v')}=\frac{-2k(v'-1)^{k-1}}
{\mathfrak{w}'(v')}\ne0,\qquad\beta(s_0)=\frac{-2k(v'+1)^{k-1}}{\mathfrak{w}'(v')}\ne0 .
\]
Hence $(A/B)^{k-1}-\beta/\alpha$ has order at least $15$, and so has the difference of the logarithmic derivatives of
$(A/B)^{k-1}$ and $\beta/\alpha$ order at least $14$. Multiplying by $AB\alpha\beta$ and using $A'=B'=\mathfrak{a}'$
and $A-B=2$, we see that the polynomial
\[
\mathscr{R}:=-2(k-1)\mathfrak{a}'\alpha\beta-AB\alpha\beta'+AB\alpha'\beta
\]
has order at least $14$. Its degree is at most $13$, as $\deg\mathfrak{a}\le3$ and $\deg\mathfrak{b}\le4$; so
$\mathscr{R}=0$. Then the derivative of $A^{k-1}\alpha/(B^{k-1}\beta)$ vanishes, and as the numerator and the
denominator have degrees less than the characteristic, if this is positive, this rational function is a constant. As
$A$ and $B$ are coprime and $\deg\alpha\le4<(k-1)\deg B$, it follows that $\alpha=0$, contradicting
$\alpha(s_0)\ne0$.
\end{proof}

\subsubsection{Residue disks}\label{ss:Qdisks}
In this subsection $k\ge9$, $p$ is a prime with $p>(100k)^{10}$ and $p\nmid D$, and $h\ne h'$ are natural numbers not
divisible by $p$. We consider pairs $(a,a')$ of integers with $\mathfrak{f}_h(a)\equiv\mathfrak{f}_{h'}(a')\pmod p$ and
$p\nmid\mathfrak{D}^{\mathrm Q}(a,h)\,\mathfrak{D}^{\mathrm Q}(a',h')$. As $\mathfrak{D}(a,h)$ is divisible by
$\mathfrak{f}_h'(a)$, Lemma~\ref{lem:Qbranch} applies; let $G$ be the power series of that lemma, and for
$t\in a'+p\mathbb{Z}_p$ let $\gamma_i(t)$ be the Taylor coefficients of $G$ at $t$, so that
$G(t+y)=\sum_i\gamma_i(t)y^i$. Each $\gamma_i(t)=\sum_{l\ge i}\binom li\gamma_l(t-a')^{l-i}$ is a power series in $t-a'$
with coefficients in $\mathbb{Z}_p$. Put
\[
j:=\min_{i\ge2}v_p(\gamma_i(a')),
\]
and, if $j<\infty$, let $\hat\gamma_i:=p^{-j}\gamma_i$ for $i\ge2$ and
$\delta:=4\hat\gamma_2^2\hat\gamma_5-24\hat\gamma_2\hat\gamma_3\hat\gamma_4+27\hat\gamma_3^3$; these are power series in
$t-a'$ with coefficients in $\mathbb{Z}_p$, as $v_p(\gamma_l(a'))\ge j$ for $l\ge2$. By Lemma~\ref{lem:Qbranch}, these
data depend only on $h$, $h'$, $D$ and the residues of $a$ and $a'$ modulo $p$. We call the pair $(a,a')$
\emph{special} if $\hat\gamma_2(a')\,\delta(a')\equiv0\pmod p$.

\begin{lemma}\label{lem:Qdisk}
In this situation the following hold.

\textup{(i)} One has $j\le v_p(h'^{2k}-h^{2k})$, and $j=0$ unless $ah'\equiv\pm a'h\pmod p$.

\textup{(ii)} The reductions modulo $p$ of the power series $\hat\gamma_2$ and $\delta$ in $t-a'$ are not zero, and
their orders are at most $1$ and at most $34$. So $\hat\gamma_2$ has at most one zero and $\delta$ has at most $34$
zeros, counted with multiplicity, in $\{t\in\mathbb{C}_p:|t-a'|<1\}$; and if $(a,a')$ is not special, then
$\hat\gamma_2$ and $\delta$ have no zero there.

\textup{(iii)} For given $h$ and $h'$, at most $20k^2$ pairs of residue classes $(a,a')$ modulo $p$ are special.
\end{lemma}
\begin{proof}
Put $\lambda:=(h'/h)^k$ and $v':=a'/(h'D)$, and let $V(X'):=G(h'DX')/(hD)$, a power series in $X'-v'$ with
coefficients in $\mathbb{Z}_p$. By \eqref{eq:Ehom} we have $\mathfrak{w}(V)=\lambda\mathfrak{w}(X')$, and
$V(v')\equiv v\pmod p$, where $v:=a/(hD)$.
The Taylor coefficients satisfy
\[
\gamma_i(t)=hD\,(h'D)^{-i}\,V_i\Bigl(\frac t{h'D}\Bigr),\qquad\text{and so}\qquad
\delta(t)=\frac{(hD)^3}{p^{3j}(h'D)^9}\,\mathfrak{d}_5(V)\Bigl(\frac t{h'D}\Bigr),
\]
as $\mathfrak{d}_5$ is homogeneous of degree $3$ and the indices in each of its terms add up to $9$. The reduction $\bar V$ of $V$ modulo $p$ satisfies
$\mathfrak{w}(\bar V)=\bar\lambda\mathfrak{w}(X')$ and $\bar V(\bar v')=\bar v$, so that it is the branch of
$\mathscr{C}_{\bar\lambda}$ at $(\bar v,\bar v')$ over $\mathbb{F}_p$. This point is admissible: $\bar v,\bar v'\ne\pm1$
because $p\nmid(a^2-h^2D^2)(a'^2-h'^2D^2)$, and $\mathfrak{w}'(\bar v)\mathfrak{w}'(\bar v')\ne0$ because
$p\nmid\mathfrak{f}_h'(a)\mathfrak{f}_{h'}'(a')$. As $p>6k+40$, the results of \S\ref{ss:Qgeom} apply over
$\mathbb{F}_p$ and over its algebraic closure. Recall that $(F_2(x))'=3F_3(x)$ for power series $F$; so if $F_2$ and
$F_3$ do not both vanish at a point, then the order of $F_2(x)$ at that point is at most $1$.

Suppose first that $\bar V\ne\pm X'$. By Lemma~\ref{lem:Qlines}, $\bar V_2$ and $\bar V_3$ are not both $0$; hence
$j=0$, and the reduction of $\hat\gamma_2=\gamma_2$ is a unit times $\bar V_2(\bar v'+\tau/(h'D))$, with $\tau:=t-a'$,
whose order is at most $1$. The reduction of $\delta$ is a unit times $\mathfrak{d}_5(\bar V)(\bar v'+\tau/(h'D))$, whose
order is at most $34$, by Lemma~\ref{lem:Qfifth}.

Suppose next that $\bar V=\sigma X'$ with $\sigma\in\{1,-1\}$. Then $\bar V_2=\bar V_3=0$, and by
Lemma~\ref{lem:Qlines} we have $\bar\lambda=\sigma^{k+1}$ and $\bar v=\sigma\bar v'$, that is $ah'\equiv\sigma a'h\pmod
p$. Put $\epsilon:=\sigma^{k+1}\lambda-1\in p\mathbb{Z}_p$. As $h\ne h'$, we have $\epsilon\ne0$, and
$j':=v_p(\epsilon)$ satisfies $1\le j'\le v_p(h'^k-\sigma^{k+1}h^k)\le v_p(h'^{2k}-h^{2k})$. As
$\mathfrak{w}(\sigma Y)=\sigma^{k+1}\mathfrak{w}(Y)$, a power series $\sigma(X'+\zeta)$ satisfies
$\mathfrak{w}(\sigma(X'+\zeta))=\lambda\mathfrak{w}(X')$ if and only if
$\mathfrak{w}(X'+\zeta)-\mathfrak{w}(X')=\epsilon\,\mathfrak{w}(X')$. Write
$\mathfrak{w}(X'+\zeta)-\mathfrak{w}(X')=\zeta\mathfrak{w}'(X')+\zeta^2\Omega(X',\zeta)$ with
$\Omega\in\mathbb{Z}[X',\zeta]$, and let $g:=\mathfrak{w}/\mathfrak{w}'$, a power series in $X'-v'$ with coefficients
in $\mathbb{Z}_p$. The map $\theta\mapsto g-\epsilon\,\theta^2\,\Omega(X',\epsilon\theta)/\mathfrak{w}'(X')$ sends
$\mathbb{Z}_p[[X'-v']]$ to itself, and if two series agree modulo $p^r$, then their images agree modulo $p^{r+j'}$. So
it has a fixed point $\theta\equiv g\pmod{p^{j'}}$, and $V^*:=\sigma(X'+\epsilon\theta)$ satisfies
$\mathfrak{w}(V^*)=\lambda\mathfrak{w}(X')$. As $V^*(v')\equiv V(v')\pmod p$ and $\mathfrak{w}'(\bar v)\ne0$, Hensel's
lemma gives $V^*(v')=V(v')$, and then $V^*=V$ by the uniqueness of the branch. Hence $V_i(x)=\sigma\epsilon\,\theta_i(x)$
for $i\ge2$, where we expand about points $x\in v'+p\mathbb{Z}_p$, and $\theta_i(x)\equiv g_i(x)\pmod p$. By
Lemma~\ref{lem:Qdeform} the numbers $\bar g_2(\bar v')$ and $\bar g_3(\bar v')$ are not both $0$. So $j=j'$, and the
reductions of $\hat\gamma_2$ and $\delta$ are units times $\bar g_2(\bar v'+\tau/(h'D))$ and
$\mathfrak{d}_5(\bar g)(\bar v'+\tau/(h'D))$, whose orders are at most $1$ and, by Lemma~\ref{lem:Qdeform}, at most $9$.

This proves (i) and the first assertion of (ii). The others follow from the Weierstrass preparation theorem: the
number of zeros is the order of the reduction, and this order is $0$ for a pair that is not special.

(iii) Let $\bar\lambda$ be fixed, and let $F:=\mathfrak{w}(X)-\bar\lambda\mathfrak{w}(X')\in\mathbb{F}_p[X',X]$, a
polynomial of degree $d:=k-1$. For a polynomial $Q(X',X)$ the derivative of $Q(x,V(x))$ along a branch is
$(Q_{X'}F_X-Q_XF_{X'})/F_X$, evaluated at $(x,V(x))$. By induction it follows that
$V_i=P_i/(i!\,F_X^{2i-1})$ at the points of a branch, for $i\le5$, where $P_1:=-F_{X'}$ and
\[
P_{i+1}:=\bigl(\partial_{X'}P_i\cdot F_X-\partial_XP_i\cdot F_{X'}\bigr)F_X-(2i-1)P_i\bigl(F_{XX'}F_X-F_{XX}F_{X'}
\bigr);
\]
thus $\deg P_i\le(2i-1)d-3i+2$. So $V_2=N_2/(2F_X^3)$ and $\mathfrak{d}_5(V)=N_5/F_X^{15}$ at the points of a branch,
with $N_2:=P_2$ and a polynomial $N_5$, formed from $P_2,\dots,P_5$, of degree at most $15d-21$. Let $C$ be an
irreducible component of the curve $F=0$ over the algebraic closure of $\mathbb{F}_p$ other than the lines
$X=\pm X'$. It is not a line $X=c$ or $X'=c$, as $\mathfrak{w}$ is not constant, and so all but finitely many of its
points are admissible. At such a point $F_X\ne0$, so that the branch lies on $C$, and it is not $\pm X'$; by
Lemmas~\ref{lem:Qlines} and~\ref{lem:Qfifth}, $V_2(x)$ and $\mathfrak{d}_5(V)(x)$ do not vanish identically, as
$V_2\equiv0$ would give $V_3=V_2'/3\equiv0$. So $N_2N_5$ does not vanish identically on $C$, and by Bézout's theorem
the special pairs of the first kind above number at most $(k-1)(18d-25)\le18k^2-43k$. The special pairs of the second
kind have $\bar v=\sigma\bar v'$, and $\bar g_2(\bar v')=0$ or $\mathfrak{d}_5(\bar g)(\bar v')=0$. With the notation of
the proof of Lemma~\ref{lem:Qdeform}, the first equation gives $\mathscr{Q}(\rho)=0$ for the value $\rho$ of
$(X'+1)/(X'-1)$ at $\bar v'$, and so it has at most $k$ solutions. As $g^{(i)}=A_i/\mathfrak{w}'^{\,i+1}$ with
$\deg A_i\le(i+1)(k-2)+1-i$, we have $\mathfrak{d}_5(g)=N_g/\mathfrak{w}'^{\,12}$ with a polynomial $N_g$ of degree at
most $12k-30$, which is not zero by Lemma~\ref{lem:Qdeform}. So, for each $\sigma$, there are at most $13k$ special
pairs of the second kind, and in all at most $18k^2-43k+26k\le20k^2$.
\end{proof}

\begin{lemma}\label{lem:Qrefine}
In the situation of Lemma~\textup{\ref{lem:Qdisk}} put $L:=\lceil k/2\rceil$. For $t\in a'+p\mathbb{Z}_p$ let
$e(t):=v_p(\hat\gamma_2(t))$, let $\varrho(t)$ be the maximum of $v_p(t-\zeta)$ over the zeros $\zeta$ of $\delta$ in
$\{|t-a'|<1\}$, or $0$ if there are none, and put
\[
l(t):=\min\bigl\{L,\,1+\max\{e(t),\lfloor\varrho(t)\rfloor\}\bigr\},\qquad B(t):=t+p^{l(t)}\mathbb{Z}_p .
\]
\textup{(i)} If $t'\in B(t)$, then $B(t')=B(t)$; so the sets $B(t)$ form a partition of $a'+p\mathbb{Z}_p$. If $(a,a')$
is not special, then $B(a')=a'+p\mathbb{Z}_p$. For each $l\ge2$ at most $35p$ of these sets have $l(t)=l$.

\textup{(ii)} Let $B=c+p^l\mathbb{Z}_p$ be one of these sets, with $l=l(c)<L$. Put $e:=e(c)$ and
$f':=v_p(\delta(c))$. Then $e\le l-1$ and $f'<34l$, and
\[
\hat\gamma_2(c+p^lx)=p^e\,U_2(x),\qquad\delta(c+p^lx)=p^{f'}\,U_5(x),
\]
where $U_2$ and $U_5$ are power series in $x$ with coefficients in $\mathbb{Z}_p$ that tend to $0$ and whose
reductions modulo $p$ are non-zero constants. In particular $v_p(\hat\gamma_2(t))=e$ and $v_p(\delta(t))=f'$ for
$t\in B$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Qdisk}(ii) and the Weierstrass preparation theorem, $\delta(t)=\varpi(t)u(t)$, where
$\varpi(t)=\prod_i(t-\zeta_i)\in\mathbb{Z}_p[t]$ is monic with the zeros $\zeta_i$ of $\delta$, at most $34$ of them,
and $u$ is a power series in $t-a'$ with coefficients in $\mathbb{Z}_p$ and $u(a')\in\mathbb{Z}_p^\times$; so
$v_p(\delta(t))=\sum_iv_p(t-\zeta_i)$ for $t\in a'+p\mathbb{Z}_p$. Likewise, if $\hat\gamma_2(a')\equiv0\pmod p$, then
$\hat\gamma_2(t)=(t-\zeta_2)u_2(t)$ with $\zeta_2\in a'+p\mathbb{Z}_p$ and a unit $u_2(t)$, so that
$e(t)=v_p(t-\zeta_2)$; otherwise $e(t)=0$ on $a'+p\mathbb{Z}_p$.

(i) Let $t'\in B(t)$ and $l:=l(t)$. If $l=L$, then $e(t)\ge L-1$ or $\varrho(t)\ge L-1$; as
$\hat\gamma_2(t')\equiv\hat\gamma_2(t)\pmod{p^L}$ and $v_p(t'-\zeta)\ge\min\{L,v_p(t-\zeta)\}$, the same holds for $t'$,
and $l(t')=L$. If $l<L$, then $e(t)\le l-1$, so that $e(t')=e(t)$; and $v_p(t-\zeta)\le\varrho(t)<l\le v_p(t'-t)$ for
every zero $\zeta$, so that $v_p(t'-\zeta)=v_p(t-\zeta)$ and $\varrho(t')=\varrho(t)$. In both cases
$l(t')=l(t)$, and so $B(t')=B(t)$. If $(a,a')$ is not special, then $e(a')=0$ and $\delta$ has no zeros, so that
$l(a')=1$. Finally let $l\ge2$, and let $l(t)=l$. Then $l\le L$, and $e(t)\ge l-1$ or $\varrho(t)\ge l-1$. In the first
case $t\in\zeta_2+p^{l-1}\mathbb{Z}_p$. In the second $v_p(t-\zeta)\ge l-1$ for one of the zeros $\zeta$ of $\delta$, and
the set of these $t\in\mathbb{Z}_p$ is empty or a coset of $p^{l-1}\mathbb{Z}_p$. Each coset of $p^{l-1}\mathbb{Z}_p$
contains $p$ cosets of $p^l\mathbb{Z}_p$, and so there are at most $35p$ sets $B(t)$ with $l(t)=l$.

(ii) As $l<L$, we have $e\le l-1$, and $v_p(c-\zeta_i)\le\varrho(c)<l$ for all $i$, so that
$f'=\sum_iv_p(c-\zeta_i)$ is less than $34l$.
The Taylor coefficients of $\hat\gamma_2$ at $c$ lie in $\mathbb{Z}_p$, and so $\hat\gamma_2(c+p^lx)=\hat\gamma_2(c)+
p^lx\,V(x)$ with $V\in\mathbb{Z}_p\langle x\rangle$, the ring of power series with coefficients in $\mathbb{Z}_p$ that
tend to $0$; as $v_p(\hat\gamma_2(c))=e<l$, this is $p^e$ times a series as stated. Likewise $u(c+p^lx)$ is such a
series, as $u(c)\equiv u(a')\pmod p$. Finally
$\varpi(c+p^lx)=\varpi(c)\prod_i\bigl(1+p^lx/(c-\zeta_i)\bigr)$, and $\varpi(c)\in\mathbb{Z}_p$ has valuation
$\sum_iv_p(c-\zeta_i)$. The polynomial $\varpi(c+p^lx)/\varpi(c)$ has coefficients in $\mathbb{Q}_p$, its constant term is
$1$, and its other coefficients are sums of products of the numbers $p^l/(c-\zeta_i)$, which have absolute value
less than $1$; so these coefficients lie in $p\mathbb{Z}_p$. This proves (ii).
\end{proof}

\subsubsection{The count in a refined class}\label{ss:Qcount}
From now on $k\ge40$, $m$ is a squarefree number all of whose prime factors exceed $p_0:=(100k)^{10}$, with
$(m,D)=1$, and $q:=m^k$. We suppose that $P\le q\le P^{55/41}$ and that $P$ is large, and we put
\[
Y:=\frac qP,\qquad L:=\Bigl\lceil\frac k2\Bigr\rceil ;
\]
note that $m\le q^{1/k}\le P^{2/k}$. For natural numbers $h\ne h'$ that are coprime to $m$ let $\mathscr{K}_{h,h'}$ be
the set of the pairs $(a,a')$ of residue classes modulo $m$ with $\mathfrak{f}_h(a)\equiv\mathfrak{f}_{h'}(a')\pmod m$
and $(m,\mathfrak{D}^{\mathrm Q}(a,h)\mathfrak{D}^{\mathrm Q}(a',h'))=1$. Modulo a prime $p\mid m$ there are at most
$(k-1)p$ such pairs, as $\mathfrak{f}_h$ has degree $k-1$ and leading coefficient $2kh$; so
$\#\mathscr{K}_{h,h'}\le(k-1)^{\omega(m)}m$. For $(a,a')\in\mathscr{K}_{h,h'}$ and $p\mid m$ the residues of $a$ and $a'$
modulo $p$ are in the situation of \S\ref{ss:Qdisks}, and we use the notation of that subsection with a subscript
$p$.

A \emph{refined class} $\mathfrak{c}$ for $(h,h')$ consists of a pair $(a,a')\in\mathscr{K}_{h,h'}$ and, for every
prime $p\mid m$, one of the sets $B_p=c_p+p^{l_p}\mathbb{Z}_p$ of Lemma~\ref{lem:Qrefine}(i), formed for the residues
of $a$ and $a'$ modulo $p$. Put $m_{\mathfrak{c}}:=\prod_pp^{l_p}$, and let $c$ be the integer with $1\le c\le
m_{\mathfrak{c}}$ and $c\in B_p$ for all $p$. Let $G$ be the power series in $t-c$ with coefficients in
$\widehat{\mathbb{Z}}_m$ whose component at $p$ is the series of Lemma~\ref{lem:Qbranch} for the residues of $a$ and
$a'$ modulo $p$, expanded about $c$, and let $\gamma_i(c)\in\widehat{\mathbb{Z}}_m$ be its coefficients. For $p\mid m$
with $l_p<L$ put $e_p:=e(c)$, $f'_p:=v_p(\delta(c))$ and $f_p:=3(l_p-1-e_p)+f'_p$, with the notation of
Lemmas~\ref{lem:Qdisk} and~\ref{lem:Qrefine} at $p$; by that lemma $f_p<37l_p$. For an integer $u\ne0$ and $p\mid m$ put
$\nu_p:=v_p(u)$,
\[
W_p:=\min\{\nu_p+j_p+e_p+l_p,\ k-l_p\}\ \text{ if }l_p<L,\qquad W_p:=k-L\ \text{ if }l_p=L,
\]
$n_p:=k-l_p-W_p$, and
\[
A_{\mathfrak{c}}(u):=\prod_{p\mid m}p^{(k-l_p+W_p)/2},\qquad R_{\mathfrak{c}}(u):=\prod_{p\mid m}p^{W_p},\qquad
\mathfrak{m}_{\mathfrak{c}}(u):=\prod_{p\mid m}p^{n_p};
\]
thus $A_{\mathfrak{c}}(u)=R_{\mathfrak{c}}(u)\,\mathfrak{m}_{\mathfrak{c}}(u)^{1/2}$. Every pair $(z,z')$ of integers with
$z\equiv a$ and $z'\equiv a'\pmod m$ belongs to exactly one refined class, namely to the one with $z'\in B_p$ for all
$p$. As $l_p\le L\le\frac k2+1$, we have $m_{\mathfrak{c}}\le q^{1/2}m$, and so $P/m_{\mathfrak{c}}\ge P^{27/82-2/k}\ge
P^{1/4}$.

We fix an even function $\omega\in C^\infty(\mathbb{R})$ with $\omega\ge0$, $\omega\ge1$ on $[0,2]$ and support in
$[-3,3]$, and write $\hat\omega(\xi):=\int\omega(x)e(-x\xi)\,\mathrm{d}x$; this is a real function that decays faster
than any power of $|\xi|$. For $u\in\mathbb{Z}$ let
\[
B_{\mathfrak{c}}(u):=\sum_{x\in\mathbb{Z}}\omega\Bigl(\frac{c+m_{\mathfrak{c}}x}P\Bigr)\,
e\Bigl(-\frac{u\,G(c+m_{\mathfrak{c}}x)}q\Bigr).
\]

\begin{lemma}\label{lem:Qfourier}
Let $h\ne h'$ be natural numbers that are coprime to $m$, let $\mathfrak{c}$ be a refined class for $(h,h')$, and let
$\mathscr{N}_{\mathfrak{c}}$ be the number of pairs $(z,z')$ of integers in $[1,2P]$ with $z\equiv a\pmod m$,
$z'\equiv c\pmod{m_{\mathfrak{c}}}$ and $\mathfrak{f}_h(z)\equiv\mathfrak{f}_{h'}(z')\pmod q$. Let $\varepsilon>0$ and
$U:=Yq^{\varepsilon}$. Then
\[
\mathscr{N}_{\mathfrak{c}}\ll\frac{P^2}{q\,m_{\mathfrak{c}}}+\frac Pq\sum_{0<|u|\le U}|B_{\mathfrak{c}}(u)|+P^{-10},
\]
where the implied constant depends on $\omega$, $k$ and $\varepsilon$ only.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Qbranch} at every prime $p\mid m$, and by the Chinese remainder theorem, for integers
$z'\equiv c\pmod{m_{\mathfrak{c}}}$ and $z\equiv a\pmod m$ the congruence $\mathfrak{f}_h(z)\equiv\mathfrak{f}_{h'}(z')
\pmod q$ holds if and only if $z\equiv G(z')\pmod q$. As $\omega\ge1$ on $[0,2]$, it follows that
\[
\mathscr{N}_{\mathfrak{c}}\le\sum_{x,z\in\mathbb{Z}}\omega\Bigl(\frac{c+m_{\mathfrak{c}}x}P\Bigr)\omega\Bigl(\frac
zP\Bigr)\mathbf 1_{z\equiv G(c+m_{\mathfrak{c}}x)\bmod q}=\frac1q\sum_{u\bmod q}A(u)\,B_{\mathfrak{c}}(u),
\]
where $A(u)$ is the sum of $\omega(z/P)e(uz/q)$ over $z\in\mathbb{Z}$. We take $u\in(-\frac q2,\frac q2]$. By Poisson's
summation formula, $A(u)=P\sum_{n\in\mathbb{Z}}\hat\omega(P(n-u/q))$; as $P/q=1/Y$, this gives
$|A(u)|\ll_BP(1+|u|/Y)^{-B}+P^{-B}$ for every $B>0$. Moreover $|B_{\mathfrak{c}}(u)|\ll P/m_{\mathfrak{c}}$, as
$P/m_{\mathfrak{c}}\ge1$. So the term $u=0$ is $\ll P^2/(qm_{\mathfrak{c}})$, the terms with $0<|u|\le U$ are at most
$O(P/q)$ times $|B_{\mathfrak{c}}(u)|$, and the terms with $|u|>U$ contribute $\ll P^{-10}$ when $B$ is large.
\end{proof}

\begin{lemma}\label{lem:Qeval}
Let $h$, $h'$, $\mathfrak{c}$, $\varepsilon$ and $U$ be as in Lemma~\textup{\ref{lem:Qfourier}}, and let $u$ be an integer
with $0<|u|\le U$. Then there are $\lambda\in\mathbb{R}$ and a power series $\Phi$ with coefficients in
$\widehat{\mathbb{Z}}_m$ that tend to $0$ such that
\[
|B_{\mathfrak{c}}(u)|\ll\frac{A_{\mathfrak{c}}(u)P}q\Bigl(\max_{\mathcal{I}}\Bigl|\sum_{t\in\mathcal{I}}e\Bigl(
\frac{\Phi(t)}{\mathfrak{m}_{\mathfrak{c}}(u)}+\lambda t\Bigr)\Bigr|+P^{-20}\Bigr),
\]
where $\mathcal{I}$ runs over the sets of at most $2U/R_{\mathfrak{c}}(u)+1$ consecutive integers, and such that the
following holds for every prime $p\mid m$ with $n_p\ge1$: one has $l_p<L$, and for every $t_0\in\mathbb{Z}_p$ the
Taylor coefficients $\varphi_i(t_0)$ at $t_0$ of the component of $\Phi$ at $p$ satisfy
$v_p(\varphi_2(t_0))=0$ and $v_p(\varphi_5(t_0))=3+f_p$, and $v_p(\varphi_i(t_0))$ is at least $i-2$ for $i\ge3$ and
at least $4+f_p$ for $i\ge6$.
\end{lemma}
\begin{proof}
Put $K:=q/m_{\mathfrak{c}}=\prod_pp^{k-l_p}$ and
\[
\mathcal{H}(x):=\sum_{i\ge1}\gamma_i(c)\,m_{\mathfrak{c}}^{i-1}x^i,\qquad\text{so that}\qquad
G(c+m_{\mathfrak{c}}x)=G(c)+m_{\mathfrak{c}}\mathcal{H}(x).
\] The function $x\mapsto e(-u\mathcal{H}(x)/K)$ has
period $K$, and Poisson's summation formula gives
\[
B_{\mathfrak{c}}(u)=\frac{e(-uG(c)/q)}K\sum_{\beta\in\mathbb{Z}}\hat\phi\Bigl(\frac\beta K\Bigr)T(\beta),\qquad
T(\beta):=\sum_{x\bmod K}e\Bigl(\frac{\beta x-u\mathcal{H}(x)}K\Bigr),
\]
where $\hat\phi$ is the Fourier transform of $\phi(x):=\omega((c+m_{\mathfrak{c}}x)/P)$, namely
\[
\hat\phi(\xi)=\frac P{m_{\mathfrak{c}}}\,e\Bigl(\frac{c\xi}{m_{\mathfrak{c}}}\Bigr)\,\hat\omega\Bigl(\frac{P\xi}
{m_{\mathfrak{c}}}\Bigr).
\] For $p\mid m$ let $\bar K_p$ be an inverse of $K/p^{k-l_p}$
modulo $p^{k-l_p}$. By the Chinese remainder theorem $T(\beta)=\prod_pT_p(\beta)$, where $T_p(\beta)$ is the sum of
$e(\bar K_p(\beta x-u\mathcal{H}(x))/p^{k-l_p})$ over $x$ modulo $p^{k-l_p}$, with $\mathcal{H}$ read in
$\mathbb{Z}_p$.

Fix $p$, and write $l$, $j$, $e$, $\nu$, $W$, $n$, $f'$ and $f$ for $l_p,\dots,f_p$. The series in $T_p(\beta)$ is
$\rho x+Q(x)$ with $\rho:=\bar K_p(\beta-u\gamma_1(c))$ and $Q(x):=\sum_{i\ge2}c_ix^i$,
$c_i:=-u\bar K_p\gamma_i(c)m_{\mathfrak{c}}^{i-1}$, so that $v_p(c_i)=\nu+j+v_p(\hat\gamma_i(c))+(i-1)l$. If $l=L$, then
$v_p(c_i)\ge L\ge k-L$ for $i\ge2$. If $l<L$, then $v_p(c_2)=\nu+j+e+l$, and for $i\ge3$
\[
v_p(c_i)\ge\nu+j+(i-1)l\ge v_p(c_2)+i-2,
\]
as $(i-2)(l-1)\ge e$. So, if $n=0$, all the $c_i$ with $i\ge2$ are divisible by $p^{k-l}$, and
$T_p(\beta)=p^{k-l}$ or $0$ according as $p^{k-l}$ divides $\rho$ or not. If $n\ge1$, then $l<L$ and
$W=v_p(c_2)<k-l$, and Lemma~\ref{lem:Qgauss} applies with the modulus $p^{k-l}$ and the weight $W$: $T_p(\beta)=0$
unless $p^W\mid\rho$, and if $\rho=p^Wr$, then $T_p(\beta)=p^{(k-l+W)/2}\mathfrak{g}_p\,e(\Xi_p(r)/p^n)$, where
$|\mathfrak{g}_p|=1$ does not depend on $\beta$, and $\Xi_p(r):=p^{-2}U^*(pr)$, with the series
$U(y):=\sum_{i\ge2}u_iy^i$, $u_i:=p^{-W-i+2}c_i$, and its Legendre transform $U^*$ as in the proof of
Lemma~\ref{lem:Qgauss}(iii).

Hence $T(\beta)=0$ unless $\beta\equiv\beta_u\pmod R$, where $R:=R_{\mathfrak{c}}(u)$ and $\beta_u\in[0,R)$ is the
integer with $\beta_u\equiv u\gamma_1(c)$ modulo $p^{W_p}$ for all $p$. Let $\mathfrak{m}:=\mathfrak{m}_{\mathfrak{c}}(u)$,
and let $\Phi$ be the power series whose component at $p$ is $0$ if $n_p=0$ and
\[
\frac{\mathfrak{m}}{p^{n_p}}\,\Xi_p(r_p+\tau_pt),\qquad r_p:=\frac{\bar K_p(\beta_u-u\gamma_1(c))}{p^{W_p}}\in
\mathbb{Z}_p,\qquad\tau_p:=\frac{\bar K_pR}{p^{W_p}}\in\mathbb{Z}_p^\times,
\]
if $n_p\ge1$. Then $T(\beta_u+Rt)=\mathfrak{g}A_{\mathfrak{c}}(u)\,e(\Phi(t)/\mathfrak{m})$, where $|\mathfrak{g}|=1$ does
not depend on $t$. As
$m_{\mathfrak{c}}K=q$ and $P/q=1/Y$, it follows that
\[
|B_{\mathfrak{c}}(u)|=\frac{A_{\mathfrak{c}}(u)P}q\,\Bigl|\sum_{t\in\mathbb{Z}}\hat\omega\Bigl(\frac{\beta_u+Rt}Y\Bigr)
e\Bigl(\frac{\Phi(t)}{\mathfrak{m}}+\lambda t\Bigr)\Bigr|,\qquad\lambda:=\frac{cR}q .
\]
The integers $t$ with $|\beta_u+Rt|\le U$ form a set of at most $2U/R+1$ consecutive integers; the other terms
contribute $\ll P^{-20}$, and on this set we use partial summation with the real weight
$\hat\omega((\beta_u+Rt)/Y)$, whose total variation is at most $\int|\hat\omega'|$. This gives the bound for
$B_{\mathfrak{c}}(u)$.

Now let $p\mid m$ with $n_p\ge1$; then $l<L$ and $W=\nu+j+e+l$. The numbers $u_i$ lie in $\mathbb{Z}_p$, and $u_2$ is a
unit. Let $y(s)=\sum_{i\ge1}\eta_is^i$ be the series with $U'(y(s))=-s$; its coefficients lie in $\mathbb{Z}_p$. For
$r_0\in\mathbb{Z}_p$ put $y_0:=y(pr_0)\in p\mathbb{Z}_p$, $x_0:=y_0/p$ and $t_1:=c+m_{\mathfrak{c}}x_0\in B_p$, and let
$\tilde U(\eta):=U(y_0+\eta)-U(y_0)-U'(y_0)\eta=\sum_{i\ge2}\tilde u_i\eta^i$. If $\tilde U'(\eta)=-s$, then
$U'(y_0+\eta)=-pr_0-s$, and so
\[
U^*(pr_0+s)=(pr_0+s)(y_0+\eta)+U(y_0+\eta)=U^*(pr_0)+y_0s+\tilde U^*(s),
\]
where $\tilde U^*(s):=s\eta+\tilde U(\eta)$ is the Legendre transform of $\tilde U$. Hence the Taylor coefficients of
$\Xi_p$ at $r_0$ are $\Xi_{p,i}(r_0)=p^{i-2}\tilde E_i$ for $i\ge2$, where the $\tilde E_i$ are formed from $\tilde U$
as the $E_i$ from $U$ in Lemma~\ref{lem:Qgauss}(iii). As $U(y)=p^{2-W}Q(y/p)$, and as the Taylor coefficients of
$Q$ at $x_0$ are $-u\bar K_p\gamma_i(t_1)m_{\mathfrak{c}}^{i-1}$ for $i\ge2$, we have
$\tilde u_i=\kappa\lambda'^{\,i}\hat\gamma_i(t_1)$ with $\kappa:=-u\bar K_pp^{2-W+j}m_{\mathfrak{c}}^{-1}$ and
$\lambda':=m_{\mathfrak{c}}/p$, of valuations $2-e-2l$ and $l-1$. By Lemma~\ref{lem:Qrefine}(ii), $\tilde u_2$ is a
unit, and, as $\mathfrak{d}_5$ is homogeneous of degree $3$ with index sum $9$,
\[
v_p\bigl(4\tilde u_2^2\tilde u_5-24\tilde u_2\tilde u_3\tilde u_4+27\tilde u_3^3\bigr)=3(2-e-2l)+9(l-1)+f'=f .
\]
So $\tilde E_i\in\mathbb{Z}_p$, $\tilde E_2$ is a unit and $v_p(\tilde E_5)=f$, that is, $v_p(\Xi_{p,2}(r_0))=0$,
$v_p(\Xi_{p,i}(r_0))\ge i-2$ and $v_p(\Xi_{p,5}(r_0))=3+f$.

For the last property let $\mathbb{Z}_p\langle r\rangle$ denote the ring of power series with coefficients in
$\mathbb{Z}_p$ that tend to $0$, and call such a series a \emph{Tate unit} if its reduction modulo $p$ is a non-zero
constant. The series $x_0(r):=y(pr)/p=\sum_i\eta_ip^{i-1}r^i$ lies in $\mathbb{Z}_p\langle r\rangle$, and
$m_{\mathfrak{c}}=p^l\mu$ with $\mu\in\mathbb{Z}_p^\times$. By Lemma~\ref{lem:Qrefine}(ii),
$\hat\gamma_2(c+m_{\mathfrak{c}}x_0(r))=p^eU_2(\mu x_0(r))$ and $\delta(c+m_{\mathfrak{c}}x_0(r))=p^{f'}U_5(\mu
x_0(r))$ with Tate units $U_2(\mu x_0(r))$ and $U_5(\mu x_0(r))$, and the same formulas as above, now with
$\hat\gamma_i(c+m_{\mathfrak{c}}x_0(r))$ in place of $\hat\gamma_i(t_1)$, give an element $p^{3+f}\mathscr{V}(r)$ of
$\mathbb{Z}_p\langle r\rangle$, where $\mathscr{V}$ is a Tate unit, whose value at every $r_0\in\mathbb{Z}_p$ is
$\Xi_{p,5}(r_0)$. As a non-zero element of $\mathbb{Z}_p\langle r\rangle$ has only finitely many zeros in
$\mathbb{Z}_p$, the series $\Xi_{p,5}(r)=\sum_{i\ge5}\binom i5\Xi_{p,i}(0)r^{i-5}$ equals $p^{3+f}\mathscr{V}(r)$. For
$r_0\in\mathbb{Z}_p$ the coefficient of $\sigma^{i-5}$ in $\Xi_{p,5}(r_0+\sigma)$ is $\binom i5\Xi_{p,i}(r_0)$, and
$\mathscr{V}(r_0+\sigma)-\mathscr{V}(r_0)$ has coefficients in $p\mathbb{Z}_p$. So
$\binom i5\Xi_{p,i}(r_0)\in p^{4+f}\mathbb{Z}_p$ for $i\ge6$. For $6\le i<p$ the binomial coefficient is a unit, and for
$i\ge p$ we have $v_p(\Xi_{p,i}(r_0))\ge i-2>4+f$, as $f<37k$. Finally the Taylor coefficients of
$\Xi_p(r_p+\tau_pt)$ at $t_0$ are $\tau_p^i\Xi_{p,i}(r_p+\tau_pt_0)$, and $\tau_p$ and $\mathfrak{m}/p^{n_p}$ are units
at $p$.
\end{proof}

\subsubsection{Three differencing steps and a completion}\label{ss:Qdiff}
\begin{lemma}\label{lem:Qvdc}
Let $m$ be a squarefree number all of whose prime factors exceed $5$, let $\mathfrak{m}:=\prod_{p\mid m}p^{n_p}$ with
integers $n_p\ge0$, and let $\Phi(t)=\sum_{j\ge0}\varphi_jt^j$ be a power series with coefficients in
$\widehat{\mathbb{Z}}_m$ that tend to $0$. Suppose that for every prime $p\mid m$ with $n_p\ge1$ there is an integer
$f_p\ge0$ such that for every $t_0\in\mathbb{Z}_p$ the Taylor coefficients $\varphi_i(t_0)$ at $t_0$ of the component
of $\Phi$ at $p$ satisfy $v_p(\varphi_i(t_0))\ge i-2$ for $i\ge2$, $v_p(\varphi_5(t_0))=3+f_p$, and
$v_p(\varphi_i(t_0))\ge4+f_p$ for $i\ge6$. Let $\lambda\in\mathbb{R}$, let $N\ge1$, let $\mathcal{I}$ be a set of at most
$N$ consecutive integers, and put
\[
S:=\sum_{t\in\mathcal{I}}e\Bigl(\frac{\Phi(t)}{\mathfrak{m}}+\lambda t\Bigr).
\]
Let $r_1,r_2,r_3$ be natural numbers whose prime factors divide $m$, and let $L_1,L_2,L_3\ge1$ be integers with
$r_sL_s\le N$ $(s=1,2,3)$. For $p\mid m$ with $n_p\ge1$ put $\iota_p:=v_p(r_1r_2r_3)$, and $w_p:=3$ if $f_p=0$ and
$w_p:=5+f_p$ if $f_p\ge1$, and let
\[
\mathfrak{m}^\flat:=\prod_{p\mid m,\,n_p\ge1}p^{\max\{0,\,n_p-\iota_p-w_p\}},\qquad
m_{\mathrm{deg}}:=\prod_{p\mid m,\,n_p\ge1,\,f_p\ge1}p .
\]
Then
\[
|S|^8\ll N^8\bigl(L_1^{-4}+L_2^{-2}+L_3^{-1}\bigr)+\Pi_m\,N^8\,(\mathfrak{m}^\flat)^{-1/2}+N^7\,m_{\mathrm{deg}}
(1+\log\mathfrak{m})\,(\mathfrak{m}^\flat)^{1/2},
\]
where $\Pi_m:=\prod_{p\mid m}(1-p^{-1/2})^{-3}$, with an absolute implied constant.
\end{lemma}
\begin{proof}
\emph{(a) Differencing.} Let $a_t$ be complex numbers that vanish outside a set of at most $N$ consecutive integers,
and let $r$ and $L$ be natural numbers with $rL\le N$. Then $L\sum_ta_t=\sum_t\sum_{0\le l<L}a_{t+rl}$, and the inner
sum vanishes for all but at most $N+rL\le2N$ integers $t$; so Cauchy's inequality gives
\[
\Bigl|\sum_ta_t\Bigr|^2\le\frac{2N}{L^2}\sum_{l,l'}\sum_ta_{t+rl}\overline{a_{t+rl'}}\le\frac{2N}L
\sum_{|d|<L}\Bigl|\sum_ta_{t+rd}\overline{a_t}\Bigr| .
\]
For $a_t:=e(F(t))$ on a set of at most $N$ consecutive integers, the inner sum for $d$ is a sum of
$e(F(t+rd)-F(t))$ over a set of at most $N$ consecutive integers, it has modulus at most $N$ for $d=0$, and the
terms $d$ and $-d$ have the same modulus. We apply this three times, with $r=r_s$ and $L=L_s$, starting with
$F(t)=\Phi(t)/\mathfrak{m}+\lambda t$, and use Cauchy's inequality for the averages over $d$. Let $S(\mathbf{d})$, for
$\mathbf{d}=(d_1,d_2,d_3)$ with $1\le d_s<L_s$, be a sum of $e(\Delta_{u_1}\Delta_{u_2}\Delta_{u_3}F(t))$ over a set of
at most $N$ consecutive integers, where $u_s:=r_sd_s$ and $\Delta_u$ denotes the difference operator. Then
\[
|S|^8\ll N^8\bigl(L_1^{-4}+L_2^{-2}+L_3^{-1}\bigr)+N^7\max\frac1{L_1L_2L_3}\sum_{\mathbf{d}}|S(\mathbf{d})|,
\]
the maximum being over the choices of the sets of summation.

\emph{(b) The triple differences.} For $j\ge3$ one has $\Delta_{u_1}\Delta_{u_2}\Delta_{u_3}y^j=u_1u_2u_3\sum_{i=0}^{j-3}
c_{j,i}(\mathbf{u})y^i$ with polynomials $c_{j,i}\in\mathbb{Z}[u_1,u_2,u_3]$, homogeneous of degree $j-3-i$, and
$c_{j,j-3}=j(j-1)(j-2)$; for $j\le2$ the triple difference vanishes. Indeed, the coefficient of $y^i$ in the triple
difference is $\binom ji$ times the alternating sum of $(\epsilon_1u_1+\epsilon_2u_2+\epsilon_3u_3)^{j-i}$ over
$\epsilon\in\{0,1\}^3$, which is a form with integer coefficients that vanishes when one of the $u_s$ vanishes, and which
is $0$ for $j-i\le2$ and $6u_1u_2u_3$ for $j-i=3$. Let $p\mid m$ with $n_p\ge1$, let $\Phi_p$ be the component of $\Phi$
at $p$, and let $t_0\in\mathbb{Z}_p$. As $\Phi_p(t_0+y)=\sum_j\varphi_j(t_0)y^j$, we have
\[
\Delta_{u_1}\Delta_{u_2}\Delta_{u_3}\Phi_p(t_0+y)=u_1u_2u_3\sum_{i\ge0}\psi_i(t_0)y^i,\qquad
\psi_i(t_0):=\sum_{j\ge i+3}c_{j,i}(\mathbf{u})\varphi_j(t_0).
\]
By the hypotheses, $v_p(\psi_i(t_0))\ge i+1$ for all $i$ and $v_p(\psi_i(t_0))\ge4+f_p$ for $i\ge3$, and
$\psi_2(t_0)=60\varphi_5(t_0)+\sum_{j\ge6}c_{j,2}(\mathbf{u})\varphi_j(t_0)$ has $v_p(\psi_2(t_0))=3+f_p$, as $p\nmid60$.

\emph{(c) The completion.} Fix $\mathbf{d}$, and for $p\mid m$ with $n_p\ge1$ put $\nu''_p:=n_p-\iota_p-v_p(d_1d_2d_3)$.
As $u_1u_2u_3=r_1r_2r_3\,d_1d_2d_3$, and by the Chinese remainder theorem, $\Delta_{u_1}\Delta_{u_2}\Delta_{u_3}F(t)$ is
congruent modulo $1$ to a constant plus $\sum_{p\in\mathcal{P}}\kappa_p\Theta_p(t)/p^{\nu''_p}$, where $\mathcal{P}$ is
the set of the primes $p\mid m$ with $n_p\ge1$ and $\nu''_p\ge1$, the $\kappa_p$ are units at $p$, and
$\Theta_p(t):=\sum_{i\ge1}\psi_i(0)t^i$; the factors that belong to the other primes are constant. Let
$\mathfrak{m}_3:=\prod_{p\in\mathcal{P}}p^{\nu''_p}$, write $t=t_0+m_{\mathrm{deg}}s$ with $0\le t_0<m_{\mathrm{deg}}$,
fix $t_0$, and let $\mathcal{I}_{t_0}$ be the set of the integers $s$ with $t_0+m_{\mathrm{deg}}s$ in the range of
summation. For $p\in\mathcal{P}$ the coefficients of $\Theta_p(t_0+m_{\mathrm{deg}}s)$ as a power series in $s$ are
$\chi_{p,i}:=\psi_i(t_0)m_{\mathrm{deg}}^i$ for $i\ge1$. If $f_p=0$, then $p\nmid m_{\mathrm{deg}}$, so that
$v_p(\chi_{p,2})=3$ and $v_p(\chi_{p,i})\ge i+1=3+(i-2)$ for $i\ge3$. If $f_p\ge1$, then $p\,\|\,m_{\mathrm{deg}}$, so
that $v_p(\chi_{p,2})=5+f_p$ and $v_p(\chi_{p,i})\ge i+4+f_p\ge5+f_p+(i-2)$ for $i\ge3$. In both cases the series
$\sum_{i\ge2}\chi_{p,i}s^i$ is graded with the weight $w_p$ in the sense of Lemma~\ref{lem:Qgauss}. So the function
$s\mapsto e(\sum_{p\in\mathcal{P}}\kappa_p\Theta_p(t_0+m_{\mathrm{deg}}s)/p^{\nu''_p})$ has period $\mathfrak{m}_3$, and
its Fourier coefficients are $\mathfrak{m}_3^{-1}\prod_{p\in\mathcal{P}}G_p(\beta)$, where $G_p(\beta)$ is a sum of the
kind of Lemma~\ref{lem:Qgauss} with the modulus $p^{\nu''_p}$ and the weight $w_p$ if $w_p<\nu''_p$, and a sum with a
linear phase modulo $p^{\nu''_p}$ if $w_p\ge\nu''_p$. Put $\bar w_p:=\min\{w_p,\nu''_p\}$. In both cases $G_p(\beta)$
vanishes unless $\beta$ lies in one residue class modulo $p^{\bar w_p}$, and $|G_p(\beta)|\le p^{(\nu''_p+\bar w_p)/2}$.
As in (O1) in the proof of Proposition~\ref{prop:Apairs} it follows that
\begin{align*}
\Bigl|\sum_{s\in\mathcal{I}_{t_0}}e(\cdots)\Bigr|&\le\prod_{p\in\mathcal{P}}p^{-(\nu''_p-\bar w_p)/2}\sum_\beta
\min\Bigl\{\#\mathcal{I}_{t_0},\frac1{2\|\beta/\mathfrak{m}_3\|}\Bigr\}\\
&\le2\,\#\mathcal{I}_{t_0}\prod_{p\in\mathcal{P}}p^{-(\nu''_p-\bar w_p)/2}+(1+\log\mathfrak{m})\prod_{p\in
\mathcal{P}}p^{(\nu''_p-\bar w_p)/2},
\end{align*}
the sum being over the residues $\beta$ modulo $\mathfrak{m}_3$ in one class modulo $\prod_{p\in\mathcal{P}}p^{\bar
w_p}$. We sum over $t_0$; as the sets $\mathcal{I}_{t_0}$ together have at most $N$ elements,
\[
|S(\mathbf{d})|\le2N\prod_{p\in\mathcal{P}}p^{-(\nu''_p-\bar w_p)/2}+m_{\mathrm{deg}}(1+\log\mathfrak{m})
\prod_{p\in\mathcal{P}}p^{(\nu''_p-\bar w_p)/2}.
\]
Let $D:=\prod_{p\mid m}p^{v_p(d_1d_2d_3)}$. For $p\in\mathcal{P}$ we have
\[
\nu''_p-\bar w_p=\max\{0,\nu''_p-w_p\}\ge\max\{0,n_p-\iota_p-w_p\}-v_p(d_1d_2d_3),
\]
and for the other primes $p\mid m$ with $n_p\ge1$ we have $n_p-\iota_p\le v_p(d_1d_2d_3)$, so that
$\max\{0,n_p-\iota_p-w_p\}\le v_p(d_1d_2d_3)$. Hence the first product is at most $D^{1/2}(\mathfrak{m}^\flat)^{-1/2}$,
and the second is at most $(\mathfrak{m}^\flat)^{1/2}$.

\emph{(d) The average over $\mathbf{d}$.} We have $D\le\prod_s(d_s,m^\infty)$, where $(d,m^\infty)$ denotes the largest
divisor of $d$ whose prime factors divide $m$, and for $L\ge1$
\[
\frac1L\sum_{1\le d<L}(d,m^\infty)^{1/2}\le\sum_{g\mid m^\infty}g^{1/2}\cdot\frac1g=\prod_{p\mid m}
\bigl(1-p^{-1/2}\bigr)^{-1}.
\]
So the average of $D^{1/2}$ over $\mathbf{d}$ is at most $\Pi_m$, and the lemma follows from (a) and (c).
\end{proof}

\subsubsection{The count for all pairs}\label{ss:Qall}
\begin{proposition}\label{prop:Qall}
Let $m$, $q$ and $P$ be as in \S\textup{\ref{ss:Qcount}}, let $1\le H\le2P$, and put
\[
\alpha:=1-\frac{\log P}{\log q},\qquad\sigma(\alpha):=\max\Bigl\{0,\frac{5\alpha-1}{30}\Bigr\},
\]
so that $Y=q^\alpha$ and $0\le\alpha\le\frac{14}{55}$. Then, for every $\varepsilon>0$,
\[
\mathscr{N}^{\mathrm Q}(m)\ll q^{\varepsilon}\Bigl(\frac{H^2P^2}q+HP+H^2q^{1/2-\sigma(\alpha)}m^2\Bigr),
\]
where the implied constant depends on $k$ and $\varepsilon$ only.
\end{proposition}
\begin{proof}
Throughout, $\varepsilon>0$ is fixed, and $U:=Yq^{\varepsilon}$. We use that the numbers $(2k)^{\omega(m)}$, $\Pi_m$,
$\log q$ and $\prod_{p\mid m}(1-p^{-1/2})^{-1}$ are $\ll q^{\varepsilon}$, since $\omega(m)=o(\log m)$, and that
$(500k^3)^{\omega(m)}\le m^{1/2}$, since all prime factors of $m$ exceed $(100k)^{10}$.

\emph{Exceptional pairs.} The pairs counted by $\mathscr{N}^{\mathrm Q}(m)$ have $(hh',m)=1$, as $h$ divides
$\mathfrak{D}(z,h)$. For natural numbers $h,h'$ let $R(h,h')$ be the largest divisor of $h'^{2k}-h^{2k}$ whose prime
factors divide $m$, with $R(h,h):=\infty$, and call $(h,h')$ \emph{exceptional} if $R(h,h')>H$. For given $h$, $h'$
and $z'$ the integer $z$ lies in at most $(k-1)^{\omega(m)}$ classes modulo $m$, and in each of them it is determined
modulo $q$, by Lemma~\ref{lem:Qbranch}; as $q\ge P$, the pairs with given $h$ and $h'$ number at most
$6P(k-1)^{\omega(m)}$. If $h'\ne h$ and $R(h,h')>H$, then $R(h,h')$ has a divisor $d$ with $H<d\le Hm$, as its prime
factors are at most $m$. For $p\nmid2kh$ the congruence $x^{2k}\equiv h^{2k}$ has at most $2k$ solutions modulo every
power of $p$; so for given $d$ at most $2(2k)^{\omega(m)}$ numbers $h'\le H$ satisfy $d\mid h'^{2k}-h^{2k}$. The number
of divisors $d\le Hm$ of $m^\infty$ is at most $(Hm)^{\varepsilon}\prod_{p\mid m}(1-p^{-\varepsilon})^{-1}\ll
q^{3\varepsilon}$, as $(1-p^{-\varepsilon})^{-1}\le2$ for all but boundedly many primes. So there are $\ll Hq^{4\varepsilon}$
exceptional pairs, and they contribute $\ll HPq^{5\varepsilon}$ to $\mathscr{N}^{\mathrm Q}(m)$. For later use we note
that, for given $h$,
\begin{equation}\label{eq:QRsum}
\sum_{h'}R(h,h')^{1/2}\le\sum_{\substack{d\mid m^\infty\\ d\le H}}d^{1/2}\,(2k)^{\omega(d)}\Bigl(\frac Hd+1\Bigr)\le
2H\prod_{p\mid m}\Bigl(1+\frac{4k}{p^{1/2}}\Bigr)\ll Hq^{\varepsilon},
\end{equation}
the sum being over the $h'\le H$ for which $(h,h')$ is not exceptional; here we used $R^{1/2}\le\sum_{d\mid R}d^{1/2}$.

\emph{Refined classes.} Let $(h,h')$ be a pair that is not exceptional; then $h\ne h'$, and the pairs counted by
$\mathscr{N}^{\mathrm Q}(m)$ with these $h$ and $h'$ are distributed among the refined classes for $(h,h')$. As the sets
$B_p$ form a partition of $a'+p\mathbb{Z}_p$, we have $\sum_{B_p}p^{-l_p}=p^{-1}$, and so
$\sum_{\mathfrak{c}}m_{\mathfrak{c}}^{-1}=\#\mathscr{K}_{h,h'}/m\le(k-1)^{\omega(m)}$. By Lemmas~\ref{lem:Qdisk}(iii)
and~\ref{lem:Qrefine}(i), for every $p\mid m$ the pairs of residue classes modulo $p$ and the sets $B_p$ for them
number at most
\begin{equation}\label{eq:Qnsets}
(k-1)p+20k^2(1+35pL)\le400k^3p,
\end{equation}
so that there are at most $m^{3/2}$ refined classes. Let $\sigma_{\mathfrak{c}}(u)$ be the maximum in
Lemma~\ref{lem:Qeval}; trivially $\sigma_{\mathfrak{c}}(u)\le2U/R_{\mathfrak{c}}(u)+1$. By Lemmas~\ref{lem:Qfourier}
and~\ref{lem:Qeval}, and as $A_{\mathfrak{c}}(u)\le q$ and $P/q=1/Y$, it follows that
\begin{equation}\label{eq:QT}
\mathscr{N}^{\mathrm Q}(m)\ll q^{5\varepsilon}\Bigl(\frac{H^2P^2}q+HP\Bigr)+\frac{\mathscr{T}}{Y^2},\qquad
\mathscr{T}:=\sum_{(h,h')}\sum_{0<|u|\le U}\sum_{\mathfrak{c}}A_{\mathfrak{c}}(u)\,\sigma_{\mathfrak{c}}(u),
\end{equation}
where $(h,h')$ runs over the pairs that are not exceptional, with $h,h'\le H$ coprime to $m$.

\emph{Local bounds.} For $\nu\ge0$ and $0\le\theta\le\frac12$ put $n^\circ(\nu):=k-1-W^\circ(\nu)$, where
$W^\circ(\nu):=\min\{\nu+1,k-1\}$, and
\[
X_\theta(\nu):=\tfrac12n^\circ(\nu)+\theta\,W^\circ(\nu)=\tfrac12(k-1)-(\tfrac12-\theta)\,W^\circ(\nu).
\]
Let $p\mid m$, let $(a,a')$ be a pair of residue classes modulo $p$ for $(h,h')$ as in \S\ref{ss:Qdisks}, let $B$ be one
of the sets of Lemma~\ref{lem:Qrefine} for it, of level $l$, and let $W$, $n$, $j$, $e$ and $f$ be formed with
$\nu=\nu_p$ as in \S\ref{ss:Qcount}. We claim:

\textup{(L1)} $\frac12(k-l+W)\le\frac12(k+\nu+j)+\frac k6$;

\textup{(L2)} $\frac12n+\theta W\le X_\theta(\nu)$ for $0\le\theta\le\frac12$;

\textup{(L3)} if $n\ge1$, then $l<L$ and $n\le n^\circ(\nu)-2(l-1)$.

\noindent If $l=L$, then $\frac12(k-l+W)=k-L\le\frac k2$. Otherwise $e\le l-1$, so that $\frac12(k-l+W)$ is at most the
smaller of $\frac12(k+\nu+j+l-1)$ and $k-l$; for $l\le\frac k3+1$ the first, and for $l>\frac k3+1$ the second, is at most
the right hand side of (L1). As $n=k-l-W$, the left hand side of (L2) is $\frac12(k-l)-(\frac12-\theta)W$, and
$W\ge W^\circ(\nu)-(l-1)$: either $W=\nu+j+e+l\ge\nu+1$, or $W=k-l$ and $W^\circ(\nu)\le k-1$. So the difference of the
two sides of (L2) is at most $-\frac12(l-1)+(\frac12-\theta)(l-1)\le0$. If $n\ge1$, then $l<L$ and $W=\nu+j+e+l$, so
that $n=k-2l-\nu-j-e\le k-2-\nu-2(l-1)$, and $k-2-\nu\ge n\ge1$ gives $n^\circ(\nu)=k-2-\nu$. This proves the claims.

For each of the bounds below we have to sum products $\prod_{p\mid m}p^{X_p}$ over the refined classes $\mathfrak{c}$,
where $X_p$ depends on the pair of residue classes modulo $p$ and on $B_p$. By the Chinese remainder theorem such a sum
is the product over $p\mid m$ of the sums of $p^{X_p}$ over these pairs and sets, and by \eqref{eq:Qnsets} the sum at
$p$ is at most $400k^3p$ times the maximum of $p^{X_p}$; as $(400k^3)^{\omega(m)}\le m^{1/2}$, the sum over
$\mathfrak{c}$ is at most $m^{3/2}$ times $\prod_p\max p^{X_p}$.

\emph{Short dual sums.} If $R_{\mathfrak{c}}(u)>U$, then $\sigma_{\mathfrak{c}}(u)<3$. By (L1), and by
Lemma~\ref{lem:Qdisk}(i), which gives $j\le v_p(R(h,h'))$,
\[
\sum_{\mathfrak{c}}A_{\mathfrak{c}}(u)\le m^{3/2}\prod_{p\mid m}p^{(k+\nu_p)/2+k/6}R(h,h')^{1/2}
=m^{3/2}q^{2/3}\,u_m^{1/2}R(h,h')^{1/2},
\]
where $u_m:=\prod_{p\mid m}p^{\nu_p}$. We have $\sum_{0<|u|\le U}u_m^{1/2}\le2U\sum_{g\mid m^\infty}g^{-1/2}\ll
Uq^{\varepsilon}$, and \eqref{eq:QRsum} gives $\sum_{(h,h')}R(h,h')^{1/2}\ll H^2q^{\varepsilon}$. So the part of
$\mathscr{T}/Y^2$ with $R_{\mathfrak{c}}(u)>U$ is
\[
\ll H^2Y^{-1}q^{2/3+3\varepsilon}m^{3/2}=\frac{H^2P^2}q\,q^{\alpha-1/3+3\varepsilon}m^{3/2}\le\frac{H^2P^2}q\,
q^{3\varepsilon},
\]
because $m^{3/2}\le q^{3/(2k)}\le q^{1/3-\alpha}$ for $k\ge40$ and $\alpha\le\frac{14}{55}$.

From now on $R:=R_{\mathfrak{c}}(u)\le U$, and $N:=3U/R\ge3$; the sets $\mathcal{I}$ in Lemma~\ref{lem:Qeval} have at
most $N$ elements, and $A_{\mathfrak{c}}(u)N=3U\mathfrak{m}_{\mathfrak{c}}(u)^{1/2}$.

\emph{The case $\alpha\le\frac15$.} Here $\sigma(\alpha)=0$. By the trivial bound $\sigma_{\mathfrak{c}}(u)\le N$ and by
(L2) with $\theta=0$, the sum of $A_{\mathfrak{c}}(u)\sigma_{\mathfrak{c}}(u)$ over $\mathfrak{c}$ is at most
$3Um^{3/2}m^{(k-2)/2}=3Uq^{1/2}m^{1/2}$, and so the remaining part of $\mathscr{T}/Y^2$ is
$\ll H^2q^{1/2+2\varepsilon}m^{1/2}$.

\emph{The case $\alpha>\frac15$.} Put $\sigma:=\sigma(\alpha)=(5\alpha-1)/30$ and
\[
\beta_1:=\alpha-2\sigma,\qquad\beta_2:=\alpha-4\sigma,\qquad\beta_3:=\alpha-8\sigma,\qquad j_s:=\lfloor\beta_sk\rfloor,
\qquad J:=j_1+j_2+j_3 .
\]
Then $\beta_3=(8-10\alpha)/30$ is positive and $m^{j_s}\le q^{\beta_s}$. With
$\Sigma:=\beta_1+\beta_2+\beta_3=3\alpha-14\sigma$ we have $q^{\Sigma}m^{-3}\le m^J\le q^\Sigma$, and a short
calculation gives
\begin{equation}\label{eq:Qident}
\tfrac12\bigl(1-\beta_1-\beta_2-\beta_3\bigr)=\alpha-8\sigma .
\end{equation}

Suppose first that $N<2m^{j_1}$, that is, $R>Z:=3U/(2m^{j_1})$. Then
\[
A_{\mathfrak{c}}(u)\,\sigma_{\mathfrak{c}}(u)\le3U\,\mathfrak{m}_{\mathfrak{c}}(u)^{1/2}\Bigl(\frac RZ\Bigr)^{1/2}
=\frac{3U}{Z^{1/2}}\prod_pp^{(n_p+W_p)/2},
\]
and by (L2) with $\theta=\frac12$ the sum over $\mathfrak{c}$ is at most $3UZ^{-1/2}m^{3/2}m^{(k-1)/2}$. Here
\[
U^{3/2}Y^{-2}m^{j_1/2}\le q^{(\beta_1-\alpha)/2+2\varepsilon}=q^{-\sigma+2\varepsilon},
\]
and so this part of $\mathscr{T}/Y^2$ is $\ll H^2q^{1/2-\sigma+3\varepsilon}m$.

Suppose next that $N\ge2m^{j_1}$. We apply Lemma~\ref{lem:Qvdc} to the sums in Lemma~\ref{lem:Qeval}, with $N$, with
$\mathfrak{m}=\mathfrak{m}_{\mathfrak{c}}(u)$ and the numbers $f_p$ of Lemma~\ref{lem:Qeval}, with
$r_s:=\prod_pp^{\iota_{s,p}}$ and $L_s:=\lfloor N/r_s\rfloor$, where the exponents are chosen as follows: if $n_p\ge1$
and $1\le f_p\le J$, then $0\le\iota_{s,p}\le j_s$ and $\iota_{1,p}+\iota_{2,p}+\iota_{3,p}=J-f_p$; otherwise
$\iota_{s,p}:=j_s$. Then $r_s\le m^{j_s}\le N/2$, so that $L_s\ge N/(2r_s)\ge1$ and $r_sL_s\le N$, and
\[
\sigma_{\mathfrak{c}}(u)\ll\sum_{s=1}^3N\Bigl(\frac{2r_s}N\Bigr)^{\theta_s}+\Pi_m^{1/8}N(\mathfrak{m}^\flat)^{-1/16}
+N^{7/8}m_{\mathrm{deg}}^{1/8}(1+\log q)^{1/8}(\mathfrak{m}^\flat)^{1/16},
\]
with $(\theta_1,\theta_2,\theta_3)=(\frac12,\frac14,\frac18)$. We multiply by $A_{\mathfrak{c}}(u)=\mathfrak{m}^{1/2}R$
and sum over $\mathfrak{c}$, $u$ and $(h,h')$.

The term with $\theta_s$ gives $2(3U)^{1-\theta_s}r_s^{\theta_s}\prod_pp^{n_p/2+\theta_sW_p}$. By (L2), and as
$W^\circ\ge1$ and $r_s\le m^{j_s}$, its sum over $\mathfrak{c}$ is at most
\[
2(3U)^{1-\theta_s}m^{\theta_sj_s}m^{3/2}m^{(k-1)/2-(1/2-\theta_s)},
\]
and as $U^{2-\theta_s}Y^{-2}m^{\theta_sj_s}\le q^{\theta_s(\beta_s-\alpha)+2\varepsilon}=q^{-\sigma+2\varepsilon}$, its part
of $\mathscr{T}/Y^2$ is $\ll H^2q^{1/2-\sigma+3\varepsilon}m$.

The second term gives $3U\Pi_m^{1/8}\prod_{p:\,n_p\ge1}p^{X_{4,p}}$, where
\[
X_{4,p}:=\tfrac12n_p-\tfrac1{16}\max\{0,n_p-\iota_p-w_p\}\le\min\bigl\{\tfrac12n_p,\ \tfrac7{16}n_p+
\tfrac1{16}(\iota_p+w_p)\bigr\}.
\]
Put
$X_4(\nu):=\frac7{16}n^\circ(\nu)+\frac1{16}(J+3)$ and $E:=\frac1{16}(k-J-5)-\frac J{37}+1$. Let $p\mid m$ with
$n_p\ge1$. If $f_p=0$, then $\iota_p+w_p=J+3$, and (L3) gives $X_{4,p}\le X_4(\nu_p)$. If $1\le f_p\le J$, then
$\iota_p+w_p=J+5$, and (L3) gives $X_{4,p}\le X_4(\nu_p)+\frac18-\frac78(l_p-1)$. If $f_p>J$, then $l_p>J/37$, as
$f_p<37l_p$, and (L3) gives
\[
X_{4,p}\le\tfrac12n^\circ(\nu_p)-(l_p-1)=X_4(\nu_p)+\tfrac1{16}\bigl(n^\circ(\nu_p)-J-3\bigr)-(l_p-1)<X_4(\nu_p)+E .
\]
If $n_p=0$, the factor is $1\le p^{X_4(\nu_p)}$. Sets with $l_p=1$ and $f_p\ge1$ occur only for special pairs, as
$f_p=0$ for the others; so the sum at $p$ is at most $(k-1)p+20k^2p^{1/8}+700k^2Lp\le400k^3p$ times
$p^{X_4(\nu_p)+\max\{0,E\}}$. Hence the sum over $\mathfrak{c}$ is at most
\[
3U\Pi_m^{1/8}m^{3/2+\max\{0,E\}}\prod_pp^{X_4(\nu_p)}\le3U\Pi_m^{1/8}\,q^{7/16}m^{J/16}m^{\max\{0,E\}}m^{13/16},
\]
as $n^\circ\le k-2$. If $E\le0$, then $q^{7/16}m^{J/16}\le q^{7/16+\Sigma/16}\le q^{1/2-\sigma}$, because
$3\alpha+2\sigma\le1$. If $E>0$, then
\[
q^{7/16}m^{J/16+E}=q^{1/2}m^{11/16-J/37}\le q^{1/2-\Sigma/37}m^{11/16+3/37}\le q^{1/2-\sigma}m,
\]
because $\Sigma\ge37\sigma$, that is $51\sigma\le3\alpha$, for $\frac15<\alpha\le\frac{14}{55}$. So this part of
$\mathscr{T}/Y^2$ is $\ll H^2q^{1/2-\sigma+3\varepsilon}m^2$.

The third term gives $(3U)^{7/8}m_{\mathrm{deg}}^{1/8}(1+\log q)^{1/8}(\mathfrak{m}^\flat)^{1/16}
\prod_pp^{n_p/2+W_p/8}$. Here $m_{\mathrm{deg}}\le m$, and $\mathfrak{m}^\flat\le m^{k-5-J}$, because
$n_p-\iota_p-w_p\le k-2-(J-f_p)-w_p\le k-5-J$ when $1\le f_p\le J$, and $n_p-\iota_p-w_p\le k-5-J$ otherwise. By (L2)
with $\theta=\frac18$ the sum over $\mathfrak{c}$ is at most $(3U)^{7/8}q^{\varepsilon}m^{1/8}m^{(k-5-J)/16}m^{3/2}
m^{(k-1)/2-3/8}$. As $U^{15/8}Y^{-2}=q^{-\alpha/8+2\varepsilon}$ and $m^{-J/16}\le q^{-\Sigma/16}m^{3/16}$, this part of
$\mathscr{T}/Y^2$ is $\ll H^2q^{\kappa+4\varepsilon}m$ with
\[
\kappa:=\tfrac12-\tfrac18\alpha+\tfrac1{16}-\tfrac1{16}\Sigma=\tfrac12-\sigma,
\]
by \eqref{eq:Qident}.

Collecting the bounds, and as $\varepsilon$ is arbitrary, we obtain the proposition.
\end{proof}

At $\alpha=\frac{14}{55}$ one has $\sigma=\frac1{110}$, $(\beta_1,\beta_2,\beta_3)=(\frac{13}{55},\frac{12}{55},
\frac{10}{55})$ and $\sigma(\alpha)=2\alpha-\frac12$; so the third term of Proposition~\ref{prop:Qall} is
$H^2P^2q^{-1}m^2$, and for $\alpha<\frac{14}{55}$ it is smaller than $H^2P^2/q$ by a power of $q$ when $k$ is large.
The exponent $\frac1{30}$ in $\sigma$ is that of the exponent pair $A^3B(0,1)=(\frac1{30},\frac{13}{15})$, and
$\frac{14}{55}=(\frac12-\frac1{30})/(1+\frac{13}{15}-\frac1{30})$. With $A^2B(0,1)=(\frac1{14},\frac{11}{14})$ one
would obtain $\frac14$, that is, the range of Proposition~\ref{prop:Ecount}, and with $A^4B(0,1)$ the number
$\frac{15}{59}<\frac{14}{55}$. The refinements of \S\ref{ss:Qdisks} cost nothing in the first three terms of
Lemma~\ref{lem:Qvdc}, by (L2). In the second term of the completion the primes at which the fifth coefficient is very
degenerate ($f_p>J$) are paid for by the room that this term has for $\alpha<\frac{17}{55}$, and the short dual sums
need $\alpha<\frac13$.

\subsubsection{Proof of Theorem~\ref{thm:Qmain}}\label{ss:Qproof}
(i) Let $0<\varepsilon<\frac1{246}$, and let $k$ be large in terms of $\varepsilon$. Let $\Delta$ be an admissible
exponent for the moment of order $2s$ with $\frac12k\le\Delta\le k$, put $\delta:=\Delta/k$,
$\mathfrak{e}:=\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta)$ and $X:=2\mathfrak{e}=\min\{\frac{55}{41}-2\varepsilon,
2/(2-\delta)\}$. We follow the proof of Theorem~\ref{thm:Estep}, with $M_2:=P^{X/k}$ in place of $P^{2\mathfrak{e}_k/k}$
and with Lemma~\ref{lem:Qsqfree}, for $p_0=(100k)^{10}$, in place of Lemma~\ref{lem:Emod}; its hypotheses hold with
$c_0=1/k$ when $\eta\le1/(5k)$. Let $m$ be one of the moduli in the definition of $\mathscr{N}^\flat$, and
$q:=m^k$. Then $P^X<q\le P^XR^{2k}$, so that $P\le q\le P^{55/41-\varepsilon}$ when $\eta\le\varepsilon/(2k)$, and then
$\alpha=1-\log P/\log q\le\frac{14}{55}-(\frac{41}{55})^2\varepsilon$. If $\alpha>\frac15$, this gives
$\sigma(\alpha)-(2\alpha-\frac12)=(14-55\alpha)/30\ge\varepsilon$; if $\alpha\le\frac15$, then $\sigma(\alpha)=0$ and
$2\alpha-\frac12\le-\frac1{10}$. So, when $k\ge\max\{40,2/\varepsilon\}$,
\[
q^{1/2-\sigma(\alpha)}m^2\le q^{1/2-\sigma(\alpha)+2/k}\le q^{1-2\alpha}=P^2/q ,
\]
and Proposition~\ref{prop:Qall} gives, for every $\varepsilon_1>0$,
\[
\mathscr{N}^{\mathrm Q}(m)\ll q^{\varepsilon_1}\Bigl(\frac{H^2P^2}q+HP\Bigr)\ll P^{2\varepsilon_1}\bigl(H^2P^{2-X}+HP
\bigr).
\] Lemma~\ref{lem:Qsqfree} with $t=s$ therefore gives,
as $M_2^{2s-\lambda}=M_2^{k(1-\delta)}=P^{X(1-\delta)}$,
\[
\mathfrak{I}_s\ll P^{3\varepsilon_1}R^{2s}\,Q^{\lambda}\,P^{X(1-\delta)}\bigl(H^2P^{2-X}+HP+H^2\bigr).
\]
With $H=2P^{\mathfrak{e}\delta}$ we have $H^2P^{2-X+X(1-\delta)}=4P^2$, $HP^{1+X(1-\delta)}=2P^{1+X(1-\delta/2)}\le2P^2$
because $X\le2/(2-\delta)$, and $H^2P^{X(1-\delta)}=4P^X\le4P^2$. So $\mathfrak{I}_s\ll P^{2+3\varepsilon_1}R^{2s}
Q^{\lambda}$, and the remainder of the proof of Theorem~\ref{thm:Estep} applies without change. This proves (i).

(ii) Let $0<\varepsilon<\frac1{246}$ and $k\ge k_0(\varepsilon)$, and put $\mathfrak{a}^*(\delta):=
\mathfrak{a}_\varepsilon^{\mathrm Q}(\delta)$ for $\frac12\le\delta\le1$ and $\mathfrak{a}^*(\delta):=2\delta/(1+\delta)$
for $0<\delta\le\frac12$. As $\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta)(1+\delta)>1$ for $\delta>\frac12$, this is the
maximum of the two functions on $(0,1]$, as in \eqref{eq:Eode}, with $\delta^\circ=\frac12$, and it is continuous and
increasing, with $\mathfrak{a}^*(1)=1$; the derivative of $\mathfrak{a}^{\mathrm Q}_\varepsilon$ is positive, as one
checks on the two pieces of $\mathfrak{e}^{\mathrm Q}_\varepsilon$. The proof of Theorem~\ref{thm:Eexp} applies with
$\mathfrak{a}^*$ in place of $\mathfrak{a}_k^*$ and with (i) in place of Theorem~\ref{thm:Estep}, except that the
number $\frac1{3k}$ there is to be replaced by $2^{1-k}$: the right hand side of \eqref{eq:EclaimB} is at least
$2v-2^{1-k}$, and $\mathfrak{T}(\delta_1^*)\ge2+(1-\mathfrak{e}_\varepsilon^{\mathrm Q}(1))/k\ge2+\frac{27}{82k}\ge
2+2^{1-k}$. So, with $\mathfrak{T}(\delta):=2k\int_\delta^1\mathrm{d}x/\mathfrak{a}^*(x)$ and its inverse function
$\mathfrak{d}^{\mathrm Q}$, the number $k\,\mathfrak{d}^{\mathrm Q}(t)$ is a weight-uniform admissible exponent for the
moment of order $t$, for every $t>0$; and $\mathfrak{T}(\delta)=k(1-\delta-\log\delta-\mathfrak{c}^{\mathrm Q}_\varepsilon)$
for $0<\delta\le\frac12$. As $\mathfrak{a}^*\ge\mathfrak{a}_k^*$, these exponents are at least as good as those of
Theorem~\ref{thm:Eexp}; in particular the number $\tau_k^{\mathrm E}$ remains an exponent of Weyl type below
$\tau(k)$ (Lemma~\ref{lem:Eck}(ii)).

In the third case of \S\ref{ss:Elarge} we now define $\delta(z)$ by $\mathfrak{a}^*(\delta(z))=2z$. Since
$\mathfrak{a}^*(\frac12)=\frac23$, we have $\delta(z)=z/(1-z)$ for $z\le\frac13$, and so \eqref{eq:EPsi} holds for
$0<z\le\frac13$ with $\mathfrak{c}_\varepsilon^{\mathrm Q}$ in place of $\mathfrak{c}_k$. The proof of
Lemma~\ref{lem:Einputs} goes through; the number that has to exceed $2$ there is now
\[
1-\tfrac{43}{157}+\log\tfrac{157}{43}-\mathfrak{c}^{\mathrm Q}_\varepsilon\ge1-\tfrac{43}{157}+\log\tfrac{157}{43}-
\mathfrak{c}^{\mathrm Q}=2.003988\ldots .
\]
In the proof of Theorem~\ref{thm:Elarge}, step~(b) now needs the inequality
$\Psi(\frac{13}{120})-\mathfrak{c}^{\mathrm Q}_\varepsilon>4.09$, which holds because
$\Psi(\frac{13}{120})-\mathfrak{c}^{\mathrm Q}=4.090707\ldots$; in step~(c) we have $2z_c<\frac13$; and in
step~(d) the function $\mathfrak{g}(v)=2\delta(v)/\mathfrak{a}^*(\delta(v))$ equals $1+\delta(v)$ for
$\delta(v)\le\frac12$ and $2/(1+\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta(v))(1-\delta(v)))$ otherwise; this is a
nondecreasing function of $v$, because $\mathfrak{e}_\varepsilon^{\mathrm Q}(\delta)(1-\delta)$ decreases with $\delta$
and $\delta(v)$ increases with $v$. The other steps are unchanged. Hence the first assertion of
Theorem~\ref{thm:Elarge} holds with $\mathfrak{c}^{\mathrm Q}_\varepsilon$ in place of $\mathfrak{c}_k$, for
$k\ge\max\{5000,k_0(\varepsilon)\}$. The proofs of Theorems~\ref{thm:Flimit}, \ref{thm:Hlimit}, \ref{thm:Ilimit},
\ref{thm:Nlimit} and~\ref{thm:Plimit} use $\mathfrak{c}_k$ only through that assertion and through the limit
$\mathfrak{c}_k\to\mathfrak{c}$. So $\limsup G(k)/k\le C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}_\varepsilon$, and the
same holds for $2G^+(k)/k$ along the integers that are not powers of $2$. As $\varepsilon$ is arbitrary and
$\mathfrak{c}^{\mathrm Q}_\varepsilon\to\mathfrak{c}^{\mathrm Q}$, this proves (ii); the numerical values are those of
\S\ref{ss:Qverif}.

\subsection{The program}\label{ss:Limprog}
Parts~20, 22, 23, 28 and~30 of the program of \S\ref{ss:numerics} verify the numerical statements of
\S\S\ref{s:appF}, \ref{s:appH}, \ref{s:appI}, \ref{s:appN} and~\ref{s:appP}; each of them takes less than a minute.
They are run alone by the options \texttt{--appendix-f}, \texttt{--appendix-h}, \texttt{--appendix-i},
\texttt{--appendix-n} and \texttt{--appendix-p}, and the output of each is supplied as a file whose name ends
with the letter of its option. These letters are those of the appendices in an earlier arrangement of this paper
(see the table on page~\pageref{tab:concord}).

\emph{For \S\ref{s:appF}.}\label{ss:Fverif}
Part~20 computes
$\Lambda^\star-\Lambda^{\mathrm F}$ band by band. For $3\le D\le3000$ it forms the linear pieces of $\theta^\star$ on
$(p_{D+1},p_D]$ (Table~\ref{tab:Abands} and \eqref{eq:Atsplarge}) and those of $\theta^{\mathrm F}$ in exact rational
arithmetic, the latter from the upper envelope of the functions $\phi_D^w$ of the $133$ words, and it forms the
integrals of $1/(t\,\theta(t))$ in decimal arithmetic with $60$ digits; the integrals for $\theta^\star$ agree with the
numbers $\Lambda_D^\dagger$ of Part~14 for $D\ge4$, and with the last three terms of \eqref{eq:Astar} for $D=3$. On
each band it checks that $\theta^\star\ge D$ and $\theta_D^w\le D+1$, so that the contribution $\delta_D$ of the band
to $\Lambda^\star-\Lambda^{\mathrm F}$ lies between $0$ and $D^{-2}\log(1+\frac2D)\le2D^{-3}$; the bands with $D>3000$
therefore contribute at most $3000^{-2}$. With the interval for $C_0^\star$ of Part~14 this gives
$6.2187396<C_0^{\mathrm F}<6.2187399$ and $6.2025875<C_0^{\mathrm F}-\mathfrak{c}<6.2025879$. The program also obtains
the entries of Table~\ref{tab:Fbands}; it checks that the $133$ words of $\mathcal{W}$ have $0<\kappa_w<\frac12<
\lambda_w<1$, so that $0<P_w<\frac12$, and that for the words $A$ and $AA$ the functions $\phi_D^w$ are those of
\eqref{eq:Aphi}; and it computes $2\sum_{D\le40}\delta_D$ a second time from the functions $c_D^w$ of
\S\ref{ss:Fresult} and the inverse of $\theta^\star$, as an integral over $U$, with the same result.

\emph{For \S\ref{s:appH}.}\label{ss:Hverif}
Part~22 computes
$\Lambda^{\mathrm F}-\Lambda^{\mathrm H}$ band by band. For $3\le D\le3000$ it forms the linear pieces of
$\theta^{\mathrm F}$ on $(p_{D+1},p_D]$ as Part~20 does, and those of $\theta^{\mathrm H}$ from them and from the lines
$\phi_{D,1}^{\mathrm H}$ and $\phi_{D,2}^{\mathrm H}$, in exact rational arithmetic, and it forms the integrals of
$1/(t\,\theta(t))$ in decimal arithmetic with $60$ digits. On each of these bands it checks that $\theta^\star\ge D$,
that $\theta_{D,\iota}^{\mathrm H}\le D+1$, and that \eqref{eq:Hhalf} holds at the left end point. For every $D\ge3$ one
has $D\le\theta^\star\le\theta^{\mathrm H}\le\max\{\theta^\star,D+1\}$ on the band of $D$, by \S\ref{ss:Fresult} and
the definitions, so that the band contributes at most $D^{-2}\log(1+\frac2D)\le2D^{-3}$ to
$\Lambda^\star-\Lambda^{\mathrm H}$; the bands with $D>3000$ therefore contribute at most $3000^{-2}$. With
the interval for $C_0^\star$ of Part~14 this gives $6.2178783<C_0^{\mathrm H}<6.2178786$ and
$6.2017262<C_0^{\mathrm H}-\mathfrak{c}<6.2017265$. The program also obtains the entries of Table~\ref{tab:Hbands}; it
checks that the exponents $(\frac12,\frac34,\frac14)$ and $(\frac7{10},\frac9{10},\frac1{10})$ of Lemma~\ref{lem:Htwo}
result from one and from two steps of the rule that turns exponents $(\alpha,\beta,\gamma)$ for the sums $S_h$ into
$\frac12(1+\frac\alpha{1+\gamma})$, $\frac12(2+\frac{\beta-1}{1+\gamma})$ and $\frac\gamma{2(1+\gamma)}$, beginning with
$(0,0,1)$, that the numbers $\eta_{D,\iota}^{\mathrm H}$ and the lines $\phi_{D,\iota}^{\mathrm H}$ are the ones that
belong to these exponents, and that the lines which belong to three and to four steps do not change
$\theta^{\mathrm H}$ on the bands $D\le3000$; it verifies the statements of Remark~\ref{rem:Hfurther} on the exponents
and on the Hessian, and finds the further gain $0.00120\ldots$ on the bands $D\le400$ when the lines that belong to the
exponents $(\frac{11}{16},\frac{13}{16},\frac18)$ are admitted (compare \S\ref{s:appI}); and it computes the sum of the contributions of the bands $D\le40$ to
$\Lambda^\star-\Lambda^{\mathrm H}$ a second time from the functions $c_D^w$ and $c_{D,\iota}^{\mathrm H}$ and the
inverse of $\theta^\star$, as an integral over $U$, with the same result.

\emph{For \S\ref{s:appI}.}\label{ss:Iverif}
Part~23 computes $\Lambda^{\mathrm H}-\Lambda^{\mathrm I}$ band by band. For $3\le D\le3000$ it forms the linear pieces of
$\theta^{\mathrm H}$ on $(p_{D+1},p_D]$ as Part~22 does, and those of $\theta_D^{\mathrm I}$ and $\theta^{\mathrm I}$ from
the eight lines of \eqref{eq:Iphi}, in exact rational arithmetic, and it forms the integrals of $1/(t\,\theta(t))$ in
decimal arithmetic with $60$ digits. It checks that $\theta_D^{\mathrm I}\le D+1$ on these bands, and, by comparing
the linear pieces, that $\theta_D^{\mathrm I}\le\theta^{\mathrm H}$ on the whole band for $39\le D\le3000$. For
$D\ge47$ this holds without a computation: on the band of $D$ one has $D/(D+2)\le T\le1$, and there
\[
\theta_D^{\mathrm I}(t)\le\phi_{D,5}^{\mathrm I}(t)\le\theta_{D,1}^{\mathrm H}(t)\le\theta^{\mathrm H}(t),
\]
because the inequalities between $\phi_{D,5}^{\mathrm I}(t)$ and the three terms of $\theta_{D,1}^{\mathrm H}(t)$ read
\[
2D-33\le(5D-39)\,T,\qquad10D-5\le(13D-31)\,T,\qquad25D+5\le(28D-84)\,T,
\]
and for $T=D/(D+2)$ they are equivalent to $3D^2-10D+66\ge0$, to $3D^2-46D+10\ge0$ and to $3D^2-139D-10\ge0$. So
$\theta^{\mathrm I}=\theta^{\mathrm H}$ on the bands $D\ge39$, and $C_0^{\mathrm H}-C_0^{\mathrm I}$ is the sum of the
entries of Table~\ref{tab:Ibands}, which the program obtains. With the interval for $C_0^{\mathrm H}$ of Part~22 this
gives $6.2166943<C_0^{\mathrm I}<6.2166946$ and $6.2005422<C_0^{\mathrm I}-\mathfrak{c}<6.2005426$. The program verifies the
statements of \S\ref{ss:Iresult} on the six terms of \eqref{eq:Ieta}, on the lines $\phi_{D,i}^{\mathrm I}$ and on the
points at which the saving $1/(D(D+1))$ ends; it checks that with the choice of $\mathfrak{B}$ and $\mathfrak{C}$ in
the proof of Corollary~\ref{cor:Ipairs} the exponents of the eight terms of $\mathfrak{E}^2$ are the ones stated
there; and it finds the gain $0.001209\ldots$ on the bands $D\le400$ when the first term of \eqref{eq:Ieta} alone is
used, as Part~22 does. For Lemma~\ref{lem:Ishift} it verifies the identities \eqref{eq:IP2} and those for
$g_0g_3-3g_1g_2$ and $P_2+P_3$ in exact arithmetic, and, for the primes $13\le p\le97$ and the integers $u$ with
$2\le u<\frac12p$, it goes through all directions $(\gamma_1:\gamma_2)$ modulo $p$ and checks, from the coefficients
\eqref{eq:Idir} themselves, that the Hessian is not a unit for $1+\bigl(\frac{2u-1}p\bigr)$ directions, and that in
each of these the series is of fold type. It verifies the statements of Remark~\ref{rem:Ifurther}; and it computes the
sum of the contributions of the bands $D\le40$ to $\Lambda^\star-\Lambda^{\mathrm I}$ a second time from the functions
$c_D^w$, $c_{D,\iota}^{\mathrm H}$ and $c_D^{\mathrm I}$ and the inverse of $\theta^\star$, as an integral over $U$,
with the same result. The local estimates
were also tested outside the program: for $p\in\{13,17\}$, $u\in\{2,5\}$ and the moduli $p^2$, $p^3$ and (for $p=13$)
$p^4$, the complete sums of the phase $(\Phi(x+pc)-\Phi(x))/p$ with $\Phi(x)=x_1^{w-1}x_2^{1-w}$ were computed for the
directions $c$ with a fold and for four other directions; in the latter cases all nonzero sums have the modulus
$p^e$ of Lemma~\ref{lem:Hlocal}, and at the folds the sums satisfy the bounds that Lemma~\ref{lem:Ifold} implies for
their maximum and for their sums over the second frequency.

\emph{For \S\ref{s:appN}.}\label{ss:Nverif}
Part~28 verifies the numbers of \S\ref{s:appN} in exact rational arithmetic, except where stated otherwise. It checks that the numbers
\eqref{eq:NhT} satisfy $s^{\mathrm N}(U)=h/2$, $h=1-\rho/2+T$ and $t_0=\max\{h,l\}$ on $[\frac{31}{17},2]$ and on
$[2,\frac{31}{14}]$, on which they are linear in $U$, and that the least values of $t_0-8T$, $\min\{h,l\}-4T$,
$\rho-t_0$, $U+c-2$, $c$ and $T$ there are $\frac3{17}$, $\frac2{17}$, $\frac{14}{17}$, $\frac7{17}$, $\frac{10}{17}$ and
$\frac1{58}$, which gives \eqref{eq:Nineq}. It verifies the identities for $\tau$ and $\delta$ in the proof of
Proposition~\ref{prop:NS} for random rational numbers, the constants in the proof of Lemma~\ref{lem:Nthree}, and the
identities for $v_1^*$ and $v_2^*$ in the proof of Lemma~\ref{lem:Ndual}. For Lemma~\ref{lem:Ndual} it computes the
transform $\Phi^*$ of $\Phi(x_1,x_2)=cx_1(n_0+P(x_2-y_2))^{k-1}$, which has full bitype $(1,k-1)$, as a power series
up to degree $5$, for $k\in\{5,6,7,11,23\}$ and four choices of $c,y_1,n_0,P,y_2$, and finds that all its coefficients
of degree at most $5$ other than the coefficient of $s$ agree with those of $(1-v_2)A(1+B_1Y_1)^{v_1^*}
(1+B_2^*s)^{v_2^*}$; and for $\Phi(x_1,x_2)=3x_1x_2^{k-1}$, the primes $17$, $19$, $23$ and $29$ and moduli $p^e$ with
$2\le e\le4$, it computes the sums $S(x_1,\lambda)$ in floating point arithmetic for pairs $(x_1,\lambda)$ in $24$
bidisks, and confirms the assertions of the lemma, with $\Phi^*(x_1,\lambda)$ obtained from the stationary point. It
goes through the ten pieces of $[\frac{31}{17},\frac{31}{14}]$ on which $s^{\mathrm N}-\varsigma^\star$ is linear and
confirms the statements of \S\ref{ss:Nresult} on the points $\frac{102}{55}$ and $\frac{102}{47}$, and it checks that
$\psi^{\mathrm N}>\theta^\star$ on $(\frac7{47},\frac15)$, where $\theta^\star$ has seven linear pieces. Finally it
computes $2(\Lambda^{\mathrm I}-\Lambda^{\mathrm N})=2\int_{7/47}^{1/5}(1/\theta^\star(t)-1/\psi^{\mathrm N}(t))\,
\mathrm{d}t/t$ as a sum of logarithms, in decimal arithmetic with $60$ digits, and a second time as the integral of
$2\log(s^{\mathrm N}(U)/\varsigma^\star(U))/U^2$ over $(\frac{102}{55},\frac{102}{47})$, by Simpson's rule in double
precision, with the same result $0.000859640\ldots$. With the interval for $C_0^{\mathrm I}$ of Part~23 this gives
$6.2158346<C_0^{\mathrm N}<6.2158350$ and $6.1996825<C_0^{\mathrm N}-\mathfrak{c}<6.1996830$.

\emph{For \S\ref{s:appP}.}\label{ss:Pverif}
Part~30 verifies the numbers of \S\ref{s:appP}, in exact rational arithmetic except where stated
otherwise. It checks that the numbers \eqref{eq:PhT}
satisfy $s^{\mathrm P}(U)=h/2$, $h=1-\rho/2+T$, $t_0=\max\{h,l\}$ and $m_0=\min\{h,l\}$ on the four intervals of
\eqref{eq:Pc}, on which they are linear in $U$, that $c^{\mathrm P}$ is continuous, that $18T=\frac32(h+l)+2t_0-\rho$ on
the two middle intervals and $8T=m_0$ on the outer ones, and that the inequalities \eqref{eq:Pineq} hold, with the least
values $0$, $0$, $\frac7{100}$, $\frac1{10}$, $\frac{12}{23}$, $\frac{16}{49}$, $\frac{83}{100}$, $\frac{21}{50}$,
$\frac1{46}$ and $\frac{59}{100}$ of the differences that occur there. It verifies the identities and inequalities for
$\tau$ and $\delta$ in the proof of Proposition~\ref{prop:PS} for random rational numbers, the constants in the proof of
Lemma~\ref{lem:Ptwo}, and that the numerators and denominators of $w$, $w-1$, $w+1$ and $w+2$ for the two numbers $w$
of Remark~\ref{rem:Pfurther} are nonzero integers of modulus less than $3k$ for $5\le k\le20000$. For
Lemma~\ref{lem:Pshift} it verifies the formulas for $g_{20}$, $g_{02}$ and $g_{11}$ and the identities for
$\mathfrak{h}(\mathcal{G})$, $w(w-1)Q_w$ and $2c_{\mathcal{G}}(\kappa)$, and the values $Q_w(w+1,w-2)$, $Q_w(w+3,w)$ and
$Q_w(-b_w,a_w)$, at $686$ points $(w,\gamma)$, more than the degrees of these polynomials require; it computes the
resultant of $a_w$ and $b_w$ as a determinant of a Sylvester matrix; and for the primes $13\le p\le37$, for every
residue $w$ modulo $p$ for which $w$, $w-1$, $w+1$ and $w+2$ are units, and for every direction $\gamma$ modulo $p$, it
checks directly that $\mathfrak{h}(\mathcal{G})$ is a unit exactly when $Q_w(\gamma)$ is, and that otherwise
$\mathcal{G}$ is of fold type. It goes through the pieces of $[\frac{183}{100},\frac{221}{100}]$ on which
$s^{\mathrm P}-\varsigma^\star$ is linear and confirms the statements of \S\ref{ss:Presult} on the points
$\frac{152}{83}$ and $\frac{940}{427}$ and on $s^{\mathrm N}$, and it checks that $\psi^{\mathrm P}>\theta^\star$ on
$(\frac{62}{427},\frac{17}{83})$, where $\theta^\star$ has eight linear pieces. Finally it computes
$2(\Lambda^{\mathrm I}-\Lambda^{\mathrm P})=2\int_{62/427}^{17/83}(1/\theta^\star(t)-1/\psi^{\mathrm P}(t))\,
\mathrm{d}t/t$ as a sum of logarithms, in decimal arithmetic with $60$ digits, and a second time as the integral of
$2\log(s^{\mathrm P}(U)/\varsigma^\star(U))/U^2$ over $(\frac{152}{83},\frac{940}{427})$, by Simpson's rule in double
precision, with the same result $0.002013406\ldots$; and it computes $2(\Lambda^{\mathrm N}-\Lambda^{\mathrm P})=
0.001153765\ldots$ and the part $0.001146497\ldots$ of Remark~\ref{rem:Pfurther}. With the interval for $C_0^{\mathrm I}$ of
Part~23 this gives the intervals of Theorem~\ref{thm:Plimit}.

\emph{For \S\ref{s:appQ}.}\label{ss:Qverif}
The script \texttt{verify\_appendix\_q.py}, supplied with this paper and separate from the program
\texttt{verify\_explicit\_waring.py}, evaluates $\mathfrak{c}^{\mathrm Q}$ from the closed form in \S\ref{ss:Qresult} and a
second time by numerical integration, in decimal arithmetic with $50$ digits; with the interval for $C_0^{\mathrm P}$
of Theorem~\ref{thm:Plimit} this gives $6.1975090<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}<6.1975095$. It also
evaluates the numbers $2.003988\ldots$ and $4.090707\ldots$ of \S\ref{ss:Qproof}. In exact rational arithmetic it
checks the identity \eqref{eq:Qident}, the identities $\theta_s(\beta_s-\alpha)=-\sigma$ and $\kappa=\frac12-\sigma$
of the proof of Proposition~\ref{prop:Qall}, the inequalities $3\alpha+2\sigma(\alpha)\le1$, $51\sigma(\alpha)\le3\alpha$
and $\alpha<\frac13-\frac3{80}$ for $\frac15\le\alpha\le\frac{14}{55}$ (at the end points, as both sides are linear,
and at random points), the values at $\alpha=\frac{14}{55}$ quoted after that proposition, and the numbers $\frac14$,
$\frac{14}{55}$ and $\frac{15}{59}$ obtained from the exponent pairs $A^nB(0,1)$ for $n=2,3,4$. Finally it checks, with
exact series arithmetic, the formulas for $E_2$ and $E_5$ in Lemma~\ref{lem:Qgauss}(iii) for random coefficients, and,
for $9\le k\le40$, the formulas for $\psi$ and $\mathrm{d}\psi/\mathrm{d}\rho$ in the proof of Lemma~\ref{lem:Qdeform}
and the fact that the greatest common divisor of $\mathscr{Q}$ and $\mathscr{Q}'$ over $\mathbb{Q}$ is $(\rho-1)^2$, and,
for $40\le k\le1000$, the counts \eqref{eq:Qnsets} and $(k-1)(18k-43)+26k\le20k^2$.

\clearpage

\subsection{A uniform bound}\label{ss:Duniform}
The theorems of this appendix concern the limit $k\to\infty$. In this subsection the steps of
\S\S\ref{s:appF}--\ref{s:appP} and of \S\ref{s:appQ} are made explicit for $k\ge5000$. Together with
Theorem~\ref{thm:Eall}(i) for smaller $k$, this gives a bound for $G(k)/k$ that holds for every $k$, just above the
limit constant $C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}=6.19750\ldots$ of Theorem~\ref{thm:Qmain}.

\begin{theorem}\label{thm:Duniform}
For every natural number $k$ one has $G(k)<6.1976\,k$.
\end{theorem}

\begin{proof}
For $k\le5$ one has $G(k)\le6k$, by \eqref{eq:BW}. For $6\le k\le5000$, Theorem~\ref{thm:Eall}(i) and
Lemma~\ref{lem:Eck} give $G(k)/k<C_0^\star-\mathfrak{c}+\frac1{12k}-0.52/\sqrt k$; the right hand side increases
with $k$, and at $k=5000$ it is smaller than $6.1962$. Let now $k\ge5000$.

\emph{The step of \S\ref{s:appQ}.} The proof of Theorem~\ref{thm:Qmain}(i) uses the size of $k$ only through the
condition $k\ge\max\{40,2/\varepsilon\}$ and through the hypotheses $k\ge9$ and $k\ge40$ of
\S\S\ref{ss:Qgeom}--\ref{ss:Qcount}. So part~(i) holds with $k_0(\varepsilon)=\max\{40,\lceil2/\varepsilon\rceil\}$, and
by the proof of part~(ii) the first assertion of Theorem~\ref{thm:Elarge} holds with $\mathfrak{c}^{\mathrm
Q}_\varepsilon$ in place of $\mathfrak{c}_k$ whenever $0<\varepsilon<\frac1{246}$ and $k\ge\max\{5000,2/\varepsilon\}$.

\emph{The steps of \S\S\ref{s:appF}--\ref{s:appP}.} Let $D_1\ge3$ be an integer with $D_{\mathrm Q}(k)>D_1+1$ and
$\Theta\ge D_1+2$, where $\Theta$ is as in Lemma~\ref{lem:Alarge}; then $D_\star>D_1$, and so
$2\tau_k^{\mathrm E}<p_{D_\star}\le p_{D_1+1}$. The proof in \S\ref{ss:Dlimit}, with X${}={}$P and with the form of
Theorem~\ref{thm:Elarge} just described, gives
\[
G(k)<(C_0^\star-\mathfrak{c}^{\mathrm Q}_\varepsilon)\,k-c_\star^{\mathrm E}\sqrt k+\tfrac73\log k+12-2k\,\Delta_k ,
\]
with $\Delta_k$ as there. That argument uses only that $\tilde\theta_k\le\hat\theta_k\le\theta_k^{\mathrm P}$ on
$\mathcal{R}_{\mathrm P}$ and that $\hat\theta_k\le\Theta$ there; so $\hat\theta_k$ may be any function with these
properties.

Fix $K\ge5000$ and $D_1$ as above for $k=K$; as $D_{\mathrm Q}(k)$ and $\Theta$ do not decrease with $k$, the
conditions on $D_1$ then hold for every $k\ge K$. For $t$ in a band $(p_{D+1},p_D]$ with $3\le D\le D_1$ let
$\theta_K(t)$ be the largest number $\theta$ (or $0$, if there is none) for which, with $\vartheta:=\theta/K$, one
of the chains
$(1,R_3(t)],\mathcal{T}_4,\dots,\mathcal{T}_D,\mathcal{Q}$ (for $D=3$, the chain
$(1,R_2(t)],\mathcal{T}_3,\mathcal{Q}$),
where $\mathcal{Q}$ is one of the sets $\mathcal{Q}_D^w$ with a word $w\in\mathcal{W}$ that begins with $A$,
$\mathcal{Q}_{D,1}^{\mathrm H}$, $\mathcal{Q}_{D,2}^{\mathrm H}$ and $\mathcal{Q}_D^{\mathrm I}$ of
Lemma~\ref{lem:Dsaving}(ii), satisfies the conditions of Lemma~\ref{lem:Achain}(iii), and the conditions attached to
these sets, with $(D+3)\vartheta\le\frac14$ and with $\theta$ at most the right end point of $\mathcal{Q}$. For
$\frac{79}{550}<t<\frac{41}{200}$ let $\theta_K(t)$ be the largest number $\theta$ with
$\theta\le\psi^{\mathrm P}(t+2\theta/K)$ and $t+2\theta/K\le\frac{41}{200}$, if there is one, that is, the right end
point of $\mathcal{V}^{\mathrm P}$ for the chain $(1,R_0(t)],\mathcal{P}_{w_0,2},\mathcal{V}^{\mathrm P}$ of the proof
of Lemma~\ref{lem:Dband}(ii), and $\theta_K(t):=0$ otherwise. Every condition and every end point in these chains is
affine in $\vartheta$, the conditions become weaker and the right end points larger as $\vartheta$ decreases, and the
conditions of that chain on $(\frac{79}{550},\frac{41}{200})$ hold for every $k\ge K$. So, for $k\ge K$, the same
chains with $\vartheta=\theta/k\le\theta/K$ show that $\theta_k^{\mathrm P}\ge\theta_K$, by
Lemma~\ref{lem:Dsaving}(ii) and Lemma~\ref{lem:Achain}(iii). Moreover $\theta_K\le D+1<\Theta$ on the band of $D$,
and $\theta_K<3<\Theta$ on $(\frac{79}{550},\frac{41}{200})$. Hence $\hat\theta_k:=\max\{\tilde\theta_k,\theta_K\}$
is admissible above, and as $\tilde\theta_k\le\theta^\star$ and $x\mapsto\max\{0,1/x-1/y\}$ decreases,
\[
\Delta_k\ge\Delta^{(K)}:=\int_{\mathcal{R}_{\mathrm P}}\Bigl(\frac1{\theta^\star(t)}-
\frac1{\max\{\theta^\star(t),\theta_K(t)\}}\Bigr)\frac{\mathrm{d}t}t\qquad(k\ge K).
\]
Take $\varepsilon:=2/K$. As $c_\star^{\mathrm E}>1.0186$, and as the function $(1.0186\sqrt k-\frac73\log
k-12)/k$ is positive and decreasing for $k\ge5000$, it follows that, for $K\le k<K'$,
\[
\frac{G(k)}k<C_0^\star-\mathfrak{c}^{\mathrm Q}_{2/K}-2\Delta^{(K)}-\frac{1.0186\sqrt{K'}-\frac73\log K'-12}{K'},
\]
and $G(k)/k<C_0^\star-\mathfrak{c}^{\mathrm Q}_{2/K}-2\Delta^{(K)}$ for every $k\ge K$.

\emph{The computation.} The script \texttt{uniform\_bound.py}, which is supplied with the program and imports it,
forms the linear pieces of $\theta_K$ in exact rational arithmetic, band by band, as Parts~20, 22 and~23 form those of
$\theta^{\mathrm F}$, $\theta^{\mathrm H}$ and $\theta^{\mathrm I}$, and the integrals in closed form with $60$
digits, rounded down; it computes $\mathfrak{c}^{\mathrm Q}_\varepsilon$ in closed form, rounded down. For the
following numbers $K$, with $D_1$ the smaller of $400$ and $D_{\mathrm Q}(K)-2$, it obtains the stated values, with
the bound of the last display on the range in the fifth column, $K'$ being the next number $K$.
\begin{center}
\small
\begin{tabular}{@{}rrllrl@{}}
\toprule
$K$ & $D_1$ & $2\Delta^{(K)}$ & $\mathfrak{c}^{\mathrm Q}_{2/K}$ & range of $k$ & bound for $G(k)/k$\\
\midrule
$5\,000$ & $31$ & $0.00181666$ & $0.0170733493$ & $[5\,000,10\,000)$ & $6.1939006$\\
$10\,000$ & $46$ & $0.00305095$ & $0.0171226181$ & $[10\,000,20\,000)$ & $6.1940068$\\
$20\,000$ & $66$ & $0.00387595$ & $0.0171472141$ & $[20\,000,40\,000)$ & $6.1944295$\\
$40\,000$ & $96$ & $0.00435612$ & $0.0171595024$ & $[40\,000,80\,000)$ & $6.1949899$\\
$80\,000$ & $137$ & $0.00462614$ & $0.0171656442$ & $[80\,000,160\,000)$ & $6.1955390$\\
$160\,000$ & $196$ & $0.00477486$ & $0.0171687145$ & $[160\,000,320\,000)$ & $6.1960132$\\
$320\,000$ & $279$ & $0.00485540$ & $0.0171702495$ & $[320\,000,640\,000)$ & $6.1963961$\\
$640\,000$ & $396$ & $0.00489844$ & $0.0171710170$ & $[640\,000,1\,280\,000)$ & $6.1966927$\\
$1\,280\,000$ & $400$ & $0.00492123$ & $0.0171714007$ & $[1\,280\,000,2\,560\,000)$ & $6.1969164$\\
$2\,560\,000$ & $400$ & $0.00493321$ & $0.0171715926$ & $[2\,560\,000,\infty)$ & $6.1975227$\\
\bottomrule
\end{tabular}
\end{center}
The largest of these numbers is smaller than $6.197523$, and the bound for $k\le5000$ is smaller still. This
proves the theorem. As checks, without losses (that is, for $K=\infty$) the script reproduces the functions
$\theta^{\mathrm F}$, $\theta^{\mathrm H}$ and $\theta^{\mathrm I}$ of Parts~20, 22 and~23 exactly on the bands
$3\le D\le60$, the entries of Tables~\ref{tab:Fbands}--\ref{tab:Ibands} for $D\le10$, and the intervals for
$C_0^{\mathrm F}$, $C_0^{\mathrm H}$, $C_0^{\mathrm I}$ and $C_0^{\mathrm P}$ of \S\ref{ss:Limprog}; and for every $K$
of the table a separate evaluation in floating point arithmetic, with $\theta_K$ computed pointwise and the integral by
the midpoint rule, agrees with $\Delta^{(K)}$ to within $10^{-8}$.
\end{proof}

The losses are those of the chains for finite $k$: for $K=5000$ the number $2\Delta^{(K)}$ is about $37$ per cent of its
limit $2(\Lambda^\star-\Lambda^{\mathrm P})=0.004946\ldots$, for $K=40\,000$ about $88$ per cent, and for
$K=2\,560\,000$
more than $99.7$ per cent. The term $-c_\star^{\mathrm E}\sqrt k$ compensates for them when $k$ is of moderate size.

\subsection{Small fractional parts}\label{ss:Dfrac}
The differencing step of Appendix~\ref{s:appE} lowers the exponents of the moments of order about $2k$, the more so in
the form of Theorem~\ref{thm:Qmain}(i), and so it enlarges the exponent of Weyl type (\S\ref{ss:Bmeaning}(h)). The
unlocalised bound of \cite{Woo1993} for small fractional parts of $\alpha n^k$ rests on this exponent alone
(Remark~\ref{rem:fracsources}), and so it improves; together with the steps of \S\S\ref{s:appF}--\ref{s:appP}, which
lower the number of variables, the localised bound of Theorem~\ref{thm:Eall}(iii) improves as well. Let
$\delta^{\mathrm Q}$ be the solution in $(0,\frac12)$ of
\[
\frac1\delta+\log\delta-\delta=2-\mathfrak{c}^{\mathrm Q},
\]
which is unique, as the left hand side decreases, and put
\[
\kappa^{\mathrm Q}:=\frac{(1+\delta^{\mathrm Q})^2(1-2\delta^{\mathrm Q})}{(\delta^{\mathrm Q})^2},\qquad
v^{\mathrm Q}:=\frac{(1-2\delta^{\mathrm Q})(1+\delta^{\mathrm Q})}{\delta^{\mathrm Q}} ;
\]
thus $\delta^{\mathrm Q}=0.283546\ldots$, $\kappa^{\mathrm Q}=8.870890\ldots$ and $v^{\mathrm Q}=1.959658\ldots$.
With $\mathfrak{d}^{\mathrm Q}$ and $t^{\mathrm Q}$ as in \S\ref{ss:Bdef}, the number $\kappa^{\mathrm Q}$ is the
least value of $v^2/(1-2\mathfrak{d}^{\mathrm Q}(vk))$ for $v>t^{\mathrm Q}$, and it is attained at
$v=v^{\mathrm Q}$. Indeed, for these $v$ the number $\delta:=\mathfrak{d}^{\mathrm Q}(vk)$ lies in $(0,\frac12)$ and
$v=1-\mathfrak{c}^{\mathrm Q}-\delta-\log\delta$; as a function of $\delta$, the number $v^2/(1-2\delta)$ tends to
infinity at both ends of $(0,\frac12)$, and its derivative is
$2v\bigl(v-(1+1/\delta)(1-2\delta)\bigr)/(1-2\delta)^2$, which vanishes only where $v=1/\delta-1-2\delta$, that is,
at $\delta=\delta^{\mathrm Q}$. For $v\le t^{\mathrm Q}$ one has $\mathfrak{d}^{\mathrm Q}(vk)\ge\frac12$. So, over
real $v=2w/k>0$, the largest value of the term of the number $\tau(k)$ of \textup{(B1)} that the exponents
$k\,\mathfrak{d}^{\mathrm Q}$ give is $1/(\kappa^{\mathrm Q}k)$ (\S\ref{ss:Bmeaning}(h)).

\begin{theorem}\label{thm:Dfrac}
Let $\alpha$ be a real number.

\textup{(i)} Let $k\ge6$. Then there are infinitely many natural numbers $n$ with
\[
\|\alpha n^k\|<n^{-1/(\kappa_k^{\mathrm E}k+2/k)},
\]
where $\kappa_k^{\mathrm E}$ is the number of \S\ref{ss:Eexp}, so that $1/(\kappa_k^{\mathrm E}k)=\tau_k^{\mathrm E}$ is
the exponent of Weyl type of Appendix~\ref{s:appE}. Here $\kappa_k^{\mathrm E}=8.8803$ for $k>5000$, and for
$6\le k\le5000$ the number $\kappa_k^{\mathrm E}$ is the decimal with seven places that Part~17 of the program computes,
with $8.8801241\le\kappa_k^{\mathrm E}\le8.9449550$; for instance, $\kappa_k^{\mathrm E}=8.8874587$ for every even
$k\le26$, $\kappa_{25}^{\mathrm E}=8.9058719$, $\kappa_{37}^{\mathrm E}=8.8951080$ and
$\kappa_{5000}^{\mathrm E}=8.8801241$. If $6\le k\le23$, this holds with
$T_k$ in place of $\kappa_k^{\mathrm E}k$, where $T_6,T_7,\dots,T_{23}$ are the numbers
\begin{gather*}
39.21,\quad48.37,\quad57.90,\quad67.51,\quad76.70,\quad86.40,\quad95.38,\quad104.65,\quad114.19,\\
123.40,\quad132.60,\quad140.96,\quad149.50,\quad160.07,\quad169.18,\quad176.73,\quad185.18,\quad194.56,
\end{gather*}
which come from tables of permissible exponents and are smaller than $\kappa_k^{\mathrm E}k$. If $k\ge5000$, the
assertion holds with $8.8718\,k$ in place of
$\kappa_k^{\mathrm E}k+2/k$, and for every $\eta>0$ there is a number $k_1(\eta)$ such that for every $k\ge
k_1(\eta)$ it holds with $(\kappa^{\mathrm Q}+\eta)\,k$ in place of $\kappa_k^{\mathrm E}k+2/k$.

\textup{(ii)} Let $k\ge37$. Then, whenever $N$ is sufficiently large in terms of $k$, one has
\[
\min_{1\le n\le N}\|\alpha n^k\|<N^{-1/(10.6330\,k)} .
\]
For every $\eta>0$ there is a number $k_1(\eta)$ such that for every $k\ge k_1(\eta)$ this holds with
$(C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+\frac12\kappa^{\mathrm Q}+\eta)\,k$ in place of $10.6330\,k$. Here
$10.6329543<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}+\frac12\kappa^{\mathrm Q}<10.6329549$.
\end{theorem}

\begin{proof}
\emph{Exponents of Weyl type.} Let $k\ge2$, let $\tau(k)$ be the number of \textup{(B1)} formed with some admissible
exponents, and let $\kappa_0>0$ be a number with $1/(\kappa_0k)<\tau(k)$. Then Lemma~\ref{lem:height} holds with
$\tau:=1/(\kappa_0k)$ in place of $\tau_k$, since its proof uses only \cite[Lemma~3.3]{BW2024c}; that lemma holds for
every $k\ge2$, and it permits the exponent $2\tau/k$, as $2\tau/k<2\tau(k)/k$. We use the following such numbers.

(a) Let $k\ge6$, and let $w$ be the number that defines $\kappa_k^{\mathrm E}$ in \S\ref{ss:Eexp}. By
Lemma~\ref{lem:Eck}(ii), the number $\tau(k)$ formed with the exponents of Theorem~\ref{thm:Eexp} is at least
$1/(\kappa_k(w)k)$, and $\kappa_k(w)<\kappa_k^{\mathrm E}-10^{-8}$: for $k\le5000$ the number $\kappa_k^{\mathrm E}$
exceeds an upper bound for $\kappa_k(w)$ by at least $10^{-7}$, and for $k>5000$ one has $\kappa_k(w)<8.8802843$ by
the proof of Lemma~\ref{lem:Eck}(ii). So we may take $\kappa_0:=\kappa_k^{\mathrm E}-10^{-8}$.

(a$'$) Let $6\le k\le23$, and put $u:=k-1$. The number $T_k$ of the theorem is the number $T_k$ of
Remark~\ref{rem:Asmallk} for $k=6$, of Proposition~\ref{prop:C7} for $k=7$, of Lemma~\ref{lem:Ttable} for $k=8$, of
Lemma~\ref{lem:Mten} for $k=10$, of Lemma~\ref{lem:Otable} for $k=12$, of Proposition~\ref{prop:C13} for $k=13$, of
Table~\ref{tab:Eres} for $k=17$, $18$, $21$, $22$ and~$23$, and of \S\ref{ss:Apot} for the other $k$. In each case it
is a rounded-up value of $4u^2/(k-2\Delta_u)$, where $\Delta_u$ is formed as in \S\ref{ss:Apot} from a table of
permissible exponents, and the script \texttt{uniform\_bound.py} checks that $4u^2/(k-2\Delta_u)<T_k$. As
$(k-2\Delta_u)/(4u^2)$ is the term with $w=u$ of the number $\tau(k)$ formed with the exponents of that table, we may
take for $\kappa_0$ any number that is slightly smaller than $T_k/k$.

(b) Let $k\ge5000$, let $0<\varepsilon<\frac1{246}$ with $k\ge2/\varepsilon$, let $\frac32\le v_0\le2$, and let $w$
be the natural number nearest to $\frac12v_0k$. Then Theorem~\ref{thm:Qmain}(i) holds for $k$ (\S\ref{ss:Duniform}),
and by the proof of Theorem~\ref{thm:Qmain}(ii) the number $k\,\mathfrak{d}_\varepsilon^{\mathrm Q}(t)$ is a
weight-uniform admissible exponent for the moment of order $t$, for every $t>0$; here
$\mathfrak{d}_\varepsilon^{\mathrm Q}$ is formed like $\mathfrak{d}^{\mathrm Q}$ (\S\ref{ss:Bdef}) with
$\mathfrak{a}_\varepsilon^{\mathrm Q}$ in place of $\mathfrak{a}_0^{\mathrm Q}$, and
$\mathfrak{d}_\varepsilon^{\mathrm Q}(t)=\mathfrak{d}(t+\mathfrak{c}^{\mathrm Q}_\varepsilon k)$ for
$t\ge(\frac12+\log2-\mathfrak{c}^{\mathrm Q}_\varepsilon)k$. As $2w\ge(v_0-\frac1k)k>(\frac12+\log2)k$, the term with
$w$ of the number $\tau(k)$ formed with these exponents is $1/(\kappa_{k,\varepsilon}^{\mathrm Q}(w)\,k)$, where
\[
\kappa_{k,\varepsilon}^{\mathrm Q}(w):=\frac{4w^2}{k^2\bigl(1-2\,\mathfrak{d}(2w+\mathfrak{c}^{\mathrm Q}_\varepsilon k)
\bigr)} ,
\]
and $k\,\mathfrak{d}_\varepsilon^{\mathrm Q}(2w)\ge k\,\mathfrak{d}(2.03\,k)>2$, as
$2w+\mathfrak{c}^{\mathrm Q}_\varepsilon k<2.03\,k$. So we may take $\kappa_0:=\kappa$ for every
$\kappa>\kappa_{k,\varepsilon}^{\mathrm Q}(w)$. If, moreover, $\kappa<9$, then the argument at the beginning of the
proof of Theorem~\ref{thm:Eall}(iii), with $\mathfrak{d}_\varepsilon^{\mathrm Q}$ in place of
$\mathfrak{d}_{\mathrm E}$, shows that Lemma~\ref{lem:BWthm} holds with $\tau:=1/(\kappa k)$ in place of $\tau_k$:
the number $\Delta_{2w}:=\frac12(k-4w^2\tau)$ is at least $k\,\mathfrak{d}_\varepsilon^{\mathrm Q}(2w)$.

(c) For each number $K$ of the table in \S\ref{ss:Duniform} the script \texttt{uniform\_bound.py} computes, in
decimal arithmetic with $60$ digits, a number $v_0\in[\frac32,2]$ near the point at which
$v^2/(1-2\mathfrak{d}((v+\mathfrak{c}^{\mathrm Q}_{2/K})k))$ is least, and a number $\kappa_K<9$ with
$\kappa_K>\kappa_{k,2/K}^{\mathrm Q}(w)$ for every $k\ge K$, as in the proof of Lemma~\ref{lem:Eck}(ii): as
$|w/k-\frac12v_0|\le\frac1{2K}$, it divides $[\frac12v_0-\frac1{2K},\frac12v_0+\frac1{2K}]$ into $400$ intervals
$[a,b]$; if $a\le w/k\le b$, then $\kappa_{k,2/K}^{\mathrm Q}(w)<4b^2/(1-2d_a)$, where $d_a$ is an upper bound for
the solution of $d+\log d=1-2a-\mathfrak{c}^{\mathrm Q}_{2/K}$, formed with a lower bound for
$\mathfrak{c}^{\mathrm Q}_{2/K}$; and the script rounds the largest of these numbers up. The values of $\kappa_K$ are
in the table below.

(d) Let $v_0:=v^{\mathrm Q}$. As $k\to\infty$, the number $\kappa_{k,\varepsilon}^{\mathrm Q}(w)$ tends to
$(v^{\mathrm Q})^2/(1-2\delta)$, where $\delta+\log\delta=1-v^{\mathrm Q}-\mathfrak{c}^{\mathrm Q}_\varepsilon$, and as
$\varepsilon\to0$ this tends to $(v^{\mathrm Q})^2/(1-2\delta^{\mathrm Q})=\kappa^{\mathrm Q}$, because
$\mathfrak{c}^{\mathrm Q}_\varepsilon\to\mathfrak{c}^{\mathrm Q}$.

(i) If $\alpha$ is rational, then $\|\alpha n^k\|=0$ for every multiple $n$ of its denominator; so let $\alpha$ be
irrational. Let $\kappa_0$ be as above, put $\tau:=1/(\kappa_0k)$ and $\tau':=\tau/(1+2\tau/k)$, so that
$1/\tau'=\kappa_0k+2/k$, let $\kappa>0$ be a number with $\kappa k>\kappa_0k+2/k$, and put
$\nu:=\frac12(\tau'-1/(\kappa k))>0$. We make the argument of Remark~\ref{rem:fracsources} explicit. Let $a/q$ be a
convergent to the continued fraction of $\alpha$ with $q$ large, and let $q^-$ be the denominator of the preceding
convergent; then $\|m\alpha\|\ge\|q^-\alpha\|>1/(q^-+q)\ge1/(2q)$ for $0<m<q$. Put $P:=q^{2/k}$, $H:=\lfloor
P^{\tau'-\nu}\rfloor$ and $Q:=q/(H+1)$, so that $H\ge1$ and $1\le Q\le P^{k/2}$. If $1\le h\le H$ and $h\alpha$ lay
in $\mathfrak{M}(Q;P)$ modulo $1$, there would be a natural number $r\le Q$ and an integer $b$ with $|rh\alpha-b|\le
QP^{-k}=1/((H+1)q)\le1/(2q)$; as $0<rh\le QH<q$, this is impossible. So $h\alpha$ lies in $\mathfrak{m}(Q)$ modulo
$1$, and Lemma~\ref{lem:height}, with $\tau$ in place of $\tau_k$ and with $\eta$ sufficiently small, gives
$f(h\alpha)\ll PQ^{-2\tau/k}=P^{1-\tau}(H+1)^{2\tau/k}$ for $1\le h\le H$. As
$(\tau'-\nu)(1+2\tau/k)=\tau-\nu(1+2\tau/k)$, it follows that
\[
\sum_{h=1}^H|f(h\alpha)|\ll H^{1+2\tau/k}P^{1-\tau}\le P^{1-\nu(1+2\tau/k)} .
\]
As in the proof of Lemma~\ref{lem:BWthm}(ii), \cite[Theorem~2.2]{Bak1986} and $\#\mathcal{A}(P,R)\gg P$ now give, when
$q$ is large, a number $n\in\mathcal{A}(P,R)$ with $\|\alpha n^k\|<H^{-1}$. Then $n\le P$, and since
$\tau'-\nu=1/(\kappa k)+\nu$, we have $\|\alpha n^k\|<2P^{\nu-\tau'}<P^{-1/(\kappa k)}\le n^{-1/(\kappa k)}$ when $q$ is
large. These numbers $n$ satisfy $\|\alpha n^k\|\to0$ as $q\to\infty$, while $\|\alpha n^k\|>0$ for every $n$; so
infinitely many of them are distinct.

It remains to choose $\kappa_0$ and $\kappa$. For the first assertion of~(i) we take
$\kappa_0:=\kappa_k^{\mathrm E}-10^{-8}$, by~(a), and $\kappa:=\kappa_k^{\mathrm E}+2/k^2$. For the second, we take
$\kappa_0$ slightly smaller than $T_k/k$, by~(a$'$), and $\kappa:=(T_k+2/k)/k$. For the third, let $K$
be the number of the table in \S\ref{ss:Duniform} with $K\le k<K'$, where $K'$ is the next one, or $K'=\infty$; we
take $\varepsilon:=2/K$ and $\kappa_0:=\kappa_K$, by~(b) and~(c), and $\kappa:=8.8718$, which exceeds
$\kappa_K+2/K^2$ for every $K$, by the table below. For the fourth, let $\eta>0$; by~(d) there is an $\varepsilon$
such that $\kappa_{k,\varepsilon}^{\mathrm Q}(w)<\kappa^{\mathrm Q}+\frac12\eta$ for every large $k$, and we take
$\kappa_0:=\kappa^{\mathrm Q}+\frac12\eta$, by~(b), and $\kappa:=\kappa^{\mathrm Q}+\eta$, so that $\kappa
k>\kappa_0k+2/k$ for large $k$.

(ii) For $37\le k\le5000$ the first assertion follows from Theorem~\ref{thm:Eall}(iii), since $0.0107\,k<1.45\sqrt k$
for these $k$. Let now $k\ge5000$, let $\varepsilon$ and $w$ be as in~(b), and let $\kappa$ be a number with
$\kappa_{k,\varepsilon}^{\mathrm Q}(w)<\kappa<9$, so that Lemma~\ref{lem:BWthm} holds with $\tau=1/(\kappa k)$ in
place of $\tau_k$. The proof of Theorem~\ref{thm:Qmain}(ii) shows that the third case of \S\ref{ss:Elarge}, and with
it the proof of Theorem~\ref{thm:Elarge}, holds with $\mathfrak{c}^{\mathrm Q}_\varepsilon$ in place of
$\mathfrak{c}_k$; as that proof applies to part~(iii) of Theorem~\ref{thm:Aexplicit} as well, so does the argument
for $k\ge5000$ in the proof of Theorem~\ref{thm:Eall}(iii). In that argument, by the proof in \S\ref{ss:Dlimit} with
X${}={}$P, the number $\mathcal{Y}_k(\Theta)$ may be replaced by the number that is formed with
$\theta_k^{\mathrm P}$ in place of $\theta_k$, and this number is at most the bound of Proposition~\ref{prop:Alarge}
minus $2k\Delta_k$, with $\Delta_k$ as in \S\ref{ss:Dlimit} and $D_1$ as in \S\ref{ss:Duniform}; the range of
integration contains $\mathcal{R}_{\mathrm P}$, because $2\tau_k<2\tau_k^{\mathrm E}<p_{D_1+1}$
(\S\ref{ss:Duniform}). Let $\Theta$ be as in Lemma~\ref{lem:Alarge}, take $b:=4/(\kappa\Theta')$, and put
$\lambda:=2\log2+2\log(9.027901/\kappa)$, which is positive. Arguing as at the end of the proof of
Theorem~\ref{thm:Eall}(iii), with $\lambda$ in place of $1.41926\ldots$, with $\mathfrak{c}^{\mathrm Q}_\varepsilon$
in place of $\mathfrak{c}_k$ (so that the term $\frac1{12}$ is not needed) and with $\tau=1/(\kappa k)$, we find that
\eqref{eq:fracE} holds for every $\rho<1/E$, where either $E\le(5+\frac12\kappa)k+1+2(\sqrt k+6.59)<10\,k$, or
\[
E<\bigl(C_0^\star-\mathfrak{c}^{\mathrm Q}_\varepsilon-2\Delta_k+\tfrac12\kappa\bigr)\,k-(c_\star+\lambda)\sqrt k
+\tfrac73\log k+13-3.5\,\lambda .
\]
For $K\le k<K'$ we take, as in~(i), $\varepsilon:=2/K$ and $\kappa:=\kappa_K$, so that $\Delta_k\ge\Delta^{(K)}$
(\S\ref{ss:Duniform}), and we put $\lambda_K:=2\log2+2\log(9.027901/\kappa_K)$ and
\[
h_K(x):=\frac{(c_\star+\lambda_K)\sqrt x-\frac73\log x-13+3.5\lambda_K}x\qquad(x\ge K),\qquad h_K(\infty):=0 .
\]
As $h_K$ is positive and decreasing, it follows that
\[
\frac Ek<C_0^\star-\mathfrak{c}^{\mathrm Q}_{2/K}-2\Delta^{(K)}+\frac{\kappa_K}2-h_K(K')\qquad(K\le k<K').
\]
With the values of
$2\Delta^{(K)}$ and $\mathfrak{c}^{\mathrm Q}_{2/K}$ of \S\ref{ss:Duniform}, rounded as there, the script obtains the
following values; the bound in the last column holds on the range in the third.
\begin{center}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
$K$ & $\kappa_K$ & range of $k$ & bound for $E/k$\\
\midrule
$5\,000$ & $8.8717912$ & $[5\,000,10\,000)$ & $10.6155164$\\
$10\,000$ & $8.8713405$ & $[10\,000,20\,000)$ & $10.6196613$\\
$20\,000$ & $8.8711155$ & $[20\,000,40\,000)$ & $10.6229459$\\
$40\,000$ & $8.8710031$ & $[40\,000,80\,000)$ & $10.6255330$\\
$80\,000$ & $8.8709470$ & $[80\,000,160\,000)$ & $10.6275166$\\
$160\,000$ & $8.8709189$ & $[160\,000,320\,000)$ & $10.6290058$\\
$320\,000$ & $8.8709048$ & $[320\,000,640\,000)$ & $10.6301068$\\
$640\,000$ & $8.8708978$ & $[640\,000,1\,280\,000)$ & $10.6309113$\\
$1\,280\,000$ & $8.8708943$ & $[1\,280\,000,2\,560\,000)$ & $10.6314942$\\
$2\,560\,000$ & $8.8708926$ & $[2\,560\,000,\infty)$ & $10.6329690$\\
\bottomrule
\end{tabular}
\end{center}
The largest of these numbers is smaller than $10.632970$, and so $E<10.6330\,k$ for every $k\ge5000$. This proves the
first assertion of~(ii).

For the second, let $\eta>0$, and take $v_0:=v^{\mathrm Q}$ in~(b). By the proof in \S\ref{ss:Dlimit}, $\Delta_k$
tends to the integral of $(1/\theta^\star(t)-1/\theta^{\mathrm P}(t))/t$ over $\mathcal{R}_{\mathrm P}$ as
$k\to\infty$, and this integral tends to $\Lambda^\star-\Lambda^{\mathrm P}$ as $D_1\to\infty$. With~(d) we may
therefore choose $\varepsilon$, $D_1$ and $\kappa$ such that
$E<(C_0^\star-2(\Lambda^\star-\Lambda^{\mathrm P})-\mathfrak{c}^{\mathrm Q}+\frac12\kappa^{\mathrm Q}+\eta)\,k$ for
all large $k$, and $C_0^\star-2(\Lambda^\star-\Lambda^{\mathrm P})=C_0^{\mathrm P}$. The numerical bounds follow from
$6.1975090<C_0^{\mathrm P}-\mathfrak{c}^{\mathrm Q}<6.1975095$ (Theorem~\ref{thm:Qmain}) and
$8.8708907466<\kappa^{\mathrm Q}<8.8708907467$; the script computes $\delta^{\mathrm Q}$ by bisection in decimal
arithmetic with $60$ digits, with $\mathfrak{c}^{\mathrm Q}$ in closed form, and uses that $\kappa^{\mathrm Q}$
decreases as $\delta^{\mathrm Q}$ increases. As checks, it finds in the same way the values $1/(9.026725\ldots k)$
and $1/(8.880123\ldots k)$ of \S\ref{ss:Bmeaning}(h), with $0$ and $\mathfrak{c}$ in place of
$\mathfrak{c}^{\mathrm Q}$.
\end{proof}

The script also computes the numbers $\kappa_k^{\mathrm E}$ for $6\le k\le5000$ as Part~17 of the program does, and
lists them, and it recomputes the numbers $T_k$ for $6\le k\le23$ from the tables. Part~(i) gives the exponent
$1/(c_kk)$, where $c_k:=(T_k+2/k)/k$ for $6\le k\le23$ and $c_k:=\kappa_k^{\mathrm E}+2/k^2$ for $k\ge24$. One has
$c_k\le8.4640$ for $6\le k\le23$, with equality at $k=20$; $c_k<8.9091$ for every $k\ge6$, with the largest value at
$k=25$; and $c_k<8.8966$ for $k\ge37$. The bound of \cite[Theorem~1.1]{Woo1993} has the exponent
$\sigma(k)-\varepsilon$, where $\sigma(k)$ is the largest of the numbers $k(1-2\delta)/(4s^2-1)$ with $s\ge2$ and
$\delta=\mathfrak{d}(2s)$, that is, with the exponents \eqref{eq:admexp}. The script finds $1/(k\sigma(k))>8.9652$
for $6\le k\le23$, with the least value at $k=6$, and one has $1/(k\sigma(k))>9.0267\,(1-0.71/k^2)>9.0155$ for
$k\ge24$, as only the $s$ with $2s>(\frac12+\log2)k$ can give the largest number and the least value of
$v^2/(1-2\mathfrak{d}(vk))$ is $9.026725\ldots$ (\S\ref{ss:Bmeaning}(h)). So part~(i) improves the bound of
\cite{Woo1993} for every $k\ge6$. In the bound that is displayed in \S\ref{ss:results}, the number $9.028$ may be
replaced by $8.9091$ for every $k\ge6$, and for large $k$ by any number larger than
$\kappa^{\mathrm Q}=8.870890\ldots$, the limit of the method. The argument of \cite{Woo1993} has $4s^2-1$ in place of
$4s^2$, and no term like $2/k$; it is written for the exponents \eqref{eq:admexp}, and we have not checked whether it
accepts the others. As $c_k>k-1$ for $6\le k\le8$, the localised bound $N^{\varepsilon-1/(k(k-1))}$ of \cite{Bak2016}
is sharper for these $k$, and it is weaker for $k\ge9$. Part~(ii) lowers the constant $10.65$ that
Theorem~\ref{thm:Eall}(iii) gives for every $k\ge37$ to
$10.6330$; for $k\le5000$ it is a consequence of that theorem, whose bounds contain a negative term of order $\sqrt k$.
In the limit, the constant $C_0^\star-\mathfrak{c}+\frac12\cdot8.8803=10.64362\ldots$, of which the number $10.6437$ of
Theorem~\ref{thm:Eall}(iii) is a rounded-up value, becomes $10.632954\ldots$; of the decrease, $0.005966$ comes from the
moments and $0.004705$ from the exponent of Weyl type.

\section{Level sets and marked variables}\label{s:appSmall}
\emph{Final results.} This appendix gives the following bounds.
\begin{center}
\small
\begin{tabular}{@{}rrr@{\hspace{2.5em}}rrr@{\hspace{2.5em}}rrr@{}}
\toprule
$k$ & $G(k)\le$ & $G^+(k)\le$ & $k$ & $G(k)\le$ & $G^+(k)\le$ & $k$ & $G(k)\le$ & $G^+(k)\le$\\
\midrule
6 & 22 & -- & 12 & 56 & 31 & 18 & 94 & --\\
7 & 28 & 15 & 13 & 62 & 34 & 19 & 101 & --\\
8 & 33 & -- & 14 & 70 & 37 & 20 & 107 & --\\
9 & 39 & 21 & 15 & 76 & 40 & 21 & 113 & --\\
10 & 44 & 24 & 16 & 82 & -- & 22 & 119 & --\\
11 & 51 & 28 & 17 & 88 & -- & 23 & 126 & --\\
\bottomrule
\end{tabular}
\end{center}
The bounds for $G(k)$ are those of Theorems~\ref{thm:Mmain} ($k=6$, $9$, $10$ and $13$), \ref{thm:Lmain} ($k=7$,
$11$ and $22$), \ref{thm:Tmain} ($k=8$), \ref{thm:Omain} ($k=12$) and~\ref{thm:Kmain} (the other $k$), and those for
$G^+(k)$ are those of Theorems~\ref{thm:Gmain} and~\ref{thm:Jmain} ($k=15$). A dash means that the appendix states no
bound for $G^+(k)$; for $k=8$, Theorem~\ref{thm:Gmain} shows that almost all $n\equiv j\pmod{32}$ with $1\le j\le18$
are sums of $18$ eighth powers. For $6\le k\le23$ these bounds for $G(k)$ are the smallest that the paper gives; for
$k\le20$ they are those of the first table of \S\ref{ss:results}.

This appendix continues Appendix~\ref{s:appC} for small $k$, with devices of Davidson \cite{Dav2026c}: estimates
for the classical Weyl sum on the sets on which the smooth Weyl sum is large (\S\ref{s:appG}), extended to longer
fibres (\S\ref{s:appJ}); variables with marked prime factors, of one kind (\S\ref{s:appK}) and of several kinds
(\S\ref{s:appL}); and moduli with several prime factors, estimates for the classical sum on its own level sets, and
bounds for even moments of the sums over the marked variables (\S\ref{s:appM}). With permissible exponents from the
iteration of \S\ref{ss:Etables} these devices give $G(12)\le56$ (\S\ref{s:appO}), and, with the removal of two
marked primes together, $G(8)\le33$ (\S\ref{s:appT}). Each section builds on the
preceding ones. The first two give estimates that the later sections use, and bounds for $G^+(k)$
(Theorems~\ref{thm:Gmain} and~\ref{thm:Jmain}); each of the later sections lowers some of the bounds for $G(k)$ with
$6\le k\le23$. For comparison,
\cite[Theorem~1.2]{Dav2026c} states the bounds $22$, $28$, $35$, $39$, $44$, $51$, $57$, $62$, $71$, $77$, $85$, $89$,
$96$, $102$ and~$108$ for $6\le k\le20$, for every number field; these statements are not proved in this paper. The parts of the program that verify the
cases are described in \S\ref{ss:Smallprog}. The notation of this appendix is collected in the table on
page~\pageref{tab:Enotation}.

\begin{table}[tp]
\small
\begin{center}
\textsc{Notation of Appendix~\ref{s:appSmall}}\label{tab:Enotation}\\[4pt]
\begin{tabular}{@{}lp{0.56\textwidth}l@{}}
\toprule
symbol & meaning & defined in\\
\midrule
$C^\sharp$ & $C^\sharp(y)=\sup_{0\le v\le y}(C(v)+(k+1)(y-v))$ & \S\ref{ss:Kresults}\\
$\mathcal{T}_D(N;e_1,e_2)$, $V_l(e_1,e_2)$ & sums to moduli $p^{e_1}q^{e_2}$ over polynomials of type
$(D;e_1,e_2)$; their savings after $l$ differencing steps & \S\ref{ss:Ksums}\\
$\varsigma_1$, $\varsigma_2$ & the thresholds of a prime of size $P^\vartheta$ in a sum of length $P^\rho$ &
\S\ref{ss:Ksums}\\
$A$, $A_p$; fibre; level & a sum with coefficients, and the same sum without the multiples of $p$; the points
$\alpha+g/p^k$; the exponent of the denominator of $g/p^k$ & \S\ref{ss:Kfibre}\\
$\mathfrak{c}(x;\rho,\vartheta)$ & the cost of a prime of size $P^\vartheta$ in a sum of length $P^\rho$ &
\S\ref{ss:Ktransfer}\\
$M_j$, $\mathcal{P}_j$; $B_{\mathcal{S}}$, $B^\sharp_{\mathcal{S}}$ & the windows of the marked primes; the envelopes
& \S\ref{ss:Kmarked}\\
$\kappa_0$ & the exponent of the height that separates the arcs of \S\ref{ss:Kminor} from those of
\S\ref{ss:Kmajor} & \S\ref{ss:Kminor}\\
$y_i$, $Y(E',q)$ & the levels $i\,2^{-22}$; the largest level at which a sequence $E'$ is below $q$ &
\S\ref{ss:Knum}\\
kinds; $\rho^{(i)}_{\mathcal{S}}$, $B^{(i)}_{\mathcal{S}}$ & marked variables of several kinds; their lengths and
envelopes, with the base functions of the kinds (P) and (M) & \S\ref{ss:Lkinds}\\
$\rho_*$ & the least of the numbers $\rho^{(i)}_\emptyset$ & \S\ref{ss:Lmajor}\\
$E^{(i)}_{\mathcal{S}}$, $Y^{(i)}_j$ & the sequences of a kind on the levels $y_i$, and the numbers formed with them &
\S\ref{ss:Lnum}\\
$\mathcal{D}$, $B^*_i$, $\mathfrak{b}^*(x;y)$ & a list of pairs $(d;t)$; envelopes admissible for a kind; the least
of the numbers (c1)--(c4) & \S\ref{ss:Mcells}\\
(M1), (M2) & the two conditions of Proposition~\ref{prop:Mminor} & \S\ref{ss:Mcells}\\
$(h;D)$ & moment lines, which lower the envelope of a kind & \S\ref{ss:Mmoments}\\
(PM), $\mathcal{U}$, $\mu_u$ & the base function with moments of real order $u\in\mathcal{U}$ & \S\ref{ss:Ttable}\\
$V_l(e;\rho;\vartheta_1,\dots,\vartheta_r)$ & the savings for moduli composed of up to three primes &
\S\ref{ss:Tsums}\\
$\varsigma^{(2)}_1$, $\varsigma^{(2)}_2$, $\mathfrak{c}_2$ & the thresholds and the cost of a pair of primes &
\S\ref{ss:Tsums}\\
$\widetilde B^{(i)}_{\mathcal{S}}$, $\widetilde{\mathfrak{b}}^*$, (c2$'$) & the envelopes and the cell bound with
pairs of primes & \S\ref{ss:Tenv}\\
\bottomrule
\end{tabular}
\end{center}
\end{table}

\subsection{The classical Weyl sum on level sets of the smooth Weyl sum}\label{s:appG}
In Appendix~\ref{s:appC} the classical variables are handled by Lemma~\ref{lem:Cminor}: on the arcs of height greater
than $P$ the moment of order $k(k+1)$ of $\mathscr{F}$ is smaller than its moment over $\mathbb{T}$ by a factor
$P^{1-\varepsilon}$. In the proof of this bound in \cite[\S2]{Woo2012} the factor $P$ is the number of the shifts
$y\le P$ of the variable of summation. Davidson \cite[Appendix~B.1]{Dav2026c} has found that more can be saved on a
part of the minor arcs. He writes the variable as $z+mv$, where $m$ runs through products of a fixed number of primes
from suitable intervals, so that the $P$ shifts are replaced by about $P^{1+d}$ pairs $(m,z)$ when $m$ is of size
$P^d$. Two restrictions arise. First, $\alpha$ must have no rational approximation of height $P^{1+d}$. Secondly, the
coefficients of the polynomials $\alpha(z+mv)^k$ in $v$ determine $\alpha$ only up to a multiple of a power of $1/m$,
and the argument succeeds on a set on which a second exponential sum, whose variables are prime to $m$, is large;
the saving is then reduced by the square of the relative size of that sum, and a refinement of the argument removes
this loss when the sum is not too small. In the situation of
Appendix~\ref{s:appC} the integrand is $\mathscr{F}^tf^s$, the variables of $f$ are smooth, and the estimates for $f$
on the minor arcs are estimates for the measure of the sets on which $f$ is large; so the second restriction costs
little. In this section we prove estimates of this kind for the rational integers, with a single prime $m$ and
$d<\frac23$ (Proposition~\ref{prop:Glevel}). The steps of the proof are those of \cite[Appendix~B.1]{Dav2026c}; we
arrange them within the argument of \cite[\S2]{Woo2012}, which leads to a counting problem for a single point of the
torus. We then combine the estimates with those of Appendix~\ref{s:appC}, level by level
(Proposition~\ref{prop:Gmixed}). For $7\le k\le14$ this lowers the bounds for $G^+(k)$ of the preceding appendices by~$1$, and the later sections
build on these estimates.

\subsubsection{Results}\label{ss:Gresults}
\begin{theorem}\label{thm:Gmain}
One has $G^+(7)\le15$, $G^+(9)\le21$, $G^+(10)\le24$, $G^+(11)\le28$, $G^+(12)\le31$, $G^+(13)\le34$ and
$G^+(14)\le37$, and for $k=8$ the conclusions of Theorem~\textup{\ref{thm:almostexplicit}(ii)} hold with $\ell=18$.
\end{theorem}

These bounds follow from Theorem~\ref{thm:Gmixed}(ii) below, with the tables of \cite{VW2000}
(Corollary~\ref{cor:Gvw}); they rest on those tables and on Part~21 of the program (\S\ref{ss:Gprog}). They are
smaller by~$1$ than those of Theorems~\ref{thm:Cmain} and~\ref{thm:Aalmost}, and for $k=7$ the number $15=2k+1$ is
the least that Theorem~\ref{thm:Calmost} admits. Part~(i) of Theorem~\ref{thm:Gmixed} gives bounds for $G(k)$ as
well; the later sections, which use the estimates of this section, give smaller ones.

Theorem~\ref{thm:Gmixed} concerns the representations of Theorem~\ref{thm:Cmixed}, by $t$ $k$-th powers of integers
in $[1,P]$ and $s$ $k$-th powers of elements of $\mathcal{A}(P,R)$. With $\omega=t/(k(k+1))$, consider the part of
the minor arcs on which $|f|$ is about $P^{1-\lambda}$, and let its measure be at most $P^{-k+B}$; the potential gives
$B=k\lambda\,\mathcal{G}(\lambda)$. On this set H\"older's inequality and Lemma~\ref{lem:Cminor} save a factor $P^g$
with $g=\omega(1+B)+s\lambda-B$, and the condition of Appendix~\ref{s:appC} is that $g>0$ for all $\lambda$. The
first estimate of this section replaces the number $1$ in this formula by $1+d-2\lambda$, and the second replaces it
by $1+d$, on the arcs of height greater than $P^{1+d}$; in both cases there is a second condition, which comes from
the integers $x$ that the argument discards. The levels that decide are those with $\lambda$ between $0.01$ and
$0.06$, where $2\lambda$ is small compared with $d$. The bounds of Theorem~\ref{thm:Gmain} do not depend on part~(ii) of Proposition~\ref{prop:Glevel},
which gives the second estimate (\S\ref{ss:Gnum}).

\subsubsection{The mean value on a level set}\label{ss:Gmean}
Throughout this subsection $k\ge6$ is an integer and $d$ is a real number with $0<d<\frac23$, and
\[
\ell:=\begin{cases}2&(d<\tfrac12),\\ 3&(\tfrac12\le d<\tfrac35),\\ 4&(\tfrac35\le d<\tfrac23),\end{cases}\qquad\qquad
\nu:=\begin{cases}1&(d<\tfrac12),\\ 2&(d\ge\tfrac12).\end{cases}
\]
Thus $2d<\ell(1-d)$ and $d<\nu(1-d)$. We suppose that
\begin{equation}\label{eq:Gell}
(2\ell+1)\,d<k-2 .
\end{equation}
This holds for all $d<\frac12$; when $k\ge7$ it holds for all $d<\frac35$, and when $k\ge8$ for all $d<\frac23$.

\begin{proposition}\label{prop:Glevel}
Let $k$, $d$, $\ell$ and $\nu$ be as above, with \eqref{eq:Gell}, put $d':=\min\{d,1-d\}$, and let $\varepsilon>0$.
Let $P$ be sufficiently large in terms of $k$, $d$ and $\varepsilon$. Let $a:\mathbb{N}\to\mathbb{C}$ be a function
with $|a(y)|\le1$ for all $y$, and with $a(y)=0$ unless $y\le P$ and $y$ is divisible by no prime $m$ with
$P^d<m\le2P^d$; put $F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $T>0$, and let
\[
\mathfrak{B}:=\bigl\{\alpha\in\mathfrak{m}(P^{1+d+\varepsilon}):\ |F(\alpha)|\ge T\bigr\}.
\]

\textup{(i)} Suppose that $T\ge P^{(1+d)/2+\varepsilon}$ if $d\ge\frac12$. Then
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}\Bigl(\frac PT\Bigr)^{2}
+P^{(1-d)k(k+1)}\operatorname{meas}\mathfrak{B}.
\]

\textup{(ii)} Suppose that $T\ge P^{1-d'/2+\varepsilon}$. Then
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}
+\Upsilon^{k(k+1)}\operatorname{meas}\mathfrak{B},
\]
where $\Upsilon:=P^{1-d}$ if $d<\frac12$, and $\Upsilon:=P^{d+\varepsilon}(P/T)^2$ if $d\ge\frac12$.

The implied constants depend only on $k$, $d$ and $\varepsilon$.
\end{proposition}

When $R\le P^d$, the indicator function of $\mathcal{A}(P,R)$ is such a function $a$, and then $F=f$. For comparison,
Lemma~\ref{lem:Cminor} bounds the integral over all of $\mathfrak{m}(P)$ by $P^{k(k+1)-k-1+\varepsilon}$. In~(i) the
second term on the right arises from the integers $x\le P$ that are divisible by $m$, which are fewer than
$P^{1-d}$, and the factor $(P/T)^2$ bounds the number of the points $\alpha+t/m^\nu$ at which $F$ is as large as $T$.
In~(ii) this factor is removed: for most primes $m$ no such point other than $\alpha$ itself can occur in the
counting problem, provided that, when $d\ge\frac12$, the integers $x$ in certain residue classes modulo $m$ are
discarded as well. Part~(ii) is the `singleton refinement' of \cite[Appendix~B.1]{Dav2026c}. The proof of the
proposition occupies the rest of this subsection. We begin with three lemmas.

\begin{lemma}\label{lem:Gweight}
Let $N$ and $A$ be natural numbers with $N\ge A$. There is a function $w:\mathbb{Z}\to[0,1]$ with $w(n)=1$ for
$|n|\le N$ and $w(n)=0$ for $|n|>3N$ such that $V(\beta):=\sum_nw(n)\,e(n\beta)$ satisfies
\[
|V(\beta)|\le5N\min\Bigl\{1,\ \Bigl(\frac{A}{2N\|\beta\|}\Bigr)^{A}\Bigr\}\qquad(\beta\in\mathbb{R}).
\]
\end{lemma}
\begin{proof}
For an integer $K\ge0$ let $D_K(\beta):=\sum_{|n|\le K}e(n\beta)$. Then
\[
|D_K(\beta)|=\frac{|\sin((2K+1)\pi\beta)|}{|\sin(\pi\beta)|}\le\min\Bigl\{2K+1,\ \frac1{2\|\beta\|}\Bigr\},
\]
because $|\sin(\pi\beta)|\ge2\|\beta\|$. Put
$H:=\lfloor N/A\rfloor$, so that $N/(2A)\le H\le N/A$, and $N':=N+AH\le2N$. Let $w(n)$ be $(2H+1)^{-A}$ times the
number of $(h_1,\dots,h_A)\in\mathbb{Z}^A$ with $|h_i|\le H$ for all $i$ and $|n-h_1-\dots-h_A|\le N'$. Then
$0\le w\le1$. If $|n|\le N$, every tuple is counted, and $w(n)=1$; if $|n|>N'+AH$, none is counted, and
$N'+AH\le3N$. Moreover $V(\beta)=D_{N'}(\beta)\,\bigl(D_H(\beta)/(2H+1)\bigr)^A$, so that
$|V(\beta)|\le(2N'+1)\min\{1,(4H\|\beta\|)^{-A}\}$; and $2N'+1\le5N$ and $4H\ge2N/A$.
\end{proof}

\begin{lemma}\label{lem:Gfibre}
Let $m$ be a prime with $k<m\le P$. Let $a:\mathbb{N}\to\mathbb{C}$ satisfy $|a(y)|\le1$ for all $y$ and $a(y)=0$
unless $y\le P$ and $m\nmid y$, and put $F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $\alpha_0\in\mathbb{R}$ and
$T>0$.

\textup{(i)} There are at most $2kP^2/T^2$ residues $t$ modulo $m$ with $|F(\alpha_0+t/m)|\ge T$.

\textup{(ii)} Suppose that $m^2\ge P$ and $T^2\ge8k\,Pm\log P$. Then there are at most $4kP^2/T^2$ residues $t$ modulo
$m^2$ with $|F(\alpha_0+t/m^2)|\ge T$.
\end{lemma}
\begin{proof}
Let $\mathcal{N}$ be the set of the natural numbers $y\le P$ with $m\nmid y$. For an integer $c$ the congruence
$y^k\equiv c\pmod m$ has at most $k$ solutions $y$ modulo $m$ with $m\nmid y$, and each residue class modulo $m$
contains at most $P/m+1\le2P/m$ natural numbers $y\le P$. Hence at most $2kP/m$ elements $y$ of $\mathcal{N}$ satisfy
$y^k\equiv c\pmod m$.

(i) By orthogonality, the sum of $|F(\alpha_0+t/m)|^2$ over the residues $t$ modulo $m$ is
\[
m\sum_{\substack{y,y'\in\mathcal{N}\\ y^k\equiv y'^k\ (\mathrm{mod}\ m)}}a(y)\,\overline{a(y')}\,
e\bigl(\alpha_0(y^k-y'^k)\bigr)\le m\cdot P\cdot\frac{2kP}{m}=2kP^2 ,
\]
and each of the residues in question contributes at least $T^2$ to this sum.

(ii) Let $\mathcal{T}$ be a set of residues $t$ modulo $m^2$ with $|F(\alpha_t)|\ge T$, where
$\alpha_t:=\alpha_0+t/m^2$, and let $R$ be the number of its elements. Put $c_t:=\overline{F(\alpha_t)}$. By Cauchy's
inequality,
\[
\sum_{t\in\mathcal{T}}|F(\alpha_t)|^2=\sum_{y\in\mathcal{N}}a(y)\sum_{t\in\mathcal{T}}c_t\,e(\alpha_ty^k)\le
P^{1/2}\Bigl(\sum_{y\in\mathcal{N}}\Bigl|\sum_{t\in\mathcal{T}}c_t\,e(\alpha_ty^k)\Bigr|^2\Bigr)^{1/2}.
\]
The last sum over $y$ is the sum of $c_t\overline{c_{t'}}\,S(t-t')$ over all pairs $t,t'\in\mathcal{T}$, where
\[
S(b):=\sum_{y\in\mathcal{N}}e\Bigl(\frac{by^k}{m^2}\Bigr).
\]
The pairs with $t\equiv t'\pmod m$ contribute
\[
\sum_{\rho\bmod m}\ \sum_{y\in\mathcal{N}}\Bigl|\sum_{\substack{t\in\mathcal{T}\\ t\equiv\rho\ (\mathrm{mod}\ m)}}c_t\,
e\Bigl(\frac{ty^k}{m^2}\Bigr)\Bigr|^2 .
\]
For $t=\rho+mj$ one has $e(ty^k/m^2)=e(\rho y^k/m^2)\,e(jy^k/m)$. So the inner square is $|\sum_jb_j\,e(jy^k/m)|^2$,
where $j$ runs over the residues modulo $m$, and $b_j:=c_{\rho+mj}$ if $\rho+mj\in\mathcal{T}$ and $b_j:=0$ otherwise;
it depends on $y^k$ modulo $m$ only. By the first paragraph and by orthogonality, its sum over $y\in\mathcal{N}$ is at
most
\[
\frac{2kP}m\sum_{c\bmod m}\Bigl|\sum_{j\bmod m}b_j\,e\Bigl(\frac{jc}m\Bigr)\Bigr|^2=2kP\sum_{j\bmod m}|b_j|^2 .
\]
Thus the pairs with $t\equiv t'\pmod m$ contribute at most $2kP\sum_{t\in\mathcal{T}}|c_t|^2$. The other pairs
contribute at most $S^*(\sum_t|c_t|)^2\le S^*R\sum_t|c_t|^2$, where $S^*$ is the maximum of $|S(b)|$ over the
integers $b$ with $m\nmid b$. We square the inequality above, insert these bounds, and divide by
$\sum_t|c_t|^2=\sum_t|F(\alpha_t)|^2$. As $|F(\alpha_t)|\ge T$ for $t\in\mathcal{T}$, this gives
\[
R\,T^2\le\sum_{t\in\mathcal{T}}|F(\alpha_t)|^2\le P\,(2kP+R\,S^*).
\]
So it suffices to show that $S^*\le4km\log P$; then $PS^*\le\frac12T^2$, and $R\le4kP^2/T^2$.

Let $m\nmid b$. For integers $r$ put $W(b,r):=\sum_xe((bx^k+rx)/m^2)$, where $x$ runs over the residues modulo $m^2$
with $m\nmid x$. Writing $x=y+mw$ with $1\le y<m$ and $0\le w<m$, we have $x^k\equiv y^k+kmy^{k-1}w\pmod{m^2}$, so that
\[
W(b,r)=\sum_{y=1}^{m-1}e\Bigl(\frac{by^k+ry}{m^2}\Bigr)\sum_{w=0}^{m-1}e\Bigl(\frac{(kby^{k-1}+r)\,w}{m}\Bigr).
\]
The sum over $w$ is $m$ or $0$ according as $kby^{k-1}+r\equiv0\pmod m$ or not, and this congruence has at most $k-1$
solutions $y$ modulo $m$, because $m\nmid kb$. Hence $|W(b,r)|\le(k-1)m$. Now the number of $y\le P$ in a residue class
$x$ modulo $m^2$ is $m^{-2}$ times the sum of $e(rx/m^2)\sum_{y\le P}e(-ry/m^2)$ over the residues $r$ modulo $m^2$;
therefore
\[
|S(b)|=\Bigl|\frac1{m^2}\sum_{r\bmod m^2}W(b,r)\sum_{y\le P}e\Bigl(-\frac{ry}{m^2}\Bigr)\Bigr|\le
\frac{(k-1)m}{m^2}\Bigl(P+\sum_{0<|r|\le m^2/2}\frac{m^2}{2|r|}\Bigr),
\]
and the last sum is at most $m^2(1+\log(\frac12m^2))\le3m^2\log m$. As $P\le m^2$ and $m\le P$, this gives
$|S(b)|\le(k-1)m(1+3\log m)\le4km\log P$.
\end{proof}

\begin{lemma}\label{lem:Gexc}
Let $M$ be a real number with $k\le M\le\frac12P$, and let $\mathcal{M}$ be a set of primes in $(M,2M]$. Let
$a:\mathbb{N}\to\mathbb{C}$ satisfy $|a(y)|\le1$ for all $y$ and $a(y)=0$ for $y>P$, and put
$F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $\alpha\in\mathbb{R}$, and let $T>0$ satisfy
$T^2\ge4k^2P\,(P/M+3M\log P)$. Then there are at most $2P^2/T^2$ primes $m\in\mathcal{M}$ with the property that
$|F(\alpha+t/m)|\ge T$ for some integer $t$ with $m\nmid t$.
\end{lemma}
\begin{proof}
Let $\mathcal{E}$ be a set of such primes, and let $R$ be the number of its elements. For each $m\in\mathcal{E}$
choose an integer $t_m$ with $m\nmid t_m$ and $|F(\alpha_m)|\ge T$, where $\alpha_m:=\alpha+t_m/m$, and put
$c_m:=\overline{F(\alpha_m)}$. As in the proof of Lemma~\ref{lem:Gfibre}(ii), Cauchy's inequality gives
\[
\Bigl(\sum_{m\in\mathcal{E}}|F(\alpha_m)|^2\Bigr)^2\le P\sum_{m,m'\in\mathcal{E}}c_m\overline{c_{m'}}\,S(m,m'),\qquad
S(m,m'):=\sum_{y\le P}e\bigl((\alpha_m-\alpha_{m'})\,y^k\bigr).
\]
The terms with $m'=m$ contribute at most $P\sum_m|c_m|^2$. Let $m'\ne m$. Then $\alpha_m-\alpha_{m'}=b/q$ with
$q:=mm'$ and $b:=t_mm'-t_{m'}m$, and $b$ is prime to $q$. For every integer $r$ the complete sum
$\sum_xe((bx^k+rx)/q)$ over the residues $x$ modulo $q$ is the product of two sums of the same kind to the prime
moduli $m$ and $m'$, in which the coefficients of $x^k$ are not divisible by the modulus. By Weil's bound
\cite{Wei1948} it is at most $(k-1)^2q^{1/2}\le2(k-1)^2M$ in modulus. Completing the sum as in the proof of
Lemma~\ref{lem:Gfibre}, and noting that $M^2<q\le4M^2$, we find that
\[
|S(m,m')|\le\frac{2(k-1)^2M}{q}\Bigl(P+\sum_{0<|r|\le q/2}\frac q{2|r|}\Bigr)\le2k^2\Bigl(\frac PM+3M\log P\Bigr)=:S^* .
\]
Hence the terms with $m'\ne m$ contribute at most $S^*(\sum_m|c_m|)^2\le S^*R\sum_m|c_m|^2$. As
$\sum_m|c_m|^2=\sum_m|F(\alpha_m)|^2\ge RT^2$, we conclude that $RT^2\le P(P+RS^*)$, and $PS^*\le\frac12T^2$ by
hypothesis. So $R\le2P^2/T^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:Glevel}(i)}]
We may suppose that $T\le P$, since otherwise $\mathfrak{B}$ is empty. Let $\varepsilon_1$ be a positive number with
$\varepsilon_1\le\frac12\varepsilon$ and
\begin{equation}\label{eq:Geps}
(2\ell+1)\,d<k-2-\varepsilon_1,\qquad2d+\varepsilon_1<\ell(1-d),\qquad d+\varepsilon_1<\nu(1-d),
\end{equation}
and let $A:=\lceil2(k+3)/\varepsilon_1\rceil$. Put $u:=\frac12k(k+1)$, $M:=P^d$ and $Y:=P/M$, let $\mathcal{M}$ be the
set of the primes $m$ with $M<m\le2M$, and let $\mathcal{V}$ be the set of the integers $v$ with $|v|\le Y$. We write
$L=\log P$, as before. For large $P$ we have $\#\mathcal{M}\ge M/(2L)$, by the prime number theorem, and $M>k$. Put
\[
Q:=6\,k!\,P^{1+d+\varepsilon_1},\qquad Q_1:=2^{\ell+1}k!\,M^{\ell+1}P,\qquad Z_1:=6\,k!\,P^{\varepsilon_1}M^{\ell+1}P^{1-k},
\]
and $\xi_j:=P^{\varepsilon_1}Y^{-j}$ for $1\le j\le k-1$. For large $P$ we have $Q\le P^{1+d+\varepsilon}$, so that
$\mathfrak{B}\subseteq\mathfrak{m}(Q)$. In this proof the constants implied by the symbol $\ll$ depend on $k$, $d$
and $\varepsilon_1$ only, and $P$ is supposed to be sufficiently large in terms of these numbers.

\emph{Step~1: the primes that are admitted for $\alpha$.} For real $\alpha$ let $\mathcal{Q}(\alpha)$ be the set of
the pairs $(a,q)$ of coprime integers with $1\le q\le Q_1$ and $|q\alpha-a|\le Z_1$, and let $\mathcal{M}(\alpha)$ be
the set of the primes $m\in\mathcal{M}$ that divide $q$ for no $(a,q)\in\mathcal{Q}(\alpha)$. We claim that
\begin{equation}\label{eq:Gadm}
\#\mathcal{M}(\alpha)\ge\tfrac12\,\#\mathcal{M}.
\end{equation}
Let $1\le Q'\le2Q_1$. The fractions $a/q$ with $(a,q)\in\mathcal{Q}(\alpha)$ and $\frac12Q'<q\le Q'$ lie in an
interval of length $4Z_1/Q'$ about $\alpha$, and two of them differ by at least $1/Q'^2$; so there are at most
$1+4Z_1Q'$ of them. Summing over the numbers $Q'=2^i$ with $1\le2^i\le2Q_1$, we see that $\mathcal{Q}(\alpha)$ has at
most $2+\log_2Q_1+16Z_1Q_1$ elements. A natural number $q\le Q_1$ is divisible by at most $\log Q_1/\log M\ll1$
primes exceeding $M$. Hence the number of primes in $\mathcal{M}\setminus\mathcal{M}(\alpha)$ is
\[
\ll L+Z_1Q_1\ll L+P^{2-k+(2\ell+2)d+\varepsilon_1},
\]
and by \eqref{eq:Geps} the exponent of $P$ is smaller than $d$. This proves \eqref{eq:Gadm}. For a given prime $m$,
the set of the real $\alpha$ with $m\notin\mathcal{M}(\alpha)$ is a locally finite union of closed intervals; so the
sets
\[
\mathfrak{B}_m:=\{\alpha\in\mathfrak{B}:\ m\in\mathcal{M}(\alpha)\}\qquad(m\in\mathcal{M})
\]
are measurable.

\emph{Step~2: progressions.} Let $m\in\mathcal{M}$ and $\alpha\in\mathbb{R}$. The integers $x\le P$ that are divisible
by $m$ contribute at most $P/m<Y$ to $\mathscr{F}(\alpha)$. For $1\le r<m$ let $\mathscr{F}_{m,r}(\alpha)$ be the sum
of $e(\alpha x^k)$ over the natural numbers $x\le P$ with $x\equiv r\pmod m$. By H\"older's inequality,
\begin{equation}\label{eq:Gsplit}
|\mathscr{F}(\alpha)|^{2u}\le2^{2u-1}Y^{2u}+2^{2u-1}(2M)^{2u-1}\sum_{r=1}^{m-1}|\mathscr{F}_{m,r}(\alpha)|^{2u}.
\end{equation}
Let $z$ be an integer with $1\le z\le P$ and $z\equiv r\pmod m$. Then $\mathscr{F}_{m,r}(\alpha)$ is the sum of
$e(\alpha(z+mv)^k)$ over the integers $v$ with $1\le z+mv\le P$; these form an interval of at most $Y+1$ integers,
which is contained in $\mathcal{V}$. For real $\gamma$ put
\[
g_{m,z}(\alpha;\gamma):=\sum_{v\in\mathcal{V}}e\bigl(\alpha(z+mv)^k+\gamma v\bigr),\qquad
K^*(\gamma):=\min\Bigl\{Y+1,\ \frac1{2\|\gamma\|}\Bigr\}.
\]
By orthogonality, $\mathscr{F}_{m,r}(\alpha)$ is the integral over $0\le\gamma\le1$ of
$g_{m,z}(\alpha;\gamma)\sum_ve(-\gamma v)$, where $v$ runs over that interval, and the sum over $v$ is at most
$K^*(\gamma)$ in modulus. The integral of $K^*$ over $[0,1]$ is $1+\log(Y+1)\le L$. Hence, by H\"older's inequality,
\[
|\mathscr{F}_{m,r}(\alpha)|^{2u}\le L^{2u-1}\int_0^1|g_{m,z}(\alpha;\gamma)|^{2u}K^*(\gamma)\,\mathrm{d}\gamma .
\]
There are at least $P/m-1\ge\frac14Y$ such integers $z$ for each $r$. We average over them and insert the result in
\eqref{eq:Gsplit}:
\begin{equation}\label{eq:Gprog}
|\mathscr{F}(\alpha)|^{2u}\le2^{2u-1}Y^{2u}+\frac{2^{4u}M^{2u-1}L^{2u-1}}{Y}\sum_{z}\int_0^1|g_{m,z}(\alpha;\gamma)|^{2u}
K^*(\gamma)\,\mathrm{d}\gamma,
\end{equation}
where $z$ runs over the integers with $1\le z\le P$ and $m\nmid z$; sums over $z$ have this meaning below.

\emph{Step~3: the system of Vinogradov.} For $\beta\in\mathbb{R}^{k-1}$ and $\tau\in\mathbb{R}$ let
\[
g(\beta,\tau):=\sum_{v\in\mathcal{V}}e\bigl(\beta_1v+\dots+\beta_{k-1}v^{k-1}+\tau v^k\bigr).
\]
By the binomial theorem, $g_{m,z}(\alpha;\gamma)=e(\alpha z^k)\,g(\psi,\alpha m^k)$, where
$\psi=\psi(\alpha;m,z,\gamma)$ has the coordinates
\[
\psi_1:=k\,\alpha mz^{k-1}+\gamma,\qquad\psi_j:=\binom kj\alpha m^jz^{k-j}\quad(2\le j\le k-1).
\]
For $n\in\mathbb{Z}^{k-1}$ let $I(n;\tau)$ be the integral of $|g(\beta,\tau)|^{2u}e(-\beta_1n_1-\dots-\beta_{k-1}n_{k-1})$
over $\beta\in[0,1)^{k-1}$. It is the sum of $e(\tau\sigma_k)$ over those
$(v_1,\dots,v_u,v_1',\dots,v_u')\in\mathcal{V}^{2u}$ for which $\sigma_j=n_j$ for $1\le j\le k-1$, where
$\sigma_j:=\sum_{i\le u}(v_i^j-v_i'^{\,j})$. As $|\sigma_j|\le2uY^j$, it vanishes unless $|n_j|\le N_j:=\lceil2uY^j\rceil$
for all $j$; and $|g(\psi,\tau)|^{2u}$ is the sum of $I(n;\tau)\,e(\psi_1n_1+\dots+\psi_{k-1}n_{k-1})$ over
$n\in\mathbb{Z}^{k-1}$. For $1\le j\le k-1$ let $w_j$ and $V_j$ be the functions $w$ and $V$ of
Lemma~\ref{lem:Gweight} for $N=N_j$ and the number $A$ chosen above; this is possible, as $N_j\ge A$ for large $P$.
Since $w_j(n_j)=1$ whenever $I(n;\tau)\ne0$, the factors $w_j(n_j)$ may be inserted in the last sum, and we obtain
\begin{equation}\label{eq:Gkernel}
|g(\psi,\tau)|^{2u}=\int_{[0,1)^{k-1}}|g(\beta,\tau)|^{2u}\prod_{j=1}^{k-1}V_j(\psi_j-\beta_j)\,\mathrm{d}\beta .
\end{equation}

\emph{Step~4: a change of variable.} Let $m\in\mathcal{M}$ and $\gamma\in\mathbb{R}$, and for $\alpha\in\mathbb{R}$ and
$\beta\in\mathbb{R}^{k-1}$ put
\[
\Xi_m(\alpha,\beta;\gamma):=\sum_z\ \prod_{j=1}^{k-1}\bigl|V_j\bigl(\psi_j(\alpha;m,z,\gamma)-\beta_j\bigr)\bigr| .
\]
By \eqref{eq:Gkernel} with $\tau=\alpha m^k$, the sum of $|g_{m,z}(\alpha;\gamma)|^{2u}$ over $z$ is at most the
integral of $|g(\beta,\alpha m^k)|^{2u}\,\Xi_m(\alpha,\beta;\gamma)$ over $\beta\in[0,1)^{k-1}$. The function
$g(\beta,\tau)$ has period $1$ in $\tau$. We integrate over $\alpha\in\mathfrak{B}_m\subseteq[0,1)$ and substitute
$\alpha=(\tau+c)/m^k$, where $c$ is an integer with $0\le c<m^k$ and $0\le\tau<1$. With
$\alpha_{m,c}:=(\tau+c)/m^k$ this gives
\[
\int_{\mathfrak{B}_m}\sum_z|g_{m,z}(\alpha;\gamma)|^{2u}\,\mathrm{d}\alpha\le\frac1{m^k}\int_0^1\!\!\int_{[0,1)^{k-1}}
|g(\beta,\tau)|^{2u}\sum_{\substack{0\le c<m^k\\ \alpha_{m,c}\in\mathfrak{B}_m}}\Xi_m(\alpha_{m,c},\beta;\gamma)\,
\mathrm{d}\beta\,\mathrm{d}\tau .
\]
Let $\mathcal{J}$ be the integral of $|g(\beta,\tau)|^{2u}$ over $(\beta,\tau)\in[0,1)^k$. It is the number of
solutions of the system $\sigma_j=0$ $(1\le j\le k)$ in integers of $\mathcal{V}$; this system is invariant under
translations, so that $\mathcal{J}=J_{u,k}(2\lfloor Y\rfloor+1)\ll Y^{u+\varepsilon_1}$, by \cite[Theorem~1.1]{BDG2016},
as in the proof of Lemma~\ref{lem:Cminor}. Summing over $m$, we obtain
\begin{equation}\label{eq:Gcount}
\sum_{m\in\mathcal{M}}\int_{\mathfrak{B}_m}\sum_z|g_{m,z}(\alpha;\gamma)|^{2u}\,\mathrm{d}\alpha\le M^{-k}\,
\mathcal{J}\,\sup_{\tau,\beta}\,\mathcal{N}(\tau,\beta;\gamma),
\end{equation}
where
\[
\mathcal{N}(\tau,\beta;\gamma):=\sum_{m\in\mathcal{M}}\ \sum_{\substack{0\le c<m^k\\ \alpha_{m,c}\in\mathfrak{B}_m}}\
\sum_z\ \prod_{j=1}^{k-1}\bigl|V_j\bigl(\psi_j(\alpha_{m,c};m,z,\gamma)-\beta_j\bigr)\bigr| .
\]

\emph{Step~5: the pair $(m,z)$ is unique.} Fix $\tau\in[0,1)$, $\beta\in\mathbb{R}^{k-1}$ and $\gamma\in\mathbb{R}$. In
the remaining steps a \emph{triple} is a triple $(m,c,z)$ that occurs in the sum $\mathcal{N}(\tau,\beta;\gamma)$:
thus $m\in\mathcal{M}$, the integers $c$ and $z$ satisfy $0\le c<m^k$, $1\le z\le P$ and $m\nmid z$, and
$\alpha_{m,c}\in\mathfrak{B}_m$. We call a triple \emph{near} if
$\|\psi_j(\alpha_{m,c};m,z,\gamma)-\beta_j\|\le\xi_j$ for $1\le j\le k-1$. Let $(m,c,z)$ and $(m',c',z')$ be near
triples. We show that $m'=m$ and $z'=z$.

Put $\alpha:=\alpha_{m,c}$ and $\alpha':=\alpha_{m',c'}$, and $\xi_k:=0$. Then $\alpha m^k-\alpha'm'^k=c-c'$, and for
$1\le j\le k-1$ the number $\binom kj(\alpha m^jz^{k-j}-\alpha'm'^jz'^{\,k-j})$ differs from an integer by at most
$2\xi_j$, since the numbers $\gamma$ and $\beta_j$ cancel. On multiplying by $j!\,(k-j)!$ we find integers
$\mathfrak{a}_1,\dots,\mathfrak{a}_k$ with
\[
\bigl|k!\,(\alpha m^jz^{k-j}-\alpha'm'^jz'^{\,k-j})-\mathfrak{a}_j\bigr|\le2\,k!\,\xi_j\qquad(1\le j\le k).
\]
Let $h:=m'z-mz'$ and $\mathfrak{b}_j:=m'\mathfrak{a}_j-z'\mathfrak{a}_{j+1}$ for $1\le j\le k-1$. One has
\[
m'\cdot\alpha m^jz^{k-j}-z'\cdot\alpha m^{j+1}z^{k-j-1}=h\,\alpha m^jz^{k-j-1},
\]
while the corresponding expression with $\alpha'$, $m'$ and $z'$ in place of $\alpha$, $m$ and $z$ vanishes. As
$m'\le2M$, $z'\le P$ and $P\xi_{j+1}\le M\xi_j$, it follows that
\begin{equation}\label{eq:Gb}
\bigl|\mathfrak{b}_j-k!\,h\,\alpha m^jz^{k-j-1}\bigr|\le2\,k!\,(m'\xi_j+z'\xi_{j+1})\le6\,k!\,P^{\varepsilon_1}MY^{-j}\qquad
(1\le j\le k-1).
\end{equation}
In the same way $m\cdot h\alpha m^jz^{k-j-1}=z\cdot h\alpha m^{j+1}z^{k-j-2}$, so that for $1\le j\le k-2$
\[
|m\,\mathfrak{b}_j-z\,\mathfrak{b}_{j+1}|\le6\,k!\,P^{\varepsilon_1}M\,(mY^{-j}+zY^{-j-1})\le18\,k!\,P^{\varepsilon_1}M^2Y^{-j}.
\]
For $j\ge\ell$ the right hand side is at most $18\,k!\,P^{\varepsilon_1+2d-\ell(1-d)}$, which is smaller than $1$, by
\eqref{eq:Geps}. So $m\,\mathfrak{b}_j=z\,\mathfrak{b}_{j+1}$ for $\ell\le j\le k-2$. As $m$ is a prime that does not
divide $z$, this implies that $\mathfrak{b}_{k-1}=m^{k-1-\ell}B$ with an integer $B$. We divide \eqref{eq:Gb}, for
$j=k-1$, by $m^{k-1-\ell}>M^{k-1-\ell}$, and recall that $Y=P/M$:
\[
|k!\,h\,\alpha m^\ell-B|\le6\,k!\,P^{\varepsilon_1}M\cdot M^{k-1}P^{1-k}\cdot M^{-(k-1-\ell)}=Z_1 .
\]
Suppose that $h\ne0$. Then $q_1:=k!\,|h|\,m^\ell$ is a natural number, and $q_1\le Q_1$, because
$|h|\le\max\{m'z,mz'\}\le2MP$. Let $a_0/q_0$ be the fraction $\pm B/q_1$ in its lowest terms, the sign being that of
$h$. Then $|q_0\alpha-a_0|\le|q_1\alpha\mp B|\le Z_1$, so that $(a_0,q_0)\in\mathcal{Q}(\alpha)$. Now
$m\in\mathcal{M}(\alpha)$, because $\alpha\in\mathfrak{B}_m$; so $m\nmid q_0$. As $m^\ell$ divides $q_1$, it divides
$q_1/q_0$, which is the highest common factor of $q_1$ and $B$. Hence $B=m^\ell B_0$ with an integer $B_0$, and
\[
\bigl|k!\,|h|\,\alpha\mp B_0\bigr|\le Z_1m^{-\ell}\le6\,k!\,P^{\varepsilon_1}MP^{1-k}=QP^{-k},\qquad k!\,|h|\le2\,k!\,MP\le Q .
\]
When the fraction $\pm B_0/(k!\,|h|)$ is reduced to its lowest terms, these inequalities are preserved; so
$\alpha\in\mathfrak{M}(Q;P)$. This is impossible, because $\alpha\in\mathfrak{B}\subseteq\mathfrak{m}(Q)$. Hence
$h=0$, that is, $m'z=mz'$. As $m\nmid z$, the prime $m$ divides $m'$, which is a prime; so $m'=m$ and $z'=z$.

\emph{Step~6: the fibre.} Let $(m,c,z)$ and $(m,c',z)$ be near triples. We show that $c\equiv c'\pmod{m^{k-\nu}}$.
Here $\alpha_{m,c}-\alpha_{m,c'}=(c-c')/m^k$, so that
\[
\Bigl\|\binom kj\frac{(c-c')\,z^{k-j}}{m^{k-j}}\Bigr\|\le2\xi_j\qquad(1\le j\le k-1).
\]
Let $1\le i\le k-\nu$, and suppose that $m^{i-1}$ divides $c-c'$. For $j=k-i$ the number on the left is the distance
to the nearest integer of a rational number with denominator $m$ or $1$, and
$2\xi_j\le2P^{\varepsilon_1}Y^{-\nu}<1/(2M)\le1/m$, by \eqref{eq:Geps}. So that rational number is an integer. As the
prime $m$ exceeds $k$ and does not divide $z$, it follows that $m^i$ divides $c-c'$. By induction, $m^{k-\nu}$
divides $c-c'$. This is the first assertion of this step.

Consequently there are at most $4kP^2/T^2$ near triples. Indeed, by Step~5 they all have the same $m$ and $z$, and by
what has just been shown they are the triples $(m,c_0+tm^{k-\nu},z)$ for a fixed $c_0$ and certain integers $t$ that
are distinct modulo $m^\nu$. For these triples one has $\alpha_{m,c}=\alpha_{m,c_0}+t/m^\nu$, and
$|F(\alpha_{m,c})|\ge T$, because $\alpha_{m,c}\in\mathfrak{B}$. So the assertion follows from
Lemma~\ref{lem:Gfibre}: one has $k<m\le2M\le P$, and $a(y)=0$ when $m\mid y$; and if $\nu=2$, then $m^2>M^2\ge P$ and
$T^2\ge P^{1+d+2\varepsilon}\ge8k\,Pm\log P$.

\emph{Step~7: conclusion.} By Lemma~\ref{lem:Gweight}, each factor in $\mathcal{N}(\tau,\beta;\gamma)$ is at most
$5N_j$. If a triple is not near, then for some $j$ the factor is at most $5N_j(A/(2N_j\xi_j))^A$, and
$N_j\xi_j\ge P^{\varepsilon_1}$; so the factor is at most $5N_jP^{-\varepsilon_1A/2}\le5N_jP^{-k-3}$. There are at
most $(2M)^{k+1}P\le P^{k+2}$ triples in all. Together with Step~6 and the bound $T\le P$ this shows that
\[
\mathcal{N}(\tau,\beta;\gamma)\le\Bigl(\frac{4kP^2}{T^2}+1\Bigr)\prod_{j=1}^{k-1}5N_j\ll Y^{k(k-1)/2}\Bigl(\frac PT\Bigr)^2 .
\]
Now let $\alpha\in\mathfrak{B}$. We average \eqref{eq:Gprog} over $m\in\mathcal{M}(\alpha)$, use \eqref{eq:Gadm}, and
integrate over $\mathfrak{B}$. The primes $m\in\mathcal{M}(\alpha)$ are those with $\alpha\in\mathfrak{B}_m$. Hence,
by \eqref{eq:Gcount} and since the integral of $K^*$ is at most $L$,
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{2u}\,\mathrm{d}\alpha\le2^{2u-1}Y^{2u}\operatorname{meas}\mathfrak{B}
+\frac{2^{4u+1}M^{2u-1}L^{2u}}{Y\,\#\mathcal{M}}\cdot M^{-k}\,\mathcal{J}\,\sup_{\tau,\beta,\gamma}\mathcal{N}(\tau,\beta;\gamma).
\]
Here $Y^{2u}=P^{(1-d)k(k+1)}$. In the second term we insert the bounds for $\mathcal{J}$, for $\mathcal{N}$ and for
$\#\mathcal{M}$, and note that $2u-2-k=k^2-2$ and $\frac12k(k-1)+u=k^2$; it is
\[
\ll M^{k^2-2}\,Y^{k^2-1+\varepsilon_1}L^{2u+1}\Bigl(\frac PT\Bigr)^2=P^{k^2-1-d}\,Y^{\varepsilon_1}L^{2u+1}\Bigl(\frac PT\Bigr)^2
\ll P^{k(k+1)-k-1-d+\varepsilon}\Bigl(\frac PT\Bigr)^2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:Glevel}(ii)}]
We keep the notation of the preceding proof, with the same $\varepsilon_1$, and we may again suppose that $T\le P$.
The proof is changed in three places.

\emph{The primes.} For real $\alpha$ let $\mathcal{M}^\sharp(\alpha)$ be the set of the primes $m$ in
$\mathcal{M}(\alpha)$ such that $|F(\alpha+t/m)|<T$ for all integers $t$ with $m\nmid t$. By hypothesis,
$T^2\ge P^{2-d'+2\varepsilon}$, and the numbers $P\cdot P/M=P^{2-d}$ and $PM=P^{1+d}$ are at most $P^{2-d'}$. So
Lemma~\ref{lem:Gexc} applies for large $P$, and with \eqref{eq:Gadm} it shows that
\[
\#\mathcal{M}^\sharp(\alpha)\ge\tfrac12\#\mathcal{M}-2P^2/T^2\ge\tfrac12\#\mathcal{M}-2P^{d-2\varepsilon}\ge\tfrac14\#\mathcal{M}.
\]
Let $\mathfrak{B}_m^\sharp$ be the set of the $\alpha\in\mathfrak{B}$ with $m\in\mathcal{M}^\sharp(\alpha)$.

\emph{The residue classes.} If $d<\frac12$, let $\mathcal{Z}_m(\alpha)$ be empty for all $m\in\mathcal{M}$ and all
real $\alpha$. Let $d\ge\frac12$, so that $\nu=2$. For $m\in\mathcal{M}$ and real $\alpha$ let
$\mathcal{T}_m(\alpha)$ be the set of the residues $t$ modulo $m^2$ with $m\nmid t$ and $|F(\alpha+t/m^2)|\ge T$, and
let $\mathcal{Z}_m(\alpha)$ be the set of the residues $z$ modulo $m$, with $m\nmid z$, for which
\begin{equation}\label{eq:Gbadz}
\Bigl\|\frac{k\,t\,z^{k-1}}m\Bigr\|\le2\xi_1\qquad\text{for some }t\in\mathcal{T}_m(\alpha).
\end{equation}
By Lemma~\ref{lem:Gfibre}(ii), whose hypotheses hold as in Step~6, the set $\mathcal{T}_m(\alpha)$ has at most
$4kP^2/T^2$ elements. For a given $t$ with $m\nmid t$, the inequality in \eqref{eq:Gbadz} holds only if
$k\,t\,z^{k-1}\equiv u\pmod m$ for one of the at most $4\xi_1m+1\le9P^{\varepsilon_1}M/Y$ integers $u$ with
$|u|\le2\xi_1m$, and for each $u$ this congruence has at most $k-1$ solutions $z$ modulo $m$. Hence
\[
\#\mathcal{Z}_m(\alpha)\le36\,k^2P^{\varepsilon_1}\,\frac MY\Bigl(\frac PT\Bigr)^2 .
\]
In both cases the natural numbers $x\le P$ that are divisible by $m$ or lie in one of the classes of
$\mathcal{Z}_m(\alpha)$ number at most $(1+\#\mathcal{Z}_m(\alpha))(P/m+1)\le\Upsilon_1$, where $\Upsilon_1:=2Y$ if
$d<\frac12$ and $\Upsilon_1:=2Y+72\,k^2P^{\varepsilon_1}M(P/T)^2$ if $d\ge\frac12$. In Step~2 we treat all of them as
the multiples of $m$ were treated there. Then \eqref{eq:Gprog} holds with $\Upsilon_1^{2u}$ in place of $Y^{2u}$,
and with the sum restricted to the integers $z$ with $1\le z\le P$ for which $m\nmid z$ and the class of $z$ modulo
$m$ is not in $\mathcal{Z}_m(\alpha)$. Sums over $z$ now have this meaning; in particular, the triples of Steps~5
to~7 are now the triples $(m,c,z)$ with $m\in\mathcal{M}$, $0\le c<m^k$ and $\alpha_{m,c}\in\mathfrak{B}_m^\sharp$ in
which $z$ is such an integer for $\alpha=\alpha_{m,c}$. Steps~3 and~4 apply with $\mathfrak{B}_m^\sharp$ in place of
$\mathfrak{B}_m$. The sets $\mathfrak{B}_m^\sharp$ and the sets of the $\alpha$ for which a given class belongs to
$\mathcal{Z}_m(\alpha)$ are measurable: they are formed from $\mathfrak{B}_m$ and from finitely many sets of the
shape $\{\alpha:|F(\alpha+\rho)|\ge T\}$.

\emph{The fibre.} We show that there is at most one near triple. Let $(m,c,z)$ and $(m',c',z')$ be near triples. As
$\mathfrak{B}_m^\sharp\subseteq\mathfrak{B}_m$, Step~5 gives $m'=m$ and $z'=z$, and the first assertion of Step~6
gives $c'=c+tm^{k-\nu}$ with an integer $t$. Suppose that $c'\ne c$. Then $t\not\equiv0\pmod{m^\nu}$, because
$0\le c,c'<m^k$. Put $\alpha:=\alpha_{m,c}$. Then $\alpha_{m,c'}=\alpha+t/m^\nu$, and $|F(\alpha+t/m^\nu)|\ge T$,
because $\alpha_{m,c'}\in\mathfrak{B}$. If $\nu=1$, or if $\nu=2$ and $m\mid t$, this point is $\alpha+t_1/m$ with an
integer $t_1$ that is not divisible by $m$; this is impossible, because $m\in\mathcal{M}^\sharp(\alpha)$. So $\nu=2$
and $m\nmid t$, and the class of $t$ modulo $m^2$ belongs to $\mathcal{T}_m(\alpha)$. Both triples are near; for
$j=1$ this gives
\[
\Bigl\|\frac{k\,t\,z^{k-1}}m\Bigr\|=\bigl\|\psi_1(\alpha_{m,c'};m,z,\gamma)-\psi_1(\alpha_{m,c};m,z,\gamma)\bigr\|\le2\xi_1 .
\]
So the class of $z$ modulo $m$ belongs to $\mathcal{Z}_m(\alpha)$, which is excluded. Hence $c'=c$.

\emph{Conclusion.} As in Step~7, it follows that $\mathcal{N}(\tau,\beta;\gamma)\le(1+P^{-1})\prod_{j<k}5N_j\ll
Y^{k(k-1)/2}$. We average the modified inequality \eqref{eq:Gprog} over $m\in\mathcal{M}^\sharp(\alpha)$ and
integrate over $\mathfrak{B}$. This gives
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{2u}\,\mathrm{d}\alpha\le2^{2u-1}\Upsilon_1^{2u}\operatorname{meas}\mathfrak{B}
+O\bigl(P^{k(k+1)-k-1-d+\varepsilon}\bigr),
\]
by the computation at the end of the preceding proof, without the factor $(P/T)^2$. If $d<\frac12$, then
$\Upsilon_1=2\Upsilon$. If $d\ge\frac12$, then $Y\le M$ and $P/T\ge1$, so that
$\Upsilon_1\le74\,k^2P^{\varepsilon_1}M(P/T)^2\le\Upsilon$ for large $P$.
\end{proof}

\subsubsection{The minor arcs, level by level}\label{ss:Glevels}
We return to the situation of Appendix~\ref{s:appC}: $k\ge6$, the pair $(\Psi^\circ,\tau^\circ)$, the number $c_0$,
the parameters and the function $\underline{S}$ are as there, and $\mathcal{G}_{z_0}$ is the potential with switch
point $z_0$ of Definition~\ref{def:Cpot}. In Proposition~\ref{prop:Cmixed} the two factors $\mathscr{F}^t$ and $f^s$
are separated by H\"older's inequality on all of $\mathfrak{m}(P)$. Here we separate them on each of the sets on which
$|f|$ is of a given size $P^{1-\lambda}$, and on the arcs of height greater than $P^{1+d}$ we have the choice between
Lemma~\ref{lem:Cminor} and the two parts of Proposition~\ref{prop:Glevel}. On the arcs of height between $P$ and
$P^{1+d}$ we use a bound for $\mathscr{F}$ of Weyl type.

\begin{proposition}\label{prop:Gmixed}
Let $t$ and $s$ be integers with $1\le t<k(k+1)$ and $s>2k$, and put $\omega:=t/(k(k+1))$ and $v:=s/(1-\omega)$. Let
$d$, $\ell$, $\nu$ and $d'=\min\{d,1-d\}$ be as in \S\textup{\ref{ss:Gmean}}, with \eqref{eq:Gell}. Suppose that for
some $\delta_0$ and $\varepsilon_2$ as in \eqref{eq:Aparams} there are $z_0\in[c_0,\frac1{10})$ with
\eqref{eq:Cswitch} and $z_*\in(c_0,\tau^\circ)$ with the following properties, in which
$\mathcal{G}=\mathcal{G}_{z_0}$,
\begin{align*}
g_0(\lambda)&:=\omega+\lambda\bigl(s-(1-\omega)\,k\,\mathcal{G}(\lambda)\bigr),\\
g_1(\lambda)&:=\omega\,(1+d)+\lambda\bigl(s-2\omega-(1-\omega)\,k\,\mathcal{G}(\lambda)\bigr),\\
g_2(\lambda)&:=t\,d+\lambda\bigl(s-k\,\mathcal{G}(\lambda)\bigr),\\
g_1^\sharp(\lambda)&:=\omega\,(1+d)+\lambda\bigl(s-(1-\omega)\,k\,\mathcal{G}(\lambda)\bigr),\\
g_2^\sharp(\lambda)&:=g_2(\lambda)\quad(d<\tfrac12),\qquad
g_2^\sharp(\lambda):=t\,(1-d)+\lambda\bigl(s-2t-k\,\mathcal{G}(\lambda)\bigr)\quad(d\ge\tfrac12),
\end{align*}
and $E_r:=\sup_{\lambda\ge z_*}\lambda(k\,\mathcal{G}(\lambda)-r)$ for real $r$, and in which $\delta$ is a positive
number:
\begin{enumerate}
\item[\textup{(a)}] for each $\lambda\ge z_*$ one of these three statements is true: first,
$g_0(\lambda)\ge\delta$; secondly, $g_1(\lambda)\ge\delta$ and $g_2(\lambda)\ge\delta$, and
$\lambda\le\frac12(1-d)-\delta$ if $d\ge\frac12$; thirdly, $g_1^\sharp(\lambda)\ge\delta$ and
$g_2^\sharp(\lambda)\ge\delta$, and $\lambda\le\frac12d'-\delta$;
\item[\textup{(b)}] $t\min\{\frac1k,\frac12(1-d)\}\ge\max\{E_s,0\}+\delta$;
\item[\textup{(c)}] $\frac12(k-1)\,\omega\ge(1-\omega)\max\{E_v,0\}+\delta$, or $t/(2k)\ge\max\{E_s,0\}+\delta$.
\end{enumerate}
Then there is a number $\delta'>0$, depending on $k$, $t$, $s$, $d$ and $\delta$ only, with the following property.
If $\gamma$ and $\varepsilon$ satisfy \eqref{eq:Aparams} and are sufficiently small in terms of $k$, $t$, $s$, $d$,
$\delta$ and $\mathcal{G}(z_*)$, and if $\eta$ is sufficiently small, then
\[
\int_{\mathfrak{m}(P^{1/2})}|\mathscr{F}(\alpha)|^t|f(\alpha)|^s\,\mathrm{d}\alpha\ll P^{t+s-k-\delta'} .
\]
\end{proposition}

These numbers are the savings that Lemma~\ref{lem:Cminor} and the two parts of Proposition~\ref{prop:Glevel}
provide on the set where $|f|$ is about $P^{1-\lambda}$, as the proof will show. With
$B:=k\lambda\,\mathcal{G}(\lambda)$, so that this set has measure at most $P^{-k+B}$, one has
$g_0(\lambda)=\omega(1+B)+s\lambda-B$, the numbers $g_1(\lambda)$ and $g_2(\lambda)$ are
$\omega(1+d-2\lambda+B)+s\lambda-B$ and $td+s\lambda-B$, and $g_1^\sharp(\lambda)=\omega(1+d+B)+s\lambda-B$; when
$d\ge\frac12$, one has $g_2^\sharp(\lambda)=t(1-d-2\lambda)+s\lambda-B$. Thus $g_1^\sharp=g_1+2\omega\lambda$, and
$g_2^\sharp\le g_2$. Condition \eqref{eq:Ccond} of Proposition~\ref{prop:Cmixed} is the statement that $g_0(\lambda)$
is positive for all $\lambda\ge z_*$, since $g_0(\lambda)=\omega-(1-\omega)\lambda(k\,\mathcal{G}(\lambda)-v)$. The
conditions with $g_1^\sharp$ and $g_2^\sharp$ are those of \cite[\S B.2]{Dav2026c} for the singleton estimate.

\begin{proof}
By Lemma~\ref{lem:Cpot}, Lemma~\ref{lem:Apot} applies to $\mathcal{G}$ with $u=c_0$. Put
\begin{gather*}
s_0:=\max\{v,\ k\,\mathcal{G}(z_*)\},\qquad\delta_1:=\min\{\delta,\tfrac12\omega,td'\},\\
\kappa:=\tfrac1{16}\delta_1,\qquad\varpi:=\frac{\delta_1}{4s},\qquad\varepsilon_7:=\frac{\kappa}{2t} .
\end{gather*}
We suppose that $(4k+s_0)\gamma+2\varepsilon\le\frac14\kappa$, and that $\eta$ is so small that
Lemma~\ref{lem:Apot}(iii) holds, that Proposition~\ref{prop:Csmooth} holds with this $\kappa$ and with each of $s$, $v$
and $s_0$ in place of $s$, and that $\eta<d$. Note that $E_{s_0}\le0$, because $\mathcal{G}$ is nonincreasing, and
that $2k<s\le v\le s_0$. Let $Q_d:=P^{1+d+\varepsilon_7}$. For large $P$ one has $P<Q_d\le Q_1$, with
$Q_1=\frac12P^{k/2}R^{-k}$ as in Proposition~\ref{prop:Csmooth}. The set $\mathfrak{m}(P^{1/2})$ is the union of
$\mathfrak{m}(Q_d)$, of $\mathfrak{M}(Q_d;P)\setminus\mathfrak{M}(P;P)$ and of
$\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{1/2};P)$.

\emph{The measure of the level sets.} For $\lambda\ge0$ let $\mathfrak{E}(\lambda)$ be the set of the
$\alpha\in\mathfrak{m}(Q_d)$ with $|f(\alpha)|\ge P^{1-\lambda}$, and put $b(\lambda):=k\lambda\,\mathcal{G}(\lambda)$
for $\lambda\ge z_*$ and $b(\lambda):=s_0\lambda$ for $0\le\lambda<z_*$. Then
\begin{equation}\label{eq:Gmeas}
\operatorname{meas}\mathfrak{E}(\lambda)\ll P^{-k+b(\lambda)+2\kappa}\qquad(\lambda\ge0).
\end{equation}
For $\lambda\ge z_*$ this follows from Lemma~\ref{lem:Apot}(iii), applied with $x=1$ and with the indicator function
of $\mathcal{A}(P,R)$: the set of all $\alpha\in\mathbb{T}$ with $|f(\alpha)|\ge P^{1-\lambda}$ has measure at most
$P^{-k}D(P,P^\lambda)\le P^{-k+4k\gamma+2\varepsilon+k\lambda\mathcal{G}(\lambda)}$, because
$\lambda\ge z_*>c_0\ge\gamma c_0$. For $\lambda<z_*$ we use the moment of order $s_0$: by
Proposition~\ref{prop:Csmooth} its integral over $\mathfrak{m}(Q_d)$ is $\ll P^{s_0-k+2\kappa}$, as $E_{s_0}\le0$, and
it is at least $P^{s_0(1-\lambda)}\operatorname{meas}\mathfrak{E}(\lambda)$.

\emph{Arcs of height greater than $P^{1+d}$.} Let $I:=\lceil1/(2\varpi)\rceil$ and $\lambda_i:=i\varpi$. For
$1\le i\le I$ let $\mathfrak{U}_i$ be the set of the $\alpha\in\mathfrak{m}(Q_d)$ with
$P^{1-\lambda_i}\le|f(\alpha)|\le P^{1-\lambda_{i-1}}$, and let $\mathfrak{U}_0$ be the set of the
$\alpha\in\mathfrak{m}(Q_d)$ with $|f(\alpha)|\le P^{1-\lambda_I}$. These sets cover $\mathfrak{m}(Q_d)$, as
$|f|\le P$. On $\mathfrak{U}_0$ we have $|f|\le P^{1/2}$, and by H\"older's inequality and Lemma~\ref{lem:Cminor},
\[
\int_{\mathfrak{U}_0}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\le P^{s/2}\Bigl(\int_{\mathfrak{m}(P)}|\mathscr{F}|^{k(k+1)}\,
\mathrm{d}\alpha\Bigr)^{\omega}\ll P^{s/2+t-\omega(k+1)+\kappa}\le P^{t+s-k-1/2+\kappa},
\]
because $\frac12s-k\ge\frac12$. Now let $1\le i\le I$, and write $\lambda:=\lambda_i$. Then
$\mathfrak{U}_i\subseteq\mathfrak{E}(\lambda)$, and $|f|^s\le P^{s(1-\lambda)+s\varpi}$ on $\mathfrak{U}_i$. By
H\"older's inequality, Lemma~\ref{lem:Cminor} and \eqref{eq:Gmeas},
\begin{equation}\label{eq:Gopt0}
\int_{\mathfrak{U}_i}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{s(1-\lambda)+s\varpi}\,P^{\omega(k(k+1)-k-1)+\kappa}\,
P^{(1-\omega)(-k+b(\lambda)+2\kappa)}\le P^{t+s-k-G_0+s\varpi+3\kappa},
\end{equation}
where $G_0:=\omega+s\lambda-(1-\omega)\,b(\lambda)$. Alternatively, suppose that $\lambda\le\frac12(1-d)-\varepsilon_7$
if $d\ge\frac12$. Then Proposition~\ref{prop:Glevel}(i) applies with $F=f$, with $T=P^{1-\lambda}$ and with
$\varepsilon_7$ in place of $\varepsilon$; the set $\mathfrak{B}$ is then $\mathfrak{E}(\lambda)$. With
\eqref{eq:Gmeas} it gives
\[
\int_{\mathfrak{E}(\lambda)}|\mathscr{F}|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+2\lambda+\varepsilon_7}
+P^{(1-d)k(k+1)-k+b(\lambda)+2\kappa},
\]
and then H\"older's inequality gives, in the same way,
\begin{equation}\label{eq:Gopt1}
\int_{\mathfrak{U}_i}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{t+s-k+s\varpi+3\kappa}\bigl(P^{-G_1}+P^{-G_2}\bigr),
\end{equation}
where $G_1:=\omega(1+d-2\lambda)+s\lambda-(1-\omega)\,b(\lambda)$ and $G_2:=td+s\lambda-b(\lambda)$. Finally suppose
that $\lambda\le\frac12d'-\varepsilon_7$. Then Proposition~\ref{prop:Glevel}(ii) applies in the same way. Its second
term is $\Upsilon^{k(k+1)}\operatorname{meas}\mathfrak{E}(\lambda)$ with $\Upsilon=P^{1-d}$ if $d<\frac12$ and
$\Upsilon=P^{d+2\lambda+\varepsilon_7}$ if $d\ge\frac12$, and H\"older's inequality gives
\begin{equation}\label{eq:Gopt2}
\int_{\mathfrak{U}_i}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{t+s-k+s\varpi+3\kappa}\bigl(P^{-G_1^\sharp}+P^{-G_2^\sharp}\bigr),
\end{equation}
where
\[
G_1^\sharp:=\omega(1+d)+s\lambda-(1-\omega)\,b(\lambda),
\]
and where $G_2^\sharp:=G_2$ if $d<\frac12$, and $G_2^\sharp:=t(1-d-2\lambda)+s\lambda-b(\lambda)$ if $d\ge\frac12$;
note that $t\varepsilon_7=\frac12\kappa$.

We show that for each $i$ one of the three bounds applies with exponents at least $\delta_1$: that is,
$G_0\ge\delta_1$, or $\min\{G_1,G_2\}\ge\delta_1$, or $\min\{G_1^\sharp,G_2^\sharp\}\ge\delta_1$, with $\lambda$ in the
range of the bound in the last two cases. If $\lambda\ge z_*$, then these five numbers are $g_0(\lambda)$,
$g_1(\lambda)$, $g_2(\lambda)$, $g_1^\sharp(\lambda)$ and $g_2^\sharp(\lambda)$, and this is hypothesis~(a), since
$\varepsilon_7\le\delta$. Let $\lambda<z_*$. Then the five numbers are affine functions of $\lambda$ on $[0,z_*]$,
and their values at $\lambda=0$ are $\omega$, $\omega(1+d)$, $td$, $\omega(1+d)$ and either $td$ or $t(1-d)$; all of
these are at least $\min\{\omega,td'\}$. If $s_0=v$, then $G_0=\omega$ for all these $\lambda$, because
$(1-\omega)v=s$. If $s_0=k\,\mathcal{G}(z_*)$, the values at $\lambda=z_*$ are $g_0(z_*)$, \dots, $g_2^\sharp(z_*)$.
An affine function is at least the smaller of its values at the ends of an interval. So the alternative of~(a) that
holds at $z_*$ gives the corresponding alternative for $\lambda<z_*$, with $\min\{\omega,td',\delta\}$ in place of
$\delta$, and $\lambda<z_*$ is in the range of the bound. As $s\varpi+3\kappa<\frac12\delta_1$ and $I\ll1$, we
conclude from \eqref{eq:Gopt0}, \eqref{eq:Gopt1}, \eqref{eq:Gopt2} and the bound for $\mathfrak{U}_0$ that
\[
\int_{\mathfrak{m}(Q_d)}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{t+s-k-\delta_1/2} .
\]

\emph{Arcs of height between $P$ and $P^{1+d}$.} Let $P<Q\le Q_d$ and $\alpha\in\mathfrak{N}(Q;P)$, let $a$ and $q$ be
coprime with $q\le Q$ and $|q\alpha-a|\le QP^{-k}$, and put $\beta:=\alpha-a/q$. By \textup{(A3)} of
\S\ref{ss:arcs} we have $\frac12Q<q\,(1+P^k|\beta|)\le2Q$, and, as in the proof of Lemma~\ref{lem:Cmajor},
\cite[Theorems~4.1 and~4.2 and Lemma~2.8]{Vau1997} give
\[
\mathscr{F}(\alpha)\ll Q^{1/2+\varepsilon_7}+PQ^{-1/k}\ll P^{1-\varrho+3\varepsilon_7},\qquad
\varrho:=\min\bigl\{\tfrac1k,\tfrac12(1-d)\bigr\},
\]
because $Q^{1/2+\varepsilon_7}\le P^{(1+d+\varepsilon_7)(1/2+\varepsilon_7)}\le P^{(1+d)/2+3\varepsilon_7}$. Together
with Proposition~\ref{prop:Csmooth} for the moment of order $s$, and with hypothesis~(b), this gives
\[
\int_{\mathfrak{N}(Q;P)}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{t(1-\varrho+3\varepsilon_7)}\,P^{s-k+\max\{E_s,0\}+\kappa}
\le P^{t+s-k-\delta+3\kappa} .
\]
The set $\mathfrak{M}(Q_d;P)\setminus\mathfrak{M}(P;P)$ is contained in the union of $O(L)$ sets
$\mathfrak{N}(2^{-j}Q_d;P)$ with $2^{-j}Q_d>P$.

\emph{Arcs of height between $P^{1/2}$ and $P$.} Let $P^{1/2}<Q\le P$. If the first alternative of~(c) holds, the
argument in the proof of Proposition~\ref{prop:Cmixed} gives
\[
\int_{\mathfrak{N}(Q;P)}|\mathscr{F}^tf^s|\,\mathrm{d}\alpha\ll P^{t+s-k+(1-\omega)(\max\{E_v,0\}+\kappa)}Q^{-(k-1)\omega}\le
P^{t+s-k-\delta+\kappa} .
\]
If the second alternative holds, we use the bound $\mathscr{F}(\alpha)\ll PQ^{-1/k}\le P^{1-1/(2k)}$ of
Lemma~\ref{lem:Cmajor} and Proposition~\ref{prop:Csmooth} for the moment of order $s$, as in the preceding
paragraph, and obtain the same bound. The set $\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{1/2};P)$ is contained in the
union of $O(L)$ sets $\mathfrak{N}(2^{-j}P;P)$ with $2^{-j}P>P^{1/2}$. The proposition follows, with
$\delta':=\frac14\delta_1$.
\end{proof}

\begin{theorem}\label{thm:Gmixed}
Let $t$ and $s$ be integers with $1\le t<k(k+1)$, $s>2k$ and $t+s\ge4k+1$, and suppose that the hypotheses of
Proposition~\textup{\ref{prop:Gmixed}} on $d$, $z_0$ and $z_*$ hold.

\textup{(i)} The conclusions of Theorem~\textup{\ref{thm:Cmixed}} hold for $t$ and $s$. In particular $G(k)\le t+s$.

\textup{(ii)} Suppose in addition that $t=2t'$ and $s=2s'$ with natural numbers $t'$ and $s'$, and that
$s'>2\lfloor k/2\rfloor+4$. Then the conclusions of Theorem~\textup{\ref{thm:Calmost}} hold for $t'$ and $s'$; in
particular $G^+(k)\le t'+s'$ when $k$ is not a power of $2$.
\end{theorem}
\begin{proof}
The proofs of Theorems~\ref{thm:Cmixed} and~\ref{thm:Calmost} use Proposition~\ref{prop:Cmixed} only through the
bound $P^{t+s-k-\delta/2}$ for the integral of $|\mathscr{F}^tf^s|$ over $\mathfrak{m}(P^{1/2})$, with some
$\delta>0$. Proposition~\ref{prop:Gmixed} supplies such a bound. The other hypotheses of those theorems hold: one has
$s>2k\ge2\lfloor k/2\rfloor+4$, and in~(ii) the inequality $t+s\ge4k+1$ gives $t'+s'>2k$.
\end{proof}

\begin{corollary}\label{cor:Gvw}
Let $(\Psi^\circ,\tau^\circ)$ be formed with the tables of \cite{VW2000}, and let $d=0.599999$ for $k=7$ and
$d=0.666666$ for $8\le k\le14$. Then the hypotheses of Theorem~\textup{\ref{thm:Gmixed}(ii)} hold for
\[
(k,t',s')=(7,4,11),\ (8,5,13),\ (9,4,17),\ (10,3,21),
\]
\[
(11,5,23),\ (12,5,26),\ (13,4,30),\ (14,4,33).
\]
Consequently the assertions of Theorem~\textup{\ref{thm:Gmain}} hold.
\end{corollary}
\begin{proof}
In all these cases $t:=2t'$ and $s:=2s'$ satisfy $1\le t<k(k+1)$, $s>2k$ and $t+s\ge4k+1$, one has
$s'>2\lfloor k/2\rfloor+4$, and \eqref{eq:Gell} holds: for $k=7$ one has $\ell=3$ and $7d<5$, and for $k\ge8$ one
has $\ell=4$ and $9d<6$.
Conditions \textup{(a)}, \textup{(b)} and \textup{(c)} of Proposition~\ref{prop:Gmixed} and condition
\eqref{eq:Cswitch} are verified in \S\ref{ss:Gnum}, with the switch points $z_0$ of Table~\ref{tab:Gverif}, for all
$\delta_0$ and $\varepsilon_2$ that satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}, for every
$z_*\in(c_0,\tau^\circ)$, and with a positive number $\delta$. The bounds for $G^+(k)$, and the number $\ell$ for
$k=8$, are the numbers $t'+s'$.
\end{proof}

\subsubsection{Numerical values}\label{ss:Gnum}
The functions $g_0$, $g_1$, $g_2$, $g_1^\sharp$ and $g_2^\sharp$ of Proposition~\ref{prop:Gmixed} do not increase,
and the numbers $E_r$ do not decrease, when $\mathcal{G}$ is replaced by a larger function. So the computation of
\S\ref{ss:Cnum} serves here as well. Let $\sigma$, $H$, the points $\zeta_i$ and, for a switch point
$z_0=\zeta_{i_0}$, the numbers $\hat{\mathcal{G}}_i$ be as there, and suppose that \eqref{eq:Csmallpar} holds, so that
$\mathcal{G}_{z_0}(\lambda)\le\hat{\mathcal{G}}_i$ for $\lambda\in[\zeta_i,\zeta_{i+1})$, by Lemma~\ref{lem:Ccells}.
For a cell $[\zeta_i,\zeta_{i+1})$ and a real number $c$ we have
\[
\lambda\bigl(c-k\,\mathcal{G}_{z_0}(\lambda)\bigr)\ge\zeta\,\bigl(c-k\hat{\mathcal{G}}_i\bigr)\qquad(\zeta_i\le\lambda<\zeta_{i+1}),
\]
where $\zeta:=\zeta_i$ if the bracket on the right is nonnegative and $\zeta:=\zeta_{i+1}$ otherwise; and the same
holds with $(1-\omega)\,k\,\mathcal{G}_{z_0}$ and $(1-\omega)\,k\hat{\mathcal{G}}_i$. This gives lower bounds for the
five functions on the cell. Let $\hat g_i$ be the largest of the following numbers: the lower bound for $g_0$; the
smaller of the lower bounds for $g_1$ and $g_2$, provided that $d<\frac12$ or
$\zeta_{i+1}\le\frac12(1-d)-10^{-6}$; and the smaller of the lower bounds for $g_1^\sharp$ and $g_2^\sharp$, provided
that $\zeta_{i+1}\le\frac12d'-10^{-6}$; and let $\hat g_i'$ be the larger of the first two of these numbers, the second
being admitted under the same proviso. On $[\zeta_{\mathrm{end}},\infty)$ one has $\mathcal{G}_{z_0}=\Psi^\circ$ and
$g_0(\lambda)=\omega-(1-\omega)\lambda(k\Psi^\circ(\lambda)-v)$; the supremum of the concave function
$\lambda(k\Psi^\circ(\lambda)-v)$ over this range is found as in \S\ref{ss:Cnum}. Finally let $\hat E_r$ be the
number $\hat E$ of \S\ref{ss:Cnum} with $r$ in place of $v$, for $r=s$ and $r=v$, so that $E_r\le\hat E_r$. Then
condition~\textup{(a)} holds, with $\delta=10^{-6}$ or less, if the numbers $\hat g_i$ and the lower bound for $g_0$
beyond the last cell are positive; if the numbers $\hat g_i'$ are positive as well, then for each $\lambda$ the first
or the second alternative of~\textup{(a)} holds. Conditions \textup{(b)} and \textup{(c)} hold if
the numbers
\begin{gather*}
t\min\bigl\{\tfrac1k,\tfrac12(1-d)\bigr\}-\max\{\hat E_s,0\},\\
\max\Bigl\{\tfrac12(k-1)\,\omega-(1-\omega)\max\{\hat E_v,0\},\ \frac t{2k}-\max\{\hat E_s,0\}\Bigr\}
\end{gather*}
are positive. As in \S\ref{ss:Cnum}, the computation on the cells is carried out in double precision arithmetic with
directed rounding, and the remaining inequalities are decided in exact rational arithmetic.

Table~\ref{tab:Gverif} lists the results for the cases of Corollary~\ref{cor:Gvw}, with $t=2t'$ and $s=2s'$. In
every row the lower bound for $g_0$ beyond the last cell exceeds $0.8$, and the number in the column \textup{(a$'$)}
is positive, so that for each $\lambda$ the first or the second alternative of~\textup{(a)} holds, and part~(ii) of
Proposition~\ref{prop:Glevel} is not needed.

\begin{table}[ht]
\caption{The verification of the conditions of Proposition~\ref{prop:Gmixed} for Corollary~\ref{cor:Gvw}, with the
tables of \cite{VW2000} and with $d$ as in that corollary. The column headed \textup{(a)} gives the least of the
numbers $\hat g_i$, and $\lambda$ is the left end of the cell on which it is attained; the column headed
\textup{(a$'$)} gives the least of the numbers $\hat g_i'$; the columns headed \textup{(b)} and \textup{(c)} give the
two numbers displayed in \S\ref{ss:Gnum}; the last column gives
$\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$. The numbers are rounded downwards, except those in the
column $k\hat{\mathcal{G}}_0$, which are rounded upwards. In each row $t=2t'$ and $s=2s'$ for a case $(k,t',s')$ of that
corollary.}\label{tab:Gverif}
\begin{tabular}{@{}rrrcccccccc@{}}
\toprule
$k$ & $t$ & $s$ & $z_0$ & $k\hat{\mathcal{G}}_0$ & \textup{(a)} & \textup{(a$'$)} & $\lambda$ & \textup{(b)} & \textup{(c)} & \eqref{eq:Cswitch}\\
\midrule
7 & 8 & 22 & 0.06567 & 32.105 & 0.07111 & 0.05251 & 0.0609 & 0.718 & 0.271 & 0.02193\\
8 & 10 & 26 & 0.08300 & 38.104 & 0.04447 & 0.02830 & 0.0537 & 0.759 & 0.299 & 0.01005\\
9 & 8 & 34 & 0.07963 & 44.361 & 0.01870 & 0.01192 & 0.0312 & 0.603 & 0.226 & 0.01837\\
10 & 6 & 42 & 0.09255 & 50.401 & 0.00317 & 0.00084 & 0.0214 & 0.437 & 0.157 & 0.00386\\
11 & 10 & 46 & 0.09459 & 56.610 & 0.03625 & 0.03285 & 0.0218 & 0.703 & 0.288 & 0.00075\\
12 & 10 & 52 & 0.09738 & 62.821 & 0.02170 & 0.01919 & 0.0195 & 0.654 & 0.267 & 0.00068\\
13 & 8 & 60 & 0.09530 & 69.044 & 0.01121 & 0.00985 & 0.0154 & 0.503 & 0.201 & 0.00211\\
14 & 8 & 66 & 0.09604 & 75.230 & 0.00330 & 0.00225 & 0.0129 & 0.468 & 0.187 & 0.00320\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Remarks}\label{ss:Gremarks}
\begin{remark}\label{rem:Gsearch}
The pairs $(t,s)$, the numbers $d$ and the switch points of Table~\ref{tab:Gverif} were found by a search with cells
of relative width $10^{-4}$, over the values $d=0.499999$, $0.599999$ and $0.666666$ (as far as \eqref{eq:Gell}
permits), over a grid of switch points of relative step $0.004$ in $[0.05,\frac1{10})$ and over a range of values of
$t$, followed by a search near the best switch point with the cells of \S\ref{ss:Cnum}. The search is not part of the
program, and the proofs do not use it. It also found cases of Theorem~\ref{thm:Gmixed}(i) that lower the bounds for
$G(k)$ of Appendices~\ref{s:appendix}--\ref{s:appE} by $1$ or~$2$ for $7\le k\le16$; the later sections improve these
bounds further, and we do not state them.
\end{remark}

\begin{remark}\label{rem:Gdav}
The estimate of \cite[Appendix~B.1]{Dav2026c} is more general than Proposition~\ref{prop:Glevel}: it is stated for
number fields, the modulus $m$ is a product of a fixed number of primes, which weakens the condition that takes the
place of \eqref{eq:Gell}, and every $d<1$ is admitted, the fibres modulo higher powers of $m$ being treated by Weyl
differencing, with a smaller range for $T$. In our setting $d$ is restricted by $2d<\ell(1-d)$, in Step~5, and by
\eqref{eq:Gell}, in Step~1, which for $k=7$ give $d<\frac35$, and by $d<\nu(1-d)$ with $\nu\le2$, in Step~6: for
$d\ge\frac23$ the complete sums to the modulus $m^3$ are too long for Lemma~\ref{lem:Gfibre}. The last restriction is
removed in \S\ref{s:appJ}, for a single prime, and products of primes are treated in \S\ref{s:appM}.
\end{remark}

\subsection{Level sets of the smooth Weyl sum: longer fibres}\label{s:appJ}
In \S\ref{s:appG} the moment of order $k(k+1)$ of the classical Weyl sum is estimated on the sets on which the
smooth Weyl sum is large, by means of a prime $m$ of size $P^d$, and $d<\frac23$ is required there. The restriction
arises in Step~6 of the proof of Proposition~\ref{prop:Glevel}. The points of the torus that share the coefficients
of the polynomials $\alpha(z+mv)^k$ in $v$ form a fibre: they are the points $\alpha+t/m^\nu$, where $\nu$ is the least
integer with $d<\nu(1-d)$, and one has to bound the number of the points of a fibre at which the smooth sum is large.
For $\nu\le2$ this is done in Lemma~\ref{lem:Gfibre}, by means of the sums of $e(by^k/m^2)$ over $y\le P$. For
$d\ge\frac23$ one has $\nu\ge3$, and the complete sums to the modulus $m^\nu$ are longer than $P$. Davidson
\cite[Appendix~B.1]{Dav2026c} treats the differences of large conductor on a fibre by Weyl differencing, which
restricts the size $T$ of the smooth sum to a smaller range. In this section we carry this out for a single prime
$m$. A Weyl shift by a multiple of $m$ lowers the modulus of the sum by the factor $m$, and after $\nu-2$ such steps
the sums are of the kind that occurs in Lemma~\ref{lem:Gfibre} (Lemma~\ref{lem:Jweyl}). This gives the two estimates of
Proposition~\ref{prop:Glevel} for every $d<1$ that the analogue of \eqref{eq:Gell} admits, when
$T\ge P^{1-\sigma+\varepsilon}$ with $\sigma=(1-d)/2^{\nu-1}$ (Proposition~\ref{prop:Jlevel}). The levels that decide the
bounds lie in this range. The later sections use these estimates, and they give $G^+(15)\le40$.

\subsubsection{Results}\label{ss:Jresults}
\begin{theorem}\label{thm:Jmain}
One has $G^+(15)\le40$.
\end{theorem}

The bound before was $G^+(15)\le41$ (Theorem~\ref{thm:Aalmost}). The theorem follows from Theorem~\ref{thm:Jmixed}
below, with the table of \cite{VW2000} and $d=0.777777$ (Corollary~\ref{cor:Jcases}); a larger $d$ is excluded by
\eqref{eq:Jell}. It rests on that table and on Part~24 of the program (\S\ref{ss:Jprog}), and it depends on part~(ii)
of Proposition~\ref{prop:Jlevel}, the singleton estimate (\S\ref{ss:Jnum}). In the form of
Theorem~\ref{thm:Gmixed}(i), Theorem~\ref{thm:Jmixed} gives bounds for $G(k)$ as well; the later sections give smaller
ones.

\subsubsection{Sums to a prime power modulus}\label{ss:Jsums}
\begin{lemma}\label{lem:Jweyl}
Let $m$ be a prime with $m>k$, let $P$ be a real number with $m\le P\le m^2$, let $j$ be an integer with
$2\le j\le k$, and let $b$ be an integer with $m\nmid b$. Let $\mathcal{I}\subseteq[1,P]$ be an interval. Then
\[
\Bigl|\sum_{\substack{y\in\mathcal{I}\\ m\nmid y}}e\Bigl(\frac{by^k}{m^j}\Bigr)\Bigr|\le20\,k\,P^{1-\theta}\,(m\log P)^{\theta},
\qquad\theta:=2^{2-j}.
\]
\end{lemma}
\begin{proof}
For an integer $h$ and a function $\varphi$ on $\mathbb{Z}$ write $\Delta_h\varphi(y):=\varphi(y+h)-\varphi(y)$. Let
$0\le i\le k$, and let $h_1,\dots,h_i$ be integers. The number $\Delta_{h_1}\cdots\Delta_{h_i}(y^k)$ is the sum of
$\pm(y+\sum_{l\in\mathcal{S}}h_l)^k$ over the subsets $\mathcal{S}$ of $\{1,\dots,i\}$. We expand these powers by the
multinomial theorem; the monomials in which some $h_l$ does not occur cancel, and we find that
\[
\Delta_{h_1}\cdots\Delta_{h_i}\,(y^k)=\sum_{n}\frac{k!}{n_1!\cdots n_i!\,(k-|n|)!}\,h_1^{n_1}\cdots h_i^{n_i}\,y^{k-|n|},
\]
where $n=(n_1,\dots,n_i)$ runs over the tuples of natural numbers with $|n|\le k$, and $|n|:=n_1+\dots+n_i$. Let
$p(y)$ be the polynomial that arises when $h_l^{n_l}$ is replaced by $h_l^{n_l-1}$ in every term, for all $l$. It has
integer coefficients, its term with $n=(1,\dots,1)$ is $(k!/(k-i)!)\,y^{k-i}$, and each of its other terms contains a
factor $h_l$. Hence, if all the $h_l$ are divisible by $m$, then
\begin{equation}\label{eq:Jdiff}
\Delta_{h_1}\cdots\Delta_{h_i}\,(y^k)=h_1\cdots h_i\,p(y),\qquad p(y)=\frac{k!}{(k-i)!}\,y^{k-i}+m\,p_1(y),
\end{equation}
where $p_1$ is a polynomial with integer coefficients; the polynomials $p$ and $p_1$ depend on $h_1,\dots,h_i$.

Next let $\mathcal{Y}$ be a set of integers in $[1,P]$, let $\varphi$ be a real function on $\mathbb{Z}$, and put
$S:=\sum_{y\in\mathcal{Y}}e(\varphi(y))$ and $H:=\lfloor P/m\rfloor$; thus $P/(2m)\le H\le P/m\le m$. For each natural
number $h\le H$ the sum $S$ is the sum of $e(\varphi(y+mh))$ over the integers $y$ with $y+mh\in\mathcal{Y}$. All
these $y$ satisfy $-mH<y\le P-m$, so that fewer than $2P$ integers $y$ occur. We sum over $h$ and apply Cauchy's
inequality to the sum over $y$. This gives $H^2|S|^2\le2P\,\Sigma$, where $\Sigma$ is the sum of
$e(\varphi(y+mh)-\varphi(y+mh'))$ over all $h,h'\le H$ and all $y$ with $y+mh\in\mathcal{Y}$ and
$y+mh'\in\mathcal{Y}$. For each integer $g$ there are at most $H$ pairs $h,h'$ with $h-h'=g$, and there are none when
$|g|\ge H$. Therefore
\begin{equation}\label{eq:Jstep}
|S|^2\le\frac{2P}{H}\sum_{|g|<H}\Bigl|\sum_{y\in\mathcal{Y}\cap(\mathcal{Y}-mg)}e\bigl(\Delta_{mg}\varphi(y)\bigr)\Bigr| .
\end{equation}
If $\mathcal{Y}$ is the set of the integers $y$ of an interval with $m\nmid y$, then
$\mathcal{Y}\cap(\mathcal{Y}-mg)$ is a set of the same kind, for a smaller interval. So \eqref{eq:Jstep} can be applied
repeatedly. Let $\mathcal{Y}$ be the set of the integers $y\in\mathcal{I}$ with $m\nmid y$. We claim that for each
integer $i\ge0$
\begin{equation}\label{eq:Jiter}
|S|^{2^i}\le4^{2^i}P^{2^i-1}H^{-i}\sum_{g}|S_g|,\qquad
S_g:=\sum_{\substack{y\in\mathcal{I}_g\\ m\nmid y}}e\bigl(\Delta_{mg_1}\cdots\Delta_{mg_i}\varphi(y)\bigr),
\end{equation}
where $g=(g_1,\dots,g_i)$ runs over the $i$-tuples of integers with $|g_l|<H$ for all $l$, and the $\mathcal{I}_g$
are certain intervals that are contained in $\mathcal{I}$. Indeed, suppose that this holds for some $i$ with a
constant $c_i$ in place of $4^{2^i}$. There are fewer than $(2H)^i$ tuples $g$; so, by Cauchy's inequality and by
\eqref{eq:Jstep} for each of the sums $S_g$, it holds for $i+1$ with the constant $2^{i+1}c_i^2$. As $c_0=1$ is
admissible, so is $c_i=2^{2^{i+1}-i-2}\le4^{2^i}$.

Now let $\varphi(y)=by^k/m^j$ and $i:=j-2$. By \eqref{eq:Jdiff} with $h_l=mg_l$,
\[
S_g=\sum_{\substack{y\in\mathcal{I}_g\\ m\nmid y}}e\Bigl(\frac{G\,p(y)}{m^2}\Bigr),\qquad G:=b\,g_1\cdots g_i .
\]
There are at most $i\,(2H)^{i-1}$ tuples $g$ in which some $g_l$ vanishes, and for them we use the bound
$|S_g|\le P$. For the other tuples $m\nmid G$, because $0<|g_l|<H\le m$. For an integer $r$ let $W(r)$ be the sum of
$e((Gp(x)+rx)/m^2)$ over the residues $x$ modulo $m^2$ with $m\nmid x$. Writing $x=y+mw$ with $1\le y<m$ and
$0\le w<m$, we have $p(x)\equiv p(y)+mw\,p'(y)\pmod{m^2}$, and $p'(y)\equiv c\,y^{k-i-1}\pmod m$ with
$c:=k!/(k-i-1)!$, by \eqref{eq:Jdiff}. Hence
\[
W(r)=\sum_{y=1}^{m-1}e\Bigl(\frac{Gp(y)+ry}{m^2}\Bigr)\sum_{w=0}^{m-1}e\Bigl(\frac{(Gc\,y^{k-i-1}+r)\,w}{m}\Bigr).
\]
The sum over $w$ is $m$ or $0$ according as $Gc\,y^{k-i-1}+r\equiv0\pmod m$ or not. As $m>k$, the prime $m$ does not
divide $Gc$, and $k-i-1=k-j+1\ge1$; so this congruence has at most $k-1$ solutions $y$ modulo $m$, and
$|W(r)|\le(k-1)m$. The interval $\mathcal{I}_g$ contains at most $P\le m^2$ integers. On completing the sum as in the
proof of Lemma~\ref{lem:Gfibre}(ii) we find that $|S_g|\le(k-1)m(1+3\log m)\le4km\log P$. Consequently
\[
\sum_g|S_g|\le i\,(2H)^{i-1}P+(2H)^i\,4km\log P\le(2H)^i\,(i+4k\log P)\,m\le5k\,(2H)^i\,m\log P,
\]
since $P\le2Hm$, $i\le k$ and $\log P\ge1$. With \eqref{eq:Jiter} this gives
$|S|^{2^i}\le5k\,2^i\,4^{2^i}P^{2^i-1}m\log P$. As $(5k\,2^i)^{2^{-i}}\le5k$ and $2^{-i}=\theta$, the lemma follows.
\end{proof}

When $j=2$ no differencing takes place, and the lemma repeats a bound from the proof of
Lemma~\ref{lem:Gfibre}(ii). Each further power of $m$ in the modulus costs one differencing step, and it halves the
exponent $\theta$ of the saving $(m\log P/P)^\theta$.

\begin{lemma}\label{lem:Jfibre}
Let $m$ be a prime with $k<m\le P\le m^2$, and let $\nu$ be an integer with $2\le\nu\le k$. Let $a$ and $F$ be as in
Lemma~\textup{\ref{lem:Gfibre}}, let $\alpha_0\in\mathbb{R}$, and let $T>0$ satisfy
\begin{equation}\label{eq:Jhyp}
\Bigl(\frac TP\Bigr)^{2^{\nu-1}}\ge(40k)^{2^{\nu-2}}\,\frac{m\log P}{P}.
\end{equation}
Then there are at most $4kP^2/T^2$ residues $t$ modulo $m^\nu$ with $|F(\alpha_0+t/m^\nu)|\ge T$.
\end{lemma}
\begin{proof}
We may suppose that $T\le P$, because $|F|\le P$. We argue as in the proof of Lemma~\ref{lem:Gfibre}(ii), with $m^\nu$
in place of $m^2$. Let $\mathcal{T}$ be a set of $R$ such residues, put $\alpha_t:=\alpha_0+t/m^\nu$ and
$c_t:=\overline{F(\alpha_t)}$, and for integers $b$ let $S(b)$ be the sum of $e(by^k/m^\nu)$ over $y\in\mathcal{N}$,
the set of the natural numbers $y\le P$ with $m\nmid y$.
By Cauchy's inequality, the square of $\sum_t|F(\alpha_t)|^2$ is at most $P$ times the sum of
$c_t\overline{c_{t'}}\,S(t-t')$ over the pairs $t,t'\in\mathcal{T}$. The pairs with $t\equiv t'\pmod{m^{\nu-1}}$
contribute at most $2kP\sum_t|c_t|^2$ to the latter sum; this is shown as there, with residues $\rho$ modulo
$m^{\nu-1}$ and $t=\rho+m^{\nu-1}i$, where $i$ runs over the residues modulo $m$. For every other pair one has $t-t'=m^{\nu-j}b$ with an integer $j$,
$2\le j\le\nu$, and an integer $b$ with $m\nmid b$, so that $S(t-t')$ is the sum of Lemma~\ref{lem:Jweyl} for
$\mathcal{I}=[1,P]$. Hence these pairs contribute at most $S^*R\sum_t|c_t|^2$, where $S^*$ is the largest of the
numbers $20k\,P^{1-\theta}(m\log P)^\theta$ with $\theta=2^{2-j}$ and $2\le j\le\nu$. As before, it follows that
$RT^2\le P\,(2kP+RS^*)$, and it suffices to show that $PS^*\le\frac12T^2$; that is,
\[
40k\,\Bigl(\frac{m\log P}{P}\Bigr)^{\theta}\le\Bigl(\frac TP\Bigr)^2\qquad(\theta=2^{2-j},\ 2\le j\le\nu).
\]
On raising this to the power $2^{j-2}$ it becomes $(40k)^{2^{j-2}}m\log P/P\le(T/P)^{2^{j-1}}$, and this follows from
\eqref{eq:Jhyp}, because $T\le P$ and $j\le\nu$.
\end{proof}

\subsubsection{The mean value on a level set}\label{ss:Jmean}
Throughout this subsection $k\ge6$ is an integer and $d$ is a real number with $\frac12\le d<1$; $\nu$ is the least
integer with $d<\nu(1-d)$, and $\ell$ is the least integer with $2d<\ell(1-d)$. For $d<\frac23$ these are the numbers
$\nu=2$ and $\ell$ of \S\ref{ss:Gmean}, and
\[
(\ell,\nu)=(5,3),\ \ (6,3),\ \ (7,4),\ \ (8,4)
\]
for $\frac23\le d<\frac57$, for $\frac57\le d<\frac34$, for $\frac34\le d<\frac79$ and for $\frac79\le d<\frac45$,
respectively. In general $\nu\ge2$, and $\ell\ge2\nu-1$, because $2d\ge(2\nu-2)(1-d)$. We suppose that
\begin{equation}\label{eq:Jell}
(2\ell+1)\,d<k-2,
\end{equation}
as in \eqref{eq:Gell}. As $d\ge\frac12$, this implies that $\ell\le k-3$ and $\nu\le\frac12(k-2)$. Finally put
\[
\sigma:=\frac{1-d}{2^{\nu-1}} .
\]

\begin{proposition}\label{prop:Jlevel}
Let $k$, $d$, $\ell$, $\nu$ and $\sigma$ be as above, with \eqref{eq:Jell}, and let $\varepsilon>0$. Let $P$ be
sufficiently large in terms of $k$, $d$ and $\varepsilon$, and let $a$ and $F$ be as in
Proposition~\textup{\ref{prop:Glevel}}. Let $T\ge P^{1-\sigma+\varepsilon}$, and let $\mathfrak{B}$ be the set of the
$\alpha\in\mathfrak{m}(P^{1+d+\varepsilon})$ with $|F(\alpha)|\ge T$. Then
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}\Bigl(\frac PT\Bigr)^{2}
+P^{(1-d)k(k+1)}\operatorname{meas}\mathfrak{B}
\]
and
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}
+\Upsilon^{k(k+1)}\operatorname{meas}\mathfrak{B},\qquad\Upsilon:=P^{d+\varepsilon}\Bigl(\frac PT\Bigr)^2 .
\]
The implied constants depend only on $k$, $d$ and $\varepsilon$.
\end{proposition}

We refer to these two estimates as parts~(i) and~(ii) of the proposition. For $\frac12\le d<\frac23$ one has
$\nu=2$ and $\sigma=\frac12(1-d)$, and the proposition is Proposition~\ref{prop:Glevel} for these $d$. In
\cite[Appendix~B.1]{Dav2026c} the range of $T$ is the same.

\begin{proof}
We may suppose that $\nu\ge3$. We follow the proof of Proposition~\ref{prop:Glevel} with the numbers $\ell$ and $\nu$
of this subsection; the number $\varepsilon_1$ is chosen with \eqref{eq:Geps}, and the notation of that proof is
kept.

\emph{Part~\textup{(i)}.} Steps~1 to~5 and~7 of that proof, and the first assertion of Step~6, hold as they stand.
Indeed, Steps~1 and~5 use the first two inequalities of \eqref{eq:Geps} and the inequality $\ell\le k-1$, and the
first assertion of Step~6 uses the third inequality of \eqref{eq:Geps} and the inequality $\nu\le k-1$: the induction
there runs over $1\le i\le k-\nu$, with $j=k-i\ge\nu$. So the near triples are again the triples
$(m,c_0+tm^{k-\nu},z)$ for a single pair $(m,z)$, a fixed $c_0$ and certain integers $t$ that are distinct modulo
$m^\nu$, and $|F(\alpha_{m,c_0}+t/m^\nu)|\ge T$ for each of them. We apply Lemma~\ref{lem:Jfibre} with
$\alpha_0=\alpha_{m,c_0}$. Its hypotheses hold for large $P$: one has $k<m\le2M\le P$ and $m^2>M^2\ge P$, because
$d\ge\frac12$; the inequality $\nu\le k$ holds; $a(y)=0$ when $m\mid y$; and
\[
\Bigl(\frac TP\Bigr)^{2^{\nu-1}}\ge P^{-(1-d)+2^{\nu-1}\varepsilon}\ge(40k)^{2^{\nu-2}}\,\frac{2M\log P}{P}.
\]
So there are at most $4kP^2/T^2$ near triples, as in Step~6, and Step~7 completes the proof of~(i).

\emph{Part~\textup{(ii)}.} The three changes that are made in the proof of Proposition~\ref{prop:Glevel}(ii) are
adapted as follows.

\emph{The primes.} The sets $\mathcal{M}^\sharp(\alpha)$ and $\mathfrak{B}_m^\sharp$ are defined as there. One has
$T^2\ge P^{1+d+2\varepsilon}$, and $P\cdot P/M\le PM$; so Lemma~\ref{lem:Gexc} applies for large $P$. Moreover
$P^2/T^2\le P^{1-d-2\varepsilon}\le P^{d-2\varepsilon}$. Hence $\#\mathcal{M}^\sharp(\alpha)\ge\frac14\#\mathcal{M}$,
as before.

\emph{The residue classes.} For $m\in\mathcal{M}$ and real $\alpha$ let $\mathcal{T}_m(\alpha)$ be the set of the
residues $t$ modulo $m^\nu$ with $m^{\nu-1}\nmid t$ and $|F(\alpha+t/m^\nu)|\ge T$. Each of them can be written as
$t=m^{\nu-\varkappa}t'$ with an integer $\varkappa$, $2\le\varkappa\le\nu$, and with $m\nmid t'$. Let
$\mathcal{Z}_m(\alpha)$ be the set of the residues $z$ modulo $m$, with $m\nmid z$, for which
\begin{equation}\label{eq:Jbadz}
\Bigl\|\binom{k}{\varkappa-1}\frac{t'z^{k-\varkappa+1}}{m}\Bigr\|\le2\xi_{\varkappa-1}\qquad
\text{for some }t\in\mathcal{T}_m(\alpha).
\end{equation}
By Lemma~\ref{lem:Jfibre}, whose hypotheses hold as in part~(i), the set $\mathcal{T}_m(\alpha)$ has at most
$4kP^2/T^2$ elements. One has $\xi_{\varkappa-1}\le\xi_1$, and for a given $t$ and a given integer $u$ the congruence
$\binom{k}{\varkappa-1}t'z^{k-\varkappa+1}\equiv u\pmod m$ has at most $k-1$ solutions $z$ modulo $m$, because $m>k$,
$m\nmid t'$ and $1\le k-\varkappa+1\le k-1$. So the count that follows \eqref{eq:Gbadz} applies, and it gives
$\#\mathcal{Z}_m(\alpha)\le36\,k^2P^{\varepsilon_1}(M/Y)(P/T)^2$, as there. With these sets the argument proceeds as in
the proof of Proposition~\ref{prop:Glevel}(ii), with the same number $\Upsilon_1$.

\emph{The fibre.} Let $(m,c,z)$ and $(m',c',z')$ be near triples. As before, $m'=m$, $z'=z$ and $c'=c+tm^{k-\nu}$
with an integer $t$. Suppose that $c'\ne c$, and put $\alpha:=\alpha_{m,c}$. Then $t\not\equiv0\pmod{m^\nu}$ and
$|F(\alpha+t/m^\nu)|\ge T$. If $m^{\nu-1}\mid t$, the point $\alpha+t/m^\nu$ is $\alpha+t_1/m$ with an integer $t_1$
that is not divisible by $m$; this is impossible, because $m\in\mathcal{M}^\sharp(\alpha)$. So the class of $t$
belongs to $\mathcal{T}_m(\alpha)$. Let $t=m^{\nu-\varkappa}t'$ as above, and let $j:=\varkappa-1$, so that
$1\le j\le k-1$. Then
\[
\psi_j(\alpha_{m,c'};m,z,\gamma)-\psi_j(\alpha_{m,c};m,z,\gamma)=\binom kj\frac{t\,m^jz^{k-j}}{m^\nu}
=\binom{k}{\varkappa-1}\frac{t'z^{k-\varkappa+1}}{m},
\]
and both triples are near; so \eqref{eq:Jbadz} holds, and the class of $z$ modulo $m$ belongs to
$\mathcal{Z}_m(\alpha)$, which is excluded. Hence $c'=c$: there is at most one near triple. The proof is completed as
before, and $\Upsilon_1\le\Upsilon$ for large $P$, since $Y\le M$.
\end{proof}

\subsubsection{The minor arcs, level by level}\label{ss:Jlevels}
\begin{proposition}\label{prop:Jmixed}
Let $t$, $s$, $\omega$ and $v$ be as in Proposition~\textup{\ref{prop:Gmixed}}, and let $d$, $\ell$, $\nu$ and
$\sigma$ be as in \S\textup{\ref{ss:Jmean}}, with \eqref{eq:Jell}. Suppose that the hypotheses of
Proposition~\textup{\ref{prop:Gmixed}} on $\delta_0$, $\varepsilon_2$, $z_0$, $z_*$ and $\delta$ hold with the
following condition in place of~\textup{(a)}, in which $g_0$, $g_1$, $g_2$, $g_1^\sharp$ and $g_2^\sharp$ are the
functions of that proposition for $d\ge\frac12$:
\begin{enumerate}
\item[\textup{(a$^*$)}] for each $\lambda\ge z_*$ one of these three statements is true: first,
$g_0(\lambda)\ge\delta$; secondly, $g_1(\lambda)\ge\delta$ and $g_2(\lambda)\ge\delta$, and
$\lambda\le\sigma-\delta$; thirdly, $g_1^\sharp(\lambda)\ge\delta$ and $g_2^\sharp(\lambda)\ge\delta$, and
$\lambda\le\sigma-\delta$.
\end{enumerate}
Then the conclusion of Proposition~\textup{\ref{prop:Gmixed}} holds.
\end{proposition}

For $d<\frac23$ this is Proposition~\ref{prop:Gmixed}, since then $\sigma=\frac12(1-d)=\frac12d'$.

\begin{proof}
The proof of Proposition~\ref{prop:Gmixed} applies, with Proposition~\ref{prop:Jlevel} in place of
Proposition~\ref{prop:Glevel}. For $d\ge\frac12$ that proof uses the ranges of $\lambda$ in condition~(a) only in
order to apply the two parts of Proposition~\ref{prop:Glevel} with $T=P^{1-\lambda}$ and with $\varepsilon_7$ in place
of $\varepsilon$. When $\lambda\le\sigma-\varepsilon_7$, both parts of Proposition~\ref{prop:Jlevel} apply in this
way, and $\Upsilon=P^{d+2\lambda+\varepsilon_7}$; so \eqref{eq:Gopt1} and \eqref{eq:Gopt2} hold for these $\lambda$,
with the same numbers $G_1$, $G_2$, $G_1^\sharp$ and $G_2^\sharp$. The rest of the proof is unchanged, with
$d'=1-d$: this concerns the levels $\lambda<z_*$, for which the ranges are again of the form $\lambda\le\sigma-\delta$,
the arcs of height between $P$ and $P^{1+d}$, where the bound for $\mathscr{F}$ holds for every $d<1$, and the arcs of
smaller height.
\end{proof}

\begin{theorem}\label{thm:Jmixed}
Both assertions of Theorem~\textup{\ref{thm:Gmixed}} hold when the hypotheses of
Proposition~\textup{\ref{prop:Jmixed}} take the place of those of Proposition~\textup{\ref{prop:Gmixed}}.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:Gmixed} uses Proposition~\ref{prop:Gmixed} through its conclusion only.
\end{proof}

\begin{corollary}\label{cor:Jcases}
Let $k=15$, $d=0.777777$ and $(t',s')=(4,36)$, and let $(\Psi^\circ,\tau^\circ)$ be formed with the table of
\cite{VW2000}. Then the hypotheses of Theorem~\textup{\ref{thm:Jmixed}} hold, in the form of
Theorem~\textup{\ref{thm:Gmixed}(ii)}. Consequently the assertion of Theorem~\textup{\ref{thm:Jmain}} holds.
\end{corollary}
\begin{proof}
The numbers $t:=2t'=8$ and $s:=2s'=72$ satisfy $1\le t<k(k+1)$, $s>2k$ and $t+s\ge4k+1$, and
$s'=36>2\lfloor k/2\rfloor+4$. Here $(\ell,\nu)=(7,4)$, and \eqref{eq:Jell} holds, since $15d<13$.
Conditions \textup{(a$^*$)}, \textup{(b)} and \textup{(c)} and condition \eqref{eq:Cswitch} are verified in
\S\ref{ss:Jnum}, with the switch point $z_0$ of Table~\ref{tab:Jverif}, for all $\delta_0$ and $\varepsilon_2$ that
satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}, for every $z_*\in(c_0,\tau^\circ)$, and with a positive number
$\delta$. The bound for $G^+(15)$ is $t'+s'=40$.
\end{proof}

\subsubsection{Numerical values}\label{ss:Jnum}
The computation of \S\ref{ss:Gnum} serves again, with one change: on the cell $[\zeta_i,\zeta_{i+1})$ the smaller of
the lower bounds for $g_1$ and $g_2$, and the smaller of those for $g_1^\sharp$ and $g_2^\sharp$, are admitted when
$\zeta_{i+1}\le\sigma-10^{-6}$. With the numbers $\hat g_i$ and $\hat g_i'$ that are defined in this way,
condition~\textup{(a$^*$)} holds, with $\delta=10^{-6}$ or less, if the numbers $\hat g_i$ and the lower bound for
$g_0$ beyond the last cell are positive; conditions \textup{(b)} and \textup{(c)} are tested as in
\S\ref{ss:Gnum}. Table~\ref{tab:Jverif} lists the result for the case of Corollary~\ref{cor:Jcases}, with $(t,s)=(8,72)$. There
$\sigma=0.0277\ldots$, so that the level $\lambda$ at which the least value is attained lies in the range of
Proposition~\ref{prop:Jlevel}, and the lower bound for $g_0$ beyond the last cell exceeds $3.8$. The number in the
column \textup{(a$'$)} is negative, so that the third alternative of~\textup{(a$^*$)} is needed on some cells, and
with it part~(ii) of Proposition~\ref{prop:Jlevel}.

\begin{table}[ht]
\caption{The verification of the conditions of Proposition~\ref{prop:Jmixed} for Corollary~\ref{cor:Jcases}, with
$d=0.777777$ and the table of \cite{VW2000}. The columns are those of Table~\ref{tab:Gverif}, with the numbers
$\hat g_i$ and $\hat g_i'$ of \S\ref{ss:Jnum}.}\label{tab:Jverif}
\begin{tabular}{@{}rrrcccccccc@{}}
\toprule
$k$ & $t$ & $s$ & $z_0$ & $k\hat{\mathcal{G}}_0$ & \textup{(a)} & \textup{(a$'$)} & $\lambda$ & \textup{(b)} & \textup{(c)} & \eqref{eq:Cswitch}\\
\midrule
15 & 8 & 72 & 0.09675 & 81.483 & 0.00053 & $-$0.00034 & 0.0130 & 0.437 & 0.174 & 0.00148\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Remarks}\label{ss:Jremarks}
\begin{remark}\label{rem:Jsearch}
The case of Corollary~\ref{cor:Jcases} was found by the search of Remark~\ref{rem:Gsearch}, with other numbers $d$:
for each $\ell$ we took a number $d$ that satisfies \eqref{eq:Jell} and $2d<\ell(1-d)$ and lies within $10^{-6}$ of the
supremum of such numbers, and the two or three largest of these numbers $d$ were tried. The search is not part of the
program. It also found cases of Theorem~\ref{thm:Jmixed} in the form of Theorem~\ref{thm:Gmixed}(i) for $k=13$, $15$
and~$17$, which lower the bounds for $G(k)$ of \S\ref{s:appG} and of Proposition~\ref{prop:Etables} by~$1$; the later
sections improve these bounds further.
\end{remark}

\begin{remark}\label{rem:Jdav}
In \cite[Appendix~B.1]{Dav2026c} the modulus $m$ is a product of a fixed number $r$ of primes of size $P^{d/r}$.
Then \eqref{eq:Jell} is replaced by the inequality $(\ell+2)d+(\ell-1)d/r<k-2$, which is weaker when $r\ge2$, and the
term that comes from the integers divisible by one of the primes is larger. Products of primes are treated in
\S\ref{s:appM}, and the marked variables of \cite[\S C.5]{Dav2026c} in \S\ref{s:appK}; for $r=1$ the conditions of
this section are those of \cite[Appendix~B.1]{Dav2026c}.
\end{remark}

\subsection{Marked variables}\label{s:appK}
In Appendix~\ref{s:appC} and in \S\S\ref{s:appG} and~\ref{s:appJ} the variables are integers up to $P$ and smooth
numbers.
Davidson \cite[\S C.5]{Dav2026c} uses variables of a third kind: the product of a smooth number and of a fixed number
of primes, one from each of several dyadic intervals whose end points are fixed powers of $P$. We call these primes
\emph{marked}, and the variables \emph{marked variables}. A sum over marked variables is a sum, over the primes $p$ of
one of the intervals, of sums $G_p(p^k\alpha)$ over shorter variables that are prime to $p$. If it is large at
$\alpha$, then $G_p(p^k\alpha)$ is large for many $p$, and a bound for the measure of the set of these $\alpha$ follows
from the corresponding bounds for the shorter sums, once the number of the points $\alpha+c/p^k$ at which the sum is
large again has been bounded. In the fibre steps of \S\ref{s:fibre} this number is at most about $W^2$, for each divisor
separately, when the sum of length $X$ has size $X/W$. Davidson's observation is that for marked primes it can be
bounded for all the primes of the interval together: by Bessel's inequality there are at most about $W^2$ such points
in all, provided that certain exponential sums, which arise as inner products, are small; and then most primes
contribute no such point at all. So a prime of size $P^\vartheta$ is removed at the cost of the factor
$W^2P^{-\vartheta}$ when this exceeds $1$, and at no cost otherwise (Lemma~\ref{lem:Ktransfer}), and the levels that
decide the bounds for $G(k)$ lie in the range $W^2\le P^\vartheta$. The inner products are sums of
$e(cx^k/(p^aq^b))$ for two primes $p$ and $q$ of the interval. When $p^aq^b$ exceeds the length of the sum, they are
treated by Weyl differencing with shifts that are divisible by powers of $p$ and $q$, as in Lemma~\ref{lem:Jweyl}
(Lemma~\ref{lem:Kcat}). The same argument, with the classical Weyl sum in the part of the sum that is large, bounds the
measure of the sets on which the classical sum and a sum over marked variables are both large.

In this section we prove these estimates for the rational integers, and we apply them in the circle method to $a$
variables up to $P$ and $n$ marked variables of one kind. The potential of Appendix~\ref{s:appC} enters through the
smooth numbers. The classical variables enter through Lemma~\ref{lem:Cminor} and through
Propositions~\ref{prop:Glevel} and~\ref{prop:Jlevel}, which apply with the sum over the marked variables in place of
$F$. H\"older's inequality is not used on the minor arcs: these are divided into sets on which both sums have a given
size (Proposition~\ref{prop:Kminor}). For $8\le k\le23$ this lowers the bounds for $G(k)$ of
Appendices~\ref{s:appendix}--\ref{s:appE} by between $3$ and~$6$.

\subsubsection{Results}\label{ss:Kresults}
\begin{theorem}\label{thm:Kmain}
One has
\begin{gather*}
G(8)\le34,\quad G(9)\le40,\quad G(10)\le46,\quad G(11)\le52,\\
G(12)\le58,\quad G(13)\le64,\quad G(14)\le70,\quad G(15)\le76,\\
G(16)\le82,\quad G(17)\le88,\quad G(18)\le94,\quad G(19)\le101,\\
G(20)\le107,\quad G(21)\le113,\quad G(22)\le120,\quad G(23)\le126.
\end{gather*}
\end{theorem}

The bounds before were those of Appendices~\ref{s:appendix}--\ref{s:appE}, which are larger by between $3$
and~$6$.
Theorem~\ref{thm:Kmain} follows from Theorem~\ref{thm:Kmixed} below, with the cases of Table~\ref{tab:Kverif}
(Corollary~\ref{cor:Kcases}); it rests on the tables of permissible exponents that are named there and on Part~25 of
the program (\S\ref{ss:Kprog}). The local conditions do not interfere: in every case of Table~\ref{tab:Kverif} the
number of variables is at least $4k+1$. We have not examined the bounds for $G^+(k)$ (Remark~\ref{rem:Kalmost}).

The transfer of Lemma~\ref{lem:Ktransfer} and the differencing of Lemma~\ref{lem:Kcat} are due to Davidson
\cite[\S C.5]{Dav2026c}, who works over number fields and combines them with further devices: several kinds of
marked variable in one problem, the removal of two primes at a time, and estimates of the kind of
Proposition~\ref{prop:Glevel} with several primes. With these and other estimates, and with tables of exponents
that are computed there, \cite[Theorem~1.2]{Dav2026c} states the bounds that are listed in the introduction to this appendix, for every number field
and $k\le20$; they are smaller than those of Theorem~\ref{thm:Kmain} for $9\le k\le13$, by $1$ or $2$, and larger for $k=8$ and for $14\le k\le20$. Moreover, verifications in that
framework of the bounds $34$ and $83$ for $k=8$ and $k=16$ over the rational numbers, and of the bound $95$ for
$k=18$ over every number field, were communicated by the first author to the second. These statements are not proved
in this paper. The removal of two primes at a time is taken up in \S\ref{s:appT}, where it gives $G(8)\le33$.
The conditions that we verify here are simpler: there is one kind of marked variable, the primes are removed one at
a time, the estimates of \S\ref{s:appJ} are used for a single prime, and the smooth numbers enter through the
potential of Appendix~\ref{s:appC}.

\emph{Conventions.} Throughout this section $k\ge6$ is fixed. For primes $p>k$ and integers $j\ge1$ the group of
units modulo $p^j$ is cyclic, so that for every integer $c$ the congruence $x^k\equiv c\pmod{p^j}$ has at most $k$
solutions $x$ modulo $p^j$ with $p\nmid x$. For a real function $C$ on $[0,\infty)$ we write
\[
C^\sharp(y):=\sup_{0\le v\le y}\bigl(C(v)+(k+1)(y-v)\bigr)\qquad(y\ge0).
\]
If $C$ is nondecreasing, then so is $C^\sharp$, and $C\le C^\sharp$.

\subsubsection{Sums to moduli composed of two primes}\label{ss:Ksums}
\begin{lemma}\label{lem:Kcomplete}
Let $p>k$ be a prime, let $j\ge1$ and $D$ be integers with $2\le D\le k$, and let $\psi$ be a polynomial with integer
coefficients such that $\psi(x)\equiv u\,x^D\pmod p$, as polynomials, for an integer $u$ with $p\nmid u$. Then for
every integer $h$
\[
\Bigl|\sum_{\substack{x\bmod p^j\\ p\nmid x}}e\Bigl(\frac{\psi(x)+hx}{p^j}\Bigr)\Bigr|\le D\,p^{j/2},
\]
and the sum vanishes when $j\ge2$ and $p\mid h$.
\end{lemma}
\begin{proof}
Put $\varphi(x):=\psi(x)+hx$. For $j=1$ the sum over all residues modulo $p$ is at most $(D-1)p^{1/2}$ in modulus, by
Weil's bound \cite{Wei1948}, because $\varphi$ has degree $D<p$ modulo $p$; the term $x\equiv0$ is removed at the cost
of $1$. Let $j\ge2$. The polynomials $\varphi^{(n)}/n!$ have integer coefficients, and
$\varphi'(x)\equiv uD\,x^{D-1}+h$ and $\frac12\varphi''(x)\equiv u\binom D2x^{D-2}\pmod p$. As $p>k$, the prime $p$
divides neither $uD$ nor $u\binom D2$. So the congruence $\varphi'(x)\equiv0\pmod p$ has at most $D-1$ solutions $x$
modulo $p$ with $p\nmid x$, and none when $p\mid h$; at each of them $p\nmid\varphi''(x)$, and by Hensel's lemma it is
the reduction of exactly one solution of $\varphi'(x)\equiv0\pmod{p^m}$, for each $m\ge1$.

If $j=2m$, we write $x=y+p^mt$ with $y$ and $t$ modulo $p^m$ and $p\nmid y$. Then
\[
\varphi(x)\equiv\varphi(y)+p^mt\,\varphi'(y)\pmod{p^{2m}},
\]
and the sum over $t$ is $p^m$ or $0$ according as $\varphi'(y)\equiv0\pmod{p^m}$ or not. So the sum of the lemma
has at most $D-1$ nonzero terms $y$, each of modulus $p^m$. If $j=2m+1$, we write $x=y+p^{m+1}t$ with $y$ modulo
$p^{m+1}$, $p\nmid y$, and $t$ modulo $p^m$; then
\[
\varphi(x)\equiv\varphi(y)+p^{m+1}t\,\varphi'(y)\pmod{p^{2m+1}},
\]
and the sum over $t$ is $p^m$ or $0$ according as $\varphi'(y)\equiv0\pmod{p^m}$ or not. The $y$ with this
property are the numbers $y_0+p^mv$, where $y_0$ runs over at most $D-1$ residues modulo $p^m$ and $v$ over the
residues modulo $p$. With $\varphi'(y_0)=p^mc_0$ we have
\[
\varphi(y_0+p^mv)\equiv\varphi(y_0)+p^{2m}\bigl(c_0v+\tfrac12\varphi''(y_0)\,v^2\bigr)\pmod{p^{2m+1}},
\]
because $3m\ge2m+1$, and the sum over $v$ is a Gauss sum of modulus $p^{1/2}$, as $p$ is odd and
$p\nmid\frac12\varphi''(y_0)$. This gives the bound $(D-1)p^{m+1/2}$. In both cases the sum is empty when $p\mid h$.
\end{proof}

Let $p\ne q$ be primes exceeding $k$, let $a,b\ge0$ and $D\ge2$ be integers, and put $Q:=p^aq^b$. We say that a
polynomial $\psi$ with integer coefficients is \emph{of type} $(D;a,b)$ if $\psi(x)\equiv u\,x^D\pmod p$ with
$p\nmid u$ when $a\ge1$, and $\psi(x)\equiv u'x^D\pmod q$ with $q\nmid u'$ when $b\ge1$. For such a polynomial and an
interval $\mathcal{I}$ let
\[
\Sigma(\mathcal{I},\psi):=\sum_{x\in\mathcal{I}}{}^{\!*}\,e\Bigl(\frac{\psi(x)}{Q}\Bigr),
\]
where the star indicates that $x$ runs over the integers of $\mathcal{I}$ with $p\nmid x$ if $a\ge1$, and with
$q\nmid x$ if $b\ge1$. For $N\ge1$ let $\mathcal{T}_D(N;a,b)$ be the supremum of $|\Sigma(\mathcal{I},\psi)|$ over the
intervals $\mathcal{I}$ of length at most $N$ and the polynomials $\psi$ of type $(D;a,b)$. Thus
$\mathcal{T}_D(N;a,b)\le N+1$, and $\mathcal{T}_D(N;a,b)$ does not decrease when $N$ increases. These numbers depend on
$p$ and $q$.

\begin{lemma}\label{lem:Ktwo}
Let $p$, $q$, $a$, $b$ and $Q$ be as above, with $a,b\le k$, and let $N\ge1$.

\textup{(i)} Let $2\le D\le k$, and put $E:=1$ if $\max\{a,b\}\le1$ and $E:=0$ otherwise. Then
\[
\mathcal{T}_D(N;a,b)\le k^2Q^{1/2}\Bigl(\frac{E\,(N+1)}{Q}+1+\log Q\Bigr).
\]

\textup{(ii)} Let $3\le D\le k$. Let $i$ and $j$ be integers with $0\le i\le a$ and $0\le j\le b$, with $i\ge1$ if
$a\ge1$ and $j\ge1$ if $b\ge1$, and suppose that $p^iq^j\le N$; put $H:=\lfloor N/(p^iq^j)\rfloor$. Then
\[
\mathcal{T}_D(N;a,b)^2\le\frac{3N}{H}\Bigl(N+1+8H\sum_{r=0}^{a-i}\sum_{s=0}^{b-j}\frac{\mathcal{T}_{D-1}(N;a-i-r,b-j-s)}{p^rq^s}
\Bigr).
\]
\end{lemma}
\begin{proof}
(i) Let $\psi$ be of type $(D;a,b)$. For an integer $h$ let $W(h)$ be the sum of the numbers
$e((\psi(y)+hy)/Q)$ over the residues $y$ modulo $Q$ that satisfy the conditions of the star. By the Chinese remainder theorem $W(h)$ is the
product of two sums of the kind of Lemma~\ref{lem:Kcomplete}, to the moduli $p^a$ and $q^b$, in which $\psi$ and $h$
are multiplied by an integer that is prime to the modulus; a factor with exponent $0$ is $1$. So
$|W(h)|\le D^2Q^{1/2}$, and $W(0)=0$ if $a\ge2$ or $b\ge2$. The number of the integers of $\mathcal{I}$ in a residue
class $y$ modulo $Q$ is $Q^{-1}$ times the sum of $e(hy/Q)\sum_{x\in\mathcal{I}}e(-hx/Q)$ over the residues $h$ modulo
$Q$. Hence
\[
|\Sigma(\mathcal{I},\psi)|\le\frac1Q\Bigl(|W(0)|\,(N+1)+\sum_{0<|h|\le Q/2}|W(h)|\,\frac Q{2|h|}\Bigr),
\]
and the sum of $1/(2|h|)$ is at most $1+\log Q$.

(ii) Let $\psi$ be of type $(D;a,b)$, let $\mathcal{I}$ have length at most $N$, and put $\Delta:=p^iq^j$. Let
$c(x):=e(\psi(x)/Q)$ if $x$ is counted in $\Sigma(\mathcal{I},\psi)$, and $c(x):=0$ otherwise. For $0\le t<H$ the sum
$\Sigma(\mathcal{I},\psi)$ is the sum of $c(y+\Delta t)$ over the integers $y$, and all the $y$ that occur for some
$t$ lie in an interval of length $N+\Delta H\le2N$. Summing over $t$ and applying Cauchy's inequality, we find, as in
the proof of \eqref{eq:Jstep}, that
\[
|\Sigma(\mathcal{I},\psi)|^2\le\frac{2N+1}{H}\sum_{|t|<H}\Bigl|\sum_xc(x+\Delta t)\,\overline{c(x)}\Bigr| .
\]
The term $t=0$ is at most $N+1$. Let $t\ne0$. As $\Delta$ is divisible by $p$ when $a\ge1$ and by $q$ when $b\ge1$,
the numbers $x$ and $x+\Delta t$ satisfy the conditions of the star together; so the inner sum extends over the $x$ of
the interval $\mathcal{I}\cap(\mathcal{I}-\Delta t)$ that satisfy them. Moreover
\[
\psi(x+\Delta t)-\psi(x)=\Delta t\,g(x),\qquad g(x):=\sum_{n\ge1}\frac{\psi^{(n)}(x)}{n!}\,(\Delta t)^{n-1},
\]
and $g$ has integer coefficients and degree at most $D-1$, with $g\equiv\psi'\equiv uD\,x^{D-1}\pmod p$ when $a\ge1$,
and similarly modulo $q$ when $b\ge1$. Let $p^r$ be the largest power of $p$ that divides both $t$ and $p^{a-i}$, let $q^s$ be the
largest power of $q$ that divides both $t$ and $q^{b-j}$, and write $t=p^rq^st'$. Then
\[
\frac{\psi(x+\Delta t)-\psi(x)}{Q}=\frac{\psi_1(x)}{p^{a_1}q^{b_1}},\qquad\psi_1:=t'g,\quad a_1:=a-i-r,\quad b_1:=b-j-s .
\]
If $a_1\ge1$, then $p\nmid t'$, and $p\nmid D$; so $\psi_1$ is of type $(D-1;a_1,b_1)$. If $a\ge1$ and $a_1=0$, the
inner sum still carries the condition $p\nmid x$, which the star of type $(D-1;0,b_1)$ does not contain. We remove it:
the sum over the $x$ with $p\nmid x$ is the sum over all $x$ less the sum over the $x=px'$, and
$x'\mapsto\psi_1(px')$ is again of type $(D-1;0,b_1)$, on an interval of length at most $N$. The same applies to $q$.
So the inner sum is at most $4\,\mathcal{T}_{D-1}(N;a_1,b_1)$ in modulus. For given $r$ and $s$ there are at most
$2H/(p^rq^s)$ integers $t$ with $0<|t|<H$ that are divisible by $p^rq^s$. As $2N+1\le3N$, this gives (ii).
\end{proof}

We now fix real numbers $\vartheta$ and $\rho$ with $0<\vartheta<\rho\le1$; in the applications the primes are of
size $P^\vartheta$ and the sums of length $P^\rho$. For integers $a,b\ge0$ let
\[
V_0(a,b):=\begin{cases}\max\bigl\{0,\ \rho-\tfrac12(a+b)\vartheta\bigr\}&\text{if }\max\{a,b\}\ge2,\\[2pt]
\max\bigl\{0,\ \min\{\tfrac12(a+b)\vartheta,\ \rho-\tfrac12(a+b)\vartheta\}\bigr\}&\text{otherwise,}\end{cases}
\]
and for $l\ge1$ let $V_l(a,b)$ be the largest of the numbers $V_0(a,b)$ and
\begin{equation}\label{eq:KV}
\frac12\min\Bigl\{\rho-(i+j)\vartheta,\ \min_{\substack{0\le r\le a-i\\ 0\le s\le b-j}}\bigl((r+s)\vartheta+V_{l-1}(a-i-r,b-j-s)\bigr)\Bigr\},
\end{equation}
where $(i,j)$ runs over the pairs of integers with $0\le i\le a$ and $0\le j\le b$, with $i\ge1$ if $a\ge1$ and
$j\ge1$ if $b\ge1$, and with $(i+j)\vartheta<\rho$. These numbers depend on $\rho$ and $\vartheta$; we write
$V_l(a,b;\rho,\vartheta)$ when this has to be shown. One has $V_l(a,b)=V_l(b,a)$ and $V_{l-1}\le V_l$.

\begin{lemma}\label{lem:Kcat}
Let $0<\vartheta<\rho\le1$. There is a number $\varepsilon_0>0$, depending on $k$, $\rho$ and $\vartheta$, with the
following property. Let $0<\varepsilon\le\varepsilon_0$, let $P$ be sufficiently large in terms of $k$, $\rho$,
$\vartheta$ and $\varepsilon$, and let $M$ and $N$ be real numbers with
\begin{equation}\label{eq:KMN}
P^{\vartheta}\le M\le P^{\vartheta+\varepsilon},\qquad P^{\rho-\varepsilon}\le N\le P^{\rho}.
\end{equation}
Then, for all primes $p\ne q$ in $(M,2M]$ and all integers $l$, $D$, $a$ and $b$ with $0\le l\le k-2$,
$l+2\le D\le k$ and $0\le a,b\le k$, one has
\[
\mathcal{T}_D(N;a,b)\le P^{\,\rho-V_l(a,b)+(2k+3)\varepsilon} .
\]
\end{lemma}
\begin{proof}
Let $\varepsilon_0$ be so small that $(2k+2)\varepsilon_0<\rho-(i+j)\vartheta$ for all integers $i,j\ge0$ with
$(i+j)\vartheta<\rho$ and $i+j\le2k$. We have $M^{a+b}<Q\le(2M)^{a+b}$, and therefore
$P^{(a+b)\vartheta}\le Q\le4^kP^{(a+b)\vartheta+2k\varepsilon}$. For $l=0$ the assertion follows from
Lemma~\ref{lem:Ktwo}(i) and the trivial bound $N+1$, when $P$ is large: the term $k^2Q^{1/2}(1+\log Q)$ is at most
$P^{(a+b)\vartheta/2+(k+1)\varepsilon}$, and the term $k^2Q^{-1/2}E(N+1)$ is at most $2k^2P^{\rho-(a+b)\vartheta/2}$.
Let $1\le l\le k-2$, and suppose that the assertion holds for $l-1$. As $V_l\ge V_{l-1}\ge V_0$, it suffices to consider
a pair $(i,j)$ as in \eqref{eq:KV}. Then $D\ge3$, and $p^iq^j\le(2M)^{i+j}\le N$, by the choice of $\varepsilon_0$; so
Lemma~\ref{lem:Ktwo}(ii) applies, with $H\ge N/(2p^iq^j)\ge4^{-k-1}P^{\rho-(i+j)\vartheta-(2k+1)\varepsilon}$. The
polynomials of type $(D-1;a',b')$ have $D-1\ge(l-1)+2$, so that the numbers $\mathcal{T}_{D-1}(N;a',b')$ are bounded by
the assertion for $l-1$, and $p^rq^s\ge P^{(r+s)\vartheta}$. Hence $\mathcal{T}_D(N;a,b)^2$ is at most
\[
P^{2\rho-(\rho-(i+j)\vartheta)+(2k+2)\varepsilon}+24\,(k+1)^2\,P^{2\rho-\mu+(2k+3)\varepsilon},
\]
where $\mu$ is the inner minimum in \eqref{eq:KV}, and this is at most $P^{2\rho-2v+(4k+6)\varepsilon}$, where $v$ is
the number \eqref{eq:KV}.
\end{proof}

For $0<\vartheta<\rho\le1$ we define two thresholds. Let $\varsigma_1(\rho,\vartheta):=\rho-\frac12k\vartheta$ if
$k\vartheta\ge\rho$, and $\varsigma_1(\rho,\vartheta):=\infty$ if $k\vartheta<\rho$. Let $\varsigma_2(\rho,\vartheta)$
be the least of the numbers
\begin{equation}\label{eq:Kvs2}
\rho-\vartheta,\qquad V_4(a,b)\ \ (2\le a\le b\le k),\qquad\min\bigl\{V_4(1,b),\ \tfrac12\vartheta+V_4(0,b)\bigr\}\ \
(2\le b\le k),
\end{equation}
where $V_4=V_4(\,\cdot\,,\cdot\,;\rho,\vartheta)$. As $k\ge6$, Lemma~\ref{lem:Kcat} applies with $l=4$ and $D=k$.

\subsubsection{The points of a fibre}\label{ss:Kfibre}
Let $N\ge1$, and let $c:\mathbb{N}\to\mathbb{C}$ be a function with $|c(x)|\le1$ for all $x$ and $c(x)=0$ for $x>N$.
For real $\alpha$ and a prime $p$ put
\[
A(\alpha):=\sum_xc(x)\,e(\alpha x^k),\qquad A_p(\alpha):=\sum_{p\nmid x}c(x)\,e(\alpha x^k).
\]
The points $\alpha+g/p^k$ with $g$ modulo $p^k$ form the \emph{fibre} of $\alpha$ at $p$. The next lemma bounds the
number of the points of the fibres of one point $\alpha$, at one prime or at all the primes of an interval, at which
$A_p$ is large.

\begin{lemma}\label{lem:Kbessel}
Let $0<\vartheta<\rho\le1$ and $0<\delta_1\le1$. Let $\varepsilon>0$ be sufficiently small in terms of $k$, $\rho$,
$\vartheta$ and $\delta_1$, let $P$ be sufficiently large in terms of these numbers and $\varepsilon$, and let $M$
and $N$ satisfy \eqref{eq:KMN}. Let $c$, $A$ and $A_p$ be as above. Let $\alpha$ and $x\ge0$ be real numbers, let
$T\ge\frac14P^{\rho-x}$, and let $\Gamma$ be a set of pairs $(p,\xi)$, where $p$ is a prime in $(M,2M]$ and $\xi=g/p^k$ with
an integer $g$, $1\le g<p^k$, such that
\[
|A_p(\alpha+\xi)|\ge T\quad\text{and}\quad|A_p(\alpha)|\le8T\qquad\text{for all }(p,\xi)\in\Gamma .
\]
Suppose that $2x\le\varsigma_1(\rho,\vartheta)-\delta_1$ and that the same prime $p$ occurs in all the pairs of
$\Gamma$, or that $2x\le\min\{\varsigma_1(\rho,\vartheta),\varsigma_2(\rho,\vartheta)\}-\delta_1$. Then $\Gamma$ has at
most $100\,k^2(N/T)^2$ elements.
\end{lemma}
\begin{proof}
For $\xi=g/p^k$ as in the lemma let $p^j$ be the denominator of $\xi$ in lowest terms; we call $j$ the \emph{level} of
$\xi$, so that $1\le j\le k$ and $\xi=g'/p^j$ with $p\nmid g'$. Let $c_\xi:=0$ if $j\ge2$, and if $j=1$ let $c_\xi$ be
the mean of $e(g'y^k/p)$ over the residues $y$ modulo $p$ with $p\nmid y$. By Lemma~\ref{lem:Kcomplete} with $h=0$ we
have $|c_\xi|\le kp^{1/2}/(p-1)\le2kM^{-1/2}\le\frac1{16}$. On the integers $x$ with $1\le x\le N$ we define the
functions
\[
w_{p,\xi}(x):=e(\xi x^k)-c_\xi\quad\text{if }p\nmid x,\qquad w_{p,\xi}(x):=0\quad\text{if }p\mid x,
\]
and we write $\langle u,v\rangle$ for the sum of $u(x)\overline{v(x)}$ over these $x$. Then, for
$\gamma=(p,\xi)\in\Gamma$,
\[
L_\gamma:=\sum_{x\le N}c(x)\,e(\alpha x^k)\,w_{p,\xi}(x)=A_p(\alpha+\xi)-c_\xi A_p(\alpha),\qquad|L_\gamma|\ge\tfrac12T .
\]
By Cauchy's inequality, the sum of $|L_\gamma|^2$ over $\gamma\in\Gamma$, which is the sum over $x$ of
$c(x)e(\alpha x^k)\sum_\gamma\overline{L_\gamma}\,w_\gamma(x)$, satisfies
\[
\Bigl(\sum_{\gamma\in\Gamma}|L_\gamma|^2\Bigr)^2\le N\sum_{\gamma,\gamma'\in\Gamma}\overline{L_\gamma}L_{\gamma'}\,
\langle w_\gamma,w_{\gamma'}\rangle\le N\,\Lambda\sum_{\gamma\in\Gamma}|L_\gamma|^2,
\]
where $\Lambda$ is the norm of the matrix $(\langle w_\gamma,w_{\gamma'}\rangle)_{\gamma,\gamma'\in\Gamma}$. Hence
$\frac14T^2\,\#\Gamma\le N\Lambda$. We divide $\Gamma$ into blocks. For a prime $p$ in $(M,2M]$ let $j_0$ be the
largest integer with $j_0\le k$ and $p^{j_0}\le N$; as $2M\le N$ for large $P$, we have $j_0\ge1$. Two pairs
$(p,\xi)$ and $(p',\xi')$ belong to the same block if $p=p'$ and $p^{j_0}(\xi-\xi')$ is an integer. The matrix is the
sum of its part within the blocks and of the rest, and the norm of a Hermitian matrix is at most the largest of the
sums of the moduli of the entries of a row. So $\Lambda\le\Lambda_1+\#\Gamma\cdot\Lambda_2$, where $\Lambda_1$ is the
largest of the norms of the blocks and $\Lambda_2$ the largest modulus of an entry outside the blocks.

\emph{The blocks.} Fix $p$ and a pair $(p,\xi_0)$. The norm of its block is at most the supremum, over the functions
$u$ on $[1,N]$ with $\langle u,u\rangle=1$, of the sum of $|\langle u,w_{p,\xi}\rangle|^2$ over all
$\xi=\xi_0+g/p^{j_0}$ with $g$ modulo $p^{j_0}$. We have
$|\langle u,w_{p,\xi}\rangle|^2\le2|U(\xi)|^2+2|c_\xi|^2|U_0|^2$, where $U(\xi)$ is the sum of $u(x)e(-\xi x^k)$ and
$U_0$ the sum of $u(x)$ over the $x\le N$ with $p\nmid x$. By orthogonality and Cauchy's inequality,
\[
\sum_{g\bmod p^{j_0}}\bigl|U(\xi_0+g/p^{j_0})\bigr|^2=p^{j_0}\sum_{b\bmod p^{j_0}}\Bigl|
\sum_{x\in\mathcal{X}_b}u(x)\,e(-\xi_0x^k)\Bigr|^2\le
p^{j_0}\cdot k\Bigl(\frac N{p^{j_0}}+1\Bigr)\le2kN,
\]
where $\mathcal{X}_b$ is the set of the $x\le N$ with $p\nmid x$ and $x^k\equiv b\pmod{p^{j_0}}$; it is contained
in at most $k$ residue classes modulo $p^{j_0}$. Moreover $|U_0|^2\le N$, and
$c_\xi\ne0$ only for the $p-1$ numbers $\xi$ of level~$1$, so that the sum of $|c_\xi|^2$ over a block is at most
$(p-1)(kp^{1/2}/(p-1))^2\le2k^2$. Hence $\Lambda_1\le4kN+4k^2N\le8k^2N$.

\emph{Entries for one prime.} Let $(p,\xi)$ and $(p,\xi')$ lie in different blocks. Then $\xi-\xi'$ has a level
$j>j_0$, so that $p^j>N$, and at most one of $\xi$ and $\xi'$ has level $1$; say $c_{\xi'}=0$. Then
$\langle w_{p,\xi},w_{p,\xi'}\rangle$ is the sum of $e((\xi-\xi')x^k)-c_\xi\,e(-\xi'x^k)$ over the $x\le N$ with
$p\nmid x$, and if $c_\xi\ne0$, the level of $\xi'$ is $j$ as well. Both parts are sums $\Sigma(\mathcal{I},\psi)$ with
$Q=p^j$, $j\ge2$, and with a polynomial $\psi=g'x^k$ of type $(k;j,0)$. By Lemma~\ref{lem:Ktwo}(i), with $E=0$, the
entry is at most $2k^2p^{j/2}(1+\log p^j)\le P^{k\vartheta/2+(k+1)\varepsilon}$ in modulus. Such entries exist only if
$(2M)^k>N$. If $k\vartheta<\rho$, this is not the case when $\varepsilon$ is small and $P$ is large. If
$k\vartheta\ge\rho$, the bound is $P^{\rho-\varsigma_1+(k+1)\varepsilon}$.

\emph{Entries for two primes.} Let $p\ne q$, and let $\xi=g/p^a$ and $\xi'=g'/q^b$ have the levels $a$ and $b$. If
$a\ge2$ and $b\ge2$, then $\langle w_{p,\xi},w_{q,\xi'}\rangle$ is the sum of $e((\xi-\xi')x^k)$ over the $x\le N$
that are prime to $pq$. This is a sum $\Sigma(\mathcal{I},\psi)$ with $Q=p^aq^b$ and $\psi=(gq^b-g'p^a)x^k$, which is
of type $(k;a,b)$; so it is at most $\mathcal{T}_k(N;a,b)$ in modulus. If $a=1$ and $b\ge2$, the entry is this sum
less $c_\xi$ times the sum of $e(-\xi'x^k)$ over the same $x$. The latter is the difference of two sums of type
$(k;0,b)$, by the argument that removed a condition in the proof of Lemma~\ref{lem:Ktwo}(ii), and
$|c_\xi|\le2kM^{-1/2}$. So the entry is at most $\mathcal{T}_k(N;1,b)+4kM^{-1/2}\mathcal{T}_k(N;0,b)$ in modulus, and
the case $a\ge2$, $b=1$ is symmetric. By Lemma~\ref{lem:Kcat} with $l=4$, and by the definition \eqref{eq:Kvs2}, all
these entries are at most $P^{\rho-\varsigma_2+(2k+4)\varepsilon}$ in modulus.

Finally let $a=b=1$. Then $\phi:=w_{p,\xi}\overline{w_{q,\xi'}}$ is the restriction to $[1,N]$ of a function of period
$pq$. Its finite Fourier coefficients $\hat\phi(h)$, the means of $\phi(y)e(-hy/(pq))$ over $y$ modulo $pq$, are
products of the corresponding coefficients of $w_{p,\xi}$ modulo $p$ and of $\overline{w_{q,\xi'}}$ modulo $q$, by
the Chinese remainder theorem. The coefficient of $w_{p,\xi}$ at a frequency divisible by $p$ vanishes, by the
definition of $c_\xi$, and at the other frequencies it is at most $(kp^{1/2}+|c_\xi|)/p\le2kp^{-1/2}$ in modulus, by
Lemma~\ref{lem:Kcomplete}. So $|\hat\phi(h)|\le4k^2(pq)^{-1/2}$ for all $h$, and $\hat\phi(h)=0$ when $pq\mid h$. As
the entry is the sum of $\hat\phi(h)\sum_{x\le N}e(hx/(pq))$ over $h$ modulo $pq$, it is at most
\[
4k^2(pq)^{-1/2}\sum_{0<|h|\le pq/2}\frac{pq}{2|h|}\le4k^2(pq)^{1/2}\bigl(1+\log(pq)\bigr)\le P^{\vartheta+2\varepsilon}
\]
in modulus, and $\vartheta=\rho-(\rho-\vartheta)\le\rho-\varsigma_2$.

\emph{Conclusion.} Under either hypothesis of the lemma, the entries outside the blocks that occur satisfy
$\Lambda_2\le P^{\rho-2x-\delta_1+(2k+4)\varepsilon}$. As $N\le P^\rho$ and $T\ge\frac14P^{\rho-x}$, this gives
$N\Lambda_2\le\frac18T^2$ when $(2k+5)\varepsilon\le\delta_1$ and $P$ is large. Therefore
$\frac14T^2\,\#\Gamma\le N\Lambda_1+\frac18T^2\,\#\Gamma$, and $\#\Gamma\le8N\Lambda_1/T^2\le64k^2(N/T)^2$.
\end{proof}

\subsubsection{The transfer}\label{ss:Ktransfer}
For $0<\vartheta<\rho\le1$, $0<\delta_1\le1$ and $x\ge0$ let
\[
\mathfrak{c}(x)=\mathfrak{c}(x;\rho,\vartheta):=\begin{cases}
\max\{0,\,2x-\vartheta\}&\text{if }2x\le\min\{\varsigma_1,\varsigma_2\}-\delta_1,\\
2x&\text{if }\min\{\varsigma_1,\varsigma_2\}-\delta_1<2x\le\varsigma_1-\delta_1,\\
2x+\max\{0,\,k\vartheta-\rho\}&\text{if }2x>\varsigma_1-\delta_1,
\end{cases}
\]
where $\varsigma_1=\varsigma_1(\rho,\vartheta)$ and $\varsigma_2=\varsigma_2(\rho,\vartheta)$. This function is
nondecreasing; it depends on $\delta_1$, which will be fixed. We call it the \emph{cost} of a prime of size
$P^\vartheta$ in a sum of length $P^\rho$.

\begin{lemma}\label{lem:Ktransfer}
Let $0<\vartheta<\rho\le1$ and $0<\delta_1\le1$, and let $C$ be a nondecreasing function from $[0,\infty)$ to
$[0,\infty)$. Let $\varepsilon>0$ be sufficiently small in terms of $k$, $\rho$, $\vartheta$ and $\delta_1$, let $P$
be sufficiently large, and let $M$ and $N$ satisfy \eqref{eq:KMN}. Let $\mathcal{P}$ be a set of primes in $(M,2M]$.
For each $p\in\mathcal{P}$ let $c_p:\mathbb{N}\to\mathbb{C}$ be a function with $|c_p(z)|\le1$ for all $z$, and with
$c_p(z)=0$ for $z>N/p$; put $G_p(\beta):=\sum_zc_p(z)\,e(\beta z^k)$, and suppose that
\begin{equation}\label{eq:Kchild}
\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |G_p(\beta)|\ge P^{\rho-\vartheta-v}\bigr\}\le
P^{-k(\rho-\vartheta)+C(v)+\varepsilon}\qquad(v\ge0,\ p\in\mathcal{P}).
\end{equation}
Let $F(\alpha):=\sum_{p\in\mathcal{P}}G_p(p^k\alpha)$, and let $c$, $A$ and $A_p$ be as in
\S\textup{\ref{ss:Kfibre}}. Let $x,y\ge0$, and let $\mathfrak{T}$ be a measurable set of $\alpha\in\mathbb{T}$ such
that
\begin{equation}\label{eq:Kanchor}
\tfrac12P^{\rho-x}<|A(\alpha)|\le P^{\rho-x},\quad\ |F(\alpha)|\ge P^{\rho-y},\quad\
|A(\alpha)-A_p(\alpha)|\le\tfrac14P^{\rho-x}\ \ (p\in\mathcal{P})
\end{equation}
for all $\alpha\in\mathfrak{T}$. Then
\[
\operatorname{meas}\mathfrak{T}\le P^{-k\rho+C^\sharp(y+5\varepsilon)+\mathfrak{c}(x;\rho,\vartheta)+(k+7)\varepsilon}.
\]
\end{lemma}

In the applications $A$ is $F$ itself, with $y$ close to $x$, or $A$ is the classical Weyl sum. The lemma compares the sum $F$ of
length $P^\rho$ with the sums $G_p$ of length $P^{\rho-\vartheta}$ at the same absolute depth: if $C(v)-(k+1)v$ does
not decrease, then $C^\sharp=C$, and the exponent $C(y)$ is lost only by the cost $\mathfrak{c}(x)$, which vanishes
for $x\le\frac12\vartheta$ when $\vartheta\le\min\{\varsigma_1,\varsigma_2\}-\delta_1$.

\begin{proof}
The assertion is trivial for $y>k$, because $C^\sharp(y)\ge(k+1)y$; so we may suppose that $y\le k$. Put
$T:=\frac14P^{\rho-x}$. For $\alpha\in\mathfrak{T}$ and $p\in\mathcal{P}$ let $\mu_p(\alpha)$ be the number of
the residues $g$ modulo $p^k$ for which the point $\alpha+g/p^k$ belongs to $\mathfrak{T}$. Thus
$\mu_p(\alpha)\ge1$, and $\mu_p$ is constant on the points of a fibre that lie in $\mathfrak{T}$. By \eqref{eq:Kanchor}, each point $\alpha'$ of $\mathfrak{T}$ satisfies
$T\le|A_p(\alpha')|\le5T$.

\emph{The number of points in a fibre.} By orthogonality and Cauchy's inequality, as in the proof of
Lemma~\ref{lem:Kbessel},
\[
\sum_{g\bmod p^k}|A_p(\alpha+g/p^k)|^2=p^k\sum_{b\bmod p^k}\Bigl|\sum_{\substack{p\nmid z\\ z^k\equiv b\
(\mathrm{mod}\ p^k)}}c(z)\,e(\alpha z^k)\Bigr|^2\le p^k\cdot N\cdot k\Bigl(\frac N{p^k}+1\Bigr),
\]
and each point of $\mathfrak{T}$ in the fibre contributes at least $T^2$. As $p^k\le(2M)^k$, this gives
\begin{equation}\label{eq:Kmu1}
\mu_p(\alpha)\le P^{2x+\max\{0,k\vartheta-\rho\}+(k+2)\varepsilon}\qquad(\alpha\in\mathfrak{T},\ p\in\mathcal{P}).
\end{equation}
If $2x\le\varsigma_1-\delta_1$, we apply Lemma~\ref{lem:Kbessel} to the set of the pairs $(p,\xi)$ with one $p$ for
which $\alpha+\xi\in\mathfrak{T}$, and find that $\mu_p(\alpha)\le1+1600k^2P^{2x}$; then
\begin{equation}\label{eq:Kmu2}
\mu_p(\alpha)\le P^{2x+\varepsilon}\qquad(\alpha\in\mathfrak{T},\ p\in\mathcal{P}).
\end{equation}
If $2x\le\min\{\varsigma_1,\varsigma_2\}-\delta_1$, we apply the lemma to the set of all the pairs $(p,\xi)$ with
$p\in\mathcal{P}$ and $\alpha+\xi\in\mathfrak{T}$, and obtain
\begin{equation}\label{eq:Kmu3}
\sum_{p\in\mathcal{P}}\bigl(\mu_p(\alpha)-1\bigr)\le1600\,k^2P^{2x}\qquad(\alpha\in\mathfrak{T}).
\end{equation}

\emph{Classes.} Let $\alpha\in\mathfrak{T}$. We have $|G_p|\le N/p<N/M$. For integers $i,l\ge0$ let
$\mathcal{P}_{i,l}(\alpha)$ be the set of the $p\in\mathcal{P}$ with
\[
2^{-i-1}N/M<|G_p(p^k\alpha)|\le2^{-i}N/M\qquad\text{and}\qquad2^l\le\mu_p(\alpha)<2^{l+1}.
\]
The primes with $|G_p(p^k\alpha)|\le P^{\rho-y}/(4M)$ contribute at most $\frac12P^{\rho-y}$ to $F(\alpha)$, because
$\mathcal{P}$ has at most $M$ elements. The other primes lie in classes with $2^i<4P^y$ and $2^l\le(2M)^k$; there are
at most $\Lambda:=8k(k+1)(\log P)^2$ such classes, when $P$ is large. So there is a class with
\[
\#\mathcal{P}_{i,l}(\alpha)\cdot2^{-i}N/M\ge P^{\rho-y}/(2\Lambda),\qquad\text{and then}\qquad
\#\mathcal{P}_{i,l}(\alpha)\ge2^iP^{\vartheta-y}/(2\Lambda).
\]
Let $\mathfrak{T}_{i,l}$ be the set of the $\alpha\in\mathfrak{T}$ for which this holds. These sets cover
$\mathfrak{T}$. Write $2^i=P^{v}$ and $2^l=P^{\lambda}$. As $\#\mathcal{P}_{i,l}(\alpha)\le M$, a set
$\mathfrak{T}_{i,l}$ is empty unless $v\le y+2\varepsilon$. By \eqref{eq:Kmu1} and \eqref{eq:Kmu2} it is empty unless
\begin{equation}\label{eq:Klam1}
\lambda\le2x+\max\{0,k\vartheta-\rho\}+(k+2)\varepsilon,\qquad\text{and}\quad\lambda\le2x+\varepsilon\ \text{ if }\
2x\le\varsigma_1-\delta_1 .
\end{equation}
If $l\ge1$, then $\mu_p(\alpha)-1\ge2^{l-1}$ for $p\in\mathcal{P}_{i,l}(\alpha)$; so, by \eqref{eq:Kmu3}, when
$2x\le\min\{\varsigma_1,\varsigma_2\}-\delta_1$ and $l\ge1$ the set $\mathfrak{T}_{i,l}$ is empty unless
\begin{equation}\label{eq:Klam2}
v+\lambda\le2x-\vartheta+y+\varepsilon .
\end{equation}

\emph{Incidences.} The integral over $\mathfrak{T}_{i,l}$ of $\#\mathcal{P}_{i,l}(\alpha)$ is at least
$\operatorname{meas}(\mathfrak{T}_{i,l})\,2^iP^{\vartheta-y}/(2\Lambda)$. On the other hand it is at most the sum over
$p\in\mathcal{P}$ of the measure of the set of the $\alpha\in\mathfrak{T}$ with $p\in\mathcal{P}_{i,l}(\alpha)$. For a
function $\chi$ of period $1$ the integral of $\chi(\alpha)$ over $\mathbb{T}$ is the integral over
$\beta\in\mathbb{T}$ of the mean of $\chi$ over the $p^k$ points $\alpha$ with $p^k\alpha\equiv\beta\pmod1$, which
form a fibre. In a fibre the number of the points $\alpha\in\mathfrak{T}$ with $\mu_p(\alpha)<2^{l+1}$ is less than
$2^{l+1}$, and $G_p(p^k\alpha)=G_p(\beta)$ at all its points. Hence the measure in question is at most
\[
p^{-k}\,2^{l+1}\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |G_p(\beta)|>2^{-i-1}N/M\bigr\}\le
P^{-k\vartheta}\,2^{l+1}\,P^{-k(\rho-\vartheta)+C(v+3\varepsilon)+\varepsilon},
\]
by \eqref{eq:Kchild}, because $2^{-i-1}N/M\ge P^{\rho-\vartheta-v-3\varepsilon}$. We sum over the at most
$M\le P^{\vartheta+\varepsilon}$ primes and compare the two bounds:
\[
\operatorname{meas}\mathfrak{T}_{i,l}\le4\Lambda\,P^{-k\rho+\mathfrak{e}+2\varepsilon},\qquad
\mathfrak{e}:=y-v+\lambda+C(v+3\varepsilon).
\]

\emph{The exponent.} Put $C^*:=C^\sharp(y+5\varepsilon)$. Since $0\le v+3\varepsilon\le y+5\varepsilon$, the
definition of $C^\sharp$ gives
\[
C(v+3\varepsilon)+(k+1)(y+2\varepsilon-v)\le C^*,
\]
and $y+2\varepsilon-v\ge0$. So $\mathfrak{e}\le C^*+\lambda$, and by \eqref{eq:Klam1} this is at most
$C^*+\mathfrak{c}(x)+(k+2)\varepsilon$ in the second and third cases of the definition of $\mathfrak{c}$. Now let
$2x\le\min\{\varsigma_1,\varsigma_2\}-\delta_1$. If $l=0$, then $\lambda=0$ and $\mathfrak{e}\le C^*$. Let
$l\ge1$. If $y-v\ge\vartheta$, then \eqref{eq:Klam1} and the inequality $y-v\le(k+1)(y-v)-k\vartheta$ give
$\mathfrak{e}\le C^*+2x-\vartheta+\varepsilon$. If $y-v<\vartheta$, then \eqref{eq:Klam2} gives
\[
\mathfrak{e}\le C(v+3\varepsilon)+2(y-v)+2x-\vartheta+\varepsilon\le C^*+2x-\vartheta+\varepsilon .
\]
In both cases $\mathfrak{e}\le C^*+\max\{0,2x-\vartheta\}+\varepsilon$. Thus
$\mathfrak{e}\le C^*+\mathfrak{c}(x)+(k+2)\varepsilon$ in all cases. There are at most $\Lambda$
pairs $(i,l)$, and $4\Lambda^2\le P^{\varepsilon}$ for large $P$. The lemma follows.
\end{proof}

\subsubsection{Sums over marked variables}\label{ss:Kmarked}
We return to the situation of Appendix~\ref{s:appC}: the pair $(\Psi^\circ,\tau^\circ)$, the number $c_0$, the
parameters $\delta_0$, $\varepsilon_2$, $\gamma$, $\varepsilon$ and $\eta$ and the function $\underline{S}$ are as
there, and for a switch point $z_0\in[c_0,\frac1{10})$ with \eqref{eq:Cswitch} the function
$\mathcal{G}=\mathcal{G}_{z_0}$ is the potential of Definition~\ref{def:Cpot}. For $Y\ge1$ let
$g(\beta;Y):=f(\beta;Y,Y^\eta)$, in the notation of \S\ref{ss:arcs}; this is the sum of $e(\beta m^k)$ over
$m\in\mathcal{A}(Y,Y^\eta)$.

Let $r\ge1$ be an integer, and let $\vartheta_1\le\vartheta_2\le\dots\le\vartheta_r$ be positive real numbers with
$\vartheta_1+\dots+\vartheta_r<1$. We suppose that $\eta<\vartheta_1$. For $1\le j\le r$ let $M_j:=4^jP^{\vartheta_j}$,
and let $\mathcal{P}_j$ be the set of the primes in $(M_j,2M_j]$; these $r$ intervals are pairwise disjoint. For a
subset $\mathcal{S}$ of $\{1,\dots,r\}$ put
\[
\rho_{\mathcal{S}}:=1-\sum_{j\notin\mathcal{S}}\vartheta_j,
\]
and for $Y\ge1$ let $\mathcal{N}_{\mathcal{S}}(Y)$ be the set of the natural numbers $x=m\prod_{j\in\mathcal{S}}p_j$
with $p_j\in\mathcal{P}_j$ for $j\in\mathcal{S}$ and $m\in\mathcal{A}(Y_1,Y_1^\eta)$, where
$Y_1:=Y/\prod_{j\in\mathcal{S}}p_j$. The prime factors of $m$ are at most $P^\eta<M_1$ when $Y\le P$; so the primes
$p_j$ are determined by $x$, and $x$ is divisible by no other prime of $\mathcal{P}_1\cup\dots\cup\mathcal{P}_r$. We
call the elements of $\mathcal{N}_{\mathcal{S}}(Y)$ \emph{marked numbers}, and we put
\[
F_{\mathcal{S}}(\beta;Y):=\sum_{x\in\mathcal{N}_{\mathcal{S}}(Y)}e(\beta x^k).
\]
Thus $F_\emptyset(\beta;Y)=g(\beta;Y)$, and for each $i\in\mathcal{S}$
\begin{equation}\label{eq:Krec}
F_{\mathcal{S}}(\beta;Y)=\sum_{p\in\mathcal{P}_i}F_{\mathcal{S}\setminus\{i\}}\bigl(p^k\beta;\,Y/p\bigr).
\end{equation}

\emph{Envelopes.} We fix a number $\delta_1$ with $0<\delta_1\le1$; the costs $\mathfrak{c}$ of
\S\ref{ss:Ktransfer} are formed with it. Let $B_\emptyset(0):=0$ and
$B_\emptyset(y):=k\,y\,\mathcal{G}(y/\rho_\emptyset)$ for $y>0$, and for nonempty $\mathcal{S}$ let
\[
B_{\mathcal{S}}(y):=\min_{i\in\mathcal{S}}\Bigl(B^\sharp_{\mathcal{S}\setminus\{i\}}(y)+
\mathfrak{c}(y;\rho_{\mathcal{S}},\vartheta_i)\Bigr)\qquad(y\ge0).
\]
Here $\vartheta_i<\rho_{\mathcal{S}}$ for $i\in\mathcal{S}$, so that the costs are defined. By
Lemma~\ref{lem:Apot}(i), applied with $x=\rho_\emptyset$ and with arbitrarily small $\gamma$, the function
$B_\emptyset$ is nondecreasing; hence all the functions $B_{\mathcal{S}}$ are nondecreasing, with values in
$[0,\infty)$. They depend on $z_0$, on the numbers $\vartheta_j$ and on $\delta_1$, and
$B_{\mathcal{S}}$ depends on $\mathcal{S}$ only through the numbers $\vartheta_j$ with $j\in\mathcal{S}$ and their
multiplicities.

\begin{proposition}\label{prop:Kenv}
Let $\varepsilon'>0$. Suppose that $\gamma$ and $\varepsilon$ in \eqref{eq:Aparams} are sufficiently small in terms
of $k$, $r$, the numbers $\vartheta_j$, $\delta_1$, $z_0$ and $\varepsilon'$, that $\eta$ is sufficiently small, and
that $P$ is sufficiently large. Then, for every $\mathcal{S}\subseteq\{1,\dots,r\}$, every real $Y$ with
$(2\cdot4^r)^{\#\mathcal{S}-r}P^{\rho_{\mathcal{S}}}\le Y\le P^{\rho_{\mathcal{S}}}$ and every $y\ge0$,
\[
\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |F_{\mathcal{S}}(\beta;Y)|\ge P^{\rho_{\mathcal{S}}-y}\bigr\}\le
P^{-k\rho_{\mathcal{S}}+B_{\mathcal{S}}(y+\varepsilon')+\varepsilon'} .
\]
\end{proposition}
\begin{proof}
We use induction on the number of elements of $\mathcal{S}$, and prove the assertion for all $\varepsilon'>0$ at each
stage.

\emph{The case $\mathcal{S}=\emptyset$.} Let $Y=P^x$; then $\rho_\emptyset-\varepsilon\le x\le\rho_\emptyset$ for
large $P$, and $\gamma\le x$ when $\gamma\le\frac12\rho_\emptyset$. The indicator function of
$\mathcal{A}(Y,Y^\eta)$ belongs to $\mathcal{W}(Y)$, because $Y^\eta\le R$. As $Y\le P^{\rho_\emptyset}$, the set in
question is contained in the set of the $\beta$ with $|g(\beta;Y)|\ge Y/P^y$, whose measure is at most
$Y^{-k}D(Y,P^y)$. By Lemma~\ref{lem:Cpot}, Lemma~\ref{lem:Apot}(iii) applies to $\mathcal{G}$ with $u=c_0$, and gives
$D(P^x,P^y)\le P^{4k\gamma+2\varepsilon+\Phi(x,y)}$, where
\[
\Phi(x,y)=ky\,\mathcal{G}\bigl(\max\{y,\gamma c_0\}/x\bigr)\le ky\,\mathcal{G}\bigl(\max\{y,\gamma c_0\}/
\rho_\emptyset\bigr),
\]
because $\mathcal{G}$ is nonincreasing. For $y\ge\gamma c_0$ the last number is $B_\emptyset(y)$, and for
$y<\gamma c_0$ it is at most $B_\emptyset(\gamma c_0)$. By \eqref{eq:CLip} the product $z\,\mathcal{G}(z)$ tends to
$0$ with $z$. So, when $\gamma$ and $\varepsilon$ are small,
\[
4k\gamma+(k+2)\varepsilon+B_\emptyset(\gamma c_0)\le\varepsilon',
\]
and the assertion follows, since $Y^{-k}\le P^{-k\rho_\emptyset+k\varepsilon}$ and $B_\emptyset$ is nonnegative and
nondecreasing.

\emph{The inductive step.} Let $\mathcal{S}\ne\emptyset$, let $Y$ be as in the proposition, and write
$\rho:=\rho_{\mathcal{S}}$ and $F:=F_{\mathcal{S}}(\,\cdot\,;Y)$. We may suppose that $y\le1$: for $y>1$ the exponent
on the right is positive, because $B_{\mathcal{S}}(y)\ge B^\sharp_{\mathcal{S}\setminus\{i\}}(y)\ge(k+1)y$ for some
$i$. Let $\varepsilon_9>0$ be so small that $(k+9)\varepsilon_9\le\varepsilon'$ and that, for every $i\in\mathcal{S}$,
Lemma~\ref{lem:Ktransfer} holds with $\varepsilon_9$ in place of $\varepsilon$ for the numbers $\rho$ and
$\vartheta_i$. Let $i\in\mathcal{S}$, and write $\vartheta:=\vartheta_i$. We apply that lemma with $N:=Y$, $M:=M_i$ and
$\mathcal{P}:=\mathcal{P}_i$, with $c_p$ the indicator function of $\mathcal{N}_{\mathcal{S}\setminus\{i\}}(Y/p)$,
and with $c$ the indicator function of $\mathcal{N}_{\mathcal{S}}(Y)$; then \eqref{eq:KMN} holds for large $P$,
$G_p=F_{\mathcal{S}\setminus\{i\}}(\,\cdot\,;Y/p)$, the sum of the lemma is $F$ by \eqref{eq:Krec}, and $A=F$. The
numbers $Y/p$ lie in the range of the proposition for $\mathcal{S}\setminus\{i\}$, and
$\rho_{\mathcal{S}\setminus\{i\}}=\rho-\vartheta$. So, by the inductive hypothesis with $\varepsilon_9$ in place of
$\varepsilon'$, the hypothesis \eqref{eq:Kchild} holds with $C(v):=B_{\mathcal{S}\setminus\{i\}}(v+\varepsilon_9)$.
The marked numbers $x\in\mathcal{N}_{\mathcal{S}}(Y)$ that are divisible by $p\in\mathcal{P}_i$ are the numbers $pz$
with $z\in\mathcal{N}_{\mathcal{S}\setminus\{i\}}(Y/p)$; hence
\begin{equation}\label{eq:Knonunit}
A(\alpha)-A_p(\alpha)=G_p(p^k\alpha),\qquad|G_p|\le Y/p\le\tfrac14P^{\rho-\vartheta}.
\end{equation}
For integers $h\ge0$ let $x_h:=h\log2/\log P$, and let $\mathfrak{T}_h$ be the set of the $\alpha\in\mathbb{T}$ with
$\frac12P^{\rho-x_h}<|F(\alpha)|\le P^{\rho-x_h}$. As $|F|\le P^\rho$, the set of the proposition is covered by the
sets $\mathfrak{T}_h$ with $x_h\le y$. Let $\mathfrak{T}_h'$ be the set of the $\alpha\in\mathfrak{T}_h$ with
$|G_p(p^k\alpha)|>\frac14P^{\rho-x_h}$ for some $p\in\mathcal{P}_i$. By \eqref{eq:Knonunit} it is empty when
$x_h\le\vartheta$. When $x_h>\vartheta$, the map $\alpha\mapsto p^k\alpha$ preserves the measure, and
\eqref{eq:Kchild}, applied with $v=x_h-\vartheta+\varepsilon_9$, shows that
\[
\operatorname{meas}\mathfrak{T}_h'\le2M_i\,P^{-k(\rho-\vartheta)+C(x_h-\vartheta+\varepsilon_9)+\varepsilon_9}\le
P^{-k\rho+C^\sharp(x_h+\varepsilon_9)+3\varepsilon_9},
\]
because $C^\sharp(x_h+\varepsilon_9)\ge C(x_h-\vartheta+\varepsilon_9)+(k+1)\vartheta$. On
$\mathfrak{T}_h\setminus\mathfrak{T}_h'$ the conditions \eqref{eq:Kanchor} hold with $x_h$ and $x_h+\varepsilon_9$
in place of $x$ and $y$, by \eqref{eq:Knonunit} and because $\frac12P^{\rho-x_h}\ge P^{\rho-x_h-\varepsilon_9}$; so
Lemma~\ref{lem:Ktransfer} bounds the measure of this set by
$P^{-k\rho+C^\sharp(x_h+6\varepsilon_9)+\mathfrak{c}(x_h)+(k+7)\varepsilon_9}$, where
$\mathfrak{c}=\mathfrak{c}(\,\cdot\,;\rho,\vartheta)$. There are at most $2\log P$ numbers $h$ with $x_h\le y\le1$,
and $C^\sharp$ and $\mathfrak{c}$ are nondecreasing. Moreover
$C^\sharp(y+6\varepsilon_9)\le B^\sharp_{\mathcal{S}\setminus\{i\}}(y+7\varepsilon_9)$, by the definition of $C$.
Hence the measure of the set of the proposition is at most
\[
P^{-k\rho+B^\sharp_{\mathcal{S}\setminus\{i\}}(y+7\varepsilon_9)+\mathfrak{c}(y+7\varepsilon_9;\rho,\vartheta_i)+(k+8)\varepsilon_9}
\]
for each $i\in\mathcal{S}$. With an index $i$ for which the minimum that defines
$B_{\mathcal{S}}(y+7\varepsilon_9)$ is attained, this is the assertion, because $B_{\mathcal{S}}$ is nondecreasing.
\end{proof}

From now on $F$ denotes the sum over the marked numbers up to $P$ with all $r$ primes, and $B$ its envelope:
\[
F(\alpha):=F_{\{1,\dots,r\}}(\alpha;P),\qquad B:=B_{\{1,\dots,r\}},\qquad
B_{(i)}:=B_{\{1,\dots,r\}\setminus\{i\}}\quad(1\le i\le r).
\]
As in Appendix~\ref{s:appC}, $\mathscr{F}(\alpha)$ is the sum of $e(\alpha x^k)$ over $1\le x\le P$.

\begin{proposition}\label{prop:Kanchor}
Let $\varepsilon'>0$, and let the parameters be as in Proposition~\textup{\ref{prop:Kenv}}. Let $1\le i\le r$, let
$0\le x\le\vartheta_i$ and $y\ge0$. Then the set of the $\alpha\in\mathbb{T}$ with
\[
\tfrac12P^{1-x}<|\mathscr{F}(\alpha)|\le P^{1-x}\qquad\text{and}\qquad|F(\alpha)|\ge P^{1-y}
\]
has measure at most $P^{-k+B^\sharp_{(i)}(y+\varepsilon')+\mathfrak{c}(x;1,\vartheta_i)+\varepsilon'}$.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:Ktransfer} with $\rho=1$, $N=P$, $\vartheta=\vartheta_i$, $M=M_i$ and
$\mathcal{P}=\mathcal{P}_i$, with the number $\varepsilon_9$ and the functions $c_p$ and $C$ of the preceding
proof for $\mathcal{S}=\{1,\dots,r\}$ and $Y=P$, and with $c(x)=1$ for $x\le P$; then $A=\mathscr{F}$, and the sum of the lemma
is $F$. The number of the $x\le P$ that are divisible by $p\in\mathcal{P}_i$ is at most
$P/p\le\frac14P^{1-\vartheta_i}\le\frac14P^{1-x}$. So \eqref{eq:Kanchor} holds on the set in question, and the lemma
gives the bound $P^{-k+C^\sharp(y+5\varepsilon_9)+\mathfrak{c}(x;1,\vartheta_i)+(k+7)\varepsilon_9}$, in which
$C^\sharp(y+5\varepsilon_9)\le B^\sharp_{(i)}(y+6\varepsilon_9)$.
\end{proof}

\subsubsection{The arcs of height greater than a small power of \texorpdfstring{$P$}{P}}\label{ss:Kminor}
Let $a$ and $n$ be natural numbers; they are the numbers of the variables up to $P$ and of the marked variables. Let
$d$ be a real number with $\frac12\le d<1$, let $\ell$, $\nu$ and $\sigma=(1-d)/2^{\nu-1}$ be the numbers of
\S\ref{ss:Jmean} for $d$, and suppose that \eqref{eq:Jell} holds and that $\vartheta_r<d$. Put
\[
w:=k(k+1),\qquad\varrho_d:=\min\bigl\{\tfrac1k,\ \tfrac12(1-d)\bigr\}.
\]
For $x,y\ge0$ let $\mathfrak{b}(x,y)$ be the least of the following numbers:
\begin{enumerate}
\item[\textup{(b1)}] the numbers $k$, $B(y)$ and $wx-1$;
\item[\textup{(b2)}] the numbers $B^\sharp_{(i)}(y)+\mathfrak{c}(x;1,\vartheta_i)$ for those $i\le r$ for which
$x\le\vartheta_i$;
\item[\textup{(b3)}] if $x\le\varrho_d-\delta_1$ and $y\le\sigma-\delta_1$, the two numbers
\[
\max\bigl\{wx-1-d+2y,\ B(y)-w\,(d-x)\bigr\},\qquad\max\bigl\{wx-1-d,\ B(y)-w\,(1-d-2y-x)\bigr\}.
\]
\end{enumerate}
We shall see that the measure of the set of the $\alpha$ of height greater than $P$ at which $\mathscr{F}$ is about
$P^{1-x}$ and $F$ is about $P^{1-y}$ is at most about $P^{-k+\mathfrak{b}(x,y)}$: the numbers in \textup{(b1)} come from
the trivial bound, from Proposition~\ref{prop:Kenv} and from Lemma~\ref{lem:Cminor}, those in \textup{(b2)} from
Proposition~\ref{prop:Kanchor}, and those in \textup{(b3)} from the two parts of Proposition~\ref{prop:Jlevel}.

\begin{proposition}\label{prop:Kminor}
Let $k$, $r$, the numbers $\vartheta_j$, $\delta_1$, $a$, $n$ and $d$ be as above, and let $\kappa_0$ and $\delta$
be real numbers with $0<\kappa_0\le1$ and $\delta>0$. Suppose that for some $\delta_0$ and $\varepsilon_2$ as in
\eqref{eq:Aparams} there is a number $z_0\in[c_0,\frac1{10})$ with \eqref{eq:Cswitch} such that the functions $B$,
$B_{(i)}$ and $\mathfrak{b}$ that are formed with $\mathcal{G}=\mathcal{G}_{z_0}$ have the following two properties:
\begin{enumerate}
\item[\textup{(K1)}] $a\,x+n\,y-\mathfrak{b}(x,y)\ge\delta$ for all $x,y\ge0$;
\item[\textup{(K2)}] $a\kappa/k+n\,y-\min\{B(y),2\kappa\}\ge\delta$ for all $y\ge0$ and all $\kappa$ with
$\kappa_0\le\kappa\le1$.
\end{enumerate}
If $\gamma$ and $\varepsilon$ satisfy \eqref{eq:Aparams} and are sufficiently small, and if $\eta$ is sufficiently
small, then
\[
\int_{\mathfrak{m}(P^{\kappa_0})}|\mathscr{F}(\alpha)|^a\,|F(\alpha)|^n\,\mathrm{d}\alpha\ll P^{a+n-k-\delta/2}.
\]
\end{proposition}
\begin{proof}
Let $\varepsilon_8>0$ be so small that $(w+2a+3n+8)\varepsilon_8\le\frac14\delta$ and $4\varepsilon_8\le\delta_1$,
and let the parameters be such that Propositions~\ref{prop:Kenv} and~\ref{prop:Kanchor} hold with $\varepsilon_8$ in
place of $\varepsilon'$. For integers $g,h\ge0$ put $x_g:=g\log2/\log P$ and $y_h:=h\log2/\log P$, so that
$2^{-g}P=P^{1-x_g}$, and let $\mathfrak{U}_{g,h}$ be the set of the $\alpha\in\mathbb{T}$ with
\[
\tfrac12P^{1-x_g}<|\mathscr{F}(\alpha)|\le P^{1-x_g}\qquad\text{and}\qquad\tfrac12P^{1-y_h}<|F(\alpha)|\le P^{1-y_h}.
\]
On the set where $|\mathscr{F}|\le P^{1-(k+1)/a}$ the integrand is at most $P^{a+n-k-1}$, and so it is on the set
where $|F|\le P^{1-(k+1)/n}$. The rest of $\mathbb{T}$ is covered by $O((\log P)^2)$ sets $\mathfrak{U}_{g,h}$ with
$x_g\le(k+1)/a$ and $y_h\le(k+1)/n$, and on $\mathfrak{U}_{g,h}$ the integrand is at most $P^{a(1-x_g)+n(1-y_h)}$.

\emph{Arcs of height greater than $P$.} Let $x':=x_g+2\varepsilon_8$ and $y':=y_h+3\varepsilon_8$. We show that
\begin{equation}\label{eq:Kcell}
\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll P^{-k+\mathfrak{b}(x',y')+(w+5)\varepsilon_8}.
\end{equation}
Then \textup{(K1)}, applied at the point $(x',y')$, shows that the integral over
$\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ is $\ll P^{a+n-k-\delta+(w+2a+3n+5)\varepsilon_8}$. Each of the numbers that
define $\mathfrak{b}(x',y')$ has to be shown to bound the exponent of the measure. For $k$ this is trivial. For large
$P$ the set $\mathfrak{U}_{g,h}$ is contained in the set where $|F|\ge P^{1-y_h-\varepsilon_8}$, whose measure is at
most $P^{-k+B(y_h+2\varepsilon_8)+\varepsilon_8}$, by Proposition~\ref{prop:Kenv} for
$\mathcal{S}=\{1,\dots,r\}$ and $Y=P$; and $B(y_h+2\varepsilon_8)\le B(y')$. On $\mathfrak{U}_{g,h}$ one has
$|\mathscr{F}|\ge P^{1-x_g-\varepsilon_8}$, so that Lemma~\ref{lem:Cminor}, with $\varepsilon'=\varepsilon_8$, gives
\[
P^{w(1-x_g-\varepsilon_8)}\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll P^{w-k-1+\varepsilon_8},
\]
and $wx_g+w\varepsilon_8\le wx'$. This settles \textup{(b1)}. Let $i\le r$ and $x'\le\vartheta_i$. Then
$x_g\le\vartheta_i$, and Proposition~\ref{prop:Kanchor}, with $x_g$ and $y_h+\varepsilon_8$ in place of $x$ and $y$,
bounds the measure of $\mathfrak{U}_{g,h}$ by
$P^{-k+B^\sharp_{(i)}(y_h+2\varepsilon_8)+\mathfrak{c}(x_g;1,\vartheta_i)+\varepsilon_8}$; the functions
$B^\sharp_{(i)}$ and $\mathfrak{c}$ are nondecreasing. This settles \textup{(b2)}.

Now let $x'\le\varrho_d-\delta_1$ and $y'\le\sigma-\delta_1$. Let $P<Q\le P^{1+d+\varepsilon_8}$ and
$\alpha\in\mathfrak{N}(Q;P)$. As in the proof of Proposition~\ref{prop:Gmixed}, with $\varepsilon_8$ in place of
$\varepsilon_7$, we have $\mathscr{F}(\alpha)\ll P^{1-\varrho_d+3\varepsilon_8}$, and this is smaller than
$\frac12P^{1-x_g}$ for large $P$, because $x_g\le\varrho_d-4\varepsilon_8$. So $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$
is contained in $\mathfrak{m}(P^{1+d+\varepsilon_8})$. Put $T:=\frac12P^{1-y_h}$; then
$T\ge P^{1-y_h-\varepsilon_8}\ge P^{1-\sigma+\varepsilon_8}$. The indicator function of the set of the marked numbers
$\mathcal{N}_{\{1,\dots,r\}}(P)$ satisfies the hypotheses of Proposition~\ref{prop:Glevel} on the function $a$ there:
the prime factors of a marked number lie in the intervals $(M_j,2M_j]$ or are at most $P^\eta$, and
$2M_r<P^d$ for large $P$. So both parts of Proposition~\ref{prop:Jlevel} apply to $F$, with $\varepsilon_8$ in place
of $\varepsilon$, and $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ is contained in the set $\mathfrak{B}$ of that
proposition. There $P/T\le P^{y_h+\varepsilon_8}$, and
$\operatorname{meas}\mathfrak{B}\le P^{-k+B(y_h+2\varepsilon_8)+\varepsilon_8}$, as before. Since
$|\mathscr{F}|>\frac12P^{1-x_g}$ on $\mathfrak{U}_{g,h}$, part~(i) gives
\[
P^{w(1-x_g)}\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll
P^{w-k-1-d+2y_h+3\varepsilon_8}+P^{(1-d)w-k+B(y_h+2\varepsilon_8)+\varepsilon_8},
\]
and part~(ii), in which $\Upsilon\le P^{d+2y_h+3\varepsilon_8}$, gives
\[
P^{w(1-x_g)}\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll
P^{w-k-1-d+\varepsilon_8}+P^{(d+2y_h+3\varepsilon_8)w-k+B(y_h+2\varepsilon_8)+\varepsilon_8}.
\]
The exponents of the measure that result are at most the two numbers of \textup{(b3)} at the point $(x',y')$, up to
$(w+1)\varepsilon_8$. This proves \eqref{eq:Kcell}.

\emph{Arcs of height between $P^{\kappa_0}$ and $P$.} Let $P^{\kappa_0}\le Q\le P$, and write $Q=P^\kappa$. The
argument in the proof of Lemma~\ref{lem:Cmajor} gives $\mathscr{F}(\alpha)\ll PQ^{-1/k}$ for
$\alpha\in\mathfrak{N}(Q;P)$; it uses the inequality $Q\le P$ only. By \textup{(A1)} the measure of
$\mathfrak{N}(Q;P)$ is at most $2P^{-k+2\kappa}$. Let $\mathfrak{U}_h$ be the set of the $\alpha\in\mathfrak{N}(Q;P)$
with $\frac12P^{1-y_h}<|F(\alpha)|\le P^{1-y_h}$. Its measure is at most the smaller of $2P^{-k+2\kappa}$ and
$P^{-k+B(y_h+2\varepsilon_8)+\varepsilon_8}$, and on it the integrand is $\ll P^{a(1-\kappa/k)+n(1-y_h)}$. By
\textup{(K2)}, applied with $y_h+2\varepsilon_8$ in place of $y$, the integral over $\mathfrak{U}_h$ is
$\ll P^{a+n-k-\delta+(2n+1)\varepsilon_8}$. The part of $\mathfrak{N}(Q;P)$ on which $|F|\le P^{1-(k+1)/n}$ contributes
at most $P^{a+n-k-1}$. The set $\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{\kappa_0};P)$ is contained in the union of
$O(\log P)$ sets $\mathfrak{N}(2^{-j}P;P)$ with $2^{-j}P\ge P^{\kappa_0}$.

\emph{Conclusion.} The set $\mathfrak{m}(P^{\kappa_0})$ is the union of $\mathfrak{m}(P)$ and of
$\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{\kappa_0};P)$. As $\delta\le1$ may be supposed, the bounds above give the
proposition.
\end{proof}

\subsubsection{The arcs of smaller height, and the theorem}\label{ss:Kmajor}
On the arcs of height at most $P^{\kappa_0}$ we use the estimate \textup{(B3)} of \S\ref{ss:arcs} for the sums
$g(\,\cdot\,;Y)$, which are the sums $f$ of that section with $Y$ in place of $P$. Let
\[
\mathcal{D}:=\sum_{p_1\in\mathcal{P}_1}\dots\sum_{p_r\in\mathcal{P}_r}\frac1{p_1\cdots p_r};
\]
thus $(\log P)^{-r}\ll\mathcal{D}\le1$, by the prime number theorem, and $|F|\le\mathcal{D}P$.

\begin{lemma}\label{lem:Kprune}
Let $u$, $\varrho_0$ and $\kappa_0$ be real numbers with
\[
u>2\lfloor k/2\rfloor+4,\qquad0<\varrho_0<\min\Bigl\{1,\ \frac{u-2\lfloor k/2\rfloor-4}{2k}\Bigr\},\qquad
0<\kappa_0<\tfrac12\rho_\emptyset,
\]
and suppose that $u\,\vartheta_1\ge2$. If $\eta$ is sufficiently small and $P$ is large, then
\[
\int_{\mathfrak{N}(Q;P)}|F(\alpha)|^u\,\mathrm{d}\alpha\ll\mathcal{D}^uP^{u-k}Q^{-\varrho_0}\qquad(4\le Q\le P^{\kappa_0}).
\]
\end{lemma}
\begin{proof}
As $\kappa_0<\frac12$, the arcs of $\mathfrak{M}(Q;P)$ are pairwise disjoint, by \textup{(A2)}. For
$\alpha\in\mathfrak{N}(Q;P)$ let $a/q$ be the centre of the arc that contains $\alpha$; then
$\frac12Q<q+P^k|q\alpha-a|\le2Q$, by \textup{(A3)}. We write $D$ for a product $p_1\cdots p_r$ with
$p_j\in\mathcal{P}_j$, so that $F(\alpha)$ is the sum of $g(D^k\alpha;P/D)$ over these $D$, and we split
$F=F^\flat+F^\natural$, where $F^\flat(\alpha)$ is the sum of the terms with $(D,q)=1$.

A prime of $\mathcal{P}_j$ that divides $q$ divides at most $P/M_j$ of the marked numbers up to $P$, and $q\le P$
has at most $1/\vartheta_1$ prime factors in $\mathcal{P}_1\cup\dots\cup\mathcal{P}_r$. Hence
$|F^\natural|\le\vartheta_1^{-1}P^{1-\vartheta_1}$, and by \textup{(A1)} the integral of $|F^\natural|^u$ over
$\mathfrak{N}(Q;P)$ is $\ll Q^2P^{u-k-u\vartheta_1}\le P^{u-k}Q^{-\varrho_0}P^{3\kappa_0-2}$. This is admissible,
because $3\kappa_0-2<-\frac12$ and $\mathcal{D}\gg(\log P)^{-r}$.

Fix $D$, put $Y:=P/D$, and let $\mathfrak{N}_D$ be the set of the $\alpha\in\mathfrak{N}(Q;P)$ with $(D,q)=1$. For
such $\alpha$ let $\beta\in\mathbb{T}$ be the class of $D^k\alpha$. There is an integer $a'$ with
$a'\equiv aD^k\pmod q$ and $q\beta-a'=D^k(q\alpha-a)$, and then $(a',q)=1$. So $|q\beta-a'|\le QY^{-k}$ and
$q+Y^k|q\beta-a'|=q+P^k|q\alpha-a|$, which lies in $(\frac12Q,2Q]$. In particular $\beta\in\mathfrak{M}(2Q;Y)$. For
large $P$ we have $2Q\le Y^{1/2}$, because $Y\ge(2\cdot4^r)^{-r}P^{\rho_\emptyset}$; so the arcs of
$\mathfrak{M}(2Q;Y)$ are pairwise disjoint, by \textup{(A2)} for $Y$, and $\beta$ lies in the one with centre
$a'/q$. If $\beta$ belonged to $\mathfrak{M}(\frac14Q;Y)$, it would lie in an arc of $\mathfrak{M}(2Q;Y)$ whose
centre $a_1/q_1$ satisfies $q_1+Y^k|q_1\beta-a_1|\le\frac12Q$; this is impossible. The same disjointness shows that
the map $\alpha\mapsto\beta$ is injective on $\mathfrak{N}_D$: two points with the same image lie in the same arc of
$\mathfrak{M}(Q;P)$, since $a\mapsto aD^k$ permutes the reduced residues modulo $q$, and on an arc the map is
$\alpha\mapsto D^k\alpha$ up to a translation. Therefore
\[
\int_{\mathfrak{N}_D}|g(D^k\alpha;Y)|^u\,\mathrm{d}\alpha\le D^{-k}\int_{\mathfrak{M}(Y^{1/2};Y)\setminus
\mathfrak{M}(Q/4;Y)}|g(\beta;Y)|^u\,\mathrm{d}\beta\ll D^{-k}\,Y^{u-k}Q^{-\varrho_0},
\]
by \textup{(B3)} with $Y$ in place of $P$. The right hand side is $P^{u-k}D^{-u}Q^{-\varrho_0}$. By Minkowski's
inequality, the integral of $|F^\flat|^u$ over $\mathfrak{N}(Q;P)$ is $\ll(\sum_DD^{-1})^uP^{u-k}Q^{-\varrho_0}$,
and the sum over $D$ is $\mathcal{D}$.
\end{proof}

\begin{theorem}\label{thm:Kmixed}
Let $k$, $r$, the numbers $\vartheta_j$, $\delta_1$, $a$, $n$, $d$, $\kappa_0$ and $\delta$ be as in
Proposition~\textup{\ref{prop:Kminor}}, and suppose that the hypotheses of that proposition on $\delta_0$,
$\varepsilon_2$ and $z_0$ hold. Suppose in addition that
\[
a+n\ge4k+1,\qquad n>2\lfloor k/2\rfloor+4,\qquad n\,\vartheta_1\ge2,\qquad\kappa_0<\tfrac12\rho_\emptyset .
\]
For a large natural number $N$ let $P:=N^{1/k}$, and let $r(N)$ be the number of solutions of
$N=x_1^k+\dots+x_a^k+y_1^k+\dots+y_n^k$ in integers $x_i\in[1,P]$ and marked numbers
$y_j\in\mathcal{N}_{\{1,\dots,r\}}(P)$. Then, if $\eta$ is sufficiently small, one has
\[
r(N)=c(\eta)^n\,\mathcal{D}^n\,\mathfrak{S}_{a+n}(N)\,\frac{\Gamma(1+\frac1k)^{a+n}}{\Gamma(\frac{a+n}k)}\,N^{(a+n)/k-1}
\,\bigl(1+o(1)\bigr),
\]
and $\mathfrak{S}_{a+n}(N)\gg1$. In particular $G(k)\le a+n$.
\end{theorem}
\begin{proof}
Put $s:=a+n$. By orthogonality, $r(N)$ is the integral of $\mathscr{F}(\alpha)^aF(\alpha)^ne(-N\alpha)$ over
$\mathbb{T}$. Let $Y_\circ:=(2\cdot4^r)^{-r}P^{\rho_\emptyset}$, so that $P/D\ge Y_\circ$ for all the products $D$ of the
preceding proof, and let $L_\circ$ and $Q_\circ$ be the numbers $L_*$ and $Q_0$ of \textup{(V)} that are formed with
$Y_\circ$ in place of $P$. For coprime $a'$ and $q$ with $0\le a'\le q\le Q_\circ$ let $\mathfrak{K}_\circ(q,a')$ be
the set of the $\alpha\in[0,1)$ with $|\alpha-a'/q|\le Q_\circ P^{-k}$, and let $\mathfrak{K}_\circ$ be the union of
these sets; then $\mathfrak{M}(Q_\circ;P)\subseteq\mathfrak{K}_\circ$, and
$\operatorname{meas}\mathfrak{K}_\circ\le4Q_\circ^3P^{-k}$.

\emph{The complement of $\mathfrak{K}_\circ$.} It is contained in the union of the set
$\mathfrak{m}(P^{\kappa_0})$ and of the set $\mathfrak{M}(P^{\kappa_0};P)\setminus\mathfrak{M}(Q_\circ;P)$. By
Proposition~\ref{prop:Kminor} the integral of $|\mathscr{F}^aF^n|$ over the first set is $\ll P^{s-k-\delta/2}$.
The second set is contained in the union of the sets $\mathfrak{N}(2^{-j}P^{\kappa_0};P)$ with $j\ge0$ and
$2^{-j}P^{\kappa_0}>Q_\circ$. We fix $\varrho_0$ as in
Lemma~\ref{lem:Kprune} for $u=n$; that lemma and the bound $|\mathscr{F}|\le P$ show that the integral over the
second set is $\ll\mathcal{D}^nP^{s-k}Q_\circ^{-\varrho_0}$.

\emph{The arcs $\mathfrak{K}_\circ$.} Let $\alpha\in\mathfrak{K}_\circ(q,a')$ and $\beta:=\alpha-a'/q$, and let $D$
and $Y=P/D$ be as in the preceding proof. Then $(D,q)=1$, because $q\le Q_\circ<M_1$, and $D^k\alpha$ differs from a
fraction with denominator $q$ and numerator congruent to $a'D^k$ by $D^k\beta$, where
$|D^k\beta|\le Q_\circ Y^{-k}$. As $Y\ge Y_\circ$, the estimate \textup{(V)}, with $Y$ in place of $P$, applies to
$g(D^k\alpha;Y)$. In it $S(q,a'D^k)=S(q,a')$, and its error term is $O(YL_\circ^{-1/4})$. For $Z\ge1$ and real
$\gamma$ let $v_Z(\gamma)$ be the sum of $k^{-1}m^{1/k-1}e(\gamma m)$ over $1\le m\le Z^k$, so that $v=v_P$. Comparing
the sum with the integral of $k^{-1}u^{1/k-1}e(\gamma u)$ over $0\le u\le Z^k$, which is the integral of
$e(\gamma t^k)$ over $0\le t\le Z$, we find that the two differ by at most $3+2\pi|\gamma|Z$. The substitution
$t\mapsto Dt$ shows that the integral for $Z=Y$ and $\gamma=D^k\beta$ is $D^{-1}$ times the integral for $Z=P$ and
$\gamma=\beta$. Hence $v_Y(D^k\beta)=D^{-1}v(\beta)+O(1)$, and
\[
g(D^k\alpha;Y)=c(\eta)\,D^{-1}q^{-1}S(q,a')\,v(\beta)+O\bigl(D^{-1}PL_\circ^{-1/4}\bigr).
\]
Summing over $D$, and using \cite[Theorem~4.1]{Vau1997} for $\mathscr{F}$ as in the proof of
Theorem~\ref{thm:Cmixed}, we obtain
\[
F(\alpha)=c(\eta)\,\mathcal{D}\,q^{-1}S(q,a')\,v(\beta)+O\bigl(\mathcal{D}PL_\circ^{-1/4}\bigr),\qquad
\mathscr{F}(\alpha)=q^{-1}S(q,a')\,v(\beta)+O\bigl(PL_\circ^{-1/4}\bigr).
\]
The sums and the main terms are $O(\mathcal{D}P)$ and $O(P)$, respectively. So
\[
\mathscr{F}(\alpha)^aF(\alpha)^n=c(\eta)^n\mathcal{D}^n\bigl(q^{-1}S(q,a')v(\beta)\bigr)^s+
O\bigl(\mathcal{D}^nP^sL_\circ^{-1/4}\bigr)\qquad(\alpha\in\mathfrak{K}_\circ(q,a')),
\]
and integration gives, in the notation of \S\ref{ss:major},
\[
\int_{\mathfrak{K}_\circ}\mathscr{F}(\alpha)^aF(\alpha)^ne(-N\alpha)\,\mathrm{d}\alpha=c(\eta)^n\mathcal{D}^n\,
\mathfrak{S}_s(N;Q_\circ)\,\mathfrak{J}_s(N;Q_\circ)+O\bigl(\mathcal{D}^nP^{s-k}L_\circ^{-1/20}\bigr).
\]
As $s>4k$, the estimates of \S\ref{ss:major} for $\mathfrak{S}_s(N;X)$ and $\mathfrak{J}_s(N;X)$ apply with
$X=Q_\circ$, and $1\ll\mathfrak{S}_s(N)\ll1$.

\emph{Conclusion.} The numbers $Q_\circ$ and $L_\circ$ tend to infinity with $N$, and $P^{-\delta/2}$ is
$o(\mathcal{D}^n)$, because $\mathcal{D}\gg(\log P)^{-r}$. This gives the asymptotic formula. For large $N$ it shows
that $r(N)>0$, and each solution represents $N$ as a sum of $a+n$ positive $k$-th powers.
\end{proof}

\subsubsection{Numerical values}\label{ss:Knum}
Conditions \textup{(K1)} and \textup{(K2)} involve the potential through the function $B_\emptyset$, and the numbers
$\vartheta_j$ through the thresholds $\varsigma_1$ and $\varsigma_2$, which are rational when $\rho$ and $\vartheta$
are. Both conditions are monotone: they remain true when the functions $B$ and $B^\sharp_{(i)}$ are replaced by
smaller ones. So it suffices to bound the envelopes from above, for all $\delta_0$ and $\varepsilon_2$ with
\eqref{eq:Csmallpar}, and to verify the two conditions for the bounds. We use the cells $[\zeta_i,\zeta_{i+1})$ of
\S\ref{ss:Cnum} and the numbers $\hat\theta_i$, $\hat S_i$, $\underline{\hat S}_i$ and $\hat{\mathcal{G}}_i$ that
are defined there, for a switch point $z_0=\zeta_{i_0}$ with $i_0\ge1$. By Lemma~\ref{lem:Ccells} they bound
$\mathcal{G}_{z_0}$ on $[\zeta_0,\zeta_{\mathrm{end}})$, and $\mathcal{G}_{z_0}=\Psi^\circ$ on
$[\zeta_{\mathrm{end}},\infty)$. The levels $y/\rho_\emptyset$ at which $B_\emptyset$ needs the potential are
arbitrarily small, so that a bound below $\zeta_0=c_0$ is needed as well.

\begin{lemma}\label{lem:Ktail}
Suppose that \eqref{eq:Csmallpar} holds, and let $z_0=\zeta_{i_0}$ with $i_0\ge1$ satisfy \eqref{eq:Cswitch}. Let
$\hat\kappa$ be a real number with $1<\hat\kappa\le\hat S_0/\zeta_0$. Let $0<z<\zeta_0$, let $m\ge1$ be an integer
with $\hat\kappa^{m-1}z<\zeta_1$, and let $w$ be a real number with
$0<w\le\min\{\hat\kappa^mz,\underline{\hat S}_0\}$. Then
\[
\mathcal{G}_{z_0}(z)\le\frac{2(m-1)}k+\max\Bigl\{\Psi^\circ(z_0),\ \frac2k+\mathcal{G}_{z_0}(w)\Bigr\}.
\]
\end{lemma}
\begin{proof}
Write $\mathcal{G}:=\mathcal{G}_{z_0}$. Let $0<v<\zeta_1$. As in the proof of Lemma~\ref{lem:Ccells}, with
$t_0:=2\zeta_1(1+\sigma)$ there, we have $\theta(v)\ge\check\theta(t_0)$, and therefore
$S(v)\ge v/(1-\hat\theta_0/k)\ge\hat\kappa v$; recall that $\hat S_0$ is the number $\zeta_0/(1-\hat\theta_0/k)$,
rounded downwards. By the same lemma, $S(v)\ge\underline{\hat S}_0$ for $\zeta_0\le v\le\frac15$. Hence
\[
\underline{S}(x)\ge\min\{\hat\kappa x,\ \underline{\hat S}_0\}\qquad(0<x<\zeta_1).
\]
For these $x$ we have $x<z_0$, and $\mathcal{G}$ is nonincreasing, by Lemma~\ref{lem:Cpot}. So \eqref{eq:Cpot} gives
\[
\mathcal{G}(x)\le\max\Bigl\{\Psi^\circ(z_0),\ \frac2k+\max\bigl\{\mathcal{G}(\hat\kappa x),\,
\mathcal{G}(\underline{\hat S}_0)\bigr\}\Bigr\}\qquad(0<x<\zeta_1).
\]
Let $x_j:=\hat\kappa^jz$ and $U_j:=2(m-1-j)/k+\max\{\Psi^\circ(z_0),\frac2k+\mathcal{G}(w)\}$ for $0\le j\le m-1$.
We have $x_j<\zeta_1$, and $\mathcal{G}(\underline{\hat S}_0)\le\mathcal{G}(w)$. As $w\le\hat\kappa x_{m-1}$, the last
display gives $\mathcal{G}(x_{m-1})\le U_{m-1}$. If $j<m-1$ and $\mathcal{G}(x_{j+1})\le U_{j+1}$, it gives
$\mathcal{G}(x_j)\le\frac2k+U_{j+1}=U_j$, because $U_{j+1}$ is at least $\Psi^\circ(z_0)$ and at least
$\mathcal{G}(w)$. So $\mathcal{G}(z)=\mathcal{G}(x_0)\le U_0$.
\end{proof}

\emph{The potential.} For $z\ge\zeta_0$ let $\hat{\mathcal{G}}(z)$ be the number $\hat{\mathcal{G}}_i$ of the cell
that contains $z$ if $z<\zeta_{\mathrm{end}}$, and $\Psi^\circ(z)$, rounded upwards, if $z\ge\zeta_{\mathrm{end}}$.
For $0<z<\zeta_0$ let $\hat{\mathcal{G}}(z)$ be the right hand side of Lemma~\ref{lem:Ktail}, rounded upwards, with
$\hat{\mathcal{G}}(w)$ in place of $\mathcal{G}_{z_0}(w)$ and with the following choices: $\hat\kappa$ is the
quotient $\hat S_0/\zeta_0$, rounded downwards; the products $\hat\kappa^jz$ are formed one factor at a time and
rounded downwards, $m$ is the first exponent for which the result is at least $\zeta_0$, and $w$ is the smaller of
that result and $\underline{\hat S}_0$. Then $w\ge\zeta_0$, and $\hat\kappa^{m-1}z<\zeta_1$, because $m<1000$ in
all cases, so that the rounding changes the products by less than the factor $1+10^{-12}$, whereas
$\zeta_1/\zeta_0$ is about $1+4\cdot10^{-6}$. By Lemmas~\ref{lem:Ccells} and~\ref{lem:Ktail} we have
$\mathcal{G}_{z_0}(z)\le\hat{\mathcal{G}}(z)$ for all $z>0$, whenever \eqref{eq:Csmallpar} holds.

\emph{The envelopes.} Let $h:=2^{-22}$ and $I:=2^{21}$, and let $y_i:=ih$ for $0\le i\le I$, so that
$y_I=\frac12$. For a nondecreasing sequence $E=(E[i])_{0\le i\le I}$ of real numbers we put
\[
E^\sharp[i]:=\max_{0\le i'\le i}\bigl(E[i']-(k+1)\,y_{i'}\bigr)+(k+1)(y_i+h)\qquad(0\le i\le I);
\]
this sequence is nondecreasing. For $\mathcal{S}\subseteq\{1,\dots,r\}$ we define sequences $E_{\mathcal{S}}$ by
$E_\emptyset[0]:=0$,
\[
E_\emptyset[i]:=\max\bigl\{E_\emptyset[i-1],\ k\,y_i\,\hat{\mathcal{G}}(y_i/\rho_\emptyset)\bigr\}\qquad
(1\le i\le I),
\]
and, for nonempty $\mathcal{S}$ and $0\le i\le I$,
\[
E_{\mathcal{S}}[i]:=\min_{j\in\mathcal{S}}\Bigl(E^\sharp_{\mathcal{S}\setminus\{j\}}[i]+
\mathfrak{c}(y_i;\rho_{\mathcal{S}},\vartheta_j)\Bigr),
\]
where the quotient $y_i/\rho_\emptyset$ is rounded downwards and all the other operations are rounded upwards;
the numbers $y_i$, $(k+1)y_i$ and $2y_i$ are floating point numbers, and the case of the definition of
$\mathfrak{c}$ that applies at $y_i$ is decided in rational arithmetic.

\begin{lemma}\label{lem:Kgrid}
Suppose that \eqref{eq:Csmallpar} holds. Then, for every $\mathcal{S}\subseteq\{1,\dots,r\}$ and $0\le i\le I$,
\[
B_{\mathcal{S}}(y)\le E_{\mathcal{S}}[i]\qquad\text{and}\qquad B^\sharp_{\mathcal{S}}(y)\le E^\sharp_{\mathcal{S}}[i]
\qquad(0\le y\le y_i).
\]
\end{lemma}
\begin{proof}
The function $B_\emptyset$ is nondecreasing, $\mathcal{G}_{z_0}\le\hat{\mathcal{G}}$, and $\mathcal{G}_{z_0}$ is
nonincreasing; this gives the first inequality for $\mathcal{S}=\emptyset$. Let $C$ be a function on $[0,\infty)$ and
$E$ a nondecreasing sequence with $C(v)\le E[i]$ for $0\le v\le y_i$, and let $0\le y\le y_i$ and $0\le v\le y$. If
$v=0$, then $C(v)+(k+1)(y-v)\le E[0]+(k+1)y_i$. Otherwise $y_{i'-1}<v\le y_{i'}$ for some $i'$ with $1\le i'\le i$,
and $C(v)+(k+1)(y-v)\le E[i']+(k+1)(y_i-y_{i'}+h)$. So $C^\sharp(y)\le E^\sharp[i]$. Now the assertions follow by
induction on the number of elements of $\mathcal{S}$, because the costs $\mathfrak{c}$ are nondecreasing.
\end{proof}

\emph{The two conditions.} Put $E:=E_{\{1,\dots,r\}}$, and let $E''[i]:=E[i]+2w\,y_i$, rounded upwards, where
$w=k(k+1)$. By Lemma~\ref{lem:Kgrid} we have $B(y)+2wy\le E''[i]$ for $0\le y\le y_i$. For a nondecreasing sequence
$E'$ and a real number $q$ let $Y(E',q)$ be the number $y_i$ for the largest $i\le I$ with $E'[i]<q$, and
$Y(E',q):=0$ if there is no such $i$. If $C$ is a function with $C(v)\le E'[i]$ for $0\le v\le y_i$, and if
$C(y)\ge q$ for some $y\ge0$, then $y\ge Y(E',q)$. Let $J:=2^{15}$ and $b_j:=j/J$, and for $B\ge0$ let
\[
g(B):=\max\Bigl\{\frac{a\kappa_0}k-B,\ -\Bigl(1-\frac a{2k}\Bigr)\min\{B,2\}\Bigr\}.
\]

\begin{lemma}\label{lem:Kverify}
Let the hypotheses of Proposition~\textup{\ref{prop:Kminor}} on $k$, $r$, the numbers $\vartheta_j$, $\delta_1$,
$a$, $n$, $d$ and $\kappa_0$ hold, let $a<2k$ and $0<\delta\le1/J$, and let $z_0=\zeta_{i_0}$ with $i_0\ge1$
satisfy \eqref{eq:Cswitch}. Suppose that the following two statements are true.
\begin{enumerate}
\item[\textup{(i)}] For each integer $j$ with $-1\le j\le kJ$ there are an integer $m\ge0$ and real numbers
$t_0\le t_1\le\dots\le t_m$ with $t_0\le(1+b_j)/w$ such that
\[
a\,t_m+n\,Y(E,b_j)\ge b_{j+1}+\delta\qquad\text{and}\qquad a\,t_{l-1}+n\,Y_j(t_l)\ge b_{j+1}+\delta\quad(1\le l\le m).
\]
Here, for $t\ge0$, the number $Y_j(t)$ is the largest of the following numbers: the number $Y(E,b_j)$; the numbers
$Y(E^\sharp_{(i)},\,b_j-\mathfrak{c}(t;1,\vartheta_i))$ for those $i\le r$ for which $t\le\vartheta_i$, where
$E_{(i)}:=E_{\{1,\dots,r\}\setminus\{i\}}$; and, if $t\le\varrho_d-\delta_1$, the number
\[
\min\Bigl\{\sigma-\delta_1,\ \max\Bigl\{\min\bigl\{\tfrac12(b_j+1+d-wt),\ Y\bigl(E,\,b_j+w(d-t)\bigr)\bigr\},\
Y_j''(t)\Bigr\}\Bigr\},
\]
where $Y_j''(t):=Y(E'',\,b_j+w(1-d-t))$ if $wt-1-d<b_j$, and $Y_j''(t):=0$ otherwise.
\item[\textup{(ii)}] One has $n\,y_{i-1}+g(E[i])\ge\delta$ for $0\le i\le I$, where $y_{-1}:=0$, and
$\frac12n+a/k-2\ge\delta$.
\end{enumerate}
Then \textup{(K1)} and \textup{(K2)} hold for all $\delta_0$ and $\varepsilon_2$ with \eqref{eq:Csmallpar}.
\end{lemma}
\begin{proof}
\textup{(K1)}. Let $x,y\ge0$ and $\beta:=\mathfrak{b}(x,y)$; then $\beta\le k$. If $\beta<-1/J$, then
$ax+ny-\beta>\delta$. Otherwise there is a $j$ with $-1\le j\le kJ$ and $b_j\le\beta<b_{j+1}$, and each of the
numbers in \textup{(b1)--(b3)} that define $\mathfrak{b}(x,y)$ is at least $b_j$. As $wx-1\ge b_j$, we have
$x\ge t_0$; as $B(y)\ge b_j$, we have $y\ge Y(E,b_j)$. If $x\ge t_m$, the first inequality of~(i) gives
$ax+ny\ge b_{j+1}+\delta>\beta+\delta$. Otherwise $t_{l-1}\le x\le t_l$ for some $l$ with $1\le l\le m$, and it suffices
to show that $y\ge Y_j(t_l)$. Let $i\le r$ and $t_l\le\vartheta_i$. Then $x\le\vartheta_i$, so that
$B^\sharp_{(i)}(y)\ge b_j-\mathfrak{c}(x;1,\vartheta_i)\ge b_j-\mathfrak{c}(t_l;1,\vartheta_i)$, and
$y\ge Y(E^\sharp_{(i)},b_j-\mathfrak{c}(t_l;1,\vartheta_i))$, by Lemma~\ref{lem:Kgrid}. Now let
$t_l\le\varrho_d-\delta_1$; then $x\le\varrho_d-\delta_1$. If $y>\sigma-\delta_1$, there is nothing to prove.
Otherwise the two numbers in \textup{(b3)} are at least $b_j$. For the first of them this means that
$y\ge\frac12(b_j+1+d-wx)$ or $B(y)\ge b_j+w(d-x)$, and here $x$ may be replaced by $t_l$. For the second it means that
$wx-1-d\ge b_j$, which is possible only if $wt_l-1-d\ge b_j$, or that $B(y)+2wy\ge b_j+w(1-d-x)\ge b_j+w(1-d-t_l)$,
and then $y\ge Y(E'',b_j+w(1-d-t_l))$. So $y\ge Y_j(t_l)$ in all cases.

\textup{(K2)}. Let $B\ge0$ and $\kappa_0\le\kappa\le1$. If $2\kappa\le B$, then
$a\kappa/k-\min\{B,2\kappa\}=-(2-a/k)\kappa$; this is at least $-(1-\frac a{2k})\min\{B,2\}$, and it exceeds
$a\kappa_0/k-B$ by $B-2\kappa+a(\kappa-\kappa_0)/k\ge0$. If $2\kappa>B$, then $B<2$, and
$a\kappa/k-\min\{B,2\kappa\}=a\kappa/k-B$ is at least $a\kappa_0/k-B$ and at least $aB/(2k)-B$. So
$a\kappa/k-\min\{B,2\kappa\}\ge g(B)$ in both cases. The function $g$ is nonincreasing, and $g\ge a/k-2$. Let
$y\ge0$. If $y>\frac12$, then $ny+g(B(y))>\frac12n+a/k-2\ge\delta$. Otherwise $y_{i-1}\le y\le y_i$ for some $i$
with $0\le i\le I$, and $ny+g(B(y))\ge ny_{i-1}+g(E[i])\ge\delta$, by Lemma~\ref{lem:Kgrid}.
\end{proof}

The program evaluates statement~(i) as follows, with $\delta=\delta_1=10^{-6}$. For each $j$ the number $t_0$ is
$(1+b_j)/w$, rounded downwards. If $at_0+nY(E,b_j)\ge b_{j+1}+\frac1{50}$, it takes $m=0$. Otherwise it takes $m=256$
and equally spaced points, the last of which is about $(b_{j+1}+0.021-nY(E,b_j))/a$. The numbers $Y_j(t_l)$ are
rounded downwards: the second argument of each $Y(\,\cdot\,,\cdot\,)$ is rounded downwards, the costs
$\mathfrak{c}(t_l;1,\vartheta_i)$ are replaced by upper bounds, and a condition of the form $t\le\vartheta_i$,
$t\le\varrho_d-\delta_1$ or $wt-1-d<b_j$ is taken to hold only if it holds for the rounded numbers. The left hand
sides of the inequalities in~(i) and~(ii) are rounded downwards. The thresholds $\varsigma_1$ and $\varsigma_2$ are
computed exactly, from the definition \eqref{eq:KV} in integer arithmetic, and the conditions on $a$, $n$, $d$,
$\kappa_0$ and the numbers $\vartheta_j$ in Theorem~\ref{thm:Kmixed}, as well as \eqref{eq:Cswitch} in the form of
Lemma~\ref{lem:Ccells}, are decided in rational arithmetic.

\begin{table}[ht]
\caption{The verification of the hypotheses of Theorem~\ref{thm:Kmixed} for Corollary~\ref{cor:Kcases}: $a$
variables up to $P$ and $n$ marked variables with the exponents $\vartheta_1\le\dots\le\vartheta_r$ that are listed,
where $\vartheta^m$ stands for $m$ exponents equal to $\vartheta$. Here
$\kappa_0=\min\{\frac14,\frac12\rho_\emptyset-\frac1{100}\}$ and $\delta=\delta_1=10^{-6}$. The columns headed
\textup{(K1)} and \textup{(K2)} give the least values of $at_{l-1}+nY_j(t_l)-b_{j+1}$ and of $ny_{i-1}+g(E[i])$ in
Lemma~\ref{lem:Kverify}, and the last column gives $\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$;
these numbers are rounded downwards.}\label{tab:Kverif}
\small
\begin{tabular}{@{}rrrlccccc@{}}
\toprule
$k$ & $a$ & $n$ & $\vartheta_1,\dots,\vartheta_r$ & $d$ & $z_0$ & \textup{(K1)} & \textup{(K2)} & \eqref{eq:Cswitch}\\
\midrule
8 & 6 & 28 & $0.08,\ 0.095,\ 0.125$ & 0.666666 & 0.08500 & 0.01042 & 0.0573 & 0.00602\\
9 & 6 & 34 & $0.0791,\ 0.0889,\ 0.1111^{2}$ & 0.666666 & 0.09000 & 0.01279 & 0.0563 & 0.00096\\
10 & 5 & 41 & $0.0684^{2},\ 0.0924^{2},\ 0.12$ & 0.714285 & 0.09000 & 0.00709 & 0.0401 & 0.00786\\
11 & 4 & 48 & $0.0524^{2},\ 0.0655^{3},\ 0.0873^{2},\ 0.1091$ & 0.714285 & 0.09000 & 0.01011 & 0.0205 & 0.00668\\
12 & 6 & 52 & $0.06^{4},\ 0.08^{2},\ 0.1$ & 0.749999 & 0.09620 & 0.00817 & 0.0474 & 0.00212\\
13 & 6 & 58 & $0.0443,\ 0.0554^{4},\ 0.0738^{3},\ 0.0894$ & 0.749999 & 0.09000 & 0.01170 & 0.0373 & 0.00686\\
14 & 6 & 64 & $0.0514^{5},\ 0.0617,\ 0.0712^{2},\ 0.0857$ & 0.777777 & 0.09620 & 0.00400 & 0.0372 & 0.00302\\
15 & 6 & 70 & $0.0384^{2},\ 0.048^{4},\ 0.064^{4},\ 0.0824$ & 0.749999 & 0.09620 & 0.00576 & 0.0296 & 0.00199\\
16 & 6 & 76 & $0.036^{3},\ 0.045^{4},\ 0.06^{3},\ 0.0728^{2}$ & 0.799999 & 0.09620 & 0.00375 & 0.0269 & 0.00299\\
17 & 7 & 81 & $0.0374,\ 0.0417^{6},\ 0.0572^{4},\ 0.0748$ & 0.799999 & 0.09620 & 0.00186 & 0.0346 & 0.00145\\
18 & 8 & 86 & $0.032^{2},\ 0.04^{5},\ 0.0514^{4},\ 0.0668^{2}$ & 0.818181 & 0.09620 & 0.00224 & 0.0381 & 0.00129\\
19 & 8 & 93 & $0.0303^{2},\ 0.0379^{5},\ 0.0486^{6},\ 0.0726$ & 0.818181 & 0.09620 & 0.00414 & 0.0372 & 0.00238\\
20 & 8 & 99 & $0.0288^{3},\ 0.036^{4},\ 0.045,\ 0.0498^{7}$ & 0.833333 & 0.09620 & 0.00258 & 0.0338 & 0.00177\\
21 & 8 & 105 & $0.0274^{3},\ 0.0343^{5},\ 0.0446,\ 0.0474^{7}$ & 0.833333 & 0.09620 & 0.00186 & 0.0319 & 0.00173\\
22 & 8 & 112 & $0.0262^{4},\ 0.0327^{6},\ 0.042^{8}$ & 0.833333 & 0.09620 & 0.00406 & 0.0323 & 0.00123\\
23 & 9 & 117 & $0.025^{3},\ 0.0313^{7},\ 0.0417^{8}$ & 0.833333 & 0.09620 & 0.00184 & 0.0360 & 0.00175\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:Kcases}
Let $(\Psi^\circ,\tau^\circ)$ be formed with the tables of \cite{VW2000} when $k$ is one of the numbers
$8,\dots,12$, $14$, $15$, $16$, $19$ and $20$, as in Proposition~\textup{\ref{prop:C13}} when $k=13$, and with the
numbers of Proposition~\textup{\ref{prop:Etables}} when $k$ is one of the numbers $17$, $18$, $21$, $22$ and $23$.
Then the hypotheses of Theorem~\textup{\ref{thm:Kmixed}} hold for the numbers $k$, $a$, $n$, $\vartheta_1,\dots,
\vartheta_r$ and $d$ of Table~\textup{\ref{tab:Kverif}}, with
$\kappa_0=\min\{\frac14,\frac12\rho_\emptyset-\frac1{100}\}$, with $\delta=\delta_1=10^{-6}$, and with the switch
points $z_0$ of the table. Consequently $G(k)\le a+n$ in each case, and the assertions of
Theorem~\textup{\ref{thm:Kmain}} hold.
\end{corollary}
\begin{proof}
In each case $a+n\ge4k+1$, $n>2\lfloor k/2\rfloor+4$, $n\vartheta_1\ge2$, $a<2k$ and $\vartheta_r<d$; one has
$\rho_\emptyset=1-\vartheta_1-\dots-\vartheta_r>\frac1{50}$, so that $0<\kappa_0<\frac12\rho_\emptyset$; and
$\frac12\le d<1$ with \eqref{eq:Jell}. The pairs $(\Psi^\circ,\tau^\circ)$ are admitted by Lemma~\ref{lem:Ctables}, as
in Propositions~\ref{prop:C13} and~\ref{prop:Etables}. Statements~(i) and~(ii) of Lemma~\ref{lem:Kverify} and the
condition of Lemma~\ref{lem:Ccells} for \eqref{eq:Cswitch} are verified by Part~25 of the program
(\S\ref{ss:Kprog}), together with the inequalities just named; so \textup{(K1)} and \textup{(K2)} hold for all
$\delta_0$ and $\varepsilon_2$ that satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}. Theorem~\ref{thm:Kmixed} gives
$G(k)\le a+n$.
\end{proof}

\subsubsection{Remarks}\label{ss:Kremarks}
\begin{remark}\label{rem:Ksearch}
The cases of Corollary~\ref{cor:Kcases} were found by a search, which is not part of the program. The inequalities of
Lemma~\ref{lem:Kverify} were evaluated in floating point arithmetic on coarser grids; for a given $k$ and a given
total $a+n$, a pattern search was run over the multisets of exponents with at most four distinct values, with a few
values of $a$ and with the two largest of the numbers $d$ of Remark~\ref{rem:Jsearch}, the total was lowered until
the search failed, and the last case that it found was submitted to the program. The following observations come
from this search and from the output of the program; the proofs do not use them.

In each case of Table~\ref{tab:Kverif} the test of Lemma~\ref{lem:Kverify} for \textup{(K1)} fails when $n$ is
replaced by $n-1$, and also when $a$ is replaced by $a-1$; the program verifies this. For the totals that are smaller
by $1$ than the bounds of Theorem~\ref{thm:Kmain}, the largest values that the search found for the number in the
column \textup{(K1)} lie between $-0.0348$, for $k=8$, and $-0.0011$, for $k=22$; for $k=11$ and $k=13$ they are
$-0.0065$ and $-0.0052$. In the cases of Table~\ref{tab:Kverif} the numbers on these grids are smaller than those of
the program by about $0.001$.

Except for $k=14$, the number in the column \textup{(K1)} of Table~\ref{tab:Kverif} is attained at a level $y$ between
$0.003$ and $0.028$, at which $\mathfrak{b}(x,y)$ lies between $0.39$ and $1.00$; for $k=14$ it is attained at
$y=0.038$. At the levels of the first kind the primes can be removed in an order for which all the costs vanish, so
that $B(y)=B_\emptyset(y)$, and condition \textup{(K1)} is the inequality
\[
\omega\,(1+d)+n\,y-(1-\omega)\,k\,y\,\mathcal{G}(y/\rho_\emptyset)\ge\delta,\qquad\omega:=\frac a{k(k+1)} .
\]
With $v:=n/(1-\omega)$ and $E_v:=\sup_{z>0}z\,(k\,\mathcal{G}(z)-v)$, its left hand side is at least
$\omega(1+d)-\rho_\emptyset(1-\omega)E_v$, whereas for smooth variables in place of the marked ones the number is
$\omega(1+d)-(1-\omega)E_v$ (the condition $g_1^\sharp\ge\delta$ of Proposition~\ref{prop:Gmixed}). So the marked
primes act through the sum of their exponents. This sum is limited by the levels $y$ near $0.05$, where the costs are
positive: the cost $\max\{0,2y-\vartheta\}$ of a prime below the thresholds favours large exponents, but the threshold
$\varsigma_1(\rho,\vartheta)=\rho-\frac12k\vartheta$ is small when $\rho$ is small, and with exponents of several sizes
the large primes are removed first, from the long sums.
\end{remark}

\begin{remark}\label{rem:Kdav}
The bounds of \cite[Theorem~1.2]{Dav2026c} for $9\le k\le13$ are smaller than those of Theorem~\ref{thm:Kmain}. They rest on marked variables of several kinds (see \S\ref{s:appL}), on the further
devices that are named in \S\ref{ss:Kresults}, and on other tables of exponents; we have not examined how much each of
these contributes. Conversely, the conditions of this section do not use all that the proofs give: the two numbers in
\textup{(b3)} could be formed for several numbers $d$ at once, but in the cases in which we tried this, in floating
point arithmetic, the numbers in the column \textup{(K1)} changed by less than $10^{-3}$.
\end{remark}

\begin{remark}\label{rem:Kalmost}
For $G^+(k)$ one would apply Proposition~\ref{prop:Kminor} to the pair $(2a',2n')$ in place of $(a,n)$, as in
Theorem~\ref{thm:Calmost}, and treat the arcs $\mathfrak{K}_\circ$ as in the proof of Theorem~\ref{thm:Kmixed}. We
have not carried this out.
\end{remark}

\subsection{Marked variables of several kinds, and sixth and seventh powers}\label{s:appL}
In \S\ref{s:appK} all the marked variables carry primes from the same intervals. Davidson
\cite[\S C.5]{Dav2026c} uses variables of several kinds in one problem, each kind with exponents of its own. In this
appendix the conditions of \S\ref{s:appK} are extended to such problems. The proofs change little: the minor
arcs are divided into sets on which the classical sum and the sum over the variables of each kind have a given size,
and each estimate of \S\ref{s:appK} is applied to one kind at a time (Proposition~\ref{prop:Lminor}). The gain
has a simple source. For one kind, the cost of a marked prime of size $P^\vartheta$ changes its form at the level
$\frac12\vartheta$ and at the thresholds of \S\ref{ss:Ksums}, and the envelope $B$ has corners there; the left hand
side of \textup{(K1)} is least near such a corner. When the exponents of the kinds differ a little, the corners lie at
different levels, and condition \textup{(K1)} is replaced by one in which the levels of the kinds are averaged, with
the numbers of the variables as weights.

Two further changes extend the range of $k$. First, Theorem~\ref{thm:Kmixed} asks for $4k+1$ variables. This is needed
for the singular series only when $k$ is a power of $2$; otherwise $2k+1$ variables suffice for the arcs of small
height, as in Theorem~\ref{thm:Calmost}. Secondly, for $k=6$ the potential of Appendix~\ref{s:appC} is not available
(Remark~\ref{rem:Csmall}). But the estimates of \S\ref{s:appK} use the smooth numbers only through a bound for
the measure of the sets on which a smooth Weyl sum is large, and the mean values of \cite{VW1995} supply such a
bound for all levels (Lemma~\ref{lem:Lbase}). In this way sixth and seventh powers are reached.

\subsubsection{Results}\label{ss:Lresults}
\begin{theorem}\label{thm:Lmain}
One has
\[
G(6)\le23,\qquad G(7)\le28,\qquad G(11)\le51,\qquad G(13)\le63,\qquad G(22)\le119 .
\]
\end{theorem}

The bound $G(6)\le24$ is due to Vaughan and Wooley \cite{VW1994}, and for $k=7$ the bound $G(7)\le31$ of
\cite{Woo2016} is also that of the preceding appendices, whose local conditions require at least $4k+1=29$
variables. For $k=11$, $13$ and $22$ the bounds before were those of Theorem~\ref{thm:Kmain}.
Theorem~\ref{thm:Lmain} follows from Theorem~\ref{thm:Lmixed} below, with the cases of Tables~\ref{tab:Lverif}
and~\ref{tab:Lkinds} (Corollary~\ref{cor:Lcases}); it rests on the tables of permissible exponents that are named
there and on Part~26 of the program (\S\ref{ss:Lprog}).

Davidson \cite[Theorems~1.2 and~B.1]{Dav2026c} states the bounds $G(6)\le22$ and $G(7)\le28$ for every number field,
the bound $23$ for $k=6$ being the one of his Theorem~B.1; for $k=11$ and $k=13$ the bounds that are stated there are $51$ and $62$; these statements are not proved in this paper. They rest
on mean values of his own and on further devices (Remark~\ref{rem:Ldav}). With the estimates of this section and
the mean values of \cite{VW1995} the total $22$ for $k=6$ is missed by a small margin (Remark~\ref{rem:Lsmall}); it
is reached in \S\ref{s:appM}, where the bound for $k=13$ is improved as well. For
$k=5$ nothing is gained: the conditions do not go beyond the bound $G(5)\le17$ of \cite{VW1995}
(Remark~\ref{rem:Lsmall}). For large $k$ we do not expect the marked variables to change the constant of
Theorem~\ref{thm:Ilimit} (Remark~\ref{rem:Llarge}).

\emph{Conventions.} Throughout this section $k\ge6$, and the notation and the conventions of
\S\ref{s:appK} are in force; in particular $w=k(k+1)$, the number $\delta_1\in(0,1]$ is fixed, the thresholds
$\varsigma_1$ and $\varsigma_2$ and the costs $\mathfrak{c}$ are those of \S\S\ref{ss:Ksums} and~\ref{ss:Ktransfer},
and $C^\sharp$ has the meaning of \S\ref{ss:Kresults}.

\subsubsection{Base functions, kinds and envelopes}\label{ss:Lkinds}
In \S\ref{s:appK} the envelopes $B_{\mathcal{S}}$ are built from the function
$B_\emptyset(y)=k\,y\,\mathcal{G}(y/\rho_\emptyset)$, which bounds the level sets of the smooth Weyl sum of length
$P^{\rho_\emptyset}$. We admit two functions in its place. Let $0<\rho\le1$.
\begin{enumerate}
\item[\textup{(P)}] In the situation of \S\ref{ss:Kmarked}, with the pair $(\Psi^\circ,\tau^\circ)$, the parameters of
Appendix~\ref{s:appC} and a switch point $z_0\in[c_0,\frac1{10})$ with \eqref{eq:Cswitch}, let
$\mathcal{G}=\mathcal{G}_{z_0}$, and put $B_\emptyset(0;\rho):=0$ and
$B_\emptyset(y;\rho):=k\,y\,\mathcal{G}(y/\rho)$ for $y>0$.
\item[\textup{(M)}] Let $\lambda_0=0,\lambda_1,\dots,\lambda_S$ be permissible exponents in the sense of
\cite[\S2]{VW2000}, as in \S\ref{ss:Apot}, and suppose that the numbers $\Delta_s:=\lambda_s-2s+k$ are nonnegative.
Put
\begin{equation}\label{eq:Lmv}
B_\emptyset(y;\rho):=\min_{0\le s\le S}\bigl(2s\,y+\rho\,\Delta_s\bigr)\qquad(y\ge0).
\end{equation}
\end{enumerate}
In both cases $B_\emptyset(\,\cdot\,;\rho)$ is a nondecreasing function from $[0,\infty)$ to $[0,\infty)$; in
case~\textup{(P)} this was noted in \S\ref{ss:Kmarked}. In case~\textup{(M)} one has
$B_\emptyset(y;\rho)=k\,y\,\Psi(y/\rho)$ with the function $\Psi(z)=k^{-1}\min_s(2s+\Delta_s/z)$, which is formed as
$\Psi_k^{\mathrm{VW}}$ is formed in \S\ref{ss:Apot}; no potential and no bound of Weyl type enters. As before,
$g(\beta;Y)$ denotes the sum of $e(\beta m^k)$ over $m\in\mathcal{A}(Y,Y^\eta)$.

\begin{lemma}\label{lem:Lbase}
Let $0<\rho\le1$ and $0<c\le1$, let $B_\emptyset(\,\cdot\,;\rho)$ be one of the two functions above, and let
$\varepsilon'>0$. In case~\textup{(P)} suppose that $\gamma$ and $\varepsilon$ in \eqref{eq:Aparams} are sufficiently
small in terms of $k$, $\rho$, $z_0$ and $\varepsilon'$. If $\eta$ is sufficiently small and $P$ is sufficiently
large, then for every real $Y$ with $cP^{\rho}\le Y\le P^{\rho}$ and every $y\ge0$
\[
\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |g(\beta;Y)|\ge P^{\rho-y}\bigr\}\le
P^{-k\rho+B_\emptyset(y+\varepsilon';\rho)+\varepsilon'} .
\]
\end{lemma}
\begin{proof}
In case~\textup{(P)} this is the first step of the proof of Proposition~\ref{prop:Kenv}, with $\rho$ in place of
$\rho_\emptyset$: that step uses the number $Y$ only through the inequalities
$P^{\rho-\varepsilon}\le Y\le P^{\rho}$, which hold for large $P$. In case~\textup{(M)} let $0\le s\le S$. The
integral of $|g(\beta;Y)|^{2s}$ over $\mathbb{T}$ is the number of solutions of the equation of \S\ref{ss:Apot} in
elements of $\mathcal{A}(Y,Y^\eta)$, and so it is $\ll Y^{\lambda_s+\varepsilon'/2}$ when $\eta$ is small. As
$\lambda_s\ge0$ and $Y\le P^\rho$, the measure in question is
\[
\ll P^{-2s(\rho-y)}\,P^{\rho\lambda_s+\varepsilon'/2}=P^{-k\rho+2sy+\rho\Delta_s+\varepsilon'/2} .
\]
We take for $s$ an index at which the minimum in \eqref{eq:Lmv} is attained, and note that
$B_\emptyset(y;\rho)\le B_\emptyset(y+\varepsilon';\rho)$.
\end{proof}

\emph{Kinds.} Let $m\ge1$ be an integer. For $1\le i\le m$ let $r_i\ge0$ be an integer, and let
$\vartheta_{i,1}\le\dots\le\vartheta_{i,r_i}$ be positive real numbers with
$\vartheta_{i,1}+\dots+\vartheta_{i,r_i}<1$; we call these data the \emph{kind} $i$. Put $r:=r_1+\dots+r_m$, and
suppose that $\eta<\vartheta_{i,j}$ for all $i$ and $j$. We number the pairs $(i,j)$ with $1\le i\le m$ and
$1\le j\le r_i$ by the integers $e(i,j)\in\{1,\dots,r\}$, in any order, and put
\[
M_{i,j}:=4^{e(i,j)}P^{\vartheta_{i,j}} ;
\]
$\mathcal{P}_{i,j}$ is the set of the primes in $(M_{i,j},2M_{i,j}]$. For large $P$ these $r$ intervals are pairwise
disjoint. For the kind $i$, for $\mathcal{S}\subseteq\{1,\dots,r_i\}$ and $Y\ge1$, the numbers
$\rho^{(i)}_{\mathcal{S}}:=1-\sum_{j\notin\mathcal{S}}\vartheta_{i,j}$, the sets
$\mathcal{N}^{(i)}_{\mathcal{S}}(Y)$ of marked numbers and the sums $F^{(i)}_{\mathcal{S}}(\beta;Y)$ are defined as
$\rho_{\mathcal{S}}$, $\mathcal{N}_{\mathcal{S}}(Y)$ and $F_{\mathcal{S}}(\beta;Y)$ are defined in
\S\ref{ss:Kmarked}, with the exponents $\vartheta_{i,j}$ and the sets $\mathcal{P}_{i,j}$. When $r_i=0$, the marked
numbers of the kind $i$ up to $Y$ are the elements of $\mathcal{A}(Y,Y^\eta)$; we then speak of a \emph{smooth kind}.

We fix one of the two base functions, with the same switch point or the same table for all kinds, and define the
envelopes of the kind $i$ by
\[
B^{(i)}_\emptyset(y):=B_\emptyset\bigl(y;\rho^{(i)}_\emptyset\bigr),\qquad
B^{(i)}_{\mathcal{S}}(y):=\min_{j\in\mathcal{S}}\Bigl(B^{(i)\sharp}_{\mathcal{S}\setminus\{j\}}(y)+
\mathfrak{c}\bigl(y;\rho^{(i)}_{\mathcal{S}},\vartheta_{i,j}\bigr)\Bigr)\quad(\mathcal{S}\ne\emptyset),
\]
for $y\ge0$, where $B^{(i)\sharp}_{\mathcal{S}}$ stands for $(B^{(i)}_{\mathcal{S}})^\sharp$. These functions are
nondecreasing, with values in $[0,\infty)$. Finally let
\[
F_i(\alpha):=F^{(i)}_{\{1,\dots,r_i\}}(\alpha;P),\qquad B_i:=B^{(i)}_{\{1,\dots,r_i\}},\qquad
B_{i,(j)}:=B^{(i)}_{\{1,\dots,r_i\}\setminus\{j\}}\quad(1\le j\le r_i).
\]
For a smooth kind $F_i$ is the sum $g(\,\cdot\,;P)$, which is the sum $f$ of \S\ref{ss:arcs}, and
$B_i=B_\emptyset(\,\cdot\,;1)$.

\begin{lemma}\label{lem:Lenv}
Let $\varepsilon'>0$. Suppose that $\eta$ is sufficiently small and $P$ is sufficiently large, and in
case~\textup{(P)} that $\gamma$ and $\varepsilon$ are sufficiently small, in terms of $k$, the kinds, $\delta_1$,
$\varepsilon'$ and $z_0$. Let $1\le i\le m$.

\textup{(i)} For every $y\ge0$ the set of the $\alpha\in\mathbb{T}$ with $|F_i(\alpha)|\ge P^{1-y}$ has measure at
most $P^{-k+B_i(y+\varepsilon')+\varepsilon'}$.

\textup{(ii)} Let $1\le j\le r_i$, let $0\le x\le\vartheta_{i,j}$ and $y\ge0$. Then the set of the
$\alpha\in\mathbb{T}$ with
\[
\tfrac12P^{1-x}<|\mathscr{F}(\alpha)|\le P^{1-x}\qquad\text{and}\qquad|F_i(\alpha)|\ge P^{1-y}
\]
has measure at most $P^{-k+B^\sharp_{i,(j)}(y+\varepsilon')+\mathfrak{c}(x;1,\vartheta_{i,j})+\varepsilon'}$.
\end{lemma}
\begin{proof}
For a smooth kind, (i) is Lemma~\ref{lem:Lbase} with $\rho=1$ and $Y=P$, and (ii) is void. Let $r_i\ge1$. The
assertions are those of Propositions~\ref{prop:Kenv} and~\ref{prop:Kanchor} for the kind $i$, the first for the set
$\{1,\dots,r_i\}$ and $Y=P$, and the proofs of those propositions apply with three changes. The numbers $M_j=4^jP^{\vartheta_j}$ are replaced by
the numbers $M_{i,j}$; for large $P$ these satisfy \eqref{eq:KMN} with $M=M_{i,j}$ and $\vartheta=\vartheta_{i,j}$,
and $M_{i,j}\le4^rP^{\vartheta_{i,j}}$. Accordingly Proposition~\ref{prop:Kenv} is proved for the sets
$\mathcal{S}\subseteq\{1,\dots,r_i\}$ and the numbers $Y$ with
\[
(2\cdot4^r)^{\#\mathcal{S}-r_i}P^{\rho^{(i)}_{\mathcal{S}}}\le Y\le P^{\rho^{(i)}_{\mathcal{S}}},
\]
so that the numbers $Y/p$ with $p\in\mathcal{P}_{i,j}$ lie in the range for $\mathcal{S}\setminus\{j\}$, as before.
And the case $\mathcal{S}=\emptyset$ is Lemma~\ref{lem:Lbase}, with $\rho=\rho^{(i)}_\emptyset$ and
$c=(2\cdot4^r)^{-r}$. The inductive step and the proof of Proposition~\ref{prop:Kanchor} use the function
$B_\emptyset$ only through the inductive hypothesis.
\end{proof}

\subsubsection{The arcs of height greater than a small power of \texorpdfstring{$P$}{P}}\label{ss:Lminor}
Let $a$ and $n_1,\dots,n_m$ be natural numbers, and put $n:=n_1+\dots+n_m$; there are $a$ variables up to $P$ and
$n_i$ marked variables of the kind $i$. Let $d$ be a real number with $\frac12\le d<1$, let $\ell$, $\nu$ and
$\sigma$ be the numbers of \S\ref{ss:Jmean} for $d$, suppose that \eqref{eq:Jell} holds and that
$\vartheta_{i,j}<d$ for all $i$ and $j$, and let $\varrho_d=\min\{\frac1k,\frac12(1-d)\}$, as in \S\ref{ss:Kminor}. For
$x\ge0$ and $y=(y_1,\dots,y_m)$ with $y_i\ge0$ let $\mathfrak{b}(x;y)$ be the least of the following numbers:
\begin{enumerate}
\item[\textup{(b1)}] the numbers $k$ and $wx-1$, and the numbers $B_i(y_i)$ for $1\le i\le m$;
\item[\textup{(b2)}] the numbers $B^\sharp_{i,(j)}(y_i)+\mathfrak{c}(x;1,\vartheta_{i,j})$ for those pairs $(i,j)$
for which $x\le\vartheta_{i,j}$;
\item[\textup{(b3)}] if $x\le\varrho_d-\delta_1$, for each $i$ with $y_i\le\sigma-\delta_1$ the two numbers
\[
\max\bigl\{wx-1-d+2y_i,\ B_i(y_i)-w\,(d-x)\bigr\},\qquad\max\bigl\{wx-1-d,\ B_i(y_i)-w\,(1-d-2y_i-x)\bigr\}.
\]
\end{enumerate}
For $m=1$ this is the number $\mathfrak{b}(x,y)$ of \S\ref{ss:Kminor}.

\begin{proposition}\label{prop:Lminor}
Let $k$, the kinds, $\delta_1$, $a$, $n_1,\dots,n_m$ and $d$ be as above, and let $\kappa_0$ and $\delta$ be real
numbers with $0<\kappa_0\le1$ and $\delta>0$. Suppose that the functions $B_i$, $B_{i,(j)}$ and $\mathfrak{b}$, which
are formed with a base function of the kind \textup{(M)}, or with one of the kind \textup{(P)} for some $\delta_0$
and $\varepsilon_2$ as in \eqref{eq:Aparams}, have the following two properties:
\begin{enumerate}
\item[\textup{(L1)}] $a\,x+n_1y_1+\dots+n_my_m-\mathfrak{b}(x;y)\ge\delta$ for all $x\ge0$ and all $y_1,\dots,y_m\ge0$;
\item[\textup{(L2)}] $a\kappa/k+n_1y_1+\dots+n_my_m-\min\{B_1(y_1),\dots,B_m(y_m),2\kappa\}\ge\delta$ for all
$y_1,\dots,y_m\ge0$ and all $\kappa$ with $\kappa_0\le\kappa\le1$.
\end{enumerate}
If $\eta$ is sufficiently small, and in case~\textup{(P)} if $\gamma$ and $\varepsilon$ satisfy \eqref{eq:Aparams}
and are sufficiently small, then
\[
\int_{\mathfrak{m}(P^{\kappa_0})}|\mathscr{F}(\alpha)|^a\,|F_1(\alpha)|^{n_1}\cdots|F_m(\alpha)|^{n_m}\,\mathrm{d}\alpha
\ll P^{a+n-k-\delta/2}.
\]
\end{proposition}
\begin{proof}
We follow the proof of Proposition~\ref{prop:Kminor}. Let $\varepsilon_8>0$ satisfy
$(w+2a+3n+8)\varepsilon_8\le\frac14\delta$ and $4\varepsilon_8\le\delta_1$, and let the parameters be such that
Lemma~\ref{lem:Lenv} holds with $\varepsilon_8$ in place of $\varepsilon'$. With $x_g$ and $y_h$ as there, for
integers $g\ge0$ and $h=(h_1,\dots,h_m)$ with $h_i\ge0$ let $\mathfrak{U}_{g,h}$ be the set of the
$\alpha\in\mathbb{T}$ with
\[
\tfrac12P^{1-x_g}<|\mathscr{F}(\alpha)|\le P^{1-x_g}\qquad\text{and}\qquad
\tfrac12P^{1-y_{h_i}}<|F_i(\alpha)|\le P^{1-y_{h_i}}\quad(1\le i\le m).
\]
On the set where $|\mathscr{F}|\le P^{1-(k+1)/a}$, and on each of the sets where $|F_i|\le P^{1-(k+1)/n_i}$, the
integrand is at most $P^{a+n-k-1}$. The rest of $\mathbb{T}$ is covered by $O((\log P)^{m+1})$ sets
$\mathfrak{U}_{g,h}$, and on $\mathfrak{U}_{g,h}$ the integrand is at most $P^{a(1-x_g)+\sum_in_i(1-y_{h_i})}$.

Let $x':=x_g+2\varepsilon_8$ and $y':=(y_{h_1}+3\varepsilon_8,\dots,y_{h_m}+3\varepsilon_8)$. Each of the numbers that
define $\mathfrak{b}(x';y')$ involves one kind only, and the argument that gives \eqref{eq:Kcell} shows, for that
kind, that it bounds the exponent of the measure of $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$: the numbers in
\textup{(b1)} by the trivial bound, by Lemma~\ref{lem:Cminor} and by Lemma~\ref{lem:Lenv}(i); those in \textup{(b2)}
by Lemma~\ref{lem:Lenv}(ii); and those in \textup{(b3)} by the two parts of Proposition~\ref{prop:Jlevel}, applied
to $F_i$ with $T=\frac12P^{1-y_{h_i}}$. For the last point note that the marked numbers of the kind $i$ have no prime
factor in $(P^d,2P^d]$ when $P$ is large, and that the set $\mathfrak{B}$ of that proposition, which contains
$\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ when $x'\le\varrho_d-\delta_1$, has measure at most
$P^{-k+B_i(y_{h_i}+2\varepsilon_8)+\varepsilon_8}$. Hence
\[
\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll P^{-k+\mathfrak{b}(x';y')+(w+5)\varepsilon_8},
\]
and by \textup{(L1)}, at the point $(x';y')$, the integral over $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ is
\[
\ll P^{a+n-k-\delta+(w+2a+3n+5)\varepsilon_8}.
\]

Now let $P^{\kappa_0}\le Q\le P$, write $Q=P^\kappa$, and let $\mathfrak{U}_h$ be the set of the
$\alpha\in\mathfrak{N}(Q;P)$ with $\frac12P^{1-y_{h_i}}<|F_i(\alpha)|\le P^{1-y_{h_i}}$ for all $i$. Its measure is at
most the least of the numbers $2P^{-k+2\kappa}$ and $P^{-k+B_i(y_{h_i}+2\varepsilon_8)+\varepsilon_8}$, and on it the
integrand is $\ll P^{a(1-\kappa/k)+\sum_in_i(1-y_{h_i})}$, as in the proof of Proposition~\ref{prop:Kminor}. By
\textup{(L2)}, applied with $y_{h_i}+2\varepsilon_8$ in place of $y_i$, the integral over $\mathfrak{U}_h$ is
$\ll P^{a+n-k-\delta+(2n+1)\varepsilon_8}$. The proof is completed as there.
\end{proof}

\subsubsection{The arcs of smaller height, and the theorem}\label{ss:Lmajor}
For a kind $i$ with $r_i\ge1$ let $\mathcal{D}_i$ be the sum of $1/(p_1\cdots p_{r_i})$ over the primes
$p_j\in\mathcal{P}_{i,j}$ $(1\le j\le r_i)$, and for a smooth kind let $\mathcal{D}_i:=1$. As in \S\ref{ss:Kmajor},
$(\log P)^{-r_i}\ll\mathcal{D}_i\le1$ and $|F_i|\le\mathcal{D}_iP$.

\begin{lemma}\label{lem:Lprune}
Let $1\le i\le m$, and let $u$, $\varrho_0$ and $\kappa_0$ be real numbers with
\[
u>2\lfloor k/2\rfloor+4,\qquad0<\varrho_0<\min\Bigl\{1,\ \frac{u-2\lfloor k/2\rfloor-4}{2k}\Bigr\},\qquad
0<\kappa_0\le\tfrac14,\qquad\kappa_0<\tfrac12\rho^{(i)}_\emptyset .
\]
If $r_i\ge1$, suppose that $u\,\vartheta_{i,1}\ge1$. If $\eta$ is sufficiently small and $P$ is large, then
\[
\int_{\mathfrak{N}(Q;P)}|F_i(\alpha)|^u\,\mathrm{d}\alpha\ll\mathcal{D}_i^uP^{u-k}Q^{-\varrho_0}\qquad
(4\le Q\le P^{\kappa_0}).
\]
\end{lemma}
\begin{proof}
For a smooth kind this is \textup{(B3)}, because
$\mathfrak{N}(Q;P)\subseteq\mathfrak{M}(P^{1/2};P)\setminus\mathfrak{M}(Q/2;P)$. Let $r_i\ge1$. The proof of
Lemma~\ref{lem:Kprune} applies to the kind $i$, with the numbers $M_{i,j}$ and with the lower bound
$P/D\ge(2\cdot4^r)^{-r_i}P^{\rho^{(i)}_\emptyset}$ for the products $D$ of the primes of that kind; it uses the
hypothesis $u\,\vartheta_1\ge2$ of that lemma at one
point only, in the estimate for the part $F^\natural$ of the sum. There the integral of $|F^\natural|^u$ over
$\mathfrak{N}(Q;P)$ is $\ll Q^2P^{u-k-u\vartheta_{i,1}}$, and as $Q^{2+\varrho_0}\le P^{3\kappa_0}$, this is at most
\[
P^{u-k}Q^{-\varrho_0}P^{3\kappa_0-u\vartheta_{i,1}}\le P^{u-k}Q^{-\varrho_0}P^{-1/4},
\]
which is admissible, because $\mathcal{D}_i\gg(\log P)^{-r_i}$.
\end{proof}

\begin{theorem}\label{thm:Lmixed}
Let $k$, the kinds, $\delta_1$, $a$, $n_1,\dots,n_m$, $d$, $\kappa_0$ and $\delta$ be as in
Proposition~\textup{\ref{prop:Lminor}}, and suppose that the hypotheses of that proposition hold. Put
$n:=n_1+\dots+n_m$, and suppose in addition that
\[
n>2\lfloor k/2\rfloor+4,\qquad n\,\vartheta_{i,j}\ge1\ \text{ for all $i$ and $j$},\qquad\kappa_0\le\tfrac14,\qquad
\kappa_0<\tfrac12\rho^{(i)}_\emptyset\ \ (1\le i\le m),
\]
and that $a+n\ge4k$ if $k$ is a power of $2$, and $a+n\ge2k+1$ otherwise. For a large natural number $N$ let
$P:=N^{1/k}$, and let $r(N)$ be the number of solutions of
\[
N=x_1^k+\dots+x_a^k+\sum_{i=1}^m\bigl(y_{i,1}^k+\dots+y_{i,n_i}^k\bigr)
\]
in integers $x_l\in[1,P]$ and in marked numbers $y_{i,l}$ of the kind $i$ up to $P$, that is, in elements of
the sets $\mathcal{N}^{(i)}_{\{1,\dots,r_i\}}(P)$. Then, if $\eta$ is sufficiently small, one has
\[
r(N)=c(\eta)^n\,\mathcal{D}_1^{n_1}\cdots\mathcal{D}_m^{n_m}\,\mathfrak{S}_{a+n}(N)\,
\frac{\Gamma(1+\frac1k)^{a+n}}{\Gamma(\frac{a+n}k)}\,N^{(a+n)/k-1}\,\bigl(1+o(1)\bigr),
\]
and $\mathfrak{S}_{a+n}(N)\gg1$. In particular $G(k)\le a+n$.
\end{theorem}
\begin{proof}
We follow the proof of Theorem~\ref{thm:Kmixed}. Put $s:=a+n$,
\[
\Pi(\alpha):=\mathscr{F}(\alpha)^aF_1(\alpha)^{n_1}\cdots F_m(\alpha)^{n_m}\qquad\text{and}\qquad
\mathcal{D}^*:=\mathcal{D}_1^{n_1}\cdots\mathcal{D}_m^{n_m};
\]
these take the place of $\mathscr{F}^aF^n$ and of $\mathcal{D}^n$, and $r(N)$ is the integral of
$\Pi(\alpha)e(-N\alpha)$ over $\mathbb{T}$. Let
$Y_\circ:=(2\cdot4^r)^{-r}P^{\rho_*}$, where $\rho_*$ is the least of the numbers $\rho^{(i)}_\emptyset$, and let
$L_\circ$, $Q_\circ$ and $\mathfrak{K}_\circ$ be formed with it as there.

\emph{The complement of $\mathfrak{K}_\circ$.} By Proposition~\ref{prop:Lminor}, the integral of $|\Pi|$ over the
set $\mathfrak{m}(P^{\kappa_0})$ is $\ll P^{s-k-\delta/2}$. Next let $4\le Q\le P^{\kappa_0}$, and fix a number
$\varrho_0$ as in Lemma~\ref{lem:Lprune} for $u=n$; the hypotheses of that lemma hold for every kind. By H\"older's
inequality with the exponents $n/n_i$, and by that lemma,
\[
\int_{\mathfrak{N}(Q;P)}|F_1(\alpha)|^{n_1}\cdots|F_m(\alpha)|^{n_m}\,\mathrm{d}\alpha\le\prod_{i=1}^m\Bigl(
\int_{\mathfrak{N}(Q;P)}|F_i(\alpha)|^n\,\mathrm{d}\alpha\Bigr)^{n_i/n}\ll\mathcal{D}^*P^{n-k}Q^{-\varrho_0} .
\]
With the bound $|\mathscr{F}|\le P$ this shows that the integral of $|\Pi|$ over
$\mathfrak{M}(P^{\kappa_0};P)\setminus\mathfrak{M}(Q_\circ;P)$ is $\ll\mathcal{D}^*P^{s-k}Q_\circ^{-\varrho_0}$.

\emph{The arcs $\mathfrak{K}_\circ$.} Let $\alpha\in\mathfrak{K}_\circ(q,a')$ and $\beta:=\alpha-a'/q$. For each
$i$ with $r_i\ge1$ the argument of the proof of Theorem~\ref{thm:Kmixed}, applied to the products $D$ of the primes
of the kind $i$, gives
\[
F_i(\alpha)=c(\eta)\,\mathcal{D}_i\,q^{-1}S(q,a')\,v(\beta)+O\bigl(\mathcal{D}_iPL_\circ^{-1/4}\bigr);
\]
for a smooth kind this is \textup{(V)}, since $Q_\circ\le Q_0$ and $L_\circ\le L_*$. With the approximation to
$\mathscr{F}(\alpha)$ that is used there we obtain
\[
\Pi(\alpha)=c(\eta)^n\mathcal{D}^*\bigl(q^{-1}S(q,a')v(\beta)\bigr)^s+O\bigl(\mathcal{D}^*P^sL_\circ^{-1/4}\bigr)
\qquad(\alpha\in\mathfrak{K}_\circ(q,a')),
\]
and integration gives, in the notation of \S\ref{ss:major},
\[
\int_{\mathfrak{K}_\circ}\Pi(\alpha)e(-N\alpha)\,\mathrm{d}\alpha=c(\eta)^n\mathcal{D}^*\,
\mathfrak{S}_s(N;Q_\circ)\,\mathfrak{J}_s(N;Q_\circ)+O\bigl(\mathcal{D}^*P^{s-k}L_\circ^{-1/20}\bigr).
\]
The estimates of \S\ref{ss:major} for $\mathfrak{S}_s(N;X)$ and $\mathfrak{J}_s(N;X)$ hold with $X=Q_\circ$ and
with the present $s$: they use only that $s>2k$, as was noted in the proof of Proposition~\ref{prop:almost}. In
particular $\mathfrak{S}_s(N)\ll1$. Finally $\mathfrak{S}_s(N)\gg1$, by \cite[Theorem~4.6]{Vau1997}: this theorem
applies when $s\ge4k$, and when $k$ is not a power of $2$ it applies for $s\ge\frac32k$, as in the proof of
\eqref{eq:sslower}.

\emph{Conclusion.} As $\mathcal{D}^*\gg(\log P)^{-rn}$, the three estimates give the asymptotic formula, and with it
the last assertion.
\end{proof}

For $m=1$, a base function of the kind \textup{(P)} and $a+n\ge4k+1$, this is Theorem~\ref{thm:Kmixed} with the
hypothesis $n\vartheta_1\ge2$ replaced by the conditions $n\vartheta_1\ge1$ and $\kappa_0\le\frac14$.

\subsubsection{Numerical values}\label{ss:Lnum}
The conditions are verified as in \S\ref{ss:Knum}. For each kind $i$ the sequences
$E^{(i)}_{\mathcal{S}}=(E^{(i)}_{\mathcal{S}}[l])_{0\le l\le I}$ are formed as the sequences $E_{\mathcal{S}}$ are
formed there, on the levels $y_l=l\,2^{-22}$, with the exponents of that kind. In case~\textup{(P)} the sequence
$E^{(i)}_\emptyset$ is the one that is defined there, with $\rho^{(i)}_\emptyset$ in place of $\rho_\emptyset$. In
case~\textup{(M)},
\[
E^{(i)}_\emptyset[l]:=\min_{0\le s\le S}\bigl(2s\,y_l+\rho^{(i)}_\emptyset\,\Delta_s\bigr),
\]
rounded upwards; the products $2s\,y_l$ are floating point numbers, and the products
$\rho^{(i)}_\emptyset\Delta_s$ are rational numbers, which are rounded upwards. Then Lemma~\ref{lem:Kgrid} holds for
each kind, with the same proof: in case~\textup{(M)} the function \eqref{eq:Lmv} is nondecreasing, so that
$B^{(i)}_\emptyset(y)\le E^{(i)}_\emptyset[l]$ for $0\le y\le y_l$. We write $E_i$ and $E_{i,(j)}$ for the sequences
that belong to $B_i$ and $B_{i,(j)}$, and $E_i''[l]:=E_i[l]+2w\,y_l$, rounded upwards. The numbers $J=2^{15}$ and
$b_j=j/J$, the numbers $Y(E',q)$ and the function $g$ are those of \S\ref{ss:Knum}.

\begin{lemma}\label{lem:Lverify}
Let the hypotheses of Proposition~\textup{\ref{prop:Lminor}} on $k$, the kinds, $\delta_1$, $a$,
$n_1,\dots,n_m$, $d$ and $\kappa_0$ hold, let $a<2k$ and $0<\delta\le1/J$, and in case~\textup{(P)} let
$z_0=\zeta_{i_0}$ with $i_0\ge1$ satisfy \eqref{eq:Cswitch}. Suppose that the following two statements are true.
\begin{enumerate}
\item[\textup{(i)}] For each integer $j$ with $-1\le j\le kJ$ there are an integer $M\ge0$ and real numbers
$t_0\le t_1\le\dots\le t_M$ with $t_0\le(1+b_j)/w$ such that
\[
a\,t_M+\sum_{i=1}^mn_iY(E_i,b_j)\ge b_{j+1}+\delta\quad\text{and}\quad
a\,t_{l-1}+\sum_{i=1}^mn_iY^{(i)}_j(t_l)\ge b_{j+1}+\delta\quad(1\le l\le M).
\]
Here $Y^{(i)}_j(t)$ is the number $Y_j(t)$ of Lemma~\textup{\ref{lem:Kverify}} for the kind $i$. It is formed with
the sequences $E_i$ and $E_i''$ in place of $E$ and $E''$, and with the sequences $E^\sharp_{i,(j')}$ and the
exponents $\vartheta_{i,j'}$ $(1\le j'\le r_i)$ in place of the sequences $E^\sharp_{(i)}$ and the exponents
$\vartheta_i$ of that lemma; for a smooth kind the numbers that belong to the exponents are absent.
\item[\textup{(ii)}] One has
\[
\sum_{i=1}^mn_iY(E_i,b_j)+g(b_{j+1})\ge\delta\quad(0\le j<2J)\qquad\text{and}\qquad
\sum_{i=1}^mn_iY(E_i,2)+\frac ak-2\ge\delta .
\]
\end{enumerate}
Then \textup{(L1)} and \textup{(L2)} hold; in case~\textup{(P)} they hold for all $\delta_0$ and $\varepsilon_2$ with
\eqref{eq:Csmallpar}.
\end{lemma}
\begin{proof}
\textup{(L1)}. Let $x\ge0$ and $y_1,\dots,y_m\ge0$, and put $\beta:=\mathfrak{b}(x;y)$. As in the proof of
Lemma~\ref{lem:Kverify} we may suppose that $b_j\le\beta<b_{j+1}$ with $-1\le j\le kJ$. Then each of the numbers in
\textup{(b1)--(b3)} is at least $b_j$; so $x\ge t_0$, and $y_i\ge Y(E_i,b_j)$ for every $i$. If $x\ge t_M$, the first
inequality of~(i) gives $ax+\sum_in_iy_i>\beta+\delta$. Otherwise $t_{l-1}\le x\le t_l$ for some $l$ with
$1\le l\le M$. For each $i$ the numbers in \textup{(b1)--(b3)} that involve the kind $i$ are those that define
$\mathfrak{b}(x,y_i)$ in \S\ref{ss:Kminor} for that kind, and the argument of the proof of Lemma~\ref{lem:Kverify}
shows that $y_i\ge Y^{(i)}_j(t_l)$. So the second inequality of~(i) gives the assertion.

\textup{(L2)}. Let $y_1,\dots,y_m\ge0$ and $\kappa_0\le\kappa\le1$, and let $B$ be the least of the numbers
$B_i(y_i)$. By the proof of Lemma~\ref{lem:Kverify} we have $a\kappa/k-\min\{B,2\kappa\}\ge g(B)$, the function $g$
is nonincreasing, and $g\ge a/k-2$. If $B<2$, then $b_j\le B<b_{j+1}$ for some $j$ with $0\le j<2J$; as
$B_i(y_i)\ge b_j$, we have $y_i\ge Y(E_i,b_j)$ for all $i$, and $g(B)\ge g(b_{j+1})$. If $B\ge2$, then
$y_i\ge Y(E_i,2)$ for all $i$. In both cases~(ii) gives \textup{(L2)}.
\end{proof}

The program evaluates statement~(i) as in \S\ref{ss:Knum}, with $\delta=\delta_1=10^{-6}$ and with the same rules for
the rounding. Write $\Sigma_j$ for the sum of the numbers $n_iY(E_i,b_j)$ over $i$. For each $j$ the program takes
$M=0$ if $a\,t_0+\Sigma_j\ge b_{j+1}+\frac1{50}$, and otherwise $M=256$ and equally spaced points, the last of which
is about $(b_{j+1}+0.021-\Sigma_j)/a$.

\begin{table}[ht]
\caption{The verification of the hypotheses of Theorem~\ref{thm:Lmixed} for Corollary~\ref{cor:Lcases}: $a$
variables up to $P$ and $n$ marked variables, of the kinds that are listed in Table~\ref{tab:Lkinds}. The column
`table' names the permissible exponents: \cite{VW1995} for the base function \textup{(M)}, and for the base
function \textup{(P)} the table of \cite{VW2000} (VW), Table~\ref{tab:C13} (C) or the numbers of
Proposition~\ref{prop:Etables} (E). Here $\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$, where $\rho_*$ is the
least of the numbers $\rho^{(i)}_\emptyset$, and $\delta=\delta_1=10^{-6}$. The columns headed \textup{(L1)} and
\textup{(L2)} give the least values of $at_{l-1}+\sum_in_iY^{(i)}_j(t_l)-b_{j+1}$ and of
$\sum_in_iY(E_i,b_j)+g(b_{j+1})$ in Lemma~\ref{lem:Lverify}, and the last column gives
$\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$; these numbers are rounded
downwards.}\label{tab:Lverif}
\begin{tabular}{@{}rlrrccccc@{}}
\toprule
$k$ & table & $a$ & $n$ & $d$ & $z_0$ & \textup{(L1)} & \textup{(L2)} & \eqref{eq:Cswitch}\\
\midrule
6 & \cite{VW1995} & 4 & 19 & 0.571428 & -- & 0.00586 & 0.0624 & --\\
7 & VW & 5 & 23 & 0.599999 & 0.07500 & 0.00301 & 0.0387 & 0.00076\\
11 & VW & 5 & 46 & 0.714285 & 0.09000 & 0.00029 & 0.0235 & 0.00668\\
13 & C & 5 & 58 & 0.749999 & 0.09000 & 0.00082 & 0.0176 & 0.00686\\
22 & E & 9 & 110 & 0.833333 & 0.09620 & 0.00042 & 0.0346 & 0.00123\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{The kinds of the cases of Table~\ref{tab:Lverif}: $n_i$ variables with the exponents
$\vartheta_{i,1}\le\dots\le\vartheta_{i,r_i}$ that are listed, where $\vartheta^{\mu}$ stands for $\mu$ exponents
equal to $\vartheta$.}\label{tab:Lkinds}
\small
\begin{tabular}{@{}rrl@{}}
\toprule
$k$ & $n_i$ & $\vartheta_{i,1},\dots,\vartheta_{i,r_i}$\\
\midrule
6 & 19 & $0.12,\ 0.148$\\
\addlinespace
7 & 6 & $0.1326$\\
 & 3 & $0.0971,\ 0.1298$\\
 & 5 & $0.092,\ 0.1151,\ 0.14$\\
 & 4 & $0.0971,\ 0.1253,\ 0.14$\\
 & 2 & $0.1075,\ 0.1349$\\
 & 3 & $0.11,\ 0.14$\\
\addlinespace
11 & 7 & $0.0557,\ 0.0622,\ 0.0688^{2},\ 0.084^{2},\ 0.1058$\\
 & 3 & $0.0557,\ 0.0655,\ 0.0688^{2},\ 0.084^{2},\ 0.1058$\\
 & 1 & $0.0557,\ 0.0688^{2},\ 0.0754,\ 0.084^{2},\ 0.1058$\\
 & 2 & $0.0557,\ 0.0688^{3},\ 0.084,\ 0.0906,\ 0.1058$\\
 & 6 & $0.0557,\ 0.0688^{3},\ 0.084^{2},\ 0.0992$\\
 & 5 & $0.0557,\ 0.0688^{3},\ 0.084^{2},\ 0.1025$\\
 & 6 & $0.059,\ 0.0688,\ 0.0754,\ 0.084^{3},\ 0.1124$\\
 & 5 & $0.059,\ 0.0688^{2},\ 0.0774,\ 0.084^{2},\ 0.1124$\\
 & 1 & $0.059,\ 0.0688^{2},\ 0.084^{2},\ 0.0873,\ 0.1124$\\
 & 7 & $0.059,\ 0.0688^{2},\ 0.084^{2},\ 0.0906,\ 0.1124$\\
 & 3 & $0.059,\ 0.0688^{2},\ 0.084^{2},\ 0.1124$\\
\addlinespace
13 & 7 & $0.0471,\ 0.0554^{4},\ 0.0682^{3},\ 0.0894$\\
 & 7 & $0.0471,\ 0.0554^{4},\ 0.071,\ 0.0738^{2},\ 0.0894$\\
 & 14 & $0.0443^{2},\ 0.0554^{4},\ 0.0738^{3},\ 0.0922$\\
 & 30 & $0.0443,\ 0.0554^{3},\ 0.061,\ 0.0738^{3},\ 0.0922$\\
\addlinespace
22 & 43 & $0.0262^{3},\ 0.0343^{6},\ 0.0436^{8}$\\
 & 67 & $0.0262^{3},\ 0.0327^{6},\ 0.042,\ 0.0436^{7}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:Lcases}
For $k=6$ let the base function be of the kind \textup{(M)}, formed with the permissible exponents
$\lambda_s$ $(0\le s\le12)$ for sixth powers of \cite[Appendix]{VW1995}, which are recalled in
Remark~\textup{\ref{rem:Asmallk}}; the last of them is $\lambda_{12}=18$ \textup{(}see
\cite[(1.1)]{VW1994}\textup{)}. For $k=7$, $11$, $13$ and $22$ let it be of the kind \textup{(P)}, with the pair
$(\Psi^\circ,\tau^\circ)$ formed with the tables of \cite{VW2000} when $k=7$ or $k=11$, as in
Proposition~\textup{\ref{prop:C13}} when $k=13$, and with the numbers of Proposition~\textup{\ref{prop:Etables}}
when $k=22$.
Then the hypotheses of Theorem~\textup{\ref{thm:Lmixed}} hold for the numbers $k$, $a$ and $d$ of
Table~\textup{\ref{tab:Lverif}} and the kinds of Table~\textup{\ref{tab:Lkinds}}, with
$\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$, with $\delta=\delta_1=10^{-6}$, and in case~\textup{(P)} with the
switch points $z_0$ of the table. Consequently $G(k)\le a+n$ in each case, and the assertions of
Theorem~\textup{\ref{thm:Lmain}} hold.
\end{corollary}
\begin{proof}
In each case $n>2\lfloor k/2\rfloor+4$, $a<2k$, all the exponents satisfy $n\vartheta_{i,j}\ge1$ and
$\vartheta_{i,j}<d$, one has $\rho_*>\frac1{50}$, so that $0<\kappa_0\le\frac14$ and $\kappa_0<\frac12\rho_*$, and
$\frac12\le d<1$ with \eqref{eq:Jell}. None of the numbers $6$, $7$, $11$, $13$ and $22$ is a power of $2$, and $a+n\ge2k+1$ in each case.
For $k=6$ the numbers $\Delta_s$ are nonnegative. For $k=7$ and $k=11$ the pair
$(\Psi^\circ,\tau^\circ)$ is the one of Appendix~\ref{s:appC} for the tables of \cite{VW2000}, and for $k=13$ and
$k=22$ the pairs are admitted by Lemma~\ref{lem:Ctables}, as in Propositions~\ref{prop:C13}
and~\ref{prop:Etables}. Statements~(i) and~(ii) of Lemma~\ref{lem:Lverify}, the condition of
Lemma~\ref{lem:Ccells} for \eqref{eq:Cswitch} in case~\textup{(P)}, and the inequalities just named are verified by
Part~26 of the program (\S\ref{ss:Lprog}); so \textup{(L1)} and \textup{(L2)} hold, in case~\textup{(P)} for all
$\delta_0$ and $\varepsilon_2$ that satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}.
Theorem~\ref{thm:Lmixed} gives $G(k)\le a+n$.
\end{proof}

\subsubsection{Remarks}\label{ss:Lremarks}
\begin{remark}\label{rem:Lsearch}
The cases of Corollary~\ref{cor:Lcases} were found by a search, which is not part of the program. For given $k$, $a$
and $d$ and a given total, the inequalities of Lemma~\ref{lem:Lverify} were evaluated in floating point arithmetic,
on coarser grids, for lists of kinds that arise from one or two good kinds when one exponent or one multiplicity is
changed a little. The left hand sides are linear in $n_1,\dots,n_m$, so that the best real numbers $n_i\ge0$ with a
given sum are found by linear programming; they were rounded to integers, and kinds with few variables were removed
as long as the conditions held. The following observations come from this search and from the output of the program;
the proofs do not use them.

In each case of Table~\ref{tab:Lverif} the test of Lemma~\ref{lem:Lverify} for \textup{(L1)} fails when $a$ is
replaced by $a-1$; the program verifies this. For $k=6$ one kind suffices. For the other $k$ of
Theorem~\ref{thm:Lmain} the search did not reach the totals of that theorem with one kind: the largest values that it
found for the number in the column \textup{(L1)} are $-0.013$ for $k=7$, and $-0.0065$, $-0.0052$ and $-0.0011$ for
$k=11$, $13$ and $22$ (Remark~\ref{rem:Ksearch}). With several kinds it failed for the totals that are smaller by $1$
than the bounds of Theorem~\ref{thm:Kmain} when $k$ is one of the numbers $8$, $15$, $19$, $20$, $21$ and $23$, the
largest values found lying between $-0.024$ and $-0.0016$; for the remaining $k\le23$ the search was not completed.
The kinds that the linear program selects differ in one or two exponents, by a few thousandths; this is the averaging
of the corners of the envelopes that is described at the beginning of this section. For $k\ge11$ the number in the
column \textup{(L1)} is attained where $\mathfrak{b}(x;y)$ lies between $0.48$ and $0.75$, at levels at which the costs
vanish, as in Remark~\ref{rem:Ksearch}; for $k=6$ and $k=7$ it is attained at levels $y_i$ near $0.09$ and $0.06$, at
which some of the costs are positive.
\end{remark}

\begin{remark}\label{rem:Lsmall}
We record what the search of Remark~\ref{rem:Lsearch} found for small $k$ beyond Theorem~\ref{thm:Lmain}; none of
this is verified by the program. For $k=6$ and the total $22$, with the base function \textup{(M)} and the exponents of
\cite{VW1995}, the largest value found for the number in the column \textup{(L1)} is $-0.0007$, in the arithmetic of
the program, for $a=5$ and seventeen marked variables of sixteen kinds. In the floating point evaluation it becomes
positive when the numbers $\Delta_3,\dots,\Delta_{11}$ are all multiplied by $0.98$; so the bound $G(6)\le22$ would
follow from the estimates of this section with permissible exponents for sixth powers for which the numbers
$\Delta_s$ are smaller than those of \cite{VW1995} by about two per cent. For $k=7$ and the total $27$ the largest
value found is $-0.050$; for $k=8$ and the total $33$ it is $-0.024$, against $-0.035$ with one kind
(Remark~\ref{rem:Ksearch}); recall that $G(8)\ge32$. In \S\ref{s:appT} the total $33$ is reached, with two primes
removed together, with the devices of \S\ref{s:appM} and with permissible exponents for eighth powers that are smaller
than those of \cite{VW2000}.

The proofs of \S\S\ref{s:appG}, \ref{s:appJ} and~\ref{s:appK} are written for $k\ge6$. For $k=5$ we evaluated the
conditions formally, with the exponents of \cite{VW1995} (for which $\Delta_9=0$), with $d=0.499999$, and with three
differencing steps in the thresholds. They give the bound $G(5)\le17$ of \cite{VW1995}; for the total $16$ the largest
value found is $-0.057$, also with marked primes, and the total $16$ is reached when $\Delta_3,\dots,\Delta_8$ are all
multiplied by $0.75$, but not when they are multiplied by $0.8$. So for $k=5$ nothing is gained, and we have not
written out the extension of the proofs to this case. For fourth powers, a formal evaluation of the conditions for
sums of fewer fourth powers, which represent the large integers of suitable residue classes modulo $16$ only, does
not go beyond the twelve fourth powers of Vaughan's theorem (see \cite{VW2002}).
\end{remark}

\begin{remark}\label{rem:Ldav}
The bounds of \cite[Theorem~1.2]{Dav2026c} are smaller than those of Theorem~\ref{thm:Lmain} for $k=6$ and $k=13$, by
$1$, and equal to them for $k=7$ and $k=11$; for $k=9$, $10$ and $12$ they are smaller than
those of Theorem~\ref{thm:Kmain}. Besides several kinds of marked variable, they rest on two devices that remain
outside this section. First, in \cite[Appendix~B.1]{Dav2026c} the modulus in the estimate of
Proposition~\ref{prop:Jlevel} is a product of several primes (Remark~\ref{rem:Jdav}), which admits larger numbers $d$
on a range of small levels: for $k=9$ the number $d=0.749$ is used there with four primes, whereas \eqref{eq:Jell}
confines us to $d<\frac23$; in \textup{(L1)} the number $d$ enters through the term $\omega\,(1+d)$ of
Remark~\ref{rem:Ksearch}. Secondly, the mean values for smooth Weyl sums that are used there are computed in that
paper, and they are smaller than those of \cite{VW1995,VW2000}; by Remark~\ref{rem:Lsmall} this matters for $k=6$. The
first device is taken up in \S\ref{s:appM}, together with two further devices of \cite{Dav2026c}; we have not examined
the second.
\end{remark}

\begin{remark}\label{rem:Llarge}
We do not expect the marked variables, as they are used in \S\ref{s:appK} and here, to change the constants of
Theorems~\ref{thm:Amain} and~\ref{thm:Ilimit}; we have not written out proofs. A prime of size $P^\vartheta$ is removed
from a sum of length $P^\rho$ at the reduced cost $\max\{0,2y-\vartheta\}$ only when
$2y\le\varsigma_1(\rho,\vartheta)-\delta_1$, which requires $\vartheta<2\rho/k$, and at no cost only when
$y\le\frac12\vartheta$; so the levels at which a marked prime is free satisfy $y<\rho/k$. In the language of the
potential, such a prime is a fibre step of length $\theta<2$ whose cost vanishes at the relative levels
$z\le\theta/(2k)$; since the functions $\theta$ are at least $D$ on the band $(p_{D+1},p_D]$ of \S\ref{ss:Dparts}, the
levels $t\le c/k$ contribute $O(k^{-1/2})$ to the integral of $1/(t\,\theta(t))$ over $0<t\le\frac{41}{191}$ that
enters the constants. Likewise, by the inequality of Remark~\ref{rem:Ksearch}, a variable up to $P$ replaces at most
about $(1+d)/(k(k+1)y)$ marked variables at the level $y$, which is bounded only for $y\ll k^{-2}$. So for large $k$
these estimates should change the bounds for $G(k)$ by terms of order $\sqrt k$ at most. We have not determined these
terms; the cases of Theorems~\ref{thm:Kmain} and~\ref{thm:Lmain} are limited to $k\le23$ by the tables of permissible
exponents.
\end{remark}

\subsection{Moduli with several prime factors, level sets of the classical sum, and even moments}\label{s:appM}
Three devices of Davidson \cite{Dav2026c} have remained outside the preceding appendices (Remark~\ref{rem:Ldav}). In
this section we carry them out for the rational integers, within the setting of \S\ref{s:appL}, and with them
we reach the bounds of \cite[Theorem~1.2]{Dav2026c} for five more values of $k$. For $k=10$ we also use permissible
exponents that are smaller than those of \cite{VW2000}, which come from the iteration of \S\ref{ss:Etables}
(\S\ref{ss:Mten}); they are not needed for the bound, but they enlarge the margin of the verification
(Remark~\ref{rem:Msearch}).

\emph{Moduli with several prime factors.} In Propositions~\ref{prop:Glevel} and~\ref{prop:Jlevel} the modulus $m$ is
a prime of size $P^d$, and the proof requires \eqref{eq:Jell}. In \cite[Appendix~B.1]{Dav2026c} the modulus is a
product of $t$ primes of size $P^{d/t}$. The condition \eqref{eq:Jell} is then replaced by a weaker one, so that
larger numbers $d$ are admitted, at the price of a smaller range of levels in one of the two estimates
(Proposition~\ref{prop:Mlevel}). The points of a fibre now differ by fractions whose denominators are products of
powers of several primes; the Weyl differencing of Lemma~\ref{lem:Jweyl} is adapted to them in
Lemmas~\ref{lem:Mweyl} and~\ref{lem:Mfibre}.

\emph{The classical sum on its own level sets.} The estimates of \S\S\ref{s:appG} and~\ref{s:appJ} bound the
moment of order $k(k+1)$ of $\mathscr{F}$ on the set on which a second sum $F$ is large. We observe that $F$ may be
the sum $\mathscr{F}$ itself; this corresponds to the estimates that are called self-restricted in
\cite{Dav2026c}. The result is a bound for the measure of the set of the $\alpha$ of height greater than
$P^{1+d}$ at which $|\mathscr{F}(\alpha)|\ge P^{1-x}$, for small $x$, which is smaller than the bound of
Lemma~\ref{lem:Cminor} by the factor $P^{d}$ and does not involve the marked sums (Corollary~\ref{cor:Mself}).

\emph{Even moments.} Let $F$ be the sum over the marked numbers of one kind, and let $h$ be an even natural number.
The integral of $|F|^h$ over $\mathbb{T}$ counts solutions of an equation, and it does not decrease when one of the
variables is allowed to run over all the integers up to $P$; so it is at most the integral of
$|\mathscr{F}|\,|F|^{h-1}$. On the set where $|\mathscr{F}|$ is small compared with $|F|$ the latter integrand is a
small multiple of $|F|^h$, which can be absorbed, and on the rest of $\mathbb{T}$ only those cells of
Proposition~\ref{prop:Lminor} occur in which the level of $\mathscr{F}$ is at most that of $F$. This is the argument
of \cite[\S\S C.8, C.9, C.11, C.14 and~C.15]{Dav2026c}. It gives bounds for the even moments of the marked sums
(Lemma~\ref{lem:Mmoments}), which are used in two ways. First, a bound for the moment of order $h$ gives the bound
$P^{-k+hy+D}$ for the measure of the set where $|F|\ge P^{1-y}$, and this may replace the envelope of
\S\ref{s:appL} where it is smaller (Corollary~\ref{cor:Mlines}). Secondly, when the total number $s$ of the
variables is even, the same splitting is applied to the integral for the representations themselves; then
\textup{(L1)} is needed only on the cells in which the level of the classical sum is at most the mean level of the
marked sums, and one obtains a positive lower bound for the number of representations in place of an asymptotic
formula (Theorem~\ref{thm:Mabs}).

\subsubsection{Results}\label{ss:Mresults}
\begin{theorem}\label{thm:Mmain}
One has
\[
G(6)\le22,\qquad G(9)\le39,\qquad G(10)\le44,\qquad G(12)\le57,\qquad G(13)\le62 .
\]
\end{theorem}

The bounds before were $G(6)\le23$ and $G(13)\le63$ (Theorem~\ref{thm:Lmain}), and $G(9)\le40$,
$G(10)\le46$ and $G(12)\le58$ (Theorem~\ref{thm:Kmain}). These bounds are those that are stated in \cite[Theorem~1.2]{Dav2026c} (Remark~\ref{rem:Mdav}).
Theorem~\ref{thm:Mmain} follows from Theorems~\ref{thm:Mmixed} and~\ref{thm:Mabs} below, with the cases of
Tables~\ref{tab:Mverif} and~\ref{tab:Mkinds} (Corollary~\ref{cor:Mcases}); it rests on the tables of permissible
exponents that are named there, among them that of Lemma~\ref{lem:Mten} for $k=10$ with its certificates, and on
Part~27 of the program (\S\ref{ss:Mprog}). The arguments of \cite{Dav2026c} are not reproduced
here; the proofs of this section follow the steps that are described there, arranged within the
arguments of \S\S\ref{s:appG}, \ref{s:appJ} and~\ref{s:appL}.

\emph{Conventions.} Throughout this section $k\ge6$ and $w=k(k+1)$, and the notation and the conventions of
\S\S\ref{s:appG}, \ref{s:appJ}, \ref{s:appK} and~\ref{s:appL} are in force. For a real number $d$ with
$\frac12\le d<1$ the numbers $\ell$, $\nu$ and $\sigma=(1-d)/2^{\nu-1}$ are those of \S\ref{ss:Jmean}, and
$\varrho_d=\min\{\frac1k,\frac12(1-d)\}$. We write $L=\log P$.

\subsubsection{Sums to a modulus with several prime factors}\label{ss:Msums}
\begin{lemma}\label{lem:Mcomplete}
Let $p$ be a prime with $p>k$, let $\mu\ge1$ and $\kappa$ be integers with $2\le\kappa\le k$, and let
$\varphi(X)=AX^\kappa+rX+p\,\psi(X)$, where $A$ and $r$ are integers with $p\nmid A$ and $\psi$ is a polynomial with
integer coefficients. Then
\[
\Bigl|\sum_{\substack{x\bmod p^\mu\\ p\nmid x}}e\Bigl(\frac{\varphi(x)}{p^\mu}\Bigr)\Bigr|\le\kappa\,p^{\mu/2}.
\]
\end{lemma}
\begin{proof}
Let $W$ be the sum. If $\mu=1$, then $W$ is the sum of $e((Ax^\kappa+rx)/p)$ over $1\le x<p$. By Weil's bound
\cite{Wei1948} the sum over all $x$ modulo $p$ is at most $(\kappa-1)p^{1/2}$ in modulus, and the term with $x=0$ is
$1$; so $|W|\le\kappa p^{1/2}$.

Let $\mu\ge2$. For $i\ge0$ let $\varphi_i(X)$ be the coefficient of $Y^i$ in $\varphi(X+Y)$. These polynomials have
integer coefficients, and
\[
\varphi_1(X)\equiv A\kappa X^{\kappa-1}+r,\qquad2\,\varphi_2(X)\equiv A\kappa(\kappa-1)X^{\kappa-2}\pmod p .
\]
Put $\lambda:=\lfloor\mu/2\rfloor$, and write the residues $x$ as $u+p^{\mu-\lambda}v$, where $u$ runs over the
residues modulo $p^{\mu-\lambda}$ with $p\nmid u$ and $v$ over the residues modulo $p^\lambda$. As
$2(\mu-\lambda)\ge\mu$, we have $\varphi(u+p^{\mu-\lambda}v)\equiv\varphi(u)+p^{\mu-\lambda}v\,\varphi_1(u)
\pmod{p^\mu}$, and the sum over $v$ is $p^\lambda$ or $0$ according as $p^\lambda$ divides $\varphi_1(u)$ or not.
The congruence $\varphi_1(u)\equiv0\pmod p$ has at most $\kappa-1$ solutions $u$ modulo $p$ with $p\nmid u$, since
$p\nmid A\kappa$. At each of them the derivative of $\varphi_1$, which is $2\varphi_2$, is not divisible by $p$,
because $p>k$; so, by Hensel's lemma, the solution is the reduction of exactly one solution modulo $p^\lambda$. Thus
there are at most $\kappa-1$ residues $u_0$ modulo $p^\lambda$, prime to $p$, with $p^\lambda\mid\varphi_1(u_0)$.

If $\mu=2\lambda$, these are the residues $u$ that contribute, and $|W|\le(\kappa-1)p^\lambda$. If $\mu=2\lambda+1$,
the residues $u$ that contribute are the numbers $u_0+p^\lambda z$ with $z$ modulo $p$. As $3\lambda\ge2\lambda+1$,
\[
\varphi(u_0+p^\lambda z)\equiv\varphi(u_0)+p^{2\lambda}\bigl(c_1z+c_2z^2\bigr)\pmod{p^{2\lambda+1}},\qquad
c_1:=p^{-\lambda}\varphi_1(u_0),\quad c_2:=\varphi_2(u_0),
\]
and $p\nmid c_2$. The sum of $e((c_1z+c_2z^2)/p)$ over $z$ modulo $p$ has modulus $p^{1/2}$: the square of its modulus is the sum of
$e((c_1h+c_2h^2+2c_2hz)/p)$ over $h$ and $z$, in which the sum over $z$ vanishes unless $p\mid h$. Hence
$|W|\le(\kappa-1)p^{\lambda+1/2}$.
\end{proof}

In the rest of this subsection $t\ge1$ is an integer, and $m$ denotes a product of $t$ distinct primes, all
exceeding $k$.

\begin{lemma}\label{lem:Mweyl}
Let $m$ be as above, and let $P$ be a real number with $P\ge m$ and $P\ge3$. Let $q>1$ be a divisor of $m^k$, let
$b$ be an integer prime to $q$, and let $\mathcal{I}\subseteq[1,P]$ be an interval. Let $i$ be an integer with
$0\le i\le k-2$, and let $q_i$ be the quotient of $q$ by the highest common factor of $q$ and $m^i$. Then
\[
\Bigl|\sum_{\substack{y\in\mathcal{I}\\ (y,m)=1}}e\Bigl(\frac{by^k}{q}\Bigr)\Bigr|\le C_1P\,\Bigl(q_i^{-1/2}+\frac mP+
\frac{q_i^{1/2}L}{P}\Bigr)^{2^{-i}},
\]
where $C_1$ depends on $k$ and $t$ only.
\end{lemma}
\begin{proof}
\emph{Complete sums.} Let $\kappa$ be an integer with $2\le\kappa\le k$, let $c$ be an integer that is divisible by
no prime factor of $m$, and let $\psi(X)=cX^\kappa+m\,\psi_1(X)$, where $\psi_1$ has integer coefficients. Let
$q'>1$ be a divisor of $m^k$, let $G$ be an integer prime to $q'$, and let $\mathcal{I}'\subseteq[1,P]$ be an
interval. We show that
\begin{equation}\label{eq:Mcompl}
\Bigl|\sum_{\substack{y\in\mathcal{I}'\\ (y,m)=1}}e\Bigl(\frac{G\,\psi(y)}{q'}\Bigr)\Bigr|\le(2k)^t\Bigl(
\frac{2P}{q'^{1/2}}+q'^{1/2}\,(1+\log q')\Bigr).
\end{equation}
Let $m_0$ be the product of the prime factors of $m$ that do not divide $q'$. An integer $y$ is prime to $m$ if and
only if it is prime to $q'$ and to $m_0$; so the sum in \eqref{eq:Mcompl} is the sum over the divisors $\delta$ of
$m_0$ of $\mu(\delta)$ times the sum $S_\delta$ of $e(G\psi(\delta y)/q')$ over the integers $y$ with
$\delta y\in\mathcal{I}'$ and $(y,q')=1$. These $y$ form the part prime to $q'$ of an interval with at most $P+1$
integers. Completing the sum as in the proof of Lemma~\ref{lem:Gfibre}(ii), we find that
\[
|S_\delta|\le\frac{W^*}{q'}\Bigl(P+1+\sum_{0<|r|\le q'/2}\frac{q'}{2|r|}\Bigr)\le W^*\Bigl(\frac{2P}{q'}+1+\log q'\Bigr),
\]
where $W^*$ is the largest modulus of the sums of $e((G\psi(\delta x)+rx)/q')$ over the residues $x$ modulo $q'$
with $(x,q')=1$, for integers $r$. By the Chinese remainder theorem such a sum is the product, over the primes $p$
that divide $q'$, of sums of $e((G_p\psi(\delta x)+r_px)/p^{\mu})$ over the residues $x$ modulo $p^\mu$ with
$p\nmid x$, where $p^\mu$ is the power of $p$ in $q'$ and $G_p$, $r_p$ are integers with $p\nmid G_p$. Here
\[
G_p\psi(\delta X)+r_pX=G_pc\,\delta^\kappa X^\kappa+r_pX+p\cdot G_p\,(m/p)\,\psi_1(\delta X),
\]
and $p\nmid G_pc\,\delta^\kappa$. By Lemma~\ref{lem:Mcomplete} each factor is at most $\kappa\,p^{\mu/2}$ in modulus,
so that $W^*\le k^tq'^{1/2}$. As $m_0$ has at most $2^t$ divisors, \eqref{eq:Mcompl} follows.

\emph{The case $i=0$.} Here $q_0=q$, and the assertion is \eqref{eq:Mcompl} with $\psi(X)=X^k$, $G=b$ and $q'=q$,
because $\log q\le k\log m\le kL$.

\emph{The case $i\ge1$.} Let $S$ be the sum of the lemma, and put $H:=\lfloor P/m\rfloor$, so that
$P/(2m)\le H\le P/m$. The inequalities \eqref{eq:Jstep} and \eqref{eq:Jiter} in the proof of Lemma~\ref{lem:Jweyl}
were derived for a prime $m$ and the sets of the integers $y$ of an interval with $m\nmid y$. The derivation uses
only that $H=\lfloor P/m\rfloor\ge1$ and that these sets are mapped to sets of the same kind when $\mathcal{Y}$ is
replaced by $\mathcal{Y}\cap(\mathcal{Y}-mg)$. This holds for the present $m$ and the sets of the integers $y$ of an
interval with $(y,m)=1$. So \eqref{eq:Jiter} holds with $\varphi(y)=by^k/q$:
\[
|S|^{2^i}\le4^{2^i}P^{2^i-1}H^{-i}\sum_g|S_g|,\qquad S_g:=\sum_{\substack{y\in\mathcal{I}_g\\ (y,m)=1}}
e\bigl(\Delta_{mg_1}\cdots\Delta_{mg_i}\varphi(y)\bigr),
\]
where $g=(g_1,\dots,g_i)$ runs over the tuples of integers with $|g_l|<H$ and the $\mathcal{I}_g$ are intervals in
$[1,P]$. By \eqref{eq:Jdiff}, which holds for every integer $m$, we have
\[
\Delta_{mg_1}\cdots\Delta_{mg_i}(y^k)=m^ig_1\cdots g_i\,\psi(y),\qquad\psi(y)=cy^{k-i}+m\,\psi_1(y),
\]
where $c=k!/(k-i)!$ and $\psi_1$ is a polynomial with integer coefficients that depends on $g$. Let $m_i'$ be the quotient of $m^i$ by the highest common factor of $q$ and $m^i$; then $m^i/q=m_i'/q_i$, and $m_i'$ is prime to $q_i$. For a tuple $g$ with $g_1\cdots g_i\ne0$ let
$\delta_g$ be the highest common factor of $q_i$ and $g_1\cdots g_i$, and put $q_g:=q_i/\delta_g$ and
$G_g:=b\,m_i'g_1\cdots g_i/\delta_g$. Then
\[
\Delta_{mg_1}\cdots\Delta_{mg_i}\varphi(y)=\frac{G_g\,\psi(y)}{q_g},
\]
and $G_g$ is prime to $q_g$: the numbers $b$ and $m_i'$ are prime to $q_i$, and a prime $p$ that divides $q_g$
divides $q_i$ to a higher power than $g_1\cdots g_i$, so that it does not divide $g_1\cdots g_i/\delta_g$. If $q_g=1$, then $|S_g|\le P$. Otherwise
\eqref{eq:Mcompl} applies with $\kappa=k-i$, and in both cases
\[
|S_g|\le(2k)^t\Bigl(\frac{2P\,\delta_g^{1/2}}{q_i^{1/2}}+2k\,q_i^{1/2}L\Bigr).
\]
There are at most $i\,(2H)^{i-1}$ tuples $g$ in which some $g_l$ vanishes, and for them we use the bound
$|S_g|\le P\le2Hm$. If a divisor $\delta$ of $q_i$ divides $g_1\cdots g_i$, there are natural numbers
$\delta_1,\dots,\delta_i$ with $\delta_1\cdots\delta_i=\delta$ and $\delta_l\mid g_l$ for all $l$; for given
$\delta_l$ there are at most $2H/\delta_l$ integers $g_l\ne0$ with $|g_l|<H$ and $\delta_l\mid g_l$; and the number
of the tuples $(\delta_1,\dots,\delta_i)$ is at most a number $C_2$ that depends on $k$ and $t$ only, because
$\delta$ divides $m^k$ and $i\le k$. So at most $C_2(2H)^i/\delta$ tuples $g$ have $\delta\mid g_1\cdots g_i$, and
\[
\sum_{g:\,g_1\cdots g_i\ne0}\delta_g^{1/2}\le C_2\,(2H)^i\sum_{\delta\mid q_i}\delta^{-1/2}\le2^tC_2\,(2H)^i ,
\]
since the last sum is at most the product of the numbers $(1-p^{-1/2})^{-1}\le2$ over the primes $p$ that divide
$m$. Altogether
\[
\sum_g|S_g|\le C_3\,(2H)^i\Bigl(m+\frac{P}{q_i^{1/2}}+q_i^{1/2}L\Bigr),
\]
with a number $C_3$ that depends on $k$ and $t$ only. We insert this in the bound for $|S|^{2^i}$ and take the root
of order $2^i$.
\end{proof}

For a prime $m$, $q=m^j$ and $i=j-2$ one has $q_i=m^2$, and the lemma is Lemma~\ref{lem:Jweyl}, up to the
constant. In general the modulus $q_i$ that remains after $i$ steps depends on the exponents of the primes in $q$,
and the number of the steps has to be chosen accordingly; this is done in the next proof.

\begin{lemma}\label{lem:Mfibre}
Let $m$ be as above, let $P$ be a real number with $P^{1/2}\le m\le P$, and let $\nu$ be an integer with
$2\le\nu\le\frac12k$. Let $a:\mathbb{N}\to\mathbb{C}$ satisfy $|a(y)|\le1$ for all $y$ and $a(y)=0$ unless $y\le P$
and $(y,m)=1$, and put $F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $0<\varepsilon\le1$, let $\alpha_0\in\mathbb{R}$,
and let $T>0$ satisfy
\begin{equation}\label{eq:Mhyp}
\Bigl(\frac TP\Bigr)^{2^{\nu-1}}\ge P^{\varepsilon}\,\frac mP .
\end{equation}
If $P$ is sufficiently large in terms of $k$, $t$ and $\varepsilon$, then there are at most $C_4P^2/T^2$ residues
$\tau$ modulo $m^\nu$ with $|F(\alpha_0+\tau/m^\nu)|\ge T$, where $C_4:=4\,(k+2)^tk^t$.
\end{lemma}
\begin{proof}
We may suppose that $T\le P$, and we write $T=P^{1-\theta}$ with $\theta\ge0$. By \eqref{eq:Mhyp},
$m\le P^{1-2^{\nu-1}\theta-\varepsilon}$; as $m\ge P^{1/2}$, this gives
\begin{equation}\label{eq:Mtheta}
2^{\nu-1}\theta\le\tfrac12-\varepsilon .
\end{equation}
Let $\mathcal{T}$ be a set of residues $\tau$ with $|F(\alpha_\tau)|\ge T$, where
$\alpha_\tau:=\alpha_0+\tau/m^\nu$, let $R$ be the number of its elements, and put
$c_\tau:=\overline{F(\alpha_\tau)}$. Let $\mathcal{N}$ be the set of the natural numbers $y\le P$ with $(y,m)=1$,
and for integers $b$ let $S(b)$ be the sum of $e(by^k/m^\nu)$ over $y\in\mathcal{N}$. As in the proof of
Lemma~\ref{lem:Gfibre}(ii), Cauchy's inequality gives
\begin{equation}\label{eq:Mdual}
\Bigl(\sum_{\tau\in\mathcal{T}}|F(\alpha_\tau)|^2\Bigr)^2\le P\sum_{\tau,\tau'\in\mathcal{T}}c_\tau
\overline{c_{\tau'}}\,S(\tau-\tau').
\end{equation}
For an integer $b$ let $q(b)$ be the denominator of the fraction $b/m^\nu$ in its lowest terms; it is a divisor of
$m^\nu$.

\emph{The pairs with $q(\tau-\tau')\le P$.} Let $q'$ be a divisor of $m^\nu$ with $q'\le P$, and let $\Sigma(q')$
be the sum of $c_\tau\overline{c_{\tau'}}S(\tau-\tau')$ over the pairs for which $q(\tau-\tau')$ divides $q'$, that
is, for which $\tau\equiv\tau'$ modulo $m^\nu/q'$. As in the proof of Lemma~\ref{lem:Gfibre}(ii),
\[
\Sigma(q')=\sum_{\rho}\ \sum_{y\in\mathcal{N}}\Bigl|\sum_{\substack{\tau\in\mathcal{T}\\ \tau\equiv\rho}}c_\tau\,
e\Bigl(\frac{\tau y^k}{m^\nu}\Bigr)\Bigr|^2 ,
\]
where $\rho$ runs over the residues modulo $m^\nu/q'$. For $\tau=\rho+(m^\nu/q')j$ the number
$e(\tau y^k/m^\nu)$ is the product of $e(\rho y^k/m^\nu)$ and $e(jy^k/q')$, so that the inner square depends on
$y^k$ modulo $q'$ only. For a
prime power $p^\mu$ with $p>k$ and an integer $c$ the congruence $x^k\equiv c\pmod{p^\mu}$ has at most $k$ solutions
$x$ modulo $p^\mu$ with $p\nmid x$, because the group of the reduced residues is cyclic. So at most
$k^t(P/q'+1)\le2k^tP/q'$ elements $y$ of $\mathcal{N}$ have $y^k$ in a given class modulo $q'$, and by orthogonality
\[
0\le\Sigma(q')\le2k^tP\sum_{\tau\in\mathcal{T}}|c_\tau|^2 .
\]
For a divisor $q_0$ of $m^\nu$ the sum of $\mu(q_0/q')$ over the $q'$ with $q(b)\mid q'\mid q_0$ is $1$ if
$q(b)=q_0$, and $0$ otherwise. Hence the sum of $c_\tau\overline{c_{\tau'}}S(\tau-\tau')$ over the pairs with
$q(\tau-\tau')\le P$ is the sum of $\mu(q_0/q')\Sigma(q')$ over the pairs of divisors $q'\mid q_0$ of $m^\nu$ with
$q_0\le P$. There are at most $(2\nu+2)^t$ such pairs with $\mu(q_0/q')\ne0$. So the pairs $\tau,\tau'$ in question
contribute at most $(k+2)^t\,2k^tP\sum_\tau|c_\tau|^2$ to the right hand side of \eqref{eq:Mdual}, apart from the
factor $P$.

\emph{The pairs with $q(\tau-\tau')>P$.} Let $b$ be an integer with $q:=q(b)>P$; then $S(b)$ is the sum of
$e(b'y^k/q)$ over $y\in\mathcal{N}$, for an integer $b'$ prime to $q$. For $0\le i\le\nu-2$ let $q_i$ be the
quotient of $q$ by the highest common factor of $q$ and $m^i$. The number $q_{\nu-2}$ divides $m^2$, and
$m^2\le P^{2-2^\nu\theta-2\varepsilon}$. So there is a least integer $i$ with $0\le i\le\nu-2$ and
\[
q_i\le P^{2-2^{i+2}\theta-\varepsilon}.
\]
We claim that $q_i\ge P$. For $i=0$ this holds because $q_0=q$. Let $i\ge1$. Then
$q_{i-1}>P^{2-2^{i+1}\theta-\varepsilon}$, and $q_{i-1}/q_i$ divides $m$; so
\[
q_i\ge q_{i-1}/m>P^{2-2^{i+1}\theta-\varepsilon}\cdot P^{-1+2^{\nu-1}\theta+\varepsilon}\ge P ,
\]
since $i+1\le\nu-1$. We apply Lemma~\ref{lem:Mweyl} with this $i$; note that $i\le k-2$ and that $q$ divides
$m^k$. By \eqref{eq:Mtheta} we have $2^{i+1}\theta+\varepsilon\le\frac12$, so that
$q_i^{-1/2}\le P^{-1/2}\le P^{-2^{i+1}\theta-\varepsilon}$; moreover
$m/P\le P^{-2^{\nu-1}\theta-\varepsilon}\le P^{-2^{i+1}\theta-\varepsilon}$ and
$q_i^{1/2}L/P\le LP^{-2^{i+1}\theta-\varepsilon/2}$. Therefore
\[
|S(b)|\le C_1P\,\bigl(3LP^{-2^{i+1}\theta-\varepsilon/2}\bigr)^{2^{-i}}\le3C_1L\,P^{1-2\theta-\varepsilon2^{-\nu}}
\le\frac{T^2}{2P}
\]
for large $P$. So these pairs contribute at most $(T^2/(2P))\,R\sum_\tau|c_\tau|^2$.

\emph{Conclusion.} As $\sum_\tau|c_\tau|^2=\sum_\tau|F(\alpha_\tau)|^2\ge RT^2$, the inequality \eqref{eq:Mdual}
and the two bounds give $RT^2\le2(k+2)^tk^tP^2+\frac12RT^2$, and the lemma follows.
\end{proof}

\begin{lemma}\label{lem:Mexc}
Let $r_0$ be a natural number, let $E$ and $Q_*$ be real numbers with $k\le E$ and $1\le Q_*\le P$, where $P\ge3$,
and let $\mathcal{Q}$ be the set of the squarefree integers $q$ with $1<q\le Q_*$ that have at most $r_0$ prime
factors, all exceeding $E$. Let $a:\mathbb{N}\to\mathbb{C}$ satisfy $|a(y)|\le1$ for all $y$ and $a(y)=0$ for
$y>P$, and put $F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $\alpha\in\mathbb{R}$, and let $T>0$ satisfy
\[
T^2\ge2\,k^{2r_0}P\,\bigl(PE^{-1/2}+3Q_*L\bigr).
\]
Then there are at most $2P^2/T^2$ pairs $(q,c)$ with $q\in\mathcal{Q}$, $1\le c\le q$, $(c,q)=1$ and
$|F(\alpha+c/q)|\ge T$.
\end{lemma}
\begin{proof}
We argue as in the proof of Lemma~\ref{lem:Gexc}. Let $\mathcal{X}$ be a set of $R$ such pairs, and for
$\xi=(q,c)\in\mathcal{X}$ put $\beta_\xi:=\alpha+c/q$ and $c_\xi:=\overline{F(\beta_\xi)}$. Then the square of
$\sum_\xi|F(\beta_\xi)|^2$ is at most $P$ times the sum of $c_\xi\overline{c_{\xi'}}\,S(\beta_\xi-\beta_{\xi'})$
over $\xi,\xi'\in\mathcal{X}$, where $S(\gamma)$ is the sum of $e(\gamma y^k)$ over $y\le P$. The terms with
$\xi'=\xi$ contribute at most $P\sum_\xi|c_\xi|^2$. Let $\xi'\ne\xi$. Then $\beta_\xi-\beta_{\xi'}$ is a fraction
$b/q''$ in its lowest terms with $q''>1$, and $q''$ divides the least common multiple of two elements of
$\mathcal{Q}$; so $q''$ is squarefree, it has at most $2r_0$ prime factors, all exceeding $E$, and
$E<q''\le Q_*^2$. For every integer $r$ the sum of $e((bx^k+rx)/q'')$ over the residues $x$ modulo $q''$ is a
product of sums of the same kind to prime moduli $p>k$, in which the coefficient of $x^k$ is not divisible by $p$;
by Weil's bound it is at most $k^{2r_0}q''^{1/2}$ in modulus. Completing the sum as before, we find that
\[
|S(\beta_\xi-\beta_{\xi'})|\le k^{2r_0}\Bigl(\frac{P}{q''^{1/2}}+q''^{1/2}(1+\log q'')\Bigr)\le
k^{2r_0}\bigl(PE^{-1/2}+3Q_*L\bigr)=:S^* .
\]
Hence $RT^2\le P\,(P+RS^*)$, and $PS^*\le\frac12T^2$ by hypothesis; so $R\le2P^2/T^2$.
\end{proof}

\subsubsection{The mean value on a level set}\label{ss:Mmean}
In this subsection $t\ge2$ is an integer and $d$ is a real number with $\frac12\le d<1$; we put $e:=d/t$, and we
suppose that
\begin{equation}\label{eq:Mell}
(\ell+2)\,d+(\ell-1)\,e<k-2 .
\end{equation}
For $t=1$ this would be \eqref{eq:Jell}. As $\ell$ is the least integer with $2d<\ell(1-d)$, we have
$d\ge(\ell-1)/(\ell+1)$, and \eqref{eq:Mell} gives $\ell-2/(\ell+1)<k-2$; so $\ell\le k-2$, and
$\nu\le\frac12(\ell+1)\le\frac12(k-1)$.

\begin{proposition}\label{prop:Mlevel}
Let $k$, $t$, $d$, $e$, $\ell$, $\nu$ and $\sigma$ be as above, with \eqref{eq:Mell}, and let $\varepsilon>0$. Let
$P$ be sufficiently large in terms of $k$, $t$, $d$ and $\varepsilon$. Let $a:\mathbb{N}\to\mathbb{C}$ be a function
with $|a(y)|\le1$ for all $y$ and $a(y)=0$ for $y>P$, and put $F(\alpha):=\sum_ya(y)\,e(\alpha y^k)$. Let $T>0$,
and let $\mathfrak{B}$ be the set of the $\alpha\in\mathfrak{m}(P^{1+d+\varepsilon})$ with $|F(\alpha)|\ge T$.

\textup{(i)} Suppose that $T\ge P^{1-\min\{\sigma,e\}+\varepsilon}$. Then
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}\Bigl(\frac PT\Bigr)^{2}
+P^{(1-e)k(k+1)}\operatorname{meas}\mathfrak{B}.
\]

\textup{(ii)} Suppose that $T\ge P^{1-\min\{\sigma,e/4\}+\varepsilon}$. Then
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{k(k+1)}\,\mathrm{d}\alpha\ll P^{k(k+1)-k-1-d+\varepsilon}
+\Upsilon^{k(k+1)}\operatorname{meas}\mathfrak{B},\qquad\Upsilon:=P^{\max\{d,1-e\}+\varepsilon}\Bigl(\frac PT\Bigr)^2 .
\]

The implied constants depend only on $k$, $t$, $d$ and $\varepsilon$.
\end{proposition}

In comparison with Proposition~\ref{prop:Jlevel} the number $d$ is subject to \eqref{eq:Mell} in place of
\eqref{eq:Jell}; the terms that come from the integers which the argument discards contain $1-e$ in place of
$1-d$; and the second estimate requires $T\ge P^{1-e/4}$. No condition is imposed on the support of $a$: the
integers $y$ that are not prime to the modulus are removed from $F$ in the proof, which is possible when
$T\ge P^{1-e+\varepsilon}$. In \cite[Appendix~B.1]{Dav2026c} the conditions are of the same form.

\begin{proof}
We follow the proof of Proposition~\ref{prop:Glevel}, and we describe the changes. We may suppose that $T\le P$.
Let $\varepsilon_1$ be a positive number with $\varepsilon_1\le\frac12\varepsilon$ and
\begin{equation}\label{eq:Meps}
(\ell+2)\,d+(\ell-1)\,e<k-2-\varepsilon_1,\qquad2d+\varepsilon_1<\ell(1-d),\qquad d+\varepsilon_1<\nu(1-d),
\end{equation}
and let $A$ and $u$ be as there. For $1\le l\le t$ put $E_l:=4^lP^e$, and let $\mathcal{P}_l$ be the set of the
primes in $(E_l,2E_l]$; these intervals are pairwise disjoint. Put $M:=E_1\cdots E_t$, which is a constant multiple
of $P^d$, and let $\mathcal{M}$ be the set of the products $m=p_1\cdots p_t$ with $p_l\in\mathcal{P}_l$ for all $l$.
Each $m\in\mathcal{M}$ determines its factors $p_l$, and $M<m\le2^tM$; we write $m_l:=p_1\cdots p_l$ for
$0\le l\le t$. Let $Y:=P/M$, let $\mathcal{V}$ be the set of the integers $v$ with $|v|\le Y$, and put
$\xi_j:=P^{\varepsilon_1}Y^{-j}$,
\[
Q:=2^{t+2}k!\,MP^{1+\varepsilon_1},\qquad Z_1:=2^{t+2}k!\,P^{\varepsilon_1}M^{\ell+1}P^{1-k},
\]
and $Q_{1,l}:=2^tk!\,MP\,(2E_l)^\ell$ for $1\le l\le t$.
For large $P$ we have $E_1>k$, $\#\mathcal{P}_l\ge E_l/(2L)$ and $Q\le P^{1+d+\varepsilon}$, so that
$\mathfrak{B}\subseteq\mathfrak{m}(Q)$. The constants implied by $\ll$ depend on $k$, $t$, $d$ and $\varepsilon_1$.

\emph{Step~1: the moduli that are admitted for $\alpha$.} For real $\beta$ and $X\ge1$ let $\mathcal{Q}(\beta;X)$ be
the set of the pairs $(a',q)$ of coprime integers with $1\le q\le X$ and $|q\beta-a'|\le Z_1$; by the count in
Step~1 of the proof of Proposition~\ref{prop:Glevel} it has at most $2+\log_2X+16Z_1X$ elements. We say that
$m\in\mathcal{M}$ is \emph{admitted for $\alpha$} if, for each $l$ with $1\le l\le t$, the prime $p_l$ divides $q$
for no pair $(a',q)\in\mathcal{Q}(\alpha m_{l-1}^\ell;Q_{1,l})$, and we write $\mathcal{M}(\alpha)$ for the set of
these $m$. We claim that
\begin{equation}\label{eq:Madm}
\#\mathcal{M}(\alpha)\ge\tfrac12\,\#\mathcal{M}.
\end{equation}
Let $1\le l\le t$, and let $p_1,\dots,p_{l-1}$ be given. A natural number $q\le Q_{1,l}$ has $O(1)$ prime factors
in $\mathcal{P}_l$. So the number of the primes $p_l\in\mathcal{P}_l$ that divide $q$ for some pair in
$\mathcal{Q}(\alpha m_{l-1}^\ell;Q_{1,l})$ is
\[
\ll L+Z_1Q_{1,l}\ll L+P^{2-k+(\ell+2)d+\ell e+\varepsilon_1},
\]
and by \eqref{eq:Meps} the exponent of $P$ is smaller than $e$. For large $P$ this number is therefore at most
$\#\mathcal{P}_l/(4t)$. Choosing $p_1,\dots,p_t$ in turn, we find that the number of elements of
$\mathcal{M}(\alpha)$ is at least $(1-1/(4t))^t\,\#\mathcal{M}\ge\frac34\#\mathcal{M}$. For a given $m$ the set
of the real
$\alpha$ for which $m$ is not admitted is a locally finite union of closed intervals; so the sets
$\mathfrak{B}_m:=\{\alpha\in\mathfrak{B}:m\in\mathcal{M}(\alpha)\}$ are measurable.

\emph{Step~2: progressions.} Let $m\in\mathcal{M}$. The integers $x\le P$ that are not prime to $m$ number fewer
than $Y_1:=tP^{1-e}$. For the $r$ with $1\le r<m$ and $(r,m)=1$ the sums $\mathscr{F}_{m,r}$ are defined as before;
there are fewer than $2^tM$ of them, and for an integer $z$ with $1\le z\le P$ and $z\equiv r\pmod m$ the sum
$\mathscr{F}_{m,r}(\alpha)$ is the sum of $e(\alpha(z+mv)^k)$ over an interval of at most $Y+1$ integers $v$, which
is contained in $\mathcal{V}$. There are at least $2^{-t-1}Y$ such integers $z$ for each $r$. With these changes the
argument of Step~2 gives
\begin{equation}\label{eq:Mprog}
|\mathscr{F}(\alpha)|^{2u}\le2^{2u-1}Y_1^{2u}+\frac{C_5M^{2u-1}L^{2u-1}}{Y}\sum_{z}\int_0^1|g_{m,z}(\alpha;\gamma)|^{2u}
K^*(\gamma)\,\mathrm{d}\gamma,
\end{equation}
where $z$ runs over the integers with $1\le z\le P$ and $(z,m)=1$, and $C_5$ depends on $k$ and $t$ only. Sums over
$z$ have this meaning below.

\emph{Steps~3 and~4.} These steps do not use that $m$ is a prime. They give \eqref{eq:Gcount} with the present
sets $\mathcal{M}$ and $\mathfrak{B}_m$, with $c$ running over the integers with $0\le c<m^k$, and with the sum
$\mathcal{N}(\tau,\beta;\gamma)$ formed accordingly.

\emph{Step~5: the pair $(m,z)$ is unique.} Triples and near triples are defined as before, with the condition
$(z,m)=1$ in place of $m\nmid z$. Let $(m,c,z)$ and $(m',c',z')$ be near triples, and let $\alpha$, $\alpha'$, $h$
and the integers $\mathfrak{a}_j$, $\mathfrak{b}_j$ be as there. As $m'\le2^tM$, the right hand side of
\eqref{eq:Gb} is now $2^{t+2}k!\,P^{\varepsilon_1}MY^{-j}$, and
\[
|m\,\mathfrak{b}_j-z\,\mathfrak{b}_{j+1}|\le2^{2t+3}k!\,P^{\varepsilon_1}M^2Y^{-j}\qquad(1\le j\le k-2).
\]
For $j\ge\ell$ the right hand side is $\ll P^{\varepsilon_1+2d-\ell(1-d)}$, which is smaller than $1$ for large
$P$, by \eqref{eq:Meps}. So $m\,\mathfrak{b}_j=z\,\mathfrak{b}_{j+1}$ for $\ell\le j\le k-2$. As $m$ is prime to
$z$ and $\ell\le k-2$, this implies that $\mathfrak{b}_{k-1}=m^{k-1-\ell}B$ with an integer $B$, and on dividing
\eqref{eq:Gb}, for $j=k-1$, by $m^{k-1-\ell}>M^{k-1-\ell}$ we obtain $|k!\,h\,\alpha m^\ell-B|\le Z_1$.

Suppose that $h\ne0$. We show, for $l=t,t-1,\dots,0$ in turn, that there is an integer $B_l$ with
\[
\bigl|k!\,h\,\alpha m_l^\ell-B_l\bigr|\le Z_1\,(m_l/m)^\ell .
\]
For $l=t$ we take $B_t:=B$. Let $1\le l\le t$, and let $B_l$ be such an integer. Put $\beta:=\alpha m_{l-1}^\ell$
and $q_1:=k!\,|h|\,p_l^\ell$. Then $|q_1\beta\mp B_l|\le Z_1$, the sign being that of $h$, and $q_1\le Q_{1,l}$,
because $|h|\le\max\{m'z,mz'\}\le2^tMP$. Let $a_0/q_0$ be the fraction $\pm B_l/q_1$ in its lowest terms; then
$(a_0,q_0)\in\mathcal{Q}(\beta;Q_{1,l})$. Now $m$ is admitted for $\alpha$, because $\alpha\in\mathfrak{B}_m$; so
$p_l\nmid q_0$. As $p_l^\ell$ divides $q_1$, it divides $q_1/q_0$, which is the highest common factor of $q_1$ and
$B_l$. Hence $B_l=p_l^\ell B_{l-1}$ with an integer $B_{l-1}$, and division by $p_l^\ell$ gives the assertion for
$l-1$. For $l=0$ it reads
\[
\bigl|k!\,|h|\,\alpha\mp B_0\bigr|\le Z_1m^{-\ell}\le2^{t+2}k!\,P^{\varepsilon_1}MP^{1-k}=QP^{-k},\qquad
k!\,|h|\le2^tk!\,MP\le Q,
\]
so that $\alpha\in\mathfrak{M}(Q;P)$. This is impossible, because $\alpha\in\mathfrak{B}\subseteq\mathfrak{m}(Q)$.
Hence $h=0$, that is, $m'z=mz'$. As $m$ is prime to $z$, it divides $m'$; both numbers are products of $t$ primes,
one from each of the sets $\mathcal{P}_l$, and therefore $m'=m$ and $z'=z$.

\emph{Step~6: the fibre.} Let $(m,c,z)$ and $(m,c',z)$ be near triples. The induction of Step~6 shows that
$c\equiv c'\pmod{m^{k-\nu}}$: if $1\le i\le k-\nu$ and $m^{i-1}$ divides $c-c'$, then for $j=k-i$ the number
$\binom kj(c-c')z^{k-j}/m^{k-j}$ is a rational number whose denominator divides $m$, its distance to the nearest
integer is at most $2\xi_j\le2P^{\varepsilon_1}Y^{-\nu}$, and this is smaller than $1/(2^tM)\le1/m$ for large $P$, by
\eqref{eq:Meps}; so it is an integer, and $m^i$ divides $c-c'$, because the prime factors of $m$ exceed $k$ and do
not divide $z$. Hence the near triples are the triples $(m,c_0+\tau m^{k-\nu},z)$ for a fixed $c_0$ and certain
integers $\tau$ that are distinct modulo $m^\nu$, and $|F(\alpha_{m,c_0}+\tau/m^\nu)|\ge T$ for each of them.

Let $F_m(\alpha)$ be the sum of $a(y)e(\alpha y^k)$ over the integers $y$ that are prime to $m$. Then
$|F-F_m|\le Y_1\le\frac12T$ for large $P$, because $T\ge P^{1-e+\varepsilon}$; so
$|F_m(\alpha_{m,c_0}+\tau/m^\nu)|\ge\frac12T$. We apply Lemma~\ref{lem:Mfibre} to $F_m$, with $\frac12T$ in place
of $T$ and $\alpha_0=\alpha_{m,c_0}$. Its hypotheses hold for large $P$: the prime factors of $m$ exceed $k$; one
has $P^{1/2}\le M<m\le2^tM\le P$; $2\le\nu\le\frac12k$; and
\[
\Bigl(\frac{T}{2P}\Bigr)^{2^{\nu-1}}\ge2^{-2^{\nu-1}}P^{-(1-d)+2^{\nu-1}\varepsilon}\ge P^{\varepsilon}\,\frac{2^tM}{P},
\]
because $T\ge P^{1-\sigma+\varepsilon}$ and $\nu\ge2$. So there are at most $4C_4P^2/T^2$ near triples.

\emph{Step~7: conclusion.} There are at most $M\,(2^tM)^kP\le P^{k+2}$ triples in all. As in Step~7 it follows that
$\mathcal{N}(\tau,\beta;\gamma)\ll Y^{k(k-1)/2}(P/T)^2$. We average \eqref{eq:Mprog} over $m\in\mathcal{M}(\alpha)$,
use \eqref{eq:Madm}, and integrate over $\mathfrak{B}$. Here $\#\mathcal{M}\ge M/(2L)^t$, and the computation at the
end of that proof gives
\[
\int_{\mathfrak{B}}|\mathscr{F}(\alpha)|^{2u}\,\mathrm{d}\alpha\ll Y_1^{2u}\operatorname{meas}\mathfrak{B}
+M^{k^2-2}\,Y^{k^2-1+\varepsilon_1}L^{2u+t}\Bigl(\frac PT\Bigr)^2 .
\]
The last term is $\ll P^{k^2-1-d+\varepsilon}(P/T)^2$, because $M^{k^2-2}Y^{k^2-1}=P^{k^2-1}/M$ and $M\ge P^d$; and
$Y_1^{2u}=t^{2u}P^{(1-e)k(k+1)}$. This proves~(i).

\emph{Part~\textup{(ii)}.} The three changes of the proof of Proposition~\ref{prop:Glevel}(ii) are adapted as
follows.

\emph{The moduli.} Let $\mathcal{Q}$ be the set of the divisors $q>1$ of the elements of $\mathcal{M}$; these are
squarefree numbers $q\le2^tM$ with at most $t$ prime factors, all exceeding $P^e$. For real $\alpha$ let
$\mathcal{M}^\sharp(\alpha)$ be the set of the $m\in\mathcal{M}(\alpha)$ such that $|F(\alpha+c/q)|<T$ for all
divisors $q>1$ of $m$ and all integers $c$ prime to $q$. Lemma~\ref{lem:Mexc} applies with $r_0=t$, $E=P^e$ and
$Q_*=2^tM$: for large $P$ its hypothesis holds, because $T^2\ge P^{2-e/2+2\varepsilon}$ and
$T^2\ge P^{2-2\sigma+2\varepsilon}\ge P^{1+d+2\varepsilon}$. So there are at most $2P^2/T^2\le2P^{e/2-2\varepsilon}$
pairs $(q,c)$ with $q\in\mathcal{Q}$, $1\le c\le q$, $(c,q)=1$ and $|F(\alpha+c/q)|\ge T$. Each of them excludes the
elements of $\mathcal{M}$ that are divisible by $q$, and these number at most $2LP^{-e}\,\#\mathcal{M}$. With
\eqref{eq:Madm}, in the form $\#\mathcal{M}(\alpha)\ge\frac34\#\mathcal{M}$, this gives
$\#\mathcal{M}^\sharp(\alpha)\ge\frac12\#\mathcal{M}$ for large $P$. Let $\mathfrak{B}_m^\sharp$ be the set of the
$\alpha\in\mathfrak{B}$ with $m\in\mathcal{M}^\sharp(\alpha)$.

\emph{The residue classes.} For $m\in\mathcal{M}$ and real $\alpha$ let $\mathcal{T}_m(\alpha)$ be the set of the
residues $\tau$ modulo $m^\nu$ with $m^{\nu-1}\nmid\tau$ and $|F(\alpha+\tau/m^\nu)|\ge T$. By
Lemma~\ref{lem:Mfibre}, applied to $F_m$ and $\frac12T$ as in Step~6, it has at most $4C_4P^2/T^2$ elements. Let
$\tau$ be one of them, and write $\tau/m^\nu=\tau'/q$ in lowest terms. Then $q$ is a product of powers
$p_l^{j_l}$ with $0\le j_l\le\nu$, and the largest exponent, $J$ say, is at least $2$, because
$m^{\nu-1}\nmid\tau$. Let $q_J$ be the product of the primes $p_l$ with $j_l=J$; then $m^{J-1}/q=n_1/q_J$, where
$n_1$ is a natural number prime to $q_J$. Let $\mathcal{Z}_m(\alpha)$ be the set of the residues $z$ modulo $m$,
with $(z,m)=1$, for which
\begin{equation}\label{eq:Mbadz}
\Bigl\|\binom{k}{J-1}\frac{\tau'n_1\,z^{k-J+1}}{q_J}\Bigr\|\le2\xi_{J-1}\qquad\text{for some }\tau\in\mathcal{T}_m(\alpha),
\end{equation}
where $J$, $q_J$, $n_1$ and $\tau'$ belong to $\tau$. For a given $\tau$ the numerator in \eqref{eq:Mbadz} is
congruent modulo $q_J$ to one of at most $4\xi_{J-1}q_J+1$ integers, and for each of these the congruence has at
most $k^t$ solutions $z$ modulo $q_J$, because $q_J$ is squarefree and prime to
$\binom{k}{J-1}\tau'n_1$, and $1\le k-J+1\le k-1$. As $\xi_{J-1}\le P^{\varepsilon_1}/Y$ and
$P^e\le q_J\le2^tM$, the natural numbers $x\le P$ whose class modulo $q_J$ is one of these solutions number at most
\[
k^t\,(4\xi_{J-1}q_J+1)\Bigl(\frac P{q_J}+1\Bigr)\le k^t\bigl(5P^{\varepsilon_1}M+2P^{1-e}\bigr)
\]
for large $P$. Hence the natural numbers $x\le P$ that are not prime to $m$ or lie in a class of
$\mathcal{Z}_m(\alpha)$ number at most
\[
\Upsilon_1:=tP^{1-e}+4C_4k^t\Bigl(\frac PT\Bigr)^2\bigl(5P^{\varepsilon_1}M+2P^{1-e}\bigr),
\]
and $\Upsilon_1\le\Upsilon$ for large $P$. In Step~2 we treat all of them as the integers that are not prime to $m$
were treated there. Then \eqref{eq:Mprog} holds with $\Upsilon_1$ in place of $Y_1$ and with the sum restricted to
the integers $z$ whose class modulo $m$ is not in $\mathcal{Z}_m(\alpha)$; the triples of Steps~5 to~7 are now the
triples $(m,c,z)$ with $\alpha_{m,c}\in\mathfrak{B}_m^\sharp$ in which $z$ is such an integer for
$\alpha=\alpha_{m,c}$. The sets that occur are measurable, as in the proof of Proposition~\ref{prop:Glevel}(ii).

\emph{The fibre.} Let $(m,c,z)$ and $(m',c',z')$ be near triples. By Step~5 and the first assertion of Step~6 we
have $m'=m$, $z'=z$ and $c'=c+\tau m^{k-\nu}$ with an integer $\tau$. Suppose that $c'\ne c$, and put
$\alpha:=\alpha_{m,c}$. Then $\tau\not\equiv0\pmod{m^\nu}$ and $|F(\alpha+\tau/m^\nu)|\ge T$. If $m^{\nu-1}$
divides $\tau$, the point $\alpha+\tau/m^\nu$ is $\alpha+c_1/q$ with a divisor $q>1$ of $m$ and an integer $c_1$
prime to $q$; this is impossible, because $m\in\mathcal{M}^\sharp(\alpha)$. So the class of $\tau$ belongs to
$\mathcal{T}_m(\alpha)$. With $J$, $q_J$, $n_1$ and $\tau'$ as above and $j:=J-1$, so that $1\le j\le k-1$, we have
\[
\psi_j(\alpha_{m,c'};m,z,\gamma)-\psi_j(\alpha_{m,c};m,z,\gamma)=\binom kj\frac{\tau\,m^jz^{k-j}}{m^\nu}
=\binom{k}{J-1}\frac{\tau'n_1\,z^{k-J+1}}{q_J},
\]
and both triples are near; so \eqref{eq:Mbadz} holds, and the class of $z$ belongs to $\mathcal{Z}_m(\alpha)$,
which is excluded. Hence $c'=c$: there is at most one near triple. The proof is completed as that of
Proposition~\ref{prop:Glevel}(ii), with the average over $m\in\mathcal{M}^\sharp(\alpha)$.
\end{proof}

For a prime modulus the same device removes the hypothesis on the support of $a$.

\begin{lemma}\label{lem:Mnocop}
Proposition~\textup{\ref{prop:Jlevel}} remains true when the hypothesis that $a(y)=0$ for the $y$ that are divisible
by a prime $m$ with $P^d<m\le2P^d$ is omitted.
\end{lemma}
\begin{proof}
In the proofs of Propositions~\ref{prop:Glevel} and~\ref{prop:Jlevel} this hypothesis is used at two places only:
where Lemma~\ref{lem:Gfibre}(ii) or Lemma~\ref{lem:Jfibre} is applied to $F$ for a prime $m\in\mathcal{M}$ and a
point $\alpha_0$, in Step~6 and in the bound for the number of elements of $\mathcal{T}_m(\alpha)$. Let $F_m$ be
the sum of $a(y)e(\alpha y^k)$ over the $y$ with $m\nmid y$. Then $|F-F_m|\le P/m+1\le\frac12T$ for large $P$,
because $T\ge P^{1-\sigma+\varepsilon}$ and $\sigma\le\frac12(1-d)<d$. So $|F_m|\ge\frac12T$ at each point at
which $|F|\ge T$, and the two lemmas are applied to $F_m$ with $\frac12T$ in place of $T$. Their hypotheses on
$T$ hold for $\frac12T$ when $P$ is large, by the inequalities that are displayed in those proofs. The bounds
$4kP^2/T^2$ are replaced by $16kP^2/T^2$; this changes the constants only, and in part~(ii) the number
$\Upsilon_1$ is still at most $\Upsilon$ for large $P$.
\end{proof}

\begin{corollary}\label{cor:Mself}
Let $t\ge1$ be an integer and $\frac12\le d<1$, let $e:=d/t$, and suppose that \eqref{eq:Mell} holds; for $t=1$
this is \eqref{eq:Jell}. Put $\varrho':=\min\{\sigma,\frac13(1-d)\}$ if $t=1$, and
$\varrho':=\min\{\sigma,\frac13(1-d),\frac14e\}$ if $t\ge2$. Let $\varepsilon>0$, and let $P$ be sufficiently large.
Then, for every real $x$ with $0\le x\le\varrho'-\varepsilon$,
\[
\operatorname{meas}\bigl\{\alpha\in\mathfrak{m}(P^{1+d+\varepsilon}):\ |\mathscr{F}(\alpha)|\ge P^{1-x}\bigr\}\ll
P^{-k-1-d+k(k+1)x+\varepsilon}.
\]
\end{corollary}
\begin{proof}
Let $a$ be the indicator function of the natural numbers up to $P$, so that $F=\mathscr{F}$, and let
$T:=P^{1-x}$; then the set in question is the set $\mathfrak{B}$. We apply part~(ii) of
Proposition~\ref{prop:Jlevel}, in the form of Lemma~\ref{lem:Mnocop}, when $t=1$, and part~(ii) of
Proposition~\ref{prop:Mlevel} when $t\ge2$; the conditions on $T$ hold, because $x\le\sigma-\varepsilon$, and
$x\le\frac14e-\varepsilon$ when $t\ge2$. In both cases $\Upsilon=P^{1-e'+\varepsilon+2x}$ with
$e':=\min\{e,1-d\}$; recall that $e=d\ge1-d$ when $t=1$. As $|\mathscr{F}|\ge T$ on $\mathfrak{B}$, we obtain
\[
T^{w}\operatorname{meas}\mathfrak{B}\le C\,P^{w-k-1-d+\varepsilon}+C\,\Upsilon^{w}\operatorname{meas}\mathfrak{B},
\]
with $w=k(k+1)$ and a constant $C$. Here $\Upsilon/T=P^{3x-e'+\varepsilon}\le P^{-2\varepsilon}$, because
$3\varrho'\le e'$. So $C\Upsilon^w\le\frac12T^w$ for large $P$, and the assertion follows.
\end{proof}

For comparison, Lemma~\ref{lem:Cminor} gives the bound $P^{-k-1+k(k+1)x+\varepsilon}$ for the measure of the set of
the $\alpha\in\mathfrak{m}(P)$ with $|\mathscr{F}(\alpha)|\ge P^{1-x}$.

\subsubsection{The cells}\label{ss:Mcells}
We return to the situation of \S\S\ref{ss:Lkinds} and~\ref{ss:Lminor}: there are $m$ kinds of marked numbers, with
the exponents $\vartheta_{i,j}$, the sums $F_i$ and the envelopes $B_i$ and $B_{i,(j)}$ of \S\ref{ss:Lkinds}, which
are formed with one of the two base functions. The estimates of this section enter through two data.

\emph{Lists.} A \emph{list} is a finite nonempty set $\mathcal{D}$ of pairs $(d,t)$, where $t$ is a natural number
and $d$ a real number with $\frac12\le d<1$ for which \eqref{eq:Mell} holds with $e=d/t$. For such a pair we put
$e':=\min\{e,1-d\}$,
\[
\sigma^\flat:=\min\{\sigma,e\},\qquad\sigma^\natural:=\begin{cases}\sigma&(t=1),\\ \min\{\sigma,\tfrac14e\}&(t\ge2),
\end{cases}\qquad\varrho^*:=\min\bigl\{\sigma^\natural,\ \tfrac13(1-d),\ \varrho_d\bigr\},
\]
where $\sigma$ and $\varrho_d$ are the numbers that belong to $d$. For $t=1$ one has $\sigma^\flat=\sigma$ and
$e'=1-d$.

\emph{Admissible envelopes.} Let $1\le i\le m$. A nondecreasing function $B^*:[0,\infty)\to[0,\infty)$ is called
\emph{admissible for the kind $i$} if the assertion of Lemma~\ref{lem:Lenv}(i) holds with $B^*$ in place of $B_i$:
for every $\varepsilon'>0$, and under the conditions on the parameters that are stated in that lemma, the set of
the $\alpha\in\mathbb{T}$ with $|F_i(\alpha)|\ge P^{1-y}$ has measure at most
$P^{-k+B^*(y+\varepsilon')+\varepsilon'}$, for every $y\ge0$. By that lemma $B_i$ is admissible, and the minimum of
two admissible functions is admissible.

Let a list $\mathcal{D}$ be given, and for each $i$ a function $B_i^*$ that is admissible for the kind $i$. For
$x\ge0$ and $y=(y_1,\dots,y_m)$ with $y_i\ge0$ let $\mathfrak{b}^*(x;y)$ be the least of the following numbers:
\begin{enumerate}
\item[\textup{(c1)}] the numbers $k$ and $wx-1$, and the numbers $B_i^*(y_i)$ for $1\le i\le m$;
\item[\textup{(c2)}] the numbers $B^\sharp_{i,(j)}(y_i)+\mathfrak{c}(x;1,\vartheta_{i,j})$ for those pairs $(i,j)$
for which $x\le\vartheta_{i,j}$;
\item[\textup{(c3)}] for each $(d,t)\in\mathcal{D}$ with $x\le\varrho_d-\delta_1$: for each $i$ with
$y_i\le\sigma^\flat-\delta_1$ the number
\[
\max\bigl\{wx-1-d+2y_i,\ B_i^*(y_i)-w\,(e-x)\bigr\},
\]
and for each $i$ with $y_i\le\sigma^\natural-\delta_1$ the number
\[
\max\bigl\{wx-1-d,\ B_i^*(y_i)-w\,(e'-2y_i-x)\bigr\};
\]
\item[\textup{(c4)}] for each $(d,t)\in\mathcal{D}$ with $x\le\varrho^*-\delta_1$ the number $wx-1-d$.
\end{enumerate}
When $\mathcal{D}$ consists of one pair $(d,1)$ and $B_i^*=B_i$ for all $i$, the numbers in
\textup{(c1)--(c3)} are those in \textup{(b1)--(b3)} of \S\ref{ss:Lminor}; the number in \textup{(c4)} is new, and
the condition $\vartheta_{i,j}<d$ of that section is not imposed.

\begin{proposition}\label{prop:Mminor}
Let $k$, the kinds, $\delta_1$, a list $\mathcal{D}$ and admissible functions $B_i^*$ be given, and let
$\mathfrak{b}^*$ be formed with them. Let $a$ and $n_1,\dots,n_m$ be natural numbers,
put $n:=n_1+\dots+n_m$ and $s:=a+n$, and let $\kappa_0$ and $\delta$ be real numbers with $0<\kappa_0\le1$ and
$0<\delta\le1$. Suppose that $\eta$ is sufficiently small, and in case~\textup{(P)} that $\gamma$ and
$\varepsilon$ satisfy \eqref{eq:Aparams} and are sufficiently small. Write $\Pi(\alpha)$ for the product
$|\mathscr{F}(\alpha)|^a|F_1(\alpha)|^{n_1}\cdots|F_m(\alpha)|^{n_m}$.

\textup{(i)} Suppose that
\begin{enumerate}
\item[\textup{(M1)}] $a\,x+n_1y_1+\dots+n_my_m-\mathfrak{b}^*(x;y)\ge\delta$ for all $x\ge0$ and all
$y_1,\dots,y_m\ge0$;
\item[\textup{(M2)}] $a\kappa/k+n_1y_1+\dots+n_my_m-\min\{B_1^*(y_1),\dots,B_m^*(y_m),2\kappa\}\ge\delta$ for all
$y_1,\dots,y_m\ge0$ and all $\kappa$ with $\kappa_0\le\kappa\le1$.
\end{enumerate}
Then the integral of $\Pi$ over $\mathfrak{m}(P^{\kappa_0})$ is $\ll P^{s-k-\delta/2}$.

\textup{(ii)} Let $D\ge0$ be a real number, suppose that $s>2k$, and suppose that
\begin{enumerate}
\item[\textup{(M3)}] $a\,x+n_1y_1+\dots+n_my_m-\mathfrak{b}^*(x;y)\ge\delta-D$ for all $x\ge0$ and all
$y_1,\dots,y_m\ge0$ with $n\,x\le n_1y_1+\dots+n_my_m$.
\end{enumerate}
Let $A>0$, let $c$ be a real number with $c\ge L^{-A}$, and let $\mathfrak{W}$ be the set of the
$\alpha\in\mathbb{T}$ with $|\mathscr{F}(\alpha)|^n\ge c^n|F_1(\alpha)|^{n_1}\cdots|F_m(\alpha)|^{n_m}$. Then the
integral of $\Pi$ over $\mathfrak{W}\cap\mathfrak{m}(P^{\kappa_0})$ is $\ll P^{s-k+D-\delta'}$, where
$\delta':=\min\{\frac12\delta,\ \frac12\kappa_0(s/k-2)\}$; the implied constant depends on $A$, but not on $c$.
\end{proposition}
\begin{proof}
\emph{The cells.} Let $\varepsilon_8$, the numbers $x_g$ and $y_h$ and the sets $\mathfrak{U}_{g,h}$ be as in the
proof of Proposition~\ref{prop:Lminor}, and let $x':=x_g+2\varepsilon_8$ and $y':=(y_{h_1}+3\varepsilon_8,\dots,
y_{h_m}+3\varepsilon_8)$. We claim that
\begin{equation}\label{eq:Mcell}
\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll P^{-k+\mathfrak{b}^*(x';y')+(w+5)\varepsilon_8}.
\end{equation}
For the numbers in \textup{(c1)} and \textup{(c2)} this is shown as there, with the admissible functions $B_i^*$ in
place of $B_i$ in the first of them. Let $(d,t)\in\mathcal{D}$ and $x'\le\varrho_d-\delta_1$. As in the proof of
Proposition~\ref{prop:Kminor}, the set $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ is then contained in
$\mathfrak{m}(P^{1+d+\varepsilon_8})$. Let $y_i'\le\sigma^\flat-\delta_1$, and put $T:=\frac12P^{1-y_{h_i}}$. Then
$T\ge P^{1-\sigma^\flat+\varepsilon_8}$, and part~(i) of Proposition~\ref{prop:Jlevel}, in the form of
Lemma~\ref{lem:Mnocop}, or of Proposition~\ref{prop:Mlevel} applies to $F_i$, according as $t=1$ or $t\ge2$, with
$\varepsilon_8$ in place of $\varepsilon$. The set $\mathfrak{B}$ contains $\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$
and has measure at most $P^{-k+B_i^*(y_{h_i}+2\varepsilon_8)+\varepsilon_8}$, and $P/T\le P^{y_{h_i}+\varepsilon_8}$.
As $|\mathscr{F}|>\frac12P^{1-x_g}$ on $\mathfrak{U}_{g,h}$, this gives
\[
P^{w(1-x_g)}\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll
P^{w-k-1-d+2y_{h_i}+3\varepsilon_8}+P^{(1-e)w-k+B_i^*(y_{h_i}+2\varepsilon_8)+\varepsilon_8}.
\]
If $y_i'\le\sigma^\natural-\delta_1$, part~(ii) of the same proposition applies, with
$\Upsilon\le P^{1-e'+2y_{h_i}+3\varepsilon_8}$, and gives
\[
P^{w(1-x_g)}\operatorname{meas}\bigl(\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)\bigr)\ll
P^{w-k-1-d+\varepsilon_8}+P^{(1-e'+2y_{h_i}+3\varepsilon_8)w-k+B_i^*(y_{h_i}+2\varepsilon_8)+\varepsilon_8}.
\]
The exponents of the measure that result are at most the two numbers of \textup{(c3)} at the point $(x';y')$, up to
$(w+1)\varepsilon_8$. Finally let $x'\le\varrho^*-\delta_1$. Then $x_g+\varepsilon_8\le\varrho'-\varepsilon_8$, in
the notation of Corollary~\ref{cor:Mself}, and $|\mathscr{F}|\ge P^{1-x_g-\varepsilon_8}$ on $\mathfrak{U}_{g,h}$
for large $P$. So that corollary, with $\varepsilon_8$ in place of $\varepsilon$, bounds the measure of
$\mathfrak{U}_{g,h}\cap\mathfrak{m}(P)$ by a constant multiple of $P^{-k-1-d+w(x_g+\varepsilon_8)+\varepsilon_8}$,
and the exponent is at most $-k+(wx'-1-d)+\varepsilon_8$. This proves \eqref{eq:Mcell}.

\emph{Part~\textup{(i)}.} The proof of Proposition~\ref{prop:Lminor} applies, with \eqref{eq:Mcell} and
\textup{(M1)} for the arcs of height greater than $P$, and with \textup{(M2)} and the admissible functions $B_i^*$
for the arcs of height between $P^{\kappa_0}$ and $P$.

\emph{Part~\textup{(ii)}.} As before, $\Pi\le P^{s-k-1}$ on the set where
$|\mathscr{F}|\le P^{1-(k+1)/a}$ and on each of the sets where $|F_i|\le P^{1-(k+1)/n_i}$. Let $\mathfrak{U}_{g,h}$ meet $\mathfrak{W}$, in a point
$\alpha$ say. Then
\[
P^{n(1-x_g)}\ge|\mathscr{F}(\alpha)|^n\ge c^n\prod_i|F_i(\alpha)|^{n_i}\ge(c/2)^nP^{\sum_in_i(1-y_{h_i})},
\]
and as $c\ge L^{-A}$, this gives $n\,x_g\le\sum_in_iy_{h_i}+n\varepsilon_8$ for large $P$. Hence
$n\,x'\le\sum_in_iy_i'$, so that \textup{(M3)} applies at the point $(x';y')$. On $\mathfrak{U}_{g,h}$ one has
$\Pi\le P^{a(1-x_g)+\sum_in_i(1-y_{h_i})}$, and with \eqref{eq:Mcell} it follows that
\[
\int_{\mathfrak{U}_{g,h}\cap\mathfrak{W}\cap\mathfrak{m}(P)}\Pi(\alpha)\,\mathrm{d}\alpha\ll
P^{s-k-\delta+D+(w+2a+3n+5)\varepsilon_8}\le P^{s-k+D-3\delta/4}.
\]
There are $O(L^{m+1})$ sets $\mathfrak{U}_{g,h}$ to consider.

Now let $P^{\kappa_0}\le Q\le P$. For $\alpha\in\mathfrak{N}(Q;P)$ we have $\mathscr{F}(\alpha)\ll PQ^{-1/k}$, as
in the proof of Proposition~\ref{prop:Kminor}, and on $\mathfrak{W}$ the product of the numbers
$|F_i|^{n_i}$ is at most $c^{-n}|\mathscr{F}|^n$. So $\Pi\ll L^{An}P^sQ^{-s/k}$ on
$\mathfrak{W}\cap\mathfrak{N}(Q;P)$. The measure of $\mathfrak{N}(Q;P)$ is at most $2Q^2P^{-k}$, by \textup{(A1)},
and $Q^{2-s/k}\le P^{-\kappa_0(s/k-2)}$, because $s>2k$. The set
$\mathfrak{M}(P;P)\setminus\mathfrak{M}(P^{\kappa_0};P)$ is contained in the union of $O(L)$ sets
$\mathfrak{N}(Q;P)$ of this kind, and $\mathfrak{m}(P^{\kappa_0})$ is the union of this set and of
$\mathfrak{m}(P)$. This gives~(ii).
\end{proof}

\subsubsection{Even moments of the marked sums, and the two theorems}\label{ss:Mmoments}
Let the kinds, a list $\mathcal{D}$ and admissible functions $B_i^*$ be given, and let $\mathfrak{b}^*$ be formed
with them. The numbers $\mathcal{D}_i$ are those of \S\ref{ss:Lmajor}, so that
$L^{-r_i}\ll\mathcal{D}_i\le1$ and $|F_i|\le\mathcal{D}_iP$, and we write $\mathcal{D}_{\min}$ for the least of them.

\begin{lemma}\label{lem:Mmoments}
Let $g_1,\dots,g_m$ be even natural numbers, and put $s:=g_1+\dots+g_m+2$. Let $D\ge0$, $\delta$ and $\kappa_0$ be
real numbers with $0<\delta\le1$, and suppose that
\[
s>2k,\qquad s-2>2\lfloor k/2\rfloor+4,\qquad(s-2)\,\vartheta_{i,j}\ge1\ \text{ for all $i$ and $j$},
\]
and that $0<\kappa_0\le\frac14$ and $\kappa_0<\frac12\rho^{(i)}_\emptyset$ for $1\le i\le m$.
Suppose that one of the following two statements is true.
\begin{enumerate}
\item[\textup{($\alpha$)}] For each $j$ with $1\le j\le m$ condition \textup{(M3)} of
Proposition~\textup{\ref{prop:Mminor}} holds with $a=1$, with the numbers $n_j=g_j+1$ and $n_i=g_i$ for $i\ne j$,
and with $\delta$ and $D$.
\item[\textup{($\beta$)}] Condition \textup{(M3)} holds with $a=2$, with the numbers $n_i=g_i$ for all $i$, and with
$\delta$ and $D$.
\end{enumerate}
If $\eta$ is sufficiently small, and in case~\textup{(P)} if $\gamma$ and $\varepsilon$ satisfy \eqref{eq:Aparams}
and are sufficiently small, then for large $P$ and $1\le j\le m$
\[
\int_{\mathbb{T}}|F_j(\alpha)|^2\prod_{i=1}^m|F_i(\alpha)|^{g_i}\,\mathrm{d}\alpha\le\mathcal{D}_{\min}^{-2}\,
\mathcal{D}_j^2\,\mathcal{D}_1^{g_1}\cdots\mathcal{D}_m^{g_m}\,\bigl(C_6P^{s-k}+P^{s-k+D-\delta'/2}\bigr),
\]
where $\delta'$ is the number of Proposition~\textup{\ref{prop:Mminor}(ii)} and $C_6$ does not depend on $P$.
\end{lemma}
\begin{proof}
Put $F_i^\circ:=F_i/\mathcal{D}_i$, so that $|F_i^\circ|\le P$, and let
\[
E(\alpha):=\prod_{i=1}^m|F_i^\circ(\alpha)|^{g_i},\qquad E_j:=|F_j^\circ|\,E,\qquad
A_j:=\int_{\mathbb{T}}|F_j^\circ(\alpha)|^2E(\alpha)\,\mathrm{d}\alpha\qquad(1\le j\le m),
\]
and let $A$ be the largest of the numbers $A_j$. The assertion is that
\[
A\le\mathcal{D}_{\min}^{-2}\bigl(C_6P^{s-k}+P^{s-k+D-\delta'/2}\bigr).
\]

\emph{Variables are set free.} The exponents $g_i$ are even. So the integral of
$|F_j|^2\prod_i|F_i|^{g_i}$ over $\mathbb{T}$ is the number of solutions of the equation
$u_1^k+\dots+u_{s/2}^k=v_1^k+\dots+v_{s/2}^k$ in which, for each $i$, $\frac12g_i$ of the variables $u$ and
$\frac12g_i$ of the variables $v$ are marked numbers of the kind $i$ up to $P$, and $u_1$ and $v_1$ are marked
numbers of the kind $j$ up to $P$. The marked numbers are natural numbers up to $P$, and each of them is counted
once in $F_j$. So the number of solutions does not decrease when $u_1$, or when each of $u_1$ and $v_1$, is allowed
to be any natural number up to $P$; it is then the integral of $\mathscr{F}\,\overline{F_j}\prod_i|F_i|^{g_i}$, or
of $|\mathscr{F}|^2\prod_i|F_i|^{g_i}$. Hence
\begin{equation}\label{eq:Mfree}
A_j\le\mathcal{D}_j^{-1}\int_{\mathbb{T}}|\mathscr{F}(\alpha)|\,E_j(\alpha)\,\mathrm{d}\alpha\qquad\text{and}\qquad
A_j\le\mathcal{D}_j^{-2}\int_{\mathbb{T}}|\mathscr{F}(\alpha)|^2E(\alpha)\,\mathrm{d}\alpha .
\end{equation}

\emph{The arcs of small height.} Let $u$ be $s-1$ or $s-2$, let $n_1,\dots,n_m$ be natural numbers with sum $u$,
and let $E'$ be the product of the numbers $|F_i^\circ|^{n_i}$. Let $4\le Q\le P^{\kappa_0}$, and let $\varrho_0$ be
as in Lemma~\ref{lem:Lprune} for this $u$; the hypotheses of that lemma hold for every kind. By H\"older's
inequality with the exponents $u/n_i$, as in the proof of Theorem~\ref{thm:Lmixed}, the integral of $E'$ over
$\mathfrak{N}(Q;P)$ is $\ll P^{u-k}Q^{-\varrho_0}$. The set $\mathfrak{M}(P^{\kappa_0};P)\setminus\mathfrak{M}(4;P)$
is contained in the union of the sets $\mathfrak{N}(2^{-l}P^{\kappa_0};P)$ with $l\ge0$ and $2^{-l}P^{\kappa_0}\ge4$,
and $\mathfrak{M}(4;P)$ has measure $O(P^{-k})$, by \textup{(A1)}. With the bounds $|\mathscr{F}|\le P$ and
$E'\le P^{u}$ it follows that
\begin{equation}\label{eq:Mlow}
\int_{\mathfrak{M}(P^{\kappa_0};P)}|\mathscr{F}(\alpha)|^{s-u}E'(\alpha)\,\mathrm{d}\alpha\le C_7P^{s-k},
\end{equation}
with a number $C_7$ that does not depend on $P$.

\emph{The case \textup{($\alpha$)}.} Let $1\le j\le m$ and $c_1:=\frac12\mathcal{D}_{\min}$, let $\mathfrak{S}_j$
be the set of the $\alpha\in\mathbb{T}$ with $|\mathscr{F}(\alpha)|^{s-1}<c_1^{s-1}E_j(\alpha)$, and let
$\mathfrak{W}_j$ be its complement. On the set $\mathfrak{S}_j$ the product $|\mathscr{F}|E_j$ is at most
$c_1E_j^{s/(s-1)}$, and
\[
E_j^{s/(s-1)}=E\cdot\prod_{i=1}^m|F_i^\circ|^{2\lambda_i},\qquad\lambda_i:=\frac{g_i+s\,[i=j]}{2(s-1)},
\]
where $[i=j]$ is $1$ if $i=j$ and $0$ otherwise. The numbers $\lambda_i$ are positive, and their sum is $1$. By the
inequality of the arithmetic and geometric means the last product is at most $\sum_i\lambda_i|F_i^\circ|^2$.
Therefore the integral of $|\mathscr{F}|E_j$ over $\mathfrak{S}_j$ is at most $c_1\sum_i\lambda_iA_i\le c_1A$. Put
$n_j:=g_j+1$ and $n_i:=g_i$ for $i\ne j$, so that $E_j=\prod_i|F_i^\circ|^{n_i}$. The set $\mathfrak{W}_j$ is the
set $\mathfrak{W}$ of Proposition~\ref{prop:Mminor}(ii) for these numbers, for $a=1$, and for the number $c$ with
$c^{s-1}=c_1^{s-1}\prod_i\mathcal{D}_i^{-n_i}$. Here $c\ge c_1\ge L^{-A'}$ for a suitable $A'$ and large $P$. So
that proposition, whose implied constant does not depend on $c$, shows that the integral of $|\mathscr{F}|E_j$ over
$\mathfrak{W}_j\cap\mathfrak{m}(P^{\kappa_0})$ is $\ll L^{A''}P^{s-k+D-\delta'}$, where the factor $L^{A''}$
accounts for the numbers $\mathcal{D}_i^{-n_i}$. With \eqref{eq:Mfree} and \eqref{eq:Mlow} we obtain, for large $P$,
\[
A_j\le\mathcal{D}_j^{-1}\bigl(c_1A+C_7P^{s-k}+\tfrac12P^{s-k+D-\delta'/2}\bigr)\le\tfrac12A+
\mathcal{D}_{\min}^{-1}\bigl(C_7P^{s-k}+\tfrac12P^{s-k+D-\delta'/2}\bigr).
\]
We take the largest of these numbers; as $A$ is finite, the assertion follows with $C_6=2C_7$.

\emph{The case \textup{($\beta$)}.} Let $c_1:=\frac12\mathcal{D}_{\min}$, let $\mathfrak{S}$ be the set of the
$\alpha\in\mathbb{T}$ with $|\mathscr{F}(\alpha)|^{s-2}<c_1^{s-2}E(\alpha)$, and let $\mathfrak{W}$ be its
complement. On $\mathfrak{S}$ we have $|\mathscr{F}|^2E\le c_1^2E^{s/(s-2)}$, and $E^{s/(s-2)}$ is the product of
$E$ and of the numbers $|F_i^\circ|^{2\lambda_i}$ with $\lambda_i:=g_i/(s-2)$, whose sum is $1$. As before, the
integral of $|\mathscr{F}|^2E$ over $\mathfrak{S}$ is at most $c_1^2\sum_i\lambda_iA_i\le c_1^2A$. The set
$\mathfrak{W}$ is the set of Proposition~\ref{prop:Mminor}(ii) for the numbers $n_i=g_i$, for $a=2$, and for a
number $c\ge c_1$; so the integral of $|\mathscr{F}|^2E$ over $\mathfrak{W}\cap\mathfrak{m}(P^{\kappa_0})$ is
$\ll L^{A''}P^{s-k+D-\delta'}$. With \eqref{eq:Mfree} and \eqref{eq:Mlow} we obtain, for large $P$ and each $j$,
\[
A_j\le\mathcal{D}_{\min}^{-2}\bigl(c_1^2A+C_7P^{s-k}+\tfrac12P^{s-k+D-\delta'/2}\bigr)=\tfrac14A+
\mathcal{D}_{\min}^{-2}\bigl(C_7P^{s-k}+\tfrac12P^{s-k+D-\delta'/2}\bigr),
\]
and the assertion follows as before.
\end{proof}

\begin{corollary}\label{cor:Mlines}
Let $1\le i\le m$, and let $\mathfrak{b}^*_i$ be the function $\mathfrak{b}^*$ that is formed with the kind $i$
alone, with the list $\mathcal{D}$ and with a function $B_i^*$ that is admissible for the kind $i$. Let $h$ be an
even natural number and $D\ge0$ a real number, and let $\delta$ and $\kappa_0$ be as in
Lemma~\textup{\ref{lem:Mmoments}}. Suppose that
\[
h>2k,\qquad h-2>2\lfloor k/2\rfloor+4,\qquad(h-2)\,\vartheta_{i,j}\ge1\ \ (1\le j\le r_i),\qquad
\kappa_0<\tfrac12\rho^{(i)}_\emptyset,
\]
and that
\begin{equation}\label{eq:Mline}
x+(h-1)\,y-\mathfrak{b}^*_i(x;y)\ge\delta-D\qquad\text{for all real $x$ and $y$ with }0\le x\le y .
\end{equation}
Then the function $y\mapsto\min\{B_i^*(y),\,hy+D\}$ is admissible for the kind $i$.
\end{corollary}
\begin{proof}
Condition \eqref{eq:Mline} is \textup{(M3)} for the kind $i$ alone, with $a=1$ and $n_i=h-1$; this is
statement~\textup{($\alpha$)} of Lemma~\ref{lem:Mmoments} for this kind alone and $g_i=h-2$. By that lemma the
integral of $|F_i|^h$ over $\mathbb{T}$ is at most
$P^{h-k+D+\varepsilon'}$ for every $\varepsilon'>0$ and large $P$. So the set where $|F_i|\ge P^{1-y}$ has measure
at most $P^{-h(1-y)}P^{h-k+D+\varepsilon'}=P^{-k+hy+D+\varepsilon'}$.
\end{proof}

The corollary can be applied repeatedly. Let $(h_1,D_1),\dots,(h_\Lambda,D_\Lambda)$ be pairs such that, for each
$\lambda$, its hypotheses hold for $(h_\lambda,D_\lambda)$ when $B_i^*$ is the function
\[
y\mapsto\min\bigl\{B_i(y),\ h_1y+D_1,\ \dots,\ h_{\lambda-1}y+D_{\lambda-1}\bigr\}.
\]
Then the minimum of $B_i(y)$ and of all the numbers $h_\lambda y+D_\lambda$ is admissible for the kind $i$. We call
the pairs $(h_\lambda,D_\lambda)$ the \emph{moment lines} of the kind.

\begin{theorem}\label{thm:Mmixed}
Let $k$, the kinds, $\delta_1$, a list $\mathcal{D}$, admissible functions $B_i^*$, natural numbers $a$ and
$n_1,\dots,n_m$, and numbers $\kappa_0$ and $\delta$ be as in Proposition~\textup{\ref{prop:Mminor}}, and suppose
that \textup{(M1)} and \textup{(M2)} hold. Put $n:=n_1+\dots+n_m$, and suppose in addition that
\[
n>2\lfloor k/2\rfloor+4,\qquad n\,\vartheta_{i,j}\ge1\ \text{ for all $i$ and $j$},\qquad\kappa_0\le\tfrac14,\qquad
\kappa_0<\tfrac12\rho^{(i)}_\emptyset\ \ (1\le i\le m),
\]
and that $a+n\ge4k$ if $k$ is a power of $2$, and $a+n\ge2k+1$ otherwise. Then the conclusions of
Theorem~\textup{\ref{thm:Lmixed}} hold; in particular $G(k)\le a+n$.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:Lmixed} uses conditions \textup{(L1)} and \textup{(L2)}, and the condition
$\vartheta_{i,j}<d$, only through the conclusion of Proposition~\ref{prop:Lminor}, and
Proposition~\ref{prop:Mminor}(i) gives this conclusion.
\end{proof}

\begin{theorem}\label{thm:Mabs}
Let $g_1,\dots,g_m$ be even natural numbers, put $s:=g_1+\dots+g_m+2$, and suppose that the hypotheses of
Lemma~\textup{\ref{lem:Mmoments}} on $s$, the exponents, $\delta$ and $\kappa_0$ hold, and that $s\ge4k$ if $k$ is
a power of $2$, and $s\ge2k+1$ otherwise. For a large natural number $N$ let $P:=N^{1/k}$.

\textup{(i)} Suppose that statement~\textup{($\alpha$)} of that lemma holds with $D=0$. Let $n_1:=g_1+1$ and
$n_i:=g_i$ for $2\le i\le m$, and let $r_1(N)$ be the number of solutions of
\[
N=x^k+\sum_{i=1}^m\bigl(y_{i,1}^k+\dots+y_{i,n_i}^k\bigr)
\]
in integers $x\in[1,P]$ and in marked numbers $y_{i,l}$ of the kind $i$ up to $P$. If $\eta$ is sufficiently
small, there is a number $A$ such that $r_1(N)\gg L^{-A}N^{s/k-1}$ for large $N$.

\textup{(ii)} Suppose that statement~\textup{($\beta$)} of that lemma holds with $D=0$, and let $r_2(N)$ be the
number of solutions of
\[
N=x_1^k+x_2^k+\sum_{i=1}^m\bigl(y_{i,1}^k+\dots+y_{i,g_i}^k\bigr)
\]
in integers $x_1,x_2\in[1,P]$ and in marked numbers $y_{i,l}$ of the kind $i$ up to $P$. If $\eta$ is sufficiently
small, there is a number $A$ such that $r_2(N)\gg L^{-A}N^{s/k-1}$ for large $N$.

In both cases $G(k)\le s$.
\end{theorem}
\begin{proof}
Let $F_i^\circ$, $E$, $E_1$ and $A_j$ be as in the preceding proof. In case~(i) let
$\Pi:=\mathscr{F}\prod_i(F_i^\circ)^{n_i}$, $a:=1$ and $E':=E_1$, and in case~(ii) let
$\Pi:=\mathscr{F}^2\prod_i(F_i^\circ)^{g_i}$, $a:=2$ and $E':=E$. Then $|\Pi|=|\mathscr{F}|^aE'$, and the number of
solutions in question is the integral of $\Pi(\alpha)e(-N\alpha)$ over $\mathbb{T}$, multiplied by the numbers
$\mathcal{D}_i$ with the exponents $n_i$ or $g_i$. Let $Q_\circ$, $L_\circ$ and $\mathfrak{K}_\circ$ be as in the
proof of Theorem~\ref{thm:Lmixed}. That proof, with the present $a$ and with $s-a$ marked variables, shows that
\[
\int_{\mathfrak{K}_\circ}\Pi(\alpha)e(-N\alpha)\,\mathrm{d}\alpha=c(\eta)^{s-a}\,\mathfrak{S}_s(N;Q_\circ)\,
\mathfrak{J}_s(N;Q_\circ)+O\bigl(P^{s-k}L_\circ^{-1/20}\bigr),
\]
that the main term is at least $2c_*P^{s-k}$ for large $N$, with a positive number $c_*$ that does not depend on
$N$, and that the integral of $|\Pi|$ over $\mathfrak{M}(P^{\kappa_0};P)\setminus\mathfrak{M}(Q_\circ;P)$ is
$\ll P^{s-k}Q_\circ^{-\varrho_0}$; these steps use the hypotheses on $s$, on $\kappa_0$ and on the exponents, and
they do not use Proposition~\ref{prop:Lminor}. The complement of $\mathfrak{K}_\circ$ is contained in the union of
the last set and of $\mathfrak{m}(P^{\kappa_0})$.

Let $c$ be a number with $0<c\le1$, to be chosen, let $\mathfrak{S}$ be the set of the $\alpha\in\mathbb{T}$ with
$|\mathscr{F}(\alpha)|^{s-a}<c^{s-a}E'(\alpha)$, and let $\mathfrak{W}$ be its complement. As in the preceding
proof, on $\mathfrak{S}$ we have $|\Pi|\le c^aE'^{\,s/(s-a)}\le c^a\sum_i\lambda_i|F_i^\circ|^2E$, with the numbers
$\lambda_i$ that occur there, for $j=1$ in case~(i). So the integral of $|\Pi|$ over $\mathfrak{S}$ is at most
$c^a$ times the largest of the numbers $A_i$, and by Lemma~\ref{lem:Mmoments}, with $D=0$, this is at most
$2c^a\,C_6\mathcal{D}_{\min}^{-2}P^{s-k}$ for large $P$. We choose $c$ with
\[
c^a=\frac{c_*\,\mathcal{D}_{\min}^2}{2\,C_6},
\]
supposing, as we may, that $C_6\ge c_*$. Then the integral of $|\Pi|$ over $\mathfrak{S}$ is at most $c_*P^{s-k}$.
Moreover $c\ge L^{-A_1}$ for a suitable $A_1$, and Proposition~\ref{prop:Mminor}(ii), applied as in the preceding
proof, shows that the integral of $|\Pi|$ over $\mathfrak{W}\cap\mathfrak{m}(P^{\kappa_0})$ is
$\ll L^{A_2}P^{s-k-\delta'}$. Altogether
\[
\int_{\mathbb{T}}\Pi(\alpha)e(-N\alpha)\,\mathrm{d}\alpha\ge2c_*P^{s-k}-c_*P^{s-k}-o\bigl(P^{s-k}\bigr),
\]
and the theorem follows, because $\mathcal{D}_i\gg L^{-r_i}$.
\end{proof}

In Theorem~\ref{thm:Mabs} the conditions \textup{(M3)} replace \textup{(M1)} and \textup{(M2)}. They concern only the
points at which $x$ is at most the mean of the numbers $y_i$, with the weights $n_i$; at the points with larger $x$
the inequality of \textup{(M1)} may fail. The price is that no asymptotic formula is obtained and that $s$ must be
even. For $m=1$ the hypothesis of part~(i) is \eqref{eq:Mline} with $h=s$ and $D=0$, and it follows from that of
part~(ii); for several kinds part~(i) requires one condition for each kind, and neither part contains the other.

\subsubsection{Numerical values}\label{ss:Mnum}
The conditions are verified as in \S\S\ref{ss:Knum} and~\ref{ss:Lnum}. For each kind $i$ let $E_i$ and
$E^\sharp_{i,(j)}$ be the sequences of \S\ref{ss:Lnum}, on the levels $y_l=l\,2^{-22}$. Given moment lines
$(h_1,D_1),\dots,(h_\Lambda,D_\Lambda)$ of the kind $i$, with rational numbers $D_\lambda$, let
\[
E_i^*[l]:=\min\bigl\{E_i[l],\ h_1y_l+D_1,\ \dots,\ h_\Lambda y_l+D_\Lambda\bigr\}\qquad(0\le l\le I),
\]
where the numbers $h_\lambda y_l+D_\lambda$ are rounded upwards. This sequence is nondecreasing, and if
$B_i^*(y)$ denotes the minimum of $B_i(y)$ and of the numbers $h_\lambda y+D_\lambda$, then
$B_i^*(y)\le E_i^*[l]$ for $0\le y\le y_l$, by Lemma~\ref{lem:Kgrid}. Let $E_i^{*\prime\prime}[l]:=E_i^*[l]+2w\,y_l$,
rounded upwards. The numbers $J=2^{15}$ and $b_j=j/J$, the numbers $Y(E',q)$ and the function $g$ are those of
\S\ref{ss:Knum}. For a list $\mathcal{D}$ and $-1\le j\le kJ$ let
\[
X_j:=\max\Bigl\{\frac{1+b_j}{w},\ \max_{(d,t)\in\mathcal{D}}\min\Bigl\{\frac{1+d+b_j}{w},\ \varrho^*-\delta_1
\Bigr\}\Bigr\},
\]
where $\varrho^*$ belongs to the pair $(d,t)$.

\begin{lemma}\label{lem:Mverify}
Let $k$, the kinds, $\delta_1$, a list $\mathcal{D}$, natural numbers $a$ and $n_1,\dots,n_m$ and a number
$\kappa_0$ with $0<\kappa_0\le1$ be given, put $n:=n_1+\dots+n_m$, and let $0<\delta\le1/J$ and $D\ge0$. In
case~\textup{(P)} let $z_0=\zeta_{i_0}$ with $i_0\ge1$ satisfy \eqref{eq:Cswitch}. For each $i$ let
$B_i^*$ be the minimum of $B_i$ and of certain functions $hy+D'$ with natural numbers $h$ and rational numbers
$D'\ge0$, and let $E_i^*$ be the corresponding sequence. For $u\ge0$ let $Y^{(i)}_j(u)$ be the largest of the
following numbers: the number $Y(E_i^*,b_j)$; the numbers $Y(E^\sharp_{i,(j')},\,b_j-\mathfrak{c}(u;1,
\vartheta_{i,j'}))$ for those $j'\le r_i$ for which $u\le\vartheta_{i,j'}$; and, for each $(d,t)\in\mathcal{D}$
with $u\le\varrho_d-\delta_1$, the two numbers
\[
\min\Bigl\{\sigma^\flat-\delta_1,\ \tfrac12(b_j+1+d-wu),\ Y\bigl(E_i^*,\,b_j+w(e-u)\bigr)\Bigr\}\qquad\text{and}\qquad
\min\bigl\{\sigma^\natural-\delta_1,\ Y''\bigr\},
\]
where $Y'':=Y(E_i^{*\prime\prime},\,b_j+w(e'-u))$ if $wu-1-d<b_j$, and $Y'':=0$ otherwise.

\textup{(i)} Suppose that for each integer $j$ with $-1\le j\le kJ$ there are an integer $M\ge0$ and real numbers
$u_0\le u_1\le\dots\le u_M$ with $u_0\le X_j$ such that
\[
a\,u_M+\sum_{i=1}^mn_iY(E_i^*,b_j)\ge b_{j+1}+\delta\quad\text{and}\quad
a\,u_{l-1}+\sum_{i=1}^mn_iY^{(i)}_j(u_l)\ge b_{j+1}+\delta\quad(1\le l\le M).
\]
Then \textup{(M1)} holds for the functions $B_i^*$.

\textup{(ii)} Suppose that $a<2k$ and that statement~\textup{(ii)} of Lemma~\textup{\ref{lem:Lverify}} holds with
the sequences $E_i^*$ in place of $E_i$. Then \textup{(M2)} holds for the functions $B_i^*$.

\textup{(iii)} Suppose that for each integer $j$ with $-1\le j\le kJ$ there are an integer $M\ge0$ and real numbers
$u_0\le u_1\le\dots\le u_M$ with $u_0\le X_j$ such that
\[
a\,u_M+\max\Bigl\{\sum_{i=1}^mn_iY(E_i^*,b_j),\ n\,u_M\Bigr\}\ge b_{j+1}+\delta-D
\]
and
\[
a\,u_{l-1}+\max\Bigl\{\sum_{i=1}^mn_iY^{(i)}_j(u_l),\ n\,u_{l-1}\Bigr\}\ge b_{j+1}+\delta-D\qquad(1\le l\le M).
\]
Then \textup{(M3)} holds for the functions $B_i^*$, with $\delta$ and $D$.

In case~\textup{(P)} these conclusions hold for all $\delta_0$ and $\varepsilon_2$ with \eqref{eq:Csmallpar}.
\end{lemma}
\begin{proof}
Let $x\ge0$ and $y_1,\dots,y_m\ge0$, and put $\beta:=\mathfrak{b}^*(x;y)$. As in the proof of
Lemma~\ref{lem:Kverify} we may suppose that $b_j\le\beta<b_{j+1}$ with $-1\le j\le kJ$. Then each of the numbers in
\textup{(c1)--(c4)} is at least $b_j$. By \textup{(c1)}, $wx-1\ge b_j$ and $y_i\ge Y(E_i^*,b_j)$ for every $i$. Let
$(d,t)\in\mathcal{D}$. If $x\le\varrho^*-\delta_1$, the number in \textup{(c4)} gives $wx-1-d\ge b_j$; so
$x\ge\min\{(1+d+b_j)/w,\varrho^*-\delta_1\}$ in all cases. Hence $x\ge X_j\ge u_0$.

Suppose that $u_{l-1}\le x\le u_l$ with $1\le l\le M$. We show that $y_i\ge Y^{(i)}_j(u_l)$ for every $i$. For the
numbers that belong to the exponents $\vartheta_{i,j'}$ this is shown as in the proof of Lemma~\ref{lem:Kverify}.
Let $(d,t)\in\mathcal{D}$ and $u_l\le\varrho_d-\delta_1$; then $x\le\varrho_d-\delta_1$. If
$y_i>\sigma^\flat-\delta_1$, then $y_i$ exceeds the first of the two numbers. Otherwise the first number in
\textup{(c3)} is at least $b_j$, so that $y_i\ge\frac12(b_j+1+d-wx)$ or $B_i^*(y_i)\ge b_j+w(e-x)$, and here $x$ may
be replaced by $u_l$; in the second case $y_i\ge Y(E_i^*,b_j+w(e-u_l))$. If $y_i>\sigma^\natural-\delta_1$, then
$y_i$ exceeds the second of the two numbers. Otherwise the second number in \textup{(c3)} is at least $b_j$; so
$wx-1-d\ge b_j$, which is possible only if $wu_l-1-d\ge b_j$, or
$B_i^*(y_i)+2wy_i\ge b_j+w(e'-x)\ge b_j+w(e'-u_l)$, and then $y_i\ge Y''$.

\textup{(i)} If $x\ge u_M$, the first inequality gives $ax+\sum_in_iy_i\ge b_{j+1}+\delta>\beta+\delta$. Otherwise
$u_{l-1}\le x\le u_l$ for some $l$, and the second inequality gives the same.

\textup{(iii)} Let $n\,x\le\sum_in_iy_i$. If $x\ge u_M$, then $\sum_in_iy_i$ is at least $\sum_in_iY(E_i^*,b_j)$ and
at least $n\,u_M$, and the first inequality gives $ax+\sum_in_iy_i>\beta+\delta-D$. If $u_{l-1}\le x\le u_l$, then
$\sum_in_iy_i$ is at least $\sum_in_iY^{(i)}_j(u_l)$ and at least $n\,u_{l-1}$, and the second inequality gives the
same.

\textup{(ii)} This is shown as in the proof of Lemma~\ref{lem:Lverify}.
\end{proof}

The program evaluates these statements with $\delta=\delta_1=10^{-6}$, with the rules for the rounding of
\S\ref{ss:Knum}. For each $j$ it takes for $u_0$ a lower bound for $X_j$. Write $\Sigma_j$ for the sum of the
numbers $n_iY(E_i^*,b_j)$, and put $\Sigma_j':=\Sigma_j$ in statement~(i) and
$\Sigma_j':=\max\{\Sigma_j,n\,u_0\}$ in statement~(iii). The program takes $M=0$ if
$a\,u_0+\Sigma_j'\ge b_{j+1}+\frac1{50}$. Otherwise it takes $M=256$ and equally spaced points. In statement~(i)
the last of them is about $(b_{j+1}+0.021-\Sigma_j)/a$, and in statement~(iii) it is about the smaller of this
number and of $(b_{j+1}+0.021)/(a+n)$.

The moment lines of a kind are verified in the order in which they are listed in Table~\ref{tab:Mkinds}. For the
line $(h_\lambda;D_\lambda)$ the program evaluates statement~(iii) for this kind alone, with $a=1$,
$n_i=h_\lambda-1$ and $D=D_\lambda$, and with the sequence $E_i^*$ that belongs to the preceding lines of the kind.
By Lemma~\ref{lem:Mverify}(iii), condition \eqref{eq:Mline} then holds with $D=D_\lambda$, and
Corollary~\ref{cor:Mlines} applies when its other hypotheses hold. The numbers $D_\lambda$ of the table were
determined beforehand with the same functions: they are $0$ where the test succeeds with $D=0$, and otherwise the
least multiples of $10^{-5}$ for which it succeeds.

\begin{table}[ht]
\caption{The verification of the hypotheses of Theorems~\ref{thm:Mmixed} and~\ref{thm:Mabs} for
Corollary~\ref{cor:Mcases}. The column headed `Thm.' names the theorem that is applied. In all cases there are $a$
variables up to $P$ and $n$ marked variables, of the kinds that are listed in Table~\ref{tab:Mkinds}. For
Theorem~\ref{thm:Mabs}(i) one has $a=1$ and $n=s-1$, for Theorem~\ref{thm:Mabs}(ii) one has $a=2$ and $n=s-2$,
and in both cases Table~\ref{tab:Mkinds} lists the even numbers $g_i$. The lists
$\mathcal{D}$ are those of Table~\ref{tab:Mlists}, and the column `table' names the permissible exponents as in
Table~\ref{tab:Lverif}; for $k=10$ it gives the table of Lemma~\ref{lem:Mten}. Here $\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$, where $\rho_*$ is the least of
the numbers $\rho^{(i)}_\emptyset$, and $\delta=\delta_1=10^{-6}$. The column headed \textup{(M1)/(M3)} gives the
least value of the left hand sides minus $b_{j+1}$ in Lemma~\ref{lem:Mverify}(i), for Theorem~\ref{thm:Mmixed},
and in Lemma~\ref{lem:Mverify}(iii), with $D=0$, for Theorem~\ref{thm:Mabs}, where for part~(i) it is the least
over the $m$ conditions; the column headed \textup{(M2)} gives the least value of
$\sum_in_iY(E_i^*,b_j)+g(b_{j+1})$; and the last column gives
$\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$. These numbers are rounded
downwards.}\label{tab:Mverif}
\begin{tabular}{@{}rlcrrcccc@{}}
\toprule
$k$ & table & Thm. & $a$ & $n$ & $z_0$ & \textup{(M1)/(M3)} & \textup{(M2)} & \eqref{eq:Cswitch}\\
\midrule
6 & \cite{VW1995} & \ref{thm:Mabs}(ii) & 2 & 20 & -- & 0.00331 & -- & --\\
9 & VW & \ref{thm:Mmixed} & 4 & 35 & 0.09000 & 0.00426 & 0.0485 & 0.00096\\
10 & \ref{tab:Mten} & \ref{thm:Mabs}(i) & 1 & 43 & 0.09000 & 0.00467 & -- & 0.00590\\
12 & VW & \ref{thm:Mmixed} & 4 & 53 & 0.09620 & 0.00572 & 0.0347 & 0.00212\\
13 & C & \ref{thm:Mabs}(i) & 1 & 61 & 0.09000 & 0.00489 & -- & 0.00686\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{The lists $\mathcal{D}$ of the cases of Table~\ref{tab:Mverif}: the pairs $(d;t)$.}\label{tab:Mlists}
\begin{tabular}{@{}rl@{}}
\toprule
$k$ & $\mathcal{D}$\\
\midrule
6 & $(0.571427;\,1)$\\
9 & $(0.666665;\,1),\ (0.749999;\,4)$\\
10 & $(0.666665;\,1),\ (0.714284;\,1),\ (0.749999;\,2),\ (0.777776;\,5)$\\
12 & $(0.749999;\,1),\ (0.777776;\,2),\ (0.799999;\,3)$\\
13 & $(0.749999;\,1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{The kinds of the cases of Table~\ref{tab:Mverif} and their moment lines $(h;D)$: $n_i$ variables, or the
number $g_i$ in the cases with Theorem~\ref{thm:Mabs}, with the exponents
$\vartheta_{i,1}\le\dots\le\vartheta_{i,r_i}$ that are listed, where $\vartheta^{\mu}$ stands for $\mu$ exponents
equal to $\vartheta$. The moment lines of a kind are verified in the order in which they are
listed.}\label{tab:Mkinds}
\small
\begin{tabular}{@{}rrll@{}}
\toprule
$k$ & $n_i$ & $\vartheta_{i,1},\dots,\vartheta_{i,r_i}$ & moment lines\\
\midrule
6 & 2 & none (smooth variables) & $(22;\,0.03285),\ (24;\,0)$\\
 & 2 & $0.1315$ & $(22;\,0.01688),\ (24;\,0)$\\
 & 2 & $0.1345$ & $(22;\,0.02312),\ (24;\,0)$\\
 & 2 & $0.139$ & $(22;\,0.03861),\ (24;\,0)$\\
 & 2 & $0.142$ & $(22;\,0.04889),\ (24;\,0)$\\
 & 2 & $0.1465$ & $(22;\,0.06436),\ (24;\,0)$\\
 & 4 & $0.154$ & $(22;\,0.09018),\ (24;\,0)$\\
 & 2 & $0.121,\ 0.159$ & $(22;\,0.10056),\ (24;\,0)$\\
 & 2 & $0.127,\ 0.1605$ & $(22;\,0.11412),\ (24;\,0)$\\
\addlinespace
9 & 19 & $0.0791,\ 0.0929,\ 0.1111^{2}$ & $(38;\,0.03329),\ (40;\,0)$\\
 & 5 & $0.0791,\ 0.0889,\ 0.1071,\ 0.1111$ & $(38;\,0.03401),\ (40;\,0)$\\
 & 4 & $0.0791^{2},\ 0.0889^{2},\ 0.1111$ & $(38;\,0.07687),\ (40;\,0)$\\
 & 2 & $0.0791,\ 0.0889,\ 0.0969,\ 0.1111$ & $(38;\,0.03710),\ (40;\,0)$\\
 & 5 & $0.0791,\ 0.0889^{3},\ 0.1111$ & $(38;\,0.06950),\ (40;\,0)$\\
\addlinespace
10 & 8 & $0.0551,\ 0.0587,\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0975,\ 0.1018$ & none\\
 & 4 & $0.0551,\ 0.0569,\ 0.0677,\ 0.0769,\ 0.0867,\ 0.0975,\ 0.1018$ & none\\
 & 4 & $0.0587^{2},\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0957,\ 0.1018$ & none\\
 & 4 & $0.0569,\ 0.0587,\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0957,\ 0.1018$ & none\\
 & 4 & $0.0569,\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0957,\ 0.1018$ & none\\
 & 2 & $0.0605,\ 0.0695,\ 0.0769,\ 0.0867,\ 0.0975,\ 0.1018$ & none\\
 & 6 & $0.0587,\ 0.0677,\ 0.0769,\ 0.0867,\ 0.0975,\ 0.109$ & none\\
 & 6 & $0.0587,\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0957,\ 0.109$ & none\\
 & 4 & $0.0587,\ 0.0677,\ 0.0769,\ 0.0885,\ 0.0975,\ 0.1072$ & none\\
\addlinespace
12 & 4 & $0.054,\ 0.06^{3},\ 0.08^{2},\ 0.1$ & $(56;\,0.01565),\ (58;\,0)$\\
 & 35 & $0.06^{4},\ 0.08^{2},\ 0.097$ & $(56;\,0.01604),\ (58;\,0)$\\
 & 14 & $0.057^{5},\ 0.08^{2},\ 0.103$ & $(56;\,0.07277),\ (58;\,0)$\\
\addlinespace
13 & 60 & $0.0443^{2},\ 0.0554^{4},\ 0.0682^{3},\ 0.0922$ & none\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:Mcases}
For $k=6$ let the base function be of the kind \textup{(M)}, formed with the permissible exponents for sixth
powers of \cite[Appendix]{VW1995}, as in Corollary~\textup{\ref{cor:Lcases}}. For the other $k$ of
Table~\textup{\ref{tab:Mverif}} let it be of the kind \textup{(P)}, with the pair $(\Psi^\circ,\tau^\circ)$ formed
with the tables of \cite{VW2000} when $k$ is one of the numbers $9$ and $12$, with the table of
Lemma~\textup{\ref{lem:Mten}} when $k=10$, and as in Proposition~\textup{\ref{prop:C13}} when $k=13$. Let the lists $\mathcal{D}$ be those of
Table~\textup{\ref{tab:Mlists}}, and for each kind of Table~\textup{\ref{tab:Mkinds}} let $B_i^*$ be the minimum of
$B_i$ and of the functions $hy+D$ for the moment lines $(h;D)$ of that kind. Then the functions $B_i^*$ are
admissible. Moreover, with $\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$, with $\delta=\delta_1=10^{-6}$, and
in case~\textup{(P)} with the switch points $z_0$ of Table~\textup{\ref{tab:Mverif}}, the hypotheses of the theorem
that is named in that table hold in each case: those of Theorem~\textup{\ref{thm:Mmixed}} for the numbers $a$ and
$n_i$, or those of the named part of Theorem~\textup{\ref{thm:Mabs}} for the numbers $g_i$. Consequently
$G(k)\le a+n$ in each case, and the assertions of Theorem~\textup{\ref{thm:Mmain}} hold.
\end{corollary}
\begin{proof}
For each pair $(d;t)$ of Table~\ref{tab:Mlists} one has $\frac12\le d<1$ and \eqref{eq:Mell} with $e=d/t$.
In each case $\rho_*>\frac1{50}$, so that $0<\kappa_0\le\frac14$ and $\kappa_0<\frac12\rho_*$. Consider a kind with
moment lines $(h_1;D_1),\dots,(h_\Lambda;D_\Lambda)$, in the order of the table. Each $h_\lambda$ is even, with
$h_\lambda>2k$, $h_\lambda-2>2\lfloor k/2\rfloor+4$ and $(h_\lambda-2)\vartheta_{i,1}\ge1$, and the inequalities of
Lemma~\ref{lem:Mverify}(iii) hold for this kind alone, with $a=1$, $n_i=h_\lambda-1$ and $D=D_\lambda$, and with
the sequence $E_i^*$ that belongs to the lines $(h_1;D_1),\dots,(h_{\lambda-1};D_{\lambda-1})$. So \eqref{eq:Mline}
holds each time, and Corollary~\ref{cor:Mlines}, applied $\Lambda$ times, shows that $B_i^*$ is admissible.

In the cases with Theorem~\ref{thm:Mmixed} statements~(i) and~(ii) of Lemma~\ref{lem:Mverify} hold with the
sequences $E_i^*$, so that \textup{(M1)} and \textup{(M2)} hold; moreover $a<2k$, $n>2\lfloor k/2\rfloor+4$,
$n\vartheta_{i,j}\ge1$ for all the exponents, and $a+n\ge2k+1$, and none of these $k$ is a power of $2$. In the
cases with Theorem~\ref{thm:Mabs} the numbers $g_i$ are even, statement~(iii) of Lemma~\ref{lem:Mverify} holds
with $D=0$ for the numbers $a$ and $n_i$ of statement~\textup{($\alpha$)} or~\textup{($\beta$)} of
Lemma~\ref{lem:Mmoments}, according as part~(i) or part~(ii) of the theorem is named, and $s\ge2k+1$,
$s-2>2\lfloor k/2\rfloor+4$ and $(s-2)\vartheta_{i,j}\ge1$ for all the exponents; again $k$ is not a power of $2$.
For $k=6$ the numbers $\Delta_s$ are nonnegative; for the $k$ with the tables of \cite{VW2000} the pair
$(\Psi^\circ,\tau^\circ)$ is the one of Appendix~\ref{s:appC}, for $k=10$ it is admitted by
Lemma~\ref{lem:Ctables}, by Lemma~\ref{lem:Mten}, and for $k=13$ it is admitted by Lemma~\ref{lem:Ctables}, as
in Proposition~\ref{prop:C13}. All these statements, and the condition of
Lemma~\ref{lem:Ccells} for \eqref{eq:Cswitch} in case~\textup{(P)}, are verified by Part~27 of the program
(\S\ref{ss:Mprog}); in case~\textup{(P)} the conclusions of Lemma~\ref{lem:Mverify} hold for all $\delta_0$ and
$\varepsilon_2$ that satisfy \eqref{eq:Aparams} and \eqref{eq:Csmallpar}. Theorems~\ref{thm:Mmixed}
and~\ref{thm:Mabs} give $G(k)\le a+n$.
\end{proof}

\subsubsection{Permissible exponents for tenth powers}\label{ss:Mten}
For $k=10$ we use permissible exponents $\lambda_s$ that are smaller than those of \cite{VW2000}. They come from the
iteration of \S\ref{ss:Etables}, with the steps (a)--(e), run for $k=10$ over the real orders $u\in[0,52]$ with step
$\frac14$ and started from the table of \cite{VW2000}, and they are certified as the tables of that section, on the
range $(4,48]$; beyond $48$ the values of the table are at least the chords of the entries of \cite{VW2000},
continued with the slope $1$ beyond the last entry, so that they are permissible. The certificates are supplied with the program in the file
\texttt{k10\_certificates.json}, and the checker \texttt{check\_table\_certificates.py} of \S\ref{ss:Etables}
accepts them. There are $126$ certificates; each certified bound is smaller than the value at its vertex by at least
$5.6\cdot10^{-8}$, and step~(e) is used in none of them. The numbers $\lambda_s$ of Table~\ref{tab:Mten} with $3\le s\le23$ are the values at
$u=2s$, rounded up to multiples of $10^{-7}$. For $24\le s\le26$ the table is that of \cite{VW2000}; at $s=24$ the
certified value exceeds the entry of \cite{VW2000} by less than $2\cdot10^{-5}$.

\begin{table}[ht]
\caption{Permissible exponents for $k=10$ (Lemma~\ref{lem:Mten}).}\label{tab:Mten}
\small
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & difference & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$,
new & difference\\
\midrule
3 & 3.0281105 & 3.0275470 & 0.0005635 & 15 & 20.9303709 & 20.9196080 & 0.0107629\\
4 & 4.1568114 & 4.1535186 & 0.0032928 & 16 & 22.7537459 & 22.7432662 & 0.0104797\\
5 & 5.3659530 & 5.3633696 & 0.0025834 & 17 & 24.6071999 & 24.5973824 & 0.0098175\\
6 & 6.6465971 & 6.6441734 & 0.0024237 & 18 & 26.4867878 & 26.4777866 & 0.0090012\\
7 & 7.9967162 & 7.9921681 & 0.0045481 & 19 & 28.3886784 & 28.3805919 & 0.0080865\\
8 & 9.4143540 & 9.4085456 & 0.0058084 & 20 & 30.3094873 & 30.3022847 & 0.0072026\\
9 & 10.8945712 & 10.8877291 & 0.0068421 & 21 & 32.2449884 & 32.2394459 & 0.0055425\\
10 & 12.4375675 & 12.4290739 & 0.0084936 & 22 & 34.1926960 & 34.1890048 & 0.0036912\\
11 & 14.0371956 & 14.0276753 & 0.0095203 & 23 & 36.1509648 & 36.1486083 & 0.0023565\\
12 & 15.6914013 & 15.6808793 & 0.0105220 & 24 & 38.1169804 & 38.1169804 & 0\\
13 & 17.3943657 & 17.3835192 & 0.0108465 & 25 & 40.0895832 & 40.0895832 & 0\\
14 & 19.1426918 & 19.1315505 & 0.0111413 & 26 & 42.0677228 & 42.0677228 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:Mten}
Let $\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2$, and for $3\le s\le26$ let $\lambda_s$ be the numbers of
Table~\textup{\ref{tab:Mten}}. These numbers are permissible exponents for $k=10$, and they satisfy
\textup{(V1)--(V3)} with $S=26$ and with $T_{10}=76.70$, which is a rounded-up value of $4u^2/(k-2\Delta_u)$ with
$u=9$. Consequently Lemma~\textup{\ref{lem:Ctables}} applies to them.
\end{lemma}
\begin{proof}
For $s\le23$ the numbers are permissible by the certification described above, which rests on the argument of
\S\ref{ss:Ctables}, and for $s\ge24$ by \cite{VW2000}. Part~27 of the program (\S\ref{ss:Mprog}) verifies in exact
rational arithmetic that the table is convex, that \textup{(V1)--(V3)} hold, that $T_{10}$ is the value
$4u^2/(k-2\Delta_u)$ rounded up to two decimals, and that $T_{10}>40$; when the file of certificates is in its
folder, it also checks that the entries with $s\le23$ agree with those of the file.
\end{proof}

\subsubsection{Remarks}\label{ss:Mremarks}
\begin{remark}\label{rem:Msearch}
The cases of Corollary~\ref{cor:Mcases} were found by a search, as in Remark~\ref{rem:Lsearch}, which is not part of
the program. In its floating point model the moment lines were formed kind by kind, and the even numbers $g_i$ of
Theorem~\ref{thm:Mabs} were obtained by rounding the solutions of the linear programs; in the cases that we compared,
its numbers differ from those of the program by less than $10^{-3}$. The following observations come from the search
and from evaluations, with the functions of Part~27, in which some of the devices of this section are left out; the
proofs do not use them. Without moment lines the number in the column \textup{(M1)/(M3)} of Table~\ref{tab:Mverif}
becomes $0.0017$, $-0.0157$ and $-0.0088$ for $k=6$, $9$ and $12$; for $k=10$ we found no gain from moment lines, and
the case has none. With the list $\mathcal{D}$ reduced to its pairs with $t=1$ the number becomes $-0.0015$, at most
$-0.00006$ and $0.0032$ for $k=9$, $10$ and $12$, and without the numbers \textup{(c4)} it becomes $0.0031$,
$0.0014$, $0.0044$, $0.0053$ and $0.0048$ for $k=6$, $9$, $10$, $12$ and $13$. For $k=10$ the exponents of
Lemma~\ref{lem:Mten} enlarge the margin: with those of \cite{VW2000} the number becomes $0.00003$, and in the model of
the search the case fails with them. With one kind of marked variable the search reached the totals of
Theorem~\ref{thm:Mmain} only for $k=13$; for $k=10$ the best single kind that it found falls short by about $0.009$.
It did not reach the totals $38$ for $k=9$, $56$ for $k=12$ and $61$ for $k=13$, the largest values found being about
$-0.04$, $-0.003$ and $-0.02$; for $k=12$ the total $56$ is reached in \S\ref{s:appO}, with exponents from the
iteration of \S\ref{ss:Etables}.
\end{remark}

\begin{remark}\label{rem:Mdav}
The bounds of Theorem~\ref{thm:Mmain} are those of \cite[Theorem~1.2]{Dav2026c} for these $k$, and the devices of this section are taken from that paper: the moduli with several prime
factors from \cite[Appendix~B.1]{Dav2026c} (Remark~\ref{rem:Ldav}), the use of the level sets of the classical sum
from the `self-localisations' there, and the even moments of the marked sums and the absorption of
Theorem~\ref{thm:Mabs} from the arguments for tenth powers in \cite[\S\S C.14 and~C.15]{Dav2026c}. The proofs of this
section are written out independently of that paper, within the framework of \S\S\ref{s:appK} and~\ref{s:appL}, and
the cases differ from those of \cite{Dav2026c}. For $k=10$, for instance, that paper uses one classical sum and
forty-three marked variables of a single kind, with seven primes of exponents $\frac8{150}$, $\frac8{150}$,
$\frac{11}{150}$, $\frac{11}{150}$, $\frac{13}{150}$, $\frac{13}{150}$ and $\frac{13}{150}$, together with estimates
that are not established here (cuts that remove primes of a marked variable with the classical sum as the anchor,
centred estimates for a single prime, and permissible exponents of its own); with this kind alone the conditions of
Theorem~\ref{thm:Mabs}(i) fail by about $0.08$ in the model of Remark~\ref{rem:Msearch}. We use instead nine kinds of
marked variables, and the exponents of Lemma~\ref{lem:Mten}, for a larger margin (Remark~\ref{rem:Msearch}).
\end{remark}

\subsection{Permissible exponents for twelfth powers, and \texorpdfstring{$G(12)\le56$}{G(12) <= 56}}\label{s:appO}
In \S\ref{s:appM} the bound $G(12)\le57$ of \cite[Theorem~1.2]{Dav2026c} is recovered with the tables of
\cite{VW2000}, and the total $56$ is missed in the model of the search by about $0.003$ (Remark~\ref{rem:Msearch}).
Here the iteration of \S\ref{ss:Etables} is run for $k=12$, as it is run for $k=10$ in \S\ref{ss:Mten}. With the
smaller exponents that it gives, and with ten kinds of marked variables, the hypotheses of Theorem~\ref{thm:Mabs}(ii),
with two classical variables, hold for $56$ variables.

\begin{theorem}\label{thm:Omain}
One has $G(12)\le56$.
\end{theorem}

This is one less than the bound of Theorem~\ref{thm:Mmain}, which is the bound that is stated in
\cite[Theorem~1.2]{Dav2026c}. The theorem follows from Theorem~\ref{thm:Mabs}(ii) with the case of
Corollary~\ref{cor:Ocase} below; it rests on the table of Lemma~\ref{lem:Otable} with its certificates, and on
Part~29 of the program (\S\ref{ss:Oprog}). The notation and the conventions of \S\ref{s:appM} are in force.

\subsubsection{Permissible exponents for twelfth powers}\label{ss:Otable}
For $k=12$ we use permissible exponents $\lambda_s$ that are smaller than those of \cite{VW2000}. They come from the
iteration of \S\ref{ss:Etables}, with the steps (a)--(e), run for $k=12$ over the real orders $u\in[0,64]$ with step
$\frac14$ in eight sweeps, and started from the table of \cite{VW2000}; they are certified as the tables of that
section, on the range $(4,60]$. Beyond $60$ the values of the table are at least the chords of the entries of
\cite{VW2000}, continued with the slope $1$ beyond the last entry, so that they are permissible. The certificates are
supplied with the program in the file \texttt{k12\_certificates.json}, and the checker
\texttt{check\_table\_certificates.py} of \S\ref{ss:Etables} accepts them. There are $154$ certificates; each
certified bound is smaller than the value at its vertex by at least $1.6\cdot10^{-6}$, and step~(e) is used in none of
them. The numbers $\lambda_s$ of Table~\ref{tab:Otable} with $3\le s\le30$ are the values at $u=2s$, rounded up to
multiples of $10^{-7}$; they are smaller than those of \cite{VW2000} by between $0.00014$ and $0.0119$. For $s=31$
and $s=32$ the table is that of \cite{VW2000}.

\begin{table}[ht]
\caption{Permissible exponents for $k=12$ (Lemma~\ref{lem:Otable}).}\label{tab:Otable}
\small
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & difference & $s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$,
new & difference\\
\midrule
3 & 3.0173811 & 3.0172379 & 0.0001432 & 18 & 25.1895563 & 25.1777729 & 0.0117834\\
4 & 4.1139674 & 4.1129014 & 0.0010660 & 19 & 27.0053277 & 26.9938438 & 0.0114839\\
5 & 5.2806367 & 5.2776405 & 0.0029962 & 20 & 28.8470137 & 28.8360319 & 0.0109818\\
6 & 6.5078011 & 6.5051776 & 0.0026235 & 21 & 30.7117485 & 30.7013151 & 0.0104334\\
7 & 7.7910496 & 7.7878852 & 0.0031644 & 22 & 32.5965148 & 32.5867665 & 0.0097483\\
8 & 9.1322748 & 9.1282114 & 0.0040634 & 23 & 34.4988383 & 34.4898213 & 0.0090170\\
9 & 10.5253191 & 10.5205032 & 0.0048159 & 24 & 36.4163328 & 36.4080896 & 0.0082432\\
10 & 11.9729266 & 11.9664667 & 0.0064599 & 25 & 38.3468951 & 38.3394195 & 0.0074756\\
11 & 13.4700805 & 13.4625848 & 0.0074957 & 26 & 40.2885464 & 40.2819050 & 0.0066414\\
12 & 15.0174771 & 15.0084511 & 0.0090260 & 27 & 42.2395410 & 42.2338367 & 0.0057043\\
13 & 16.6110110 & 16.6011629 & 0.0098481 & 28 & 44.1986746 & 44.1937022 & 0.0049724\\
14 & 18.2496682 & 18.2388017 & 0.0108665 & 29 & 46.1643984 & 46.1602584 & 0.0041400\\
15 & 19.9296021 & 19.9182886 & 0.0113135 & 30 & 48.1357634 & 48.1333403 & 0.0024231\\
16 & 21.6486622 & 21.6368046 & 0.0118576 & 31 & 50.1118679 & 50.1118679 & 0\\
17 & 23.4028589 & 23.3909830 & 0.0118759 & 32 & 52.0919461 & 52.0919461 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:Otable}
Let $\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2$, and for $3\le s\le32$ let $\lambda_s$ be the numbers of
Table~\textup{\ref{tab:Otable}}. These numbers are permissible exponents for $k=12$, and they satisfy
\textup{(V1)--(V3)} with $S=32$ and with $T_{12}=95.38$, which is a rounded-up value of $4u^2/(k-2\Delta_u)$ with
$u=11$. Consequently Lemma~\textup{\ref{lem:Ctables}} applies to them.
\end{lemma}
\begin{proof}
For $s\le30$ the numbers are permissible by the certification described above, which rests on the argument of
\S\ref{ss:Ctables}, and for $s\ge31$ by \cite{VW2000}. Part~29 of the program (\S\ref{ss:Oprog}) verifies in exact
rational arithmetic that the table is convex, that \textup{(V1)--(V3)} hold, that $T_{12}$ is the value
$4u^2/(k-2\Delta_u)$ rounded up to two decimals, and that $T_{12}>40$; when the file of certificates is in its
folder, it also checks that the entries with $s\le30$ agree with those of the file.
\end{proof}

\subsubsection{The case}\label{ss:Ocase}
\begin{table}[ht]
\caption{The case of Corollary~\ref{cor:Ocase}: Theorem~\ref{thm:Mabs}(ii) with two classical variables and the
even numbers $g_i$ of the ten kinds listed, with the exponents $\vartheta_{i,1}\le\dots\le\vartheta_{i,r_i}$, where
$\vartheta^{\mu}$ stands for $\mu$ exponents equal to $\vartheta$, and with the moment lines $(h;D)$ of each kind, in
the order in which they are verified. The table of permissible exponents is that of Table~\ref{tab:Otable}, the
switch point is $z_0=0.0962$, and the list $\mathcal{D}$ consists of the pairs $(0.666665;\,1)$,
$(0.714284;\,1)$, $(0.749999;\,1)$, $(0.777776;\,2)$, $(0.799999;\,3)$ and $(0.818181;\,7)$. The least value of the left hand
sides minus $b_{j+1}$ in Lemma~\ref{lem:Mverify}(iii), with $D=0$, is $0.00465$, and
$\Psi^\circ(z_0)-\Psi^\circ(\underline{\hat S}_{i_0})-\frac2k$ is $0.00062$; both numbers are rounded
downwards.}\label{tab:Ocase}
\small
\begin{tabular}{@{}rll@{}}
\toprule
$g_i$ & $\vartheta_{i,1},\dots,\vartheta_{i,r_i}$ & moment lines\\
\midrule
4 & $0.054,\ 0.06^{4},\ 0.08^{2},\ 0.097$ & $(54;\,0.11907),\ (56;\,0.01258),\ (58;\,0)$\\
2 & $0.048,\ 0.06^{4},\ 0.08^{2},\ 0.1$ & $(54;\,0.11200),\ (56;\,0.00082),\ (58;\,0)$\\
6 & $0.054,\ 0.06^{4},\ 0.08^{2},\ 0.094$ & $(54;\,0.11149),\ (56;\,0.01123),\ (58;\,0)$\\
10 & $0.051,\ 0.06^{3},\ 0.08^{3},\ 0.1$ & $(54;\,0.20187),\ (56;\,0.02186),\ (58;\,0)$\\
4 & $0.0525,\ 0.06^{3},\ 0.08^{3},\ 0.1$ & $(54;\,0.19881),\ (56;\,0.03093),\ (58;\,0)$\\
6 & $0.054,\ 0.06^{3},\ 0.077,\ 0.08^{2},\ 0.1$ & $(54;\,0.18709),\ (56;\,0.02805),\ (58;\,0)$\\
6 & $0.051^{2},\ 0.057^{4},\ 0.08^{2},\ 0.103$ & $(54;\,0.25885),\ (56;\,0.10690),\ (58;\,0)$\\
6 & $0.051,\ 0.06^{4},\ 0.08^{2},\ 0.103$ & $(54;\,0.13751),\ (56;\,0.03153),\ (58;\,0)$\\
8 & $0.051,\ 0.057^{5},\ 0.08^{2},\ 0.103$ & $(54;\,0.27925),\ (56;\,0.13325),\ (58;\,0)$\\
2 & $0.054,\ 0.057^{4},\ 0.08^{2},\ 0.097$ & $(54;\,0.14138),\ (56;\,0.02839),\ (58;\,0)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:Ocase}
Let the base function be of the kind \textup{(P)}, with the pair $(\Psi^\circ,\tau^\circ)$ formed with the table of
Lemma~\textup{\ref{lem:Otable}} and with the switch point $z_0=0.0962$, let $\mathcal{D}$ be the list of
Table~\textup{\ref{tab:Ocase}}, and for each kind of that table let $B_i^*$ be the minimum of $B_i$ and of the
functions $hy+D$ for its moment lines $(h;D)$. Then the functions $B_i^*$ are admissible. Moreover, with
$\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$ and $\delta=\delta_1=10^{-6}$, the hypotheses of
Theorem~\textup{\ref{thm:Mabs}(ii)} hold for the even numbers $g_i$ of Table~\textup{\ref{tab:Ocase}}, with $s=56$.
Consequently $G(12)\le56$.
\end{corollary}
\begin{proof}
This is proved as Corollary~\ref{cor:Mcases}. For each pair $(d;t)$ of the list one has $\frac12\le d<1$ and
\eqref{eq:Mell} with $e=d/t$, and $\rho_*>\frac1{50}$. Each moment line $(h;D)$ of a kind has $h$ even, $h>2k$,
$h-2>2\lfloor k/2\rfloor+4$ and $(h-2)\vartheta_{i,1}\ge1$, and the inequalities of Lemma~\ref{lem:Mverify}(iii)
hold for this kind alone, with $a=1$, $n_i=h-1$ and $D$, and with the sequence $E_i^*$ that belongs to the lines
that precede it; so Corollary~\ref{cor:Mlines} shows that $B_i^*$ is admissible. The numbers $g_i$ are even, their
sum is $54$, and statement~(iii) of Lemma~\ref{lem:Mverify} holds with $D=0$ for the numbers $a$ and $n_i$ of
statement~\textup{($\beta$)} of Lemma~\ref{lem:Mmoments}; further $s=56\ge2k+1$, $s-2>2\lfloor k/2\rfloor+4$ and
$(s-2)\vartheta_{i,j}\ge1$ for all the exponents, and $k$ is not a power of $2$. The pair $(\Psi^\circ,\tau^\circ)$
is admitted by Lemma~\ref{lem:Ctables}, by Lemma~\ref{lem:Otable}. All these statements, and the condition of
Lemma~\ref{lem:Ccells} for \eqref{eq:Cswitch}, are verified by Part~29 of the program (\S\ref{ss:Oprog}), and the
conclusions of Lemma~\ref{lem:Mverify} hold for all $\delta_0$ and $\varepsilon_2$ that satisfy
\eqref{eq:Aparams} and \eqref{eq:Csmallpar}. Theorem~\ref{thm:Mabs}(ii) gives $G(12)\le56$.
\end{proof}

\begin{remark}\label{rem:Osearch}
The case was found by the search of Remark~\ref{rem:Msearch}, which is not part of the program. In the model of the
search the total $56$ is missed by about $0.003$ with the exponents of \cite{VW2000}, as Remark~\ref{rem:Msearch}
records, and by about $0.0008$ with the exponents of Lemma~\ref{lem:Otable} and the same library of kinds; with a
larger library, obtained by small changes of the exponents of these kinds and of their multiplicities, and
with the pair $(0.818181;\,7)$ added to the list, the model gives $0.0042$, against the number $0.00465$ of
Table~\ref{tab:Ocase}. The pairs $(d;t)$ with $d\ge\frac56$ violate \eqref{eq:Mell} for $k=12$ whatever $t$ is, and
for $d=0.818181$ the smallest admissible $t$ is $7$. The total $55$ is odd, so that Theorem~\ref{thm:Mabs} does not
apply to it; we have not searched for a case of Theorem~\ref{thm:Mmixed} with $55$ variables.
\end{remark}

\subsection{Two primes removed together, and \texorpdfstring{$G(8)\le33$}{G(8) <= 33}}\label{s:appT}
In \S\S\ref{s:appK}--\ref{s:appM} the marked primes are removed one at a time. In \cite{Dav2026c} the first author
also removes two primes of different windows together. The fibre of a pair of primes $p$, $q$ has $(pq)^k$ points; the number of
its points at which the sum is large is bounded as in Lemma~\ref{lem:Kbessel}, by Bessel's inequality, with sums to
moduli $p^aq^b$ whose two primes have different sizes; and the number of the pairs with more than one such point,
which decides the cost of the removal, is bounded by holding one of the two primes fixed and applying Bessel's
inequality across the other, with sums to moduli composed of three primes. In this section we prove these estimates
for the rational integers (Lemmas~\ref{lem:Tbessel} and~\ref{lem:Ttransfer}), and we combine them with a table of
permissible exponents for $k=8$, at even and at real orders, that is computed by the iteration of
\S\ref{ss:Etables} (Lemma~\ref{lem:Ttable}). This gives $G(8)\le33$.

A verification of this bound in the framework of \cite{Dav2026c}, which rests on the mean values for eighth powers
that are computed there, was communicated by the first author to the second. The proof below does not use those
mean values: the smooth Weyl sums enter through the table of Lemma~\ref{lem:Ttable}, through the potential of
Appendix~\ref{s:appC} formed with it and through its moments of real order, and the marked sums through
\S\S\ref{s:appK}--\ref{s:appM} and the estimates of this section. The notation and the conventions of
\S\ref{s:appM} are in force. Besides them, the proofs below use the following statements of
\S\S\ref{s:appK}--\ref{s:appM}: Lemmas~\ref{lem:Kcomplete}, \ref{lem:Ktwo} and~\ref{lem:Kcat} on sums to moduli
composed of two primes, Lemmas~\ref{lem:Kbessel} and~\ref{lem:Ktransfer} on the points of a fibre and the transfer,
Propositions~\ref{prop:Kenv} and~\ref{prop:Kanchor} and Lemmas~\ref{lem:Kgrid}, \ref{lem:Lbase} and~\ref{lem:Lenv} on
the envelopes, and Proposition~\ref{prop:Mminor}, Lemmas~\ref{lem:Mmoments} and~\ref{lem:Mverify},
Corollaries~\ref{cor:Mlines} and~\ref{cor:Mcases} and Theorems~\ref{thm:Mmixed} and~\ref{thm:Mabs} on the cells and
the moments; and, from Appendix~\ref{s:appC}, Lemmas~\ref{lem:Ctables} and~\ref{lem:Ccells}.

\subsubsection{Results}\label{ss:Tresults}
\begin{theorem}\label{thm:Tmain}
One has $G(8)\le33$.
\end{theorem}

The bound before was $G(8)\le34$ (Theorem~\ref{thm:Kmain}), and $G(8)\ge32$. Theorem~\ref{thm:Tmain} follows from
Theorem~\ref{thm:Tmixed} below with the case of Table~\ref{tab:Tcase} (Corollary~\ref{cor:Tcase}); it rests on the
table of Lemma~\ref{lem:Ttable} with its certificates and on Part~31 of the program (\S\ref{ss:Tprog}).

\subsubsection{Permissible exponents for eighth powers}\label{ss:Ttable}
For $k=8$ we use permissible exponents that are smaller than those of \cite{VW2000}, at the even orders and at the
orders in between. They come from the iteration of \S\ref{ss:Etables}, with the steps (a)--(e), run for $k=8$ with
step $\frac14$, first in one sweep over the real orders $u\in[0,36]$, started from the table of \cite{VW2000}, and then
in fourteen sweeps over $u\in[0,44]$, the last of which changed no value by more than $3\cdot10^{-8}$; they are
certified as the tables of that section, on the range $(4,34]$, and so the certificates do not depend on the values
from which the iteration started. Beyond $34$ the values of the table are at least the chords of the entries of \cite{VW2000},
continued with the slope $1$ beyond the last entry, so that they are permissible. The certificates are supplied with
the program in the file \texttt{k8\_certificates.json}, and the checker \texttt{check\_table\_certificates.py} of
\S\ref{ss:Etables} accepts them. There are $83$ certificates; each certified bound is smaller than the value at its
vertex by at least $7.6\cdot10^{-8}$, and step~(e) is used in none of them. So the value of the table at each
multiple of $\frac14$ in $(4,34]$ is a permissible exponent for the moment of that order. The numbers $\lambda_s$ of
Table~\ref{tab:Ttable} with $5\le s\le16$ are the values at $u=2s$, rounded up to multiples of $10^{-7}$; they are
smaller than those of \cite{VW2000} by between $0.00046$ and $0.0093$. For $s=3$ and $s=4$ the values are larger than
those of \cite{VW2000}, by the amount $2\cdot10^{-5}$ by which the values of the file are raised, and for
$17\le s\le20$ they are not smaller; for these $s$ we use the numbers of \cite{VW2000}. The numbers $\mu_u$ of the
table are the values at the orders $u=2s+\frac12$, $2s+1$ and $2s+\frac32$ with $5\le s\le16$, rounded in the same
way, except at $u=\frac{67}2$, where the value exceeds the chord of the table. They are smaller than the chords of the
table by between $0.00037$ and $0.0126$, and so they enter the base function below.

\begin{table}[ht]
\caption{Permissible exponents for $k=8$ (Lemma~\ref{lem:Ttable}): the numbers $\lambda_s$ of \cite{VW2000}, the new
numbers $\lambda_s$, and the numbers $\mu_u$ for the moments of the real orders $u=2s+\frac12$, $2s+1$ and
$2s+\frac32$.}\label{tab:Ttable}
\small
\begin{tabular}{@{}rccccc@{}}
\toprule
$s$ & $\lambda_s$ of \cite{VW2000} & $\lambda_s$, new & $\mu_{2s+1/2}$ & $\mu_{2s+1}$ & $\mu_{2s+3/2}$\\
\midrule
5 & 5.4915710 & 5.4911016 & 5.8261171 & 6.1617889 & 6.5044620\\
6 & 6.8566563 & 6.8550717 & 7.2121794 & 7.5697836 & 7.9343521\\
7 & 8.3105992 & 8.3072707 & 8.6822780 & 9.0598312 & 9.4441489\\
8 & 9.8428621 & 9.8373964 & 10.2324812 & 10.6302847 & 11.0341530\\
9 & 11.4529104 & 11.4453696 & 11.8570833 & 12.2720849 & 12.6925593\\
10 & 13.1283069 & 13.1201660 & 13.5484185 & 13.9794827 & 14.4153411\\
11 & 14.8664781 & 14.8572078 & 15.2993974 & 15.7441425 & 16.1929860\\
12 & 16.6561197 & 16.6469306 & 17.1010889 & 17.5574397 & 18.0172147\\
13 & 18.4901012 & 18.4815216 & 18.9462756 & 19.4126746 & 19.8818738\\
14 & 20.3623532 & 20.3548262 & 20.8282698 & 21.3029399 & 21.7798353\\
15 & 22.2661078 & 22.2596302 & 22.7397831 & 23.2208930 & 23.7037145\\
16 & 24.1891161 & 24.1884287 & 24.6731429 & 25.1585840 & --\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:Ttable}
Let $\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2$, for $5\le s\le16$ let $\lambda_s$ be the new numbers of
Table~\textup{\ref{tab:Ttable}}, and for $s=3$, $4$ and $17\le s\le20$ let $\lambda_s$ be the numbers of
\cite{VW2000}. These numbers are permissible exponents for $k=8$, and they satisfy \textup{(V1)--(V3)} with $S=20$ and
with $T_8=57.90$, which is a rounded-up value of $4u^2/(k-2\Delta_u)$ with $u=7$. Consequently
Lemma~\textup{\ref{lem:Ctables}} applies to them. Moreover, each of the $35$ numbers $\mu_u$ of the table is a
permissible exponent for the moment of order $u$, and $\mu_u\ge u-k$.
\end{lemma}
\begin{proof}
For $5\le s\le16$, and for the numbers $\mu_u$, this follows from the certification described above, which rests on
the argument of \S\ref{ss:Ctables}, since a number that exceeds a permissible exponent is permissible; for the other
$s$ the numbers are permissible by \cite{VW2000}. Part~31 of the program (\S\ref{ss:Tprog}) verifies in exact rational
arithmetic that the table is convex, that \textup{(V1)--(V3)} hold, that $T_8$ is the value $4u^2/(k-2\Delta_u)$
rounded up to two decimals, that $T_8>40$, and that $\mu_u\ge\max\{\frac12u,u-k\}$ for all the numbers $\mu_u$; when
the file of certificates is in its folder, it also checks that the new numbers $\lambda_s$ and the numbers $\mu_u$ are
the values of the file, rounded up to multiples of $10^{-7}$.
\end{proof}

\emph{The base function.} We combine the two base functions of \S\ref{ss:Lkinds}, and admit moments of real order in
the second. Let $\lambda_0,\dots,\lambda_S$ be permissible exponents with nonnegative numbers $\Delta_s$ that satisfy
\textup{(V1)--(V3)}, so that the pair $(\Psi^\circ,\tau^\circ)$ of case~\textup{(P)} can be formed with them, let
$\mathcal{U}$ be a finite set of real numbers $u\ge2$, and for $u\in\mathcal{U}$ let $\mu_u$ be a permissible
exponent for the moment of order $u$ with $\Delta(u):=\mu_u-u+k\ge0$. In the situation of case~\textup{(P)}, with a
switch point $z_0$, let $B^{\mathrm P}_\emptyset(y;\rho)$ be the base function of that case, and put
\begin{equation}\label{eq:TPM}
B_\emptyset(y;\rho):=\min\Bigl\{B^{\mathrm P}_\emptyset(y;\rho),\ \min_{0\le s\le S}\bigl(2s\,y+\rho\,\Delta_s\bigr),\
\min_{u\in\mathcal{U}}\bigl(u\,y+\rho\,\Delta(u)\bigr)\Bigr\}\qquad(y\ge0).
\end{equation}
We call this a base function of the kind \textup{(PM)}. It is a nondecreasing function from $[0,\infty)$ to
$[0,\infty)$, and $B_\emptyset(0;\rho)=0$.

\begin{lemma}\label{lem:Tbase}
Lemma~\textup{\ref{lem:Lbase}} holds for a base function of the kind \textup{(PM)}, under the conditions of
case~\textup{(P)}. Consequently the statements of \S\S\ref{s:appL} and~\ref{s:appM} that are made for the base
functions of the kinds \textup{(P)} and \textup{(M)} hold for one of the kind \textup{(PM)}, under the conditions that
they impose in case~\textup{(P)}.
\end{lemma}
\begin{proof}
The measure in Lemma~\ref{lem:Lbase} is bounded by means of each of the three functions in \eqref{eq:TPM}: by means
of the first two by that lemma, and by means of $u\,y+\rho\,\Delta(u)$ by the proof of case~\textup{(M)}, with the
moment of order $u$ in place of that of order $2s$; indeed the integral of $|g(\beta;Y)|^u$ over $\mathbb{T}$ is
$\ll Y^{\mu_u+\varepsilon'/2}$ when $\eta$ is small, by the definition of a permissible exponent for the moment of
order $u$ in \S\ref{ss:Etables}. The statements of \S\S\ref{s:appL} and~\ref{s:appM} use the base function through
Lemma~\ref{lem:Lbase}, which enters the proof of Lemma~\ref{lem:Lenv}, and, for the numerical verification, through
the sequences $E^{(i)}_\emptyset$ of \S\ref{ss:Lnum}. For the kind \textup{(PM)} we let $E^{(i)}_\emptyset[l]$ be the
least of the two sequences of that section and of the numbers $u\,y_l+\rho^{(i)}_\emptyset\Delta(u)$ with
$u\in\mathcal{U}$, formed with the rounding of that section; for the numbers $u$ that we use, $2u$ is an integer, so
that the products $u\,y_l=2u\cdot l\,2^{-23}$ are floating point numbers and are computed exactly. Then Lemma~\ref{lem:Kgrid} holds for each kind, with the same proof.
\end{proof}

\subsubsection{Sums to moduli composed of several primes}\label{ss:Tsums}
Let $r\in\{1,2,3\}$, let $p_1,\dots,p_r$ be distinct primes exceeding $k$, and let $e=(e_1,\dots,e_r)$ be a vector of
nonnegative integers; put $Q_e:=p_1^{e_1}\cdots p_r^{e_r}$ and $\|e\|:=\max_ie_i$. We say that a polynomial $\psi$
with integer coefficients is \emph{of type} $(D;e)$ if $\psi(x)\equiv u_ix^D\pmod{p_i}$ with $p_i\nmid u_i$ for
every $i$ with $e_i\ge1$. For such a polynomial and an interval $\mathcal{I}$ let $\Sigma(\mathcal{I},\psi)$ be the
sum of $e(\psi(x)/Q_e)$ over the integers $x$ of $\mathcal{I}$ that are prime to every $p_i$ with $e_i\ge1$, and for
$N\ge1$ let $\mathcal{T}_D(N;e)$ be the supremum of $|\Sigma(\mathcal{I},\psi)|$ over the intervals of length at most
$N$ and the polynomials of type $(D;e)$. For $r=2$ these are the numbers $\mathcal{T}_D(N;e_1,e_2)$ of
\S\ref{ss:Ksums}.

Let $0<\rho\le1$ and let $\vartheta_1,\dots,\vartheta_r$ be positive real numbers; in the applications $p_i$ has size
$P^{\vartheta_i}$, and two of the numbers $\vartheta_i$ may be equal. Put $u(e):=e_1\vartheta_1+\dots+e_r\vartheta_r$.
Let
\[
V_0(e):=\begin{cases}\max\bigl\{0,\ \rho-\tfrac12u(e)\bigr\}&\text{if }\|e\|\ge2,\\[2pt]
\max\bigl\{0,\ \min\{\tfrac12u(e),\ \rho-\tfrac12u(e)\}\bigr\}&\text{otherwise,}\end{cases}
\]
and for $l\ge1$ let $V_l(e)$ be the largest of the numbers $V_{l-1}(e)$ and
\begin{equation}\label{eq:TV}
\frac12\min\Bigl\{\rho-u(\sigma),\ \min_{0\le\tau\le e-\sigma}\bigl(u(\tau)+V_{l-1}(e-\sigma-\tau)\bigr)\Bigr\},
\end{equation}
where $\sigma$ runs over the integer vectors with $1\le\sigma_i\le e_i$ when $e_i\ge1$ and $\sigma_i=0$ when $e_i=0$,
and with $u(\sigma)<\rho$, and $\tau$ over the integer vectors with $0\le\tau_i\le e_i-\sigma_i$. We write
$V_l(e;\rho;\vartheta_1,\dots,\vartheta_r)$ when the dependence has to be shown. For $r=2$ and $\vartheta_1=\vartheta_2$
these numbers coincide with the numbers $V_l(e_1,e_2)$ of \S\ref{ss:Ksums}, and one has $V_{l-1}\le V_l$.

\begin{lemma}\label{lem:Tcat}
Let $r\in\{1,2,3\}$, $0<\rho\le1$ and $\vartheta_1,\dots,\vartheta_r>0$. There is a number $\varepsilon_0>0$, depending on
$k$, $\rho$ and the numbers $\vartheta_i$, with the following property. Let $0<\varepsilon\le\varepsilon_0$, let $P$ be
sufficiently large, and let $M_1,\dots,M_r$ and $N$ be real numbers with $P^{\vartheta_i}\le M_i\le
P^{\vartheta_i+\varepsilon}$ and $P^{\rho-\varepsilon}\le N\le P^\rho$. Then, for all distinct primes $p_i\in(M_i,2M_i]$
and all integers $l$, $D$ and $e_1,\dots,e_r$ with $0\le l\le k-2$, $l+2\le D\le k$ and $0\le e_i\le k$,
\[
\mathcal{T}_D(N;e)\le P^{\,\rho-V_l(e)+(rk+3)\varepsilon} .
\]
\end{lemma}
\begin{proof}
The proofs of Lemmas~\ref{lem:Ktwo} and~\ref{lem:Kcat} apply with $r$ primes in place of two. In the analogue of
Lemma~\ref{lem:Ktwo}(i) the complete sum $W(h)$ is a product of $r$ sums of the kind of Lemma~\ref{lem:Kcomplete},
so that $|W(h)|\le k^rQ_e^{1/2}$, and $W(0)=0$ when $\|e\|\ge2$; this gives
$\mathcal{T}_D(N;e)\le k^rQ_e^{1/2}(E(N+1)/Q_e+1+\log Q_e)$, with $E=1$ if $\|e\|\le1$ and $E=0$ otherwise. In
the analogue of Lemma~\ref{lem:Ktwo}(ii) one takes $\Delta:=\prod_ip_i^{\sigma_i}\le N$ and $H:=\lfloor N/\Delta\rfloor$;
for $t\ne0$ the inner sum is a sum of type $(D-1;e-\sigma-\tau)$, where $p_i^{\tau_i}$ is the largest power of $p_i$
that divides both $t$ and $p_i^{e_i-\sigma_i}$, up to the removal of at most $r$ conditions $p_i\nmid x$, each of which
doubles the bound; and there are at most $2H/\prod_ip_i^{\tau_i}$ integers $t$ with $0<|t|<H$ in the class $\tau$.
So
\[
\mathcal{T}_D(N;e)^2\le\frac{3N}H\Bigl(N+1+2^{r+1}H\sum_{0\le\tau\le e-\sigma}
\frac{\mathcal{T}_{D-1}(N;e-\sigma-\tau)}{\prod_ip_i^{\tau_i}}\Bigr).
\]
With $P^{u(e)}\le Q_e\le4^{rk}P^{u(e)+rk\varepsilon}$, the induction on $l$ of Lemma~\ref{lem:Kcat} gives the
assertion, the number $\varepsilon_0$ being chosen so that $(rk+2)\varepsilon_0<\rho-u(\sigma)$ for all the vectors
$\sigma$ with $u(\sigma)<\rho$ and $\|\sigma\|\le k$.
\end{proof}

\emph{Thresholds for two primes.} Let $0<\rho\le1$, and let $\vartheta_1,\vartheta_2>0$ with
$E:=\vartheta_1+\vartheta_2<\rho$; put $\vartheta_\wedge:=\min\{\vartheta_1,\vartheta_2\}$. Let
$\varsigma^{(2)}_1=\varsigma^{(2)}_1(\rho;\vartheta_1,\vartheta_2)$ be the least of the numbers
$V_4(e;\rho;\vartheta_1,\vartheta_2)$ over the vectors $e\in\{0,\dots,k\}^2$ with $u(e)\ge\rho$ (and $\infty$ if there
is none). For an ordering $(\vartheta_a,\vartheta_s)$ of the two numbers, which we call the \emph{active} and the
\emph{spectator} exponent, let $\pi(\rho;\vartheta_a,\vartheta_s)$ be the least of the number
$\rho-\vartheta_a-\frac12k\vartheta_s$ and of the numbers $V_1\bigl((j,j,h);\rho;\vartheta_a,\vartheta_a,\vartheta_s\bigr)$
with $2\le j\le k$ and $0\le h\le k$, and let
\[
\varsigma^{(2)}_2:=\max_{(\vartheta_a,\vartheta_s)}\min\Bigl\{\varsigma_1(\rho,\vartheta_s),\
\varsigma_2(\rho,\vartheta_s),\ \max\bigl\{\rho-\tfrac12k(E+\vartheta_a),\ \pi(\rho;\vartheta_a,\vartheta_s)\bigr\}\Bigr\},
\]
the maximum being over the two orderings, with the thresholds $\varsigma_1$ and $\varsigma_2$ of
\S\ref{ss:Ksums}. For $0<\delta_1\le1$ and $x\ge0$ the \emph{cost} of the pair is
\[
\mathfrak{c}_2(x)=\mathfrak{c}_2(x;\rho,\vartheta_1,\vartheta_2):=\begin{cases}
\max\{0,\,2x-\vartheta_\wedge\}&\text{if }2x\le\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1,\\
2x&\text{if }\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1<2x\le\varsigma^{(2)}_1-\delta_1,\\
\infty&\text{if }2x>\varsigma^{(2)}_1-\delta_1,
\end{cases}
\]
when $x\le\vartheta_\wedge-\delta_1$, and $\mathfrak{c}_2(x):=\infty$ when $x>\vartheta_\wedge-\delta_1$. It is
nondecreasing in $x$.

\subsubsection{The points of the fibres of two primes}\label{ss:Tfibre}
Let $N\ge1$, and let $c:\mathbb{N}\to\mathbb{C}$ be a function with $|c(x)|\le1$ for all $x$ and $c(x)=0$ for $x>N$.
Let $A$ and $A_p$ be as in \S\ref{ss:Kfibre}, and for primes $p\ne q$ let $A_{pq}(\alpha)$ be the sum of
$c(x)e(\alpha x^k)$ over the $x$ that are prime to $pq$. The points $\alpha+g/(pq)^k$ with $g$ modulo $(pq)^k$ form the
\emph{fibre} of $\alpha$ at the pair $(p,q)$.

\begin{lemma}\label{lem:Tbessel}
Let $0<\rho\le1$, let $\vartheta_1,\vartheta_2>0$ with $E=\vartheta_1+\vartheta_2<\rho$, and let $0<\delta_1\le1$.
Let $\varepsilon>0$ be sufficiently small and $P$ sufficiently large in terms of $k$, $\rho$, $\vartheta_1$,
$\vartheta_2$ and $\delta_1$, and let $M_1$, $M_2$ and $N$ satisfy $P^{\vartheta_i}\le M_i\le P^{\vartheta_i+\varepsilon}$
and $P^{\rho-\varepsilon}\le N\le P^\rho$. Let $\alpha$ and $x\ge0$ be real numbers, put $T:=\frac14P^{\rho-x}$, and
let $\Gamma$ be a set of triples $(p,q,\xi)$, where $p\in(M_1,2M_1]$ and $q\in(M_2,2M_2]$ are primes and
$\xi=g/(pq)^k$ with an integer $g$, $1\le g<(pq)^k$, such that
\[
|A_{pq}(\alpha+\xi)|\ge T\quad\text{and}\quad|A_{pq}(\alpha)|\le5T\qquad\text{for all }(p,q,\xi)\in\Gamma .
\]
\textup{(i)} If $2x\le\varsigma^{(2)}_1-\delta_1$ and all the triples of $\Gamma$ have the same primes $p$ and $q$,
then $\#\Gamma\le P^{2x+\varepsilon}$.

\textup{(ii)} Suppose that $x\le\vartheta_\wedge-\delta_1$, that
$2x\le\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1$ and that $|A(\alpha)|\le4T$. Then
$\#\Gamma\le P^{2x+E-\vartheta_\wedge+3\varepsilon}$.
\end{lemma}
\begin{proof}
For $\xi=g/(pq)^k$ write $\xi\equiv\xi_p+\xi_q\pmod1$ with $\xi_p=g_1/p^k$ and $\xi_q=g_2/q^k$, and let $a(\xi)$ and
$b(\xi)$ be the exact powers of $p$ and $q$ in the denominators of $\xi_p$ and $\xi_q$ in lowest terms. For a set
$\Xi$ of numbers $\xi$ belonging to one pair $(p,q)$ let $\mathcal{G}(\Xi)$ be the matrix with the entries
$\gamma(\xi-\xi')$, where $\gamma(\beta)$ is the sum of $e(\beta x^k)$ over the $x\le N$ that are prime to $pq$.

\emph{(a) The operator norm for one pair.} Let $\Xi$ be a set of numbers $g/(pq)^k$ with at most
$P^{\varsigma^{(2)}_1-\delta_1/2}$ elements. We show that $\mathcal{G}(\Xi)$ has norm at most $c_kN$, with a constant
$c_k$. Let $\mathcal{G}=\mathcal{G}_{\rm s}+\mathcal{G}_{\rm l}$, where $\mathcal{G}_{\rm s}$ keeps the entries for
which the denominator $Q$ of $\xi-\xi'$ satisfies $Q\le N$. An entry of $\mathcal{G}_{\rm l}$ has $Q=p^aq^b$ with
$(a,b)\in\{0,\dots,k\}^2$ and $M_1^aM_2^b<Q$; as $N\ge P^{\rho-\varepsilon}$ this gives
$u(a,b)>\rho-(2k+1)\varepsilon$, and for small $\varepsilon$ this implies $u(a,b)\ge\rho$, because $u$ takes finitely
many values. Such an entry is a sum $\Sigma(\mathcal{I},\psi)$ with $\psi$ of type $(k;(a,b))$, up to the removal
of the condition $p\nmid x$ or $q\nmid x$ when $a=0$ or $b=0$, which doubles the bound, as in the proof of
Lemma~\ref{lem:Ktwo}(ii); so by Lemma~\ref{lem:Tcat} with $l=4$ it is at most
$P^{\rho-\varsigma^{(2)}_1+(2k+4)\varepsilon}$ in modulus. So the rows of $\mathcal{G}_{\rm l}$ have sums at most
$P^{\rho-\delta_1/2+(2k+4)\varepsilon}\le N$, when $\varepsilon$ is small. For a
divisor $q'$ of $(pq)^k$ let $\mathcal{G}_{q'}$ be the matrix with the entries $\gamma(\xi-\xi')$ when $q'(\xi-\xi')$ is an
integer and $0$ otherwise. By M\"obius inversion over the divisors of $(pq)^k$, the matrix $\mathcal{G}_{\rm s}$ is a
sum of at most $4(k+1)^2$ matrices $\pm\mathcal{G}_{q'}$ with $q'\le N$. Each $\mathcal{G}_{q'}$ is block diagonal, its
blocks belonging to the classes of $\Xi$ modulo $q'^{-1}\mathbb{Z}$, and for a vector $(v_\xi)$ supported on one
class $\xi_0+q'^{-1}\mathbb{Z}$ the quadratic form is
\[
\sum_{\substack{x\le N\\(x,pq)=1}}\Bigl|\sum_\xi v_\xi\,e\bigl((\xi-\xi_0)x^k\bigr)\Bigr|^2\le
k^2\Bigl(\frac N{q'}+1\Bigr)q'\sum_\xi|v_\xi|^2\le2k^2N\sum_\xi|v_\xi|^2,
\]
because the inner sum depends only on $x^k$ modulo $q'$, each class of units modulo $q'$ contains the $k$th powers of
at most $k^2$ classes of units, and orthogonality modulo $q'$ applies. This proves (a).

\emph{(i)} Let $\Gamma$ be as in (i), with the pair $(p,q)$, and let $\Xi$ be a subset of the set of its numbers
$\xi$ with $\#\Xi\le P^{\varsigma^{(2)}_1-\delta_1/2}$. Choose $v_\xi$ of modulus $1$ with
$v_\xi A_{pq}(\alpha+\xi)=|A_{pq}(\alpha+\xi)|$. Then, by Cauchy's inequality and (a),
\[
T\,\#\Xi\le\sum_{\substack{x\le N\\(x,pq)=1}}c(x)e(\alpha x^k)\sum_\xi v_\xi e(\xi x^k)\le
N^{1/2}\bigl(c_kN\,\#\Xi\bigr)^{1/2},
\]
so that $\#\Xi\le c_kN^2/T^2\le16c_kP^{2x}$. As $2x\le\varsigma^{(2)}_1-\delta_1$, this is less than
$P^{\varsigma^{(2)}_1-\delta_1/2}$ for large $P$; so $\Gamma$ itself has at most $16c_kP^{2x}$ elements, and this is
at most $P^{2x+\varepsilon}$.

\emph{(ii)} Let $(\vartheta_a,\vartheta_s)$ be an ordering at which the maximum in the definition of
$\varsigma^{(2)}_2$ is attained, and write $p$ for the prime of size $P^{\vartheta_a}$ and $q$ for that of size
$P^{\vartheta_s}$ (so that the roles of the two intervals may be exchanged); let $M_a$ and $M_s$ be the corresponding
numbers $M_i$. The hypotheses give $2x\le\varsigma_1(\rho,\vartheta_s)-\delta_1$,
$2x\le\varsigma_2(\rho,\vartheta_s)-\delta_1$ and
$2x\le\max\{\rho-\frac12k(E+\vartheta_a),\pi(\rho;\vartheta_a,\vartheta_s)\}-\delta_1$. As
$x\le\vartheta_\wedge-\delta_1$, at most $N/p+N/q\le\frac1{16}T$ integers up to $N$ are divisible by $p$ or $q$, for
large $P$, so that $|A_q-A_{pq}|\le\frac1{16}T$ and $|A-A_q|\le\frac1{16}T$ at every point. We divide $\Gamma$ into
three parts.

\emph{The triples with $\xi_p=0$.} Then $\alpha+\xi=\alpha+\xi_q$ with $\xi_q\ne0$, and
$|A_q(\alpha+\xi_q)|\ge\frac{15}{16}T$, while $|A_q(\alpha)|\le|A(\alpha)|+\frac1{16}T\le\frac{65}{16}T$. We apply
Lemma~\ref{lem:Kbessel} to the prime $q$, to the set of the pairs $(q,\xi_q)$ that occur, with $\frac{15}{16}T$ in
place of $T$, with $x+\log\frac{16}{15}/\log P$ in place of $x$ and with $\frac12\delta_1$ in place of $\delta_1$; its
hypotheses hold for large $P$, since $\frac{65}{16}T\le8\cdot\frac{15}{16}T$. It shows that there are at most
$100k^2(16N/(15T))^2\le P^{2x+\varepsilon/3}$ of these pairs. Each of them occurs for at most $2M_a\le2P^{\vartheta_a+\varepsilon}$ primes $p$; so this part has at most
$P^{2x+\vartheta_a+2\varepsilon}$ elements.

\emph{Centred rows.} For a triple with $\xi_p\ne0$ let $c_\xi$ be the mean of $e(\xi_px^k)$ over the units $x$ modulo
$p$ if $a(\xi)=1$, and $c_\xi:=0$ if $a(\xi)\ge2$; then $|c_\xi|\le2kp^{-1/2}$ by Lemma~\ref{lem:Kcomplete}. On the
integers $x\le N$ put $w_\xi(x):=e(\xi x^k)-c_\xi\,e(\xi_qx^k)$ if $(x,pq)=1$, and $w_\xi(x):=0$ otherwise, and
$L_\xi:=\sum_xc(x)e(\alpha x^k)w_\xi(x)=A_{pq}(\alpha+\xi)-c_\xi A_{pq}(\alpha+\xi_q)$.

\emph{Large centring terms.} Consider the triples with $\xi_p\ne0$ and $|c_\xi A_{pq}(\alpha+\xi_q)|\ge\frac12T$.
For them $a(\xi)=1$, and, as $|c_\xi|\le2kp^{-1/2}$ and $p>M_a$,
one has $|A_{pq}(\alpha+\xi_q)|\ge T'$, where $T':=T\,M_a^{1/2}/(4k)$ does not depend on the triple. As $T'>5T$ for
large $P$, we have $\xi_q\ne0$, and $|A_q(\alpha+\xi_q)|\ge T'-\frac1{16}T\ge\frac12T'$, while
$|A_q(\alpha)|\le\frac{65}{16}T\le8\cdot\frac12T'$. As $\frac12T'\ge T=\frac14P^{\rho-x}$, Lemma~\ref{lem:Kbessel}
applies to the prime $q$ with $\frac12T'$ in place of $T$ and with the same $x$; it bounds the number of the pairs
$(q,\xi_q)$ that occur by $100k^2(2N/T')^2$. Since $N\le P^\rho$ and $M_a\ge P^{\vartheta_a}$, one has
$2N/T'\le32k\,P^{x-\vartheta_a/2}$, and so there are at most $P^{2x-\vartheta_a+\varepsilon/3}$ of these pairs. For each of them there are at most $2M_a$ primes $p$ and
$p-1<2M_a$ numbers $\xi_p$ of level~$1$; so this part has at most $P^{2x+\vartheta_a+5\varepsilon/2}$ elements.

\emph{The remaining triples.} For them $|L_\xi|\ge\frac12T$. Fix $q$ and an integer $j$ with $1\le j\le k$, and let
$\Gamma_{q,j}$ be the set of the remaining triples with this $q$ and with $a(\xi)=j$. We apply the argument of
Lemma~\ref{lem:Kbessel} to the vectors $w_\xi$, $(p,q,\xi)\in\Gamma_{q,j}$: if $\Lambda$ is the norm of the matrix of the
inner products $\langle w_\xi,w_{\xi'}\rangle$, then $\frac14T^2\#\Gamma_{q,j}\le N\Lambda$, and $\Lambda$ is at most the
largest norm $\Lambda_1$ of the blocks formed by the triples with the same $p$, plus $\#\Gamma_{q,j}$ times the largest
modulus $\Lambda_2$ of the entries between triples with different primes $p\ne p'$.

For the blocks, let $\Xi$ be the set of the numbers $\xi$ of the triples of $\Gamma_{q,j}$ with a given $p$; by (i),
which applies because $2x\le\varsigma^{(2)}_1-\delta_1$, it has at most $P^{2x+\varepsilon}$ elements, and so has the
set $\Xi_q$ of the numbers $\xi_q$ with $\xi\in\Xi$. For a vector $(v_\xi)$ we have
\[
\Bigl\|\sum_\xi v_\xi w_\xi\Bigr\|^2\le2\Bigl\|\sum_\xi v_\xi e_\xi\Bigr\|^2
+2\Bigl\|\sum_{\eta\in\Xi_q}\Bigl(\sum_{\xi_q=\eta}v_\xi c_\xi\Bigr)e_\eta\Bigr\|^2,
\]
where $e_\beta(x):=e(\beta x^k)$ on the $x\le N$ prime to $pq$. The first term is at most $2c_kN\|v\|^2$ by (a). In
the second, the inner sum is at most $(\sum_{\xi_q=\eta}|v_\xi|^2)^{1/2}(\sum|c_\xi|^2)^{1/2}$, where the second sum,
over the $p-1$ numbers $\xi_p$ of level~$1$, is at most $4k^2$; and the matrix of the vectors $e_\eta$,
$\eta\in\Xi_q$, has norm at most $c_kN$, by the argument of (a) for the single prime $q$: as
$2x\le\varsigma_1(\rho,\vartheta_s)-\delta_1$, the entries with denominators $q^b>N$, which are sums of type $(k;b)$
for the prime $q$ up to the removal of the condition $p\nmid x$, are at most $P^{\rho-\varsigma_1(\rho,\vartheta_s)+(k+2)\varepsilon}$
in modulus, by Lemma~\ref{lem:Ktwo}(i), as in the proof of Lemma~\ref{lem:Kbessel}. Hence $\Lambda_1\le10k^2c_kN$.

For the entries, let $(p,q,\xi)$ and $(p',q,\xi')$ lie in $\Gamma_{q,j}$ with $p\ne p'$, and let $h$ be the exact power of
$q$ in the denominator of $\xi_q-\xi'_q$. If $j\ge2$, the entry is the sum of $e((\xi-\xi')x^k)$ over the $x\le N$
prime to $pp'q$, which is a sum $\Sigma(\mathcal{I},\psi)$ with $\psi$ of type $(k;(j,j,h))$ for the primes $p,p',q$,
up to the removal of the condition $q\nmid x$ when $h=0$; by Lemma~\ref{lem:Tcat} with $r=3$ and $l=1$ it is at most
$P^{\rho-V_1((j,j,h))+(3k+4)\varepsilon}$ in modulus. If
$j=1$, the function $w_\xi\overline{w_{\xi'}}$ is the restriction to $[1,N]$ of a function of period $pp'q^{\max\{h,1\}}$
whose finite Fourier coefficients are, by the Chinese remainder theorem, products of a coefficient of
$(e(\xi_px^k)-c_\xi)\mathbf 1_{p\nmid x}$ modulo $p$, of one of $\overline{(e(\xi'_{p'}x^k)-c_{\xi'})}\mathbf
1_{p'\nmid x}$ modulo $p'$, and of one of the function $e((\xi_q-\xi'_q)x^k)\mathbf 1_{q\nmid x}$ modulo
$q^{\max\{h,1\}}$. The first two vanish at the frequency $0$ and are at most $2kp^{-1/2}$ and $2kp'^{-1/2}$ in
modulus, and the third is at most $kq^{-h/2}$ if $h\ge1$ and at most $1$ if $h=0$, by Lemma~\ref{lem:Kcomplete}. As
in the last step of the proof of Lemma~\ref{lem:Kbessel} the entry is at most
$P^{\vartheta_a+\frac12k\vartheta_s+(2k+1)\varepsilon}=P^{\rho-(\rho-\vartheta_a-\frac12k\vartheta_s)+(2k+1)\varepsilon}$ in
modulus, since $h\le k$ and $k\ge2$. In both cases, for any $j$ and $h$, the same entry is also at most
$P^{\frac12k(E+\vartheta_a)+(2k+1)\varepsilon}$, by completion to the modulus $p^jp'^jq^{\max\{h,1\}}$ as in
Lemma~\ref{lem:Ktwo}(i). By the definition of $\pi$ we obtain $\Lambda_2\le P^{\rho-2x-\delta_1+(3k+4)\varepsilon}$,
and so $N\Lambda_2\le\frac18T^2$ for small $\varepsilon$.

Hence $\frac14T^2\#\Gamma_{q,j}\le N\Lambda_1+\frac18T^2\#\Gamma_{q,j}$, and $\#\Gamma_{q,j}\le8N\Lambda_1/T^2\le
P^{2x+\varepsilon/3}$. Summing over the $k$ numbers $j$ and the at most $2M_s$ primes $q$, we find that the remaining
triples number at most $P^{2x+\vartheta_s+2\varepsilon}$. Adding the three parts, and noting that
$\max\{\vartheta_a,\vartheta_s\}=E-\vartheta_\wedge$, we obtain~(ii).
\end{proof}

\subsubsection{The transfer for two primes}\label{ss:Ttransfer}
\begin{lemma}\label{lem:Ttransfer}
Let $0<\rho\le1$, let $\vartheta_1,\vartheta_2>0$ with $E=\vartheta_1+\vartheta_2<\rho$, let $0<\delta_1\le1$, and
let $C$ be a nondecreasing function from $[0,\infty)$ to $[0,\infty)$. Let $\varepsilon>0$ be sufficiently small and $P$
sufficiently large in terms of $k$, $\rho$, $\vartheta_1$, $\vartheta_2$ and $\delta_1$, let $M_1$, $M_2$ and $N$ be as
in Lemma~\textup{\ref{lem:Tbessel}}, and let $\mathcal{P}_1$ and $\mathcal{P}_2$ be sets of primes in $(M_1,2M_1]$ and
$(M_2,2M_2]$. For $p\in\mathcal{P}_1$ and $q\in\mathcal{P}_2$ let $c_{pq}:\mathbb{N}\to\mathbb{C}$ be a function with
$|c_{pq}(z)|\le1$ for all $z$ and $c_{pq}(z)=0$ for $z>N/(pq)$, put $G_{pq}(\beta):=\sum_zc_{pq}(z)e(\beta z^k)$, and
suppose that
\[
\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |G_{pq}(\beta)|\ge P^{\rho-E-v}\bigr\}\le
P^{-k(\rho-E)+C(v)+\varepsilon}\qquad(v\ge0,\ p\in\mathcal{P}_1,\ q\in\mathcal{P}_2).
\]
Let $F(\alpha):=\sum_{p,q}G_{pq}((pq)^k\alpha)$, and let $c$, $A$ and $A_{pq}$ be as in \S\textup{\ref{ss:Tfibre}}. Let
$x,y\ge0$, and let $\mathfrak{T}$ be a measurable set of $\alpha\in\mathbb{T}$ such that
\[
\tfrac12P^{\rho-x}<|A(\alpha)|\le P^{\rho-x},\quad|F(\alpha)|\ge P^{\rho-y},\quad
|A(\alpha)-A_{pq}(\alpha)|\le\tfrac14P^{\rho-x}\ \ (p\in\mathcal{P}_1,\ q\in\mathcal{P}_2)
\]
for all $\alpha\in\mathfrak{T}$. Then
\[
\operatorname{meas}\mathfrak{T}\le P^{-k\rho+C^\sharp(y+7\varepsilon)+\mathfrak{c}_2(x;\rho,\vartheta_1,\vartheta_2)
+8\varepsilon}.
\]
\end{lemma}
\begin{proof}
We may suppose that $\mathfrak{c}_2(x)<\infty$, so that $x\le\vartheta_\wedge-\delta_1$ and
$2x\le\varsigma^{(2)}_1-\delta_1$, and, as in the proof of Lemma~\ref{lem:Ktransfer}, that $y\le k$. Put
$T:=\frac14P^{\rho-x}$; each point of $\mathfrak{T}$ satisfies $T\le|A_{pq}|\le5T$ and $|A|\le4T$. For
$\alpha\in\mathfrak{T}$ and a pair $(p,q)\in\mathcal{P}_1\times\mathcal{P}_2$ let $\mu_{pq}(\alpha)$ be the number of
the residues $g$ modulo $(pq)^k$ for which $\alpha+g/(pq)^k$ belongs to $\mathfrak{T}$. Thus $\mu_{pq}(\alpha)\ge1$,
and $\mu_{pq}$ is constant on the points of a fibre at $(p,q)$ that lie in $\mathfrak{T}$.

\emph{The number of points in a fibre.} Lemma~\ref{lem:Tbessel}(i), applied to the points of the fibre at $(p,q)$
other than $\alpha$ that lie in $\mathfrak{T}$, gives $\mu_{pq}(\alpha)\le1+16c_kP^{2x}\le P^{2x+\varepsilon}$ for
$\alpha\in\mathfrak{T}$ and all pairs. When $2x\le\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1$, part~(ii) of
that lemma, applied to all the pairs at once, gives
\[
\sum_{p,q}\bigl(\mu_{pq}(\alpha)-1\bigr)\le P^{2x+E-\vartheta_\wedge+3\varepsilon}\qquad(\alpha\in\mathfrak{T}).
\]

\emph{Classes.} Let $\alpha\in\mathfrak{T}$. There are at most $M_1M_2\le P^{E+2\varepsilon}$ pairs $(p,q)$, and
for each of them $|G_{pq}((pq)^k\alpha)|$ is at most $N/(pq)$, which is less than $N/(M_1M_2)$. For integers
$i,l\ge0$ let $\mathcal{P}_{i,l}(\alpha)$ be the set of the pairs $(p,q)$ with
\begin{gather*}
2^{-i-1}N/(M_1M_2)<|G_{pq}((pq)^k\alpha)|\le2^{-i}N/(M_1M_2)\qquad\text{and}\\
2^l\le\mu_{pq}(\alpha)<2^{l+1}.
\end{gather*}
The pairs at which $|G_{pq}((pq)^k\alpha)|$ does not exceed $P^{\rho-y}/(4M_1M_2)$ contribute at most
$\frac12P^{\rho-y}$ to $F(\alpha)$. The other pairs lie in classes with $2^i<4P^y$ and $2^l\le P^{2x+\varepsilon}$,
and when $P$ is large there are at most $\Lambda:=8k(k+1)(\log P)^2$ such classes. So there is a class with
\[
\#\mathcal{P}_{i,l}(\alpha)\cdot2^{-i}N/(M_1M_2)\ge P^{\rho-y}/(2\Lambda),\quad\text{and then}\quad
\#\mathcal{P}_{i,l}(\alpha)\ge2^iP^{E-y}/(2\Lambda),
\]
since $M_1M_2\ge P^E$ and $N\le P^\rho$. Let $\mathfrak{T}_{i,l}$ be the set of the $\alpha\in\mathfrak{T}$ for which
this holds; these sets cover $\mathfrak{T}$. Write $2^i=P^v$ and $2^l=P^\lambda$. As
$\#\mathcal{P}_{i,l}(\alpha)\le P^{E+2\varepsilon}$, the set $\mathfrak{T}_{i,l}$ is empty unless $v\le
y+3\varepsilon$, and by the first bound for $\mu_{pq}$ it is empty unless $\lambda\le2x+\varepsilon$. If $l\ge1$, then
$\mu_{pq}(\alpha)-1\ge2^{l-1}$ for $(p,q)\in\mathcal{P}_{i,l}(\alpha)$; so, by the second bound, when
$2x\le\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1$ and $l\ge1$ the set $\mathfrak{T}_{i,l}$ is empty unless
$v+\lambda\le2x-\vartheta_\wedge+y+4\varepsilon$.

\emph{Incidences.} The integral over $\mathfrak{T}_{i,l}$ of $\#\mathcal{P}_{i,l}(\alpha)$ is at least
$\operatorname{meas}(\mathfrak{T}_{i,l})\,2^iP^{E-y}/(2\Lambda)$. On the other hand it is at most the sum over the
pairs $(p,q)$ of the measure of the set of the $\alpha\in\mathfrak{T}$ with $(p,q)\in\mathcal{P}_{i,l}(\alpha)$. For a
function $\chi$ of period $1$ the integral of $\chi$ over $\mathbb{T}$ is the integral over $\beta\in\mathbb{T}$ of
the mean of $\chi$ over the $(pq)^k$ points $\alpha$ with $(pq)^k\alpha\equiv\beta\pmod1$, which form a fibre at
$(p,q)$. In such a fibre the number of the points $\alpha\in\mathfrak{T}$ with $\mu_{pq}(\alpha)<2^{l+1}$ is less than
$2^{l+1}$, and $G_{pq}((pq)^k\alpha)=G_{pq}(\beta)$ at all its points. Hence the measure in question is at most
\[
(pq)^{-k}\,2^{l+1}\operatorname{meas}\bigl\{\beta\in\mathbb{T}:\ |G_{pq}(\beta)|>2^{-i-1}N/(M_1M_2)\bigr\}\le
P^{-kE}\,2^{l+1}\,P^{-k(\rho-E)+C(v+4\varepsilon)+\varepsilon},
\]
by the hypothesis of the lemma, because $2^{-i-1}N/(M_1M_2)\ge P^{\rho-E-v-4\varepsilon}$. We sum over the at most
$P^{E+2\varepsilon}$ pairs and compare the two bounds:
\[
\operatorname{meas}\mathfrak{T}_{i,l}\le4\Lambda\,P^{-k\rho+\mathfrak{e}+3\varepsilon},\qquad
\mathfrak{e}:=y-v+\lambda+C(v+4\varepsilon).
\]

\emph{The exponent.} Put $C^*:=C^\sharp(y+7\varepsilon)$. Since $0\le v+4\varepsilon\le y+7\varepsilon$, the
definition of $C^\sharp$ gives
\[
C(v+4\varepsilon)+(k+1)(y+3\varepsilon-v)\le C^*,
\]
and $y+3\varepsilon-v\ge0$. So $\mathfrak{e}\le C^*+\lambda$, and as $\lambda\le2x+\varepsilon$ this is at most
$C^*+\mathfrak{c}_2(x)+\varepsilon$ in the second case of the definition of $\mathfrak{c}_2$. Now let
$2x\le\min\{\varsigma^{(2)}_1,\varsigma^{(2)}_2\}-\delta_1$. If $l=0$, then $\lambda=0$ and $\mathfrak{e}\le C^*$.
Let $l\ge1$. If $y-v\ge\vartheta_\wedge$, then $\lambda\le2x+\varepsilon$ and the inequality
$y-v\le(k+1)(y+3\varepsilon-v)-k\vartheta_\wedge$ give $\mathfrak{e}\le C^*+2x-\vartheta_\wedge+\varepsilon$. If
$y-v<\vartheta_\wedge$, then the bound for $v+\lambda$ above gives
\[
\mathfrak{e}\le C(v+4\varepsilon)+2(y-v)+2x-\vartheta_\wedge+4\varepsilon\le C^*+2x-\vartheta_\wedge+4\varepsilon .
\]
In all cases $\mathfrak{e}\le C^*+\mathfrak{c}_2(x)+4\varepsilon$. There are at most $\Lambda$ pairs $(i,l)$, and
$4\Lambda^2\le P^\varepsilon$ for large $P$. The lemma follows.
\end{proof}

\subsubsection{Envelopes with pairs, and the theorem}\label{ss:Tenv}
In the situation of \S\ref{ss:Lkinds}, with the kinds and a base function, we define for each kind $i$ the envelopes
$\widetilde B^{(i)}_{\emptyset}:=B^{(i)}_\emptyset$ and, for nonempty $\mathcal{S}\subseteq\{1,\dots,r_i\}$,
\begin{multline*}
\widetilde B^{(i)}_{\mathcal{S}}(y):=\min\Bigl\{\min_{j\in\mathcal{S}}\Bigl(\widetilde B^{(i)\sharp}_{\mathcal{S}\setminus\{j\}}(y)
+\mathfrak{c}\bigl(y;\rho^{(i)}_{\mathcal{S}},\vartheta_{i,j}\bigr)\Bigr),\\
\min_{\{j,j'\}\subseteq\mathcal{S}}\Bigl(\widetilde B^{(i)\sharp}_{\mathcal{S}\setminus\{j,j'\}}(y)
+\mathfrak{c}_2\bigl(y;\rho^{(i)}_{\mathcal{S}},\vartheta_{i,j},\vartheta_{i,j'}\bigr)\Bigr)\Bigr\},
\end{multline*}
the second minimum being over the sets of two distinct elements of $\mathcal{S}$; these functions are nondecreasing,
with values in $[0,\infty]$, and $\widetilde B^{(i)}_{\mathcal{S}}\le B^{(i)}_{\mathcal{S}}$. We put
$\widetilde B_i:=\widetilde B^{(i)}_{\{1,\dots,r_i\}}$, $\widetilde B_{i,(j)}:=\widetilde
B^{(i)}_{\{1,\dots,r_i\}\setminus\{j\}}$ and $\widetilde B_{i,(j,j')}:=\widetilde
B^{(i)}_{\{1,\dots,r_i\}\setminus\{j,j'\}}$.

\begin{lemma}\label{lem:Tenv}
Lemma~\textup{\ref{lem:Lenv}} remains true with the functions $\widetilde B_i$ and $\widetilde B_{i,(j)}$ in place of
$B_i$ and $B_{i,(j)}$. Moreover, under its hypotheses, let $j\ne j'$ and $0\le x\le\min\{\vartheta_{i,j},\vartheta_{i,j'}\}$
and $y\ge0$; then the set of the $\alpha\in\mathbb{T}$ with
\[
\tfrac12P^{1-x}<|\mathscr{F}(\alpha)|\le P^{1-x}\qquad\text{and}\qquad|F_i(\alpha)|\ge P^{1-y}
\]
has measure at most $P^{-k+\widetilde B^\sharp_{i,(j,j')}(y+\varepsilon')+\mathfrak{c}_2(x;1,\vartheta_{i,j},\vartheta_{i,j'})
+\varepsilon'}$.
\end{lemma}
\begin{proof}
The proofs of Propositions~\ref{prop:Kenv} and~\ref{prop:Kanchor}, in the form in which they are used for
Lemma~\ref{lem:Lenv}, apply to the new envelopes: in the inductive step, for a pair $\{j,j'\}\subseteq\mathcal{S}$ the
identity \eqref{eq:Krec}, applied twice, gives
$F^{(i)}_{\mathcal{S}}(\beta;Y)=\sum_{p\in\mathcal{P}_{i,j}}\sum_{q\in\mathcal{P}_{i,j'}}
F^{(i)}_{\mathcal{S}\setminus\{j,j'\}}((pq)^k\beta;Y/(pq))$, and Lemma~\ref{lem:Ttransfer} takes the place of
Lemma~\ref{lem:Ktransfer}, with $M_1=M_{i,j}$, $M_2=M_{i,j'}$, $N=Y$ and the function $C$ that the inductive
hypothesis provides for $\mathcal{S}\setminus\{j,j'\}$; the numbers $Y/(pq)$ lie in the range for that set, as in
the proof of Lemma~\ref{lem:Lenv}, and the shifts $7\varepsilon$ and $8\varepsilon$ are absorbed as the shifts of
Lemma~\ref{lem:Ktransfer} are. When $F$ itself is the anchor, the integers up to $Y$ that are divisible by $p$ or $q$
contribute at most $Y/p+Y/q\le\frac14P^{\rho-y}$ when $y\le\vartheta_\wedge-\delta_1$ and $P$ is large, and otherwise
$\mathfrak{c}_2(y)=\infty$. For the last assertion the anchor is $\mathscr{F}$, with $\rho=1$ and $N=P$, as in the proof
of Proposition~\ref{prop:Kanchor}.
\end{proof}

We extend the definition of the number $\mathfrak{b}^*(x;y)$ of \S\ref{ss:Mcells}: let
$\widetilde{\mathfrak b}^*(x;y)$ be the least of the numbers in \textup{(c1)--(c4)}, formed with functions
$B_i^*$ that are admissible for the envelopes $\widetilde B_i$ (that is, with $\widetilde B_i$ in place of $B_i$ in
the definition of admissibility) and with $\widetilde B^\sharp_{i,(j)}$ in place of $B^\sharp_{i,(j)}$ in
\textup{(c2)}, and of the numbers
\begin{enumerate}
\item[\textup{(c2$'$)}] $\widetilde B^\sharp_{i,(j,j')}(y_i)+\mathfrak{c}_2(x;1,\vartheta_{i,j},\vartheta_{i,j'})$ for
those $i$ and $j\ne j'$ for which $x\le\min\{\vartheta_{i,j},\vartheta_{i,j'}\}$.
\end{enumerate}

\begin{theorem}\label{thm:Tmixed}
Proposition~\textup{\ref{prop:Mminor}}, Lemma~\textup{\ref{lem:Mmoments}}, Corollary~\textup{\ref{cor:Mlines}} and
Theorems~\textup{\ref{thm:Mmixed}} and~\textup{\ref{thm:Mabs}} remain true with the envelopes $\widetilde B_i$ in place
of $B_i$ and with $\widetilde{\mathfrak b}^*$ in place of $\mathfrak{b}^*$.
\end{theorem}
\begin{proof}
These statements use the envelopes only through Lemma~\ref{lem:Lenv} and the cell bound \eqref{eq:Mcell}, and the
latter, for the numbers in \textup{(c1)} and \textup{(c2)}, through Lemma~\ref{lem:Lenv}. By Lemma~\ref{lem:Tenv} these
hold for the new envelopes, and the last assertion of that lemma gives \eqref{eq:Mcell} for the numbers in
\textup{(c2$'$)}, as the second assertion of Lemma~\ref{lem:Lenv} gives it for those in \textup{(c2)}.
\end{proof}

\subsubsection{The case}\label{ss:Tcase}
The conditions are verified as in \S\ref{ss:Mnum}. For each kind $i$ the sequences $E^{(i)}_{\mathcal{S}}$ are
formed as in \S\ref{ss:Lnum}, with the base function of the kind \textup{(PM)} (Lemma~\ref{lem:Tbase}), except that for
nonempty $\mathcal{S}$ the number $E^{(i)}_{\mathcal{S}}[l]$ is the least of the numbers
$E^{(i)\sharp}_{\mathcal{S}\setminus\{j\}}[l]+\mathfrak{c}(y_l;\rho^{(i)}_{\mathcal{S}},\vartheta_{i,j})$ and
$E^{(i)\sharp}_{\mathcal{S}\setminus\{j,j'\}}[l]+\mathfrak{c}_2(y_l;\rho^{(i)}_{\mathcal{S}},\vartheta_{i,j},\vartheta_{i,j'})$,
rounded upwards, with $\infty$ for an infinite cost; the case of the definition of $\mathfrak{c}_2$ that applies at
$y_l$ is decided in rational arithmetic. As $\mathfrak{c}_2$ is nondecreasing, Lemma~\ref{lem:Kgrid} holds for these
sequences and the envelopes $\widetilde B^{(i)}_{\mathcal{S}}$, with the same proof. We write $E_{i,(j,j')}$ for the
sequence that belongs to $\widetilde B_{i,(j,j')}$.

\begin{lemma}\label{lem:Tverify}
Lemma~\textup{\ref{lem:Mverify}} remains true for the envelopes $\widetilde B_i$, the numbers
$\widetilde{\mathfrak b}^*$ and these sequences, when the numbers
$Y\bigl(E^\sharp_{i,(j',j'')},\,b_j-\mathfrak{c}_2(u;1,\vartheta_{i,j'},\vartheta_{i,j''})\bigr)$, for those
$j'\ne j''$ for which $\mathfrak{c}_2(u;1,\vartheta_{i,j'},\vartheta_{i,j''})<\infty$, are added to the numbers of which
$Y^{(i)}_j(u)$ is the largest.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:Mverify} each of the numbers in \textup{(c1)--(c4)} and \textup{(c2$'$)} is at least
$b_j$. Let $u_{l-1}\le x\le u_l$, and let $j'\ne j''$ with $\mathfrak{c}_2(u_l)<\infty$, where $\mathfrak{c}_2$ is
formed with $\rho=1$ and the exponents $\vartheta_{i,j'}$ and $\vartheta_{i,j''}$. Then $x\le u_l\le
\min\{\vartheta_{i,j'},\vartheta_{i,j''}\}$, so that the number in \textup{(c2$'$)} occurs, and
$\widetilde B^\sharp_{i,(j',j'')}(y_i)\ge b_j-\mathfrak{c}_2(x)\ge b_j-\mathfrak{c}_2(u_l)$, as $\mathfrak{c}_2$ is
nondecreasing; so $y_i\ge Y(E^\sharp_{i,(j',j'')},b_j-\mathfrak{c}_2(u_l))$, by Lemma~\ref{lem:Kgrid}. The rest of the
proof is unchanged.
\end{proof}

\begin{table}[ht]
\caption{The case of Corollary~\ref{cor:Tcase}: Theorem~\ref{thm:Mmixed}, with the envelopes of \S\ref{ss:Tenv}
(Theorem~\ref{thm:Tmixed}), with three classical variables and the numbers $n_i$ of marked variables of the six kinds
listed, with the exponents $\vartheta_{i,1}<\dots<\vartheta_{i,r_i}$ and with the moment lines $(h;D)$ of each kind,
in the order in which they are verified; $(h_1\text{--}h_2;D)$ stands for the lines $(h;D)$ with $h=h_1$, $h_1+2$,
\dots, $h_2$. The base function is of the kind \textup{(PM)}, formed with the table of Lemma~\ref{lem:Ttable}, with
its $35$ numbers $\mu_u$ and with the switch point $z_0=0.085$, for which the number for \eqref{eq:Cswitch} is
$0.00276$. The list $\mathcal{D}$ consists of the pairs $(0.50;\,1)$, $(0.54;\,1)$, $(0.58;\,1)$, $(0.62;\,1)$,
$(0.65;\,1)$, $(0.66;\,1)$, $(0.67;\,3)$, $(0.69;\,3)$, $(0.71;\,3)$, $(0.72;\,16)$, $(0.73;\,23)$ and $(0.74;\,47)$.
The least value of the left hand sides minus $b_{j+1}$ in Lemma~\ref{lem:Tverify}(i) is $0.002474$, and the least value
of $\sum_in_iY(E_i^*,b_j)+g(b_{j+1})$ in statement~(ii) is $0.023568$; all three numbers are rounded
downwards.}\label{tab:Tcase}
\small
\begin{tabular}{@{}rll@{}}
\toprule
$n_i$ & $\vartheta_{i,1},\dots,\vartheta_{i,r_i}$ & moment lines\\
\midrule
9 & $0.098,\ 0.118$ & $(32;\,0.0828125)$, $(34\text{--}56;\,0.000002)$\\
3 & $0.075,\ 0.090,\ 0.105,\ 0.120$ & $(34\text{--}56;\,0.000002)$\\
6 & $0.078,\ 0.093,\ 0.108,\ 0.123$ & $(34\text{--}56;\,0.000002)$\\
3 & $0.068,\ 0.083,\ 0.098,\ 0.113,\ 0.128$ & $(34\text{--}56;\,0.000002)$\\
4 & $0.060,\ 0.072,\ 0.084,\ 0.096,\ 0.108,\ 0.120$ & $(20;\,2.2408628)$, $(36\text{--}56;\,0.000002)$\\
5 & $0.062,\ 0.074,\ 0.086,\ 0.098,\ 0.110,\ 0.122$ & $(20;\,2.2388333)$, $(36\text{--}56;\,0.000002)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:Tcase}
Let the base function be of the kind \textup{(PM)}, formed with the table of Lemma~\textup{\ref{lem:Ttable}}, with the
set $\mathcal{U}$ of the $35$ orders of its numbers $\mu_u$ and with the switch point $z_0=0.085$; let $\mathcal{D}$
be the list of Table~\textup{\ref{tab:Tcase}}, and for each kind of that table let $B_i^*$ be the minimum of
$\widetilde B_i$ and of the functions $hy+D$ for its moment lines $(h;D)$. Then the functions $B_i^*$ are admissible
for the envelopes $\widetilde B_i$. Moreover, with $\kappa_0=\min\{\frac14,\frac12\rho_*-\frac1{100}\}$ and
$\delta=\delta_1=10^{-6}$, the hypotheses of Theorem~\textup{\ref{thm:Mmixed}}, with the envelopes $\widetilde B_i$ and
the numbers $\widetilde{\mathfrak b}^*$, hold for $a=3$ and the numbers $n_i$ of Table~\textup{\ref{tab:Tcase}}, with
$s=33$. Consequently $G(8)\le33$.
\end{corollary}
\begin{proof}
This is proved as Corollary~\ref{cor:Mcases}, with Theorem~\ref{thm:Tmixed} and Lemmas~\ref{lem:Tbase}
and~\ref{lem:Tverify}. For each pair $(d;t)$ of the list one has $\frac12\le d<1$ and \eqref{eq:Mell} with $e=d/t$,
and $\rho_*>\frac1{50}$. Each moment line $(h;D)$ of a kind has $h$ even, $h>2k$, $h-2>2\lfloor k/2\rfloor+4$ and
$(h-2)\vartheta_{i,1}\ge1$, and the inequalities of Lemma~\ref{lem:Tverify}(iii) hold for this kind alone, with
$a=1$, $n_i=h-1$ and $D$, and with the sequence $E_i^*$ that belongs to the lines that precede it; so
Corollary~\ref{cor:Mlines}, in the form of Theorem~\ref{thm:Tmixed}, shows that $B_i^*$ is admissible. Statements~(i)
and~(ii) of Lemma~\ref{lem:Tverify} hold for $a=3$ and the numbers $n_i$, whose sum is $n=30$; so \textup{(M1)} and
\textup{(M2)} hold. Further $a<2k$, $n>2\lfloor k/2\rfloor+4$, $n\vartheta_{i,j}\ge1$ for all the exponents,
$\kappa_0\le\frac14$ and $\kappa_0<\frac12\rho^{(i)}_\emptyset$ for all $i$, and $a+n=33\ge4k$, as $k=8$ is a power
of $2$. The pair $(\Psi^\circ,\tau^\circ)$ is admitted by Lemma~\ref{lem:Ctables}, by Lemma~\ref{lem:Ttable}, and
the numbers $\mu_u$ are permissible by that lemma. All these statements, and the condition of
Lemma~\ref{lem:Ccells} for \eqref{eq:Cswitch}, are verified by Part~31 of the program (\S\ref{ss:Tprog}), and the
conclusions of Lemma~\ref{lem:Tverify} hold for all $\delta_0$ and $\varepsilon_2$ that satisfy \eqref{eq:Aparams}
and \eqref{eq:Csmallpar}. Theorem~\ref{thm:Mmixed}, in the form of Theorem~\ref{thm:Tmixed}, gives $G(8)\le33$.
\end{proof}

\begin{remark}\label{rem:Tsearch}
The case was found by a search, which is not part of the program, with the functions of Part~31 and with kinds of
two to six exponents, among them those of the computation communicated by the first author and variants of them. The
moment lines are those that lower the envelope of a kind; for each of them $D$ is the least multiple of $10^{-7}$
that is at least $2\cdot10^{-6}$ plus the largest of the numbers $b_{j+1}-\max\{hX_j,\,X_j+(h-1)Y(E_i^*,b_j)\}$, which
is what statement~(iii) of Lemma~\ref{lem:Tverify} requires with $M=0$. Without the removal of pairs, that is, with
the envelopes $B_i$ of \S\ref{ss:Lkinds} and with the same base function, kinds, list and moment lines (as far as
they are then verified), the number for \textup{(M1)} is $-0.0148$ in the arithmetic of the program.
\end{remark}

\begin{remark}\label{rem:Tother}
For the other $k$ with $6\le k\le20$ we have not found improvements with the devices of this section. We used a
coarser model of the computation of the first author, in floating point arithmetic: base functions of the kinds
\textup{(P)} and \textup{(M)} formed with the tables of \cite{VW1995,VW2000} (for $k=6$ of the kind \textup{(M)}
only, and for $k=13$, $17$ and~$18$ in case~\textup{(P)} with the tables of \S\S\ref{ss:Ctables}
and~\ref{ss:Etables}), marked variables of several kinds whose exponents are those of kinds that serve for $k=8$, multiplied by $8/k$,
and small variations of them, the removal of pairs, one differencing step in the thresholds, and $a\in\{3,5,7\}$.
The largest numbers that it gives for \textup{(M1)} with one variable fewer than in Theorems~\ref{thm:Kmain},
\ref{thm:Lmain}, \ref{thm:Mmain} and~\ref{thm:Omain} are $-0.273$ for $k=6$, $-0.104$ for $k=7$, $-0.041$ for $k=9$, $-0.076$ for $k=10$, $-0.038$ for $k=11$, $-0.066$ for $k=12$, $-0.064$ for $k=13$, $-0.039$ for $k=14$, $-0.042$ for $k=15$, $-0.044$ for $k=16$, $-0.044$ for $k=17$, $-0.045$ for $k=18$, $-0.041$ for $k=19$ and $-0.043$ for $k=20$ (rounded downwards); these numbers are indicative only, as the model is not part of the program
and is not supplied with it. For $k=8$ and the total $33$ the same model gives
$-0.013$ with the table of \cite{VW2000} and $-0.008$ with the table of Lemma~\ref{lem:Ttable}, against the number
$0.002474$ of Table~\ref{tab:Tcase}. So at $k=8$ the finer evaluation of the program gains about $0.01$ on the model, and the new table about $0.005$, whereas the deficits for the other $k$ are at least $0.037$. For $k=4$ and $k=5$ nothing is gained, as in
Remark~\ref{rem:Lsmall}.
\end{remark}

\subsection{The program}\label{ss:Smallprog}
Parts~21, 24, 25, 26, 27, 29 and~31 of the program of \S\ref{ss:numerics} verify the cases of \S\S\ref{s:appG},
\ref{s:appJ}, \ref{s:appK}, \ref{s:appL}, \ref{s:appM}, \ref{s:appO} and~\ref{s:appT}. They are run alone by the options
\texttt{--appendix-g}, \texttt{--appendix-j}, \texttt{--appendix-k}, \texttt{--appendix-l}, \texttt{--appendix-m},
\texttt{--appendix-o} and \texttt{--appendix-t}, and the output of each is supplied as a file whose name ends with the
letter of its option. Except for the letter t, which was chosen for \S\ref{s:appT}, these letters are those of the
appendices in an earlier arrangement of this paper (see the table on page~\pageref{tab:concord}).

\emph{For \S\ref{s:appG}.}\label{ss:Gprog}
Part~21 (about seven minutes) carries out the computation of \S\ref{ss:Gnum} for the rows of
Table~\ref{tab:Gverif}. It uses the cells, the numbers $\underline{\hat S}_i$ and the
functions of Part~15, it forms the numbers $\hat{\mathcal{G}}_i$ a second time and compares $k\hat{\mathcal{G}}_0$,
$\hat E_v$ and the last column of the table with the values that the routine of Part~15 returns, and it reproduces the
rows of the table. It also checks \eqref{eq:Gell} and the conditions on $t$ and $s$ in Theorem~\ref{thm:Gmixed}, it
determines the rows in which the third alternative of~\textup{(a)} is needed. It also verifies seven further cases
of Theorem~\ref{thm:Gmixed}(i), and one with Table~\ref{tab:C7}, which gave bounds for $G(k)$ in an earlier version
of this paper; the later sections improve those bounds, and these cases are not used. The searches of
Remark~\ref{rem:Gsearch} are not part of the program.

\emph{For \S\ref{s:appJ}.}\label{ss:Jprog}
Part~24 (a few minutes) verifies the statements
of \S\ref{ss:Jmean} on the numbers $\ell$ and $\nu$, and \eqref{eq:Jell} in the case of
Corollary~\ref{cor:Jcases} and in two further cases, for $k=13$ and $k=17$, which gave bounds for $G(k)$ in an earlier
version of this paper and are not used. For these cases it carries out the computation of \S\ref{ss:Jnum}, with the
cells, the directed rounding and the exact arithmetic of Part~21, and it reproduces the row of
Table~\ref{tab:Jverif}. As
safeguards, it tests the identity \eqref{eq:Jdiff} in exact arithmetic for $6\le k\le20$ and up to four shifts, it
tests the bound $|W(r)|\le(k-i-1)m$ of the proof of Lemma~\ref{lem:Jweyl} for all $r$ modulo $m^2$ in $75$ cases with
$m\le13$, in floating point arithmetic, and it checks that for $d<\frac23$ its functions return the numbers of
Part~21.

\emph{For \S\ref{s:appK}.}\label{ss:Kprog}
Part~25 (about forty minutes) carries out the verification for Corollary~\ref{cor:Kcases}. For each case of Table~\ref{tab:Kverif} it forms the
cells and the numbers $\hat{\mathcal{G}}_i$ with the functions of Parts~15 and~21, the function $\hat{\mathcal{G}}$,
the thresholds $\varsigma_1(\rho_{\mathcal{S}},\vartheta_j)$ and $\varsigma_2(\rho_{\mathcal{S}},\vartheta_j)$ for all
the pairs that occur, and the sequences $E_{\mathcal{S}}$; sets $\mathcal{S}$ that differ by a permutation of equal
exponents have the same sequence, so that there are between 8 and 384 sequences in a case. It then tests statements~(i)
and~(ii) of Lemma~\ref{lem:Kverify}, the switch condition and the other hypotheses of Theorem~\ref{thm:Kmixed}, and it
reproduces the rows of Table~\ref{tab:Kverif}; it also confirms the statement of Remark~\ref{rem:Ksearch} on the
cases with $n-1$ or $a-1$ in place of $n$ or $a$. Three safeguards are included, on which the proofs do not depend. The
bound and the vanishing of the complete sums of Lemma~\ref{lem:Kcomplete} are tested in floating point arithmetic for
the primes $7$, $11$ and $13$ and moduli up to $13^3$. The numbers $V_4(a,b)$ that the program computes are compared,
for $k=6$ and five pairs $(\rho,\vartheta)$, with an evaluation of the definition \eqref{eq:KV} in rational
arithmetic. And the first case is repeated with the levels $i\,2^{-20}$ and $128$ intervals; the numbers for
\textup{(K1)} and \textup{(K2)} then change by less than $10^{-3}$.

\emph{For \S\ref{s:appL}.}\label{ss:Lprog}
Part~26 (about 25 minutes) carries out the verification for Corollary~\ref{cor:Lcases}. For each case of Table~\ref{tab:Lverif} it forms
the base function, from the cells and the numbers $\hat{\mathcal{G}}_i$ as in Part~25 in case~\textup{(P)}, and from
the exponents $\Delta_s$ in case~\textup{(M)}; for each kind of Table~\ref{tab:Lkinds} it forms the thresholds and the
sequences $E^{(i)}_{\mathcal{S}}$ with the functions of Part~25, there being between 4 and 700
sequences in a case; and it tests statements~(i) and~(ii) of Lemma~\ref{lem:Lverify}, the switch condition in
case~\textup{(P)} and the other hypotheses of Theorem~\ref{thm:Lmixed}. It reproduces the rows of
Tables~\ref{tab:Lverif} and~\ref{tab:Lkinds}, and it confirms the statement of Remark~\ref{rem:Lsearch} on the
cases with $a-1$ in place of $a$. Two safeguards are included, on which the proofs do not depend. For $k=6$ the
convexity of the sequence $\lambda_s$ of \cite{VW1995} and the equation $\Delta_{12}=0$ are checked. And for the
first case of Table~\ref{tab:Kverif} the functions of this part, with one kind, are compared with those of Part~25:
the envelope and the number for \textup{(K1)} agree, and the number does not change when the kind is entered twice.

\emph{For \S\ref{s:appM}.}\label{ss:Mprog}
Part~27 (about 20 minutes) carries out the verification for Corollary~\ref{cor:Mcases}. It first checks the
statements of Lemma~\ref{lem:Mten} on Table~\ref{tab:Mten} in exact rational arithmetic: the new entries have seven
decimals and are smaller than those of \cite{VW2000}, the table is convex, and \textup{(V1)--(V3)} and $T_{10}>40$
hold; if the file \texttt{k10\_certificates.json} is in its folder, it also checks that the new entries are those
that are certified there. For each case of Table~\ref{tab:Mverif} it forms the base function (for $k=10$ with the
cells of \S\ref{ss:Cnum} for Table~\ref{tab:Mten}) and, for each kind of Table~\ref{tab:Mkinds}, the thresholds and
the sequences $E^{(i)}_{\mathcal{S}}$ with the functions of Parts~25 and~26, there being between 21 and
800 sequences in a case. For each pair $(d;t)$ of Table~\ref{tab:Mlists} it checks \eqref{eq:Mell} in
rational arithmetic and forms lower bounds for the numbers $d$, $e$, $e'$, $\sigma^\flat-\delta_1$,
$\sigma^\natural-\delta_1$, $\varrho_d-\delta_1$ and $\varrho^*-\delta_1$. It then verifies the moment lines of
each kind in turn, by statement~(iii) of Lemma~\ref{lem:Mverify} for the kind alone, and lowers the sequence
$E_i$ accordingly; and it tests statements~(i) and~(ii) of that lemma in the cases with
Theorem~\ref{thm:Mmixed}, and statement~(iii) with $D=0$ in the cases with Theorem~\ref{thm:Mabs}, together with
the switch condition in case~\textup{(P)} and the other hypotheses of the theorems. It reproduces the rows of
Tables~\ref{tab:Mverif}, \ref{tab:Mlists} and~\ref{tab:Mkinds}. One safeguard is included, on which the proofs do
not depend: for the first case of Table~\ref{tab:Lverif}, with the list that consists of the pair $(d;1)$ of that
case, without moment lines, and with the numbers \textup{(c4)} left out, the functions of this part return the
number for \textup{(L1)} of Part~26; with the numbers \textup{(c4)} the number is larger.

\emph{For \S\ref{s:appO}.}\label{ss:Oprog}
Part~29 (about 20 minutes) carries out the verification for Corollary~\ref{cor:Ocase} with the functions of Part~27. It first checks the statements of
Lemma~\ref{lem:Otable} on Table~\ref{tab:Otable} in exact rational arithmetic: the new entries have seven decimals
and are smaller than those of \cite{VW2000}, the table is convex, and \textup{(V1)--(V3)} and $T_{12}>40$ hold; if the
file \texttt{k12\_certificates.json} is in its folder, it also checks that the new entries are those that are
certified there. It then forms the base function with the cells of \S\ref{ss:Cnum} for Table~\ref{tab:Otable} and the
switch point $z_0$, checks \eqref{eq:Cswitch}, and, for each kind of Table~\ref{tab:Ocase}, forms the thresholds and
the sequences $E^{(i)}_{\mathcal{S}}$, there being $686$ sequences in all. For each pair $(d;t)$ of the list it checks
\eqref{eq:Mell} in rational arithmetic and forms the lower bounds of \S\ref{ss:Mnum}. It verifies the moment lines of
each kind in turn, by statement~(iii) of Lemma~\ref{lem:Mverify} for the kind alone, lowers the sequence $E_i$
accordingly, and tests statement~(iii) with $D=0$ and two classical variables, together with the other hypotheses
of Theorem~\ref{thm:Mabs}(ii). It reproduces the rows of Table~\ref{tab:Ocase}.

\emph{For \S\ref{s:appT}.}\label{ss:Tprog}
Part~31 (about 20 minutes) carries out the verification for Corollary~\ref{cor:Tcase}, with the functions of
Parts~25, 26 and~27 and with new functions for the removal of two primes; it was written for the present arrangement of
the paper, and its messages use the present numbering. It first checks the statements of Lemma~\ref{lem:Ttable} on
Table~\ref{tab:Ttable} in exact rational arithmetic: the entries have seven decimals, the new numbers $\lambda_s$ are
smaller than those of \cite{VW2000}, the table is convex, \textup{(V1)--(V3)} and $T_8>40$ hold, and the numbers
$\mu_u$ satisfy $\mu_u\ge\max\{\frac12u,u-k\}$ and lie below the chords of the table; if the file
\texttt{k8\_certificates.json} is in its folder, it also checks that the new numbers $\lambda_s$ and the numbers
$\mu_u$ are the values of that file, rounded up to multiples of $10^{-7}$. It then forms the base function of the kind
\textup{(PM)} with the cells of \S\ref{ss:Cnum} for Table~\ref{tab:Ttable}, the switch point $z_0$ and the numbers
$\mu_u$, and checks \eqref{eq:Cswitch}. For each kind of Table~\ref{tab:Tcase} it forms the thresholds
$\varsigma_1$ and $\varsigma_2$ for one prime with the functions of Part~25, the thresholds $\varsigma^{(2)}_1$ and
$\varsigma^{(2)}_2$ for two primes in exact rational arithmetic, from the numbers $V_4$ for two primes and $V_1$ for
three primes, and the sequences $E^{(i)}_{\mathcal{S}}$ of \S\ref{ss:Tcase}; there are 196 sets $\mathcal{S}$ in
all, up to permutations of equal exponents, and 609 removals of two primes. For each pair $(d;t)$ of the list it
checks \eqref{eq:Mell} in rational arithmetic and forms the lower bounds of \S\ref{ss:Mnum}. It verifies the moment
lines of each kind in turn, by statement~(iii) of Lemma~\ref{lem:Tverify} for the kind alone, with $M=64$, lowers the
sequence $E_i$ accordingly, and tests statements~(i) and~(ii) of that lemma, with the numbers \textup{(c2$'$)},
together with the other hypotheses of Theorem~\ref{thm:Mmixed}. It reproduces the rows of Table~\ref{tab:Tcase}.
Three safeguards are included, on which the proofs do not depend: for two primes of the same size the numbers $V_4$
agree with those of Part~25, the numbers $V_l$ do not decrease in $l$ and are symmetric in two primes of the same size,
and the thresholds for two primes do not change when the two exponents are exchanged.

\clearpage
\subsection*{Statement on the use of artificial intelligence}
With the exception of \S\ref{ss:motivation}, which was written by the second author, the results, proofs,
computations and text of this paper were produced by Claude, an AI system developed by Anthropic, in the course of a
conversation with the second author, who directed the work.

For the main text the second author posed the problem and proposed the steps that shaped the argument: the use of the
multiplicative structure of the variables to obtain estimates of the type of \cite[Theorem~5.2]{BW2023} with the Weyl
exponent of \cite[Lemma~7.1]{BW2023}; a pruning that reaches the constant $2+\log9+2\Lambda$; the variables of the
first version, integers $mp_1\cdots p_J$ with primes from one dyadic interval, whose logarithmic loss in density a
union over dyadic ranges as in \cite{BW2001} recovers, and then their replacement by the smooth numbers
$\mathcal{A}(P,P^\eta)$, which the major arc estimates of \cite{BW2024} make possible; the mean values of
\cite[Theorem~2.2]{BW2025} for all real orders; the translates in the proof of Lemma~\ref{lem:mv}, which come from a
revised version of the paper that he supplied; the deduction for $G^+(k)$ with its consequence for powers of $2$,
the application to the fractional parts of $\alpha n^k$, the use of the new mean values on the minor arcs, and the
explicit statements of the mean value estimate (Theorems~\ref{thm:almost}--\ref{thm:frac},
Proposition~\ref{prop:dyadic} and \S\ref{s:ls}); and the test of intermediate coefficients of \S\ref{ss:inter}. He
also observed that the argument of \S\ref{s:fibre} resembles the method of Hal\'asz and Montgomery, and asked that the
history of the problem be recalled from \cite{BW2023}, that results of Br\"udern and Wooley be quoted rather than
proved again, and that the end results be summarised in the two tables of \S\ref{ss:results}.

The appendices were written at his request, in steps that he set: a survey of the literature and of refinements of
van der Corput's method with a view to reducing $C_0$ (Appendix~\ref{s:appendix}, including the summary of
\S\ref{s:appD} and the tables and graph of \S\ref{s:appB}); the interpretation and use of the preprint
\cite{Dav2026} and of the report \cite{Dav2026b} of the first author, including an account of how the constant
$6.2197$ announced there arises; a differencing step for the moments of order below $3k$, combined with the recursion
of \S\ref{ss:Arec} and with the iterative schemes behind tables of permissible exponents (Appendix~\ref{s:appE} and
\S\ref{s:appQ}); and the analysis of the manuscript \cite{Dav2026c} of the first author and of the research notes
that accompanied
it, for small $k$ (Appendix~\ref{s:appSmall}) and, together with the report \cite{Dav2026b}, for the limit constant
(Appendix~\ref{s:appLim}). He supplied the tables of permissible exponents of \cite{VW1994,VW1995,VW2000}; a draft
of Appendix~\ref{s:appC}, with tables for $k=7$ and $k=13$ and their certification; the scripts of that
certification, from which came the certificates and the checker of \S\ref{ss:Ctables} (the
later certificates follow them) and the correction of six entries of Table~\ref{tab:C13} by $10^{-7}$; and material
of the first author on the bounds $G(8)\le34$ and
$G(8)\le33$, with the request that they be checked and proved in the setting of this paper (\S\S\ref{s:appK}
and~\ref{s:appT}). He also asked that the appendices be consolidated and superseded bounds dropped (see the table on
page~\pageref{tab:concord}), that the final results of each appendix be stated at its beginning, that the
computations be carried out that give
a uniform bound for $G(k)/k$ (\S\ref{ss:Duniform}), that the tables and graph of \S\ref{s:appB} be brought up to
date, and that the paper be refereed; it was refereed three times in the course of the same conversation, and revised
in the light of each report. He also observed that the new exponents improve the exponent of the unlocalised bound of
\cite{Woo1993} for small fractional parts, and asked that this be written up (\S\ref{ss:Dfrac}).

The first author acknowledges that OpenAI's ChatGPT (GPT-6) was used extensively in the development of this work,
including mathematical exploration, formulation and refinement of conjectures and proofs, computational
experimentation, preparation of numerical certificates, assistance with Lean formalization, literature research,
and drafting and revision of the manuscript. The author assumes full responsibility for the mathematical
correctness, originality, references, and final contents of this article. The second author has
checked the mathematical arguments of this manuscript and
lightly edited the text. Its production would not have been possible without the gracious assistance of Claude
Fable~5.2, Claude Opus~5.5 and ChatGPT (GPT-6).

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}


\begin{thebibliography}{44}

\bibitem{Bak1986}
R. C. Baker, \emph{Diophantine inequalities}, London Math. Soc. Monographs (N.S.) 1, Oxford University Press, Oxford,
1986.

\bibitem{Bak2016}
R. C. Baker, \emph{Small fractional parts of polynomials}, Funct. Approx. Comment. Math. \textbf{55} (2016), 131--137.

\bibitem{Bou2017}
J. Bourgain, \emph{On the Vinogradov mean value}, Proc. Steklov Inst. Math. \textbf{296} (2017), 30--40.

\bibitem{Bou2017b}
J. Bourgain, \emph{Decoupling, exponential sums and the Riemann zeta function}, J. Amer. Math. Soc. \textbf{30}
(2017), 205--224.

\bibitem{BDG2016}
J. Bourgain, C. Demeter and L. Guth, \emph{Proof of the main conjecture in Vinogradov's mean value theorem for degrees 
higher than three}, Ann. of Math. (2) \textbf{184} (2016), 633--682.

\bibitem{BW2001}
J. Br\"udern and T. D. Wooley, \emph{On Waring's problem for cubes and smooth Weyl sums}, Proc. London Math. Soc. (3) 
\textbf{82} (2001), 89--109.

\bibitem{BW2023}
J. Br\"udern and T. D. Wooley, \emph{On Waring's problem for larger powers}, J. reine angew. Math. \textbf{805}
(2023), 115--142; \href{https://arxiv.org/abs/2211.10380v1}{arXiv:2211.10380v1}.

\bibitem{BW2024}
J. Br\"udern and T. D. Wooley, \emph{Estimates for smooth Weyl sums on major arcs}, Int. Math. Res. Not. IMRN
\textbf{2024}, 14662--14688; \href{https://arxiv.org/abs/2405.18608v1}{arXiv:2405.18608v1}.

\bibitem{BW2024b}
J. Br\"udern and T. D. Wooley, \emph{Partitio Numerorum: sums of squares and higher powers}, Funct. Approx. Comment.
Math. \textbf{71} (2024), 21--67.

\bibitem{BW2024c}
J. Br\"udern and T. D. Wooley, \emph{On Waring's problem: beyond Fre\u{\i}man's theorem}, J. London Math. Soc. (2)
\textbf{109} (2024), no.~1, Paper No.~e12820; \href{https://arxiv.org/abs/2302.12920v1}{arXiv:2302.12920v1}.

\bibitem{BW2025}
J. Br\"udern and T. D. Wooley, \emph{Estimates for smooth Weyl sums on minor arcs}, Bull. Lond. Math. Soc. \textbf{57}
(2025), 657--668; \href{https://arxiv.org/abs/2408.06441v1}{arXiv:2408.06441v1}.

\bibitem{CD2026}
S. Chow and R. Dietmann, \emph{A linear bound in Waring's problem}, preprint; \href{https://arxiv.org/abs/2611.29821v1}{arXiv:2611.29821v1}.

\bibitem{Dav2026}
M. Davidson, \emph{Linear bounds and restricted moments in Waring's problem}, preprint, 27 November 2026,
revised 29 November 2026.

\bibitem{Dav2026b}
M. Davidson, \emph{An improved asymptotic coefficient for Waring's problem}, AI research report, Hexagon
2612.00087v1, 2026.

\bibitem{Dav2026c}
M. Davidson, \emph{Efficient differencing and linear bounds in the Waring--Siegel problem}, preprint,
27 November 2026, version~4.6, revised 4 December 2026.

\bibitem{DGW2020}
C. Demeter, L. Guth and H. Wang, \emph{Small cap decouplings}, with an appendix by D. R. Heath-Brown, Geom. Funct.
Anal. \textbf{30} (2020), 989--1062.

\bibitem{Gal1972}
P. X. Gallagher, \emph{Primes in progressions to prime-power modulus}, Invent. Math. \textbf{16} (1972), 191--201.

\bibitem{GR1990}
S. W. Graham and C. J. Ringrose, \emph{Lower bounds for least quadratic non-residues}, in: Analytic number theory 
(Allerton Park, IL, 1989), Progr. Math. \textbf{85}, Birkh\"auser, Boston, 1990, pp. 269--309.

\bibitem{Hal1968}
G. Hal\'asz, \emph{\"Uber die Mittelwerte multiplikativer zahlentheoretischer Funktionen}, Acta Math. Acad. Sci.
Hungar. \textbf{19} (1968), 365--403.

\bibitem{HL1920}
G. H. Hardy and J. E. Littlewood, \emph{A new solution of Waring's problem}, Quart. J. Math. Oxford \textbf{48}
(1920), 272--293.

\bibitem{HL1922}
G. H. Hardy and J. E. Littlewood, \emph{Some problems of ``Partitio Numerorum'': IV. The singular series in Waring's 
Problem and the value of the number $G(k)$}, Math. Z. \textbf{12} (1922), 161--188.

\bibitem{HL1925}
G. H. Hardy and J. E. Littlewood, \emph{Some problems of ``Partitio Numerorum'' (VI): Further researches in Waring's
Problem}, Math. Z. \textbf{23} (1925), 1--37.

\bibitem{HW2008}
G. H. Hardy and E. M. Wright, \emph{An introduction to the theory of numbers}, 6th ed., Oxford University Press, 
Oxford, 2008.

\bibitem{HB1978}
D. R. Heath-Brown, \emph{Hybrid bounds for Dirichlet $L$-functions}, Invent. Math. \textbf{47} (1978), 149--170.

\bibitem{HB1988}
D. R. Heath-Brown, \emph{The fractional part of $\alpha n^k$}, Mathematika \textbf{35} (1988), 28--37.

\bibitem{HB2017}
D. R. Heath-Brown, \emph{A new $k$th derivative estimate for exponential sums via Vinogradov's mean value}, Tr. Mat.
Inst. Steklova \textbf{296} (2017), 95--110; Proc. Steklov Inst. Math. \textbf{296} (2017), 88--103.

\bibitem{Hux2005}
M. N. Huxley, \emph{Exponential sums and the Riemann zeta function V}, Proc. London Math. Soc. (3) \textbf{90}
(2005), 1--41.

\bibitem{Kar1985}
A. A. Karatsuba, \emph{The function $G(n)$ in Waring's problem}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{49} (1985),
935--947, 1119.

\bibitem{Mil2016}
D. Mili\'cevi\'c, \emph{Sub-Weyl subconvexity for Dirichlet $L$-functions to prime power moduli}, Compos. Math. 
\textbf{152} (2016), 825--875.

\bibitem{Mon1969}
H. L. Montgomery, \emph{Mean and large values of Dirichlet polynomials}, Invent. Math. \textbf{8} (1969), 334--345.

\bibitem{Mon1971}
H. L. Montgomery, \emph{Topics in multiplicative number theory}, Lecture Notes in Math. 227, Springer-Verlag,
Berlin--New York, 1971.

\bibitem{Rob2016}
O. Robert, \emph{On the fourth derivative test for exponential sums}, Forum Math. \textbf{28} (2016), 403--404.

\bibitem{RS2002}
O. Robert and P. Sargos, \emph{A fourth derivative test for exponential sums}, Compositio Math. \textbf{130} (2002),
275--292.

\bibitem{Vau1986}
R. C. Vaughan, \emph{On Waring's problem for smaller exponents}, Proc. London Math. Soc. (3) \textbf{52} (1986),
445--463.

\bibitem{Vau1989}
R. C. Vaughan, \emph{A new iterative method in Waring's problem}, Acta Math. \textbf{162} (1989), 1--71.

\bibitem{Vau1997}
R. C. Vaughan, \emph{The Hardy--Littlewood method}, 2nd ed., Cambridge Tracts in Math. \textbf{125}, Cambridge 
University Press, Cambridge, 1997.


\bibitem{VW1994}
R. C. Vaughan and T. D. Wooley, \emph{Further improvements in Waring's problem, II: sixth powers}, Duke Math. J.
\textbf{76} (1994), 683--710.

\bibitem{VW1995}
R. C. Vaughan and T. D. Wooley, \emph{Further improvements in Waring's problem}, Acta Math. \textbf{174} (1995),
147--240.

\bibitem{VW2000}
R. C. Vaughan and T. D. Wooley, \emph{Further improvements in Waring's problem, IV: higher powers}, Acta Arith.
\textbf{94} (2000), 203--285.

\bibitem{VW2002}
R. C. Vaughan and T. D. Wooley, \emph{Waring's problem: a survey}, in: Number theory for the millennium, III (Urbana, 
IL, 2000), A K Peters, Natick, MA, 2002, pp. 301--340.

\bibitem{Vin1959}
I. M. Vinogradov, \emph{On an upper bound for $G(n)$}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{23} (1959), 637--642.

\bibitem{Wei1948}
A. Weil, \emph{On some exponential sums}, Proc. Nat. Acad. Sci. U.S.A. \textbf{34} (1948), 204--207.

\bibitem{Woo1990}
T. D. Wooley, \emph{On simultaneous additive equations and Waring's problem}, Ph.D. thesis, University of London,
1990.

\bibitem{Woo1992}
T. D. Wooley, \emph{Large improvements in Waring's problem}, Ann. of Math. (2) \textbf{135} (1992), 131--164.

\bibitem{Woo1993}
T. D. Wooley, \emph{The application of a new mean value theorem to the fractional parts of polynomials}, Acta Arith. 
\textbf{65} (1993), 163--179.

\bibitem{Woo1995}
T. D. Wooley, \emph{New estimates for smooth Weyl sums}, J. London Math. Soc. (2) \textbf{51} (1995), 1--13.

\bibitem{Woo1995b}
T. D. Wooley, \emph{Breaking classical convexity in Waring's problem: sums of cubes and quasi-diagonal behaviour},
Invent. Math. \textbf{122} (1995), 421--451.

\bibitem{Woo2012}
T. D. Wooley, \emph{The asymptotic formula in Waring's problem}, Int. Math. Res. Not. IMRN \textbf{2012}, no.~7,
1485--1504.

\bibitem{Woo2016}
T. D. Wooley, \emph{On Waring's problem for intermediate powers}, Acta Arith. \textbf{176} (2016), 241--247.

\bibitem{Woo2016b}
T. D. Wooley, \emph{The cubic case of the main conjecture in Vinogradov's mean value theorem}, Adv. Math.
\textbf{294} (2016), 532--561.

\bibitem{Woo2019}
T. D. Wooley, \emph{Nested efficient congruencing and relatives of Vinogradov's mean value theorem}, Proc. London
Math. Soc. (3) \textbf{118} (2019), 942--1016.
\end{thebibliography}
\end{document}